\documentclass[11pt,oneside,openany]{book}
\usepackage[paperwidth=7.4in,paperheight=10.4in,margin=.75in,headheight=20pt]{geometry}
\usepackage[OT2,LGR,T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{textcomp}
\usepackage[latin,german,ngerman,english]{babel}
\usepackage{textalpha}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{microtype}
\usepackage{fancyhdr}
\usepackage{needspace}
\usepackage{tikz}
\usepackage{array}
\usepackage{ragged2e}
\usepackage{newunicodechar}
\usepackage{environ}
\usepackage{adjustbox}
\makeatletter\@ifpackageloaded{microtype}{\microtypesetup{expansion=false}}{}\makeatother
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor={blue!50!black},urlcolor={blue!50!black},bookmarksnumbered=false,bookmarksopen=true,bookmarksopenlevel=-1,pdfpagemode=UseOutlines,hypertexnames=false,hyperfootnotes=false]{hyperref}
\usepackage[user,abspage]{zref}
\makeatletter\newcommand{\DepositEntry}[3]{\par\begingroup\parindent=0pt\rightskip=2.6em plus 1fil\parfillskip=-\rightskip\hangindent=1.6em\hangafter=1\ifnum#1<0 \medskip\leftskip=0pt\textbf{\hyperlink{#3}{#2}}\else\leftskip=1.6em\hyperlink{#3}{#2}\fi\nobreak\leaders\hbox{$\m@th\mkern4.5mu\hbox{.}\mkern4.5mu$}\hfill\nobreak\hb@xt@2.6em{\hss\zref[abspage]{#3}}\par\endgroup}\makeatother
\hypersetup{pdftitle={Carl Friedrich Gauss, Collected Works (Werke), Volume XII (1929): Miscellanea and Atlas of Terrestrial Magnetism, original German, French and Latin text with English and modern German AI translations},pdfauthor={Carl Friedrich Gauss}}
\newcommand{\EdPrefix}{}
\makeatletter\NewCommandCopy\Gauss@pdfbookmark*{\pdfbookmark}[3][0]{\begingroup\def\ {-}\def~{-}\let\protect\@empty\edef\x{\endgroup\noexpand\Gauss@pdfbookmark[#1]{\unexpanded{#2}}{#3}}\x}\makeatother
\makeatletter\newcommand{\GaussNewcommand}{\@ifstar{\Gauss@nc{*}}{\Gauss@nc{}}}\def\Gauss@nc#1#2{\let#2\@undefined\newcommand#1{#2}}\makeatother

\makeatletter\@ifpackageloaded{graphicx}{}{\usepackage{graphicx}}\@ifpackageloaded{microtype}{}{\usepackage{microtype}}\@ifpackageloaded{adjustbox}{}{\usepackage{adjustbox}}\@ifpackageloaded{environ}{}{\usepackage{environ}}\makeatother
\providecommand{\addfontfeatures}[1]{\lsstyle}\providecommand{\addfontfeature}[1]{\lsstyle}
\providecommand{\OtherRightsOmittedText}[1]{[\textit{A passage by #1 is left out of this deposit: its rights belong to its author or heirs. It is in our edition on GitHub.}]}
\newif\ifOmitOtherRights\OmitOtherRightstrue
\NewEnviron{OtherRights}[1]{\ifOmitOtherRights\par\noindent\OtherRightsOmittedText{#1}\par\else\par\BODY\par\fi}
\providecommand{\OtherRightsInput}[2]{\ifOmitOtherRights\par\noindent\OtherRightsOmittedText{#1}\par\else\input{#2}\fi}
\RequirePackage[normalem]{ulem}
\newsavebox{\GaussFitBox}
\newif\ifGaussFitTables
\NewCommandCopy{\GaussOrigTabular}{\tabular}
\NewCommandCopy{\GaussOrigEndtabular}{\endtabular}
\renewenvironment{tabular}
  {\ifGaussFitTables\begin{lrbox}{\GaussFitBox}\fi\GaussOrigTabular}
  {\GaussOrigEndtabular\ifGaussFitTables\end{lrbox}\GaussPutFit{\linewidth}\fi}
\newcommand{\GaussPutFit}[1]{\ifdim\wd\GaussFitBox>#1\relax\resizebox{#1}{!}{\usebox{\GaussFitBox}}\else\usebox{\GaussFitBox}\fi}
\AtBeginDocument{\NewCommandCopy{\GaussOrigLBr}{\[}\NewCommandCopy{\GaussOrigRBr}{\]}}
\def\GaussFitDisplay#1\]{\GaussOrigLBr\sbox{\GaussFitBox}{$\displaystyle #1$}\GaussPutFit{\displaywidth}\GaussOrigRBr}
\NewCommandCopy{\GaussOrigUnderline}{\underline}
\newcommand{\GaussBreakUnderline}[1]{\ifmmode\GaussOrigUnderline{#1}\else\uline{#1}\fi}
\makeatletter
\newcommand{\GaussContentsRow}[5]{\par\begingroup\leftskip=#1\relax\rightskip=5em plus 1fil\relax\parfillskip=-\rightskip
  \parindent=0pt\hangindent=1.5em\hangafter=1\relax #2\nobreak\hskip.4em\leaders\hbox{$\m@th\mkern4.5mu\hbox{.}\mkern4.5mu$}\hfill
  \nobreak\hb@xt@5em{\hss\mbox{#4\quad #5}}\par\endgroup}
\makeatother
\DeclareFontFamily{U}{wasy}{}
\DeclareFontShape{U}{wasy}{m}{n}{<-5.5> wasy5 <5.5-6.5> wasy6 <6.5-7.5> wasy7 <7.5-8.5> wasy8 <8.5-9.5> wasy9 <9.5-> wasy10}{}
\DeclareFontShape{U}{wasy}{b}{n}{<-> ssub * wasy/m/n}{}
\DeclareFontShape{U}{wasy}{bx}{n}{<-> ssub * wasy/m/n}{}
\newcommand{\GaussWasy}[1]{{\usefont{U}{wasy}{m}{n}\char#1\relax}}
\input{glyphtounicode}% Unicode for the astronomical signs of the wasy fonts that the Hexagon forms of Gauss's Werke XI.1, XII and XI.2 use (15 Dec 2026);
\pdfglyphtounicode{tfm:wasy5/ascnode}{260A}
\pdfglyphtounicode{tfm:wasy5/descnode}{260B}
\pdfglyphtounicode{tfm:wasy5/aries}{2648}
\pdfglyphtounicode{tfm:wasy5/female}{2640}
\pdfglyphtounicode{tfm:wasy5/male}{2642}
\pdfglyphtounicode{tfm:wasy5/leftmoon}{263E}
\pdfglyphtounicode{tfm:wasy5/rightmoon}{263D}
\pdfglyphtounicode{tfm:wasy5/earth}{2641}
\pdfglyphtounicode{tfm:wasy5/mercury}{263F}
\pdfglyphtounicode{tfm:wasy5/conjunction}{260C}
\pdfglyphtounicode{tfm:wasy5/opposition}{260D}
\pdfglyphtounicode{tfm:wasy5/jupiter}{2643}
\pdfglyphtounicode{tfm:wasy5/saturn}{2644}
\pdfglyphtounicode{tfm:wasy5/uranus}{2645}
\pdfglyphtounicode{tfm:wasy6/ascnode}{260A}
\pdfglyphtounicode{tfm:wasy6/descnode}{260B}
\pdfglyphtounicode{tfm:wasy6/aries}{2648}
\pdfglyphtounicode{tfm:wasy6/female}{2640}
\pdfglyphtounicode{tfm:wasy6/male}{2642}
\pdfglyphtounicode{tfm:wasy6/leftmoon}{263E}
\pdfglyphtounicode{tfm:wasy6/rightmoon}{263D}
\pdfglyphtounicode{tfm:wasy6/earth}{2641}
\pdfglyphtounicode{tfm:wasy6/mercury}{263F}
\pdfglyphtounicode{tfm:wasy6/conjunction}{260C}
\pdfglyphtounicode{tfm:wasy6/opposition}{260D}
\pdfglyphtounicode{tfm:wasy6/jupiter}{2643}
\pdfglyphtounicode{tfm:wasy6/saturn}{2644}
\pdfglyphtounicode{tfm:wasy6/uranus}{2645}
\pdfglyphtounicode{tfm:wasy7/ascnode}{260A}
\pdfglyphtounicode{tfm:wasy7/descnode}{260B}
\pdfglyphtounicode{tfm:wasy7/aries}{2648}
\pdfglyphtounicode{tfm:wasy7/female}{2640}
\pdfglyphtounicode{tfm:wasy7/male}{2642}
\pdfglyphtounicode{tfm:wasy7/leftmoon}{263E}
\pdfglyphtounicode{tfm:wasy7/rightmoon}{263D}
\pdfglyphtounicode{tfm:wasy7/earth}{2641}
\pdfglyphtounicode{tfm:wasy7/mercury}{263F}
\pdfglyphtounicode{tfm:wasy7/conjunction}{260C}
\pdfglyphtounicode{tfm:wasy7/opposition}{260D}
\pdfglyphtounicode{tfm:wasy7/jupiter}{2643}
\pdfglyphtounicode{tfm:wasy7/saturn}{2644}
\pdfglyphtounicode{tfm:wasy7/uranus}{2645}
\pdfglyphtounicode{tfm:wasy8/ascnode}{260A}
\pdfglyphtounicode{tfm:wasy8/descnode}{260B}
\pdfglyphtounicode{tfm:wasy8/aries}{2648}
\pdfglyphtounicode{tfm:wasy8/female}{2640}
\pdfglyphtounicode{tfm:wasy8/male}{2642}
\pdfglyphtounicode{tfm:wasy8/leftmoon}{263E}
\pdfglyphtounicode{tfm:wasy8/rightmoon}{263D}
\pdfglyphtounicode{tfm:wasy8/earth}{2641}
\pdfglyphtounicode{tfm:wasy8/mercury}{263F}
\pdfglyphtounicode{tfm:wasy8/conjunction}{260C}
\pdfglyphtounicode{tfm:wasy8/opposition}{260D}
\pdfglyphtounicode{tfm:wasy8/jupiter}{2643}
\pdfglyphtounicode{tfm:wasy8/saturn}{2644}
\pdfglyphtounicode{tfm:wasy8/uranus}{2645}
\pdfglyphtounicode{tfm:wasy9/ascnode}{260A}
\pdfglyphtounicode{tfm:wasy9/descnode}{260B}
\pdfglyphtounicode{tfm:wasy9/aries}{2648}
\pdfglyphtounicode{tfm:wasy9/female}{2640}
\pdfglyphtounicode{tfm:wasy9/male}{2642}
\pdfglyphtounicode{tfm:wasy9/leftmoon}{263E}
\pdfglyphtounicode{tfm:wasy9/rightmoon}{263D}
\pdfglyphtounicode{tfm:wasy9/earth}{2641}
\pdfglyphtounicode{tfm:wasy9/mercury}{263F}
\pdfglyphtounicode{tfm:wasy9/conjunction}{260C}
\pdfglyphtounicode{tfm:wasy9/opposition}{260D}
\pdfglyphtounicode{tfm:wasy9/jupiter}{2643}
\pdfglyphtounicode{tfm:wasy9/saturn}{2644}
\pdfglyphtounicode{tfm:wasy9/uranus}{2645}
\pdfglyphtounicode{tfm:wasy10/ascnode}{260A}
\pdfglyphtounicode{tfm:wasy10/descnode}{260B}
\pdfglyphtounicode{tfm:wasy10/aries}{2648}
\pdfglyphtounicode{tfm:wasy10/female}{2640}
\pdfglyphtounicode{tfm:wasy10/male}{2642}
\pdfglyphtounicode{tfm:wasy10/leftmoon}{263E}
\pdfglyphtounicode{tfm:wasy10/rightmoon}{263D}
\pdfglyphtounicode{tfm:wasy10/earth}{2641}
\pdfglyphtounicode{tfm:wasy10/mercury}{263F}
\pdfglyphtounicode{tfm:wasy10/conjunction}{260C}
\pdfglyphtounicode{tfm:wasy10/opposition}{260D}
\pdfglyphtounicode{tfm:wasy10/jupiter}{2643}
\pdfglyphtounicode{tfm:wasy10/saturn}{2644}
\pdfglyphtounicode{tfm:wasy10/uranus}{2645}
\newcommand{\GaussGlyph}[2]{\leavevmode\pdfliteral page{/Span<</ActualText<FEFF#1>>>BDC}%
\ifnum\pdfstrcmp{#1}{03D0}=0 \raisebox{-0.0100em}{\includegraphics[height=0.7260em]{#2}}%
\else\raisebox{-0.1255em}{\includegraphics[height=0.8569em]{#2}}\fi\pdfliteral page{EMC}}
\newcommand{\GaussActual}[2]{\leavevmode\pdfliteral page{/Span<</ActualText<FEFF#1>>>BDC}#2\pdfliteral page{EMC}}
\newcommand{\GaussLbBar}{\GaussActual{2114}{\mbox{l\kern-.02em b\llap{\rule[.56em]{.42em}{.045em}\kern.35em}}}}
\newcommand{\GaussResponse}{\GaussActual{211F}{\mbox{R\llap{\raisebox{-.2em}{/}\kern.04em}}}}
\makeatletter
\newcommand{\GaussSignCode}[1]{\ifcsname Gauss@sign@#1\endcsname\csname Gauss@sign@#1\endcsname\else\PackageError{hexform}{no pdfLaTeX form for the sign U+#1}{}\fi}
\@namedef{Gauss@sign@2609}{\GaussActual{2609}{\ensuremath{\odot}}}
\@namedef{Gauss@sign@263D}{\GaussWasy{37}}
\@namedef{Gauss@sign@263E}{\GaussWasy{36}}
\@namedef{Gauss@sign@263F}{\GaussWasy{39}}
\@namedef{Gauss@sign@2640}{\raisebox{.2ex}{\GaussWasy{25}}}
\@namedef{Gauss@sign@2641}{\GaussWasy{38}}
\@namedef{Gauss@sign@2642}{\raisebox{-.2ex}{\GaussWasy{26}}}
\@namedef{Gauss@sign@2643}{\GaussWasy{88}}
\@namedef{Gauss@sign@2644}{\GaussWasy{89}}
\@namedef{Gauss@sign@2645}{\GaussWasy{90}}
\@namedef{Gauss@sign@260A}{\GaussWasy{19}}
\@namedef{Gauss@sign@260B}{\GaussWasy{20}}
\@namedef{Gauss@sign@260C}{\GaussWasy{86}}
\@namedef{Gauss@sign@260D}{\GaussWasy{87}}
\@namedef{Gauss@sign@2648}{\GaussWasy{23}}
\@namedef{Gauss@sign@26B3}{\GaussGlyph{26B3}{GaussCeres.pdf}}
\@namedef{Gauss@sign@26B4}{\GaussGlyph{26B4}{GaussPallas.pdf}}
\@namedef{Gauss@sign@26B5}{\GaussGlyph{26B5}{GaussJuno.pdf}}
\makeatother
\providecommand{\AstroFont}{}\providecommand{\GreekFont}{}\providecommand{\SignSerif}{}
\providecommand{\CyrFont}{\fontencoding{OT2}\fontfamily{wncyr}\selectfont}
\DeclareUnicodeCharacter{2114}{\GaussLbBar}\DeclareUnicodeCharacter{211F}{\GaussResponse}
\DeclareUnicodeCharacter{03D0}{\GaussGlyph{03D0}{GaussBetaSymbol.pdf}}
\pdfglyphtounicode{tfm:wncyr10/Yo}{0401}
\pdfglyphtounicode{tfm:wncyr10/Dj}{0402}
\pdfglyphtounicode{tfm:wncyr10/Ye}{0404}
\pdfglyphtounicode{tfm:wncyr10/Zelo}{0405}
\pdfglyphtounicode{tfm:wncyr10/Iroman}{0406}
\pdfglyphtounicode{tfm:wncyr10/J}{0408}
\pdfglyphtounicode{tfm:wncyr10/Lj}{0409}
\pdfglyphtounicode{tfm:wncyr10/Nj}{040A}
\pdfglyphtounicode{tfm:wncyr10/Tsoft}{040B}
\pdfglyphtounicode{tfm:wncyr10/Dzh}{040F}
\pdfglyphtounicode{tfm:wncyr10/A}{0410}
\pdfglyphtounicode{tfm:wncyr10/B}{0411}
\pdfglyphtounicode{tfm:wncyr10/V}{0412}
\pdfglyphtounicode{tfm:wncyr10/G}{0413}
\pdfglyphtounicode{tfm:wncyr10/D}{0414}
\pdfglyphtounicode{tfm:wncyr10/E}{0415}
\pdfglyphtounicode{tfm:wncyr10/Zhe}{0416}
\pdfglyphtounicode{tfm:wncyr10/Z}{0417}
\pdfglyphtounicode{tfm:wncyr10/I}{0418}
\pdfglyphtounicode{tfm:wncyr10/Ishort}{0419}
\pdfglyphtounicode{tfm:wncyr10/K}{041A}
\pdfglyphtounicode{tfm:wncyr10/L}{041B}
\pdfglyphtounicode{tfm:wncyr10/M}{041C}
\pdfglyphtounicode{tfm:wncyr10/N}{041D}
\pdfglyphtounicode{tfm:wncyr10/O}{041E}
\pdfglyphtounicode{tfm:wncyr10/P}{041F}
\pdfglyphtounicode{tfm:wncyr10/R}{0420}
\pdfglyphtounicode{tfm:wncyr10/S}{0421}
\pdfglyphtounicode{tfm:wncyr10/T}{0422}
\pdfglyphtounicode{tfm:wncyr10/U}{0423}
\pdfglyphtounicode{tfm:wncyr10/F}{0424}
\pdfglyphtounicode{tfm:wncyr10/H}{0425}
\pdfglyphtounicode{tfm:wncyr10/C}{0426}
\pdfglyphtounicode{tfm:wncyr10/Q}{0427}
\pdfglyphtounicode{tfm:wncyr10/X}{0428}
\pdfglyphtounicode{tfm:wncyr10/W}{0429}
\pdfglyphtounicode{tfm:wncyr10/Hard}{042A}
\pdfglyphtounicode{tfm:wncyr10/Y}{042B}
\pdfglyphtounicode{tfm:wncyr10/Soft}{042C}
\pdfglyphtounicode{tfm:wncyr10/Ze}{042D}
\pdfglyphtounicode{tfm:wncyr10/Yu}{042E}
\pdfglyphtounicode{tfm:wncyr10/Ya}{042F}
\pdfglyphtounicode{tfm:wncyr10/a}{0430}
\pdfglyphtounicode{tfm:wncyr10/b}{0431}
\pdfglyphtounicode{tfm:wncyr10/v}{0432}
\pdfglyphtounicode{tfm:wncyr10/g}{0433}
\pdfglyphtounicode{tfm:wncyr10/d}{0434}
\pdfglyphtounicode{tfm:wncyr10/e}{0435}
\pdfglyphtounicode{tfm:wncyr10/zhe}{0436}
\pdfglyphtounicode{tfm:wncyr10/z}{0437}
\pdfglyphtounicode{tfm:wncyr10/i}{0438}
\pdfglyphtounicode{tfm:wncyr10/ishort}{0439}
\pdfglyphtounicode{tfm:wncyr10/k}{043A}
\pdfglyphtounicode{tfm:wncyr10/l}{043B}
\pdfglyphtounicode{tfm:wncyr10/m}{043C}
\pdfglyphtounicode{tfm:wncyr10/n}{043D}
\pdfglyphtounicode{tfm:wncyr10/o}{043E}
\pdfglyphtounicode{tfm:wncyr10/p}{043F}
\pdfglyphtounicode{tfm:wncyr10/r}{0440}
\pdfglyphtounicode{tfm:wncyr10/s}{0441}
\pdfglyphtounicode{tfm:wncyr10/t}{0442}
\pdfglyphtounicode{tfm:wncyr10/u}{0443}
\pdfglyphtounicode{tfm:wncyr10/f}{0444}
\pdfglyphtounicode{tfm:wncyr10/h}{0445}
\pdfglyphtounicode{tfm:wncyr10/c}{0446}
\pdfglyphtounicode{tfm:wncyr10/q}{0447}
\pdfglyphtounicode{tfm:wncyr10/x}{0448}
\pdfglyphtounicode{tfm:wncyr10/w}{0449}
\pdfglyphtounicode{tfm:wncyr10/hard}{044A}
\pdfglyphtounicode{tfm:wncyr10/y}{044B}
\pdfglyphtounicode{tfm:wncyr10/soft}{044C}
\pdfglyphtounicode{tfm:wncyr10/ze}{044D}
\pdfglyphtounicode{tfm:wncyr10/yu}{044E}
\pdfglyphtounicode{tfm:wncyr10/ya}{044F}
\pdfglyphtounicode{tfm:wncyr10/yo}{0451}
\pdfglyphtounicode{tfm:wncyr10/dj}{0452}
\pdfglyphtounicode{tfm:wncyr10/ye}{0454}
\pdfglyphtounicode{tfm:wncyr10/zelo}{0455}
\pdfglyphtounicode{tfm:wncyr10/iroman}{0456}
\pdfglyphtounicode{tfm:wncyr10/j}{0458}
\pdfglyphtounicode{tfm:wncyr10/lj}{0459}
\pdfglyphtounicode{tfm:wncyr10/nj}{045A}
\pdfglyphtounicode{tfm:wncyr10/tsoft}{045B}
\pdfglyphtounicode{tfm:wncyr10/dzh}{045F}
\pdfglyphtounicode{tfm:wncyr10/Yatz}{0462}
\pdfglyphtounicode{tfm:wncyr10/yatz}{0463}
\pdfglyphtounicode{tfm:wncyr10/Fita}{0472}
\pdfglyphtounicode{tfm:wncyr10/fita}{0473}
\pdfglyphtounicode{tfm:wncyr10/Izhitsa}{0474}
\pdfglyphtounicode{tfm:wncyr10/izhitsa}{0475}
\pdfglyphtounicode{tfm:wncyi10/Yo}{0401}
\pdfglyphtounicode{tfm:wncyi10/Dj}{0402}
\pdfglyphtounicode{tfm:wncyi10/Ye}{0404}
\pdfglyphtounicode{tfm:wncyi10/Zelo}{0405}
\pdfglyphtounicode{tfm:wncyi10/Iroman}{0406}
\pdfglyphtounicode{tfm:wncyi10/J}{0408}
\pdfglyphtounicode{tfm:wncyi10/Lj}{0409}
\pdfglyphtounicode{tfm:wncyi10/Nj}{040A}
\pdfglyphtounicode{tfm:wncyi10/Tsoft}{040B}
\pdfglyphtounicode{tfm:wncyi10/Dzh}{040F}
\pdfglyphtounicode{tfm:wncyi10/A}{0410}
\pdfglyphtounicode{tfm:wncyi10/B}{0411}
\pdfglyphtounicode{tfm:wncyi10/V}{0412}
\pdfglyphtounicode{tfm:wncyi10/G}{0413}
\pdfglyphtounicode{tfm:wncyi10/D}{0414}
\pdfglyphtounicode{tfm:wncyi10/E}{0415}
\pdfglyphtounicode{tfm:wncyi10/Zhe}{0416}
\pdfglyphtounicode{tfm:wncyi10/Z}{0417}
\pdfglyphtounicode{tfm:wncyi10/I}{0418}
\pdfglyphtounicode{tfm:wncyi10/Ishort}{0419}
\pdfglyphtounicode{tfm:wncyi10/K}{041A}
\pdfglyphtounicode{tfm:wncyi10/L}{041B}
\pdfglyphtounicode{tfm:wncyi10/M}{041C}
\pdfglyphtounicode{tfm:wncyi10/N}{041D}
\pdfglyphtounicode{tfm:wncyi10/O}{041E}
\pdfglyphtounicode{tfm:wncyi10/P}{041F}
\pdfglyphtounicode{tfm:wncyi10/R}{0420}
\pdfglyphtounicode{tfm:wncyi10/S}{0421}
\pdfglyphtounicode{tfm:wncyi10/T}{0422}
\pdfglyphtounicode{tfm:wncyi10/U}{0423}
\pdfglyphtounicode{tfm:wncyi10/F}{0424}
\pdfglyphtounicode{tfm:wncyi10/H}{0425}
\pdfglyphtounicode{tfm:wncyi10/C}{0426}
\pdfglyphtounicode{tfm:wncyi10/Q}{0427}
\pdfglyphtounicode{tfm:wncyi10/X}{0428}
\pdfglyphtounicode{tfm:wncyi10/W}{0429}
\pdfglyphtounicode{tfm:wncyi10/Hard}{042A}
\pdfglyphtounicode{tfm:wncyi10/Y}{042B}
\pdfglyphtounicode{tfm:wncyi10/Soft}{042C}
\pdfglyphtounicode{tfm:wncyi10/Ze}{042D}
\pdfglyphtounicode{tfm:wncyi10/Yu}{042E}
\pdfglyphtounicode{tfm:wncyi10/Ya}{042F}
\pdfglyphtounicode{tfm:wncyi10/a}{0430}
\pdfglyphtounicode{tfm:wncyi10/b}{0431}
\pdfglyphtounicode{tfm:wncyi10/v}{0432}
\pdfglyphtounicode{tfm:wncyi10/g}{0433}
\pdfglyphtounicode{tfm:wncyi10/d}{0434}
\pdfglyphtounicode{tfm:wncyi10/e}{0435}
\pdfglyphtounicode{tfm:wncyi10/zhe}{0436}
\pdfglyphtounicode{tfm:wncyi10/z}{0437}
\pdfglyphtounicode{tfm:wncyi10/i}{0438}
\pdfglyphtounicode{tfm:wncyi10/ishort}{0439}
\pdfglyphtounicode{tfm:wncyi10/k}{043A}
\pdfglyphtounicode{tfm:wncyi10/l}{043B}
\pdfglyphtounicode{tfm:wncyi10/m}{043C}
\pdfglyphtounicode{tfm:wncyi10/n}{043D}
\pdfglyphtounicode{tfm:wncyi10/o}{043E}
\pdfglyphtounicode{tfm:wncyi10/p}{043F}
\pdfglyphtounicode{tfm:wncyi10/r}{0440}
\pdfglyphtounicode{tfm:wncyi10/s}{0441}
\pdfglyphtounicode{tfm:wncyi10/t}{0442}
\pdfglyphtounicode{tfm:wncyi10/u}{0443}
\pdfglyphtounicode{tfm:wncyi10/f}{0444}
\pdfglyphtounicode{tfm:wncyi10/h}{0445}
\pdfglyphtounicode{tfm:wncyi10/c}{0446}
\pdfglyphtounicode{tfm:wncyi10/q}{0447}
\pdfglyphtounicode{tfm:wncyi10/x}{0448}
\pdfglyphtounicode{tfm:wncyi10/w}{0449}
\pdfglyphtounicode{tfm:wncyi10/hard}{044A}
\pdfglyphtounicode{tfm:wncyi10/y}{044B}
\pdfglyphtounicode{tfm:wncyi10/soft}{044C}
\pdfglyphtounicode{tfm:wncyi10/ze}{044D}
\pdfglyphtounicode{tfm:wncyi10/yu}{044E}
\pdfglyphtounicode{tfm:wncyi10/ya}{044F}
\pdfglyphtounicode{tfm:wncyi10/yo}{0451}
\pdfglyphtounicode{tfm:wncyi10/dj}{0452}
\pdfglyphtounicode{tfm:wncyi10/ye}{0454}
\pdfglyphtounicode{tfm:wncyi10/zelo}{0455}
\pdfglyphtounicode{tfm:wncyi10/iroman}{0456}
\pdfglyphtounicode{tfm:wncyi10/j}{0458}
\pdfglyphtounicode{tfm:wncyi10/lj}{0459}
\pdfglyphtounicode{tfm:wncyi10/nj}{045A}
\pdfglyphtounicode{tfm:wncyi10/tsoft}{045B}
\pdfglyphtounicode{tfm:wncyi10/dzh}{045F}
\pdfglyphtounicode{tfm:wncyi10/Yatz}{0462}
\pdfglyphtounicode{tfm:wncyi10/yatz}{0463}
\pdfglyphtounicode{tfm:wncyi10/Fita}{0472}
\pdfglyphtounicode{tfm:wncyi10/fita}{0473}
\pdfglyphtounicode{tfm:wncyi10/Izhitsa}{0474}
\pdfglyphtounicode{tfm:wncyi10/izhitsa}{0475}
\pdfglyphtounicode{tfm:wncyb10/Yo}{0401}
\pdfglyphtounicode{tfm:wncyb10/Dj}{0402}
\pdfglyphtounicode{tfm:wncyb10/Ye}{0404}
\pdfglyphtounicode{tfm:wncyb10/Zelo}{0405}
\pdfglyphtounicode{tfm:wncyb10/Iroman}{0406}
\pdfglyphtounicode{tfm:wncyb10/J}{0408}
\pdfglyphtounicode{tfm:wncyb10/Lj}{0409}
\pdfglyphtounicode{tfm:wncyb10/Nj}{040A}
\pdfglyphtounicode{tfm:wncyb10/Tsoft}{040B}
\pdfglyphtounicode{tfm:wncyb10/Dzh}{040F}
\pdfglyphtounicode{tfm:wncyb10/A}{0410}
\pdfglyphtounicode{tfm:wncyb10/B}{0411}
\pdfglyphtounicode{tfm:wncyb10/V}{0412}
\pdfglyphtounicode{tfm:wncyb10/G}{0413}
\pdfglyphtounicode{tfm:wncyb10/D}{0414}
\pdfglyphtounicode{tfm:wncyb10/E}{0415}
\pdfglyphtounicode{tfm:wncyb10/Zhe}{0416}
\pdfglyphtounicode{tfm:wncyb10/Z}{0417}
\pdfglyphtounicode{tfm:wncyb10/I}{0418}
\pdfglyphtounicode{tfm:wncyb10/Ishort}{0419}
\pdfglyphtounicode{tfm:wncyb10/K}{041A}
\pdfglyphtounicode{tfm:wncyb10/L}{041B}
\pdfglyphtounicode{tfm:wncyb10/M}{041C}
\pdfglyphtounicode{tfm:wncyb10/N}{041D}
\pdfglyphtounicode{tfm:wncyb10/O}{041E}
\pdfglyphtounicode{tfm:wncyb10/P}{041F}
\pdfglyphtounicode{tfm:wncyb10/R}{0420}
\pdfglyphtounicode{tfm:wncyb10/S}{0421}
\pdfglyphtounicode{tfm:wncyb10/T}{0422}
\pdfglyphtounicode{tfm:wncyb10/U}{0423}
\pdfglyphtounicode{tfm:wncyb10/F}{0424}
\pdfglyphtounicode{tfm:wncyb10/H}{0425}
\pdfglyphtounicode{tfm:wncyb10/C}{0426}
\pdfglyphtounicode{tfm:wncyb10/Q}{0427}
\pdfglyphtounicode{tfm:wncyb10/X}{0428}
\pdfglyphtounicode{tfm:wncyb10/W}{0429}
\pdfglyphtounicode{tfm:wncyb10/Hard}{042A}
\pdfglyphtounicode{tfm:wncyb10/Y}{042B}
\pdfglyphtounicode{tfm:wncyb10/Soft}{042C}
\pdfglyphtounicode{tfm:wncyb10/Ze}{042D}
\pdfglyphtounicode{tfm:wncyb10/Yu}{042E}
\pdfglyphtounicode{tfm:wncyb10/Ya}{042F}
\pdfglyphtounicode{tfm:wncyb10/a}{0430}
\pdfglyphtounicode{tfm:wncyb10/b}{0431}
\pdfglyphtounicode{tfm:wncyb10/v}{0432}
\pdfglyphtounicode{tfm:wncyb10/g}{0433}
\pdfglyphtounicode{tfm:wncyb10/d}{0434}
\pdfglyphtounicode{tfm:wncyb10/e}{0435}
\pdfglyphtounicode{tfm:wncyb10/zhe}{0436}
\pdfglyphtounicode{tfm:wncyb10/z}{0437}
\pdfglyphtounicode{tfm:wncyb10/i}{0438}
\pdfglyphtounicode{tfm:wncyb10/ishort}{0439}
\pdfglyphtounicode{tfm:wncyb10/k}{043A}
\pdfglyphtounicode{tfm:wncyb10/l}{043B}
\pdfglyphtounicode{tfm:wncyb10/m}{043C}
\pdfglyphtounicode{tfm:wncyb10/n}{043D}
\pdfglyphtounicode{tfm:wncyb10/o}{043E}
\pdfglyphtounicode{tfm:wncyb10/p}{043F}
\pdfglyphtounicode{tfm:wncyb10/r}{0440}
\pdfglyphtounicode{tfm:wncyb10/s}{0441}
\pdfglyphtounicode{tfm:wncyb10/t}{0442}
\pdfglyphtounicode{tfm:wncyb10/u}{0443}
\pdfglyphtounicode{tfm:wncyb10/f}{0444}
\pdfglyphtounicode{tfm:wncyb10/h}{0445}
\pdfglyphtounicode{tfm:wncyb10/c}{0446}
\pdfglyphtounicode{tfm:wncyb10/q}{0447}
\pdfglyphtounicode{tfm:wncyb10/x}{0448}
\pdfglyphtounicode{tfm:wncyb10/w}{0449}
\pdfglyphtounicode{tfm:wncyb10/hard}{044A}
\pdfglyphtounicode{tfm:wncyb10/y}{044B}
\pdfglyphtounicode{tfm:wncyb10/soft}{044C}
\pdfglyphtounicode{tfm:wncyb10/ze}{044D}
\pdfglyphtounicode{tfm:wncyb10/yu}{044E}
\pdfglyphtounicode{tfm:wncyb10/ya}{044F}
\pdfglyphtounicode{tfm:wncyb10/yo}{0451}
\pdfglyphtounicode{tfm:wncyb10/dj}{0452}
\pdfglyphtounicode{tfm:wncyb10/ye}{0454}
\pdfglyphtounicode{tfm:wncyb10/zelo}{0455}
\pdfglyphtounicode{tfm:wncyb10/iroman}{0456}
\pdfglyphtounicode{tfm:wncyb10/j}{0458}
\pdfglyphtounicode{tfm:wncyb10/lj}{0459}
\pdfglyphtounicode{tfm:wncyb10/nj}{045A}
\pdfglyphtounicode{tfm:wncyb10/tsoft}{045B}
\pdfglyphtounicode{tfm:wncyb10/dzh}{045F}
\pdfglyphtounicode{tfm:wncyb10/Yatz}{0462}
\pdfglyphtounicode{tfm:wncyb10/yatz}{0463}
\pdfglyphtounicode{tfm:wncyb10/Fita}{0472}
\pdfglyphtounicode{tfm:wncyb10/fita}{0473}
\pdfglyphtounicode{tfm:wncyb10/Izhitsa}{0474}
\pdfglyphtounicode{tfm:wncyb10/izhitsa}{0475}

\makeatletter\def\Gauss@OTII{OT2}\AddToHook{selectfont}{\ifx\f@encoding\Gauss@OTII\pdfnoligatures}\makeatother
\newcommand{\GaussLatin}[1]{{\fontencoding{T1}\fontfamily{lmr}\selectfont #1}}
\makeatletter\def\Gauss@sigtext{K. Gau\ss.}
\newcommand{\TextFraktur}[1]{\def\Gauss@sigarg{#1}\ifx\Gauss@sigarg\Gauss@sigtext\raisebox{-2.53362pt}{\includegraphics[width=47.95949pt,height=12.3736pt]{GaussFrakturSignature.pdf}}\spacefactor\sfcode`\.\relax\else\GenericError{}{TextFraktur: there is a PDF only for K. Gau\string\ss.}{}{}\fi}\makeatother
\usetikzlibrary{calc}
\newunicodechar{☉}{\AstroSign{2609}}
\newunicodechar{☽}{\AstroSign{263D}}
\newunicodechar{☾}{\AstroSign{263E}}
\newunicodechar{☿}{\AstroSign{263F}}
\newunicodechar{♀}{\AstroSign{2640}}
\newunicodechar{♁}{\AstroSign{2641}}
\newunicodechar{♂}{\AstroSign{2642}}
\newunicodechar{♃}{\AstroSign{2643}}
\newunicodechar{♄}{\AstroSign{2644}}
\newunicodechar{♅}{\AstroSign{2645}}
\newunicodechar{⚳}{\AstroSign{26B3}}
\newunicodechar{⚴}{\AstroSign{26B4}}
\newunicodechar{⚵}{\AstroSign{26B5}}
\newunicodechar{⚶}{\AstroSign{26B6}}
\newunicodechar{☊}{\AstroSign{260A}}
\newunicodechar{☋}{\AstroSign{260B}}
\newunicodechar{☌}{\AstroSign{260C}}
\newunicodechar{☍}{\AstroSign{260D}}
\newunicodechar{♈}{\AstroSign{2648}}
\newunicodechar{☛}{\AstroSign{261B}}
\newunicodechar{☞}{\AstroSign{261E}}
\begin{document}
\frontmatter
\pdfbookmark[-1]{About this deposit}{deposit-about}
%% Title page and "About this deposit" for Volume XII, in the form of the series; Claude Opus 5.5 (Anthropic) at effort max,
%% 16 December 2026. Facts from the editions' notices and records: the original-language edition's notice, READINGS.tsv,
%% CHECKED_PAGES.tsv, DOUBTS.tsv and ILLUSTRATIONS.tsv, the volume's own "Bemerkungen zum zwölften Bande" (its editors), the
%% translations' notices and TRANSLATED_BY.tsv; the texts left out are those that the editions mark (the environment OtherRights).
\begin{titlepage}
\centering
\vspace*{2.2cm}
{\Large Carl Friedrich Gauss\par}
\vspace{1.2em}
{\Huge Collected Works\par}
\vspace{0.4em}
{\large (Werke)\par}
\vspace{1.4em}
{\LARGE Volume XII\par}
\vspace{0.6em}
{\large G\"ottingen, 1929\par}
\vspace{2em}
{\large Miscellanea (Varia, Nos.~1--43): letters, problems, notes and supplements\\ to the printed correspondences, with their index;\\ the Atlas of Terrestrial Magnetism\par}
\vspace{2.5em}
{\large \hyperlink{part-orig}{Part I. Original text (German, French and Latin)}\par\medskip \hyperlink{part-en}{Part II. English translation}\par\medskip \hyperlink{part-de}{Part III. Modern German translation}\par}
\vfill
{\small \textbf{AI-transcribed original; AI-translated English and modern German, under the coordination of Floris Alderliefste.}\par\medskip
Original transcription with its editable drawings: Claude Opus~5.5 (Anthropic), effort high, 8~December 2026; its assembly, typesetting and checks: Claude Opus~5.5, effort max, 9~December 2026. Translations: Claude Opus~5.5 (Anthropic), effort high (in the English, four part files with passages at effort xhigh), 15~December 2026. This one-document form: Claude Opus~5.5 (Anthropic), effort max, 16~December 2026.\par\medskip
Clemens Schaefer's remark, whose rights are not ours, is left out of this deposit; the complete editions are on GitHub. The other historical texts are in the public domain. Where any rights exist in the AI-produced transcription, translations, corrections and typesetting, they are dedicated to the public domain under CC0~1.0.\par}
\end{titlepage}

\chapter*{Contents}
\markboth{Contents}{Contents}
\noindent\emph{Page numbers here count the pages of this PDF; each part keeps its own page numbers inside.}\par\medskip
\DepositEntry{0}{About this deposit}{deposit-about}
\DepositEntry{-1}{Part I. Original text}{part-orig}
\DepositEntry{0}{1. Aus dem Briefwechsel zwischen Gauss und Hansen.}{orig-div-varia_01_hansen_010_016-0}
\DepositEntry{0}{2. Aufgabe.}{orig-div-varia_02_aufgabe_017_018a-0}
\DepositEntry{0}{3. Beziehungen zwischen den Summen der Zahlen und ihrer Würfel.}{orig-div-varia_03_summen_wuerfel_018b_019-0}
\DepositEntry{0}{4. Eulersche (magische) Quadrate.}{orig-div-varia_04_euler_quadrate_020_025-0}
\DepositEntry{0}{5. Achtköniginnenproblem.}{orig-div-varia_05_achtkoeniginnen_026_035-0}
\DepositEntry{0}{6. Interpolationsmethode für halbe Intervalle des Arguments.}{orig-div-varia_06_interpolation_036_038a-0}
\DepositEntry{0}{7. Mechanische Quadratur.}{orig-div-varia_07_mechanische_quadratur_038b_039-0}
\DepositEntry{0}{8. Zu den Weidenbachschen Tafeln für den Unterschied der Logarithmen von Summe und Differenz zweier Zahlen.}{orig-div-varia_08_weidenbach_040_043-0}
\DepositEntry{0}{9. Praxis des numerischen Rechnens.}{orig-div-varia_09_numerisches_rechnen_044_055-0}
\DepositEntry{0}{10. Drei Notizen zur Variationsrechnung.}{orig-div-varia_10_variationsrechnung_056_059-0}
\DepositEntry{0}{11. Inhalt eines Vielecks von n Seiten.}{orig-div-varia_11_vieleck_060_061a-0}
\DepositEntry{0}{12. Geometrische Aufgabe.}{orig-div-varia_12_geometrische_aufgabe_061b_063-0}
\DepositEntry{0}{13. Zur Metaphysik der Mathematik.}{orig-div-varia_13_metaphysik_064_068-0}
\DepositEntry{0}{14. Über Philosophen. Schwerpunkt eines Körpers.}{orig-div-varia_14_philosophen_069_070-0}
\DepositEntry{0}{15. Mittelpunktsgleichung nach Ulughbe in Zeittertien.}{orig-div-varia_15_ulughbe_071_075-0}
\DepositEntry{0}{16. Eiu Brief an Encke.}{orig-div-varia_16_encke_076_078a-0}
\DepositEntry{0}{17. Kindersterblichkeit.}{orig-div-varia_17_kindersterblichkeit_078b_079-0}
\DepositEntry{0}{18. Schriftstücke zu den trigonometrischen Messungen im Bremischen.}{orig-div-varia_18_bremen_080_096-0}
\DepositEntry{0}{19. Zwei Briefe von Gauss an Joh. Georg Soldner.}{orig-div-varia_19_soldner_097_104-0}
\DepositEntry{0}{20. Sechs Briefe an Friedrich Wilhelm Spehr über die Braunschweigische Landesvermessung 1828—1832.}{orig-div-varia_20_spehr_105_116-0}
\DepositEntry{0}{21. Flächeninhalt des grossen Oceans und einiger Länder.}{orig-div-varia_21_ocean_117-0}
\DepositEntry{0}{22. Über ein neues Hilfsmittel für die magnetischen Beobachtungen.}{orig-div-varia_22_hilfsmittel_118_119a-0}
\DepositEntry{0}{23. Extrait d'un mémoire, contenant une nouvelle theorie des attractions d'un corps homogene de figure spheroïdique elliptique: lequel paraitra dans le 2. Volume des Nouveaux Memoires de la Societé royale de Göttingen.}{orig-div-varia_23_extrait_119b_123a-0}
\DepositEntry{0}{24. Zwei Briefe von Gauss an Joh. Friedr. Benzenberg.}{orig-div-varia_24_benzenberg_123b_126a-0}
\DepositEntry{0}{25. Briefwechsel zwischen Gauss und Karl August v. Steinheil.}{orig-div-varia_25_steinheil_126b_147a-0}
\DepositEntry{0}{26. Ein Brief von Gauss an Christopher Hansteen.}{orig-div-varia_26_hansteen_147b_153-0}
\DepositEntry{0}{27. Gauss an Carl Ludwig Harding.}{orig-div-varia_27_harding_154a-0}
\DepositEntry{0}{28. Zwei Briefe von Gauss an Johann Georg Repsold in Hamburg.}{orig-div-varia_28_repsold_154b_157-0}
\DepositEntry{0}{29. Urteil über Kellners orthoskopisches Okular.}{orig-div-varia_29_kellner_158_160a-0}
\DepositEntry{0}{30. Schreiben des Herrn Ministerialraths v. Steinheil an den Herausgeber [der Astronomischen Nachrichten].}{orig-div-varia_30_steinheil_objektiv_160b_161-0}
\DepositEntry{0}{31. Ein Brief von Gauss an Adolf und Georg Repsold in Hamburg.}{orig-div-varia_31_repsold_normalpfunde_162_164-0}
\DepositEntry{0}{32. Deutscher Entwurf der Einleitung zur Theoria motus corporum coelestium.}{orig-div-varia_32_theoria_motus_165_172a-0}
\DepositEntry{0}{33. Zusatz zu der Abhandlung „Summarische Übersicht der zur Bestimmung der Bahnen der beiden neuen Hauptplaneten angewandten Methoden“.}{orig-div-varia_33_zusatz_summarische_uebersicht_172b_174a-0}
\DepositEntry{0}{34. Über einen Brief von Gauss an J. Bertrand, betreffend eine Stelle in der Theoria Motus.}{orig-div-varia_34_bertrand_174b_176a-0}
\DepositEntry{0}{35. Ein Brief von Gauss an W. v. Struve.}{orig-div-varia_35_struve_176b_178-0}
\DepositEntry{0}{36. Prüfung eines von dem Uhrmacher Herrn I. C. Hanneke zu Bremerlehe verfertigten Chronometers.}{orig-div-varia_36_chronometer_179_181a-0}
\DepositEntry{0}{37. Über den d'Angosschen Kometen.}{orig-div-varia_37_dangos_181b_185-0}
\DepositEntry{0}{38. Astronomische Antrittsvorlesung.}{orig-div-varia_38_antrittsvorlesung_186_208-0}
\DepositEntry{0}{39. Gauss an Encke.}{orig-div-varia_39_encke_209_210a-0}
\DepositEntry{0}{40. Zwei Briefe an Jakob Friedrich Fries.}{orig-div-varia_40_fries_210b_215a-0}
\DepositEntry{0}{41. Ein Brief von Gauss an Joh. Chr. Ludwig Hellwig.}{orig-div-varia_41_hellwig_215b_226-0}
\DepositEntry{0}{42. Preisaufgaben.}{orig-div-varia_42_preisaufgaben_227_236-0}
\DepositEntry{0}{43. Nachträge zu den gedruckten Briefwechseln.}{orig-div-varia_43_I_bessel_237-0}
\DepositEntry{0}{I. Zum Briefwechsel Gauss-Bessel.}{orig-div-varia_43_I_bessel_237-1}
\DepositEntry{0}{II. Zum Briefwechsel Gauss-Wolfgang Bolyai.}{orig-div-varia_43_II_bolyai_238_242-0}
\DepositEntry{0}{III. Zum Briefwechsel Gauss-Olbers.}{orig-div-varia_43_III_olbers_243_264-0}
\DepositEntry{0}{IV. Zum Briefwechsel Gauss-Schumacher.}{orig-div-varia_43_IV_schumacher_265_317-0}
\DepositEntry{0}{V. Zum Briefwechsel Gauss-Dirichlet.}{orig-div-varia_43_V_dirichlet_318_320-0}
\DepositEntry{0}{VI. Zum Briefwechsel Gauss-A. v. Humboldt.}{orig-div-varia_43_VI_a_humboldt_321_328-0}
\DepositEntry{0}{VII. Zum Briefwechsel Gauss-W. v. Humboldt.}{orig-div-varia_43_VII_w_humboldt_329_331-0}
\DepositEntry{0}{Nachtrag zu der Nr. 29.}{orig-div-varia_43_nachtrag_kellner_332_334-0}
\DepositEntry{0}{Register zu den Varia.}{orig-div-varia_register_335_342-0}
\DepositEntry{0}{ATLAS DES ERDMAGNETISMUS NACH DEN ELEMENTEN DER THEORIE ENTWORFEN.}{orig-div-atlas_title_344-0}
\DepositEntry{0}{Vorrede.}{orig-div-atlas_vorrede_346_347-0}
\DepositEntry{0}{Erklärung der Karten und Zahlentafeln.}{orig-div-atlas_erklaerung_348_414-0}
\DepositEntry{0}{Inhalt.}{orig-div-atlas_inhalt_415_417-0}
\DepositEntry{0}{Vergleichung der Rechnung und Beobachtung.}{orig-div-atlas_vergleichung_418_419-0}
\DepositEntry{0}{Karten. Tafeln I bis XVIII.}{orig-div-atlas_tafeln_I_XVIII_421_438-0}
\DepositEntry{0}{Tafel für die berechneten Werthe von V/R, X, Y und Z.}{orig-div-atlas_zahlentafeln_439_442-0}
\DepositEntry{0}{DRUCKFEHLER UND ERGÄNZUNGEN ZU BAND XII.}{orig-div-druckfehler_ergaenzungen_444-0}
\DepositEntry{0}{BERICHTIGUNGEN ZU BAND XI, 1.}{orig-div-berichtigungen_XI1_445-0}
\DepositEntry{0}{BEMERKUNGEN ZUM ZWÖLFTEN BANDE.}{orig-div-bemerkungen_band_446-0}
\DepositEntry{0}{Inhalt.}{orig-div-inhalt_448_450-0}
\DepositEntry{0}{Zur digitalen Ausgabe}{orig-notice}
\DepositEntry{-1}{Part II. English translation}{part-en}
\DepositEntry{0}{1. From the correspondence between Gauss and Hansen.}{en-div-varia_01_hansen_010_016-0}
\DepositEntry{0}{2. Problem.}{en-div-varia_02_aufgabe_017_018a-0}
\DepositEntry{0}{3. Relations between the sums of the numbers and of their cubes.}{en-div-varia_03_summen_wuerfel_018b_019-0}
\DepositEntry{0}{4. Eulerian (Magic) Squares.}{en-div-varia_04_euler_quadrate_020_025-0}
\DepositEntry{0}{5. Eight Queens Problem.}{en-div-varia_05_achtkoeniginnen_026_035-0}
\DepositEntry{0}{6. Interpolation method for half intervals of the argument.}{en-div-varia_06_interpolation_036_038a-0}
\DepositEntry{0}{7. Mechanical quadrature.}{en-div-varia_07_mechanische_quadratur_038b_039-0}
\DepositEntry{0}{8. On Weidenbach's Tables for the Difference of the Logarithms of the Sum and the Difference of Two Numbers.}{en-div-varia_08_weidenbach_040_043-0}
\DepositEntry{0}{9. Practice of Numerical Calculation.}{en-div-varia_09_numerisches_rechnen_044_055-0}
\DepositEntry{0}{10. Three Notes on the Calculus of Variations.}{en-div-varia_10_variationsrechnung_056_059-0}
\DepositEntry{0}{11. Area of a polygon of n sides.}{en-div-varia_11_vieleck_060_061a-0}
\DepositEntry{0}{12. Geometrical Problem.}{en-div-varia_12_geometrische_aufgabe_061b_063-0}
\DepositEntry{0}{13. On the Metaphysics of Mathematics.}{en-div-varia_13_metaphysik_064_068-0}
\DepositEntry{0}{14. On Philosophers. Center of Gravity of a Body.}{en-div-varia_14_philosophen_069_070-0}
\DepositEntry{0}{15. Equation of the center according to Ulughbe in thirds of time.}{en-div-varia_15_ulughbe_071_075-0}
\DepositEntry{0}{16. A Letter to Encke.}{en-div-varia_16_encke_076_078a-0}
\DepositEntry{0}{17. Child Mortality.}{en-div-varia_17_kindersterblichkeit_078b_079-0}
\DepositEntry{0}{18. Documents concerning the trigonometric measurements in the Bremen territory.}{en-div-varia_18_bremen_080_096-0}
\DepositEntry{0}{19. Two Letters from Gauss to Joh. Georg Soldner.}{en-div-varia_19_soldner_097_104-0}
\DepositEntry{0}{20. Six Letters to Friedrich Wilhelm Spehr on the Braunschweig Land Survey 1828—1832.}{en-div-varia_20_spehr_105_116-0}
\DepositEntry{0}{21. Area of the Great Ocean and of Some Countries.}{en-div-varia_21_ocean_117-0}
\DepositEntry{0}{22. On a New Aid for Magnetic Observations.}{en-div-varia_22_hilfsmittel_118_119a-0}
\DepositEntry{0}{23. Extract of a memoir containing a new theory of the attractions of a homogeneous body of elliptic spheroidal figure: which will appear in the 2nd Volume of the New Memoirs of the Royal Society of Göttingen.}{en-div-varia_23_extrait_119b_123a-0}
\DepositEntry{0}{24. Two Letters from Gauss to Joh. Friedr. Benzenberg.}{en-div-varia_24_benzenberg_123b_126a-0}
\DepositEntry{0}{25. Correspondence between Gauss and Karl August v. Steinheil.}{en-div-varia_25_steinheil_126b_147a-0}
\DepositEntry{0}{26. A Letter from Gauss to Christopher Hansteen.}{en-div-varia_26_hansteen_147b_153-0}
\DepositEntry{0}{27. Gauss to Carl Ludwig Harding.}{en-div-varia_27_harding_154a-0}
\DepositEntry{0}{28. Two letters from Gauss to Johann Georg Repsold in Hamburg.}{en-div-varia_28_repsold_154b_157-0}
\DepositEntry{0}{29. Judgment on Kellner's orthoscopic eyepiece.}{en-div-varia_29_kellner_158_160a-0}
\DepositEntry{0}{30. Letter of Mr. Ministerial Councilor v. Steinheil to the Editor [of the Astronomische Nachrichten].}{en-div-varia_30_steinheil_objektiv_160b_161-0}
\DepositEntry{0}{31. A letter from Gauss to Adolf and Georg Repsold in Hamburg.}{en-div-varia_31_repsold_normalpfunde_162_164-0}
\DepositEntry{0}{32. German draft of the introduction to the Theoria motus corporum coelestium.}{en-div-varia_32_theoria_motus_165_172a-0}
\DepositEntry{0}{33. Addition to the paper „Summarische Übersicht der zur Bestimmung der Bahnen der beiden neuen Hauptplaneten angewandten Methoden“.}{en-div-varia_33_zusatz_summarische_uebersicht_172b_174a-0}
\DepositEntry{0}{34. On a letter from Gauss to J. Bertrand, concerning a passage in the Theoria Motus.}{en-div-varia_34_bertrand_174b_176a-0}
\DepositEntry{0}{35. A letter from Gauss to W. v. Struve.}{en-div-varia_35_struve_176b_178-0}
\DepositEntry{0}{36. Testing of a Chronometer Made by the Clockmaker Mr. I. C. Hanneke at Bremerlehe.}{en-div-varia_36_chronometer_179_181a-0}
\DepositEntry{0}{37. On the Comet of d'Angos.}{en-div-varia_37_dangos_181b_185-0}
\DepositEntry{0}{38. Astronomical Inaugural Lecture.}{en-div-varia_38_antrittsvorlesung_186_208-0}
\DepositEntry{0}{39. Gauss to Encke.}{en-div-varia_39_encke_209_210a-0}
\DepositEntry{0}{40. Two Letters to Jakob Friedrich Fries.}{en-div-varia_40_fries_210b_215a-0}
\DepositEntry{0}{41. A letter from Gauss to Joh. Chr. Ludwig Hellwig.}{en-div-varia_41_hellwig_215b_226-0}
\DepositEntry{0}{42. Prize Problems.}{en-div-varia_42_preisaufgaben_227_236-0}
\DepositEntry{0}{43. Supplements to the printed correspondences.}{en-div-varia_43_I_bessel_237-0}
\DepositEntry{0}{I. On the correspondence Gauss-Bessel.}{en-div-varia_43_I_bessel_237-1}
\DepositEntry{0}{II. On the Correspondence Gauss-Wolfgang Bolyai.}{en-div-varia_43_II_bolyai_238_242-0}
\DepositEntry{0}{III. On the Gauss-Olbers Correspondence.}{en-div-varia_43_III_olbers_243_264-0}
\DepositEntry{0}{IV. On the Gauss-Schumacher Correspondence.}{en-div-varia_43_IV_schumacher_265_317-0}
\DepositEntry{0}{V. On the Correspondence Gauss-Dirichlet.}{en-div-varia_43_V_dirichlet_318_320-0}
\DepositEntry{0}{VI. On the Correspondence Gauss-A. v. Humboldt.}{en-div-varia_43_VI_a_humboldt_321_328-0}
\DepositEntry{0}{VII. On the Correspondence Gauss-W. v. Humboldt.}{en-div-varia_43_VII_w_humboldt_329_331-0}
\DepositEntry{0}{Supplement to No. 29.}{en-div-varia_43_nachtrag_kellner_332_334-0}
\DepositEntry{0}{Index to the Varia.}{en-div-varia_register_335_342-0}
\DepositEntry{0}{ATLAS OF TERRESTRIAL MAGNETISM DESIGNED ACCORDING TO THE ELEMENTS OF THE THEORY.}{en-div-atlas_title_344-0}
\DepositEntry{0}{Preface.}{en-div-atlas_vorrede_346_347-0}
\DepositEntry{0}{Explanation of the Maps and Numerical Tables.}{en-div-atlas_erklaerung_348_414-0}
\DepositEntry{0}{Contents.}{en-div-atlas_inhalt_415_417-0}
\DepositEntry{0}{Comparison of Calculation and Observation.}{en-div-atlas_vergleichung_418_419-0}
\DepositEntry{0}{Maps. Plates I to XVIII.}{en-div-atlas_tafeln_I_XVIII_421_438-0}
\DepositEntry{0}{Table of the computed values of V/R, X, Y and Z.}{en-div-atlas_zahlentafeln_439_442-0}
\DepositEntry{0}{MISPRINTS AND ADDITIONS TO VOLUME XII.}{en-div-druckfehler_ergaenzungen_444-0}
\DepositEntry{0}{CORRECTIONS TO VOLUME XI, 1.}{en-div-berichtigungen_XI1_445-0}
\DepositEntry{0}{REMARKS ON THE TWELFTH VOLUME.}{en-div-bemerkungen_band_446-0}
\DepositEntry{0}{Contents.}{en-div-inhalt_448_450-0}
\DepositEntry{0}{About this translation}{en-translation-notice}
\DepositEntry{-1}{Part III. Modern German translation}{part-de}
\DepositEntry{0}{1. Aus dem Briefwechsel zwischen Gauss und Hansen.}{de-div-varia_01_hansen_010_016-0}
\DepositEntry{0}{2. Aufgabe.}{de-div-varia_02_aufgabe_017_018a-0}
\DepositEntry{0}{3. Beziehungen zwischen den Summen der Zahlen und ihrer Würfel.}{de-div-varia_03_summen_wuerfel_018b_019-0}
\DepositEntry{0}{4. Eulersche (magische) Quadrate.}{de-div-varia_04_euler_quadrate_020_025-0}
\DepositEntry{0}{5. Achtköniginnenproblem.}{de-div-varia_05_achtkoeniginnen_026_035-0}
\DepositEntry{0}{6. Interpolationsmethode für halbe Intervalle des Arguments.}{de-div-varia_06_interpolation_036_038a-0}
\DepositEntry{0}{7. Mechanische Quadratur.}{de-div-varia_07_mechanische_quadratur_038b_039-0}
\DepositEntry{0}{8. Zu den Weidenbachschen Tafeln für den Unterschied der Logarithmen von Summe und Differenz zweier Zahlen.}{de-div-varia_08_weidenbach_040_043-0}
\DepositEntry{0}{9. Praxis des numerischen Rechnens.}{de-div-varia_09_numerisches_rechnen_044_055-0}
\DepositEntry{0}{10. Drei Notizen zur Variationsrechnung.}{de-div-varia_10_variationsrechnung_056_059-0}
\DepositEntry{0}{11. Inhalt eines Vielecks von n Seiten.}{de-div-varia_11_vieleck_060_061a-0}
\DepositEntry{0}{12. Geometrische Aufgabe.}{de-div-varia_12_geometrische_aufgabe_061b_063-0}
\DepositEntry{0}{13. Zur Metaphysik der Mathematik.}{de-div-varia_13_metaphysik_064_068-0}
\DepositEntry{0}{14. Über Philosophen. Schwerpunkt eines Körpers.}{de-div-varia_14_philosophen_069_070-0}
\DepositEntry{0}{15. Mittelpunktsgleichung nach Ulughbe in Zeittertien.}{de-div-varia_15_ulughbe_071_075-0}
\DepositEntry{0}{16. Eiu Brief an Encke.}{de-div-varia_16_encke_076_078a-0}
\DepositEntry{0}{17. Kindersterblichkeit.}{de-div-varia_17_kindersterblichkeit_078b_079-0}
\DepositEntry{0}{18. Schriftstücke zu den trigonometrischen Messungen im Bremischen.}{de-div-varia_18_bremen_080_096-0}
\DepositEntry{0}{19. Zwei Briefe von Gauss an Joh. Georg Soldner.}{de-div-varia_19_soldner_097_104-0}
\DepositEntry{0}{20. Sechs Briefe an Friedrich Wilhelm Spehr über die Braunschweigische Landesvermessung 1828—1832.}{de-div-varia_20_spehr_105_116-0}
\DepositEntry{0}{21. Flächeninhalt des großen Ozeans und einiger Länder.}{de-div-varia_21_ocean_117-0}
\DepositEntry{0}{22. Über ein neues Hilfsmittel für die magnetischen Beobachtungen.}{de-div-varia_22_hilfsmittel_118_119a-0}
\DepositEntry{0}{23. Auszug aus einer Abhandlung, die eine neue Theorie der Anziehungen eines homogenen Körpers von elliptisch-sphäroidischer Gestalt enthält und die im 2. Band der Neuen Abhandlungen der Königlichen Gesellschaft zu Göttingen erscheinen wird.}{de-div-varia_23_extrait_119b_123a-0}
\DepositEntry{0}{24. Zwei Briefe von Gauss an Joh. Friedr. Benzenberg.}{de-div-varia_24_benzenberg_123b_126a-0}
\DepositEntry{0}{25. Briefwechsel zwischen Gauss und Karl August v. Steinheil.}{de-div-varia_25_steinheil_126b_147a-0}
\DepositEntry{0}{26. Ein Brief von Gauss an Christopher Hansteen.}{de-div-varia_26_hansteen_147b_153-0}
\DepositEntry{0}{27. Gauss an Carl Ludwig Harding.}{de-div-varia_27_harding_154a-0}
\DepositEntry{0}{28. Zwei Briefe von Gauss an Johann Georg Repsold in Hamburg.}{de-div-varia_28_repsold_154b_157-0}
\DepositEntry{0}{29. Urteil über Kellners orthoskopisches Okular.}{de-div-varia_29_kellner_158_160a-0}
\DepositEntry{0}{30. Schreiben des Herrn Ministerialrats v. Steinheil an den Herausgeber [der Astronomischen Nachrichten].}{de-div-varia_30_steinheil_objektiv_160b_161-0}
\DepositEntry{0}{31. Ein Brief von Gauss an Adolf und Georg Repsold in Hamburg.}{de-div-varia_31_repsold_normalpfunde_162_164-0}
\DepositEntry{0}{32. Deutscher Entwurf der Einleitung zur Theoria motus corporum coelestium.}{de-div-varia_32_theoria_motus_165_172a-0}
\DepositEntry{0}{33. Zusatz zu der Abhandlung „Summarische Übersicht der zur Bestimmung der Bahnen der beiden neuen Hauptplaneten angewandten Methoden“.}{de-div-varia_33_zusatz_summarische_uebersicht_172b_174a-0}
\DepositEntry{0}{34. Über einen Brief von Gauss an J. Bertrand, betreffend eine Stelle in der Theoria Motus.}{de-div-varia_34_bertrand_174b_176a-0}
\DepositEntry{0}{35. Ein Brief von Gauss an W. v. Struve.}{de-div-varia_35_struve_176b_178-0}
\DepositEntry{0}{36. Prüfung eines von dem Uhrmacher Herrn I. C. Hanneke in Bremerlehe angefertigten Chronometers.}{de-div-varia_36_chronometer_179_181a-0}
\DepositEntry{0}{37. Über den d'Angosschen Kometen.}{de-div-varia_37_dangos_181b_185-0}
\DepositEntry{0}{38. Astronomische Antrittsvorlesung.}{de-div-varia_38_antrittsvorlesung_186_208-0}
\DepositEntry{0}{39. Gauss an Encke.}{de-div-varia_39_encke_209_210a-0}
\DepositEntry{0}{40. Zwei Briefe an Jakob Friedrich Fries.}{de-div-varia_40_fries_210b_215a-0}
\DepositEntry{0}{41. Ein Brief von Gauss an Joh. Chr. Ludwig Hellwig.}{de-div-varia_41_hellwig_215b_226-0}
\DepositEntry{0}{42. Preisaufgaben.}{de-div-varia_42_preisaufgaben_227_236-0}
\DepositEntry{0}{43. Nachträge zu den gedruckten Briefwechseln.}{de-div-varia_43_I_bessel_237-0}
\DepositEntry{0}{I. Zum Briefwechsel Gauss-Bessel.}{de-div-varia_43_I_bessel_237-1}
\DepositEntry{0}{II. Zum Briefwechsel Gauss-Wolfgang Bolyai.}{de-div-varia_43_II_bolyai_238_242-0}
\DepositEntry{0}{III. Zum Briefwechsel Gauss-Olbers.}{de-div-varia_43_III_olbers_243_264-0}
\DepositEntry{0}{IV. Zum Briefwechsel Gauss-Schumacher.}{de-div-varia_43_IV_schumacher_265_317-0}
\DepositEntry{0}{V. Zum Briefwechsel Gauss-Dirichlet.}{de-div-varia_43_V_dirichlet_318_320-0}
\DepositEntry{0}{VI. Zum Briefwechsel Gauss-A. v. Humboldt.}{de-div-varia_43_VI_a_humboldt_321_328-0}
\DepositEntry{0}{VII. Zum Briefwechsel Gauss-W. v. Humboldt.}{de-div-varia_43_VII_w_humboldt_329_331-0}
\DepositEntry{0}{Nachtrag zu der Nr. 29.}{de-div-varia_43_nachtrag_kellner_332_334-0}
\DepositEntry{0}{Register zu den Varia.}{de-div-varia_register_335_342-0}
\DepositEntry{0}{ATLAS DES ERDMAGNETISMUS NACH DEN ELEMENTEN DER THEORIE ENTWORFEN.}{de-div-atlas_title_344-0}
\DepositEntry{0}{Vorrede.}{de-div-atlas_vorrede_346_347-0}
\DepositEntry{0}{Erklärung der Karten und Zahlentafeln.}{de-div-atlas_erklaerung_348_414-0}
\DepositEntry{0}{Inhalt.}{de-div-atlas_inhalt_415_417-0}
\DepositEntry{0}{Vergleich von Rechnung und Beobachtung.}{de-div-atlas_vergleichung_418_419-0}
\DepositEntry{0}{Karten. Tafeln I bis XVIII.}{de-div-atlas_tafeln_I_XVIII_421_438-0}
\DepositEntry{0}{Tafel für die berechneten Werte von V/R, X, Y und Z.}{de-div-atlas_zahlentafeln_439_442-0}
\DepositEntry{0}{DRUCKFEHLER UND ERGÄNZUNGEN ZU BAND XII.}{de-div-druckfehler_ergaenzungen_444-0}
\DepositEntry{0}{BERICHTIGUNGEN ZU BAND XI, 1.}{de-div-berichtigungen_XI1_445-0}
\DepositEntry{0}{BEMERKUNGEN ZUM ZWÖLFTEN BAND.}{de-div-bemerkungen_band_446-0}
\DepositEntry{0}{Inhalt.}{de-div-inhalt_448_450-0}
\DepositEntry{0}{Zu dieser Übersetzung}{de-translation-notice}

\chapter*{About this deposit}\hypertarget{deposit-about}{}\zlabel{deposit-about}
\markboth{About this deposit}{About this deposit}

\section*{This volume}
The twelfth volume of Gauss's collected works (\emph{Carl Friedrich Gauss Werke, Zw\"olfter Band}, Gesellschaft der Wissenschaften zu G\"ottingen, in Kommission bei Julius Springer in Berlin, 1929), headed \emph{Varia.\ Atlas des Erdmagnetismus} in its contents. Under the general title \emph{Varia} it holds 43 smaller pieces from Gauss's papers and correspondence: among them the correspondence with Hansen, Euler's (magic) squares and the eight queens problem, the practice of numerical calculation, notes on the calculus of variations and on the metaphysics of mathematics, the documents on the trigonometric measurements in the Bremen territory, the letters to Spehr on the Brunswick survey, the correspondence with Steinheil, the French extract of a memoir on the attraction of a homogeneous elliptic spheroid, the German draft of the introduction to the \emph{Theoria motus}, the astronomical inaugural lecture, the prize questions Gauss set for the Philosophical Faculty and the Society of Sciences at G\"ottingen, and supplements to the printed correspondences with Bessel, Wolfgang Bolyai, Olbers, Schumacher, Dirichlet and Alexander and Wilhelm von Humboldt; an index to the Varia follows. Then comes the \emph{Atlas des Erdmagnetismus} of Gauss and Weber (1840), with its preface, the explanation of the maps and number tables, its contents, the comparison of calculation and observation, the eighteen maps and the number tables; the volume ends with its misprints and additions, corrections to Volume~XI, Part~1, the editors' remarks on the volume and its contents. The editors' remarks stand with each piece. This deposit gives the volume three times, in this order:
\begin{itemize}
\item Part I, the original text, German with French and Latin pieces, transcribed from the scan;
\item Part II, an English translation;
\item Part III, a modern German translation.
\end{itemize}
Each part keeps its own title pages and page numbers. The contents page links to each part, to the divisions of the volume in it (the numbered pieces of the Varia, the index, the parts of the atlas and the closing pieces), under that part's own headings, and to its edition notice; the PDF opens with its bookmarks, which lead to the same places. The editions set no bookmarks inside the volume; these were added for this deposit at the heading of each division. The volume's own contents stand at the end of each part. Marks of the form \emph{native-NNN} in the source files record where a page of the scan begins.

\section*{Source}
The text follows the copy of the 1929 volume at the G\"ottinger Digitalisierungszentrum, PPN236060120 (\url{https://gdz.sub.uni-goettingen.de/id/PPN236060120}), scan leaves 2, 6, 10--94, 96--342, 344, 346--419, 421--442, 444--446 and 448--450; the other leaves are blank. The scan holds only the left half of each folded map of the atlas.

\section*{Who made it}
The transcription, the translations, the corrections and the typesetting are AI-produced:
\begin{itemize}
\item the original-language transcription, with its editable drawings: Claude Opus~5.5 (Anthropic) at effort high over the Anthropic Message Batches API, one request per scan leaf, on 8~December 2026; assembled, typeset and checked against the scan on single leaves on 9~December 2026 by Claude Opus~5.5 at effort max, as the edition's notice gives it;
\item the English translation: Claude Opus~5.5 (Anthropic), all 63 part files, over the Anthropic Message Batches API on 15~December 2026, 59 at effort high and 4 with passages at effort high and xhigh;
\item the modern German translation: Claude Opus~5.5 (Anthropic) at effort high, all 63 part files, over the Anthropic Message Batches API on 15~December 2026;
\item this one-document form for Hexagon, which accepts pdfLaTeX sources only: Claude Opus~5.5 (Anthropic) at effort max, 16~December 2026. The three editions were typeset as separate books with XeLaTeX; here they are set with pdfLaTeX in Latin Modern, on the editions' own page size, with the editions' words unchanged. The astronomical signs, which the editions take from a system font, are set from the wasy fonts of the TeX distribution, and the signs of Ceres, Pallas and Juno from one-glyph PDFs of the series that carry them as text; the Thaler sign (\,{\GaussResponse}\,) is made of the letter R with a stroke, as no font of the TeX distribution has it; each copies as its Unicode character. The Cyrillic heading of No.~43~III is set in the Washington Cyrillic fonts of the AMS. The Fraktur signature of No.~9 is a small PDF that carries it as text, made once with the Fraktur of the \emph{yfonts} package at the size of the line, and it copies as ``K. Gau\ss.''.
\end{itemize}
\nolinkurl{TRANSLATED_BY.tsv} in each translated edition names the model and its setting for every part file.

\section*{How the editions were made}
\emph{Transcription.} The original-language edition is editable LaTeX throughout: prose, formulas, tables, historical notes and the drawings, among them the map of the trigonometric measurements of 1824, which are TikZ code. The engraved portrait of the title page and the eighteen maps of the atlas are images from the scan; the degrees and the values on the curves of the maps are part of the images, and the title, subtitle and signature of each map are set as text. Original spellings, punctuation and mathematical irregularities are kept, and the readings that stay doubtful are marked in the source.

\emph{Translations.} They follow the original-language edition of 9~December 2026 line for line: every line of every part file has its line, and every formula, table, figure and page mark stands as it stands there. Gauss's original-language text remains the mathematical source. The German translation renders the historical German in modern German and translates the French and Latin, with the historical originals in Part~I.

\section*{Check state}
As the original-language edition's notice records, 325 scan leaves were read twice, and where the two readings differed in content the scan decided, or the print where neither reading matched it (\nolinkurl{READINGS.tsv}); 33 leaves were read line by line against the scan (\nolinkurl{CHECKED_PAGES.tsv}), and the differences from the print found on 21 of them were corrected. The readings that stay uncertain, 493 places, are marked in the source, with the more likely reading printed, and listed with the other readings the scan allows in \nolinkurl{DOUBTS.tsv}. This deposit follows the edition as it stood on 9~December 2026. The translations were checked by script: every translated line keeps the LaTeX commands, dollar signs, braces, footnote marks and numbers of its source line (a word, a number or a formula may move to the neighbouring line of the same sentence), no line with words in the source is empty, and no text is replaced by a bracketed note. No second model has read the translations against the source for meaning. The translations are drafts, as their notices say, because the transcription they follow has not yet been read a second time against the scans. Corrections are welcome.

\section*{Human work used}
The volume's editors and the authors of its remarks keep their attributions: M.~Brendel and L.~Schlesinger, who edited the volume and the Varia, Schlesinger also the atlas; Ph.~Maennchen for the remarks on No.~2, W.~Ahrens for those on Nos.~4 and~5, and Clemens Schaefer for the remark on the letters about the dispute between Lamont and Wilhelm Weber. So do Wilhelm Weber and C.~W.~B. Goldschmidt for the atlas, and the correspondents whose letters the volume prints, among them Hansen, Olbers, Schumacher, Bessel, Wolfgang Bolyai, Steinheil, Dirichlet, Encke, Spehr and Alexander and Wilhelm von Humboldt. Our translations are not attributed to them.

\section*{Rights}
The texts of Gauss and of the historical editors and authors who died in 1955 or earlier and whose texts were first published in 1930 or earlier are in the public domain in the European Union and the United States. The AI-produced transcription, translations, corrections and typesetting are dedicated to the public domain under CC0~1.0 (\url{https://creativecommons.org/publicdomain/zero/1.0/}).

Clemens Schaefer's remark on Nos.~[22] to [32] of the supplements to the correspondence between Gauss and Schumacher (Varia No.~43~IV, pages 291 and 292 of the 1929 volume), on the dispute between Lamont and Wilhelm Weber, is a text of a later scholar whose rights belong to him or his heirs. This deposit leaves it out, in the original and in both translations, and prints one line in the place of each of its two passages (it runs over a page break). The complete editions, with this remark, are in the repository named below.

\section*{The XeLaTeX editions}
The three editions as separate books with their PDFs, together with the other volumes, are at \url{https://github.com/KokunoYumeto/gauss-collected-works}.

\clearpage
\markboth{}{}
\pagenumbering{arabic}
\renewcommand{\EdPrefix}{orig-}
\pdfbookmark[-1]{Part I. Original text}{orig-edition}
\hypertarget{part-orig}{}\zlabel{part-orig}
\begingroup
% Part I. Original text, from the edition original-language/volume-XII/edition-20261209/source.tex in the repository gauss-collected-works; only the font set-up, anchors and image paths changed
%% the edition's own definitions, from its preamble, set inside its part
% the edition's language
\selectlanguage{german}
\setlength{\parindent}{1.2em}
\setlength{\parskip}{0pt plus .3pt}
\setlength{\emergencystretch}{1.4em}
\widowpenalty=10000\clubpenalty=10000\displaywidowpenalty=10000
\pagestyle{fancy}\fancyhf{}\fancyfoot[C]{\thepage}
\GaussNewcommand{\headrulewidth}{0pt}\raggedbottom
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{\EdPrefix native-#1}{}\label{\EdPrefix native-#1}}
\GaussNewcommand{\NoSourceHead}{\fancyhead{}\fancyfoot[L]{}\fancyfoot[R]{}}
\GaussNewcommand{\HistoricalHead}[3]{\NoSourceHead\fancyhead[#2]{\small #1}\fancyhead[C]{\fontsize{7.5}{9}\selectfont #3}}
\GaussNewcommand{\HistoricalFoot}[2]{\fancyfoot[L]{\small #1}\fancyfoot[R]{\small #2}}

\providecommand{\SourceUncertain}[2]{#1}
\providecommand{\AstroFont}{}
\providecommand{\GreekFont}{}
\providecommand{\CyrFont}{}
\providecommand{\SignSerif}{}
\GaussNewcommand{\AstroSign}[1]{\ensuremath{\mathord{\text{\GaussSignCode{#1}}}}}
\providecommand{\Sun}{\AstroSign{2609}}\providecommand{\SunSign}{\AstroSign{2609}}\providecommand{\SignSun}{\AstroSign{2609}}
\providecommand{\Sunsign}{\AstroSign{2609}}\providecommand{\AstroSun}{\AstroSign{2609}}
\providecommand{\MoonSign}{\AstroSign{263E}}\providecommand{\Moon}{\AstroSign{263E}}\providecommand{\SignMoon}{\AstroSign{263E}}
\providecommand{\AstroMoon}{\AstroSign{263E}}
\providecommand{\SignEarth}{\AstroSign{2641}}\providecommand{\AstroEarth}{\AstroSign{2641}}
\providecommand{\Mercury}{\AstroSign{263F}}\providecommand{\PlanetMercury}{\AstroSign{263F}}
\providecommand{\Venus}{\AstroSign{2640}}\providecommand{\PlanetVenus}{\AstroSign{2640}}
\providecommand{\Mars}{\AstroSign{2642}}\providecommand{\PlanetMars}{\AstroSign{2642}}\providecommand{\mars}{\AstroSign{2642}}
\providecommand{\Jupiter}{\AstroSign{2643}}\providecommand{\PlanetJupiter}{\AstroSign{2643}}\providecommand{\jupiter}{\AstroSign{2643}}
\providecommand{\Saturn}{\AstroSign{2644}}\providecommand{\PlanetSaturn}{\AstroSign{2644}}\providecommand{\Saturnsign}{\AstroSign{2644}}
\providecommand{\Uranus}{\AstroSign{2645}}
\providecommand{\Ceres}{\AstroSign{26B3}}\providecommand{\Pallas}{\AstroSign{26B4}}\providecommand{\PallasSign}{\AstroSign{26B4}}
\providecommand{\PlanetPallas}{\AstroSign{26B4}}\providecommand{\Juno}{\AstroSign{26B5}}\providecommand{\Vesta}{\AstroSign{26B6}}
\providecommand{\AscNode}{\AstroSign{260A}}\providecommand{\AscendingNode}{\AstroSign{260A}}\providecommand{\Node}{\AstroSign{260A}}
\providecommand{\Knoten}{\AstroSign{260A}}\providecommand{\DescNode}{\AstroSign{260B}}
\providecommand{\Conjunction}{\AstroSign{260C}}\providecommand{\Opposition}{\AstroSign{260D}}
\providecommand{\VernalEquinox}{\AstroSign{2648}}
\providecommand{\PointingHand}{\AstroSign{261B}}
\providecommand{\Thaler}{{\GaussResponse}}
\providecommand{\Reichsthaler}{\raisebox{.3ex}{\scriptsize.}\kern-.05em\textit{\textflorin{}}}
\providecommand{\ThalerSign}{\raisebox{.3ex}{\scriptsize.}\kern-.05em\textit{\textflorin{}}}
\providecommand{\UprightNeq}{\mathrel{\ooalign{$=$\cr\hidewidth$\vert$\hidewidth\cr}}}
\providecommand{\varbeta}{\text{\GaussGlyph{03D0}{GaussBetaSymbol.pdf}}}
\providecommand{\GreekText}[1]{{\GreekFont #1}}
\providecommand{\CyrText}[1]{{\CyrFont #1}}
\providecommand{\cyrillicfont}{\CyrFont}
\providecommand{\TextFraktur}[1]{\textfrak{#1}}
\providecommand{\SourcePlate}[2]{\begin{center}\includegraphics[width=\linewidth]{#1}\end{center}}

\providecommand{\OtherRightsOmittedText}[1]{[\textit{A passage by #1 is left out of this deposit: its rights belong to its author or
  heirs. It is in our edition on GitHub.}]}
\ifcsname OtherRights\endcsname\expandafter\RenewEnviron\else\expandafter\NewEnviron\fi{OtherRights}[1]{%
  \ifOmitOtherRights\par\noindent\OtherRightsOmittedText{#1}\par
  \else\par\BODY\par\fi}
\GaussNewcommand{\SourceScope}{2, 6, 10--94, 96--342, 344, 346--419, 421--442, 444--446, 448--450}
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{\EdPrefix native-#1}{}}
\OmitOtherRightstrue

%% the text

%% ---- begin parts/opening_titles_002_006.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{2}\NoSourceHead

\noindent\fbox{\begin{minipage}[t][0.9\textheight][t]{\dimexpr\linewidth-2\fboxsep-2\fboxrule\relax}
\centering
\vspace*{0.18\textheight}
{\fontsize{30}{36}\selectfont\bfseries CARL FRIEDRICH GAUSS\par}
\vspace{2.5em}
{\fontsize{34}{40}\selectfont\bfseries\textls[300]{WERKE}\par}
\vspace{4em}
{\Large\bfseries ZWÖLFTER BAND\par}
\vspace{3em}
{\scriptsize\bfseries HERAUSGEGEBEN\par}
\vspace{1.5em}
{\tiny\bfseries VON DER\par}
\vspace{2em}
{\Large\bfseries GESELLSCHAFT DER WISSENSCHAFTEN\par}
\vspace{1.8em}
{\tiny\bfseries ZU\par}
\vspace{2em}
{\Large\bfseries\textls[400]{GÖTTINGEN}\par}
\vfill
{\large\bfseries IN KOMMISSION BEI JULIUS SPRINGER IN BERLIN\par}
\vspace{1.5em}
{\large\bfseries 1929\par}
\vspace*{0.1\textheight}
\end{minipage}}
\clearpage\SourceLeaf{6}\NoSourceHead
\begin{center}
{\fontsize{30}{36}\selectfont CARL\ \ FRIEDRICH\ \ GAUSS}\par
\vspace{2.2\baselineskip}
{\fontsize{44}{52}\selectfont\bfseries WERKE}\par
\vspace{3\baselineskip}
{\large\textls[150]{ZWÖLFTER BAND.}}\par
\vspace{3\baselineskip}
\includegraphics[width=.36\textwidth]{orig_XII_s0006_portrait.png}\par
\vspace{3\baselineskip}
{\small\bfseries HERAUSGEGEBEN}\par
\vspace{.8\baselineskip}
{\footnotesize\bfseries VON\ \ DER}\par
\vspace{.8\baselineskip}
{\Large GESELLSCHAFT\ \ DER\ \ WISSENSCHAFTEN}\par
\vspace{.8\baselineskip}
{\footnotesize\bfseries ZU}\par
\vspace{.8\baselineskip}
{\LARGE\textls[400]{GÖTTINGEN.}}\par
\vspace{.8\baselineskip}
{\large IN\ \ KOMMISSION\ \ BEI\ \ JULIUS\ \ SPRINGER\ \ IN\ \ BERLIN.}\par
\vspace{.8\baselineskip}
{\large\bfseries 1929.}\par
\end{center}
\clearpage\endgroup

%% ---- begin parts/varia_01_hansen_010_016.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{10}\NoSourceHead\HistoricalFoot{}{1\textsuperscript{*}}
\pdfbookmark[0]{1. Aus dem Briefwechsel zwischen Gauss und Hansen.}{orig-div-varia_01_hansen_010_016-0}\hypertarget{orig-div-varia_01_hansen_010_016-0}{}\zlabel{orig-div-varia_01_hansen_010_016-0}\begin{center}\textbf{1. Aus dem Briefwechsel zwischen Gauss und Hansen.}\end{center}

\bigskip
\begin{center}\textsc{Hansen} an \textsc{Gauss}.\end{center}

\medskip
\begin{flushright}Seeberg, 27. November 1825.\end{flushright}
\begin{center}Ew. Hochwohlgeboren\end{center}
\noindent wollen gütigst entschuldigen, dass ich so frei bin, Sie mit diesen Zeilen zu beschweren.

Vor 14 Tagen bekam ich von Hrn. Prof. \textsc{Schumacher} das 3te Heft der Astronomischen Abhandlungen, worin Ihre letzte Preisabhandlung[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textit{Allgemeine Auflösung der Aufgabe, die Theile einer gegebnen Fläche auf einer andern gegebnen so abzubilden, dass die Abbildung dem abgebildeten in den kleinsten Theilen ähnlich wird,} Altona 1825. Werke IV, S. 189---216.]}\endgroup] abgedruckt ist. Ich hatte wohl früher das Manuscript in Händen gehabt, aber mir fehlte es an gehöriger Zeit, um es mit Aufmerksamkeit durchzugehen; daher liess ich dies jetzt mein angelegentlichstes Werk sein\ \ Mit der Ihnen so eigenen Gründlichkeit und Klarheit, sehe ich, haben Sie auch diese Materie bearbeitet, und dadurch ein um so mehr erwünschtes Licht in diesem Zweige der Mathematik verbreitet, da bisher das darüber Bekannte in einem bunten Chaos durcheinander lag. Grösstentheils haben die Autoren der bisherigen Projectionsarten willkürlich eine Bedingung, zu mehr oder minderm Nachtheile der übrigen, zu erfüllen gesucht, ohne dabei zu zeigen, in wie ferne diese mit der Aufgabe in wesentlicher Verbindung stände. Ein wesentliches Erforderniss für die Darstellung irgend einer Fläche auf einer anderen, scheint mir zu sein: dass die Ähnlichkeit in den kleinsten Theilen existirt; ohne dieses würde man immer weniger auf die Ähnlichkeit irgend eines endlichen Theils rechnen können, und ich wäre geneigt nur eine solche Darstellung
\clearpage\SourceLeaf{11}\HistoricalHead{4}{L}{VARIA.}
\noindent einer Fläche Projection zu nennen. Aber, abgesehen davon\SourceUncertain{,}{.} dass die mehresten der bisherigen Kartenprojectionen aufhörten, Projectionen zu sein\SourceUncertain{,}{.} finde ich ein stärker scheinendes Object in mancher perspectivischen Darstellung\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{*)}\footnotetext{Z. B. der orthographischen (Projection).}\endgroup, wo die Ähnlichkeit in den kleinsten Theilen nicht existirt. Gewiss ist jedoch, dass irgend ein Bedingniss da sein muss, um die Übertragung irgend einer Fläche, nach gewissen Regeln, auf eine andere, eine Darstellung der ersteren nennen zu können. Nemlich man würde ohne solches Bedingniss immer (in Zeichen Ihrer Abhandlg.)
\[
\begin{aligned}
T&=f\,(t,u)\\
U&=f'(t,u),
\end{aligned}
\]
\noindent wo die durch \(f\) und \(f'\) angedeuteten Functionen ganz willkürlich wären, eine Darstellung oder Niederlegung oder Projection der durch \(t\) und \(u\) bestimmten Fläche nennen müssen. Es wäre mir sehr angenehm, wenn Sie die Güte haben wollten, mir gelegentlich einige Aufklärung darüber zu geben, falls es mit wenig Mühe geschehen könnte.

Der Artikel 11. Ihrer schätzbaren Abhandlung giebt Anlass, wie ich sehe, zu interessanten Resultaten über die stereographische Projection, auch habe ich andere daraus abgeleitet, aus welchen die verschiedentlich angeordneten stereographischen specielle Fälle sind. Die von Ihnen pag. 16[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Werke IV, S. 203, 204.]}\endgroup] gegebene Projection habe ich Hrn. Legationsrath \textsc{Stieler} mitgetheilt, welcher sie bei seinen Charten anwenden wird. Gewiss, jeder sieht, wie ich, sehnlich der Erscheinung von speciellen Anwendungen jener Aufgabe auf die höhere Geodäsie entgegen, wovon sie gewiss sehr fruchtbar ist. Sind nicht, unter andern, in Art. 13 die Grundzüge einer sphäroidischen Trigonometrie enthalten?

Vor einigen Tagen bekam ich von Hrn. v. \textsc{Lindenau}, \textit{Supplement to the fourth}, \textit{fifth}, \textit{and sixth editions of the Encyclopaedia Britannica}, Vol. third.[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{Edinburgh, 1824.]}\endgroup] In dem Artikel »Differential calculus«[\begingroup\GaussNewcommand{\thefootnote}{†)}\footnotemark\GaussNewcommand{\thefootnote}{[†)}\footnotetext{a. a. O. S. 568—572.]}\endgroup] finde ich manches Sonderbare, unter andern viele Bezeichnungen, die ich früher nirgends gesehen habe, ferner behauptet der Verf., dass die Differentialrechnung noch sehr unvollkommen
\clearpage\SourceLeaf{12}\HistoricalHead{5}{R}{HANSEN AN GAUSS.}
\noindent wäre, dass man nicht jede Function differentiiren könne. Letztere Behauptung scheint er besonders auf folgendes zu stützen. Er sagt [S. 569]

Es sei]
\[
\begin{aligned}
x^1a&=x+a\\
x^2a&=x\times a\\
&=x+\{x+\{\cdots&&\qquad\qquad\text{to }(a)\text{ terms}\\
x^3a&=x^a\\
&=x\times\{x\times\{\cdots&&\qquad\qquad\text{to }(a)\text{ terms}\\
x^4a&=x^{x^{x^{\cdot^{\cdot^{\cdot}}}}}&&\qquad\qquad\text{to }(a)\text{ terms}
\end{aligned}
\]

Then generally
\[
x^{n+1}a=x^n\{x^n\{\cdots\qquad\qquad\text{to }(a)\text{ terms}
\]
\noindent Alsdann sagt er auf dem folgenden Blatte [S. 571] unter anderm: »Let the most expert analyst . . . endeavour to develope \((x+h)^na\) in analogy to Sir \textsc{Isaac Newton}'s expansion of \((x+h)^3a\); or let him search for the differential of
\[
a^4x=a^{a^{a^{\cdot^{\cdot^{\cdot}}}}}\qquad\qquad\text{to }(x)\text{ terms,}
\]
\noindent and he will be forced to admit the great imperfections of the instrument.«

Ich wäre sehr geneigt, dies Unsinn zu nennen, denn der obige allgemeine Ausdruck für \(x^{n+1}a\) passt nicht für die beigesetzten speciellen. Es ist nicht beigefügt, wie viele »terms« \(x^n\) enthalten soll, aber per analogiam kann es doch nur entweder 1 oder 0 terms enthalten, letzteres würde die Function auf Null reduciren, also muss es wohl 1 »term« enthalten. Hieraus folgt:
\[
x^{\underline{n}}=x^{\underline{n-1}}=x^{n-2}=\text{etc. bis }=x\ \text{ oder }\ =x+1
\]
\noindent je nachdem man bei \(x^{\underline{2}}\) oder \(x^{\underline{1}}\) aufhört. Also
\[
x^{\underline{n+1}}a=x^a\ \text{ oder }\ =(x+1)^a
\]
\noindent und eben so \(x^{\underline{n}}a\), ferner \((x+h)^na=(x+h)^a\) oder \(=(x+h\) . . . . . . . .[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{An dieser Stelle ist der Brief beschädigt.]}\endgroup] mit dessen Entwickelung man fertig werden kann.
\clearpage\SourceLeaf{13}\HistoricalHead{6}{L}{VARIA.}
Ausser einigen Cometenbeobachtungen habe ich bis jetzt nichts Wesentl[iches\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{An dieser Stelle ist der Brief beschädigt.]}\endgroup] beobachten können, da der Meridiankreis noch nicht angelangt ist. Ich würde mir die Freiheit nehmen, Ihnen diese Beobachtungen zu übersenden, aber ich hoffe, sie werden bald in den Astr. Nachr. erscheinen.

\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
Entschuldigen Sie gütigst diesen langen Brief.

Indem ich um Ihr ferneres Wohlwollen bitte, verharre ich mit der grössten Hochachtung
\begin{flushright}Ihr ergebenster\\ C. A. \textsc{Hansen}.\end{flushright}
\indent Sternwarte Seeberg 1825 Nov. 27.

\bigskip
\begin{center}\textsc{Gauss} an \textsc{Hansen}.\end{center}
\begin{flushright}Göttingen, 11. Dezember 1825.\end{flushright}
\begin{center}Hochgeschätzter Herr Director!\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
Ihr gütiger Brief hat mir um so mehr Vergnügen gemacht, je seltener jetzt in Deutschland warmes Interesse an Mathematik ist. So erfreulich die gegenwärtige hohe Blüthe der Astronomischen Wissenschaften ist, so scheint doch die praktische Tendenz fast zu ausschliesslich vorherrschend\SourceUncertain{,}{.} und die meisten sehen die abstracte Mathematik höchstens als Magd der Astronomie an, die nur deswegen zu toleriren ist.

Sie haben ganz Recht, dass bei allen Kartenprojectionen die Ähnlichkeit der kleinsten Theile die \textls[120]{wesentlichste} Bedingung ist, die man nur bei ganz speciellen Fällen und Bedürfnissen hintansetzen darf. Es wäre wohl zweckmässig, den Darstellungen, die jener Bedingung genüge leisten, einen eignen Namen zu geben. Inzwischen, Allgemein betrachtet, ist sie doch nur Eine Unterabtheilung des General-Begriffs von Darstellung einer Fläche auf der andern, die in der That \textls[120]{gar nichts weiter} enthält, als dass jedem Punkt der einen nach irgend einem stetigen \textls[120]{Gesetz} ein Punkt der andern correspondiren soll. Es mag erst etwas Abstraction kosten, sich zu diesem
\clearpage\SourceLeaf{14}\HistoricalHead{7}{R}{GAUSS AN HANSEN.}
\noindent allgemeinen Begriff zu erheben: dann fühlt man sich aber auch wirklich auf einem höhern Standpunkt, wo alles in vergrösserter Klarheit erscheint. Es soll also \(T\) eine beliebige Function von \(t\) und \(u\), und \(U\) eine andere, gleichfalls beliebige Function von \(t\) und \(u\) bedeuten, wo \(t\), \(u\) die bestimmenden veränderlichen Grössen auf der Einen Fläche, \(T\), \(U\) die auf der andern sind; auf welche Art \(t\), \(u\) jedes Paar \SourceUncertain{seiner}{seine'} Punkte bestimmt, ist gleichfalls Willkürlich. Die einzige Bedingung ist, dass reellen Werthen von \(t\), \(u\) reelle von \(T\), \(U\) entsprechen\SourceUncertain{,}{.} obwohl dies auch nicht einmahl im Ganzen Umfang der Fall zu sein braucht, wo dann aber freilich nur ein \textls[120]{Theil} der einen Fläche einer Darstellung auf der andern fähig ist. Dass der Fall eintreten kann, wo die eine Fläche oder ein Theil derselben wiederholte Darstellungen auf der andern erhält, ist von selbst einleuchtend, und viele gangbare Projectionen, wie z. B. die von \textsc{Mercator} geben davon Beispiele.

Man kann leicht zeigen, dass wie Allgemein dieser Begriff sei, doch allemahl jeder unendlich kleine Theil (mit Ausnahme der Stellen an singulären Punkten der Linien) wahrhaft perspectivisch dargestellt wird, entweder \textls[120]{mit} völliger Ähnlichkeit, so wie perspectivische Darstellung auf paralleler Tafel, oder mit halber Ähnlichkeit, indem in einem Sinn eine Verkürzung Statt hat.

Was die von Ihnen angezogene Stelle der \textit{Encyclopaedia Britannica} betrifft, so habe ich zwar solche nicht selbst nachsehen können, aber es scheint mir doch nach dem was Sie anführen, dass Sie dem Verfasser (vielleicht \textsc{Babbage}?[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{A. a. O. S. 569 wird der \textit{Essay towards the Calculus of Functions}, Phil. Transact. 1815, 1816, von \textsc{Charles Babbage} erwähnt.]}\endgroup]) Unrecht thun. Er hat die Idee der Abhängigkeit von zwei Grössen, die in \(x+a\), \(xa\), \(x^a\) ist, generalisiren wollen, aber nicht bemerkt, dass beim Fortschreiten zu einer neuen Ordnung eigentlich eine Willkürlichkeit Statt findet, da man \(x^{x^x}\) auf eine doppelte Art, nemlich
\[
(x^x)^x\quad\text{oder}\quad x^{(x^x)}
\]
\noindent lesen könnte; vermuthlich haben Sie es auf die erste Art gethan, der Verf[asser] aber ohne Zweifel, nach der Art schon, wie er die Parenthesen schreibt, auf die zweite. Seine allgemeine Formel ist aber etwas verworren, gewissermaassen unrichtig ausgedrückt, sie sollte heissen
\clearpage\SourceLeaf{15}\HistoricalHead{8}{L}{VARIA.}
\[
x^{\underline{n+1}}a=x^{\underline{n}}(x^{\underline{n}}(x^{\underline{n}}\ldots \SourceUncertain{x^{n}}{x^{\underline{n}}}(a-1))\ldots),
\]
\noindent so dass \(x^{n}\)\ \ \(a\)-mahl geschrieben gedacht wird.

Klarer wäre der Ausdruck:
\[
f(x,\ n,\ a)=f(x,\ n-1,\ f(x,\ n,\ a-1)),
\]
\noindent so dass also aus der Natur der Function für die Grösse (Ordnungszahl) \(n-1\) die Natur für die folgende \(n\) abgeleitet werden soll. Offenbar hat dies aber nur einen \textls[120]{Sinn}, wenn \(n\) eine ganze Zahl ist, und kann nur dann eine Bestimmung der Function für \textls[120]{ganze} Werthe von \(a\) geben, wenn ein Anfangswerth vorgeschrieben ist. Aber hier ist nicht einmahl ein allgemeines Princip: der Verfasser scheint \textls[120]{tacite} vorauszusetzen, dass \(f(x,\ n,\ 1)=x\) werden soll (bei seinem \(n=4\)), allein dies trifft nur bei \(n=2\) und \(n=3\) zu, aber nicht bei \(n=1\). Aufrichtig gesagt, glaube ich nicht, dass dies[e] Nebel-Speculation zu etwas führt; sonst wäre es wol nicht schwer, seine erste Aufgabe \((x+h)^{\SourceUncertain{n}{\underline{n}}}a\) in der Form, deren sie fähig ist, aufzulösen, während die andere, wo in \(a^{\underline{4}}x\) die Werthe für nicht ganze \(x\) eigentlich durch die Bedingung nicht bestimmt werden, keiner bestimmten Auflösung empfänglich ist.

Ich habe mich in diesem Herbst sehr viel mit der allgemeinen Betrachtung der krummen Flächen beschäftigt, welches in ein unabsehbares Feld führt. Es hängt aber als höheres Princip genau mit meiner Theorie der höhern Geodäsie zusammen, und so wird es damit so ganz geschwind nicht gehen, zumahl da meine Arbeiten durch andere unangenehme Geschäfte sehr gestört werden, die dann wieder desto abspannender und ermüdender wirken, je mehr das Heterogene Abspringen die Wiederanknüpfung der Ideenfäden erschwert. Jene Untersuchungen greifen tief in vieles andere, ich möchte sogar sagen, in die Metaphysik der Raumlehre ein, und nur mit Mühe kann ich mich von solchen daraus entspringenden Folgen, wie z. B. die wahre Metaphysik der negativen und imaginären Grössen ist, losreissen. Der wahre Sinn des \(\sqrt{-1}\) steht mir dabei mit grosser Lebendigkeit vor der Seele, aber es wird sehr schwer sein, ihn in Worte zu fassen, die immer nur ein vages, in der Luft schwebendes Bild geben können.

Ich schliesse mit der Versicherung, dass jede Mittheilung über Ihre astronomischen Arbeiten mir immer willkommen sein wird; die Astron[omischen] Nachrichten kommen nicht in regelmässigen Zeiten, und ich erfahre daher
\clearpage\SourceLeaf{16}\HistoricalHead{9}{R}{GAUSS AN HANSEN.}\HistoricalFoot{XII.}{2}
\noindent sonst manches erst viel später. Den Cometen d. i. den letzten, habe ich am 4. 6. Oct. im Meridian beobachtet.\ .\ .\ .\ .\ .\ .

\begin{flushright}Hochachtungsvoll\hspace*{9em}\\
und\hspace*{7.5em}\\
ergebenst\hspace*{3em}\end{flushright}
\noindent\hspace*{3em}Göttingen, den 11. December 1825.\hfill C. F. \textsc{Gauss}.\par

\bigskip
\begingroup\small
\begin{center}BEMERKUNGEN.\end{center}
Von C. A. \textsc{Hansen} sind im ganzen sechsundzwanzig Briefe an \textsc{Gauss} im Gaussarchiv \SourceUncertain{(}{( or no parenthesis}Kapsel 98) vorhanden, der vorstehend abgedruckte Brief von \textsc{Gauss} an \textsc{Hansen} befindet sich ebenfalls im Gaussarchiv \SourceUncertain{(}{( or no parenthesis}Kapsel 118\SourceUncertain{)}{) or no parenthesis}.

Die von \textsc{Hansen} berührte Stelle der \textit{Encyclop. Britannica}, über die \textsc{Gauss} in seinem Antwortschreiben auch einige Bemerkungen macht, bezieht sich auf die sogenannten \SourceUncertain{höheren}{höheren / hoheren} Rechenstufen, denen man auch sonst in der Literatur mehrfach begegnet. Wir begnügen uns mit der Angabe der folgenden einschlägigen Abhandlungen

\noindent\hangindent=4em\hangafter=1 L. \textsc{Euler}, \textit{De formulis exponentialibus replicatis}, Acta Acad. Sc. Petrop. 1777: I (1778), S. 38---60. Nr. 489 des Eneströmschen Verzeichnisses.\par

\noindent\hangindent=4em\hangafter=1 G. \textsc{Eisenstein}, \textit{Entwicklung von} \(\alpha^{\SourceUncertain{\alpha}{\alpha / a}^{\alpha^{\cdot^{\cdot^{\cdot}}}}}\). \textsc{Crelle}s Journal für Mathem. 28 (1844\SourceUncertain{),}{), / , / )} S. 49---52.\par

\noindent\hangindent=4em\hangafter=1 F. \textsc{Woepcke}, \textit{Note sur l'expression} \(\SourceUncertain{((}{(( / (}a^{a}\SourceUncertain{)}{) / /}^{a})^{\cdot^{\cdot^{\cdot^{a}}}}\) \textit{et les fonctions inverses correspondantes.} \textsc{Crelle}s Journal für Mathem. 42 (1852), S. 83---90.\par

In bezug auf die »Metaphysik der Raumlehre« und die »wahre Metaphysik der negativen und imaginären Grössen«, die \textsc{Gauss} am Schluss seines Briefes erwähnt, vergl. die Notiz 13 weiter unten und die zugehörigen Bemerkungen.

\begin{flushright}\textsc{Schlesinger}.\end{flushright}
\endgroup
\clearpage\endgroup

%% ---- begin parts/varia_02_aufgabe_017_018a.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{17}\NoSourceHead
\pdfbookmark[0]{2. Aufgabe.}{orig-div-varia_02_aufgabe_017_018a-0}\hypertarget{orig-div-varia_02_aufgabe_017_018a-0}{}\zlabel{orig-div-varia_02_aufgabe_017_018a-0}\begin{center}\textbf{2.\ \ Aufgabe.}\end{center}
\begin{center}{\small [Einzelner Zettel.]}\end{center}

In der Illustrierten Zeitung findet sich eine Aufgabe, wo drei unbekannte Grössen \(x\), \(y\), \(z\) (Buchstabenzahlen des Wortes Don\SourceUncertain{)}{,} vier Gleichungen genüge leisten sollen

\medskip
\noindent\begin{minipage}[t]{.3\textwidth}\vspace{0pt}
\(\begin{array}{@{}l@{\quad}r@{\;=\;}l}
(1) & xy-z & 43\\
(2) & xz-y & 38\\
(3) & yz-x & 178\\
(4) & xyz & 728
\end{array}\)
\end{minipage}\hspace{.5em}\vrule\hspace{1em}\begin{minipage}[t]{.62\textwidth}\vspace{0pt}
\hspace*{\parindent}Jede der drei Gleichungen (1), (2), (3) mit (4) verbunden gibt eine quadratische Gleichung für \(z\), \(y\), \(x\), woraus \(x=4\), \(y=14\), \(z=13\).
\end{minipage}
\medskip

Allein offenbar ist nur nöthig\SourceUncertain{,}{.} von den Gleichungen (1), (2), (3) zwei zu benutzen, z. B. (2), (3) woraus \(x\) und \(y\) bestimmt werden, indem \(z\) dann aus (4) von selbst folgt. Schwieriger ist die Auflösung, wenn (4) unbenutzt bleiben soll. Es wird dann
\[
z=xy-43
\]
\noindent also
\[
xxy-43x-y=38
\]
\[
xyy-x-43y=178
\]
\[
y=\frac{43x+38}{xx-1}
\]
\[
x\left(\frac{43x+38}{xx-1}\right)^2-\frac{43\,(43x+\SourceUncertain{3}{8}8)}{xx-1}-x-178=0
\]
\noindent oder entwickelt
\[
x^5+178x^4-2x^3-1990xx-3292x-1456=0.
\]
\noindent Diese Gleichung hat zwei rationale Wurzeln \(x=4\) und \(x=-2\). Die drei andern Wurzeln sind enthalten in der Gleichung
\[
x^3+180xx+366x+182=0.
\]
\clearpage\SourceLeaf{18}\HistoricalHead{11}{R}{AUFGABE. GAUSS AN SCHUMACHER.}\HistoricalFoot{}{2*}
\noindent Schreibt man \(x=p-1\SourceUncertain{,}{.}\) so wird sie \(p^3+177pp+9p-5=0\), deren Wurzeln
\begin{align*}
p&=+0{,}14451126\\
p&=-0{,}19553345\\
p&=-176{,}94898,
\end{align*}
\noindent also
\begin{align*}
x&=-0{,}8554887\\
x&=-1{,}1955330\\
x&=-177{,}9489782.
\end{align*}
\noindent Als Buchstabenzahl ist bloss die Wurzel \(x=4\) zulässig, woraus \(y=14\), \(z=13\) von selbst folgen.
\begin{flushright}1852 Sept. 22.\end{flushright}

\bigskip
\begin{center}{\small BEMERKUNG.}\end{center}
{\small Gauss hat wahrscheinlich darum \(x=p-1\) gesetzt, weil dann in der neuen Gleichung eine Wurzel leicht und scharf abgeschätzt werden kann. Diese Wurzel liegt nämlich in der Nähe von \(-177\), und zwar muss die Abweichung von 177 so gross sein, dass ihr 177 faches die Zahl 9 um den 177. Teil von 5 übertrifft. Man hat also:
\[
5:177=0{,}028,\quad 9{,}028:177=0{,}051;\quad p=-(177-0{,}051)=-176{,}949.
\]
\noindent Durch Anwendung des sogenannten Hornerschemas erhält man hieraus
\[
p=-176{,}9489782\ \text{und}\ x=-177{,}9489782.
\]
\noindent Der letztere Wert stimmt vollständig mit dem von \textsc{Gauss} an dritter Stelle angegebenen überein. Der zweite Wert für \(p\) lautet nicht, wie bei \textsc{Gauss}, \(-0{,}19553345\), sondern \(-0{,}19553307\), damit würde auch der von \textsc{Gauss} gegebene entsprechende Wert von \(x\) besser übereinstimmen.\par}
\begin{flushright}{\small\textsc{Maennchen}.}\end{flushright}

\bigskip\bigskip
\clearpage\endgroup

%% ---- begin parts/varia_03_summen_wuerfel_018b_019.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{orig-native-18b}{}\HistoricalHead{11}{R}{AUFGABE. GAUSS AN SCHUMACHER.}
\pdfbookmark[0]{3. Beziehungen zwischen den Summen der Zahlen und ihrer Würfel.}{orig-div-varia_03_summen_wuerfel_018b_019-0}\hypertarget{orig-div-varia_03_summen_wuerfel_018b_019-0}{}\zlabel{orig-div-varia_03_summen_wuerfel_018b_019-0}\begin{center}{\large\bfseries 3. Beziehungen zwischen den Summen der Zahlen und ihrer Würfel.}\end{center}
\begin{center}[1.]\end{center}
\begin{center}\rule{.7\linewidth}{.4pt}\\{\small Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} IV, Altona 1862, S. 310.}\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\end{center}
\begin{flushright}Göttingen, 26. September 1844.\end{flushright}
\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ . Ich glaube nicht, dass die Relation zwischen den Summen der Zahlen u[nd] Würfel sich einfacher demonstriren lässt als auf folgende Art.
\clearpage\SourceLeaf{19}\HistoricalHead{12}{L}{VARIA.}
Zur Abkürzung setze ich \(1+2+3+\cdots+x=\Sigma x\).

Man hat identisch
\[
a^3=a\left\{\begin{array}{l}1+2+3+4+\cdots+(a-1)+a\\+(a-1)+(a-2)+(a-3)+(a-4)+\cdots+1\end{array}\right\}
\]
\[
=a\{2\Sigma(a-1)+a\}=[\Sigma(a-1)+a]^2-[\Sigma(a-1)]^2=\SourceUncertain{(\Sigma a)^2}{(\Sigma a^2}-[\Sigma(a-1)]^2
\]
\noindent oder so geschrieben
\[
(\Sigma a)^2=\SourceUncertain{\Sigma(a-1)^2}{(\Sigma(a-1))^2}+a^3.
\]
\noindent Setzt man nun Statt \(a\) der Reihe nach \(a-1\), \(a-2\), \(a-3\) u. s. w. bis 1 und addirt, so hat man unmittelbar, weil \(\Sigma 0=0\),
\[
(\Sigma a)^2=a^3+(a-1)^3+(a-2)^3+\cdots+8+1.
\]
\noindent Diese an sich zierliche Relation steht nur isolirt, wie Sie selbst schon bemerkt haben. . . . . . . . .

\bigskip
\begin{center}[2.]\end{center}
\begin{center}\rule{0.7\textwidth}{0.4pt}\\[2pt]{\small Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} V, Altona 1863, S. 299.}\\[-2pt]\rule{0.7\textwidth}{0.4pt}\end{center}
\begin{center}\textsc{Schumacher} an \textsc{Gauss}.\end{center}
\begin{flushright}Altona, 12. April 1847.\end{flushright}
\{. . . . \textsc{Jacobi} bemerkt sonst in diesem Briefe in Bezug auf die Summen der Potenzen der natürlichen Zahlen, dass freilich die Relation \((\Sigma x^1)^2=\Sigma x^3\) isolirt stehe, dass aber die Summen von zwei und mehreren dieser Reihen, mit bestimmten Coefficienten multiplicirt, gleich einer Potenz einer einzelnen sein können, z. B.
\[
\tfrac{1}{2}(\Sigma x^7+\Sigma x^5)=(\Sigma x^3)^2=(\Sigma x^1)^4.
\]
\noindent Dass \((\Sigma x^1)^2=\Sigma x^3\), sagt \textsc{Jacobi}, stehe schon in \textsc{Luca di Borgos} \textit{Summa Arithmetica}[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{Luca Paciuolo} (nach seinem Geburtsort auch \textsc{Luca di Borgo Sancti Sepulchri} genannt), \textit{Summa de Arithmetica, Geometria, Proporzioni e Proporzionalità,} Venet. 1494 (neuer Abdruck ebenda 1523), fol. 44 recto.]}\endgroup] . . . . . .\}
\begin{center}\rule{2.5em}{0.4pt}\end{center}
\clearpage\endgroup

%% ---- begin parts/varia_04_euler_quadrate_020_025.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{20}\NoSourceHead
\pdfbookmark[0]{4. Eulersche (magische) Quadrate.}{orig-div-varia_04_euler_quadrate_020_025-0}\hypertarget{orig-div-varia_04_euler_quadrate_020_025-0}{}\zlabel{orig-div-varia_04_euler_quadrate_020_025-0}\begin{center}{\large\textbf{4.\ \ Eulersche (magische) Quadrate.}}\end{center}

\begin{center}{\footnotesize [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} IV, Altona 1862, S\SourceUncertain{.}{no point} 61--65, 80\SourceUncertain{--}{no dash} 81.]}\end{center}

\begin{center}[1.]\end{center}
\begin{center}\textsc{Schumacher} an \textsc{Gauss}.\quad 12. März 1842\end{center}

\{Ich sende Ihnen, mein theuerster Freund, ein paar Kleinigkeiten von \textsc{Clausen}.

1\ \ .\ \ .\ \ .\ \ .

2\ \ .\ \ .\ \ .\ \ .

3\ \ Ist eine Art magisches Quadrat.\ \ Man schreibt auf \(n\) Zettel \(A\) und bei \(A\) die natürlichen Zahlen von 1 bis \(n\), ebenso auf \(n\) Zettel \(B\) und die natürlichen Zahlen von 1 bis \(n\), und so fort bis man \(n\) Buchstaben hat.\ \ Aus diesen \(nn\) Zetteln soll ein Quadrat gelegt werden, mit der Bedingung, dass sowohl in jeder horizontalen, als verticalen Reihe \textls[120]{alle} Buchstaben und alle Zahlen vorkommen.\ \ Für \(n=2\) ist dies unmöglich\SourceUncertain{.}{,} für \(n=3\) leicht, und ich glaubte früher von Ihnen verstanden zu haben, dass es auch für \(n=4\) unmöglich sei, muss mich aber geirrt haben, da \textsc{Clausen} mir beifolgende Auf-

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm]
\draw[line width=1.6pt] (-0.6,-0.6) rectangle (4.6,4.6);
\draw[line width=0.8pt] (0,0) rectangle (4,4);
\foreach \i in {1,2,3}{\draw[line width=0.8pt] (\i,0) -- (\i,4); \draw[line width=0.8pt] (0,\i) -- (4,\i);}
\node at (0.5,3.5) {\sffamily A{\small 4}};
\node at (1.5,3.5) {\sffamily B{\small 1}};
\node at (2.5,3.5) {\sffamily C{\small 2}};
\node at (3.5,3.5) {\sffamily D{\small 3}};
\node at (0.5,2.5) {\sffamily C{\small 1}};
\node at (1.5,2.5) {\sffamily D{\small 4}};
\node at (2.5,2.5) {\sffamily A{\small 3}};
\node at (3.5,2.5) {\sffamily B{\small 2}};
\node at (0.5,1.5) {\sffamily D{\small 2}};
\node at (1.5,1.5) {\sffamily C{\small 3}};
\node at (2.5,1.5) {\sffamily B{\small 4}};
\node at (3.5,1.5) {\sffamily A{\small 1}};
\node at (0.5,0.5) {\sffamily B{\small 3}};
\node at (1.5,0.5) {\sffamily A{\small 2}};
\node at (2.5,0.5) {\sffamily D{\small 1}};
\node at (3.5,0.5) {\sffamily C{\small 4}};
\end{tikzpicture}

{\small\textbf{Figur 1.}}
\end{center}
\clearpage\SourceLeaf{21}\HistoricalHead{14}{L}{VARIA.}
\noindent lösung brachte. Darf ich fragen, wenn sonst die Untersuchung Ihnen keine Mühe macht, für welche Werthe von \(n\) (das nur eine ganze Zahl sein kann) es unmöglich ist?

\bigskip\Needspace{13\baselineskip}
\begin{center}[2.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 2. April 1842.\end{center}
Von den verschiedenen \textsc{Clausen}’schen Sachen, die Sie, mein theuerster Freund, in einem Ihrer letzten Briefe mitgetheilt haben, habe ich nur der dritten einige Minuten zuwenden können. Dass ich jemahls behauptet haben sollte, die fragliche Aufgabe werde für \(n=4\) unmöglich, kann ich schlechterdings nicht glauben, da man sogar beim ersten Blick erkannt hat, dass Hr. \textsc{Clausen} die Bedingungen sogar noch zu enge gestellt hat. Man muss nemlich noch die beifügen, dass auch in den beiden Diagonalen alle \(ABCD\) und alle 1234 vorkommen sollen, was in dem von Ihnen mitgetheilten Diagramm nicht zutrifft, aber sehr leicht zu erreichen ist. Z. B. (die erste Zeile nach \textsc{Clausen} beibehaltend)

\begin{center}
\begin{tikzpicture}[x=1.1cm,y=1.1cm]
\draw[line width=1.6pt] (-0.42,-0.43) rectangle (4.42,4.40);
\draw[line width=0.7pt] (0,0) grid[step=1] (4,4);
\node at (0.5,3.5) {\textsf{A4}};
\node at (1.5,3.5) {\textsf{B1}};
\node at (2.5,3.5) {\textsf{C2}};
\node at (3.5,3.5) {\textsf{D3}};
\node at (0.5,2.5) {\textsf{C3}};
\node at (1.5,2.5) {\textsf{D2}};
\node at (2.5,2.5) {\textsf{A1}};
\node at (3.5,2.5) {\textsf{B4}};
\node at (0.5,1.5) {\textsf{D1}};
\node at (1.5,1.5) {\textsf{C4}};
\node at (2.5,1.5) {\textsf{B3}};
\node at (3.5,1.5) {\textsf{A2}};
\node at (0.5,0.5) {\textsf{B2}};
\node at (1.5,0.5) {\textsf{A3}};
\node at (2.5,0.5) {\textsf{D4}};
\node at (3.5,0.5) {\textsf{C1}};
\end{tikzpicture}

\smallskip{\small\textbf{Figur} 2.}
\end{center}

Aus jeder gegebenen Auflösung kann man unmittelbar 575 andere erhalten, indem man die Elemente \(ABCD\) auf beliebige Art vertauschen kann, u[nd] daneben wieder auf beliebige Art die Elemente 1, 2, 3, 4. Dann können Sie jede Seite auch zur oberen machen und auch jede Auflösung im Spiegel eine andere geben lassen. Das eigentlich interessante der Aufgabe besteht darin, dass jede Auflösung ein wirkliches magisches Quadrat gibt, indem Sie
\clearpage\SourceLeaf{22}\HistoricalHead{15}{R}{EULERSCHE (MAGISCHE) QUADRATE.}
\noindent \(A=0\), \(B=4\), \(C=8\), \(D=12\)[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{Gauss} schrieb zuerst »\(D=4\)« und korrigierte dann die 4 in 16; in der Handschrift steht neben dieser Zahl, wahrscheinlich von \textsc{Schumacher}s Hand »(12?)«, was in der Tat dem nachfolgenden Schema entspricht.]}\endgroup] (für \(n=4\)) setzen und die beiden zusammenstehenden Elemente addiren, wodurch also obiges Diagr[amm] gibt
\begin{center}
\begin{tabular}{@{}r@{\quad}r@{\quad}r@{\quad}r@{}}
4. & 5. & 10. & 15\\
11. & 14. & 1. & 8\\
13. & 12. & 7. & 2\\
6. & 3. & 16. & 9.
\end{tabular}
\end{center}
Ob aber auch das Umgekehrte allgemein gilt, nemlich, dass es keine andere magische Quadrate gibt, als die aus dieser Quelle abgeleitet werden können, wird wohl etwas schwerer zu entscheiden. Wenn ich nicht irre, findet sich in dem von \textsc{Mollweide} besorgten Bande von \textsc{Klügel}'s mathem. Wörterbuch\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{G. S. \textsc{Klügel}, \textit{Mathematisches Worterbuch,} 1. Abtheilung, 4. Theil, 1823, S. 13--46, Artikel »Quadrat, magisches«.]}\endgroup{} ein langer Artikel über magische Quadrate u[nd] auch eine besondere Dissertation von \textsc{Mollweide}\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{C. B. \textsc{Mollweide}, \textit{De quadratis magicis commentatio,} Lipsiae 1816.]}\endgroup{} über diesen Gegenstand. Mir fehlt es an Zeit, darüber jetzt Nachforschungen zu machen.

\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .

\bigskip\Needspace{13\baselineskip}
\begin{center}[3.]\end{center}
\begin{center}\textsc{Schumacher} an \textsc{Gauss}.\quad Altona, 5. April 1842.\end{center}
\noindent (.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent Vielen Dank für Ihre Belehrungen über die Quadrate mit doppelten Elementen. Eine Frau v. \textsc{Rosenkranz} in Kopenhagen beschäftigte sich damit, und ich meine, dass Sie 1826 bei meiner Durchreise durch Göttingen mir Fälle genannt hätten, bei denen das Problem unmöglich sei, namentlich meinte ich dies für \(n=4\), \textls[120]{aber ich kann mich sehr gut irren}. Ist \(n=2\) denn der einzige unmögliche Fall?

\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .)
\clearpage\SourceLeaf{23}\HistoricalHead{16}{L}{VARIA.}
\bigskip\Needspace{13\baselineskip}
\begin{center}[4.]\end{center}
\begin{center}\textsc{Schumacher} an \textsc{Gauss}.\quad Altona, 10. August 1842.\end{center}
\indent\{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\textsc{Clausen} ist noch hier, und wird erst in 14 Tagen reisen. Er hat unterdessen über die magischen Quadrate mit doppelten Characteren gearbeitet, deren Sie sich wohl aus unserer Correspondenz vor etwa einem halben Jahre erinnern (z. B. aus 9 kleinen, mit \(a\)\,1, \(a\)\,2, \(a\)\,3, \(b\)\,1, \(b\)\,2, \(b\)\,3, \(c\)\,1\SourceUncertain{,}{.} \(c\)\,2, \(c\)\,3 bezeichneten Quadraten ein Quadrat zusammensetzen, in dem jede Horizontal- und Verticalreihe alle Buchstaben und alle Zahlen, aber keinen Character mehr wie einmal enthält) und kann beweisen, dass dies für 6 (6 Buchstaben und 6 Zahlen) \textls[120]{unmöglich} ist, ebenso wie für 2. Er bringt für 6 alle möglichen Fälle auf 17 Grundformen, deren Discussion die Unmöglichkeit ergiebt. Sie haben mir früher auch eine Zahl genannt, bei der es nicht möglich war, (obgleich Sie sich der Sache nicht mehr erinnern\SourceUncertain{)}{}, dies wird auch 6, und nicht 4, wie ich irrthümlich glaubte, gewesen sein. Ich meine, es war 1817 bei meiner Durchreise nach München. \textsc{Clausen} \textls[120]{vermuthet}, dass es für jede Zahl von der Form \(4\,n+2\) unmöglich sei, kann es aber noch nicht beweisen, und glaubt auch nicht, dass ihm überhaupt der Beweis gelingen wird, da nach seiner Meinung die Auflösung dieser Aufgabe mit der Theorie der Combinationen und deren Anwendung auf die analytische \textls[120]{Auflösung der algebraischen Gleichungen} sehr nahe zusammenhängt. Der Beweis der vermutheten Unmöglichkeit für 10, so geführt wie er ihn für 6 geführt hat, würde, wie er sagt, vielleicht für menschliche Kräfte unausführbar sein.
\par\noindent.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\}

\bigskip\bigskip
\begin{center}BEMERKUNGEN.\end{center}
{\small Das hier in Rede stehende Problem ist bereits von \textsc{Leonhard Euler} näher untersucht und eingehend behandelt worden (»\textit{Recherches sur une nouvelle espèce de quarrés magiques}« [1779]. Verhandelingen uitgegeven door het Genootschap der Wetenschappen te Vlissingen IX, 1782, p. 85--239 \(=\) \textsc{Leonh. Euleri} \textit{Comment. arithm. coll.} Bd. II, 1849, p. 302--361 \(=\) \textsc{Leonhardi Euleri} \textit{Opera omnia}, Series I, Vol. VII, 1923, p. 291--392). Es erscheint dort in einer Fassung, nach der es heute zumeist als das »Problem der \(n^2\) Offiziere« bezeichnet wird. In dieser Fassung und unter Beschränkung auf den von \textsc{Gauss} hier besonders betrachteten Fall \(n=4\) würde es so lauten: »16 Offiziere gehören 4 verschiedenen Regimentern und 4 verschiedenen Chargen an, und zwar in der Weise, dass jedes Regiment durch jede der 4 Chargen\par}
\clearpage\SourceLeaf{24}\HistoricalHead{17}{R}{BEMERKUNGEN.}\HistoricalFoot{XII.}{3}
\noindent einmal vertreten ist. Die 16 Offiziere sollen nun in die 4\(\cdot\)4 Felder eines Quadrats so eingeordnet werden, dass jede »Zeile« (Horizontalreihe) und ebenso jede »Spalte« (Vertikalreihe) des Quadrats jedes Regiment und ebenso jede Charge aufweist.«

Der Sonderfall \(n=4\) zumal legt es nahe, der Aufgabe auch folgende Einkleidung zu geben: »Die Asse, Könige, Damen und Buben eines Kartenspiels sollen so in die 4\(\cdot\)4 Felder eines Quadrats eingeordnet werden, dass jede der 4 Zeilen und ebenso jede der 4 Spalten des Quadrats ein Ass, einen König, eine Dame, einen Buben und überdies auch jede der vier »Farben« des Kartenspiels aufweist.«

In derselben Fassung nun, wie \textsc{Euler}, studierte \textsc{Th. Clausen} das Problem, ohne dass jedoch über seine Ergebnisse etwas Weiteres als das von \textsc{Schumacher} in diesen Briefen an \textsc{Gauss} Mitgeteilte bekannt geworden wäre.

Die Forderung des Problems, bei \textsc{Euler} und \textsc{Clausen}, wie gesagt, für alle »\textls[120]{Zeilen}« und »\textls[120]{Spalten}« des Quadrats gestellt, erstreckt \textsc{Gauss} hier nun auch, insbesondre für seinen Fall \(n=4\), auf die \textls[120]{beiden Diagonalen}. Eine Veranlassung zu dieser weiteren Erschwerung lag für \textsc{Euler} umsoweniger vor, als der Fall \(n=6\), von dem er ausging, sich \textls[120]{schon} unter den \textls[120]{leichteren} Problembedingungen, ohne das Diagonalenpostulat also, als \textls[120]{unlösbar} erweist. Andererseits ist es \textsc{Euler} gewiss nicht entgangen, dass in besonderen Fällen Lösungen möglich sind, in denen auch die Diagonalen die sonst nur von den Zeilen und Spalten geforderten Eigenschaften besitzen, für \(n=4\) gibt \textsc{Euler} selbst die beiden einzigen, wesentlich verschiedenen Anordnungen, die für diesen Fall unter den \textsc{Gauss}schen Bedingungen existieren, an, darunter also auch die von \textsc{Gauss} hier gegebene Lösung.

Um einen einfachen Ausdruck zu haben, mögen die hier in Rede stehenden (aus Buchstaben und Zahlen zusammengesetzten) Quadrate -- ohne Rücksicht darauf, ob sie nur den \textsc{Euler}schen oder den weitergehenden \textsc{Gauss}schen Bedingungen genügen -- »\textsc{Euler}sche Quadrate«, wie sie zumeist auch in der Literatur heissen, genannt werden.

Nach den hier wiedergegebenen brieflichen Äusserungen \textsc{Schumacher}s ist anzunehmen, dass die Unmöglichkeit »\textsc{Euler}scher Quadrate« im Falle \(n=6\) auch von \textsc{Gauss} ehemals bemerkt und im Gespräch erwähnt war. Eine solche Äusserung von \textsc{Gauss} glaubt \textsc{Schumacher} bei einer Durchreise durch Göttingen gehört zu haben, und zwar entweder im Jahre 1817 (über \textsc{Schumacher}s damalige Durchreise durch Göttingen s. den Briefw., Bd. I, S. \SourceUncertain{131}{13}) oder im Jahre 1826 (vgl. Briefw., Bd. II, S. 77--79).

Der erste, der für diese Unlösbarkeit des Falles \(n=6\) einen \textls[120]{Beweis} fand, dürfte \textsc{Clausen} gewesen sein. Der erste, der einen solchen Beweis \textls[120]{veröffentlichte}, war \textsc{G. Tarry} (»\textit{Les permutations carrées de base 6}«, Mém. de la Soc. Roy. des Sc. de Liège (3), II, 1900 \SourceUncertain{=}{--} Mathesis (2) X, Juillet 1900, Suppl. p. 23--30, und »\textit{Le problème des 36 officiers}«, Assoc. franç. pour l'avanc. des sc., XXIX, Congrès de Paris 1900, 1\textsuperscript{re} partie, p. 122--123; 2\textsuperscript{e} partie, 1901, p. 170--\SourceUncertain{263}{203}). Nach \textsc{Schumacher}s Angaben muss man übrigens glauben, dass \textsc{Clausen}s Beweis im wesentlichen dasselbe Verfahren wie der \textsc{Tarry}s befolgte, (vgl. \textsc{W. Ahrens}, »\textit{Mathematische Unterhaltungen und Spiele}«, 2. Aufl., Bd. II, 1918, S. 62). Über weitere einschlägige Veröffentlichungen von \textsc{J. Petersen} und \textsc{Ed. Barbette} s. \textsc{Ahrens}, a. a. O.

Wenn \textsc{Clausen} für die von ihm vermutete Unlösbarkeit des Problems im Falle \textls[120]{jedes ungerad-geraden} \(n\) den Beweis von der Seite der Substitutionentheorie und der Algebra her erwartete, so war diese Erwartung in ihm vermutlich durch seine damalige Beschäftigung mit algebraischen Untersuchungen (s. den Briefw. \textsc{Gauss-Schumacher}, Bd. IV, S. 65) rege geworden. Einen Beweisversuch für die Unlösbarkeit des Problems für jedes ungerad-gerade \(n\) veröffentlichte \textsc{P. Wernicke} (»\textit{Das Problem der 36 Offiziere}«, Jahresbericht d. Deutsch. Mathem.-Vereinig., XIX, 1910, S. 264--266), doch hat dieser der Kritik (\textsc{H. F. Mac Neish}, ebenda, XXX, 1921, S. 151--153) nicht standzuhalten vermocht.

Erwähnt sei noch, dass die Darstellung, die \textsc{S. Günther} in der Abhandlung »\textit{Die magischen Quadrate bei \textsc{Gauss}}« (Zeitschr. f. Math. u. Phys., XXI, 1876, Hist.-litt. Abt., S. 61--64) von der Problemfassung
\clearpage\SourceLeaf{25}\HistoricalHead{18}{L}{VARIA.}
\noindent bei \textsc{Euler} und bei \textsc{Gauss} gibt, irrtümlich ist (s. darüber \textsc{Ahrens}, »\textit{Mathematische Unterhaltungen und Spiele}«, \textls[120]{erste} Aufl., 1901, S. 401/402).

Wenn \textsc{Gauss} schliesslich in dem letzten Teil des Briefabschnittes das Verhältnis erörtert, in dem die von ihm hier betrachteten, also unsere »\textsc{Euler}schen Quadrate«, zu den eigentlichen »magischen« Zahlenquadraten stehen, so ist dazu folgendes zu bemerken\SourceUncertain{:}{.} Offenbar hat \textsc{Gauss}, wie auch die Schlussworte \SourceUncertain{(}{}»Mir fehlt es an Zeit« .\ .\ .) zu bestätigen scheinen, dieser ganzen, doch nur flüchtig im Briefe erörterten Frage der »\textsc{Euler}schen Quadrate« keine erhebliche Beachtung geschenkt; bei näherer Prüfung würde er sehr leicht solche »magische« Quadrate, die aus jener »Quelle« der »\textsc{Euler}schen Quadrate« \textls[120]{nicht} herleitbar sind, gefunden haben. Für den \textsc{Gauss}schen Spezialfall \(n = 4\) insbesondre ist das Verhältnis der Quadrate beider Kategorien zahlenmässig das folgende\SourceUncertain{:}{.} Eigentlich »magische« Quadrate, d.\,h. Quadrate aus den Zahlen 1 bis 16, gibt es 880 wesentlich verschiedene, von diesen lassen sich \SourceUncertain{304}{301} aus jener »Quelle« der »\textsc{Euler}schen Quadrate« herleiten, während dies bei allen übrigen 576 nicht angeht \SourceUncertain{(}{}s. W. \textsc{Ahrens} in der Zeitschrift »Der Islam«, Bd. \SourceUncertain{14}{11}, 1924, S. 105\,f). Wenn \textsc{Gauss}, wie es nach \textsc{Schumachers} Zeugnis doch scheint, bereits vor Jahren über den Fall \(n \SourceUncertain{=}{} 6\) in dem angegebenen Sinne sich geäussert hatte, so war ja auch damit bereits implizite ausgesprochen, dass keineswegs alle »magischen« Quadrate aus »\textsc{Euler}schen« herleitbar sind; denn in diesem Falle gibt es, wie \textsc{Gauss} eben damals schon bemerkt hatte, »\textsc{Euler}sche Quadrate« ja überhaupt nicht, während »magische« für \(n = 6\) doch in grosser Zahl existieren.

Wenn übrigens \textsc{Moritz Cantor} in einer auf dem Pariser \textit{Congrès d'histoire des Sciences} \SourceUncertain{(}{}1900) vorgelegten Abhandlung »\textit{Beiträge zur Lebensgeschichte von \textsc{Carl Friedrich Gauss}}« (S. 18/19) in bezug auf den von \textsc{Gauss} (S. 15) erwähnten Artikel des \textsc{Klügel}schen \textit{Wörterbuchs} über magische Quadrate sagt, \textsc{Gauss} sei von \textsc{Klügel} für die Bearbeitung dieses, wie anderer Artikel des \textit{Wörterbuchs} in Aussicht genommen gewesen, so stützt sich \textsc{Cantor} nur auf den folgenden, von ihm erwähnten Satz aus \textsc{Gauss}' Brief an \textsc{Olbers} vom 24. Oktober 1810:

\begin{quote}\large\noindent »\textsc{Klügel} hat mich neulich ersucht, das zur höheren Arithmetik gehörige für sein \textit{Wörterbuch} auszuarbeiten. Ich werde mich aber nur auf den Fall dazu verstehen, dass ich nicht pressirt werde.«\end{quote}

\noindent In Wahrheit hat \textsc{Gauss} zum \textsc{Klügel}schen \textit{Wörterbuch} keine Beiträge geliefert, auch dürfte \textsc{Klügel} bei seiner an \textsc{Gauss} gerichteten Aufforderung kaum an einen Artikel über magische Quadrate gedacht haben. Diesen Artikel hat überhaupt erst \textsc{Klügels} Nachfolger, der für diesen Gegenstand besonders interessierte \textsc{Mollweide}, in das Programm des \textit{Wörterbuchs} eingefügt und auch selbst bearbeitet.

\begin{flushright}\textsc{Ahrens}.\end{flushright}

\vspace{6\baselineskip}
\begin{center}\rule[.5ex]{1.5em}{.4pt}\ \rule[.5ex]{10em}{.4pt}\ \rule[.5ex]{1em}{.4pt}\end{center}
\clearpage\endgroup

%% ---- begin parts/varia_05_achtkoeniginnen_026_035.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{26}\NoSourceHead\HistoricalFoot{}{3*}
\pdfbookmark[0]{5. Achtköniginnenproblem.}{orig-div-varia_05_achtkoeniginnen_026_035-0}\hypertarget{orig-div-varia_05_achtkoeniginnen_026_035-0}{}\zlabel{orig-div-varia_05_achtkoeniginnen_026_035-0}\begin{center}\textbf{5.\quad Achtköniginnenproblem.}\end{center}

\begin{center}{\small \SourceUncertain{[}{}Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} VI, Altona 1865, S\SourceUncertain{.}{} 106--121.]}\end{center}

\bigskip
\begin{center}[1.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\end{center}
\begin{flushright}Göttingen, den 1. September 1850.\end{flushright}

\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .

\begin{center}
\begin{tikzpicture}[x=0.5cm,y=0.5cm]
\draw[thick] (-0.9,-0.9) rectangle (9,8.9);
\foreach \x in {0,...,8} \draw (\x,0) -- (\x,8);
\foreach \y in {0,...,7} \draw[very thin] (0,\y) -- (8,\y);
\foreach \l [count=\i] in {A,B,C,D,E,F,G,H} \node[font=\sffamily\scriptsize] at ({\i-0.5},8.45) {\l};
\foreach \r in {1,...,8} \node[font=\sffamily\scriptsize] at (-0.45,{\r-0.5}) {\r};
\foreach \c/\r in {5/8,7/7,1/6,4/5,2/4,8/3,6/2,3/1} \draw ({\c-0.5},{\r-0.5}) circle (0.2);
\end{tikzpicture}

{\small Figur 3.}
\end{center}

\noindent Sie sind\SourceUncertain{,}{.} wenn ich nicht irre, ein grosser Freund vom Schachspiele. So interessirt Sie vielleicht eine Aufgabe, die einige Ähnlichkeit mit dem Rösselsprung hat\SourceUncertain{,}{.} und worüber Sie das Nähere in No. 361 der Illustrirten Zeitung finden \SourceUncertain{(}{}vom 1. Junius 1850). Die Sache ist: man soll 8 Königinnen auf dem Schachbrett so aufstellen, dass keine von den andern geschlagen werden kann. Der Urheber bemerkt, dass es 60 verschiedene Aufstellungen gebe; zunächst wird nur die verlangt\SourceUncertain{,}{.} wo zwei Königinnen auf \(B\)\,1 und \(D\)\,5 stehen; es sei sehr leicht, 7 unterzubringen\SourceUncertain{,}{.} aber man wisse dann nicht, wo man mit der 8\textsuperscript{ten} hin solle. Ich habe nach einigen Versuchen den speciellen Fall leicht aufgelöset. Aber zusammen finde ich nicht 60, sondern 76 verschiedene Auflösungen[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Die Fortsetzung dieses Briefes ist abgedruckt Werke Bd. X\,1, S. 434.]}\endgroup].
\clearpage\SourceLeaf{27}\HistoricalHead{20}{L}{VARIA.}
\bigskip\Needspace{13\baselineskip}
\begin{center}[2.]\end{center}
\begin{center}\textsc{Schumacher} an \textsc{Gauss}.\quad 4. September 1850.\end{center}
\indent\{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent Ihr Schachproblem ist sehr interessant, weil es schwieriger ist als es auf den ersten Blick scheint.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\noindent 76 ist doch die Zahl der Auflösungen des allgemeinen Problemes, nicht des speciellen Falles, wenn zwei Königinnen auf \(B4\), \(D5\) stehen?\quad .\ .\ .\ .\quad\}

\bigskip\Needspace{13\baselineskip}
\begin{center}[3.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\end{center}
\begin{flushright}Göttingen, den 12. September 1850.\hspace*{2em}\end{flushright}
\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\ Rücksichtlich der in meinem letzten Briefe erwähnten Aufgabe muss ich bemerken, dass die Anzahl der von mir gefundenen Auflösungen nicht 76, sondern 72 beträgt; mit Gewissheit kann ich jedoch nicht verbürgen, dass weiter keine möglich sind. Für die specielle Aufgabe, wo \(B4\) und \(D5\) vorgeschrieben sind, habe ich nur die Eine Ihnen mitgetheilte gefunden[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Siehe zu dieser Stelle jedoch im letzten Absatz des weiter unten folgenden \textsc{Gauss}schen Briefes (S. 27) die Berichtigung resp. Ergänzung, mit der »die spezielle Aufgabe« nunmehr erschöpft ist.]}\endgroup]. Die 72 Auflösungen reduciren sich übrigens auf nur 9 wesentlich verschiedene, indem jede Auflösung 8 Variationen repräsentirt. Es gehen nämlich zuerst aus jeder Auflösung durch Drehung um \(90^0\), \(180^0\), \(270^0\), oder was dasselbe ist, indem man der Reihe nach jede der Quadratseiten unten stellt, 3 andere hervor; und jede dieser 4 Auflösungen liefert in ihrem Spiegelbild, oder was dasselbe ist, auf der Rückseite des Papiers eine neue. Bei einer mehr oder weniger symmetrischen Aufstellung, wäre denkbar, dass die 8 Variationen sich auf nur 4 oder 2 oder Eine reducirten. Allein von dem letzten und vorletzten Fall kann ich sagen, dass sie mit den Bedingungen der Aufgabe unvereinbar sind; hingegen die Möglichkeit einer solchen Symmetrie, wo die 8 Variationen auf 4 zusammenschmelzen, kann ich noch nicht unbedingt verneinen, ich hatte wirklich kurz vor Absendung meines letzten Briefes gemeint, eine solche Auflösung gefunden zu haben (daher die 76 anstatt 72), gleich
\clearpage\SourceLeaf{28}\HistoricalHead{21}{R}{ACHTKÖNIGINNENPROBLEM.}
\noindent nach Absendung des Briefes, wo ich die Stellung genauer besah, fand ich, dass sie unrichtig war. Indessen ist mir doch höchst wahrscheinlich, dass eine derartig symmetrische Auflösung wirklich nicht existirt[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\footnotetext{Von \textsc{Gauss} im folgenden Briefe, S. 23, berichtigt]}\endgroup]. . . . . . . . . . .

\bigskip\Needspace{8\baselineskip}
\begin{center}[4.]\end{center}
\begin{center}\textsc{Schumacher} an \textsc{Gauss}.\end{center}
\begin{flushright}Altona, den 24. September 1850.\end{flushright}
[Nehmen Sie, mein theuerster Freund, meinen besten Dank für die Belehrungen über das Problem der 8 Damen.

Wenn, sobald 2 Damen in der \(a\) und \(b\) Columne ihren Platz erhalten haben, nur \textls[120]{eine} Auflösung möglich ist, so liesse sich vielleicht die Zahl der möglichen Auflösungen des Problems durch die Anzahl der Stellungen, die den Damen in diesen beiden Columnen gegeben werden dürfen, entscheiden.

Es scheint mir, man brauche in der \(a\) Columne nur die Stellungen \(a\,1\), \(a\,2\), \(a\,3\), \(a\,4\) beachten, denn durch Drehung des Bretts um \(180^0\), und Spiegelbild entspricht
\begin{center}\begin{tabular}{lll}
\(a\,1\) & der Stellung & \(a\,8\),\\
\(a\,2\) & & \(a\,7\),\\
\(a\,3\) & & \(a\,6\),\\
\(a\,4\) & & \(a\,5\).
\end{tabular}\end{center}
Vielleicht aber darf die Dame nicht in den Ecken stehen, und dann wären nur 3 Stellungen auf der \(a\) Columne zu betrachten.

Jede Stellung in der Ecke schliesst unmittelbar 2 Stellungen in der \(b\) Columne aus, es sind also für die Stellung \(a\,1\) 6 Fälle zu betrachten
\begin{center}\(a\,1\) mit \(b\,3\), \(b\,4\), \(b\,5\), \(b\,6\), \(b\,7\), \(b\,8\).\end{center}
Für jede andere Stellung auf \(a\) werden unmittelbar 3 Felder der \(b\) Columne ausgeschlossen. Nemlich
\begin{center}\begin{tabular}{rlll}
bei & \(a\,2\) & sind möglich & \(b\,4\), \(b\,5\), \(b\,6\), \(b\,7\), \(b\,8\),\\
& \(a\,3\) & & \(b\,1\), \(b\,5\), \(b\,6\), \(b\,7\), \(b\,8\),\\
& \(a\,4\) & & \(b\,1\), \(b\,2\), \(b\,6\), \(b\,7\), \(b\,8\).
\end{tabular}\end{center}
\clearpage\SourceLeaf{29}\HistoricalHead{22}{L}{VARIA.}
Dies gäbe also 21 mögliche Stellungen der Damen in den beiden ersten Columnen, wenn nicht aus Gründen, die ich nicht kenne, einige davon unzulässig sind, und wenn die Eckstellungen ausgeschlossen sind, 15. Es wären also \(8\times21=168\), oder \(8\times15=120\) verschiedene Auflösungen des Problems, von denen nur 21 oder 15 Grundauflösungen sind, aus denen die anderen durch Drehung des Bretts und Spiegelbild abgeleitet werden.

Wenn die Zahl 9, deren Sie erwähnen, exclusiv ist, so müssen die Stellungen auf der \(a\) und \(b\) Columne Beschränkungen unterworfen sein, die ich nicht kenne, aber gerne wissen möchte, vorausgesetzt, dass die Erklärung Ihnen nicht Mühe macht.

\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .

Indem ich wieder das Schachproblem überdenke, werde ich besorgt, dass in meinen Schlüssen etwas vorausgesetzt ist, was vielleicht nicht statt findet. Sie haben mir gesagt, dass wenn man 2 Damen auf \(a\,6\), \(b\,4\) stellt, keine andere als die von Ihnen gegebene Auflösung möglich ist[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Nicht richtig und von \textsc{Gauss} auch nicht behauptet: gemeint ist: \(b\,4\), \(d\,5\).]}\endgroup]; Sie haben aber nicht gesagt, dass für jede beliebige Stellung der Damen in der \(a\) und \(b\) Columne nur \textls[120]{eine} Auflösung des Problems möglich sei. Nur wenn der letzte Satz wahr wäre, scheinen mir meine Schlüsse richtig; denn bei jeder Auflösung des Problems muss eine Dame in der \(a\) Columne, die andere in der \(b\) Columne in irgend einer Stellung stehen; da nun für diese Stellung (den von Ihnen nicht aufgestellten Satz als richtig angenommen) die gegebene Auflösung die einzig mögliche ist, so hängt die Zahl der Auflösungen von den verschiedenen möglichen Stellungen in den erwähnten beiden Columnen ab.

\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\}

\bigskip\Needspace{8\baselineskip}
\begin{center}[5.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\end{center}
\begin{flushright}Göttingen, den 27. September 1850.\qquad\end{flushright}
Da Sie, mein theuerster Freund, an der Aufgabe, die Königinnen auf dem Schachfelde unterzubringen, ein Interesse zu nehmen scheinen, so will ich noch einiges darüber hinzufügen.
\clearpage\SourceLeaf{30}\HistoricalHead{23}{R}{ACHTKÖNIGINNENPROBLEM.}
Ich hatte in meinem letzten Briefe bemerkt, dass von meinen 76 Auflösungen \SourceUncertain{1}{4} zu streichen seien, weil ich eine unrichtige symmetrische mit aufgenommen hatte. Ich liess es damals unentschieden, ob eine symmetrische möglich sei: bald nachher gelang es mir aber doch, eine richtige symmetrische zu finden: es ist untenstehendes Nro.~1[\begingroup\GaussNewcommand{\thefootnote}{*}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Im Nachlass befindet sich noch eine kleine Bleistiftskizze von \textsc{Gauss} (die aus dem Besitz von J. B. \textsc{Listing} stammt, darstellend das Spiegelbild der Nr.~1.]}\endgroup]:

\begin{center}
\begin{tikzpicture}[x=0.45cm,y=0.45cm,font=\scriptsize]
\draw[thick] (0,0) rectangle (30,21.2);
\draw[thick] (10,0)--(10,21.2);
\draw[thick] (20,0)--(20,21.2);
\draw[thick] (0,11)--(30,11);
\node at (5,21.8) {\textbf{Nr 3}};
\node at (15,21.8) {\textbf{Nr 2}};
\node at (25,21.8) {\textbf{Nr 1}};
\node[fill=white] at (5,11) {\textbf{Nr 4}};
\node[fill=white] at (15,11) {\textbf{Nr 5}};
\node[fill=white] at (25,11) {\textbf{Nr 6}};
\foreach \xo/\yo in {0/12,10/12,20/12,0/1.5,10/1.5,20/1.5}{
  \draw (\xo+1,\yo) rectangle (\xo+9,\yo+8);
  \foreach \i in {1,...,7} \draw (\xo+1+\i,\yo)--(\xo+1+\i,\yo+8);
  \foreach \j in {1,...,7} \draw[densely dashed] (\xo+1,\yo+\j)--(\xo+9,\yo+\j);
}
\foreach \xo in {0,10,20}{
  \foreach \c [count=\k] in {A,B,C,D,E,F,G,H} \node at (\xo+\k+0.5,20.6) {\textbf{\c}};
  \foreach \c [count=\k] in {A,B,C,D,E,F,G,H} \node at (\xo+\k+0.5,0.8) {\textbf{\c}};
}
\foreach \r in {1,...,8}{
  \node at (0.5,12+\r-0.5) {\textbf{\r}};
  \node at (29.5,12+\r-0.5) {\textbf{\r}};
  \node at (0.5,1.5+\r-0.5) {\textbf{\r}};
  \node at (29.5,1.5+\r-0.5) {\textbf{\r}};
}
\foreach \r [count=\c] in {2,5,7,1,3,8,6,4} \draw[thick] (\c+0.5,12+\r-0.5) circle (0.3);
\foreach \r [count=\c] in {2,5,7,4,1,8,6,3} \draw[thick] (10+\c+0.5,12+\r-0.5) circle (0.3);
\foreach \r [count=\c] in {3,5,2,8,1,7,4,6} \draw[thick] (20+\c+0.5,12+\r-0.5) circle (0.3);
\draw[thick] (1.5,1.5+0.5) circle (0.3);
\draw[thick] (2.5,1.5+2.5) circle (0.3);
\foreach \r [count=\c] in {1,5,8,6,3,7,2,4} \draw[thick] (10+\c+0.5,1.5+\r-0.5) circle (0.3);
\foreach \r [count=\c] in {1,6,8,3,7,4,2,5} \draw[thick] (20+\c+0.5,1.5+\r-0.5) circle (0.3);
\end{tikzpicture}

\smallskip
{\small Figur 1.}
\end{center}

Das was Sie über eine Vorausbestimmung der Gesamtzahl der Auflösungen unter den beiden Voraussetzungen\par
\indent 1\SourceUncertain{)}{} dass es, wenn zwei Königinnen in der ersten u[nd] zweiten Verticalreihen auf zulässige Art placirt sind, immer eine, und\par
\indent 2) \textls[120]{nur} Eine Art gebe, die übrigen 6 zu placiren,\par
\noindent sagen, nemlich, da diese Stellungen in den beiden ersten Reihen auf 42 Arten geschehen können oder, wenn man jedesmahl das Spiegelbild ausschliesst, auf 21 Arten, dass es dann \(8\times21=168\) Auflösungen geben müsse,\par
\noindent kann ich nicht gelten lassen, sondern es würden, \textls[120]{falls} jene 2 Voraussetzungen richtig wären, mit jenen 42 Arten \textls[120]{alle} Auflösungen erschöpft sein.
\clearpage\SourceLeaf{31}\HistoricalHead{24}{L}{VARIA.}
Beide Voraussetzungen treffen aber nicht zu.

Die erste nicht, da es Anfangsstellungen gibt, wie in Nro. 4, deren Vervollständigung unmöglich ist. (Es wäre übrigens irrig zu glauben, die Königin dürfe auf keinem Eckfelde stehen; die Nro. 5 beweiset das Gegentheil, ebenso Nro. 6.)

Die zweite nicht. Denn es gibt bestimmte Besetzungen der beiden ersten Vertikalreihen, welche \textls[120]{mehrere} Ergänzungen der übrigen zulassen. Ein merkwürdiges Beispiel enthalten die Auflösungen 2 und 3, wo nicht bloss die beiden ersten Verticalreihen, sondern zugleich die 3te, 6te und 7te auf \textls[120]{gleiche} Weise besetzt sind. Ich könnte noch ein zweites ganz ähnliches Beispiel hinzufügen[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vielleicht sind die Lösungen 3\ 5\ 2\ 8\ 1\ 7\ 4\ 6\newline\hspace*{\fill}und 3\ 5\ 8\ 4\ 1\ 7\ 2\ 6 gemeint, die auch in nicht weniger als fünf Vertikalreihen übereinstimmende Besetzung haben.]}\endgroup].

Das Merkwürdigste aber, was ich noch zu berichten habe, ist, dass der Aussteller der Aufgabe (ein gewisser Dr. \textsc{Nau[c]k} irgendwo in Thüringen) in Nro. 377 der Illustrirten Zeitung vom 21. September selbst seine früher gegebene Zahl 60 widerrufen und sie auf 92 gesetzt hat, die er auch alle hat abdrucken lassen. Es gibt nemlich 11 nicht symmetrische (à 8 Variatt.) und Eine symmetrische (à 4 Var.). Ich schreibe Ihnen die 12 wesentlich verschiedenen hier her. Sie bemerken leicht, dass die Zahlen bloss die Numerirung der Horizontalreihen sind, in welche die Königin in den auf einander folgenden Verticalreihen zu placiren ist:
\begin{center}
\begin{tabular}{r@{\qquad}*{8}{c}@{\quad}l}
(1) & 1 & 5 & 8 & 6 & 3 & 7 & 2 & 4 & ist obiges Nro. 5\\
(2) & 1 & 6 & 8 & 3 & 7 & 4 & 2 & 5 & ist obiges Nro. 6\\
(3) & 2 & 4 & 6 & 8 & 3 & 1 & 7 & 5 & \\
(4) & 2 & 5 & 7 & 1 & 3 & 8 & 6 & 4 & ist obiges Nro. 3\\
(5) & 2 & 5 & 7 & 4 & 1 & 8 & 6 & 3 & ist obiges Nro. 2\\
(6) & 2 & 6 & 1 & 7 & 4 & 8 & 3 & 5 & \\
(7) & 2 & 6 & 8 & 3 & 1 & 4 & 7 & 5 & \\
(8) & 2 & 7 & 3 & 6 & 8 & 5 & 1 & 4 & \\
(9) & 2 & 7 & 5 & 8 & 1 & 4 & 6 & 3 & \\
(10) & 3 & 5 & 2 & 8 & 1 & 7 & 4 & 6 & ist obiges Nro. 1\\
(11) & 3 & 5 & 8 & 4 & 1 & 7 & 2 & 6 & \\
(12) & 3 & 6 & 2 & 5 & 8 & 1 & 7 & 4 & \\
\end{tabular}
\end{center}
\clearpage\SourceLeaf{32}\HistoricalHead{25}{R}{ACHTKÖNIGINNENPROBLEM.}\HistoricalFoot{XII.}{4}
Herr \textsc{Nauck} behauptet nun, dass es ausser den 92 (wovon diese 12 der Kern sind) weiter keine gebe, da er aber nicht angiebt, auf \textls[120]{welche Weise} er sich die Gewissheit verschafft hat, so kann man, da er früher irrig 60 angab, wol einstweilen noch zweifeln. Schwer ist es übrigens nicht, durch ein \textls[120]{methodisches} Tatonniren sich diese Gewissheit zu verschaffen, wenn man 1 oder ein Paar Stunden daran wenden will. Auf einem präparirten Quadratnetz (am besten wohl, wenn man auf einer Schiefertafel die Linien etwas tief einritzt, und die \(\bigcirc\) Zeichen mit Stift, also leicht auszulöschen, einschreibt) kann man die erforderlichen Versuche leicht durchmachen. Ohne Tafel können auch die blossen Zahlen dazu dienen, woneben ich folgendes bemerke.

Die Aufgabe lässt sich so aussprechen. Man soll die 8 Zahlen 1. 2. 3. 4. 5. 6. 7. 8 in eine solche Ordnung bringen, dass

1) wenn man der geordneten Reihe nach sie resp. um 1. 2. 3. 4. 5. 6. 7. 8 vergrössert, lauter ungleiche Summen hervorgehen;

2) dass auch, wenn man der Reihe nach 8. 7. 6. 5. 4. 3. 2. 1 addirt, lauter ungleiche Summen erscheinen.

Es sind z. B. diese Summen bei Auflösung 1:

2. 7. 11. 10. 8. 13. 9. 12 oder geord[net] 2. 7. 8. 9. 10. 11. 12. 13, alle ungleich;

und 9. 12. 14. 11. 7. 10. 4. 5 oder geordnet 4. 5. 7. 9. 10. 11. 12. 14, alle ungleich

Das Tatonniren ist nun sehr leicht. Z. B. ich versuche den Anfang
\begin{center}1.\ 3.\ .\ .\ .\ .\ .\ .\end{center}
\noindent zu completiren. Vermöge jener zwei Bedingungen wird in der dritten Reihe nicht 2 und nicht 4 stehen dürfen, also nur 5. 6. 7 oder 8. Es müssen also die Anfänge

\medskip\noindent\(\left.\begin{tabular}{@{}l@{}}1.\ 3.\ 5.\ .\ .\ .\\ 1.\ 3.\ 6.\ .\ .\ .\\ 1.\ 3.\ 7.\ .\ .\ .\\ 1.\ 3.\ 8.\ .\ .\ .\end{tabular}\right\}\)\hspace{.6em}\parbox[c]{.74\textwidth}{durchprobirt werden. Ich fange an mit 1. 3. 5. Vermöge jener Bedingungen darf am 4\,ten Platz nicht 4 und nicht 6 stehen. Es bleiben also bloss übrig 2. 7. 8 oder es sind durch-}

\noindent zuprobiren die Anfänge:

\medskip\noindent\(\left.\begin{tabular}{@{}l@{}}1.\ 3.\ 5.\ 2\\ 1.\ 3.\ 5.\ 7\\ 1.\ 3.\ 5.\ 8\end{tabular}\right\}\)\hspace{.6em}\parbox[c]{.78\textwidth}{Ich fange wieder an mit 1. 3. 5. 2, wo in Folge jener Bedingungen am 5. Platz nicht stehen dürfen 6 und 7.}
\clearpage\SourceLeaf{33}\HistoricalHead{26}{L}{VARIA.}
Es bleiben also bloss die Anfänge:

\noindent\hspace*{\parindent}\(\left.\begin{tabular}{@{}l@{}}1. 3. 5. 2. 4[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup]\\\llap{und }1. 3. 5. 2. 8\end{tabular}\right\}\)\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Hier bei \textsc{Gauss} versehentlich 6 statt 4.]}\endgroup\ Die Berücksichtigung obiger Bedingungen ergibt, dass bei dem Anfange 1. 3. 5. 2. 4[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup] auf dem 6. Platz 6[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Hier bei \textsc{Gauss} demzufolge 4 statt 6.]}\endgroup] 7. 8 nicht stehen dürfen. Es fällt also dieser Anfang weg. Eben so darf auch für Anfang 1. 3. 5. 2. 8 auf dem 6. Platz weder 4 noch 6 noch 7 stehen. Es fällt also auch dieser Anfang weg. Der Anfang 1. 3. 5. 2 ist also überhaupt unzulässig. Eben so verfährt man mit 1. 3. 5. 7 und 1. 3. 5. 8, die beide sich als unzulässig ausweisen. Es ist folglich überhaupt der Anfang 1. 3. 5 unzulässig und man wird ebenso 1. 3. 6; 1. 3. 7; 1. 3. 8 durchprobiren.

Auf einem schicklich präparirten Quadratnetz gehen die Tatonnements schneller. Sobald Ein Platz besetzt wird, etwa mit einem \(\oplus\), fallen schon von allen übrigen 63 Plätzen viele aus, die durch ein Zeichen \(\bigcirc\) als cassirt betrachtet werden. Besetzt man von den übrigen einen zweiten, so fallen wieder eine grosse Menge aus, und man gelangt bald dahin. entweder alle Plätze theils mit \(\oplus\), theils mit \(\bigcirc\) besetzt zu finden, oder zu einer wahren Auflösung zu gelangen.

Es liesse sich leicht über diese Gegenstände noch 1 oder ein Paar Bogen vollschreiben, aber man muss aufzuhören wissen. Am elegantesten ist es, die Sachen so einzukleiden, dass sie den \textls[120]{complexen Zahlen} angehören. Es heisst dann, man soll 8 verschiedene complexe Zahlen finden \(a+bi\), so dass

1) sowohl \(a\) als \(b\) eine der 8 reellen positiven Zahlen 1. 2. 3. 4. 5. 6. 7. 8 bedeutet,

2) dass jeder Werth von \(a\) nur Einmahl vorkommt, und eben so jeder Werth von \(b\),

3) dass die Werthe, welche \(a+b\) bei jeder jener complexen Zahlen erhält, ungleich sind,

4) dass ebenso die acht Werthe von \(a-b\) ungleich sind.

Es lässt sich dann der Zusammenhang der 8 zusammengehörigen Auflösungen zierlich so vorstellen:
\clearpage\SourceLeaf{34}\HistoricalHead{27}{R}{ACHTKÖNIGINNENPROBLEM.}\HistoricalFoot{}{4*}
\[
\begin{array}{@{}c@{\;}l@{\qquad\qquad}l@{}}
 & & \hphantom{9-a+{}}\text{Spiegelbilder}\\[2pt]
\begin{array}{c}\text{durch Stellung}\\ \text{auf die 4 Quadrat-}\\ \text{seiten}\end{array}
& \left\{\begin{array}{@{}l@{}}
\phantom{9-{}}a+\phantom{(9-{})}bi\\
\phantom{9-{}}b+(9-a\SourceUncertain{)}{})i\\
9-a+(9-b)i\\
9-b+\phantom{(9-{})}ai
\end{array}\right.
& \begin{array}{@{}l@{}}
\phantom{9-{}}a+(9-b)i\\
\phantom{9-{}}b+\phantom{(9-{})}ai\\
9-a+\phantom{(9-{})}bi\\
9-b+(9-a)i
\end{array}
\end{array}
\]
\noindent Noch eleganter ist\SourceUncertain{,}{.} wenn man für \(a\) und \(b\) nicht die reellen positiven, sondern die ungeraden positiven und negativen \(-7\)\SourceUncertain{,}{.} \(-5\), \(-3\), \(-1\), \(+1\), \(+3\), \(+5\), \(+7\) wählt, in diesem Fall sind die 8 Variationen
\[
\begin{array}{r|r}
a+bi & a-bi\\
b-ai & b+ai\\
-a-bi & -a+bi\\
-b+ai & -b-ai.
\end{array}
\]
\noindent Man kann auch sagen, ist Eine der complexen Zahlen \(n\), ihre Adjuncte \(n'\), so sind alle 8 Variationen

\medskip
\noindent\begin{minipage}[t]{.27\linewidth}
\hfill\(\begin{array}[t]{r@{\qquad}r}
n & n'\\
in & in'\\
-n & -n'\\
-in & -in'
\end{array}\)\hspace*{1em}
\end{minipage}\hfill\begin{minipage}[t]{.69\linewidth}
Vergl. \textit{Theoria Residuorum Biquadraticorum}, Comm. secunda art. 31 [\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup], der vollkommen verständlich ist, auch wenn man nicht das geringste von biquadratischen Resten weiss.
\end{minipage}
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Werke II, S. 102/103.]}\endgroup

\medskip
Ich habe noch zu erinnern, dass die specielle Aufgabe, wo \(B4\), \(D5\) besetzt werden sollen, \textls[120]{zwei} Auflösungen zulässt, die aus Nro. 5 und 11 folgen (von denen man nur die Spiegelbilder zu nehmen braucht), die erstere war die, die ich übersehen hatte.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .

\bigskip\bigskip
\begin{center}BEMERKUNGEN.\end{center}
\begingroup\small
Das »Achtköniginnenproblem«, das Problem der Aufstellung von acht sich gegenseitig nicht schlagenden Königinnen auf dem Schachbrett, wurde zum ersten Male im Jahre 1848 in der von der Berliner Schachgesellschaft herausgegebenen »Schachzeitung« (Bd. III, S. 363) von einem ungenannten »Schachfreund« --- d. i. \textsc{Max Bezzel} in Ansbach\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{Nach \textsc{Max Lange}, \textit{Handbuch der Schachaufgaben}, Leipzig 1862, S. 30, Anm. 6.}\endgroup{} --- gestellt. Diese Fragestellung rief jedoch damals nur zwei spezielle Lösungen (ebda., Bd. IV, 1849, S. 40) hervor und erweckte also dem Problem kein grösseres Interesse.

Von neuem, und vermutlich ohne alle Kenntnis des früheren Vorkommnisses, stellte dann zwei Jahre später (1850) Dr. \textsc{Nauck} in Schleusingen dasselbe Problem auf, und zwar in der »Illustrierten Zeitung« (14. Bd., Nr. 361, 1. Juni 1850, S. 352), wo die »in das Gebiet der Mathematik fallende Aufgabe« nun einem wesentlich grösseren Leserkreise, darunter auch \textsc{Gauss}, zu Gesicht kam. Mit lebhaftem Eifer be-\par
\endgroup
\clearpage\SourceLeaf{35}\HistoricalHead{28}{L}{VARIA.}
\noindent teiligten sich die Leser an der Lösung der Aufgabe. Freilich, die vollständige Reihe aller 92 Lösungen gab nur \textls[120]{ein} Leser, ein Blindgeborner, an (s. ebda, Bd. 15, Nr. 378 v. 28. Sept. 1850, S. 207). Alle diese 92 Lösungen gab schon vorher \textsc{Nauck} selbst in Nr. 377 (Bd. 15, 21. Sept. 1850, S. 182), während er bei Stellung der Aufgabe nur 60 Lösungen besessen hatte. — Weiteres über die Literatur des Problems s. bei W. \textsc{Ahrens}, \textit{Mathematische Unterhaltungen und Spiele}, Bd. I, 3. Aufl. 1921, S. 212.

Eine Ausdehnung der Fragestellung auf andere Schachbretter von \(n^2\) Feldern (\(n=4\), 5, 6, 7, 9, 10, 11, 12 .\ .\ .) liegt nahe, und für die angegebenen, kleineren Werte von \(n\) sind die Lösungen ermittelt (siehe \textsc{Ahrens}, a. a. O., S. 225 ff.).

Über die acht, durch Drehungen und Spiegelungen ineinander übergehenden »Variationen« einer Lösung, von denen \textsc{Gauss} im zweiten seiner Briefe spricht und die sich unter besonderen Symmetrieverhältnissen auf 4, 2 oder 1 »reduzieren« könnten oder können, sei noch folgendes bemerkt: Eine Reduktion auf 1 kann freilich — nach Art der »Bedingungen der Aufgabe« — tatsächlich nicht vorkommen. Vielmehr muss die \textls[120]{Spiegelung} zu jeder Lösung immer eine weitere, davon verschiedene \SourceUncertain{Losung}{Lösung} hinzuliefern (\textsc{Ahrens}, a.\,a.\,O., S. 222 und 249). Auch eine Reduktion der 8 »Variationen« auf nur 2 ist im Falle des \textls[120]{gewöhnlichen} Schachbretts — und nur diesen Fall betrachtet \textsc{Gauss} ja — nicht möglich. Dagegen gibt es für andere quadratische Bretter solche »doppelt-symmetrische« Lösungen, wie man diese \SourceUncertain{Losungen}{Lösungen} mit der »Variationen«-Zahl 2 nennen \SourceUncertain{konnte}{könnte}, sehr wohl, so beispielsweise bereits für \(n=4\) und \(n=5\) und vielleicht überhaupt für jedes \(n\equiv\genfrac{}{}{0pt}{}{1}{0}\) mod 4, ausgenommen \(n=8\) und \(n=9\) (vgl. \textsc{Ahrens}, a. a. O., S. 250/251); über die Existenz »doppelt-symmetrischer« Lösungen s. insbesondre auch die Abhandlung von G. \textsc{Pólya} bei \textsc{Ahrens}, a.\,a. O., Bd. II (2. Aufl.), S. 370 ff.

Die Ausführungen von \textsc{Gauss} in dem dritten seiner Briefe dienen zu einem Teil der Widerlegung und Berichtigung der vorhergegangenen, wenig durchdachten Entwicklungen \textsc{Schumachers}. Dieser Teil des \textsc{Gauss}schen Briefes bedarf irgendwelcher Zusätze nicht; dagegen sei zu den sonstigen, bedeutsameren Ausführungen von \textsc{Gauss} in diesem Briefe folgendes bemerkt: Bekanntlich stellt die Gangart der Königin im Schachspiel eine Vereinigung von »Turm«- und von »Läufer«\,-\,Gangart dar. Sollen also die Forderungen unseres Problems erfüllt sein, so muss sowohl der »Turm«-, wie der »Läufer«-Angriff ausgeschaltet sein. In den \textsc{Gauss}schen Problemansatz (S. 25) — in die Schreibweise 1.\ 2.\ 3.\ 4.\ 5.\ 6.\ 7.\ 8 — ist nun bereits die Unmöglichkeit eines »Turm«-Angriffs hineingelegt, und es kann sich daher für \textsc{Gauss} nur noch darum handeln, auch den »Läufer«-Angriff auszuschalten, für den er ein arithmetisches Kriterium gibt. Eine invers-korrespondierende Methode, bei der also durch die Wahl der Bezeichnungen der »Läufer«-Angriff ausgeschlossen ist und bei der das Verfahren nun dazu dient, auch alle Fälle von »Turm«-Angriff auszuscheiden, gab S. \textsc{Günther} (»\textit{Zur mathem. Theorie des Schachbretts}«, Arch. f. Math. u. Phys. 56, 1874, S. 281—292).

Schliesslich noch ein Wort über die von \textsc{Gauss} für die Zwecke dieses Problems gewählte Feldernotation: \(a+bi\) usw.! »Wie gern er [\textsc{Gauss}] mit dem »\(i\)« arbeitete«, so sagt \textsc{Stäckel}\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{P. \textsc{Stäckel}, \textit{C. F. \textsc{Gauss} als Geometer}, Werke X, 2 Abh. IV, S. 69.}\endgroup, »zeigt übrigens auch sein Ansatz für das Problem der acht Königinnen, bei dem die Felder des Schachbrettes mit den Zahlen \(a+ib\) (\(a\), \(b=1\), 2 .\ .\ ., 8) bezeichnet werden«. Es ist im grunde allerdings ziemlich nebensächlich, ob man sich unter dem »\(i\)« dieser \textsc{Gauss}schen Bezeichnung die imaginäre Einheit oder nur ein Symbol zur Scheidung von »Zeilen«- und »Spalten«-Notation vorstellt. Auf jeden Fall aber ist \textsc{Gauss}' Bezeichnung, wie er selbst sagt, »elegant« und auch geeignet, in manchen Spezialuntersuchungen wertvolle Dienste zu leisten (s. \textsc{Ahrens}, a. a. O., Bd. I, S. 221, und Bd. II, 2. Aufl., S. 349).

Die obigen Figuren 3, 4 weichen insofern von \textsc{Gauss}' eigenhändigen Skizzen ab, als \textsc{Gauss} die Stellungen der Königinnen in den Eckpunkten eines quadratischen Gitters markiert, während sie hier in üblicher Weise in die Felder eines Schachbretts eingezeichnet wurden.\hfill\textsc{Ahrens}.

\begin{center}\rule{.3\textwidth}{.4pt}\end{center}
\clearpage\endgroup

%% ---- begin parts/varia_06_interpolation_036_038a.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{36}\begingroup\NoSourceHead
\pdfbookmark[0]{6. Interpolationsmethode für halbe Intervalle des Arguments.}{orig-div-varia_06_interpolation_036_038a-0}\hypertarget{orig-div-varia_06_interpolation_036_038a-0}{}\zlabel{orig-div-varia_06_interpolation_036_038a-0}\begin{center}\large\textbf{6. Interpolationsmethode für halbe Intervalle des Arguments[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vergl. hierzu den Aufsatz \textit{Über Interpolation} von J. F. \textsc{Encke} im Jahrgang 1830 des Berliner Astronomischen Jahrbuchs, Gesammelte mathematische und astronomische Abhandlungen von J. F. \textsc{Encke}, I, Berlin 1888, S. 1---20, von dem der Verfasser in einer Fussnote (a. a. O., S. 1) folgendes sagt: »Der folgende Aufsatz ist aus den Vorlesungen entlehnt, die ich im Jahre 1812 bei dem Herrn Hofrath \textsc{Gauss} zu hören das Glück hatte. In dem ganzen Gange der Entwickelung bin ich, so viel die Erinnerung gestattete, dem Vortrag meines hochgeehrten Lehrers gefolgt.\ .\ .\ .«]}\endgroup].}\end{center}
\begin{center}Von \textsc{Gauss}.\end{center}
\begin{center}\rule{.6\textwidth}{.4pt}\end{center}
\begin{center}\small[Sammlung von Hülfstafeln, herausgegeben im Jahre 1822 von H. C. \textsc{Schumacher},\\
neu herausgegeben und vermehrt von \SourceUncertain{G. H. L.}{G. H L.} \textsc{Warnstorff}, Altona 1845, Seite 133.]\end{center}
\begin{center}\rule{.6\textwidth}{.4pt}\end{center}
\indent Diese bei Berechnung von Tafeln, Ephemeriden u.s.w. sehr bequeme Methode\SourceUncertain{,}{.} bei der man nur die geraden Differenzen braucht, lässt sich nach folgendem Schema leicht übersehen

\begin{center}
\begin{tabular}{c|c|c|c|c|c|c|c|c}
\hline
Argument & Function & 1. Diff. & 2. Diff. & 3. Diff. & 4. Diff. & 5. Diff. & 6. Diff. & \\
\hline
\(*\) & \(*\) & & & & & & & \\
& & \(*\) & & & & & & \\
\(*\) & \(*\) & & \(*\) & & & & & \\
& & \(*\) & & \(*\) & & & & \\
\(*\) & \(*\) & & \(*\) & & \(*\) & & & \\
& & \(*\) & & \(*\) & & \(*\) & & \\
\(p\) & \(a\) & & \(b\) & & \(c\) & & \(d\) & \\
& & \(*\) & & \(*\) & & \(*\) & & u.s.w. \\
\(p+\delta\) & \(a'\) & & \(b'\) & & \(c'\) & & \(d'\) & \\
& & \(*\) & & \(*\) & & \(*\) & & \\
\(*\) & \(*\) & & \(*\) & & \(*\) & & & \\
& & \(*\) & & \(*\) & & & & \\
\(*\) & \(*\) & & \(*\) & & & & & \\
& & \(*\) & & & & & & \\
\(*\) & \(*\) & & & & & & & \\
\end{tabular}
\end{center}

\noindent Es gehört dann zu dem Argumente \(p+\tfrac{1}{2}\delta\) der Werth der Function
\[
\tfrac{1}{2}\left((a+a')-\tfrac{1}{8}(b+b')+\tfrac{1}{8}\cdot\tfrac{3}{16}(c+c')-\tfrac{1}{8}\cdot\tfrac{3}{16}\cdot\tfrac{5}{24}(d+d')+\cdots\right)
\]
\clearpage\endgroup
\clearpage\SourceLeaf{37}\HistoricalHead{30}{L}{VARIA.}
Das Gesetz des Fortschreitens ist von selbst klar. Es versteht sich, dass die Zeichen der betreffenden Grössen gehörig beachtet werden müssen. Zur numerischen Berechnung ist es vortheilhafter, die Formel in diese Gestalt zu setzen
\[
\tfrac{1}{2}\,(a+a'-\tfrac{1}{8}\,(b+b'-\tfrac{\SourceUncertain{3}{8}}{16}\,(c+c'-\tfrac{5}{24}\,(d+d'+\ \text{u.s.w.}
\]
\noindent und indem man mit den letzten Differenzen die vorletzten und so weiter mit den folgenden die unmittelbar vorhergehenden corrigirt, die Rechnung von hinten anzufangen.

Ein Beispiel wird dies deutlicher zeigen. Man sucht, wenn die 10-stelligen Logarithmen der Sinus für ganze Grade gegeben sind, den log sin \(30^0\,30'\)

\medskip
\noindent{\small\GaussNewcommand{\arraystretch}{1.15}%
\adjustbox{max width=\linewidth}{\begin{tabular}{@{}l|r|r|r|r|r|r|r@{}}
\hline
Argument & log sin & 1. Differenz & 2. Differenz & 3. Diff. & 4. Diff. & 5. Diff. & 6. Diff.\\[4pt]
\(27^0\,0'\) & \(9{,}657\,0467\,649\) & & & & & & \\
& & \(+\,14\,5625\,260\) & & & & & \\
\(28\ \ 0\) & \(9{,}671\,6092\,909\) & & \(-\,6005\,878\) & & & & \\
& & \(+\,13\,9619\,382\) & & \(+\,374\,248\) & & & \\
\(29\ \ 0\) & \(9{,}685\,5712\,291\) & & \(5631\,630\) & & \(-\,37\,052\) & & \\
& & \(+\,13\,3987\,752\) & & \(337\,196\) & & \(-\,4688\) & \\
\(30\ \ 0\) & \(\ast9{,}698\,9700\,043\) & & \(\ast5294\,434\) & & \(\ast32364\) & & \(\ast\,-\,722\)\\
& & \(+\,12\,8693\,318\) & & \(304\,832\) & & \(3966\) & \\
\(31\ \ 0\) & \(\ast9{,}711\,8393\,361\) & & \(\ast4989\,602\) & & \(\ast28378\) & & \(\ast\,-\,594\)\\
& & \(+\,12\,3703\,716\) & & \(276\,454\) & & \(+\,3372\) & \\
\(32\ \ 0\) & \(9{,}724\,2097\,077\) & & \(4713\,148\) & & \(-\,25\,006\) & & \\
& & \(+\,11\,8990\,568\) & & \(+\,251\,448\) & & & \\
\(33\ \ 0\) & \(9{,}736\,1087\,645\) & & \(-\,4461\,700\) & & & & \\
& & \(+\,11\,4528\,868\) & & & & & \\
\(34\ \ 0\) & \(9{,}747\,5616\,513\) & & & & & & \\
\end{tabular}}}
\medskip

\noindent Die Rechnung sieht dann so aus, wie man mit der Feder in der Hand leicht versteht:
\[
\begin{array}{r@{\qquad}r@{\qquad}r@{\qquad}r}
-\,1316 & -\,60\,742 & -\,1\,0284\,036 & 19{,}410\,8093\,404\\
& +\hspace{2em}274 & +\hspace{2em}11\,338 & +\hspace{3em}1284\,088\\
\cline{2-4}
& -\,60\,468 & -\,1\,0272\,698 & 19{,}410\,9377\,492\\
& & & 9{,}705\,4688\,746\\
\multicolumn{3}{r}{\text{Die Tafeln geben .\ .\ .}} & 9{,}705\,4688\,745.
\end{array}
\]
\clearpage\SourceLeaf{38}\HistoricalHead{31}{R}{INTERPOLATION. MECHANISCHE QUADRATUR.}
Die Zwischenrechnung, nämlich \({}^{5}\!/\!_{24}\cdot1316=274\), \({}^{3}\!/\!_{16}\cdot60468=11338\), \({}^{1}\!/\!_{8}\cdot10272698=1284087\), macht man auf einem besonderen Papiere. Statt der letzten, am nächsten kommenden Zahl ist 1284088 gesetzt, weil sonst eine ungerade Summe kommen würde, und man bei dem Halbiren zwischen \SourceUncertain{9,7054688745}{9.7054688745} und 9,7054688746 zu wählen hätte.

\bigskip\bigskip
\clearpage\endgroup

%% ---- begin parts/varia_07_mechanische_quadratur_038b_039.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{orig-native-38b}{}\HistoricalHead{31}{R}{INTERPOLATION. MECHANISCHE QUADRATUR.}
\pdfbookmark[0]{7. Mechanische Quadratur.}{orig-div-varia_07_mechanische_quadratur_038b_039-0}\hypertarget{orig-div-varia_07_mechanische_quadratur_038b_039-0}{}\zlabel{orig-div-varia_07_mechanische_quadratur_038b_039-0}\begin{center}\textbf{7. Mechanische Quadratur}[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vergl. hierzu die Aufsätze \textit{Über mechanische Quadratur} (1837) und \textit{Über die Cotesischen Integrations-Faktoren} (1863) von J. F. \textsc{Encke} im Berliner Astronomischen Jahrbuch, Gesammelte Abhandlungen von J. F. \textsc{Encke}, I, S. 21—60, bezw. 100—124, deren erster von dem Verfasser mit folgenden Worten eingeleitet wird (a. a. O., S. 21, Fussnote): »Bei meinem Aufenthalt in Göttingen im Jahre 1812 übertrug mir Herr Hofrath \textsc{Gauss} die Berechnung der speciellen Störungen der Pallas, und leitete mir zu diesem Behufe seine Methoden und Formeln ab, deren er seit längerer Zeit sich bedient hatte. Er hatte damals die Absicht, selbst etwas über diesen Gegenstand bekannt zu machen und behielt sich diese Erläuterung vor. Jetzt wo leider die Aussicht auf ein eigenes Werk von \textsc{Gauss}, wegen seiner vielfachen andern wichtigen Untersuchungen, so gut wie verschwunden scheint, hat er es mir gestattet, das was ich aus seinen Vorträgen für die nachherige häufige Anwendung auf Cometen und kleine Planeten benutzt habe, hier zu publiciren. . . .«]}\endgroup].\end{center}
\begin{center}\small[Briefwechsel zwischen \textsc{Gauss} und \textsc{Bessel}, Berlin 1885, S. 228, 230.]\end{center}

\begin{center}\textsc{Bessel} an \textsc{Gauss}.\quad Königsberg, 10. Januar 1816.\end{center}
\noindent\hspace*{\parindent}\{. . . . Erlauben Sie mir eine Frage, lieber \textsc{Gauss}! — es ist klar, dass man durch die \textsc{Cotes}ischen Formeln immer mehr Genauigkeit erhält, je mehr Ordinaten man zwischen \textls[120]{zwei gegebenen} annimmt; — dieses findet aber nicht immer statt, wenn die äusseren, durch die Vermehrung der Anzahl der zwischenliegenden, aus einanderrücken; — oder, wenn die Ordinaten einmahl bestimmte Intervalle haben, so wird es oft vortheilhafter sein, wenigere miteinander zu verbinden als mehrere. — Lässt sich dafür eine \textls[120]{bestimmte Regel} angeben? . . .\}

\bigskip
\begin{center}\textsc{Gauss} an \textsc{Bessel}.\quad Göttingen, 27. Januar 1816.\end{center}
\noindent\hspace*{\parindent}. . . . Das Integriren durch Näherung bei \textls[120]{bestimmten} Intervallen habe ich bei meinen ersten Störungsrechnungen über die Pallas immer in folgender
\clearpage\SourceLeaf{39}\HistoricalHead{32}{L}{VARIA.}
\noindent Form ausgeführt
\begin{center}
Differenzreihen\\[4pt]
\begin{tabular}{l|c|c|c|c|c|l}
\hline
\multicolumn{1}{l|}{} & I & II & III & IV & V & \\[10pt]
$\varphi(x-2)$ & & & & & & \\
 & $*$ & & & & & \\
$\varphi(x-1)$ & & $*$ & & & & \\
 & $*$ & & $*$ & & & \\
$\varphi x$ & & $*$ & & $*$ & & \\
 & $A$ & & $B$ & & $C$ & etc. \\
$\varphi(x+1)$ & & $*$ & & $*$ & & \\
 & $*$ & & $*$ & & & \\
$\varphi(x+2)$ & & & & & & \\
\end{tabular}
\end{center}
\begin{align*}
&\int\varphi x\,dx=fx\\
&f(x+\tfrac{1}{2})=\Sigma x+\frac{1}{24}A-\frac{17}{5760}B+\frac{367}{967\,680}C-\frac{27\,859}{464\,486\,400}D+\text{ etc.}
\end{align*}
In der Regel divergirt diese Reihe, wenn sie \textls[120]{weit} fortgesetzt wird; ich glaube, dass man aufhören muss, wenn die Divergenz anfängt; ich habe aber immer meine Intervalle so klein genommen, 50 Tage, dass ich mit \(\tfrac{1}{24}A\) schliessen, ja selbst dies Glied gewöhnlich vernachlässigen konnte. Die Coefficienten obiger Reihe findet man, wenn man 1 mit
\[
1-\frac{1}{6}\left(\frac{x}{2}\right)+\frac{3}{40}\left(\frac{x}{2}\right)^{2}-\frac{5}{112}\left(\frac{x}{2}\right)^{3}+\text{ etc.}
\]
\noindent dividirt; in diesem Divisor sind die Coeff[icienten] dieselben, wie in Arc.\ sin., den Wechsel der Zeichen abgerechnet.\ .\ .\ .\ .\ .
\clearpage\endgroup

%% ---- begin parts/varia_08_weidenbach_040_043.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{40}\NoSourceHead\HistoricalFoot{XII.}{5}
\pdfbookmark[0]{8. Zu den Weidenbachschen Tafeln für den Unterschied der Logarithmen von Summe und Differenz zweier Zahlen.}{orig-div-varia_08_weidenbach_040_043-0}\hypertarget{orig-div-varia_08_weidenbach_040_043-0}{}\zlabel{orig-div-varia_08_weidenbach_040_043-0}\begin{center}\textbf{\Large 8. Zu den Weidenbachschen Tafeln für den Unterschied der Logarithmen von Summe und Differenz zweier Zahlen.}\end{center}

\begin{center}[1.]\end{center}

\begin{center}\rule{.8\textwidth}{.4pt}\\[2pt]
{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} II, Altona 1861, S. 203.]}\\[-2pt]
\rule{.8\textwidth}{.4pt}\end{center}

\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 4. März 1829.\end{center}

Beigehend übersende ich Ihnen durch H[er]rn H[au]ptm[ann] \textsc{Olsen} eine kleine Tafel, die einer meiner Zuhörer, H[err] v. \textsc{Weidenbach}, auf meine Veranlassung mit grosser Sorgfalt berechnet hat. Sie ist ein Pendant zu meinen kleinen Tafeln für Logarithmen von Summen und Differenzen und in ihrer Art fast eben so nützlich. Die Tafel gibt für das Argument \(A=\log x\), daneben \(B=\log\frac{x+1}{x-1}\). Man berechnet also dadurch \(\log\frac{a+b}{a-b}\) durch \textls[120]{Eine} Aufschlagung, wenn \(a\) und \(b\) nur durch ihre Logarithmen gegeben sind, wo man sonst 4 oder 3 oder wenigstens (wenn man einen Hülfswinkel gebraucht) zwei Aufschlagungen nöthig hat. Ich brauche Ihnen nicht zu sagen, dass jenes Geschäft häufig vorkommt, bei Auflösung der ebenen Dreiecke, wo 2 Seiten und der Winkel dazwischen gegeben sind, allgemein bei Bestimmung von \(P\) und \(p\) aus zwei solchen Gleichungen:
\[
\begin{gathered}
p\sin(A+P)=a\\
p\sin(B+P)=b
\end{gathered}
\]
\noindent oder
\[
\begin{gathered}
p\cos(A+P)=a\\
p\cos(B+P)=b.
\end{gathered}
\]

Die Absicht der Zusendung ist, Sie zu fragen, ob Sie geneigt sind, diese kleine Tafel zu drucken, in welchem Fall sie Ihnen zu Diensten steht, ich, falls Sie es wünschen, auch noch ein Paar Worte zur Erklärung beifügen
\clearpage\SourceLeaf{41}\HistoricalHead{34}{L}{VARIA.}
\noindent kann, und bloss für mich und H[er]rn v. \textsc{Weidenbach} um einige Abdrücke auf starkem Papier bitte.

Wenn der Abdruck auf hohem Format geschieht, dass z. B. immer 40 Glieder in Eine Columne kommen, so werden Sie die dadurch nöthig werdende Abänderung dem Setzer leicht begreiflich machen können. Die Tafel ist \textls[120]{absolut complet}, da die Relation von \(A\) und \(B\) wechselseitig ist, so dass, was in der ersten Columne nicht steht, in der zweiten gesucht werden muss.

In entgegengesetztem Fall, dass Sie die Tafel nicht drucken können, erbitte ich sie mir zurück, da ich, bis sich eine andere Gelegenheit findet, die Bequemlichkeit ihres Gebrauchs nicht gern entbehren möchte, und nur das Eine Exemplar besitze.

Die 5te Ziffer wird überall die nächste sein. Die Tafel ist ursprünglich auf 7 Ziffern berechnet, und in den wenigen Fällen, wo dies nicht ausreichte, sogar 10 Ziffern befragt. . . . .

Titel könnte sein:

Tafel für den Unterschied der Logarithmen von Summe und Differenz zweier Zahlen, die nur durch ihre Logarithmen gegeben sind, berechnet von H. v. \textsc{Weidenbach}.

\vspace{4\baselineskip}
\begin{center}\rule{.3\textwidth}{.4pt}\end{center}
\clearpage\SourceLeaf{42}\HistoricalHead{35}{R}{ZU DEN WEIDENBACHSCHEN TAFELN.}\HistoricalFoot{}{5*}
\begin{center}[2.]\end{center}
\noindent{\small[S.~1]}\hfill{\large\textls[200]{TAFEL}}\hfill\null
\begin{center}
um den Logarithmen von \(\frac{x+1}{x-1}\) zu finden,\\
wenn der Logarithme von \(x\) gegeben ist,\\
von\\
Herrn v. \textsc{Weidenbach}\\
berechnet.\\
Mit einem Vorworte\\
von\\
Herrn Hofrath \textsc{Gauss}.\\[-.3\baselineskip]
\rule{6em}{.4pt}\\
Für die Astronomischen Nachrichten.\\[-.5\baselineskip]
{\tiny\rule[.5ex]{.3em}{.4pt}\hspace{.8em}\rule[.5ex]{.3em}{.4pt}}\\
COPENHAGEN,\\
Gedruckt bey dem Director J. \textsc{Hostrup Schultz}\\
königl. und Univers[itäts-]Buchdr[uckerei].\\
1829.
\end{center}
\noindent{\small[S.~3]}\quad Gegenwärtige Tafel ist das Seitenstück zu der zuerst im Jahre 1812 bekannt gemachten und seitdem oft wieder abgedruckten Tafel für die Logarithmen von Summen und Differenzen, und von einer fast eben so häufigen Brauchbarkeit. Der Zusammenhang der beiden Columnen ist der, dass, wenn die eine den Logarithmen von \(x\) darstellt, die andere den Logarithmen von \(\frac{x+1}{x-1}\) giebt. Diese Beziehung ist eine gegenseitige, und daher die Tafel absolut vollständig, indem man jeden positiven Logarithmen entweder in der einen oder andern Columne antrifft. Anstatt die Argumente mit 0.382 anfangen zu lassen, hätte man sie auch von 0 anfangen und mit 0.383 schliessen lassen können; die Tafel würde aber dann nicht so bequem für den Gebrauch ausgefallen sein.

Die Tafel ist von H[er]rn v. \textsc{Weidenbach} ursprünglich auf sieben Decimalen berechnet, um die fünfte auf eine halbe Einheit verbürgen zu können; in den Fällen, wo zu der Entscheidung selbst sieben Ziffern noch nicht zureichten, sind sogar noch mehrere zugezogen.
\clearpage\SourceLeaf{43}\HistoricalHead{36}{L}{VARIA.}
Man sieht leicht, dass eine Hauptanwendung der Tafel bei der so häufig vorkommenden Aufgabe Statt findet, wo zwei unbekannte Grössen \(p\), \(P\) durch zwei Gleichungen
\[
\begin{aligned}
p\cos\,(P+A)&=a\\
p\cos\,(P+B)&=b
\end{aligned}
\]
\noindent oder
\[
\begin{aligned}
p\sin\,(P+A)&=a\\
p\sin\,(P+B)&=b
\end{aligned}
\]
\noindent{\small[S.\,4]}\quad oder
\[
a\cos\,(P+A)=b\cos\,(P+B)=p
\]
\noindent oder
\[
a\sin\,(P+A)=b\sin\,(P+B)=p
\]
\noindent bestimmt werden sollen. Es gehört dahin der Fall der ebnen Trigonometrie, wo aus zwei Seiten eines Dreiecks \(a\), \(b\) und dem eingeschlossenen Winkel \(C\) die beiden andern Winkel \(A\), \(B\) bestimmt werden sollen, und wo man bekanntlich
\[
\frac{a+b}{a-b}\cdot\mathrm{tang}\,{}^{1}\!/\!{}_{2}\,C=\mathrm{tang}\,(B+{}^{1}\!/\!{}_{2}\,C)
\]
\noindent hat; indem man hier \(a\) die grössere gegebne Seite bedeuten lässt, giebt die Tafel, wenn man in sie mit \(\log a-\log b\) eingeht, ohne weiteres den Logarithmen von \(\frac{a+b}{a-b}\), wozu man sonst, wenn man erst \(a\) und \(b\) aus den Logarithmen berechnen wollte, vier Aufschlagungen, oder wenn man nach der Form
\[
\frac{\dfrac{a}{b}+1}{\dfrac{a}{b}-1}
\]
\noindent rechnete, drei, oder, wenn man den Hülfswinkel einführte, dessen Tangente \(\frac{a}{b}\) ist, doch zwei Aufschlagungen nöthig hätte. Beispiele in Zahlen hier beizufügen würde wohl überflüssig sein.
\begin{flushright}\textsc{Gauss}.\end{flushright}
\begin{center}\rule{.25\textwidth}{.4pt}\end{center}
\clearpage\endgroup

%% ---- begin parts/varia_09_numerisches_rechnen_044_055.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{44}\NoSourceHead
\pdfbookmark[0]{9. Praxis des numerischen Rechnens.}{orig-div-varia_09_numerisches_rechnen_044_055-0}\hypertarget{orig-div-varia_09_numerisches_rechnen_044_055-0}{}\zlabel{orig-div-varia_09_numerisches_rechnen_044_055-0}\begin{center}{\large\textbf{9.\ Praxis des numerischen Rechnens.}}\end{center}
\begin{center}\rule{\linewidth}{0.4pt}\\[2pt]{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} IV, Altona 1862, S. 44, 50, 315.]}\\[-4pt]\rule{\linewidth}{0.4pt}\end{center}

\bigskip
\begin{center}[1.]\end{center}
\begin{center}\textsc{Schumacher} an \textsc{Gauss}.\quad Altona, 13. November 1841.\end{center}
\{.\ .\ .\ .\ .\ Ein Curiosum muss ich noch hinzufügen. Ich sprach neulich mit \textsc{Lübsen} über Ihre bewunderswürdige Fertigkeit im numerischen Rechnen. Er gestand, dass diese Fertigkeit ihm ganz unbegreiflich sei, wenn Sie nicht eigene Vortheile dabei hätten. Auf meine Frage, welche Vortheile er meine, nannte er die — biquadratischen Reste. Es war dies kein Scherz, wie mitunter Personen witzig zu sein glauben, wenn sie irgend eine ungereimte Behauptung aus der Luft greifen, sondern sein voller Ernst.\ .\ .\ .\ .\ .\}

\bigskip\bigskip
\begin{center}[2.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, den 6. Januar 1842.\end{center}
.\ .\ .\ .\ .\ In einem früheren Briefe erwähnten Sie \textsc{Lübsens} Meinung von der mir zugeschriebenen Fertigkeit im numerischen Rechnen. Die biquadratischen Reste haben speciell betrachtet freilich \textls[120]{gar nichts} damit zu schaffen, aber meine jetzt fast 50jährigen Beschäftigungen mit der höhern Arithmetik überhaupt haben allerdings in so fern einen grossen Antheil daran, als dadurch von selbst vielerlei Zahlenrelationen in meinem Gedächtniss unwillkürlich hängen geblieben sind, die beim Rechnen oft zu Statten kommen. Z. B. solche Producte, wie \(13\times29=377\), \(19\times53=1007\) und dergl[eichen], schaue ich unmittelbar an, ohne mich zu besinnen, und bei andern, die sich aus solchen sogleich ableiten lassen, ist des Besinnens so wenig, dass ich mich desselben
\clearpage\SourceLeaf{45}\HistoricalHead{38}{L}{VARIA.}
\noindent kaum selbst bewusst werde. Übrigens habe ich niemahls Rechnungsfertigkeit absichtlich irgendwie \textls[120]{cultivirt}, sonst hätte sie sich ohne Zweifel viel weiter treiben lassen; ich lege darauf gar keinen Wert, ausser in so fern sie \textls[120]{Mittel}, nicht aber Zweck ist. . . . .

\bigskip\Needspace{13\baselineskip}
\begin{center}[3.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 3. October 1844.\end{center}
\indent . . . . für mich ist immer das Subtrahiren etwas bequemer, als das Addiren (beim Rechnen, auch mitunter in andern Dingen). Obgleich der Unterschied sehr gering ist, so steht er doch als Factum bei mir seit 50 Jahren fest: aber erst heute, da Sie sagen, dass es bei Ihnen umgekehrt sei, habe ich darüber nachgedacht, was wohl bei mir der Grund davon sein möge: Ich glaube es ist folgender. Ich bin gewohnt, wenn zwei übereinanderstehende Zahlen addirt oder subtrahirt werden sollen, \textls[120]{immer} die Summe oder die Differenz sogleich von der Linken zur Rechten niederzuschreiben. Allen meinen Schülern, die sich Rechnungsfertigkeit erwerben wollten, habe ich immer gleich Anfangs empfohlen, sich daran zu gewöhnen (was in \textls[120]{sehr} kurzer Zeit geschieht) und alle ohne Ausnahme haben es mir nachher sehr Dank gewusst. Der Vortheil davon besteht darin, dass jeder, der kein Jude ist, viel geläufiger und calligraphischer von der Linken nach der Rechten schreibt als umgekehrt, und auf ein zierliches Ziffernschreiben, und dass sie immer recht ordentlich unter einander und neben einander stehen, kommt ja sehr viel an.

Cela posé, beantwortet sich obige Frage nun so: Während man Summe oder Differenz von der Linken zur Rechten schreibt, muss man immer zugleich die folgenden Ziffern berücksichtigen, die beim Addiren nötig machen können, eine um 1 grössere, beim Subtrahiren eine um 1 kleinere Zahl zu schreiben. Diese \textls[120]{Berücksichtigung} wird nun zwar bald so mechanisch, dass man gar nicht daran denkt, immer aber bleibt \textls[120]{sie} beim Subtrahiren ein klein wenig einfacher als beim Addiren: z. B. wird Addirt

\medskip
\noindent\hspace*{8em}387\ .\ .\ .\\
\hspace*{8em}218\ .\ .\ .\ so kann die Summe sein 605 oder 606,
\clearpage\SourceLeaf{46}\HistoricalHead{39}{R}{PRAXIS DES NUMERISCHEN RECHNENS.}
\noindent wird subtrahirt, so kann die Differenz sein 169 oder 168; allein die Entscheidung hängt beim Subtrahiren nur von Gleichheit oder Ungleichheit der übereinanderstehenden folgenden Ziffern ab, beim Addiren aber, ob Summe der übereinanderstehenden die 9 überschreitet, und das erstere ist einfacher, als das andere. Mit Worten ausgedrückt\SourceUncertain{,}{.} würde die Ratio decidendi sein:

Beim Subtrahiren: wenn (von der betreffenden Stelle nach der rechten fortschreitend, und die übereinanderstehenden Ziffern immer als ein Paar bildend, betrachtet) --- \textls[120]{das erste ungleiche} Paar die grössere Ziffer \(\left|\begin{array}{@{}c@{}}\text{\scriptsize oben}\\[-3pt]\text{\scriptsize unten}\end{array}\right|\) hat, tritt \(\left|\begin{array}{@{}c@{}}\text{\scriptsize keine}\\[-3pt]\text{\scriptsize eine}\end{array}\right|\) Verminderung um eine Einheit ein.

Beim Addiren: wenn [für] das erste Paar, welches eine von 9 verschiedene Summe gibt, diese Summe \(\left|\begin{array}{@{}c@{}}\text{\scriptsize grösser}\\[-3pt]\text{\scriptsize kleiner}\end{array}\right|\) ist als 9, tritt \(\left|\begin{array}{@{}c@{}}\text{\scriptsize eine}\\[-3pt]\text{\scriptsize keine}\end{array}\right|\) Vergrösserung um eine Einheit ein.\ .\ .\ .\ .\ .

\bigskip\bigskip
\begin{center}\rule{.62\textwidth}{.4pt}\\[2pt]{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} III, Altona 1861, S. 382 ff.]}\\[-2pt]\rule{.62\textwidth}{.4pt}\end{center}
\begin{center}[4.]\end{center}
\begin{center}\textsc{Schumacher} an \textsc{Gauss}.\quad Junius 30. 1840.\end{center}
\SourceUncertain{[}{\{}.\ .\ .\ .\ Es war hier ein Kopfrechner \textsc{Dahse}, der mitunter auffallende Beweise seines Talents gab, mitunter aber auch sich bedeutend verrechnete, welches zu seinem Glücke seltener als das erste vorkam. Vorzüglich gerne zog er im Kopfe die fünfte (rationale) Wurzel aus, weil er bemerkt hatte, dass bei der fünften Potenz die Einheiten dieselben, als bei der Wurzel sind. Ich sah, dass bei unserm Zahlensystem die \((4n+1)\)te Potenz dieselben Einheiten als die Wurzel hat, ein Satz, von dem der seinige nur ein einzelner Fall (für \(n=1\)) ist. Lässt sich dies einfach beweisen?

Von Mathematik versteht er übrigens nichts, und \textsc{Petersen} hat sich vergeblich bemüht, ihm nur die ersten Elemente beizubringen. Jetzt ist er einem Hautboisten oder Unterofficier bei dem Hamburger Militair in die Hände gefallen, der mit ihm herumreiset und von seinen Kunststücken lebt, obgleich ich nicht recht begreife, warum die Leute Geld ausgeben, um ihn im Kopfe rechnen \textls[120]{zu sehen}. Wenn man aus glaubwürdigen Zeugnissen weiss, dass er es kann, so erfährt man durch die Exhibition nichts Neues. Man sieht einen
\clearpage\SourceLeaf{47}\HistoricalHead{40}{L}{VARIA.}
\noindent jungen Menschen mit einem einfältigen Gesichte, der nach einiger Zeit die verlangten Zahlen ausspricht.\ .\ .\ .\ .\}

\bigskip\Needspace{13\baselineskip}
\begin{center}[5.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 6. Julius 1840.\end{center}
.\ .\ .\ .\ Genügender kann ich Ihnen auf Ihre zweite Frage Antwort geben: 1) Wenn \(a\) eine durch 5 nicht theilbare ganze Zahl ist, so ist \(a^4\equiv1\) (mod. 5); dies wird bekanntlich gelesen \(a^4\) ist congruent 1 nach dem Modulus 5 und bedeutet (Vid. \S\ 1 der \textit{Disq. Ar.}), dass \(a^4-1\) durch 5 divisibel ist. Congruenz hat sehr grosse Analogie mit Gleichheit, und unzählige Sätze, die für Gleichsein gelten, gelten auch für congruent-sein. Also z. B., wenn \(a\equiv b\), \(c\equiv d\), so ist auch \(ac\equiv bd\), alles nach \textls[120]{einerlei} beliebigem Modulus. So mögen Sie obigen Satz \(a^4\equiv1\) (mod. 5) für ein \textls[120]{Factum} annehmen, welches bloss für \(a\equiv1,\ 2,\ 3,\ 4\) erkannt zu haben zureicht. Allgemeiner ist es ein concreter Fall von dem sogenannten \textsc{Fermat}schen Theorem (jetzt ein triviales ABC-Theorem), dass allgemein \(a^{p-1}\equiv1\) (mod.\,\(p\)), wenn \(p\) eine beliebige \textls[120]{Primzahl} und \(a\) durch \(p\) nicht theilbar ist.

2) Es ist also auch \(a^{4n}\equiv1\) (mod. 5), wenn \(n\) eine beliebige nicht negative ganze Zahl ist.

3) Daher auch \(a^{4n+1}\equiv a\) (mod. 5).

Alles dieses gilt für jedes \(a\), welches durch 5 nicht theilbar ist; offenbar gilt aber (3) auch für den Fall, wo \(a\) durch 5 theilbar ist, also allgemein für \textls[120]{alle} ganze Zahlen \(a\).

4) Offenbar ist auch \(a^k\equiv a\) (mod. 2), wenn \(a\) beliebige ganze Zahl und \(k\) positive ganze Zahl ist. Denn offenbar ist jede Potenz einer geraden Zahl gerade, einer ungeraden ungerade.

5) Wir haben also \(a^{4n+1}\equiv a\) \textls[120]{sowohl} nach mod. 5, \textls[120]{als} nach mod. 2, daraus nach einem andern ABC-Theorem,

6) \(a^{4n+1}\equiv a\) (auch mod. 10).

Nemlich \(a^{4n+1}-a\) ist jedesmal \textls[120]{sowohl} durch 5 \textls[120]{als} durch 2, mithin \textls[120]{auch} durch 10 theilbar.

Entschuldigen Sie diese Ausführlichkeit. Ich schliesse aus Ihrer Frage, dass Sie mit der höhern Arithmetik \textls[120]{ganz} unbekannt sind, und wünschte Ihnen
\clearpage\SourceLeaf{48}\HistoricalHead{41}{R}{PRAXIS DES NUMERISCHEN RECHNENS.}\HistoricalFoot{XII.}{6}
\tolerance=9999\emergencystretch=6em
\noindent nachzuweisen, dass in den ersten Theilen derselben nicht bloss \textls[120]{gar} \penalty0 \textls[120]{nichts} \textls[120]{abschreckendes}, sondern ohne alle Mühe die \textls[120]{Quelle} \penalty0 \textls[120]{mannigfaltigen} \penalty0 \textls[120]{Genusses} zu finden ist, wozu ich Sie gern einladen wollte. . . . .

\bigskip\bigskip
\begin{center}\rule{.8\textwidth}{.4pt}\\[1pt]{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} V, Altona 1863, S. 296 ff., S. 302.]}\\[-6pt]\rule{.8\textwidth}{.4pt}\end{center}

\begin{center}[6.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 10. April 1847.\end{center}
\noindent\hspace*{\parindent}. . . . . Was durch Briefe oder öffentliche Blätter [über \textsc{Dase}] zu meiner Kenntniss gekommen ist, enthält eigentlich noch gar kein Zeugniss \textls[120]{für} \penalty0 \textls[120]{eine} \penalty0 \textls[120]{ganz} \penalty0 \textls[120]{ausserordentliche} \penalty0 \textls[120]{Rechnensfertigkeit}. Man muss hier zwei Dinge unterscheiden; ein bedeutendes Zahlengedächtniss und eigentliche Rechnungsfertigkeit. Dies sind eigentlich zwei ganz von einander unabhängige Eigenschaften, die verbunden sein können, aber es nicht immer sind. Es kann einer ein sehr starkes Zahlengedächtniss haben, ohne gut rechnen zu können, wie z. B. der \textsc{Hirsch Dänemark}, auch ein anderer wandernder Jude, dessen Namen ich vergessen habe. Umgekehrt kann jemand eine superiöre Rechnensfertigkeit haben, ohne ein ungewöhnlich starkes Zahlengedächtniss. Das letztere besitzt H[er]r \textsc{Dase} ohne Zweifel im eminenten Grade; ich gestehe aber, dass ich darauf sehr wenig Werth legen kann. Rechnensfertigkeit kann nur danach taxirt werden, ob jemand \textls[120]{auf} \penalty0 \textls[120]{dem} \penalty0 \textls[120]{Papier} ebensoviel oder mehr leistet als andere. Ob dies bei H[er]rn \textsc{Dase} der Fall ist, weiss ich nicht; nur wenn er um zwei Zahlen, jede von 100 Ziffern, mit einander im Kopf zu multipliciren \(8\,{}^{3}\!/\!_{4}\) Stunden bedarf, so ist diess doch am Ende eine thörigte Zeitverschwendung, da ein einigermaassen geübter Rechner dasselbe auf dem Papier in \textls[120]{viel} kürzerer, in weniger als der halben Zeit würde leisten können. Als Beweis eines stupenden Zahlengedächtnisses --- aber hat man denn die \textls[120]{Richtigkeit} seiner Rechnung controllirt? --- ist allerdings jene Leistung etwas ausserordentliches; aber psychologisch recht interessant würde es erst dadurch werden können, wenn man sich ein ganz adäquates Bild von dem, was dabei in seinem Geiste vorgeht, machen könnte. Schwerlich wird der H[er]r \textsc{Dase} uns [die] dazu nöthige Erklärung geben können, worüber ich aber weit
\tolerance=1000\emergencystretch=3em
\clearpage\SourceLeaf{49}\HistoricalHead{42}{L}{VARIA.}
\noindent entfernt sein würde, ihm einen Vorwurf zu machen. Denn in der That, ich habe bei mir selbst manche Erfahrungen gemacht, die mir selbst räthselhaft bleiben. Eine davon ist folgende. Ich fange zuweilen, indem ich zu Fuss einen gewissen Weg mache, an, in Gedanken die Schritte zu zählen (beiläufig immer taktmässig zu gehen, so:
\begin{center}\begin{tabular}{@{}l@{\qquad\quad}l@{}}
eins eins eins eins eins & eins eins eins eins eins\\
zwei zwei zwei zwei zwei & \hspace*{6em}\&c.)
\end{tabular}\end{center}
\noindent So zähle ich fort bis hundert und fange dann wieder von 1 an. Aber alles dies thue ich, wenn es einmahl eingeleitet ist, \textls[120]{unbewusst} von selbst; ich denke an ganz andere Dinge, beachte allerlei mir auffallendes mit Aufmerksamkeit --- nur \textls[120]{sprechen} darf ich nicht dazwischen --- und nach einiger Zeit werde ich erst wieder gewahr, dass ich noch immer im Takt fortzähle z. B.
\begin{center}neun\textbar und\textbar sieb\textbar zig\textbar neun\textbar\quad und\textbar neun\textbar und\textbar sieb\textbar zig\end{center}
\noindent und immer richtig, natürlich aber ohne zu wissen, ob oder wie oft ich durch hundert gegangen bin.

Ähnliches gilt beim Secundenzählen (nur das hier nicht zehn---zehn vereinigt werden, sondern einfach bis sechzig gezählt wird); auch hier kann ich an ganz andere Dinge denken, beobachten, schreiben, auf und abgehen --- nur nicht \textls[120]{sprechen}! Übrigens hat, wenn ich nicht irre, diese Fertigkeit \textsc{Lalande} von jedem praktischen Astronomen verlangt, auch ohne das \textls[120]{Sprechen} auszuschliessen. \textbf{So} kann, wie gesagt, ich es \textls[120]{nicht}. Ich weiss auch Niemand, der es kann. Hier erwähne ich der Sache nur, weil das Zählen bei mir durchaus \textls[120]{unbewusst} sein kann.

\bigskip\Needspace{13\baselineskip}
\begin{center}[7.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 16. April 1847.\end{center}
In Nro. 589 der A[stronomischen] N[achrichten] führen Sie die Berechnung von \(\pi\), mein theuerster Freund, als Ihnen von \textsc{Dase} mitgetheilt an. Sie scheinen also nicht gewusst zu haben (was ich selbst auch erst heute bemerkt, oder nachdem ich es vielleicht früher vergessen, \textls[120]{wieder} bemerkt habe), dass das Resultat der \textsc{Dase}schen Rechnung schon vor mehrern Jahren gedruckt ist; lesen Sie nur
\clearpage\SourceLeaf{50}\HistoricalHead{43}{R}{PRAXIS DES NUMERISCHEN RECHNEMS.}\HistoricalFoot{}{6*}
\noindent gefälligst nach in \textsc{Crelles} Journal 27, S. 198. Da derselbe, wie dort bemerkt ist, auch in Wien mit seinen Productionen nicht einmahl seine Kosten gedeckt hat, so scheint dadurch meine Besorgniss, dass es in Göttingen eben so gehen werde[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{Dase} hatte die Absicht, Göttingen zu besuchen, um \textsc{Gauss} seine Aufwartung zu machen und sich dort hören zu lassen, siehe den Brief von \textsc{Schumacher} vom 7. April 1847.]}\endgroup], eine Bestätigung zu erhalten. Wenn es hier wenigstens \textls[120]{sehr wahrscheinlich} ist, dass seine Erwartung nicht befriedigt werden wird, so ist dagegen ein ähnlicher Erfolg in Beziehung auf seine andern Zwecke[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{\textsc{Gauss} sollte seinen Rat geben, wie \textsc{Dase} »grosse und wirklich nützliche Rechnungen machen« könne; Brief von \textsc{Schumacher} vom 13. April 1847.]}\endgroup] \textls[120]{gewiss}. Ich habe hin und her gesonnen, weiss ihm aber keine seinen Kräften angemessene Arbeit nachzuweisen, denen die in Ihrem Briefe erwähnten Qualificationen beigelegt werden könnten. Noch viel weniger aber eine solche, die für ihn irgend ein tangibles Resultat geben könnte. Ich für meine Person wünschte wohl, dass die Factorentafel, die \textsc{Burckhardt} bekanntlich bis 3 Million geliefert hat, weiter fortgesetzt würde. Allein

1) ist dazu eine besonders grosse Rechnungsfertigkeit keinesweges erforderlich, und einer, der nur sehr mässige Fertigkeit besitzt, wird die Arbeit eben so gut, ja auch beinahe eben so schnell machen können.

2) Existirt wirklich schon ein M[anu]s[cri]pt, eine solche Fortsetzung bis 6 Million, welches Mspt. sich bei der Akademie in Berlin befindet; es scheint aber nicht, dass diese geneigt ist, die Druckkosten daran zu wenden. In der That ist auf irgend nennenswerthe Anzahl von Käufern wenig zu rechnen, noch weniger auf ein Honorar für den, der eine ähnliche Arbeit ausführt.

Ich selbst habe in meinem Leben sehr viele und zum Theil sehr grosse Rechnungen ausgeführt, auch zuweilen dabei einige fremde Hülfe benutzt; ich wüsste mich aber kaum eines Falles zu erinnern, wo die Hülfe von Jemand, der \textls[120]{bloss} mechanische Rechnungsfertigkeit gehabt hätte --- möchte diese auch noch so gross gewesen sein --- mir von irgend einem Nutzen hätte sein können.

\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent Ich selbst werde schwerlich jemals noch Arbeiten auf mich nehmen, wobei ich mechanischen Rechnern Beschäftigung geben könnte. . . . . . .
\clearpage\SourceLeaf{51}\HistoricalHead{44}{L}{VARIA.}
\begin{center}[7.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Zacharias Dase}.\end{center}
{\small\begin{center}\rule{.8\textwidth}{.4pt}\\[2pt]
Aus dem \textls[120]{Vorwort} zu den \textit{Factoren-Tafeln \SourceUncertain{fur}{für} alle Zahlen der Siebenten Million von Zacharias Dase}, Hamburg 1862, \textsc{Perthes-Besser} \& \textsc{Mauke}.\\[-2pt]
\rule{.8\textwidth}{.4pt}\end{center}}
\noindent\hspace*{10em}Mein lieber Herr \textsc{Dase}\SourceUncertain{!}{'}\par
Ich nehme keinen Anstand, Ihrem Wunsche gemäss, das, was ich Ihnen über Factorentafeln mündlich erklärt habe, hier schriftlich zu wiederholen.

Das Bedürfniss, vorliegende Zahlen in ihre Factoren zu zerlegen, oder die Unmöglichkeit der Zerlegbarkeit zu erkennen, kommt jedem, der sich viel mit Zahlenrechnungen zu beschäftigen hat, sehr häufig vor. Bei kleinen Zahlen sieht jeder, der einige Fertigkeit im Rechnen hat, die Beantwortung solcher Frage sogleich unmittelbar, bei grössern mit mehr oder weniger Mühe; diese Mühe wächst aber, wie die Zahlen grösser werden, im steigenden Verhältniss, so dass auch einem sehr geübten Rechner dazu Stunden, ja ganze Tage für eine einzige Zahl erforderlich werden können, und bei noch grössern Zahlen zuletzt die Ermittelung durch specielle Rechnung für ganz unausführbar gelten muss. Sind aber ein- für allemal Tafeln berechnet, so geben sie, so weit sie reichen, die Antwort unmittelbar, die Zahl mag klein oder gross sein. Dies erkennend, hat man schon vor langer Zeit angefangen, solche Tafeln zu geben, und immer mehr zu erweitern. Als die eigentlichen Epochen müssen folgende Zeitpunkte betrachtet werden:

\par\noindent\hangindent=6.2em\hangafter=1\hspace*{3em}1658 Factorentafel in \textsc{Rahn}'s \textit{deutscher Algebra} bis 24000[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{Johann Heinrich Rahn}, \textit{Teutsche Algebra oder algebraische Rechenkunst usw.}, Zürich 1659.]}\endgroup].\par
\noindent\hangindent=6.2em\hangafter=1\hspace*{3em}1668 \textsc{Pell}'s bis 100000 erweiterte Tafel in der englischen Übersetzung dieses Werks[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{\textit{An Introduction to Algebra}, translated out of the High-Dutch into English by \textsc{Thomas Brancker}, augmented by D. P. [= Dr. \textsc{Pell}], London 1668.]}\endgroup].\par
\noindent\hangindent=6.2em\hangafter=1\hspace*{3em}1776 \textsc{Felkel}'s Tafel bis 336\,000[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{\textsc{Anton Felkel}, \textit{Tafel aller einfachen Factoren der durch 2, 3, 5 nicht theilbaren Zahlen von 1 bis 10000\,000}. I. Theil. Enthaltend die Factoren von 1 bis 144\,000. Wien 1776 (auch mit lateinischem Titel). Der zweite (bis 336\,000 reichende) und der dritte (bis 408\,000 reichende) Teil der \textsc{Felkel}schen Tafel ist zwar veröffentlicht, jedoch im Jahre 1788 vernichtet und zu Patronenpapier verarbeitet worden; es gibt nur ganz wenige Exemplare; vergl. weiter unten im Text.]}\endgroup].
\clearpage\SourceLeaf{52}\HistoricalHead{45}{R}{PRAXIS DES NUMERISCHEN RECHNENS.}
1811 \textsc{Chernac's} Tafel für die vollständige erste Million[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{L. \textsc{Chernac}, \textit{Cribum arithmeticum}, Daventriae 1811 (vergl. \textsc{Gauss}' Werke II, S. 181, 182).]}\endgroup].

1814 und 1816 \textsc{Burckhardt's} Tafel für die zweite und dritte Million[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{J. K. \textsc{Burckhardt}, \textit{Tables des Diviseurs pour tous les nombres du 1., 2. et 3. million.} Paris 1814—1817. Vergl. \textsc{Gauss}' Werke II, S. 183—186].}\endgroup].

Dies sind vollständig die bisherigen \textls[120]{Originalarbeiten}, die, so weit sie \textls[120]{gedruckt}, Gemeingut des Publikums geworden sind.

Diejenigen zwischen diese Zeitpunkte fallenden Publicationen, die \textls[120]{nicht} Originalarbeiten sind, hier anzuführen, würde überflüssig sein\SourceUncertain{,}{.} zumal da sie fast unzählbar sind. Sie unterscheiden sich meistens nur durch die verschiedenen Formen. So ist z. B. \textsc{Pell's} Tafel (die in Deutschland wenigstens überaus selten ist) vielfältig wieder abgedruckt, z. B. in \textsc{Lambert's} Supplementen[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{J. H. \textsc{Lambert}, \textit{Zusätze zu den logarithmischen und trigonometrischen Tabellen u.\,s.\,w.}, Berlin 1770. Eine lateinische Übersetzung hiervon von A. \textsc{Felkel} erschien unter dem Titel: J. H. \textsc{Lambert}, \textit{Supplementa tabularum logarithmicarum et trigonometricarum}, curante A. \textsc{Felkel}, Olisipone 1798.]}\endgroup], wo jedesmal nur der kleinste Factor angegeben ist, in \textsc{Vega's} Tafeln[\begingroup\GaussNewcommand{\thefootnote}{\textdagger)}\footnotemark\GaussNewcommand{\thefootnote}{[\textdagger)}\footnotetext{G. \textsc{Vega}, \textit{Tabulae logarithmico-trigonom.}, Leipzig 1797. Vergl. im übrigen die auf Faktorentafeln bezüglichen Angaben in L. E. \textsc{Dickson}, \textit{History of the theory of numbers}, vol. I, Washington 1919, S. 347\,ff. und in der Vorrede von F. \textsc{Rudio} zu L. \textsc{Euler}, Opera omnia ser. \textit{I}, vol. 3, \textit{Comm. arithm. II}, Leipzig 1917, S.\,X\,ff.}\endgroup], wo alle Factoren angegeben sind. Auf den letzten Umstand legt ein Sachkenner durchaus gar keinen Werth, und sieht die, wenn nur der kleinste Factor gegeben wird, mögliche Concentrirung in einen viel kleineren Raum für einen viel wichtigeren Vortheil an. \textsc{Chernac's} Tafel giebt alle Factoren; \textsc{Burckhardt} giebt in den angeführten beiden Tafeln nur den kleinsten und hat 1817 auch die erste Million in derselben geschmeidigen Gestalt nachgeliefert.

Ziemlich viele Originalarbeiten fallen zwischen jene Zeitpunkte, die nicht publicirt sind. Sie geben den Beweis, wie viele Personen das Bedürfniss solcher Tafeln gefühlt haben, und dass es allerdings schwierig ist, berechnete Tafeln, die immer nur einen mässigen Käuferkreis haben, zur Veröffentlichung zu bringen. So hatte z. B. \textsc{Obereit} die Tafel bis 500000 berechnet und in \textsc{Lambert's} Hände gelegt; \textsc{Rosenthal} eine bis 750\,000, die in \textsc{Kästner's} Händen war[\begingroup\GaussNewcommand{\thefootnote}{\textdagger\textdagger)}\footnotemark\GaussNewcommand{\thefootnote}{[\textdagger\textdagger)}\footnotetext{Vergl. hierzu in J. H. \textsc{Lambert}, \textit{Deutscher gelehrter Briefwechsel}, herausgegeben von \textsc{Joh. Bernoulli}, \textbf{5}, Berlin und Leipzig 1787, die Briefe von \textsc{Stamford}, \textsc{Rosenthal}, \textsc{Felkel} und \textsc{Hindenburg}.]}\endgroup]; \textsc{Felkel} hatte die Tafel im Manuscripte bis 2 Millionen fertig und der
\clearpage\SourceLeaf{53}\HistoricalHead{46}{L}{VARIA.}
\noindent Druck war bis 408\,000 fortgeschritten, dann aber sistirt, und die ganze Auflage wurde vernichtet bis auf wenige Exemplare des bis 336\,000 gehenden Theils, wovon die hiesige Bibliothek eines besitzt. Was aus jenen Manuscripten geworden (das \textsc{Felkel}'sche hatte \textsc{Felkel} noch 1798, wo er in Lissabon lebte) ist unbekannt. \textsc{Burckhardt} selbst erklärt, dass wenig Zeit erforderlich sein würde, sein eigenes Manuscript bis 6 Millionen zu vollenden, was aber nicht geschehen ist, da \textsc{Burckhardt} in den 20er Jahren [1825] gestorben ist. \textsc{Felkel} hatte gleich Anfangs seinen Plan bis 10 Millionen ausgedehnt, was sogar auf dem Titel des oben erwähnten Werkes (von 1776) steht; in einer späteren Nachricht aus Lissabon ist sogar von 24\,600\,000 die Rede, obwohl man nicht mit Gewissheit erkennt, ob nicht durch einen Druckfehler hier vielleicht eine Null zu viel gesetzt ist.

Die wichtigste Arbeit dieser Art ist aber das Manuscript, welches die 4te, 5te und 6te Million (also vor 3000000 bis 6000000) enthält und von Herrn \textsc{Crelle} vor mehreren Jahren der Berliner Akademie zur Verwahrung übergeben ist. Gegen Untergang ist es also geschützt, und ich zweifle nicht, dass es über kurz oder lang auch publicirt werden wird[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vergl. hierzu noch die folgende Stelle aus dem Briefe von \textsc{Gauss} an \textsc{Schumacher} vom 25. Januar 1842 (Briefwechsel, Bd. IV, S. 54): »dagegen wünschte ich sehr, dass die Factorentafel von 3\,000\,000 bis 6\,000\,000, deren Berechnung \textsc{Crelle} veranlasst und wovon er das Manuscript der Berliner Academie übergeben hat, gedruckt wird«. Tatsächlich ist dieses Manuskript nicht gedruckt worden.]}\endgroup].

In diesem Vertrauen ist also in meinen Augen das zunächst Wünschenswerthe, dass auch die vier Millionen von 6000000 bis 10\,000\,000 bearbeitet werden, natürlich unbeschadet künftiger noch weiterer Fortsetzung, insofern Kräfte zur Ausführung vorhanden sind. Sie selbst besitzen mehrere dazu erforderliche Eigenschaften im besonderen Grade, eine ausgezeichnete Fertigkeit und Sicherheit in Handhabung der arithmetischen Operationen, und, wie Sie schon in mehreren Fällen bewährt haben, eine unverwüstliche Beharrlichkeit und Ausdauer\ \ Sollten Sie also durch Unterstützung der begüterten, den wissenschaftlichen Bestrebungen freundlich gesinnten Bürger Ihrer Vaterstadt, oder auf andere Weise, in den Stand gesetzt werden, sich solcher Arbeit zu unterziehen, so könnte dies den Freunden der Arithmetik nur angenehm sein.

Um jedoch Alles auf sein gehöriges Maass zurückzuführen und nicht übertriebene Erwartungen rege zu machen, darf ich auch die Kehrseite nicht verschweigen.
\clearpage\SourceLeaf{54}\HistoricalHead{47}{R}{PRAXIS DES NUMERISCHEN RECHNENS.}
Was den Nutzen betrifft, so darf nicht unbemerkt bleiben, dass das Bedürfniss\SourceUncertain{,}{.} die Factoren auszumitteln, bei grossen Zahlen lange nicht so oft vorkommt als bei kleineren. Man braucht also die Tafeln bis 100\,000 viel häufiger, als die folgenden Hunderttausende; ebenso die erste Million viel häufiger als die folgenden 9, wenn sie erst alle da sein werden. Es muss aber dagegen auch in Erwägung gezogen werden, dass wenn nun doch bei einer sehr grossen Zahl ein solches Bedürfniss eintritt, es (wie schon oben bemerkt ist) so gut wie unmöglich wird, dasselbe ohne Tafeln zu befriedigen\SourceUncertain{,}{.} während bei kleinern Zahlen man bei einigem Zeit-Aufwande es doch möglich machen könnte\SourceUncertain{,}{.} ohne Tafeln fertig zu werden.

Zweitens muss ich auf das Bestimmteste erklären, dass ein Absatz der Tafeln durch Verkauf niemals zureichen wird, die Kosten zu decken. Ein Buchhändler\SourceUncertain{,}{.} der sie in Verlag nimmt, kann gewiss kein Honorar geben, ja er wird vielleicht nicht einmal die Druckkosten gedeckt sehen, und wird es also auch auf dieser Seite einiger Unterstützung bedürfen. Man muss hoffen, dass, soweit Privatmittel nicht ausreichen, eine oder die andere Akademie die hülfreiche Hand bieten wird.

Für wichtig halte ich noch, dass, wenn Sie die Arbeit unternehmen, Sie das Manuscript gleich so einrichten, wie es ohne alle Abänderung demnächst gedruckt werden soll. Unbedingt halte ich hier die Einrichtung der \textsc{Burckhardt}'schen Tafel für die beste.

Endlich mache ich Sie noch aufmerksam darauf, dass \textsc{Burckhardt} bei der Ausführung seiner Arbeit, mehrere \textls[120]{sehr} wichtige Erleichterungsmittel in Anwendung gebracht hat, ohne welche das Geschäft \textls[120]{viel} beschwerlicher und zeitraubender sein würde. Sie finden dieselben erwähnt in der Vorrede von \textsc{Burckhardt}'s Tafeln und vielleicht noch etwas deutlicher in meiner Anzeige dieser Tafeln, Göttingische Gelehrte Anzeigen 1814, S. 1758 [Werke II, S. 183, 184]. Auch werden Sie noch allerlei Sie vielleicht interessirende Bemerkungen finden in den Göttingischen Gelehrten Anzeigen 1812, S. 477 [Werke II, S. 180, 181] und 1816 S. 1776 [Werke II, S. 184, 185], wo \textsc{Chernac}'s Tafeln und \textsc{Burckhardt}'s dritte Million angezeigt sind.

Göttingen, den 7. December 1850.

\begin{flushright}Ihr ergebenster\\
C. F. \textsc{Gauss}.\end{flushright}
\clearpage\SourceLeaf{55}\HistoricalHead{48}{L}{VARIA.}
\begin{center}BEMERKUNG.\end{center}

Zu der Angabe von \textsc{Gauss} (oben S. 45), die \textsc{Pell}sche Tafel sei in \textsc{Lamberts} \textit{Zusätzen} wieder abgedruckt, vergl. man die Einleitung \textsc{Lamberts} S. 3—7. \SourceUncertain{Ubrigens}{Übrigens} hat \textsc{Gauss} das \textsc{Lambert}sche Tafelwerk schon sehr früh besessen; das im \textsc{Gauss}archiv befindliche Exemplar der \textit{Zusätze} zeigt die eigenhändige Namenseintragung

\begin{center}\rule{0.2\textwidth}{0.4pt}\\[2pt]{\Large\TextFraktur{K. Gau\ss.} 1793.}\\[-2pt]\rule{0.2\textwidth}{0.4pt}\end{center}

\noindent und enthält noch zahlreiche handschriftliche Notizen von \textsc{Gauss}.

Von \textsc{Dase} erschienen die folgenden Tafelwerke:

\begin{center}\adjustbox{max width=\linewidth}{\begin{tabular}{@{}r@{\ }l@{\ }l@{}}
I. & Faktoren-Tafel für alle Zahlen der & siebenten Million, 1862,\\
II. & \hspace*{6em}desgl. & achten Million, 1863,\\
III. & \hspace*{6em}desgl. & neunten Million, ergänzt von H. \textsc{Rosenberg}, 1865
\end{tabular}}\end{center}

\noindent alles im Verlag von W. \textsc{Mauke}, Hamburg. Eine Anzeige dieser Tafeln befindet sich in den Astronomischen Nachrichten, Bd. 57, 1862, Nr. 1345, Sp. 11, wo es heisst: »Diese auf Anrathen und den Wunsch von \textsc{Gauss} berechneten Tafeln haben dieselbe Einrichtung wie die \textsc{Burckhardt}schen und schliessen sich als Fortsetzung an diese und die von \textsc{Crelle} berechneten Factorentafeln an, von denen die letztern jedoch noch nicht veröffentlicht sind.«

\hfill\textsc{Schlesinger}.
\clearpage\endgroup

%% ---- begin parts/varia_10_variationsrechnung_056_059.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{56}\NoSourceHead\HistoricalFoot{XII.}{7}
\pdfbookmark[0]{10. Drei Notizen zur Variationsrechnung.}{orig-div-varia_10_variationsrechnung_056_059-0}\hypertarget{orig-div-varia_10_variationsrechnung_056_059-0}{}\zlabel{orig-div-varia_10_variationsrechnung_056_059-0}\begin{center}{\large\textbf{10. Drei Notizen zur Variationsrechnung.}}\end{center}
\begin{center}[1.]\end{center}
\noindent\rule{\textwidth}{.4pt}
\begin{center}\small [Aus Handbuch 16, Bb, Den astronomischen Wissenschaften gewidmet, November 1801, S. 107.]\end{center}
\noindent\rule{\textwidth}{.4pt}

\begin{center}\textls[120]{Der homogene Körper der grössten Attraction.}\end{center}
Man \SourceUncertain{übersieht}{übersicht} leicht, dass jedes Theilchen an seiner Oberfläche gleich starke Anziehung beitragen muss. Daher entsteht der Körper durch Umdrehung einer Curve, deren Gleichung
\[
\frac{\cos u}{rr}=\frac{1}{A^2}\,\mbox{[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup]}.
\]
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{In der Handschrift ist die rechts vom Gleichheitszeichen auftretende Konstante mit \(A\) bezeichnet; will man aber mit den folgenden Formeln für die Masse und Anziehung in Übereinstimmung bleiben, so muss man die im Text angebrachte Änderung der Bezeichnung vornehmen.]}\endgroup
\begin{center}
\begin{tabular}{@{}r@{}l|c@{}l@{}}
\multicolumn{2}{@{}l|}{Hienach wird, die Dichtigk[eit] \(=1\) gesetzt,} & \multicolumn{2}{l@{}}{\ bei der Kugel vom Halbmesser \(r\)}\\
die Masse dieses Körpers \(=\) & \(\dfrac{4\pi A^3}{15}\) & \(\dfrac{4\pi r^3}{3}\) & \\[1ex]
die Anziehung \(=\) & \(\dfrac{4\pi A}{5}\) & \(\dfrac{4\pi r}{3}\) & \ an der Oberfläche.
\end{tabular}
\end{center}
\noindent Sind also die Massen gleich, so wird \(r=A\sqrt[3]{\tfrac{1}{5}}\), und die Anziehungen verhalten sich wie \(3\sqrt[3]{5}:5\) oder wie \(3:\sqrt[3]{25}=\sqrt[3]{\tfrac{27}{25}}:1=1{,}025985\)[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Vergl. die Angabe in den \textit{Principia generalia theor. fig. fluid. etc.} 1829, Werke V, S. 31 Fussnote.]}\endgroup].

Wenn man \(a\) die halbe grosse Axe eines Sphäroids und die halbe kleine \(a\cos\varphi\) nennt, so ist
\begin{align*}
\text{Anziehung der Sphäroids im Pole}&=\frac{4\pi a\cos\varphi^2}{\sin\varphi^3}(\mathrm{tg}\,\varphi-\varphi)\\
\text{Masse}&=\frac{4\pi}{3}a^3\cos\varphi.
\end{align*}
\noindent Der Radius der Kugel \(r\), welche dieselbe Masse hat, wird mithin \(=a\sqrt[3]{\cos\varphi}\) und die Anziehung der Kugel \(=\tfrac{4}{3}a\pi\sqrt[3]{\cos\varphi}\). Also, letztre Anziehung \(=1\)
\clearpage\SourceLeaf{57}\HistoricalHead{50}{L}{VARIA.}
\noindent gesetzt, wird die des Sphäroids
\[
=\frac{3\cos\varphi^{\frac{5}{3}}}{\sin\varphi^3}\,(\mathrm{tg}\,\varphi-\varphi).
\]
\noindent Dieser Ausdruck wird ein Maximum, wenn
\[
\varphi=\frac{9\,\mathrm{tg}\,\varphi+2\,\mathrm{tg}\,\varphi^3}{9+5\,\mathrm{tg}\,\varphi^2},\quad\text{also für }\varphi=43^0\,59'\,2'',
\]
\noindent und jener Werth selbst
\[
=\frac{\mathrm{secans}\,\varphi^{\frac{4}{3}}}{1+\frac{5}{9}\,\mathrm{tg}\,\varphi^2}=1{,}02204.
\]
Eine ähnliche Untersuchung soll vom Herrn \textsc{Playfair} im VI. Band der Transactions of the Royal Society of Edinburgh angestellt sein (1812) [S. 187 bis 243], siehe die Göttinger Gel. Anz. für 1818, p. 860[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Der letzte Absatz scheint ein späterer Zusatz zu sein, da andere Schriftzüge und dunklere Tinte. Der Titel der von J. \textsc{Playfair} am 5. Jan. 1807 vorgelegten Abhandlung lautet: \textit{Of the solids of greatest attraction, or those wich, among all the solids that have certain properties, attract with the greatest force in a given direction.}]}\endgroup].

\bigskip\Needspace{12\baselineskip}
\begin{center}[2.]\end{center}
\begin{center}\rule{12em}{0.4pt}\\[2pt]{\small [Aus Handbuch 21, Bf, S. 48.]}\\[-2pt]\rule{12em}{0.4pt}\end{center}
\begin{center}\textls[200]{Zur Variationsrechnung.}\end{center}
Es soll
\[
\int n\,ds=\int n\surd(1+pp)\,dx
\]
\noindent ein Minimum werden, wo
\[
p=\frac{\partial y}{\partial x},\qquad ds=\surd(\partial x^2+\partial y^2).
\]
\noindent Die Variation davon ist
\[
\begin{aligned}
&\int\Big\{\partial x\Big(\frac{\partial n}{\partial y}\Big)\surd(1+pp)\,\delta y+\frac{np}{\surd(1+pp)}\,\partial\delta y\Big\}=\int\Big\{\partial x\Big(\frac{\partial n}{\partial y}\Big)\frac{\delta y}{\cos\varphi}+n\sin\varphi\,\partial\delta y\Big\}\\
&\quad=n\sin\varphi\,.\,\delta y+\int\Big(\partial x\Big(\frac{\partial n}{\partial y}\Big)\frac{\delta y}{\cos\varphi}-n\cos\varphi\,.\,\partial\varphi\,.\,\delta y-\sin\varphi\,.\,\delta y\Big(\frac{\partial n}{\partial x}\Big)\partial x\\
&\hspace{14em}-\sin\varphi\,.\,\delta y\Big(\frac{\partial n}{\partial y}\Big)\partial y\Big)\\
&\quad=n\sin\varphi\,.\,\delta y+\int\partial x\,.\,\delta y\Big\{\Big(\frac{\partial n}{\partial y}\Big)\frac{1}{\cos\varphi}-n\cos\varphi\cdot\frac{\partial\varphi}{\partial x}-\sin\varphi\cdot\Big(\frac{\partial n}{\partial x}\Big)-\Big(\frac{\partial n}{\partial y}\Big)\frac{\sin\varphi^2}{\cos\varphi}\Big\}\\
&\quad=n\sin\varphi\,.\,\delta y+\int\partial x\,.\,\delta y\Big\{\Big(\frac{\partial n}{\partial y}\Big)\cos\varphi-\Big(\frac{\partial n}{\partial x}\Big)\sin\varphi-n\cos\varphi\cdot\frac{\partial\varphi}{\partial x}\Big\}
\end{aligned}
\]
\clearpage\SourceLeaf{58}\HistoricalHead{51}{R}{ZUR VARIATIONSRECHNUNG.}\HistoricalFoot{}{7*}
\noindent Die Bedingung des Minimum erfordert demnach, dass
\[
\left(\frac{\partial n}{\partial y}\right)\cos\varphi-\left(\frac{\partial n}{\partial x}\right)\sin\varphi=n\cos\varphi\cdot\frac{\partial\varphi}{\partial x}=\frac{n\,\partial\varphi}{\partial s}
\]
\noindent werde.

\bigskip\Needspace{8\baselineskip}
\begin{center}[3.]\end{center}
\begin{center}\rule{8em}{.4pt}\\[.3ex]{\small [Einzelner Zettel].}\\[-.6ex]\rule{8em}{.4pt}\end{center}

\indent\textbf{Aufgabe.}

\indent Zwischen zwei gegebenen Punkten soll eine krumme Linie gezogen werden\\
\hspace*{2\parindent}1) von gegebener Länge \(=S\),\\
\hspace*{2\parindent}2) von gegebenen Tangentenrichtungen im Anfangs- und Endpunkte,\\
\hspace*{2\parindent}3) von der Beschaffenheit, dass das Integral
\[
\int_0^S\frac{ds}{\rho\rho}
\]
\noindent ein Minimum werde.

\noindent\hspace*{4\parindent}\begin{tabular}{@{}r@{\ }l@{}}
\(\rho\) & bedeutet hier den Krümmungshalbmesser,\\
\(ds\) & ein Element der Länge.
\end{tabular}

\medskip
\indent\textbf{Auflösung.}

\indent Wir nennen

\noindent\hspace*{4\parindent}\begin{tabular}{@{}r@{\ }l@{}}
\(x,\ y\) & die Coordinaten eines unbestimmten Punkts der Curve\\
\(s\) & die Länge der Curve bis zu diesem Punkte,\\
\(\varphi\) & den Winkel, welchen das Element \(ds\) mit der Axe der \(x\) macht.
\end{tabular}

\indent Es ist also
\[
\rho=\frac{ds}{d\varphi},
\]
\[
\delta\int\frac{ds}{\rho\rho}=\delta\int\left(\frac{d\varphi}{ds}\right)^2ds=2\int\frac{d\varphi}{ds}\,d\delta\varphi=2\,\delta\varphi\,\frac{d\varphi}{ds}-2\int\delta\varphi\,\frac{dd\varphi}{ds^2}\,ds.
\]
\noindent Ferner ist
\[
\begin{array}{r@{\;=\;}l@{\qquad}r@{\;=\;}l}
x & \int\cos\varphi\,.\,ds & \delta x & -\int\delta\varphi\sin\varphi\,.\,ds\\[1ex]
y & \int\sin\varphi\,.\,ds & \delta y & \phantom{-}\int\delta\varphi\cos\varphi\,.\,ds.
\end{array}
\]
\clearpage\SourceLeaf{59}\HistoricalHead{52}{L}{VARIA.}
Aus den vorgeschriebenen Bedingungen folgt also leicht, dass
\[
\frac{dd\varphi}{ds^2}+A\cos\varphi+B\sin\varphi=0
\]
\noindent sein muss, wo \(A\), \(B\) Constanten bedeuten. Durch Integration folgt hieraus auch
\[
\frac{1}{\rho}=\frac{d\varphi}{ds}=-Ax-By-C.
\]
Man kann hier die willkürliche Lage der Abscissen so wählen, dass \(A=0\), \(C=0\) und \(B\) positiv. Also
\[
\frac{1}{\rho}=\frac{d\varphi}{ds}=[-]\,By=\frac{\sin\varphi\,.\,d\varphi}{\sin\varphi\,.\,ds}=\frac{\sin\varphi\,.\,d\varphi}{dy}
\]
\noindent oder
\[
\cos\varphi=\tfrac12Byy+\cos2\theta,
\]
\noindent wo \(\cos2\theta\) eine Constante ist. Diese Gleichung zeigt, dass \(y\) die Grenzen
\[
\pm\sqrt{\frac{2-2\cos2\theta}{B}}=\pm\frac{2\sin\SourceUncertain{\theta}{0}}{\surd B}
\]
\noindent nicht überschreiten darf, so wie \(\varphi\) nicht die Grenzen \(\pm2\theta\). Wir dürfen also eine neue Veränderliche \(u\) einführen, so dass

\noindent\hspace*{2em}1)\hfill\(\sin\tfrac12\varphi=\cos u\,.\,\sin\theta.\)\hfill\null

\noindent Dadurch wird

\noindent\hspace*{2em}2)\hfill\(\displaystyle y=\frac{2}{\sqrt{B}}\sin\SourceUncertain{\theta}{0}\,.\,\sin u\)\hfill\null
\[
ds=[-]\,\frac{d\varphi}{2\surd B\sin\SourceUncertain{\theta}{0}\,.\,\sin u}=\frac{du}{\surd B\cos\frac12\varphi}=\frac{du}{\sqrt{B}\,\surd(1-\sin\theta^2\cos u^2)}
\]
\[
dx=\cos\varphi\,.\,ds=\frac{(1-2\cos u^2\sin\theta^2)\,du}{\sqrt{B}\,\surd(1-\sin\theta^2\cos u^2)}.
\]

\bigskip
\begin{center}BEMERKUNG.\end{center}
{\small
Die drei vorstehend abgedruckten Notizen dürften aus der Zeit um 1825 stammen. Den auf \textsc{Playfair} bezüglichen Zusatz zu [1.] hat \textsc{Gauss} wahrscheinlich angebracht, als er die \textit{Principia generalia} verfasste; die oben S. 49 angeführte Fussnote Werke V, S. 31 beginnt nämlich mit dem Worte »Constat«, was sich nur auf die Arbeit \textsc{Playfairs} beziehen kann.

Eine eingehende Analyse der drei vorstehend abgedruckten Notizen gibt O. \textsc{Bolza} in dem Aufsatze \textit{Gauss und die Variationsrechnung}, Werke X, 2, Abhandlung 5, IV. Teil, S. 84 ff.

\hfill\textsc{Schlesinger}.\par}

\begin{center}\rule{.3\textwidth}{.4pt}\end{center}
\clearpage\endgroup

%% ---- begin parts/varia_11_vieleck_060_061a.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{60}\NoSourceHead
\pdfbookmark[0]{11. Inhalt eines Vielecks von n Seiten.}{orig-div-varia_11_vieleck_060_061a-0}\hypertarget{orig-div-varia_11_vieleck_060_061a-0}{}\zlabel{orig-div-varia_11_vieleck_060_061a-0}\begin{center}\textbf{11.\quad Inhalt eines Vielecks von \textit{n} Seiten}\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup.\end{center}
\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotetext{Nachtrag zu den in Band IV der Werke, S. 393 ff. abgedruckten \textit{Zusätzen} zu \textsc{Schumachers} Übersetzung der \textit{Geometrie der Stellung} von \textsc{Carnot}, Altona 1810.}\endgroup

\noindent[Teil II, S. 362.]

\{\textls[120]{Anmerkung des Herausgebers}.

Es ist nach einem schönen Theorem des Herrn Professor \textsc{Gauss}, der Inhalt eines Vielecks von \(n\) Seiten, wenn die Coordinaten der Winkelpunkte nach der Reihe in einer Richtung gezählt:
\[
x,\ y;\ \ x',\ y';\ \ \ldots;\ \ x^{(n-1)},\ y^{(n-1)}
\]
\noindent sind
\[
=\ {}^{1}\!/\!_{2}\,[x(y'-y^{(n-1)})+x'(y''-y)+x''(y'''-y')+\cdots+x^{(n-1)}(y-y^{(n-2)})],
\]
\noindent worüber Er selbst vielleicht, bei einer andern Gelegenheit, uns eine vollständigere Abhandlung schenken wird.\}

\bigskip
\begin{center}BEMERKUNGEN.\end{center}

Man vergleiche hierzu die Bemerkung, die \textsc{Gauss} in dem Werke VIII, S. 398 abgedruckten Briefe an \textsc{Olbers} vom 30. Oktober 1825 macht, und die mit den Worten beginnt: »Ich hätte auch die Lehre von dem Flächeninhalt der Figuren überhaupt nennen können, die ich gleichfalls seit 30 und mehr Jahren aus einem von mir bisher für neu gehaltenen Gesichtspunkte betrachtet habe. Dies letztere ist aber zum Theil ein Irrthum: in der That habe ich erst vor kurzem eine Abhandlung von \textsc{Meister} (einem meiner Meinung nach sehr genialen Kopfe) im ersten Bande der \textit{Novi Commentarii Gotting}. kennen gelernt, worin die Sache fast auf ganz gleiche Art betrachtet und sehr schön entwickelt wird«. Die Abhandlung, von der hier die Rede ist führt den Titel: \textit{Generalia de genesi figurarum planarum et inde pendentibus earum affectionibus}, Novi Commentarii Soc. Reg. Scient. Gotting., t. I. ad a. 1769 et 1770, 1771, S. 144—180, ihr Verfasser, A. L. F. \textsc{Meister} (1724—1788) war ord. Professor der Philosophie zu Göttingen. Die Figur 27, VIII der \textsc{Meister}schen Abhandlung zeigt eine auffallende Übereinstimmung mit der, die Werke Band X, 1, S. 142 in der Nr. [8] der \textit{Exercitationes Mathematicae} wiedergegeben ist\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{Sternförmiges Fünfeck, sogen. Drudenfuss.}\endgroup, überdies sagt \textsc{Meister} im Text S. 164, dass die Anzahl der verschiedenen Polygone von \textit{N} Seiten gleich sei der Anzahl der Darstellungen von \textit{N} als Summe von zwei teilerfremden Zahlen, und das gibt genau die von \textsc{Gauss} a. a. O. in der
\clearpage\SourceLeaf{61}\HistoricalHead{54}{L}{VARIA.}
\noindent\textit{Responsio} auf die Frage: Quot formas diversas polygonum habere potest? gegebene Zahl\SourceUncertain{.}{(} \({}^{1}\!/_{2}\,\varphi(N)\)). Da die \textit{Exercitationes} aus dem Jahre 1796 stammen, wird dadurch die Zeitangabe von \textsc{Gauss} in dem Briefe an \textsc{Olbers} (seit 30 und mehr Jahren) sehr gut bestätigt, ein neuer Beweis dafür, wie ausserordentlich zuverlässig derartige von \textsc{Gauss} gemachte Zeitangaben sind, indem er solche Angaben nicht nach dem Gedächtnis allein, sondern, wie auch hier, auf Grund von Aufzeichnungen zu machen pflegte. --- Dass \textsc{Gauss} \textsc{Meister} als einen »genialen Kopf« bezeichnet, erinnert an die Bemerkung über \textsc{Johann Bolyai} (siehe Werke Band VIII, S. 220), »ich halte diesen jungen Geometer v. \textsc{Bolyai} für ein Genie erster Grösse«.

Die von \textsc{Gauss} gegebene Formel für den Flächeninhalt eines Polygons stimmt mit der von \textsc{Jacobi} (\textsc{Jacobis} Werke, Bd. VII, S. 40) aufgestellten überein. Sie gilt allgemein, auch für nicht konvexe Polygone. Vergl. P. \textsc{Stäckel}, \textit{Gauss als Geometer}, Nr. 24, Werke X 2, Abh. 4, S. 75.

\begin{flushright}\textsc{Schlesinger}.\end{flushright}

\bigskip\bigskip
\clearpage\endgroup

%% ---- begin parts/varia_12_geometrische_aufgabe_061b_063.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{orig-native-61b}{}\HistoricalHead{54}{L}{VARIA.}
\pdfbookmark[0]{12. Geometrische Aufgabe.}{orig-div-varia_12_geometrische_aufgabe_061b_063-0}\hypertarget{orig-div-varia_12_geometrische_aufgabe_061b_063-0}{}\zlabel{orig-div-varia_12_geometrische_aufgabe_061b_063-0}\begin{center}{\Large\bfseries 12.\quad Geometrische Aufgabe.}\end{center}
\begin{center}\rule{.8\textwidth}{.4pt}\\[2pt]
{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} V, Altona 1863, S. 375---376.]}\\[-2pt]
\rule{.8\textwidth}{.4pt}\end{center}

\begin{center}[1.]\end{center}
\begin{center}\textsc{Schumacher} an \textsc{Gauss}.\quad Altona, 1847. October 17.\end{center}

\indent\{.\ .\ .\ .\ .\ .\ Ich las zufällig gestern Abend in \textsc{Kästners} Nachrichten von mathematischen Büchern, die er \textit{Geschichte der Mathematik} nennt, und fand Th. 3, p. 294 ein Problem von 3 Schützen angeführt, die respective 50, 66 und 104 Fuss von einander, und alle gleichweit von der Vogelstange, nemlich 65 Fuss abstehen[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{A. G. \textsc{Kaestner}, \textit{Geschichte der Mathematik}, 3. Band, Göttingen 1799; auf S. 293 ff. wird besprochen der \textit{Tractatus geometricus u.\,s.\,w.} von Herrn \textsc{Sybrand Hanss}\,.\,.\,. in Hochdeutsch transferirt durch \textsc{Sebastianum Curtium}, Amsterdam 1617, aus dem die Schützenaufgabe wiedergegeben ist.]}\endgroup]. Aus Neugierde rechnete ich nach und der Halbmesser des einem gradlinichten Dreiecke, dessen Seiten 50, 66 und 104 Fuss sind, umschriebenen Kreises, ist würklich 65 Fuss. \textsc{Kästner} meint, es sei eine nicht ganz leichte Aufgabe, die Seiten eines gradlinichten Dreiecks in ganzen Zahlen so zu bestimmen, dass der Halbmesser des umschriebenen Dreiecks auch in ganzen Zahlen ausgedrückt werde.\ .\ .\ .\}
\clearpage\SourceLeaf{62}\HistoricalHead{55}{R}{GEOMETRISCHE AUFGABE.}
\begin{center}[2.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, den 21. October 1847.\end{center}
Die arithmetische Aufgabe würde gewiss \textsc{Diophant} recht gut haben auflösen können, da dazu gar keine tiefern Einsichten, sondern nur eine gewisse Dexterität gehört. Mein Urtheil über \textsc{Diophants} Verdienste können Sie in der Vorrede der \textit{Disquisitiones Arithmeticae} [Werke I, S. 5, 6] (etwas zwischen den Zeilen) lesen. Ich würde mich nicht wundern, wenn die Aufgabe in \textsc{Diophants} Werke schon vorkäme, habe aber weder Zeit --- noch Lust --- es deshalb durchzugehen. Lieber schicke ich Ihnen eine \textls[120]{allgemeine} Auflösung. Diese lässt sich in verschiedenen Formen geben, auch in solchen, die, genauer besehen, der nachfolgenden an Eleganz noch vorzuziehen sind, ich setze aber doch lieber diese her, theils wei[l] der Unterschied überhaupt ganz unerheblich ist, theils weil der Vorzug einer etwas andern Form nur durch einige erläuternde Entwicklungen ins Licht gesetzt werden könnte.

Es seien \(a\), \(b\), \(f\), \(g\) vier beliebige, ganze positive Zahlen; macht man dann ein Dreieck, dessen Seiten
\begin{center}
\begin{tabular}{@{}r@{\qquad}c@{}}
1) & \(4abfg(aa+bb)\)\\[4pt]
2) & \(4ab(f+g)(aaf-bbg)\)\quad oder\quad \(4ab(f+g)(bbg-aaf)\),
\end{tabular}
\end{center}
\noindent je nachdem\hfill\(aaf\gtrless bbg,\)\hfill\null
\begin{center}
\begin{tabular}{@{}r@{\qquad}c@{}}
3) & \(4ab(aaff+bbgg)\)
\end{tabular}
\end{center}
\noindent sind, so ist der Halbmesser des um das Dreieck beschriebenen Kreises
\begin{center}
\begin{tabular}{@{}r@{\qquad}c@{}}
4) & \((aa+bb)(aaff+bbgg).\)
\end{tabular}
\end{center}
\noindent Die Zahlen 1), 2), 3), 4) sind offenbar Ganze; haben sie einen gemeinschaftlichen Divisor, so ist erlaubt, damit alle vier zu dividiren.

Es giebt keine Auflösung, die nicht in dieser Vorschrift enthalten wäre. \textsc{Curtius}' Zahlen [50, 66, 104; 65] erhalten Sie, [indem Sie] \(a=1\), \(b=2\), \(f=10\), \(g=1\) setzen, und mit dem gemeinschaftl[ichen] Divisor 8 dividiren. Eine andere Auflösung für denselben Halbmesser 65 geht hervor, indem Sie \(a=2\), \(b=1\), \(f=1\), \(g=3\) setzen, woraus die Dreiecksseiten 120, 32[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{Gauss} hat 112, vergl. die unten folgende \textit{Bemerkung}.]}\endgroup], 104.
\clearpage\SourceLeaf{63}\HistoricalHead{56}{L}{VARIA.}
\noindent Es ist wohl überflüssig zu bemerken, dass man immer \(a\), \(b\), \(f\), \(g\) so wählt, dass \(a\) keinen Divisor mit \(b\) gemein hat, und \(f\) keinen mit \(g\), weil sonst das Quadrat eines solchen gemeinschaftl[ichen] Divisors schon von selbst als gemeinschaftlicher Divisor aller 4 Zahlen auftreten würde. Übrigens ist die Aufgabe etwas \textls[120]{ganz elementarisches}.

Auch kann man noch hinzusetzen, dass \(a\), \(b\), \(f\), \(g\) nicht so gewählt werden dürfen, dass \(aaf=bbg\) wird. Die Formeln geben dann zwei einander gleiche Seiten und die dritte \(=0\). Mit andern Worten ein Dreieck, von dessen drei Ecken zwei zusammenfallen. Um ein solches lassen sich unendlich viele Kreise beschreiben, oder mit andern Worten, der Halbmesser ist unbestimmt. Aus allen diesen unendlich vielen giebt die Formel einen bestimmten. Es ist derjenige, zu welchem eine unendliche Annäherung Statt findet, wenn man eine der vier Grössen \(a\), \(b\), \(f\), \(g\) als veränderlich, und (wenn z.\,B. \(g\) als solche gewählt ist) dem Werte \(\frac{aaf}{bb}\) sich unendlich nähernd annimmt.

\bigskip\bigskip
\begin{center}BEMERKUNG.\end{center}
{\small
Auf dem Briefe \textsc{Schumachers} vom 17. Okt. 1847 hat \textsc{Gauss} nicht nur die in dem oben abgedruckten Briefe angegebenen Formeln 1) bis 4) mit den zugehörigen Werten, die nach Unterdrückung des gemeinsamen Divisors 8 die \textsc{Curtius}schen Zahlen geben, aufgezeichnet, sondern auch noch ein zweites Formelsystem mit entsprechenden, die \textsc{Curtius}schen Zahlen liefernden Werten, nämlich:
\[
[\mathrm{II}]\qquad\left\{\begin{array}{l}
4fg(aa+bb)\\
4(bf+ag)(af-bg)\\
4ab(ff+gg)\\
(aa+bb)(ff+gg)
\end{array}\right.\qquad
\begin{array}{l}
a=1,\ b=2\\
f=5,\ g=1
\end{array}\qquad\text{Divisor 2.}
\]
\noindent Auch die in dem Briefe erwähnte zweite Lösung, die zu dem Halbmesser 65 gehört, hat \textsc{Gauss} daselbst notiert, mit den unrichtigen Seitenzahlen 104, 112 [statt 32], 120. Auf dieses Versehen von \textsc{Gauss} hat schon W. \textsc{Schrader} im 45. Teile von \textsc{Grunerts} Archiv der Math. und Phys. (1866), S. 226 aufmerksam gemacht. Ebenda gibt \textsc{Schrader} (S. 224 ff.) eine Ableitung der \textsc{Gauss}schen Formeln 1) bis 4) und fügt von sich aus noch andere Lösungssysteme hinzu, von denen das eine (S. 228) mit dem oben aus der Handschrift wiedergegebenen \textsc{Gauss}schen Formelsystem [II] übereinstimmt. Ebendieses System findet sich auch a.\,a.\,O., S. 222 in einer Note von H. \textsc{Gretschel}. \textsc{Grunert} hatte nämlich im 44. Teil seines Archivs (1865), S. 504 ff., die kurz vorher im Briefwechsel \textsc{Gauss-Schumacher} erschienenen, oben wiedergegebenen Briefe abgedruckt und daran die Aufforderung geknüpft, die \textsc{Gauss}schen Formeln zu verifizieren. Der Teil 45 des Archivs enthält auf den Seiten 220—231 die Lösungen von fünf verschiedenen Verfassern, darunter die beiden oben genannten. Wegen weiterer Literatur zu der Aufgabe vergl. man L. E. \textsc{Dickson}, \textit{History of the Theory of Numbers}, vol. II, 1920, S. 191, 195, 200, 211.

\hfill\textsc{Schlesinger}.\par
}
\begin{center}\rule{4cm}{0.4pt}\end{center}
\clearpage\endgroup

%% ---- begin parts/varia_13_metaphysik_064_068.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{64}\NoSourceHead\HistoricalFoot{XII.}{8}
\pdfbookmark[0]{13. Zur Metaphysik der Mathematik.}{orig-div-varia_13_metaphysik_064_068-0}\hypertarget{orig-div-varia_13_metaphysik_064_068-0}{}\zlabel{orig-div-varia_13_metaphysik_064_068-0}\begin{center}{\large\bfseries 13.\ Zur Metaphysik der Mathematik.}\end{center}
\begin{center}\rule{.33\textwidth}{.4pt}\\[2pt]{\small\bfseries [Aus Varia (M), Kapsel 46, b.]}\\[-4pt]\rule{.33\textwidth}{.4pt}\end{center}

1. Gegenstand der Mathematik sind alle extensive Grössen (solche, bei denen sich Theile denken lassen); intensive Grössen (alle nicht extensive Grössen) nur insofern, als sie von extensiven abhangen. Zu der erstern Art von Grössen gehören: Der Raum oder die geometrischen Grössen, welche Linien, Flächen, Körper und Winkel unter sich begreifen, die Zeit, die Zahl: zu der letztern: Geschwindigkeit, Dichtigkeit, Härte, Höhe und Tiefe der Töne, Stärke der Töne und des Lichts, Wahrscheinlichkeit u.\,s.\,w.

2. \textls[120]{Eine} Grösse für sich kann noch kein Gegenstand einer wissenschaftlichen Untersuchung werden: die Mathematik betrachtet die Grössen nur in Beziehung auf einander. Die Beziehung der Grössen auf einander, die sie haben, nur in sofern sie Grössen sind, nenne man arithmetische Beziehung: Bei geometrischen Grössen findet auch eine Relation in Ansehung der Lage Statt und diese nenne man geometrische Beziehung. Es ist klar, dass geometrische Grössen auch arithmetische Beziehungen zu einander haben können.

3. Die Mathematik lehrt nun eigentlich allgemeine Wahrheiten, welche die Relationen der Grössen betreffen, und der Zweck davon ist, Grössen, \textls[120]{die zu bekannten Grössen} oder \textls[120]{zu denen bekannte Grössen} bekannte Beziehungen haben, \textls[120]{darzustellen}, d.\,h. eine Vorstellung davon möglich zu machen. Nun aber können wir von einer Grösse auf eine zwiefache Art eine Vorstellung haben, entweder durch unmittelbare Anschauung (eine unmittelbare Vorstellung), oder durch Vergleichung mit andern, durch unmittelbare Anschauung gegebnen Grössen (mittelbare Vorstellung). Die Pflicht des Mathematikers ist demnach, die gesuchte Grösse entweder wirklich darzustellen (geometrische Darstellung oder Construction), oder die Art und Weise
\clearpage\SourceLeaf{65}\HistoricalHead{58}{L}{VARIA.}
\noindent anzugeben, wie man von der Vorstellung einer unmittelbar gegebnen Grösse zu der Vorstellung der gesuchten Grösse gelange \SourceUncertain{(}{[}arithmetische Darstellung\SourceUncertain{)}{]}. Dieses letztere geschieht nemlich vermittelst der \textls[120]{Zahlen}, welche anzeigen, wie viele male man sich die unmittelbar gegebne Grösse wiederholt vorstellen müsse\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Zuweilen auch, wie viele male man einen Theil derselben als wiederholt sich vorstellen müsse, welches dann den Begriff der gebrochenen Zahl gibt.}\endgroup, um von der gesuchten Grösse eine Vorstellung zu bekommen. Jene Grösse nennt man hiebei die \textls[120]{Einheit} und das Verfahren selbst \textls[120]{messen}.

4. Diese verschiedenen Beziehungen der Grössen und die verschiedenen Darstellungsarten der Grössen sind die Grundlage der beiden Hauptdisciplinen der Mathematik. Die Arithmetik betrachtet Grössen in arithmetischen Beziehungen und stellt sie arithmetisch dar; die Geometrie betrachtet Grössen in geometrischen Beziehungen und stellt sie geometrisch dar. Grössen, die arithmetische Beziehungen haben, geometrisch darzustellen, was bei den Alten so gewöhnlich war, ist es gegenwärtig nicht mehr, sonst würde man dieses als einen Theil der Geometrie anzusehen haben. Im Gegentheil wendet man die arithmetische Darstellungsart äusserst häufig auf Grössen in geometrischen Beziehungen an, z[um] E[xempel] in der Trigonometrie, auch in der Lehre von den krummen Linien, welche man als geometrische Disciplinen betrachtet. Dass die Neuern der arithmetischen Darstellungsart so sehr den Vorzug vor der geometrischen geben, geschieht nicht ohne Grund, besonders da unsere Methode zu \textls[120]{zählen} (nach der Dekadik) so unendlich leichter ist, als die der Alten.

5. Da unter den arithmetischen Beziehungen der Grössen auf einander eine grosse Verschiedenheit Statt finden kann, so sind auch die Theile der arithmetischen Wissenschaften von sehr verschiedener Natur. Am wichtigsten ist der Umstand, ob bei dieser Beziehung der Begriff des Unendlichen muss vorausgesetzt werden oder nicht; der erste Fall gehört in die Rechnung des Unendlichen oder die höhere Mathematik, der letztere in die gemeine oder niedere Mathematik. Die fernern Unterabteilungen, die sich aus den vorigen Begriffen ableiten lassen, übergehe ich.

6. In der Arithmetik bestimmt man demnach alle Grössen dadurch, dass man angibt, wie viele male man eine bekannte Grösse (die Einheit) oder einen aliquoten Theil derselben wiederhohlen oder zusammensetzen müsse, um eine
\clearpage\SourceLeaf{66}\HistoricalHead{59}{R}{ZUR METAPHYSIK DER MATHEMATIK.}\HistoricalFoot{}{8\,*}
\noindent ihr gleiche Grösse zu bekommen, d. i. man drückt sie durch eine Zahl aus, und hiedurch wird der eigentliche Gegenstand der Arithmetik \textls[120]{die Zahl}. Damit es indess möglich wird, hiebei von der Bedeutung der Einheit zu abstrahiren, muss es Mittel geben, Grössen, die durch verschiedene Einheiten bestimmt sind, auf Eine zu reduciren: diese Aufgabe wird in der Folge aufgelöset werden.

7. Da der eigentliche Gegenstand der Mathematik die Relationen der Grössen sind\SourceUncertain{,}{.} so haben wir uns mit den wichtigsten dieser Beziehungen und besonders mit denen bekannt zu machen, die ihrer Einfachheit wegen als die Elemente der übrigen angesehen werden\SourceUncertain{,}{.} wiewohl eigentlich selbst hier die erstern (Addition und Subtraktion) bei den Übrigen (Multiplic[ation] und Division) zum Grunde liegen\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Obgleich übrigens die folgenden Wahrheiten nicht weniger von Brüchen als von ganzen Zahlen gelten, so werden sie doch hier nur von ganzen Zahlen bewiesen werden können, sowie auch die Erklärungen, um auch auf Brüche zu passen, in der Folge einer kleinen Abänderung zum Theil bedürfen werden.}\endgroup.

8. Die einfachste Beziehung unter Grössen ist unstreitig die unter dem \textls[120]{Ganzen} und seinen \textls[120]{Theilen}, welche schon eine unmittelbare Folge des Begriffs der extensiven Grösse ist. Der Hauptlehrsatz bei dieser Beziehung, den man als \textls[120]{Grundsatz} ansehen kann, ist, dass »\textls[120]{die Theile in irgend einer Ordnung vereinigt, wenn nur keiner übergangen wird, dem Ganzen gleich sind}«. Aus den Theilen das Ganze finden, lehrt die erste Rechnungsart (Species) die \textls[120]{Addition}, wie man aus dem Ganzen und einem Theile den andern findet, wird in der zweiten R. A., der Subtraction, gezeigt. In Beziehung auf die Addition heissen die Theile die \textls[120]{summirenden Grössen}, das Ganze die \textls[120]{Summe} oder das \textls[120]{Aggregat}; in Beziehung auf die \textls[120]{Subtraction} heisst das Ganze der \textls[120]{Maior} oder \textls[120]{Minuendus}, der bekannte Theil der \textls[120]{Minor}, der gesuchte die \textls[120]{Differenz} oder der \textls[120]{Rest}. Es ist klar, dass Minor und Differenz sich mit einander verwechseln lassen müssen.

9. Nächst der Beziehung zwischen dem Ganzen und seinen Theilen, hat man die Beziehung des Einfachen und Vielfachen zu merken, welche gleichfalls zwei Rechnungsarten gibt. Bei dieser Beziehung haben wir auf drei Grössen zu sehen, das Einfache, das Vielfache und die Zahl, welche angibt,
\clearpage\SourceLeaf{67}\HistoricalHead{60}{L}{VARIA.}
\noindent was für ein Vielfaches es sei. Aus der erstern und letztern die zweite zu finden, lehrt die Multiplication, aus den ersten beiden die letzte, die Division: in Beziehung auf die Multiplication heisst das Einfache der \textls[120]{Multiplikandus}, die Zahl, welche die Art des Vielfachen bestimmt, der \textls[120]{Multiplikator}, beide die \textls[120]{Factoren}, das Vielfache das \textls[120]{Produkt}. In Beziehung auf die Division heisst das Einfache der Divisor, die Zahl, die die Art des Vielfachen bestimmt, der \textls[120]{Quotient} und das Vielfache der Dividendus.

\textbf{10.} Die vornehmsten Wahrheiten, welche die Multiplikation betreffen, sind folgende:

1) Der Multiplikator mit dem Multiplikandus multiplicirt, gibt eben das Produkt, was die Multiplikation des letztern mit dem erstern gibt, oder die Factoren lassen sich verwechseln; \(a\,.\,b=b\,.\,a\).

2) Wenn der \SourceUncertain{Multiplikator}{Mulciplikator} ein Produkt ist, so kann man anstatt den M-andus mit dem M-tor zu m-ciren, den M-andus mit dem einen Faktor des M-ators und das daraus entstandene Produkt mit dem zweiten Faktor multipliciren; \((a\,.\,b)\,.\,c=a\,.\,(b\,.\,c)\).

3) Ein Product aus mehreren Faktoren bleibt unverändert, in welcher Ordnung man auch diese Faktoren nimmt;
\[
a\,.\,b\,.\,c\,.\,d=a\,.\,d\,.\,c\,.\,b=c\,.\,b\,.\,a\,.\,d\quad\text{\&cc.}
\]

4) Es ist gleichgültig, ob man den M-andus auf einmal oder seine Theile einzeln mit dem M-tor m-cirt und die daraus entstehenden Produkte addirt: \((a+b)\,.\,c=ac+bc\).

5) Es ist gleichgültig, ob man mit dem M-tor auf einmal oder mit seinen Theilen einzeln den M-andus m-cirt, und die Produkte vereinigt;
\[
a(b+c)=ab+ac.
\]

\textbf{11.} Die Division lehrt aus dem Vielfachen und Einfachen die Grösse finden, welche die Art des Vielfachen bestimmt. Hier sind also drei Grössen völlig in derselben Beziehung auf einander, wie bei der Multiplikation, und was dort von ihnen bewiesen wird, muss auch hier gelten, nur dass man die bei dieser Rechnungsart üblichen Namen hier statt der bei der Multiplikation gewöhnlichen gebraucht. Wenn dort bewiesen wird, dass Multipl-tor und M-andus sich verwechseln lassen, (d. i. dass das Einfache sich als eine Bestimmungsgrösse des Vielfachen und die Best[immungs]grösse des Vielfachen
\clearpage\SourceLeaf{68}\HistoricalHead{61}{R}{ZUR METAPHYSIK DER MATHEMATIK.}
\noindent sich als das Einfache ansehen lasse) so heisst das hier soviel, als Quotient und Divisor lassen sich verwechseln; und ist folglich der Quotient und Dividendus gegeben, so findet man den Divisor durch völlig dieselbe Operation, als wenn der Divisor und der Dividendus gegeben wäre. Daher sieht man, dass, ungeachtet drei Combinationen möglich sind, dennoch nur zwei Rechnungsarten entstehen.

\bigskip\bigskip
\begin{center}BEMERKUNG.\end{center}

{\small \textsc{Sartorius von Waltershausen} bemerkt in seiner Schrift \textit{Gauss zum Gedächtniss} (1856, S. 80, vergl. auch Werke VIII, Seite 267), \textsc{Gauss} habe sich in früherer Zeit, als er noch daran denken musste, irgendwo als Lehrer der Mathematik aufzutreten, ein Papier ausgearbeitet, auf dem er die Anfänge der Mathematik philosophisch entwickelt habe. Dieses Papier enthält (vergl. auch die Bemerkung von P.~\textsc{Stäckel}, Werke VIII, S. 268) die vorstehend abgedruckte Notiz, die man also auf eine recht frühe Zeit, etwa die ersten Jahre des XIX. Jahrhunderts, zu datieren hätte\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\footnotetext{Auf S. 98 der angeführten Schrift gibt \textsc{Sartorius von Waltershausen} eine mündliche Äusserung von \textsc{Gauss} wieder, in der auf den ersten Satz unserer Notiz (»Gegenstand der Mathematik sind alle extensive Grössen usw.«, siehe oben S. 50) ausdrücklich bezug genommen wird.}\endgroup. In der Werke X 1, S. 396 abgedruckten Aufzeichnung, die aus den Jahren 1825—26 stammt, finden wir in gewissem Sinne eine Fortführung der Gedanken, die in der vorstehenden älteren Notiz entwickelt werden, und dies zeigt die Zulässigkeit der gewählten Überschrift. — Metaphysik bedeutet nämlich bei \textsc{Gauss} und überhaupt zu \textsc{Gauss}' Zeit nicht etwa die Lehre vom Übersinnlichen, sondern das innere Wesen, den Kern eines Gegenstandes, in dem Sinne wie es \textsc{Goethe} meint, wenn er Faust sagen lässt »dass ich erkenne, was die Welt im Innersten zusammenhält«. So verstehen die Mathematiker des XVIII. Jahrhunderts unter der Metaphysik einer Beweisführung den Grundgedanken, aus dem der Beweis geschöpft ist, und ähnlich spricht auch \textsc{Gauss} z. B. in dem Briefe an \textsc{Bessel} vom 28. Febr. 1839 \SourceUncertain{(}{}\textit{Briefwechsel} Nr. 176, S. 523) von der in der \textit{Theoria Motus} angewandten Metaphysik für die Methode der kleinsten Quadrate, in dem oben (Nr. 1) abgedruckten Briefe an \textsc{Hansen} von der Metaphysik der Raumlehre und der der negativen und komplexen Grössen, in dem Briefe an \textsc{Drobisch} (Werke X 1, S. 101) von der Metaphysik der Mathematik, in dem an \textsc{Grassmann} (ebenda S. 436), wie auch in der \textit{Anzeige} (Werke II, S. 175\SourceUncertain{)}{}, von der Metaphysik der komplexen bezw. imaginären Grössen usw. Man wird also dem, was \textsc{Gauss} im Auge hat, wenn er von der »Metaphysik« der Mathematik oder einzelner mathematischer Disziplinen handelt, am nächsten kommen, wenn man ihm das moderne Wort »Grundlagenforschung«, wenn auch nicht immer im Sinne von Axiomatik, an die Seite stellt.\par}

\begin{flushright}\small\textsc{Schlesinger}.\end{flushright}
\clearpage\endgroup

%% ---- begin parts/varia_14_philosophen_069_070.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{69}\HistoricalHead{62}{L}{VARIA.}
\vspace*{3\baselineskip}
\pdfbookmark[0]{14. Über Philosophen. Schwerpunkt eines Körpers.}{orig-div-varia_14_philosophen_069_070-0}\hypertarget{orig-div-varia_14_philosophen_069_070-0}{}\zlabel{orig-div-varia_14_philosophen_069_070-0}\begin{center}\large\textbf{14. Über Philosophen.\quad Schwerpunkt eines Körpers.}\end{center}
\begin{center}\rule{.7\textwidth}{.3pt}\\[2pt]\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} IV, Altona 1862, S. 332 ff.]\\[-2pt]\rule{.7\textwidth}{.3pt}\end{center}

\begin{center}[1.]\end{center}
\begin{center}\textsc{Schumacher} an \textsc{Gauss}.\quad Altona, 29. Oktober 1844.\end{center}
\{Ich sah neulich in \textsc{Wolfs} \textit{Anfangsgründe der Mathem. Wiss.}[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{Christian Freiherr v. Wolf}, \textit{Anfangsgründe aller Mathematischen Wissenschaften}, 4 Bände, Halle 1710 und zahlreiche spätere Auflagen.]}\endgroup] . . . .; und fand zu meinem Erstaunen eine Nachlässigkeit und Verwirrung der Begriffe in manchen Definitionen, die man einem Philosophen ex professo schwerlich zutrauen sollte. Z. B. Anfangsgründe der Mechanik, 17te Erklärung:
\begin{quote}\noindent 34. Der Mittelpunct der Schwere (centrum gravitatis) ist derjenige \textls[120]{Punct}, dadurch \textls[120]{der Körper} in zwei gleichschwere[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{»Gleichwichtige« hat \textsc{Wolf}.]}\endgroup] Theile getheilt wird.\end{quote}
\noindent Ein Körper kann also durch einen Punct in zwei Theile getheilt werden. Es ist kein Druckfehler, denn unmittelbar folgt:
\begin{quote}\noindent 35. Der M[ittelpunct] der Grösse (centrum magnitudinis) ist derjenige, dadurch \textls[120]{der Körper} in zwei gleichgrosse Theile getheilt wird.\}\end{quote}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .

\bigskip\Needspace{13\baselineskip}
\begin{center}[2.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 1. November 1844.\end{center}
\noindent\hspace*{\parindent}. . . . Dass Sie einem Philosophen ex professo keine Verworrenheiten in Begriffen und Definitionen zutrauen, wundert mich fast. Nirgends mehr sind solche ja zu Hause, als bei Philosophen, die keine Mathematiker sind, und \textsc{Wolf} war kein Mathematiker, wenn er auch wohlfeile Compendien gemacht hat. Sehen Sie sich doch nur bei den heutigen Philosophen um, bei
\clearpage\SourceLeaf{70}\HistoricalHead{63}{R}{ÜBER PHILOSOPHEN. SCHWERPUNKT.}
\noindent\textsc{Schelling}, \textsc{Hegel}, \textsc{Nees von Esenbeck} und Consorten, stehen Ihnen nicht die Haare bei ihren Definitionen zu Berge? Lesen Sie in der Geschichte der alten Philosophie, was die damaligen Tagesmänner \textsc{Plato} und andere (\textsc{Aristoteles} will ich ausnehmen) für Erklärungen gegeben haben. Aber selbst mit \textsc{Kant} steht es oft nicht viel besser; seine Distinction zwischen analytischen und synthetischen Sätzen ist meines Erachtens eine solche, die entweder nur auf eine Trivialität hinausläuft oder falsch ist. Was übrigens \textsc{Wolf} hat sagen \textls[120]{wollen}, scheint mir zu sein: »In jedem Körper gibt es\SourceUncertain{,}{.} wie sich nachweisen lässt, einen und nur Einen Punkt, der die Eigenschaft hat, dass jede durch ihn gelegte Ebene den Körper in zwei Stücke (oder sit venia verbo Hälften) scheidet, die« — nicht wie \textsc{Wolf} sagt gleich schwer sind, sondern — »in Beziehung auf diese Ebene gleiche Momente haben: diesen Punkt nennt man den Schwerpunkt«. — Einen Punkt, der auf ähnliche Art verstanden, einen Körper in zwei gleich grosse Hälften zertheilte, gibt es im Allgemeinen nicht, sondern nur in speciellen Fällen, man müsste denn anstatt gleich grosser Hälften, gleichmomentige Räume verstehen, wo dann [der] Mittelpunkt der Grösse, der Schwerpunkt eines den Raum homogen erfüllenden Körpers wäre. . . . . . .

\bigskip\bigskip
\begin{center}BEMERKUNG.\end{center}
{\small Äusserungen von \textsc{Gauss} über Philosophen finden sich nur spärlich. Abgesehen von einer Stelle in dem Briefe an \textsc{Drobisch} vom 14. Aug. 1834 (Werke X 1, S. 106) beziehen sich die meisten auf \textsc{Kants} Lehre vom Raum (so \textit{Anzeige}, 1816, Werke VIII, S. 172; \textit{Anzeige}, 1831, Werke II, S. 177 Fussnote; Brief an W. \textsc{Bolyai} vom 6. März 1832, Werke VIII, S. 224; Brief an \textsc{Schumacher} vom 8. Febr. 1846, Werke VIII, S. 247), während die vorstehend wiedergegebene Briefstelle zu \textsc{Kants} Lehre von den analytischen und synthetischen Urteilen Stellung nimmt. Nach einer mündlich überlieferten Äusserung des Jenenser Botanikers \textsc{Schleiden} (siehe A. \textsc{Galle}, \textit{Das Weltall}, 24, 1925, S. 230) soll \textsc{Gauss} sich eingehend mit Schriften von \textsc{Kant} beschäftigt haben.\par
\begin{flushright}\textsc{Schlesinger}.\end{flushright}}
\clearpage\endgroup

%% ---- begin parts/varia_15_ulughbe_071_075.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{71}\HistoricalHead{64}{L}{VARIA.}

\vspace*{2\baselineskip}
\pdfbookmark[0]{15. Mittelpunktsgleichung nach Ulughbe in Zeittertien.}{orig-div-varia_15_ulughbe_071_075-0}\hypertarget{orig-div-varia_15_ulughbe_071_075-0}{}\zlabel{orig-div-varia_15_ulughbe_071_075-0}\begin{center}{\large\textbf{15.\quad Mittelpunktsgleichung nach Ulughbe in Zeittertien.}}\end{center}

\begin{center}\([=]\ 4\cdot\frac{36525}{36625}\,\mathrm{Arc}\sin e\sin\mathrm{Anom}[\mathrm{alie}]\)\end{center}

\noindent\(e=0{,}0237037\)\hfill\(\log e\,[=]\,8{,}5276776\)\hfill Aphelium \([=]\ 93^0\,0'\,18''\)

\medskip
\begin{center}
\begin{tabular}{r|r|l@{\;}r|r|r|l@{\;}r}
\hline\hline
\multicolumn{1}{c|}{\([A]\)} & \multicolumn{1}{c|}{[\(Z\) nach} & \multicolumn{2}{c|}{[\(\mu\)} & \multicolumn{1}{c|}{[\(A-\alpha\)} & \multicolumn{1}{c|}{[\(Z\)} & \multicolumn{2}{c}{\(\Delta Z\)} \\
 & \multicolumn{1}{c|}{\textsc{Ulugh Beigh}]} & \multicolumn{2}{c|}{nach \textsc{Gauss}]} & \multicolumn{1}{c|}{nach \textsc{Gauss}]} & \multicolumn{1}{c|}{nach \textsc{Gauss}]} & \multicolumn{2}{c}{G. minus U. B.} \\
\multicolumn{1}{c|}{[1]} & \multicolumn{1}{c|}{[2]} & \multicolumn{2}{c|}{[3]} & \multicolumn{1}{c|}{[4]} & \multicolumn{1}{c|}{[5]} & \multicolumn{2}{c}{[6]} \\
\hline\hline
\(0^0\) & \(27414'''\) & \(+\) & 27698\(\overset{\prime\prime\prime}{,}\)78\rlap{[*)]} & \textit{0} & 27415\(\overset{\prime\prime\prime}{,}\)22 & \(+\) & 1\(\overset{\prime\prime\prime}{,}\)22 \\
10 & 39286 & & 27530,34 & \(+\)\,\textit{11703,44} & 39287,10 & \(+\) & 1,10 \\
20 & 50740 & & 26525,18 & \textit{22151,39} & 50740,21 & \(+\) & 0,21 \\
30 & 60575 & & 2\SourceUncertain{4}{1}713,87 & \textit{30174,66} & 60574,79 & \(-\) & 0,21 \\
40 & 67752 & & 22151,59 & \textit{34789,38} & 67751,79 & \(-\) & 0,21 \\
\end{tabular}
\end{center}

\begin{center}[Zu \(Z\) hinzugefügte Constante nach \textsc{Gauss} \(=\) 55114\('''\).]\end{center}

\noindent\rule{.3\textwidth}{.4pt}

[*) Die Zahl enthält einen kleinen Rechenfehler; sie sollte sein: 27698,72.]

\noindent[**)\quad »\quad »\quad »\quad »\quad »\quad »\quad »\quad »\quad »\ : 89622,10.]
\clearpage\SourceLeaf{72}\HistoricalHead{65}{R}{MITTELPUNKTSGLEICHUNG NACH ULUGH BEIGH.}\HistoricalFoot{XII.}{9}
Die berechneten Werthe enthalten noch Fehler
\[
+0\overset{\prime\prime\prime}{,}278\sin 2A+0\overset{\prime\prime\prime}{,}108-0\overset{\prime\prime\prime}{,}217\sin A-0\overset{\prime\prime\prime}{,}443\cos A.
\]
Nähme man noch einen Fehler an von \(+0\overset{\prime\prime\prime}{,}732\cos 2A\), so würde die Übereinstimmung noch sehr vergrössert: allein ein solcher Fehler ist unzulässig.

\noindent\begin{tabular}{@{}l l}
\hspace*{\parindent}Corrigirte Constante & \(55113\overset{\prime\prime\prime}{,}722\)\,[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup].\\
Correction von \(e\) & \(-0{,}00000055148\)\\
\end{tabular}
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Über vermutlich unterlaufene Rechenfehler siehe S. 67 unten.]}\endgroup
\[
e=0{,}0337031485\qquad\log e=8{,}5276705
\]
\noindent\begin{tabular}{@{}l l}
Correct[ion] von Aphelium & \(-1\overset{\prime\prime}{,}4430\)\\
Also Aphelium & \(93^0\,0'\,16\overset{\prime\prime}{,}557\)\\
Correction der Schiefe & \(-0\overset{\prime\prime}{,}16054\)\,[\textsuperscript{*)}]\\
Also Schiefe & \(23^0\,30'\,16\overset{\prime\prime}{,}83946\).\\
\end{tabular}

\bigskip\bigskip
\begin{center}BEMERKUNGEN.\end{center}
\small
In den »Allgemeinen Geographischen Ephemeriden«, herausgegeben von v. \textsc{Zach}, dritter Band, Februar 1799, Seite 179, sind aus einem Briefe von \textsc{Burckhardt} an \textsc{Zach} einige Mitteilungen über die astronomischen Tafeln \textsc{Ulugh Beighs}, des Fürsten von Samarkand und bekannten Astronomen aus dem XV. Jahrhundert, abgedruckt. Dabei findet sich auch ein Abdruck von »\textit{Ulugh Beighs Zeitgleichungstafel im Auszuge, zur Verwandlung der mittleren Zeit in scheinbare}«. Dieser Tafel liegen nach \textsc{Burckhardt} die Werte:
\begin{center}\begin{tabular}{@{}l l}
Schiefe der Ekliptik & \(=23^0\,30'\,17''\)\\
Länge des Apheliums & \(=92^0\,36'\,37''\)\\
Grösste Mittelpunktsgleichung & \(=\phantom{0}1^0\,55'\,53\overset{\prime\prime}{,}2\)\\
\end{tabular}\end{center}
\noindent zu Grunde, und die Zeitgleichung ist um die Konstante \(15'\,17''\) vergrössert worden, um durchweg positive Werte zu erhalten.

\textsc{Gauss} hat 1799 diese Zeitgleichungstafel einer Nachrechnung unterworfen und schärfere Werte der dort benutzten Konstanten abzuleiten versucht, wobei er die Methode der kleinsten Quadrate bereits in vollem Umfange angewandt hat. Er schrieb darüber an \textsc{Zach} in einem Briefe, der nicht mehr erhalten ist, und spricht sich später öfter darüber aus, besonders in einem Briefe an \textsc{Schumacher} vom 3. Dezember 1831; die auf diese Rechnung und auf die »Entdeckung« der Methode der kleinsten Quadrate bezüglichen Briefstellen sind in den Werken VIII, S. 136—141 und X 1, S. 373 und 380 abgedruckt.

Die Papiere mit den Rechnungen, die den Beweis für diese frühe, im Frühjahr 1799 gemachte Anwendung der Methode erbringen sollten, waren nach dem Briefe an \textsc{Olbers} vom 24. Januar 1812 (Werke VIII, S 140) »verloren gegangen«. Indessen scheint es (vergl. die Bemerkung, Werke X 1, S. 445, Fussnote *)), dass \textsc{Gauss} wenigstens einen Teil jener Papiere im Jahre 1850 wiedergefunden hat, zusammen mit Aufzeichnungen über den Grad der Konvergenz der Entwicklung der Mittelpunktsgleichung. Über
\clearpage\SourceLeaf{73}\HistoricalHead{66}{L}{VARIA.}
\noindent diese Aufzeichnungen berichtet \textsc{Gauss} nämlich in Briefen an \textsc{Schumacher} vom 6. Dezember 1849 und 5. Februar 1850 (Werke X 1, S. 432, 433) und zwar datiert er sie in dem ersten Briefe aus dem Gedächtnis auf eines der ersten Jahre des XIX. Jahrhunderts, während er in dem Briefe vom 5. Febr. 1850 sagt, er habe jene Aufzeichnungen aufgefunden und das Blatt sei »wohl 50 \(\pm\) Jahre alt«. Dass er die Datierung jetzt bis in die letzten Jahre des XVIII. Jahrhunderts zurückverlegt, könnte seinen Grund darin haben, dass bei diesen auf die Entwicklung der Mittelpunktsgleichung bezüglichen Blättern (abgedruckt Werke X 1, S. 420—428) auch der mit Sicherheit aus dem Jahr 1799 stammende, vorstehend abgedruckte Zettel lag, der zu den 1812 vermissten Papieren gehört. In der Tat fanden sich auch im Nachlass beide Aufzeichnungen in einem gemeinsamen Umschlag. Die vorstehend abgedruckte, auf \textsc{Ulugh Beigh} bezügliche, trägt jetzt die Bezeichnung Astr. d. 7; sie enthält einen Teil der Rechnung und deren wesentliches Ergebnis, woraus sich der von \textsc{Gauss} eingeschlagene Weg lückenlos feststellen lässt.

Die Zeitgleichung setzt sich bekanntlich aus der Mittelpunktsgleichung und der Reduktion auf die Ekliptik zusammen. Der erste dieser beiden Teile ergibt sich in der \textsc{Ptolemä}ischen Theorie, gleichviel ob man den exzentrischen Kreis oder den Epizykel anwendet, aus der Formel

\medskip\noindent\hspace*{2em}1)\hfill\(\sin\mu=e\sin v=e\sin(A-\pi),\)\hfill\null\medskip

\noindent wo \(\mu\) die Mittelpunktsgleichung, \(v\) die wahre Anomalie, \(A\) die wahre Länge, \(\pi\) die Länge des Perihels und \(e\) die Exzentrizität bedeutet; letztere ist doppelt so gross, wie in der \textsc{Kepler}schen Bewegung. Zur Verwandlung der in Bogensekunden gefundenen Mittelpunktsgleichung in Sonnenzeittertien ist der Faktor \(4\cdot\frac{36525}{36625}\) hinzuzufügen. Die \textsc{Gauss}sche Rechnung nach dieser Formel ist in aller Ausführlichkeit auf dem Zettel vorhanden. Als Argument dient die wahre Länge \(A\) und nicht die mittlere, wie man fälschlich aus der der Tafel von \textsc{Burckhardt} gegebenen Überschrift schliessen könnte.

Die \textsc{Gauss}sche Berechnung der Reduktion auf die Ekliptik ist nicht mehr vorhanden; die Werte weichen zum Teil um einige Einheiten der letzten Dezimale von den strengen Werten ab. Vielleicht hat sich \textsc{Gauss} einer der vorhandenen Näherungsformeln bedient.

Die Zeitgleichung nebst der hinzuzufügenden Konstante ist dann\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{\(\alpha=\) wahre Rektaszension, \(c=\) Konstante, \(A-\alpha=\) Reduktion auf die Ekliptik.}\endgroup

\medskip\noindent\hspace*{2em}2)\hfill\(Z=(A-\alpha)-\mu+c\)\hfill\null\medskip

Beim Abdruck des Zettels ist die ausführliche Berechnung der Mittelpunktsgleichung unterdrückt worden; dagegen sind in der Tabelle zu den Angaben des Originals zwei Spalten hinzugefügt. Das Original enthält ausser dem Argument nur die Spalten 2, 5 und 6. Die Zahlen der Spalte 3 sind der Originalrechnung der Mittelpunktsgleichung entnommen, die Spalte 4 der Übersicht halber aus den \textsc{Gauss}schen Werten abgeleitet und hinzugefügt worden.

Die Angaben \textsc{Ulugh Beigh}s sind in mittleren Sonnenzeittertien ausgedrückt; \textsc{Gauss} legt seiner Rechnung die zum Teil abgerundeten, durch die Ausgleichung zu verbessernden Näherungswerte

\begin{center}
\begin{tabular}{@{}l@{\ }c@{\ }l@{}}
Exzentrizität & \(=\) & \(0,0337037\)\\
Aphelium & \(=\) & \(93^0\,0'\,18''\)\\
Schiefe & \(=\) & \(23^0\,30'\,17''\)\\
Hinzuzufügende Konstante & \(=\) & \(55114\) Zeittertien
\end{tabular}
\end{center}

\noindent zugrunde und rechnet bis auf Hundertstel Tertien. Er bildete (Spalte 6) die Differenz, \textsc{Gauss} minus \textsc{Ulugh Beigh} \(=\Delta Z\). Diese Differenz zeigte einen deutlichen Gang und musste sich daher zu einer Ausgleichung nach der Methode der kleinsten Quadrate eignen. Hierbei muss auffallen, dass dieser Gang nicht stärker durch die Abrundung von \textsc{Ulugh Beigh}s Zahlen auf volle Tertien verwischt wird. Bei seiner Rechnung
\clearpage\SourceLeaf{74}\HistoricalHead{67}{R}{BEMERKUNGEN.}\HistoricalFoot{}{9\,*}
\noindent hat \textsc{Gauss} Gelegenheit genommen, die Werte der Spalte 2 für \(A=0^0,\ 100^0,\ 160^0\) zu verbessern, da der \textsc{Burckhardt}sche Abdruck hier offenbar Druckfehler enthält. Dort lauten die Angaben \(7'\,16''\,54'''=26214'''\), \(12'\,53''\,16'''=46396'''\), \(16'\,14''\,27'''=58467'''\).

Für die Ausgleichung der Grössen \(e\), \(\pi\), \(\varepsilon\) und \(c\) gelten nach den Gleichungen 1) und 2) die Bedingungsgleichungen
\[
\Delta Z=-\sin A\,.\,\Delta(e\cos\pi)+\cos A\,.\,\Delta(e\sin\pi)+\sin 2A\,.\,\Delta(\mathrm{tg}\,\tfrac{1}{2}\varepsilon^2)+\Delta c,
\]
\noindent wenn man \(\mu\), \(A-\alpha\) und \(\mathrm{tg}\,\tfrac{1}{2}\varepsilon^2\) als kleine Grössen ansieht\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\footnotetext{\(\varepsilon=\) Schiefe der Ekliptik. --- Mit Vernachlässigung von \(\mathrm{tg}\,\tfrac{1}{2}\varepsilon^4\) ist \(A-\alpha=\mathrm{tg}\,\tfrac{1}{2}\varepsilon^2\,.\,\sin 2A\).}\endgroup.

Infolge des Fortschreitens des Arguments \(A\) in gleichen Intervallen werden die Normalgleichungen zur Bestimmung der Unbekannten besonders einfach, nämlich
\[
\begin{array}{@{}l@{\;}l@{}}
18\,\Delta(e\cos\pi) & =-0\overset{\prime\prime\prime}{,}041\\
18\,\Delta(e\sin\pi) & =-7\overset{\phantom{\prime\prime\prime}}{,}276\\
18\,\Delta(\mathrm{tg}\,\tfrac{1}{2}\varepsilon^2) & =+3\overset{\phantom{\prime\prime\prime}}{,}002\\
36\,\Delta c & =-0\overset{\phantom{\prime\prime\prime}}{,}11
\end{array}
\]
\noindent womit man, abweichend von \textsc{Gauss}, erhält:
\[
\Delta Z=+0\overset{\prime\prime\prime}{,}002\sin A-0\overset{\prime\prime\prime}{,}404\cos A+0\overset{\prime\prime\prime}{,}167\sin 2A-0\overset{\prime\prime\prime}{,}003.
\]

\textsc{Gauss} hat aber offenbar den Wert für \(A=260^0\) fortgelassen, weil er so stark abweicht, dass er, ausser den drei oben erwähnten, ebenfalls als fehlerhaft anzunehmen ist; hiermit ändern sich die Normalgleichungen wie folgt:
\[
\begin{array}{@{}r@{\;}l@{\;}l@{\quad}r@{\;}l@{\;}l@{\quad}r@{\;}l@{\;}l@{\quad}r@{\;}l@{\;}l@{\;}r@{\;}l@{\;}l@{}}
{+} & 17{,}035 & \Delta(e\cos\pi) & {-} & 0{,}171 & \Delta(e\sin\pi) & {+} & 0{,}337 & \Delta(\mathrm{tg}\,\tfrac{1}{2}\varepsilon^2) & {+} & 0{,}985 & \Delta c & {+} & 3\overset{\prime\prime\prime}{,}544 & =0\\
{-} & 0{,}171 & \text{»} & {+} & 17{,}975 & \text{»} & {+} & 0{,}060 & \text{»} & {+} & 0{,}174 & \text{»} & {+} & 7\overset{\phantom{\prime\prime\prime}}{,}910 & =0\\
{+} & 0{,}337 & \text{»} & {+} & 0{,}060 & \text{»} & {+} & 17{,}888 & \text{»} & {-} & 0{,}342 & \text{»} & {-} & 4\overset{\phantom{\prime\prime\prime}}{,}247 & =0\\
{+} & 0{,}985 & \text{»} & {+} & 0{,}174 & \text{»} & {-} & 0{,}342 & \text{»} & {+} & 35{,}000 & \text{»} & {-} & 3\overset{\phantom{\prime\prime\prime}}{,}530 & =0.
\end{array}
\]
\noindent Ihre Lösung führt zu den Werten
\[
\text{3)}\hspace{6em}
\begin{array}{@{}l@{\;}l@{\qquad\qquad}l@{\;}l@{}}
\Delta(e\cos\pi) & =+0\overset{\prime\prime\prime}{,}224 & \Delta(\mathrm{tg}\,\tfrac{1}{2}\varepsilon^2) & =+0\overset{\prime\prime\prime}{,}245\\
\Delta(e\sin\pi) & =-0\overset{\phantom{\prime\prime\prime}}{,}444 & \Delta c & =+0\overset{\phantom{\prime\prime\prime}}{,}112.
\end{array}
\]

Diese Zahlen stimmen so nahe mit den \textsc{Gauss}schen überein, dass kein Zweifel über den von ihm eingeschlagenen Weg bestehen kann; vielleicht sind auch bei dieser Rechnung, die nicht mehr vorhanden ist, kleinere Rechenfehler unterlaufen.

Aus \textsc{Gauss}' Werten für die Fehler
\[
\begin{array}{@{}l@{\;}l@{\qquad\qquad}l@{\;}l@{}}
\Delta(e\cos\pi) & =+0\overset{\prime\prime\prime}{,}217 & \Delta(\mathrm{tg}\,\tfrac{1}{2}\varepsilon^2) & =+0\overset{\prime\prime\prime}{,}278\\
\Delta(e\sin\pi) & =-0\overset{\phantom{\prime\prime\prime}}{,}443 & \Delta c & =+0\overset{\phantom{\prime\prime\prime}}{,}108
\end{array}
\]
\noindent erhält man die Korrektionen
\[
\begin{array}{@{}l@{\;}l@{}}
\text{der Exzentrizität} & =-0{,}000\,000\,55148\\
\text{der Länge des Apheliums} & =-1\overset{\prime\prime}{,}4391\\
\text{der Schiefe der Ekliptik} & =-0\overset{\prime\prime}{,}32100\\
\text{der Konstanten} & =-0{,}108\ \text{Zeittertien.}
\end{array}
\]

Der erste dieser Werte stimmt genau mit dem \textsc{Gauss}schen überein, der zweite sehr nahe. Bei der Korrektion der Schiefe hat \textsc{Gauss} offenbar versehentlich\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\footnotetext{Siehe S. 65.}\endgroup{} den halben Wert genommen, da ja in der Tat die Grösse \(\tfrac{1}{2}\varepsilon\) in den Formeln vorkommt. Ebenso\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\endgroup{} dürfte \textsc{Gauss} bei der Berechnung der »Corrigirten Constanten« den Faktor des Arguments \(\sin 2A\), nämlich \(0{,}278\) anstatt \(0{,}108\) genommen haben.
\clearpage\SourceLeaf{75}\HistoricalHead{68}{L}{VARIA.}
Die \textsc{Gauss}sche Bemerkung über den Fehler mit dem Argument \(\cos 2A\) erklärt sich, wenn man bei der Ausgleichung noch das Glied mit diesem Argument berücksichtigt. Man erhält dann, wieder mit Ausschluss des Wertes für \(A=260^0\):
\[
-0\overset{\prime\prime\prime}{,}183\sin A-0\overset{\prime\prime\prime}{,}437\cos A+0\overset{\prime\prime\prime}{,}231\sin 2A+0\overset{\prime\prime\prime}{,}722\cos 2A+0\overset{\prime\prime\prime}{,}091.
\]
Das Glied in \(\cos 2A\) ist hier bei weitem das grösste und doch ist ein solches durch die Form der Funktion nicht gerechtfertigt. Es ist zu erwarten, dass die Übereinstimmung, wie \textsc{Gauss} sagt, bei Mitnahme dieses Gliedes »noch sehr vergrössert« wird. Man findet nach der Ausgleichung, mit Unterdrückung des Wertes für \(A=260^0\), die Summe der Fehlerquadrate
\begin{center}
\begin{tabular}{@{}l@{\qquad}c@{\quad}l@{}}
mit Rücksicht auf das Glied in \(\cos 2A\) & zu & \(6,17\)\\
ohne diese Rücksicht & » & \(15,34\).
\end{tabular}
\end{center}
\textsc{Gauss} sagt in dem Briefe an \textsc{Schumacher} vom 3. Dezember 1831 (Werke VIII, S. 138), dass seine Rechnung »zu manchen ganz kuriosen Resultaten geführt« habe, was nach dem Vorigen verständlich ist.

Nach dem Ergebnis der Rechnung hat der Gang der Differenzen \textsc{Gauss} minus \textsc{Ulugh Beigh} als Hauptglied ein solches von der Periode \(\pi\), was schon der blosse Anblick lehrt, der vier Nullstellen zeigt. Da diese Nullstellen nicht bei \(A=0^0\), \(90^0\), \(180^0\), \(270^0\) liegen, sich dort vielmehr Maxima zeigen, so muss bei der Kleinheit der übrigen Glieder, neben dem in \(\sin 2A\), ein beträchtliches in \(\cos 2A\) erscheinen. Die Bestimmung der Konstanten wird hiermit gegenstandslos und das Merkwürdige bleibt der ausgeprägte Gang der Differenzen nach dem genannten Gliede.

\begin{flushright}\textsc{Brendel}.\end{flushright}
\clearpage\endgroup

%% ---- begin parts/varia_16_encke_076_078a.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{76}\NoSourceHead
\pdfbookmark[0]{16. Eiu Brief an Encke.}{orig-div-varia_16_encke_076_078a-0}\hypertarget{orig-div-varia_16_encke_076_078a-0}{}\zlabel{orig-div-varia_16_encke_076_078a-0}\begin{center}\textbf{16.\quad Eiu Brief an Encke.}\end{center}

\begin{center}\textsc{Gauss} an \textsc{Encke}.\quad 9. Juli 1826.\end{center}

\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent Den Gebrauch, den Sie bei Ihren Vorlesungen von solchen Dingen machen, die meinen Vorträgen etwa eigenthümlich sein möchten, kann ich ganz Ihrer Beurtheilung überlassen.

Ich habe jetzt angefangen einen 3\textsuperscript{ten} Theil oder ein \textit{Supplementum} meiner \textit{Theoria Combinationis Observationum}[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textit{Supplementum theoriae combinationis observationum etc.}\quad Werke IV, S. 55.]}\endgroup] aufzusetzen für den Fall\SourceUncertain{.}{,} wo die Data der Aufgabe nicht in \textls[120]{der} Form vorliegen, die im 1\textsuperscript{ten} Theile vorausgesetzt wird. Ob man gleich sie immer in diese Form bringen \textls[120]{kann}, so ist es doch oft vortheilhafter es nicht zu thun, sondern die Aufgabe auf eine ganz eigne Art zu behandeln. Was mir bei dieser Ausarbeitung vorzüglich viel Plage macht, ist die Wahl der Bezeichnungen. Ihnen ist es nicht unbekannt, dass ich bei allen meinen Arbeiten darauf immer grosse Sorgfalt gewandt habe, gewöhnlich \textls[120]{viel} grössere, als man nachher der Arbeit ansieht. Wenn das Griechische Alphabeth durchweg dem Lateinischen correspondirte und die grossen Griechischen Buchstaben dann auch durchweg von den Lateinischen verschieden wären, würde man den Zweck der grössten, elegantesten Übersichtlichkeit viel leichter erreichen. Das Deutsche Alphabeth ist mir immer nur ein Nothbehelf, zu dem ich mich ungern entschliesse, und eben so wenig mag ich die oben und unten zugleich accentuirten Bezeichnungen leiden. In dem gegenwärtigen Fall vergrössert sich die Schwierigkeit durch einen Nebenumstand. Nemlich fast alle Relationen in der 2\textsuperscript{ten} Behandlung haben eine bewunderungswürdige Analogie zu denen der erstern, so dass sich analytisch betrachtet fast ganz dieselben Gleichungen ergeben, obwohl hier die darin vorkommenden Grössen etwas ganz anderes bedeuten.
\clearpage\SourceLeaf{77}\HistoricalHead{70}{L}{VARIA.}
Aber hin und wieder reichen die Alphabethe nicht aus, immer eine symmetrische Bezeichnung zu gewinnen. Ich denke bei dieser Abhandlung auch einige Zahlenbeispiele zu geben, von meinen und \textsc{Krayenhoffs} Messungen entlehnt; durch jenes wird dann \textls[120]{implicite} das unverständige Urtheil über meine Dreiecke im Lüneburgischen, welches \textsc{Zach} vor einigen Jahren sich nicht geschämt hat, in seiner Corr. zu drucken[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Siehe Correspondance astronomique etc. du Baron \textsc{de Zach}, vol. X (Genève 1824), S. 164.]}\endgroup], beseitigt, und von welchem ich natürlicherweise explicite keine Notiz nehmen kann.

Zugleich wird das Verständniss dadurch erleichtert. Meine beiden ersten Abhandlungen über diesen Gegenstand[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{\textit{Theoria combinationis observationum etc.} Pars prior, Werke IV, S. 1, Pars posterior, ibid. S. 27.]}\endgroup] sind, wie mir scheint, noch von wenigen in sucum et sanguinem verwandelt.

Ein junger Deutscher aus Aachen, \textsc{Dirichlet}, der sich in Paris aufhält, hat mir vor kurzem eine kleine Abhandlung aus der höheren Arithmetik[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{P. G. \textsc{Lejeune Dirichlet}, \textit{Mémoire sur l'impossibilité de quelques équations indéterminées du cinquième degré,} Paris 1825, Imprimerie de \textsc{Huzard-Courcier}, \textsc{Dirichlet}s Werke I, S. 1 ff.]}\endgroup] zugesandt, welche ein ausgezeichnetes Talent verräth. Je seltener die Beispiele sind, dass jemand sich mit diesen Gegenständen vertraut macht --- in Deutschland weiss ich gar keines --- und jemehr ich überzeugt bin, dass dies eines der besten Mittel ist, das Mathematische Talent auch für andere, ganz verschiedene Zweige der Mathematik zu schärfen, um so erfreulicher ist mir das Phänomen und um so betrübender würde es sein, wenn sein Vaterland, Preussen, sich zuvorkommen liesse und Frankreich sich auch dieses ausgezeichnete Talent zueignete. Vielleicht haben Sie einmahl Gelegenheit die Aufmerksamkeit geltender Personen auf dasselbe zu lenken. Soweit sich über den Charakter des jungen Mannes aus seinem Briefe[\begingroup\GaussNewcommand{\thefootnote}{\textdagger)}\footnotemark\GaussNewcommand{\thefootnote}{[\textdagger)}\footnotetext{Dieser vom 28. Mai 1826 aus Paris datierte Brief ist abgedruckt in \textsc{Dirichlet}s Werken II, S. 373, 374; das Antwortschreiben von \textsc{Gauss} vom 13. September 1826 findet sich in \textsc{Gauss}' Werken II, S. 514, 515.]}\endgroup] schliessen lässt, würde es, glaube ich, auch in dieser Rücksicht Ihnen angenehm sein müssen, wenn er in Berlin fixirt werden könnte. . . . . . . . . .

\bigskip\bigskip
\begin{center}BEMERKUNGEN.\end{center}
{\small Auf das in der \textsc{Zach}schen Correspondance astronomique enthaltene Urteil über die Lüneburgischen Dreiecke wurde \textsc{Gauss} aufmerksam gemacht durch \textsc{Olbers} in dem Briefe vom 8. Juni 1824 (W. \textsc{Olbers},}
\clearpage\SourceLeaf{78}\HistoricalHead{71}{R}{BRIEF AN ENCKE.\quad KINDERSTERBLICHKEIT.}
{\small\noindent\textit{Sein Leben und seine Werke}, II, 2, S. 310) und durch \textsc{Bessel} in dem Briefe vom 23. Oktober 1824 (\textit{Briefwechsel}, S. 440). Eine Äusserung von \textsc{Gauss} über diesen Angriff in dem Briefe an \textsc{Bessel} vom 15. Januar 1825 \SourceUncertain{(}{}\textit{Briefwechsel}, S. 444\SourceUncertain{)}{} und der Wortlaut des Angriffs selbst ist wiedergegeben in dem Aufsatz von A. \textsc{Galle}, \textit{Über die geodätischen Arbeiten von Gauss}, Werke XI\,2, Abhandl. 1, S. 93, 94 Fussnote. --- Der erste, hier weggelassene Teil des vorstehend abgedruckten Briefes an \textsc{Encke} enthält unter anderem die Tabelle von \textsc{Gauss}' Pallas-Beobachtungen, die aus einem Briefe an \textsc{Bode} vom 10. Juli 1826 im Astronomischen Jahrbuch für 1829 (Berlin 1826), S. 144, 145 (Werke VI, S. 454, 455) wiedergegeben ist.

\begin{flushright}\textsc{Schlesinger}.\end{flushright}}

\bigskip
\begin{center}\rule{.3\textwidth}{.4pt}\end{center}
\bigskip
\clearpage\endgroup

%% ---- begin parts/varia_17_kindersterblichkeit_078b_079.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{orig-native-78b}{}\HistoricalHead{71}{R}{BRIEF AN ENCKE.\quad KINDERSTERBLICHKEIT.}
\pdfbookmark[0]{17. Kindersterblichkeit.}{orig-div-varia_17_kindersterblichkeit_078b_079-0}\hypertarget{orig-div-varia_17_kindersterblichkeit_078b_079-0}{}\zlabel{orig-div-varia_17_kindersterblichkeit_078b_079-0}\begin{center}{\Large\textbf{17.\quad Kindersterblichkeit.}}\end{center}
\begin{center}\rule{.7\textwidth}{.4pt}\\[2pt]
[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} V, Altona 1863, S. 325.]\\[-2pt]
\rule{.7\textwidth}{.4pt}\end{center}

\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 12. Juli 1847.\end{center}
Anliegend übersende ich Ihnen, mein theuerster Freund, Ihrer Erlaubniss zufolge mein Schreiben an H[er]rn Geh[eimen] Conferenzrath \textsc{Collin}[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vorsitzender der dänischen Tabellen-Kommission für Sammlung statistischer Angaben. \textsc{Gauss} dankt in diesem Briefe für die Übersendung eines statistischen Werkes, die durch Vermittlung von \textsc{Schumacher} geschah.]}\endgroup]. Ich hoffe, dass die Adresse so richtig sein wird. Sie haben es zu verantworten, dass ich mir die Freiheit genommen habe, in dem Briefe einige Wünsche anzudeuten, namentlich besonders den, dass das Absterben der Kinder im frühesten Lebensalter in engern Fortschreitungsstufen angesetzt werden möchte. Veranlasst bin ich zu solchem Wunsche durch die Bemerkung, welche ich vor längerer Zeit gemacht habe, dass die in \textsc{Quetelet} gegebene Tafel (nemlich im Annuaire stereotyp.[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Gemeint ist wohl das von \textsc{Quetelet} herausgegebene »Annuaire de l'Observatoire Royal de Bruxelles« ; dieses enthält in der Tat an den weiter im Text von \textsc{Gauss} angegebenen Stellen eine \textit{Table de Mortalité}.]}\endgroup], z. B. für 1844, p. 193, für 1846, p. 185) sich für die ersten sechs Monate durch Eine Formel mit einer fast wunderbaren Übereinstimmung darstellen lässt. Ich habe dabei freilich in dem Briefe noch eine Äusserung hinzugesetzt, die ich etwas modificiren könnte, nemlich dass ich nicht genau wisse, auf welche Thatsachen \textsc{Quetelets} Angaben sich gründen. Nachdem ich nemlich jenen Brief schon beendigt und versiegelt hatte, fand ich in \textsc{Quetelet} \textit{sur l'homme} p. 144 der
\clearpage\SourceLeaf{79}\HistoricalHead{72}{L}{VARIA.}
\noindent\textsc{Rie}[c]\textsc{ke}schen Übersetzung[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{A. \textsc{Quetelet}, \textit{Sur l'homme et le développement de ses facultés, ou essai de physique sociale,} 2 voll., Paris 1835; deutsche Ausgabe besorgt von Dr. V. A. \textsc{Riecke} unter dem Titel: \textit{Über den Menschen und die Entwicklung seiner Fähigkeiten oder Versuch einer Physik der Gesellschaft,} Stuttgart 1838.]}\endgroup] Zählungen aus Westflandern, die, wie es scheint, die Grundlage der Zahlen im Annuaire gewesen sind. Ich habe jedoch deshalb den Brief nicht noch einmahl öffnen und abändern wollen.

Vielleicht interessirt Sie, wenn ich jene Formel hier beifüge. Die letzte Columne[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Die Anzahl der lebenden Kinder des Alters \(n\)]}\endgroup] nemlich wird für die ersten sechs Monate durch die Formel
\[
10000-A\sqrt[3]{n}\,,
\]
\noindent wo \(\log A=3{,}98273\) und \(n\) die Anzahl der Monate, mit einem Grade von Übereinstimmung dargestellt, den man sonst bei Mortalitätstafeln niemals findet. Weiter hinaus von 1 Jahr---4 Jahr gibt die Formel mehr als die Tafel, von 5 Jahr bis zu Ende aber weniger. Die grosse Übereinstimmung in den ersten sechs Monaten würde ich, wenn sie durch andere Zählungen in andern Ländern (versteht sich eventuell mit andern Constanten) sich gleichfalls fände, daraus erklären, dass in den ersten 6 Monaten eine vergleichungsweise geringe Complication von Todesursachen Statt findet; das nachherige Überschreiten der Todesfälle der Formel durch die Todesfälle der Wirklichkeit durch das Eintreten neuer Todesursachen, Kinderkrankheiten, die eben erst im zweiten Halbjahre zum Vorschein kommen; endlich die Abweichung im entgegengesetzten Sinn von 5 Jahr an sehe ich bloss als einen Beweis an, dass jene Formel nicht die wahre naturgemässe Form\begingroup\GaussNewcommand{\thefootnote}{***)}\footnote{Es ist sonst ein curieuser Umstand, dass die Formel das Lebensende auf 100 Jahre 7 Monate gibt; welcher Umstand aber in Folge obiger Bemerkung eigentlich gar keine Bedeutung hat.}\endgroup{} hat, aber einer naturgemässern für kleine Werthe von \(n\) nahe äquivalirt. Übrigens bemerke ich, dass \textsc{Moser}[\begingroup\GaussNewcommand{\thefootnote}{†)}\footnotemark\GaussNewcommand{\thefootnote}{[†)}\footnotetext{\textsc{Ludwig F. Moser}, \textit{Die Gesetze der Lebensdauer u.\,s.\,w.}, Berlin 1839. Daselbst S. 281---283 wird für die Anzahl der von je einem Neugeborenen im Alter \(x\) noch Lebenden, für die 30 ersten Lebensjahre die Formel gegeben: \(y=1-0{,}2\sqrt[4]{x}\).]}\endgroup] eine ähnliche Formel wie obige angegeben hat, aber dass er Biquadratwurzel anstatt meiner Cubikwurzeln hat. Dann lässt sich allerdings eine nothdürftige Übereinstimmung für eine längere Reihe von Jahren erzwingen, aber die schöne Übereinstimmung in dem ersten halben Jahre geht verloren. Ich könnte hierüber noch viel anderes hinzufügen, was aber mehr Zeit erfordern würde, als ich jetzt diesen Andeutungen widmen kann.\ .\ .\ .\ .
\clearpage\endgroup

%% ---- begin parts/varia_18_bremen_080_096.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{80}\NoSourceHead\HistoricalFoot{XII.}{10}
\pdfbookmark[0]{18. Schriftstücke zu den trigonometrischen Messungen im Bremischen.}{orig-div-varia_18_bremen_080_096-0}\hypertarget{orig-div-varia_18_bremen_080_096-0}{}\zlabel{orig-div-varia_18_bremen_080_096-0}\begin{center}\textbf{18. Schriftstücke zu den trigonometrischen Messungen im Bremischen.}\end{center}
\begin{center}{\footnotesize Aus dem Staatsarchiv der freien Hansestadt Bremen.}\\[2pt]\rule{2em}{.4pt}\end{center}

\begin{center}[1.]\end{center}
\begin{center}Schreiben von W. \textsc{Olbers} an den Senat der Stadt Bremen\begingroup\GaussNewcommand{\thefootnote}{*}\footnotemark\GaussNewcommand{\thefootnote}{*)}\footnotetext{\{Verlesen in der Senatsversammlung am 15\textsuperscript{ten} Januar 1823. Beschlossen: an die Commission in auswärtigen Angelegenheiten, um mit Zuziehung des Herrn Senator J. \textsc{Gildemeister} diesen Gegenstand zu berathen und darüber zu berichten.\}}\endgroup.\end{center}

\noindent\hspace*{12em}\{Ew. Magnificenz\par
\noindent erlaubten und befahlen mir hochgeneig[te]st, Ihnen dasjenige, was ich über eine wünschenswerthe Verbindung der dänisch-hannovrischen Gradmessung mit der englisch-französischen Ihnen mündlich vorzutragen die Ehre hatte, schriftlich einzureichen. Ich habe dies in beikommendem Aufsatz versucht, und muss nur gehorsamst um Nachsicht und Verzeihung bitten, wenn das formale gar nicht dabei beobachtet ist.

Mit der grössten Verehrung

\noindent\hfill Ew. Magnificenz\hspace*{1.5em}\par
\noindent V. G. d. 10\textsuperscript{t} Januar 1823.\hfill gehorsamster Diener\par
\noindent\hfill W. \textsc{Olbers}.\}\hspace*{2.5em}\par

\vspace{4\baselineskip}

\{Die von den Regierungen mehrerer Staaten angeordneten, und zum Theil mit beträchtlichem Kostenaufwande ausgeführten Messungen zur genauen Bestimmung der Figur unserer Erde haben sich besonders seit den letzten 30 Jahren sehr vervielfältiget und sind mit einer Schärfe und Sorgfalt ausgeführt
\clearpage\SourceLeaf{81}\HistoricalHead{74}{L}{VARIA.}
\noindent worden, die alles, was vordem unter \textsc{Ludewig} dem 14\textsuperscript{ten} und 15\textsuperscript{ten} in Frankreich, England und Peru und nachmals im Kirchenstaat, Oesterreich, Piemont, Pensilvanien u.\,s.\,w. unternommen und geleistet wurde, weit übertrifft. Die grosse von der französischen National-Versammlung zur Bestimmung des Meter beschlossene und von Dünkirchen bis zur balearischen Insel Iviça ausgedehnte Gradmessung gab dazu den Impuls. England veranstaltete eine ähnliche Messung von der Insel Wight bis zu den Schottländischen Inseln. Die schon 1788 von französischen nnd englischen Commissarien gemeinschaftlich durch Dreiecke gemachte Verbindung zwischen den Sternwarten von Paris und Greenwich schien noch nicht mit aller der Sorgfalt und Genauigkeit gemacht zu sein, die die jetzt immer mehr vervollkommneten Werkzeuge gewähren können, und so ist diesen Sommer gemeinschaftlich von \textsc{Arago} und \textsc{Mudge} die gegenseitige Lage dieser beiden Sternwarten aufs genaueste bestimmt. So hat man nun einen grossen zusammenhängenden Bogen eines Meridians von Iviça im mittländischen Meer bis Unst auf den Schottländischen Inseln, mehr als \(22^0\) betragend, gemessen.

Allein eben diese grossen und genauen Messungen haben gelehrt, dass ein einzelner Meridianbogen, so gross seine Ausdehnung auch sein mag, noch nicht hinreichend ist, die Figur der Erde völlig kennen zu lernen. Die Meridiane sind sich nicht völlig unter einander gleich und zeigen manche Unregelmässigkeiten, zum Theil vielleicht auch von localen Verschiedenheiten in der Dichtigkeit der obern Erdschichten veranlasst. Es ist deswegen erforderlich, dass mehrere Meridianbogen gemessen werden, wenn man die nicht ganz regelmässige Gestalt des Erd-Sphäroids genau genug bestimmen will. Dies hat den ruhmwürdigen König von Dänemark bewogen, eine mit den besten Instrumenten und Hülfsmitteln aufs schärfste auszuführende Messung des Meridianbogens in seinen Staaten von Lauenburg bis Skagen in Jütland zu befehlen, die jetzt seit mehrern Jahren unablässig von dem Professor \textsc{Schumacher} betrieben wird. Um den Bogen noch mehr zu verlängern, schlug der dänische Monarch dem damaligen Prinzen Regenten, jetzigem Könige von Grossbrittanien und Hannover vor, diese dänische Gradmessung auch Hannovrischer Seits bis Thüringen fortzusetzen. S[ein]e Majestät haben darin gewilliget, nach Hannover die nöthigen Befehle gegeben, und seit zwei Jahren
\clearpage\SourceLeaf{82}\HistoricalHead{75}{R}{TRIGONOMETRISCHE MESSUNGEN IM BREMISCHEN.}\HistoricalFoot{}{10*}
\noindent ist Hofrath \textsc{Gauss} beschäftiget, den Bogen vom Inselsberg in Thüringen bis Lauenburg zu messen.

Auch der Kaiser von Russland ist diesem Beispiel gefolgt und hat eine Gradmessung von Liefland über den finnischen Meerbusen weg durch Finland bis an Laplands Grenzen befohlen. Die Instrumente dazu sind schon angeschafft, die vorläufigen Recognoscirungen angestellt, und das nächste Jahr wird die Operation selbst beginnen.

So werden wir also bald die Krümmung mehrerer Meridianbögen unsers Erd-Sphäroids mit einander vergleichen können. Aber dies ist noch nicht alles. An die zur Bestimmung des Meridianbogens gemessenen Dreiecke lassen sich andere leicht anschliessen und so ein grosses Land ganz mit genau bestimmten Dreiecken überziehen. Durch diese Dreiecke wird nicht nur die geographische Lage aller Dreiecks-Punkte gegen den Meridian, worauf sie sich beziehn, gegeben: sie dienen nicht nur zur unentbehrlichen Controlle und Anlehnung aller zum Behuf anderer Zwecke\SourceUncertain{,}{.} z. B. eines Cadasters, vorzunehmenden speciellen Messungen: sondern da auch durch sie die Länge eines Bogens des Parallelkreises bekannt wird, so sind sie zur Bestimmung der Gestalt der Erde eben so wichtig, als die Meridian-Gradmessung selbst. Ganz Frankreich und ganz Grossbrittanien sind schon mit solchen Dreiecken überzogen. An die französischen Dreiecke schliessen sich diejenigen an, die der General-Lieutenant \textsc{von Krayenhof}[\textsc{f}] mit musterhafter Genauigkeit bis an die Grenze des Herzogthums Oldenburg über die Niederlande, Holland und Ostfriesland geführt hat. Die Preussen haben sich südlicher an die französischen Dreiecke angeschlossen, und unter der Direction des Generallieutenants \textsc{von Müffling} ihre Triangel vom Rhein bis nach Berlin geführt; wahrscheinlich werden sie noch dieselben bis an die Grenzen von Liefland und Curland fortsetzen. Churhessen wird sich an die hannovrische Gradmessung anschliessen, und Professor \textsc{Gerling} aus Marburg ganz Hessen mit einem Dreiecksnetz bedecken. Auch in Ober-Italien sind Oesterreichischer Seite \textsc{Carlini}, Sardinischer Seite \textsc{Plana} beschäftiget, eine Triangel-Kette von der französischen Grenze bis zum adriatischen Meerbusen zu ziehen. In wenig Jahren dürfen wir also hoffen, den grössten Theil von Europa, von den Pirenäen und Brest bis Petersburg triangulirt zu sehen.

Unter den bisher unternommenen Gradmessungen scheint die dänisch-
\clearpage\SourceLeaf{83}\HistoricalHead{76}{L}{VARIA.}
\noindent hannovrische an Schärfe und Genauigkeit noch alles zu übertreffen\SourceUncertain{,}{.} was bisher bei ähnlichen Messungen geleistet war. Der grössere und reichere Vorrath der ganz vorzüglichen, zum Theil neu erfundenen Werkzeuge und das bewundernswürdige Genie\SourceUncertain{,}{.} der Scharfsinn, die Geschicklichkeit und Sorgfalt des Hofrath \textsc{Gauss} und des Professor \textsc{Schumacher} scheinen dies zu verbürgen. Um so mehr wäre es zu wünschen\SourceUncertain{,}{.} dass diese Gradmessung unmittelbar mit der französisch-englischen in Verbindung gesetzt würde. Dies kann am besten geschehen, wenn die Holsteinischen und Lüneburgischen von \textsc{Schumacher} und \textsc{Gauss} gemessenen Dreiecke durch andere Triangel bis an die \textsc{Krayenhof}[\textsc{f}]ischen geführt werden. \textsc{Krayenhof}[\textsc{f}]s östlichste Seite ist die Stollham-Varel, schon diesseits der Jahde. \textsc{Gauss} westlichste Seiten sind Hamburg-Wilsede und Wilsede-Falckenberg, sodass der Zwischenraum nicht mehr gross ist, und diese Verbindung für sehr leicht gehalten werden könnte, wenn nicht ein ganz ebenes, von Waldungen durchschnittenes Land, wie das Herzogthum Bremen ist, zuweilen eigene, aber doch immer zu beseitigende Schwierigkeiten darböte.

Die Verbindung der \textsc{Gauss}ischen und \textsc{Krayenhof}[\textsc{f}]ischen Dreiecke könnte vielleicht am bequemsten über Sandstädt und Neuenkirchen stattfinden: aber sie muss und wird über Bremen geschehen, um so Bremen und Oldenburg mit zu begreifen.

Ob man in Hannover daran denkt\SourceUncertain{,}{.} die Verbindung mit den \textsc{Krayenhof}[\textsc{f}]ischen Dreiecken schon jetzt vornehmen zu lassen, ist mir nicht bekannt. Es scheint, dass das Ministerium nur auf ausdrücklichen Befehl des Königs die Gradmessung veranstaltet hat, auf die es sich sonst, jede nicht dringende Ausgabe bei dem Zustande der Finanzen gern vermeidend, vielleicht nicht eingelassen hätte. Es könnte sein, dass man, eben aus diesem Princip einer sonst lobenswürdigen Sparsamkeit, sich begnügen wollte, nur strenge den königlichen Befehl zu befolgen, und weiter nichts auszuführen, als was dieser ausdrücklich vorschreibt. Indessen würde man in Hannover das Aufschieben der zu dieser Verbindung nöthigen Operationen bald bereuen. Geschehen muss sie doch einmal, über kurz oder lang: der Zustand der Wissenschaft erfordert sie zu gebieterisch. Auch wird Hannover bald die Nothwendigkeit fühlen, das ganze Königreich zum Behuf eines Cadasters mit einem Dreiecks-Netz zu überziehen, wovon die zu jener Verbindung erforderlichen Triangel einen grossen und nothwendigen Theil ausmachen. Jetzt ist alles zu diesen Ver-
\clearpage\SourceLeaf{84}\HistoricalHead{77}{R}{TRIGONOMETRISCHE MESSUNGEN IM BREMISCHEN.}
\noindent messungen einmal organisirt, alle erforderlichen Instrumente angeschafft und in der brauchbarsten Ordnung: jetzt wird sich also alles mit der Hälfte der Kosten, der Mühe und der Zeit ausführen lassen\SourceUncertain{,}{.} die man wird anwenden müssen\SourceUncertain{,}{.} wenn man die Operation noch einige Jahre verschiebt.

Für die Stadt Bremen würde unmittelbar aus der Verbindung der \textsc{Gauss}ischen und \textsc{Krayenhof[f]}ischen Dreiecke nur der Nutzen entstehen, dass die geographische Lage der Stadt\SourceUncertain{,}{.} so wie ihre Höhe über dem Spiegel der Nordsee aufs genaueste bestimmt würden. Ich muss gehorsamst anheim geben, ob dieser individuelle Nutzen für die Stadt\SourceUncertain{,}{.} verbunden mit der so oft rühmlichst bewiesenen Neigung eines hohen Senats, auch im allgemeinen den Fortgang der Wissenschaften zu befördern\SourceUncertain{,}{.} Hochdenselben vielleicht veranlassen könnte, diese Anschliessung der \textsc{Gauss}ischen Vermessung an die französische auch mit einiger Aufopferung von Kosten zu bewirken. Sollte der hohe Senat dazu geneigt sein, so wäre wohl unmassgeblich dem Geheimen Cabinets-Rath \textsc{Hoppenstedt}, der über die Messungs-Angelegenheit bei dem Königlichen Ministerium referirt, privatim zu eröffnen, wie man mit allem Interesse, das ein für die Wissenschaften so wichtiges Unternehmen einflössen könne, die von der hannovrischen Regierung veranstaltete Gradmessung beachte, und da der hohe Senat sich überzeugt halte, dass eine Verbindung dieser Gradmessung mit der französisch-englischen durch Anschliessung derselben an die \textsc{Krayenhof[f]}ischen Dreiecke sowohl für die Bestimmung der Gestalt der Erde als für die Geographie des nördlichen Deutschlands, ja des nördlichen Europa überhaupt, von dem grössten Nutzen sein werde, man von bremischer Seite gern bereit sei, wenn die hannovrische Regierung diese Verbindung ausführen lassen wolle, durch Stellung und Besoldung eines tüchtigen Gehülfen während der dazu nöthigen Operationen, diese zu befördern, zu erleichtern und zu beschleunigen. Mit Instrumenten sei man aber durchaus nicht versehen und müsse diese\SourceUncertain{,}{.} so wie die Instruction des Gehülfen, von der Güte des H[errn] Hofrath \textsc{Gauss}, dem der Gehülfe natürlich ganz untergeordnet bliebe, erwarten.

Höchst wahrscheinlich wird eine solche Eröffnung bremischer Seite die hannovrische Regierung veranlassen, diese so wünschenswerthe Anschliessung schon jetzt im Fortgange des gegenwärtigen Messungs-Geschäfts vornehmen zu lassen. Vielleicht wird sie das Anerbieten eines von bremischer Seite zu stellenden Gehülfen ablehnen: wenn sie es aber annimmt, so können die
\clearpage\SourceLeaf{85}\HistoricalHead{78}{L}{VARIA.}
\noindent Kosten nicht sehr bedeutend sein. Genau lassen sie sich nicht anschlagen\SourceUncertain{,}{.} weil man nicht wissen kann, welche Schwierigkeiten das Terrain zwischen der Elbe und Weser den Messungen vielleicht entgegen setzen mag; vermuthlich werden sie aber noch unter 600 \Reichsthaler{} und ganz gewiss nicht über 1000 \Reichsthaler{} betragen.

\begin{flushright}\textsc{Wilh. Olbers}.]\end{flushright}

\bigskip\Needspace{13\baselineskip}
\begin{center}[2.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Hoppenstedt}.\quad Göttingen\SourceUncertain{,}{.} 5. Februar 1823.\end{center}
\noindent\hspace*{4em}Hochwohlgeborner Herr\\
\hspace*{4em}Hochzuverehrender Herr Geheimer Cabinets-Rath.

In Folge Ihrer gütigen Aufforderung habe ich die Ehre, über den Gegenstand, welchen das hiebei zurück erfolgende Schreiben des Herrn Doctor \textsc{Olbers} in Anregung gebracht hat, folgendes zu erwiedern.

Herr Doctor \textsc{Olbers} hat vollkommen recht, wenn er auf die Verbindung der Hannoverschen Gradmessung mit der Triangulirung des Generals \textsc{von Krayenhoff} eine grosse Wichtigkeit legt. Letztere Messungen knüpfen sich bei Dünkirchen unmittelbar an die französische Gradmessung, welche sich bekanntlich bis zu den Balearischen Inseln erstreckt, und die ihrerseits wieder mit den wichtigen vom verstorbenen General \textsc{Mudge} in England ausgeführten Messungen, über den Canal herüber, in Verbindung gebracht ist. Meine Triangulirung hingegen knüpft sich im Norden an die Dänischen Messungen, die demnächst bis Skagen an der Nordküste von Jütland und bis Copenhagen ausgedehnt werden sollen\SourceUncertain{,}{.} und im Süden an die Preussischen und Hessischen, wodurch eine Verbindung vom Rhein bis Schlesien effectuirt werden wird. --- Es springt in die Augen, dass eine Verbindung dieser beiden grossen Messungs-Systeme von sehr grosser Wichtigkeit sein muss, nicht bloss für die Geographie von Hannover und Nord-Deutschland, sondern wie man wohl sagen kann, für die von Europa\SourceUncertain{,}{.} so wie in Rücksicht auf die Gestalt der Erde. Die \textsc{Krayenhoff}schen Messungen sind übrigens durch den Druck bekannt gemacht, und ich habe mich selbst durch vielfache Prüfungen überzeugt, dass sie mit ganz vorzüglicher Sorgfalt ausgeführt sind.
\clearpage\SourceLeaf{86}\HistoricalHead{79}{R}{TRIGONOMETRISCHE MESSUNGEN IM BREMISCHEN.}
Die Verbindung meiner Dreiecke mit den \textsc{Krayenhoff}schen liesse sich übrigens auf mehr als einem Wege machen. --- Wird eine Reihe von Dreiecken über Bremen geführt, so würde der Anschluss in Ostfriesland geschehen; man könnte jedoch auch weiter südlich durch das Osnabrucksche ein Dreiecksnetz führen und den Anschluss bei Bentheim vollenden. --- An sich möchten in Rücksicht auf die Schwierigkeiten der Ausführung beide Wege ungefähr gleich stehen, soweit ich es bis jetzt beurtheilen kann. --- Indessen, wenn unter beiden gewählt werden muss, möchte doch der über Bremen den Vorzug verdienen. --- Denn nicht zu gedenken, dass das liberale Anerbieten des Senats der Stadt Bremen Berücksichtigung verdient, ist es auch an sich für die mathematische Geographie wünschenswerth, dass Bremen und Lilienthal, wo so manche astronomische Beobachtungen gemacht sind, mit in das Dreiecksnetz kommen, und zweitens wird auf diesem Wege auch die Verbindung mit der Nordsee und dadurch die Möglichkeit, alle meine relativen Höhen Messungen in absolute über der Meeresfläche verwandeln zu können, erreicht werden, ein Vortheil, der bei dem südlichern Wege verloren ginge. ---

In Rücksicht auf diesen vielfachen Nutzen erkläre ich mich gern bereit, die Arbeiten, welche eine solche Erweiterung der unmittelbaren Gradmessungsoperationen erfordern würde, auf mich zu nehmen, wenn ich dazu höheren Orts autorisirt werde. ---

Die Erfahrungen des vorigen Jahrs haben hinlänglich bewiesen, wie sehr die Arbeiten durch die Vergrösserung der Gehülfenzahl gefördert sind. Ich würde daher, bei Erweiterung des Plans darauf antragen, mir noch einen Gehülfen mehr beizugeben, wenn nicht das Erbieten des bremischen Senats mir darin schon zuvorgekommen wäre, vorausgesetzt, dass die hohe königlich Hannöversche Regierung nicht etwa sich bewogen findet, solches abzulehnen. Ich für mein Theil würde übrigens kein Bedenken haben, einen \textls[120]{von Herrn Doctor} \textsc{Olbers} \textls[120]{empfohlenen} Gehülfen gern anzunehmen, da ich dann von dessen Brauchbarkeit im Voraus überzeugt sein könnte. ---

In Rücksicht auf den Nutzen, welchen meine Messungen für die Geographie des Königreichs Hannover in mehr als einer Beziehung haben können, halte ich es für Pflicht, hier noch eines Umstands besonders zu erwähnen. ---

Beinahe alle meine bisherigen Dreieckspunkte sind zu ebener Erde auf offenem Felde oder auf Bergspitzen und werden eigentlich durch aufgemauerte
\clearpage\SourceLeaf{87}\HistoricalHead{80}{L}{VARIA}
\noindent Steinpostamente gebildet, auf welchen die Instrumente aufgestellt werden. Nur im Jahre 1821, gleich zu Anfang, habe ich zwei grosse Signalthürme erbaut, nachher aber, als die hohe Brauchbarkeit der Heliotrope sich noch über mein Erwarten bewährte, niemals wieder zum grössten Gewinn für die Genauigkeit und Schnelligkeit der Operationen.

Inzwischen ist diese Einrichtung doch mit einer grossen Unannehmlichkeit verbunden. Trotz den von den respectiven Beamten erlassenen Drohungen, und der auf Anzeigen ausgelobten Belohnungen, hat sich doch der rohe Muthwille fast an allen diesen Postamenten vergriffen und sie mehr oder weniger beschädigt, ja eines auf dem Hohenhagen ist ganz weggestohlen. Ich habe nun zwar Anstalten nach Möglichkeit getroffen, um an den Punkten, wo im bevorstehenden Sommer noch beobachtet werden muss, die genaue Identität der Stelle restituiren zu können, und es steht auch wohl zu hoffen, dass dieses in diesem Jahre noch bei \textls[120]{allen} Punkten möglich sein wird. Allein dass nicht \textls[120]{nach einigen Jahren} dieser oder jener Hauptdreieckspunkt so vollkommen zerstört sein könnte, dass Anschliessung neuer Messungen in Dreiecken erster Ordnung unmöglich werden würde, möchte sich schwerlich verbürgen lassen. Aus dieser Ursache möchte es daher sehr rathsam sein diejenigen Erweiterungen der Triangulirung\SourceUncertain{,}{.} die gewünscht werden, \textls[120]{bald möglichst} vorzunehmen. ---

\indent In grösster Verehrung habe ich die Ehre zu beharren\par
\noindent\hspace*{.45\textwidth}Ewr. Hochwohlgeboren\par
\noindent\hspace*{\parindent}Göttingen, den 5. Februar 1823.\hfill gehorsamster Diener\hspace*{1em}\par
\noindent\hfill C. F. \textsc{Gauss}.\hspace*{3.5em}\par

\bigskip\bigskip\Needspace{8\baselineskip}
\begin{center}[3.]\end{center}
\begin{center}An den Hohen Senat der freien Stadt Bremen.\end{center}
\begin{center}Bericht des Hofraths \textsc{Gauss}\\
über die im Jahr 1824 ausgeführten Trigonometrischen Messungen.\end{center}
Der Hohe Senat der freien Stadt Bremen hat die im Jahr 1824 von mir unternommenen Messungen auf so liberale und so vielfache Art befördert,
\clearpage\SourceLeaf{88}\HistoricalHead{81}{R}{TRIGONOMETRISCHE MESSUNGEN IM BREMISCHEN.}\HistoricalFoot{XII.}{11}
\noindent dass ich mich der Pflicht, einen Bericht über dieselben abzustatten. nur mit dem Gefühle der lebhaftesten Dankbarkeit entledigen kann.

Die von mir in den Jahren 1821---1823 von der südlichen Grenze des Königreichs Hannover längs dem Göttingischen Meridian bis Hamburg ausgeführte Triangulirung, zunächst zur Fortsetzung der Dänischen Gradmessung bestimmt, war an den südlichsten Punkten mit der Preussischen und Hessischen Vermessung\SourceUncertain{,}{.} und durch letztere mittelbar mit der Darmstädtschen, Bayrischen, Würtembergschen und Oestreichschen in Verbindung gebracht. Wenn erst alle diese Messungen vollendet sein werden, wird Eine Kette von Dreiecken von der Nordspitze Jütlands bis Italien, an die Türkische Grenze und bis in Russland hinein laufen.

Eine nicht minder colossale Kette bilden die englischen und französischen Dreiecke von Schottland bis zu den Balearischen Inseln laufend, und verbunden damit sind bei Dünkirchen die Holländischen, die sich bis über Ostfriesland erstrecken.

Im Anfang des Jahrs 1824 erhielt ich von Sr. K. Majestät den ehrenvollen Auftrag, vermittelst einer durch das Bremische zu führenden Dreieckskette die Hannöverschen Dreiecke mit den \textsc{Krayenhof}[\textsc{f}]schen, und dadurch jene beiden grossen Dreiecks-Systeme mit einander, zu verbinden.

Leichter als auf dem vorgeschriebenen Wege würde sich ohne Zweifel die Verbindung weiter südlich, über das Osnabrücksche und Bentheim, haben ausführen lassen, wo das Terrain solchen Operationen weit günstiger gewesen wäre. Allein der nördliche Weg bot dagegen andere sehr wichtige Vortheile dar: die Verbindung mit dem Meere, und dadurch die Verwandlung der relativen Höhenmessungen in absolute, und die Anknüpfung Bremens, eines in den Annalen der Astronomie so wichtig gewordenen Punktes. Seitdem ist auch Helgoland ein astronomisch merkwürdiger Platz, und dessen trigonometrische Anknüpfung wünschenswerth geworden.

Die grossen Schwierigkeiten auf dem nördlichen Wege entspringen theils aus der Beschaffenheit des Terrains, theils aus dem gewöhnlichen Zustande der Atmosphäre.

Das Land, flach und von Waldungen in allen Richtungen durchschnitten, bietet nur wenige zu Dreieckspunkten brauchbare Plätze dar, in so fern die Dreiecke von bedeutender Grösse sein sollen, und die Tauglichkeit ist um so
\clearpage\SourceLeaf{89}\HistoricalHead{82}{L}{VARIA.}
\noindent schwerer zu erkennen, da sie nicht von der Beschaffenheit der Plätze an sich, sondern von ihren Verhältnissen zu einander abhängt. Die höhern Plätze sind öfters unbrauchbar, weil sie sich nicht unter einander verbinden lassen; dagegen erlauben zuweilen ganz unscheinbare Plätze Combinationen, deren Möglichkeit man erst nach mühsamem Studium des Landes und langem vergeblichen Suchen zu erkennen das Glück hat. Die meisten Verbindungen findet man nicht offen vor, sie müssen erst durch Holzlichtungen erzwungen werden, und die möglich schonendste, präcise und schnelle Ausführung solcher Durchhaue ist wiederum von einer schon genauen Bekanntschaft mit dem Lande abhängig.

Ganz besonders erschwert wird das Auffinden tauglicher Combinationen durch die gewöhnlich dunstige Beschaffenheit der Atmosphäre, eine Folge des weit verbreiteten Moorbrennens. Man kann sich Monate lang an einem Platze aufhalten, ohne nur ein einzigesmahl die entfernten Gegenstände zu bemerken, die man bei ganz reiner Luft ohne viele Mühe erkennt.

Dieser Umstand stört gleichfalls die Ausführung der Messungen selbst, obwohl, unter Anwendung heliotropischer Zielpunkte, nicht ganz in demselben Grade, wie das Auffinden tauglicher Combinationen. Wenn freilich, was nicht selten ist, der Moorrauch so dicht ist, dass Gegenstände unsichtbar werden, die kaum eine Stunde Weges entfernt sind, so muss natürlich alles Messen aufhören; dagegen dringt bei schwächern Graden des Moordampfs das Licht der Heliotrope noch durch, wenn von den Hügeln oder Thürmen wo sie aufgestellt sind, längst nicht die geringste Spur zu erkennen ist.

Das liberale Anerbieten des Hohen Senats, mir einen besondern Gehülfen beizugeben, musste mir daher doppelt willkommen sein, da ich wegen des erwähnten Umstandes fast ausschliesslich auf heliotropische Zielpunkte beschränkt wurde, und offenbar die Arbeiten desto mehr gefördert werden, je mehrere von den Plätzen, zwischen welchen ich auf meiner jedesmaligen Station Winkel zu messen hatte, gleichzeitig mit Heliotropen besetzt werden konnten. Die Lenkung des Heliotroplichts erfordert einen sorgsamen, in der Behandlung des Instruments hinlänglich eingeübten Gehülfen; sie ist aber nur Eine der den Gehülfen obliegenden Functionen, und nicht weniger wichtig sind die Dienstleistungen bei den ersten Recognoscirungen, dem Aufsuchen tauglicher Plätze, der Untersuchung der Hindernisse, welche den Verbindungen im Wege stehen,
\clearpage\SourceLeaf{90}\HistoricalHead{83}{R}{TRIGONOMETRISCHE MESSUNGEN IM BREMISCHEN.}\HistoricalFoot{}{11*}
\noindent bei der Ausführung der Durchhaue u. s. w.\ \ So wie hiezu mancherlei Eigenschaften erforderlich sind, Thätigkeit, Leichtigkeit sich zu orientiren, scharfe Sinne, körperliche Gewandtheit\SourceUncertain{,}{.} z. B. beim Erklettern hoher Bäume u. dergl., so muss ich dem mir beigegebenen Gehülfen \textsc{Klüver} das Zeugniss geben, dass er diese Eigenschaften in ausgezeichnetem Grade besitzt\SourceUncertain{,}{.} und sich bei den ihm aufgetragenen Geschäften sehr nützlich gemacht hat.

Die im Jahr 1823 zuerst von mir, hernach in grösserer Ausdehnung von einem meiner Gehülfen, und zuletzt im September von dem Herrn Senator \textsc{Gildemeister} und dem erwähnten Stud. \textsc{Klüver}, in der Gegend von Bremen bis zu den Dreiecken der Gradmessung vorgenommenen Recognoscirungen hatten eine Menge nützlicher Notizen geliefert, blieben jedoch noch weit davon entfernt, einen bestimmten ausführbaren Plan zu den neuen Dreiecken zu begründen.\ \ So viel war gewiss, dass diese entweder an die Seite Falkenberg-Wilsede, oder an die Wilsede-Hamburg, oder an beide gelehnt werden mussten, und für die eine und die andere war durch die Plätze Elmhorst und Litberg ein erstes Dreieck ausgemittelt; in wie fern aber die andern durch die Recognoscirungen bekannt gewordenen Plätze sich mit jenen zu neuen Dreiecken verbinden lassen würden, blieb noch meistens unentschieden.

Dies war die Lage der Sachen, als ich am 20. Mai die Arbeiten auf dem Falkenberge eröffnete.\ \ Die Messungen an den schon eingerichteten Dreieckspunkten\SourceUncertain{,}{.} die Untersuchungen zur Ausmittlung neuer, und deren Instandsetzung wurden mit gleicher Thätigkeit, und berechnet in einander eingreifend betrieben und ungeachtet der Erschwerung durch den fast immerwährenden Moorrauch war schon gegen Ende Junius der Plan zu einem sehr schönen Dreiecksnetze bis Bremen hin ausfindig gemacht und die Plätze eingerichtet.\ \ Der Elmhorst schloss sich nemlich, wie schon gesagt ist, an den Falkenberg und Wilsede, der Litberg an Hamburg, Wilsede und den Elmhorst, der Bullerberg an Wilsede und den Elmhorst, die Brüttendorfer Höhe an den Litberg, Wilsede und den Bullerberg, der Bottel an Wilsede, Brüttendorf und den Bullerberg, endlich Bremen an Brüttendorf und den Bottel.\ \ Während dieser Plan sich nach und nach bildete, waren zugleich die Messungen selbst der Reihe nach an den vier Plätzen Falkenberg, Elmhorst, Bullerberg und Bottel bereits absolvirt.
\clearpage\SourceLeaf{91}\HistoricalHead{84}{L}{VARIA.}
Während ich sodann mit den Messungen auf der Brüttendorfer Höhe beschäftigt war, liess ich durch zwei meiner Gehülfen die Gegend von Bremervörde, Basdahl, Gnarrenburg, Hambergen bis zum Weiherberge untersuchen, aber alle Bemühungen, einen Platz aufzufinden, der mit dem Litberg und Brüttendorf, oder mit Brüttendorf und Bremen zu einem neuen Dreiecke verbunden werden könnte, blieben völlig fruchtlos. Da ich nun gegen die Mitte des Julius die Messungen auf der Brüttendorfer Höhe in Beziehung auf die in das Dreieckssystem aufgenommenen Punkte vollendet hatte, hielt ich für das Beste, hier für jetzt nicht länger zu verweilen, sondern sofort erst die Messungen in Bremen anzufangen. Zugleich liess ich eine Recognoscirung im Hoyaischen vornehmen, in der Hoffnung, hier die Möglichkeit des Fortschreitens auf der Südseite um Bremen herum, ausfindig zu machen. Allein auch diese Versuche blieben durchaus ohne Erfolg, da das ganz flache mit Wald durchschnittene Land nirgends einen dominirenden Punkt darbot.

Es würde also jetzt um die weitere Fortsetzung sehr misslich gestanden haben, wenn ich nicht zum Glück auf dem Ansgariusthurm eine unerwartete Bemerkung gemacht hätte, die nemlich, dass daselbst die Spitze des Thurms von Zeven noch eben sichtbar wird. Dieser Thurm war 1823 und 1824 zu wiederholten malen von meinen Gehülfen besucht und für unbrauchbar für die Messungen erklärt, da nach keiner Seite hin etwas Entferntes sichtbar gewesen war. Allein jetzt war entschieden, dass auf dem Thurm von Zeven der Ansgariusthurm gesehen werden könne, und eine jetzt gleich wiederhohlte Untersuchung jenes Thurms gab dazu das nicht minder wichtige und unerwartete Resultat, dass auch der Wilseder Berg dort sichtbar war. Man würde Unrecht thun, die frühere Nichtbeachtung dieser wichtigen Umstände einer Fahrlässigkeit der Gehülfen bei den Recognoscirungen zuzuschreiben; der habituell dunstige Zustand der Atmosphäre erklärt sie hinlänglich.

Es ergab sich nun die Möglichkeit eines neuen Planes\SourceUncertain{,}{.} der in der beigefügten Karte mit stärkern Linien gezeichnet ist. Zeven liess sich mit dem Bottel nicht verbinden (wegen zu hohen zwischenliegenden Terrains), wohl aber vermittelst eines bedeutenden Durchhaus mit dem Steinberg, der seinerseits, gleichfalls vermittelst eines grossen Durchhaus, mit Wilsede zu verknüpfen war. Die Richtung vom Steinberg nach Bremen war offen und die von Zeven zum Litberge liess sich mit geringer Mühe öffnen. Die Messungen, welche
\clearpage\SourceLeaf{92}\HistoricalHead{85}{R}{TRIGONOMETRISCHE MESSUNGEN IM BREMISCHEN.}
\noindent sich auf die Plätze Bullerberg, Bottel und Brüttendorf beziehen, könnte man jetzt gewissermaassen wie unnöthig betrachten, wenigstens würde ich sie nicht gemacht haben, hätte die Möglichkeit des neuen Planes gleich anfangs ausgemittelt werden können\begingroup\GaussNewcommand{\thefootnote}{*}\footnotemark\GaussNewcommand{\thefootnote}{*)}\footnotetext{Indessen, selbst in diesem Fall, hätte ich die beiden grossen und kostbaren Durchhaue nicht \textls[120]{ausführen können}, ohne vorher durch anderweitige wohl fast eben so viele Zeit kostende Messungen die gegenseitige Lage der Plätze schon mit grosser Genauigkeit ausgemittelt zu haben, und nicht \textls[120]{ausführen dürfen} und \textls[120]{wollen}, ohne vorher die andern Möglichkeiten erschöpft zu haben.}\endgroup. Einmahl gemacht aber, dürfen sie bei dem heutigen mathematischen Zustande der Höhern Geodäsie nicht unterdrückt werden, sondern müssen nach bestimmten Principien mit dazu beitragen, die Genauigkeit der Endresultate zu vergrössern.

Nachdem alles in Beziehung auf die beiden neuen Plätze eingeleitet war, wurden abermalige Recognoscirungen zum weitern Fortbauen auf die Seite Bremen-Zeven veranstaltet. Es fand sich ein schicklicher Punkt in Brillit, und späterhin ein zweiter auf dem hohen Rücken der Garlster Haide, welche auf dieser Seite den Horizont von Bremen begrenzt und das unmittelbare Anknüpfen eines entferntern Platzes unmöglich macht.

Während nun alle diese Punkte von Bremen aus eingeschnitten wurden, war die Jahreszeit so weit vorgerückt, dass ich höchstens noch hoffen konnte, die Messungen auf den sechs noch nicht besuchten Stationen, Garlsterhaide, Brillit, Zeven, Steinberg, Litberg und Wilsede in diesem Jahre zu absolviren. Ich durfte daher in Bremen die Resultate neuer Recognoscirungen, während welcher die Messungen selbst hätten ruhen müssen, nicht abwarten, sondern, indem ich einem meiner Gehülfen eine vorläufige Bereisung des Oldenburgischen von Wildeshausen bis Langwarden aufgab, fing ich selbst am 22. August an, die Messungen an den gedachten sechs Plätzen der Reihe nach vorzunehmen. An den fünf ersten wurde ich auch noch leidlich, auf dem Wilseder Berge aber so wenig vom Wetter begünstigt, dass ich daselbst während eines dreiwöchentlichen Aufenthalts die nöthigen Messungen nicht ganz zu meiner Zufriedenheit vollenden konnte, und wegen des immer winterlicher werdenden Wetters die Messungen für dies Jahr schliessen musste. In einer günstigern Jahreszeit würde ein nochmaliger Aufenthalt von wenigen Tagen auf diesem Berge hinreichen, das noch fehlende zu ergänzen.
\clearpage\SourceLeaf{93}\HistoricalHead{86}{L}{VARIA.}
In dem Landstrich, welcher meine äussersten Dreieckspunkte noch von den \textsc{Krayenhof}[\textsc{f}]schen und vom Meere trennt, sind zwar eben so grosse, wo nicht grössere Hindernisse von Seiten des Terrains und der Atmosphäre zu erwarten, wie in demjenigen, welcher der Schauplatz der Messungen von 1824 gewesen ist; doch wird die genäherte Kenntniss der Lage vieler Punkte, welche sich aus den zwar wenig genauen ältern Oldenburgischen Vermessungen schöpfen lässt, das Auffinden schicklicher Dreieckspunkte, wo es solche gibt, bedeutend erleichtern. Einige wichtige Notizen haben mir meine eignen Messungen bereits dazu geliefert, namentlich die Sichtbarkeit der Thürme von Bremerlehe und Varel auf der Garlster Haide. Sollten sich, was freilich noch ungewiss ist, jene beiden Plätze auch unter einander, und Bremerlehe (vermittelst eines, wahrscheinlich bedeutenden Durchhaus) mit Brillit verbinden lassen, so wären schon zwei neue schöne Dreiecke ausfindig gemacht, und mit ihnen ein grosser Schritt zur Vollendung geschehen. Ob die Hoffnung nicht zu kühn ist, Bremerlehe unmittelbar mit Neuwerk zu verbinden, ist noch unentschieden, aber die Ausführbarkeit des Dreiecks Neuwerk-Wangeroog-Helgoland ist gewiss\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Sowie auch die des Dreiecks Helgoland-Neuwerk-Eiderstedt, dessen Messung aber nicht zu meinem Ressort gehören würde, sondern dem Dänischen Astronomen überlassen bleiben müsste.}\endgroup. Auf alle Fälle darf ich mir schmeicheln, dass die grössten Schwierigkeiten jetzt bereits überwunden sind, und dass Alles der wichtigen Unternehmung einen glücklichen Ausgang verspricht.

\begin{center}\rule{6em}{0.4pt}\end{center}

Zur Erläuterung dieses Berichts füge ich noch eine im Verhältniss von \(\frac{1}{100000}\) der natürlichen Grösse gezeichnete Karte bei[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Das Original der Karte misst \SourceUncertain{85,5}{8?,5} \(\times\) 57 cm, es wurde zum Zweck der Reproduktion photographisch verkleinert. Die im Original farbig gezeichneten Linien sind in der Reproduktion wie folgt wiedergegeben: die roten Linien durch \textemdash\,·\,\textemdash\,·\,\textemdash\,·\,\textemdash, die grünen vollen Linien durch \(+\,+\,+\,+\,+\,+\), die grünen punktierten Linien durch \(\triangleright\triangleright\triangleright\triangleright\triangleright\triangleright\). Die schwarzen Linien des Originals sind unverändert geblieben. Die Basis bei Lüneburg ist im Original durch eine rote Doppellinie bezeichnet. Die Ortsnamen wurden orthographisch getreu nach dem Original abgeschrieben.]}\endgroup], welche die Messungen vom Jahre 1824 ganz, ferner einen Theil meiner frühern, und einen Theil der \textsc{Krayenhof}[\textsc{f}]schen und \textsc{Schumacher}schen Dreiecke darstellt. Die holländischen und dänischen Dreiecke sind roth, die hannoverischen schwarz gezeichnet, und zwar die vom Jahre 1824 mit vollen, die frühern mit punktirten Linien; die
\clearpage\SourceLeaf{94}\NoSourceHead
\begin{center}
\adjustbox{max width=\linewidth}{
}
\end{center}
\clearpage\SourceLeaf{96}\HistoricalHead{87}{R}{TRIGONOMETRISCHE MESSUNGEN IM BREMISCHEN.}
\noindent einfachsten Übergänge sind durch starke Linien, die andern durch schwache ausgedrückt. Noch sind die projectirten Combinationen grün vorgestellt, wobei die vollen Linien offene Verbindungen anzeigen\SourceUncertain{,}{.} die punktirten solche, deren Ausführbarkeit noch ungewiss ist. Die sonst in die Karte eingetragenen Örter können dienen\SourceUncertain{,}{.} sich von der Lage der Dreieckspunkte, deren Namen sonst grossentheils unbekannt sein möchten, und von der Reichhaltigkeit der Ausbeute der Messungen für die Geographie des Königreichs einen Begriff zu machen, indem die Lage aller dieser Örter durch Nebendreiecke, und bei den meisten von mir selbst, bestimmt ist.

\begin{flushright}C. F. \textsc{Gauss}.\qquad\end{flushright}

\indent Göttingen, den 17. Februar 1825.

\bigskip\bigskip
\begin{center}BEMERKUNGEN.\end{center}
{\small
Zum Vorstehenden vergleiche man ausser dem Aufsatz von A. \textsc{Galle}, \textit{Über die geodätischen Arbeiten von Gauss} (Werke XI 2, Abh. I) auch den Briefwechsel zwischen \textsc{Gauss} und \textsc{Olbers} (W. \textsc{Olbers}, \textit{Sein Leben und seine Werke II, 1, 2}, im besonderen die Briefe von \textsc{Olbers} an \textsc{Gauss} vom 9. Juni 1822, 6. Februar und 5. April 1823, von \textsc{Gauss} an \textsc{Olbers} vom 24. Juli, 24. Oktober, 29. Dezember 1822, 6. Februar und 10. April 1823, sowie viele spätere Briefe.

In dem Briefe vom 9. Juni 1822 regt \textsc{Olbers} zuerst die Verbindung der Hannoverschen mit den \textsc{Krayenhoff}schen Dreiecken an, indem er sagt: »Aber .\ .\ .\ . wenn gleich Ihre Gradmessung durch die \textsc{Müffling}ischen Triangel schon im Süden mit der französischen zusammenhängt, so wäre es doch für Geographie und in so vielfacher Rücksicht höchst interessant, wenn auch das nördliche Ende derselben sich an die \textsc{Krayenhoff}schen Dreiecke anschliessen liesse. Vorläufig wollte ich also nur bitten, wenn es irgend \textls[120]{Zeit} und \textls[120]{Gelegenheit} erlaubt, von den Stationen Winsen, Falkenberg, Wilsede und Hamburg oder Steinbeck auch die noch sichtbaren entferntesten westlichen Punkte mit zu beobachten. Es würde dann darauf ankommen, wie nahe diese westlichen Punkte unserm Bremen kommen möchten, und ob es möglich sei, von hier aus die Lücke durch einige Dreiecke auszufüllen.«

Die Verhandlungen wurden, ausser durch den unter 1. abgedruckten Bericht von \textsc{Olbers} an den Bremer Senat, durch das in dem unter 2. abgedruckten Brief erwähnte Schreiben von \textsc{Olbers} an \textsc{Hoppenstedt} eingeleitet. \textsc{Hoppenstedt} erbat sich darauf \textsc{Gauss}' Ansicht, die dieser in dem unter 2. abgedruckten Brief erstattet und schrieb daraufhin wiederum an \textsc{Olbers} (vgl. die Briefe von \textsc{Gauss} vom 6. Februar 1823 und von \textsc{Olbers} vom 5. April 1823).

Die unter 1. und 3. abgedruckten Schriftstücke befinden sich im Original im Staatsarchiv der freien Hansestadt Bremen, das unter 2. abgedruckte eben dort in Abschrift. Eine erste Veröffentlichung ist durch Dr. C. H. W. \textsc{Finke} in den \textit{Bremer Nachrichten} vom 23. August 1924 erfolgt. Dank dem Entgegenkommen des Staatsarchivs konnten dem vorstehenden Abdruck die Handschriften zugrunde gelegt werden.

\begin{flushright}\textsc{Brendel}.\qquad\end{flushright}
}
\clearpage\endgroup

\GaussFitTablestrue%% the edition's file hook (FitTables)
%% ---- begin parts/varia_19_soldner_097_104.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{97}\NoSourceHead
\pdfbookmark[0]{19. Zwei Briefe von Gauss an Joh. Georg Soldner.}{orig-div-varia_19_soldner_097_104-0}\hypertarget{orig-div-varia_19_soldner_097_104-0}{}\zlabel{orig-div-varia_19_soldner_097_104-0}\begin{center}\textbf{\large 19. Zwei Briefe von Gauss an Joh. Georg Soldner.}\end{center}
\begin{center}\small [\textsc{Franz Johann \SourceUncertain{Müller}{Muller}}, \textit{Johann Georg Soldner der Geodät,} München 1914,\\ S. 149--155. Handschriften im Landesvermessungsamt zu München.]\end{center}

\bigskip
\begin{center}[1.]\end{center}
\begin{center}\large Wohlgeborner Herr Steuerrath.\end{center}
Durch meine Messungen im vorigen Sommer ist die Verknüpfung meiner Dreiecke mit den \textsc{Schumacher}schen\SourceUncertain{,}{.} soweit solche zu meinem Ressort gehören, ganz vollendet, und nur auf einem oder ein Paar Dänischen Punkten werden die Messungen von einigen dritten Winkeln nochmals zu wiederhohlen sein. Dies wird aber keinen merklichen Einfluss auf die Anknüpfung von Altona an meine Dreiecke mehr haben können. Es trifft sich gerade, dass die kleine Sternwarte des Hrn. Prof[essor] \textsc{Schumacher} in Altona, welche mit trefflichen Instrumenten versehen ist, nur 15 Meter von dem Meridian der Göttinger Sternwarte abliegt, nemlich von dem Meridiandurchschnitt, in welchem die \textsc{Reichenbach}schen Instrumente aufgestellt sind. \textsc{Schumacher} hat nun bereits seinen \textsc{Reichenbach}schen Meridiankreis zu gebrauchen angefangen, und seine bisherigen Beobachtungen geben eine Polhöhe, die \(5''\) kleiner ist, als die durch meine Dreiecke aus der Polhöhe von Göttingen abgeleitete.

Obgleich \textsc{Schumachers} Messungen noch kein Definitivresultat geben können, so ist ihre Anzahl doch schon zu beträchtlich\SourceUncertain{,}{.} als dass man annehmen dürfte, die spätern Beobachtungen würden diesen Unterschied grösstentheils wegschaffen.

Bei meinen Rechnungen habe ich die von \textsc{Wahlbeck}[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{H. Joh. Walbeck}, \textit{De forma et magnitudine telluris, ex dimensis arcubus meridiani definiendis,} Aboae 1819, wiederabgedruckt mit einer Einleitung in der Zeitschrift f. Vermessungswesen 1893, Bd. 22. S. 426--434].}\endgroup] aus dem Ensemble aller brauchbaren Gradmessungen abgeleiteten Dimensionen der Erde
\clearpage\SourceLeaf{98}\HistoricalHead{89}{R}{GAUSS AN SOLDNER.}\HistoricalFoot{XII.}{12}
\noindent zum Grunde gelegt\SourceUncertain{,}{.} und Ewr. Wohlg. werden mir wohl glauben, wenn ich ohne viele Worte bloss versichere, dass in dem geodätischen und Calcultheile des Geschäfts nichts ist, was eine mit jenem Unterschiede im Verhältniss stehende Wirkung hervorbringen könnte.

So hätten wir denn beim Gebrauch \textsc{Reichenbach}scher Meridiankreise in Deutschland ein ähnliches Phänomen, wie diejenigen, die in neuern Zeiten so oft besprochen sind.

Altona liegt in einer ganz flachen Gegend, noch ziemlich weit vom Meere entfernt; \textls[120]{sehr} bedeutende Bergmassen finden sich auch in der Nähe von Göttingen nicht.

Von dem oben angeführten Resultat bitte ich, vorerst noch \textls[120]{gar keinen} weitern Gebrauch zu machen, da ich nicht weiss, ob Hrn. Prof. \textsc{Schumacher} dies nicht ungelegen sein könnte. Ich würde auch gegen Sie von einer noch unreifen Mittheilung nichts erwähnt haben, wenn nicht durch diesen Umstand bei mir wieder mit grosser Lebhaftigkeit der Wunsch sich aufgedrungen hätte\SourceUncertain{,}{.} dass auch \textls[120]{unsre} beiden Sternwarten Bogenhausen und Göttingen durch Dreiecke verbunden seien, und diese dann auch nach denselben Principien wie die andern Dreiecke berechnet werden möchte[n].

Vielleicht ist der erste Wunsch im Grunde schon gewissermaassen erfüllt.

Ich habe nemlich im September und Oktober bei einem wiederholten Besuch mehrerer meiner Dreieckspunkte und unter Cooperation von \textsc{Gerling} die Hannöverschen Dreiecke mit den Churhessischen verknüpft.

Um Ihnen eine anschauliche Vorstellung zu geben, lege ich eine Zeichnung von dem Hessischen Triangelnetz und seiner Verbindung mit dem meinigen hier bei[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Der Massstab 1\,:\,1000\,000 ist der der \textsc{Gauss}schen Originalzeichnung; die Wiedergabe auf S. 90 entspricht der in der \textsc{Müller}schen Schrift und dürfte annähernd den Massstab 1\,:\,1500\,000 haben.}\endgroup]. Von meinem Dreieckssystem habe ich nur den südlichsten Theil gezeichnet, da Sie das übrige bis Hamburg (mit Ausnahme von einigen noch in diesem Jahre hinzugekommenen Punkten und Verbindungen) bereits aus \textsc{Schumachers} Astronomischen Nachrichten Nr. 24 I[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Astron. Nachr. Bd. I, Nr. 24, 1822, S. 441---444, Werke IX, S. 397---400.]}\endgroup] kennen.

Die hessischen Dreiecke sind zwar erst zum Theil wirklich executirt, liefern aber doch schon hinreichende Materialien, um den Taufstein und Feld-
\clearpage\SourceLeaf{99}\HistoricalHead{90}{L}{VARIA.}

\noindent berg an meine Dreiecke vorläufig anzuschliessen, mit Vorbehalt weiterer Ausfeilung, wenn die Dreiecke erst vollständig gemessen sein werden.

Taufstein und Feldberg sind aber zwei Bayrische Punkte in der Zeichnung, die Sie mir vor drei Jahren schickten[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vergl. \textsc{Soldners} Brief an \textsc{Gauss} vom 13. Mai 1821, abgedruckt in F. J. \textsc{Müllers} oben genannter Schrift, S. 131—134.]}\endgroup] unter der Bemerkung, dass Sie nicht wüssten, ob im damaligem Augenblick die Dreiecke schon wirklich gemessen seien oder nicht.

\begin{center}

\end{center}

Wahrscheinlich ist dies doch, da seitdem 3 Sommer verflossen sind, wenigstens jetzt geschehen.

Ich habe daher keinen dringenderen Wunsch, als die sämmtlichen Bay-
\clearpage\SourceLeaf{100}\HistoricalHead{91}{R}{GAUSS AN SOLDNER.}\HistoricalFoot{}{12*}
\noindent rischen Dreiecke, die von der N.-W. Landesgrenze bis Bogenhausen gehen, baldmöglichst mitgetheilt zu erhalten, und zwar wohl auf die resp. Centra reducirt, aber übrigens unverändert und ohne Ausgleichung. Ich zweifle nicht, dass das liberale Bayrische Gouvernement eine solche Mittheilung gern gutheissen wird, zumal da ich weiss, dass Hr. Prof[essor] \textsc{Bohnenberger} in den Besitz derjenigen Dreiecke gesetzt ist, die München und Tübingen verbinden. Ich hoffe daher, dass eine ähnliche Gunst auch mir nicht abgeschlagen werden wird. Ich erbiete mich übrigens ad reciproca.

Sollten Ewr. Wohlgeboren nicht selbst im Besitz der Dreiecke sein und mir solche auch nicht ohne zu viele Mühe für Sie verschaffen können, so ersuche ich Sie wenigstens um einen Wink, auf welchem Wege ich dazu gelangen kann. Am allererwünschtesten würde es freilich sein, wenn das Bayrische Gouvernement \textls[120]{bald} eine Publication \textls[120]{sämmtlicher} Dreiecke erster Ordnung verfügte, und dadurch auch die andern Staaten, wo ähnliche Messungen mit guten Hülfsmitteln ausgeführt worden sind, zur Nachfolge anreizte. Je mehr alle diese Messungen nach und nach zur Verknüpfung unter sich gelangen, je mehr gehören sie dem ganzen gebildeten Europa, der Mitwelt und Nachwelt an, und sollten daher auch durch den Druck in dessen wirklichen Besitz gebracht werden.

Unsre Regierung ist nicht abgeneigt, die Hannöverschen Dreiecke nach Westen fortsetzen zu lassen, wodurch sie sich an die \textsc{Krayenhoff}schen (bekanntlich \textls[120]{gedruckten}) und dadurch an die französischen und englischen anschliessen werden. Die Preussischen Messungen sind zwar durch \textsc{Tranchots} Dreiecke auch schon mit denen der franz[ösischen] Gradmessung verbunden, allein die \textsc{Tranchot}schen Dreiecke sind nicht bekannt gemacht, für das Publicum also so gut wie gar nicht vorhanden, und Gen[eral] \textsc{von Müffling} besitzt sie selbst nur in einer unvollständigen Form (wie es scheint nach \textsc{Delambres} widerwärtiger Methode auf die Chordenwinkel reducirt und diese schon zur Summe \(180^0\) ausgeglichen; in ähnlicher Form besitze ich einige Dreiecke von \textsc{Epailly} in Ostfriesland gemessen), wodurch sie allen höhern wissenschaftlichen Werth verlieren. --- Bei den Hessischen Messungen wird ein 12 z[olliger] Theodolith von \textsc{Ertel}, ganz dem meinigen ähnlich, gebraucht. Bei unsern grossen Verbindungsdreiecken wurde bloss Heliotroplicht angewandt.

Über verschiedenes andere behalte ich mir vor, mich ein anderesmal mit
\clearpage\SourceLeaf{101}\HistoricalHead{92}{L}{VARIA.}
\noindent Ihnen zu unterhalten und füge nur noch die Versicherung der grossen Hochachtung bei, mit der ich bin Ihr gehorsamer Diener

\indent Göttingen, den 12. November 1823.\hfill C. F. \textsc{Gauss}.

\bigskip\bigskip
\begin{center}[2.]\end{center}
\begin{flushright}Göttingen, den 21. Januar 1824.\end{flushright}
Ewr. Wohlgeboren gefällige vorläufige Mittheilungen[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Siehe \textsc{Soldners} Brief an \textsc{Gauss} vom 26. Dezember 1823, abgedruckt bei F. J. \textsc{Müller} a. a. O., S. 136---137.]}\endgroup], die Bayrischen Messungen betreffend, sind mir sehr angenehm gewesen, und haben schon mehrfache Vergleichungen dargeboten, welche sehr befriedigend ausgefallen sind. Ich finde z. B. den Log[arithmus] der Seite Taufstein-Orb, aus der Dänischen Basis durch die ganze Reihe meiner u[nd] durch die \textsc{Gerling}schen Dreiecke abgeleitet, in Toisen 4,2892383\SourceUncertain{,}{.} nach Ihnen 4,2892335. Unterschied 0,0000048. Ferner das Azimuth des Feldbergs auf dem Taufstein\SourceUncertain{,}{.} von der durch das P[assagen] I[nstrument] der Gött. Sternwarte erhaltenen Orientierung meiner Dreiecke abgeleitet, \(60^0\,35'\,7\overset{\prime\prime}{,}976\)\SourceUncertain{,}{.} nach Ihnen \(60^0\,35'\,1\overset{\prime\prime}{,}5\). Unterschied \(6\overset{\prime\prime}{,}476\). Ferner die Geogr[aphische] Lage aus meinen Messungen, Göttingen \(=\) \(51^0\,31'\,48\overset{\prime\prime}{,}7\) gesetzt

\begin{center}\small
\begin{tabular}{@{}l@{\quad}r@{\,}r@{\,}r@{\quad}c@{\quad}r@{\,}r@{\,}r@{\quad}r@{}}
 & \multicolumn{3}{c}{\footnotesize Breite} & {\footnotesize Aus den Bayr. Mess.} & \multicolumn{3}{c}{\footnotesize Länge v. Göttingen} & {\footnotesize also München von Göttingen}\\
Orberreisig & \(50^0\) & \(11'\) & \(25\overset{\prime\prime}{,}466\) & \(-1\overset{\prime\prime}{,}966\) & \(-0^0\) & \(33'\) & \(30\overset{\prime\prime}{,}979\) & \(+1^0\,37'\,51\overset{\prime\prime}{,}221\)\\
Taufstein & \(50\) & \(31\) & \(6{,}385\) & \(-\SourceUncertain{1{,}785}{1.785}\) & \(-0\) & \(42\) & \(16{,}788\) & \(51{,}212\)\\
Feldberg & \(50\) & \(13\) & \(59{,}997\) & \(-1{,}797\) & \(-1\) & \(29\) & \(9{,}241\) & \(51{,}459\)\\
Kreuzberg & \(50\) & \(22\) & \(17{,}071\) & --- & \(+0\) & \(2\) & \(14{,}943\) & ---\\
Mannheim & \(49\) & \(29\) & \(15{,}530\) & \(-2{,}090\) & \(-1\) & \(29\) & \(0{,}298\) & \(51{,}402.\)\\
\end{tabular}
\end{center}

Die auf Mannheim sich beziehenden Zahlen habe ich aus den mir seit meinem letzten Briefe durch die Gefälligkeit des Hrn. \textsc{Eckhardt} vollständig mitgetheilten Darmstädtschen Dreiecken abgeleitet\SourceUncertain{,}{.} welche ich an die bloss aus den Hessischen Messungen gefolgerte Lage des Feldbergs und Dünsberges, also ohne alle Intervention der Preussischen Messungen, angeknüpft habe. Diese Rechnung gab zugleich den Logar[ithmus] der Darmstädtschen Basis Darmstadt-Griesheim in Toisen, aus der Dänischen Basis gefolgert 3,5994562,
\clearpage\SourceLeaf{102}\HistoricalHead{93}{R}{GAUSS AN SOLDNER.}
\noindent während die unmittelbare Messung 3,5994560 gab, Unt[erschied] \(=\) 0,0000002. Den Kreuzberg (Observatorium) hat \textsc{Gerling} vom Inselsberg und von der Milseburg aus geschnitten, obwohl nur wenige male, und darauf ist meine Rechnung gegründet\SourceUncertain{,}{.} deren Resultat ich zu beliebiger Vergleichung mit dem Bayrischen beigesetzt habe.

Ich muss noch bemerken:

\noindent\hangindent=1.5em\hangafter=0\llap{1.\ }dass die Länge der Dänischen Basis erst provisorisch angegeben ist, da die Me\SourceUncertain{ss}{s}stangen erst noch mit dem neuerdings aus Paris erhaltenen Toisen-Etalon verglichen werden sollten, auch ist sie noch nicht auf den Meereshorizont reducirt; letztere Reduction wird jedoch nur klein sein und vermuthlich den obigen Unterschied der Linie Taufstein-Orberreisig noch mehr vermindern.

\noindent\hangindent=1.5em\hangafter=0\llap{2.\ }Auch die Verbindung meines Dreieckssystems ist noch nicht vollkommen und wird es, wenn auf der Dänischen Seite noch einige Winkel gemessen sind, noch mehr werden.

\noindent\hangindent=1.5em\hangafter=0\llap{3.\ }In den benutzten Hessischen Dreiecken sind auch zum Theil erst 2 Winkel gemessen, namentlich sind die Stationen Meisner u[nd] Knill noch nicht besucht.

Sie sehen, dass\SourceUncertain{,}{.} wenn sämmtliche Messungen erst vollendet sein werden, die Bayrischen Messungen mit den Nordischen in einen schönen Zusammenhang kommen. Die eigentliche Verbindungs-Seite ist Orb-Taufstein; der Feldberg ist eigentlich kein Churhessischer Standpunkt, sondern bisher nur von der Bergerwarte u[nd] dem Taufstein (nicht wie in meiner Zeichnung unrichtig angegeben von Johannisberg) geschnitten, und wird demnächst auch noch vom Dünsberg geschnitten werden. Es wäre zu wünschen, dass auch der Feldberg selbst noch zu einer Station gemacht und die Richtungen zum Dünsberg und Taufstein eingeschnitten werden möchten. Vielleicht haben dies indessen die Bayrischen Trigonometer bereits gethan, obgleich der Dünsberg nicht zu ihrem System gehört, da letztrer Punkt durch ein Signal sichtbar gemacht wird.

Die Verknüpfung meiner Messungen mit den Bayrischen macht nun mein Verlangen, bald in den Besitz der letztern[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{In \textsc{Gauss}' Nachlass befindet sich ein autographiertes Heft \textit{Resultate des Hauptdreiecksnet\SourceUncertain{s}{z}es über das Königreich Bayern} mit den Messungsergebnissen, dabei ein Blatt mit einer Zeichnung von \textsc{Gauss}' Hand, überschrieben \textit{Würtembergsche Dreiecke und deren Verbindung mit den Bayrischen und Badischen.}}\endgroup] zu kommen, um so leb-
\clearpage\SourceLeaf{103}\HistoricalHead{94}{L}{VARIA.}
\noindent hafter, da ich gern sämmtliche Messungen nach einerlei Methode und Grund-Quantitäten berechnen möchte. Sie machen mir Hoffnung dazu, und ich würde mich dadurch sehr verpflichtet halten. Meinen letzten Brief, der die Gründe meines Wunsches noch ausführlicher enthält\SourceUncertain{,}{.} können Sie nach Gefallen zu diesem Zwecke produciren, da Prof[essor] \textsc{Schumacher} bloss wünscht, dass \textls[120]{öffentlich} nicht eher von dem Unterschiede der berechneten und gemessenen Breiten die Rede sein möchte, als bis er selbst davon zu reden Gelegenheit nehmen wird.

Ich kenne den Umfang der Bayrischen Messungen nicht genug, um beurtheilen zu können, ob es von meiner Seite nicht zu unbescheiden sein würde, um eine Abschrift der Winkel der sämmtlichen Hauptdreiecke zu bitten. In diesem Falle schränke ich jetzt meinen Wunsch nur auf die westliche Hälfte ein, wodurch mit meinen Messungen theils die astron[omischen] Punkte Bogenhausen, Darmstadt u[nd] Tübingen, theils die sämmtlichen Würtembergschen Messungen in Verbindung kommen. Ich bitte \textls[120]{bloss} um die Winkel der \textls[120]{Haupt}dreiecke, wie sie wirklich gemessen sind, d.\ i. zwar auf Centra reducirt, aber \textls[120]{nicht} ausgeglichen. Auch verlange ich \textls[120]{gar keine Rechnungen}. Endlich wiederhole ich mein Anerbieten, Ihnen alles, was Sie von meinen eignen Messungen, die übrigens zu ihrer Zeit ausführlich bekannt gemacht werden sollen, zu haben wünschen, mit Vergnügen mitzutheilen. Bei meinen Rechnungen liegen die von \textsc{Walbeck} berechneten Dimensionen des Erdsphäroids zu Grunde.

Mit \textsc{Schumacher} habe ich die correspondirenden Beobachtungen von etwa einem Dutzend Zenithalsternen verabredet. Indessen ist das Wetter bisher sehr ungünstig gewesen, und da diese Sterne bald bei Tage culminiren, so zweifle ich\SourceUncertain{,}{.} dass wir eine zulängliche Anzahl Beobachtungen erhalten werden. \textsc{Bessel} ist auch davon avertirt. In jenem Fall werden wir nachher eine neue Reihe vornehmen, und wenn Sie Neigung haben, auch an diesen Beobachtungen Antheil zu nehmen, werde ich Ihnen das Verzeichniss demnächst zusenden. Zenithalsterne beseitigen fast ganz die Zweifel, die sonst noch wegen Refraction und Flexion stattfinden können, und die Gleichzeitigkeit der Beobachtungen macht uns von den Ungewissheiten in der Aberration, dem Schwanken der Erdaxe\SourceUncertain{,}{.} der Präcession u[nd] eignen Bewegung, sowie von der Furcht unabhängig, dass noch kleine unbekannte Anomalien vorhanden sein könnten.
\clearpage\SourceLeaf{104}\HistoricalHead{95}{R}{GAUSS AN SOLDNER.}
\noindent Ich bin daher neugierig auf die Resultate. Die Beobachtungen mit dem Zenith-Sektor in Göttingen und Altona sollen erst noch künftig gemacht werden.

Ich glaube schon in meinem vorigen Briefe bemerkt zu haben, dass die Hannövrischen, Dänischen u[nd] Churhessischen Dreiecke mit ganz gleichen Instrumenten gemessen sind, d. i. 12\,zolligen \textsc{Ertel}schen Theodolithen; die Preussischen Messungen waren mit einem 8\,zolligen sogenannten astronomischen Theodolithen gemacht. Bei meinen Winkelmessungen finde ich im Durchschnitt den \textls[120]{mittlern} Fehler bei \(n\) Repetitionen \(=\frac{3.''3}{\surd n}\), oder den sogenannten wahrscheinlichen Fehler \(=\frac{2.''2}{\surd n}\). Bei der Churhessischen ist er etwas grösser. Über die Dänischen habe ich in dieser Rücksicht noch keine Prüfungen angestellt.

Das Wetter ist seit einigen Wochen hier überaus ungünstig, und ich habe den Cometen erst ein Paarmal gesehen (zuletzt nur auf Augenblicke den 16. abends) aber bisher noch nicht beobachten können. Bei günstigerm Wetter würde er sonst jetzt recht gut im Meridian in der untern Culmination und bald einige Tage in beiden Culminationen beobachtet werden können.

Ihrem freundschaftlichen Andenken empfehle ich mich gehorsamst
\begin{flushright}C. F. \textsc{Gauss}.\end{flushright}

\bigskip\bigskip
\begin{center}BEMERKUNG.\end{center}
{\small Im \textsc{Gauss}archiv befinden sich 10 Briefe von \textsc{Soldner} an \textsc{Gauss} aus den Jahren 1814---1823, die in der oben S. 88 genannten Schrift F. J. \textsc{Müller}s S. 112---137 abgedruckt sind. Aus ihnen geht hervor (siehe a. a. O. S. 115, 122, 131, 135), dass \textsc{Gauss} am 22. Dezember 1814, ferner vor dem 21. Januar 1820, vor dem 13. Mai 1821 und vor dem 26. Dezember 1823 Briefe an \textsc{Soldner} gerichtet hat. Von diesen vier Briefen ist nur der letzte (vom 12. November 1823 datierte) vorhanden; er wurde mit noch einem späteren um das Jahr 1914 unter den Akten des Katasterbureaus in München aufgefunden. Den vorstehenden Abdruck dieser beiden Briefe von \textsc{Gauss} an \textsc{Soldner} hat O. \textsc{Perron} mit den jetzt im Landesvermessungsamt zu München befindlichen Handschriften kollationiert.\par
\begin{flushright}\textsc{Schlesinger}.\end{flushright}}

\begin{center}\rule{8em}{0.4pt}\end{center}
\clearpage\endgroup
\GaussFitTablesfalse
%% ---- begin parts/varia_20_spehr_105_116.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{105}\NoSourceHead
\pdfbookmark[0]{20. Sechs Briefe an Friedrich Wilhelm Spehr über die Braunschweigische Landesvermessung 1828—1832.}{orig-div-varia_20_spehr_105_116-0}\hypertarget{orig-div-varia_20_spehr_105_116-0}{}\zlabel{orig-div-varia_20_spehr_105_116-0}\begin{center}\textbf{\Large 20.\ Sechs Briefe an Friedrich Wilhelm Spehr\\ über die Braunschweigische Landesvermessung 1828---1832.}\end{center}

\begin{center}\footnotesize\textbf{[Handschriften in der Landesbibliothek in Wolfenbüttel]}\\[-2pt]\rule{0.45\textwidth}{0.4pt}\end{center}

\begin{center}[1.]\end{center}

\noindent\hspace*{8em}Wohlgeborner Herr\\
\hspace*{8em}Hochgeehrter Herr Professor.

Auf Ewr. Wohlgeboren geehrte Zuschrift erwiedere ich mit Vergnügen, dass ich Ihnen Behuf Ihrer Triangulirung des Herzogthums Braunschweig sehr gern aus den Resultaten meiner Gradmessungs-Triangulirungen sehr gern dasjenige mittheilen werde, was zu jenem Zweck nöthig sein wird.

Einstweilen schicke ich Ihrem Wunsche zufolge die auf Lichtenberg sich beziehenden Zahlen.

\begin{list}{}{\leftmargin=2.4em\rightmargin=2.4em\itemsep=0pt\parsep=0pt\topsep=2pt}
\item[]\hspace*{2.4em}Ich finde: Azimuth von Lichtenberg im Centrum des Andreasthurms in Braunschweig (vom wahren Meridian des Andreasthurm an gezählt\ \dotfill\ \makebox[8em][l]{\(44^0\,35'\,54''\,51\),}
\item[]Entfernung\ \dotfill\ \makebox[8em][l]{11737,39 Toisen.}
\end{list}

Diese Zahlen beziehen sich auf den Dreieckspunkt Lichtenberg. Für das Centrum der in einiger Entfernung (gegen 300 Schritt) östlich davon liegenden Thurm-Ruine ist

\begin{list}{}{\leftmargin=2.4em\rightmargin=2.4em\itemsep=0pt\parsep=0pt\topsep=2pt}
\item[]Azimuth auf dem Andreasthurm\ \dotfill\ \makebox[8em][l]{\(44^0\,16'\,37''\,8\),}
\item[]Abstand\ \dotfill\ \makebox[8em][l]{11656,8 Toisen.}
\end{list}

Alle meine Resultate sind in einer durchaus andern Form, aus welcher obige Zahlen erst durch einige Rechnungen abgeleitet werden mussten, wozu ich nicht eher Zeit gefunden habe, daher einige Verspätung dieser Antwort.

Ich füge für jetzt noch folgende Bemerkungen bei. Ich habe auf Braunschweigschem Gebiete zwei Hauptdreieckspunkte gehabt; der eine ist der oben angegebne Lichtenberg; er wird durch ein steinernes Postament bezeichnet,
\clearpage\SourceLeaf{106}\HistoricalHead{97}{R}{BRAUNSCHWEIGISCHE LANDESVERMESSUNG.}\HistoricalFoot{XII.}{13}
\noindent und ist auf einem Berge\SourceUncertain{,}{.} der den Namen Cruxberg führt und ungefähr dieselbe Höhe haben mag wie der Theil des Gebirges, wo die Ruine liegt (die beiden Plätze waren 1822 gegenseitig nicht sichtbar wegen des Holzes dazwischen\SourceUncertain{,}{.} und es war nicht wichtig genug\SourceUncertain{,}{.} deshalb eine Öffnung durch das Holz zu machen). --- Der zweite Dreiecksp[un]kt war bei Ammensen auf dem östlichsten Theile des Hilsrückens, dort \textls[120]{Amtmannshay} genannt.

Hier war ein einige 30 Fuss hoher Signalthurm errichtet, und der eigentliche Dreieckspunkt war gleichfalls durch ein steinernes Postament bezeichnet. Jener Signalthurm ist vor ein Paar Jahren (vermuthlich um das Holz u[nd] Eisen zu stehlen) zerstört, eben so auch das Steinpostament. Allein im September d. J. habe ich durch einen der als Gehülfen mir beigegebnen Officiere das Stein-Postament neu aufrichten lassen und ist die Identität des Platzes auf 1---2 Zoll constatirt. Das Postament bei Lichtenberg stand wenigstens im vorigen Sommer noch unbeschädigt, nach einem Briefe des dortigen Reitenden Försters.

\begin{center}
\begin{tikzpicture}[line width=0.6pt,scale=0.9]
% cap with point
\draw (-0.35,2.0) -- (0,2.35) -- (0.35,2.0);
\draw (0,2.35) -- (0,2.45);
\draw (-0.12,2.2) -- (0.12,2.28);
% shaft
\draw (-0.35,2.0) rectangle (0.35,1.0);
\draw (-0.35,1.0) -- (0.35,1.0);
% hatching
\foreach \y in {1.15,1.3,1.45,1.6,1.75,1.9}
  \draw (-0.28,\y) -- (0.28,\y+0.1);
% struts
\draw (-0.35,1.0) -- (-1.0,-0.05);
\draw (-0.25,1.0) -- (-0.8,0.0);
\draw (0.35,1.0) -- (1.0,-0.05);
\draw (0.25,1.0) -- (0.8,0.0);
% ground with small arch
\draw (-1.4,-0.15) .. controls (-1.1,-0.05) and (-0.9,0.0) .. (-0.7,-0.1)
      .. controls (-0.5,-0.2) and (-0.3,0.0) .. (-0.08,0.0)
      -- (-0.08,0.12) arc (180:0:0.08) -- (0.08,0.0)
      .. controls (0.3,0.0) and (0.5,-0.2) .. (0.7,-0.05)
      .. controls (0.9,0.05) and (1.2,0.0) .. (1.45,0.05);
\end{tikzpicture}
\end{center}

Diese zwei Punkte sind mit äusserster Schärfe niedergelegt, sie bilden die Seite von zwei Dreiecken, indem nemlich auf der einen Seite der Brockenhausthurm, auf der andern ein P[un]kt auf dem Deister damit verknüpft ist.

Ausserdem sind noch eine Anzahl anderer Punkte im Braunschweigschen theils bestimmt, theils aus den vorhandenen Messungen bestimmbar, obwohl, da dieselben nur gleichsam gelegentlich bestimmt sind, mit ungleicher Genauigkeit. Der Andreasthurm in Braunschweig, obgleich kein Hauptdreieckspunkt, auch kein Standpunkt für feinste Messungen, ist doch durch meine Schnitte von Brocken, Lichtenberg u[nd] Deister her beinahe mit derselben Schärfe bestimmt wie die Hauptdreieckspunkte\SourceUncertain{,}{.} also wahrscheinlich auf \textls[120]{einen Bruch[theil] eines Fusses} sicher. Die Genauigkeit von 1---2 Fuss möchte auch mehrern Punkten beigelegt werden können, und viel ungenauer möchte auch die Ruine Lichtenberg nicht sein. Innerhalb etwa 5 Fuss genau werden sich recht viele Punkte ansetzen lassen und, wenn die Grenzen noch etwas weiter gesetzt werden, so möchten \textls[120]{fast alle} Thürme im Westlichen Theil der Nördlichen Hälfte des Herzogthums, d. i. was Westlich von den Strassen von Braunschweig nach Lutter am Bar[enberge] u[nd] Celle liegt, bestimmt oder bestimmbar sein. (Im südlichen Theile ist der neue Thurm von Naensen mit vieler Genauigkeit bestimmt.)
\clearpage\SourceLeaf{107}\HistoricalHead{98}{L}{VARIA.}
Ich möchte Ihnen hienach anheim geben\SourceUncertain{,}{.} ob Sie vielleicht, den betreffenden Kreisämtern noch eine ganz besondere Sorgfalt für die Conservation der beiden Hauptplätze bei Lichtenberg u[nd] Ammensen zur Pflicht zu machen, veranlassen könnten, da Sie daran die allersichersten Anhaltspunkte finden. Für meine eignen Messungen haben sie fortan nur ein untergeordnetes Interesse, aber für Sie selbst sind sie von grosser Wichtigkeit.

Weitere Mittheilungen werden vorerst noch anstehen können, und wird dazu auch erforderlich sein, dass ich erst unterrichtet bin, in welchem Geist und mit welchen Mitteln Sie die Triangulirung auszuführen gedenken. \textls[120]{Astronomische} Beobachtungen können Sie ganz und gar entbehren, da ich Ihnen gern alles in dieser Hinsicht nöthige mittheilen werde, selbst mit viel grösserer Genauigkeit als es anderswo wie auf einer festen Sternwarte erreicht werden könnte. Allein bei den eigentlichen Hauptwinkelmessungen dürfte, nach meinem Urtheil, nichts gespart werden, um eine so grosse Genauigkeit zu erhalten\SourceUncertain{,}{.} dass die Messung \textls[120]{einen bleibenden Werth} erhält. In der That werden die Kosten dadurch, vergleichungsweise, nicht so sehr erhöhet, und es wäre ewig Schade, wenn durch unzeitige Sparsamkeit die Messungen einen untergeordneten Charakter erhielten. Der Theodolith, womit ich alle meine Hauptwinkel gemessen habe, von \textsc{Reichenbach}, 12 Zoll im Durchmesser, gibt unter gehöriger Vorsicht die Winkel auf Theile der Secunde, kostete nur 800 Gulden (leicht Geld) und einige Abänderungen, die keinen wesentlichen Nachtheil\SourceUncertain{,}{.} wohl aber wesentlichen Vortheil gewähren, würden selbst diesen Preis noch vermindern. Man richtet dafür mit einem guten Instrument in viel kürzerer Zeit dasselbe und mehr aus\SourceUncertain{,}{.} wie mit einem schlechten in viel längerer oder nie.

Indem ich nochmals das Erbieten meiner Bereitwilligkeit, zur Vervollkommnung Ihrer Arbeit gern beizutragen\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Da behuf der Detailaufnahme mehrerer Landestheile des Hannoverschen noch mehrere Messungen in der Nähe der Grenzen vorzunehmen sind, so würden vielleicht selbst die beiderseitigen Messungen einander wechselseitig die Hand bieten können, wenn nemlich beide mit gleicher Genauigkeit ausgeführt werden.}\endgroup{} wiederhohle, verharre ich mit vollkommner Hochachtung

\smallskip
\noindent\hfill Ewr Wohlgeboren\hspace*{8em}\par
\noindent\hspace*{\parindent}Göttingen, den 18. November 1828.\hfill ergebenster Diener\hspace*{1.5em}\par
\noindent\hfill C. F. \textsc{Gauss}.\hspace*{3em}
\clearpage\SourceLeaf{108}\HistoricalHead{99}{R}{BRAUNSCHWEIGISCHE LANDESVERMESSUNG.}\HistoricalFoot{}{13*}
\begin{center}[2.]\end{center}
\noindent\hspace*{9em}Wohlgeborner Herr\\
\hspace*{9em}Hochzuehrender Herr Professor.

In Folge des Verlangens der Vermessungs-Commission und der mir von Ihnen zu erkennen gegebenen Wünsche habe ich gleich nach Ihrem Hiersein einen 12zolligen Repetitions-Theodolithen, ganz demjenigen ähnlich, womit ich selbst die Hauptwinkel bei meiner Triangulirung gemessen habe, bei dem mechanischen Institut von H[errn] \textsc{Ertel} in München bestellt. Da ich aus einer vor kurzen daher erhaltenen Antwort sehe, dass Sie jenes Instrument im Julius d. J. schon erwarten können (eben so wie ich ein ähnliches damals zugleich von mir bestelltes), so habe ich geglaubt, dass es Ihnen angenehm sein würde, diese Nachricht zu erhalten. H[err] \textsc{Ertel} meint, das Instrument gegen Ende Juni schon absenden zu können; inzwischen pflegen solche Überschläge selten genau zuzutreffen.

Ich wiederhohle bei dieser Gelegenheit nochmals, dass ich mit Vergnügen bereit bin, was von mir abhängt, zur Erleichterung und Vervollkommnung Ihrer Messung beizutragen. Auch werden bei meinen eignen Messungen noch mehrere Hauptstandpunkte in der Nähe der Braunschweigschen Grenze vorkommen, die sich mit den Ihrigen verknüpfen lassen können.

Hochachtungsvoll beharre ich

\noindent\hspace*{18em}Ewr. Wohlgeboren

Göttingen, den 4. April 1829.\hfill ergebenster Diener\hspace*{1em}

\noindent\hfill C. F. \textsc{Gauss}.\hspace*{3em}

\bigskip\bigskip
\begin{center}[3.]\end{center}
\noindent\hspace*{9em}Wohlgeborner Herr\\
\hspace*{9em}Hochzuehrender Herr Professor.

Da Ewr. Wohlgeboren in Ihrem geehrten Schreiben den Wunsch ausdrücken, \textsc{Krayenhoffs} Werk[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{C. R. \textsc{Th. von Krayenhoff}, \textit{Précis historique des opérations géodesiques et astronomiques faites en Hollande}, La Haye \SourceUncertain{1815}{1816}.]}\endgroup] zur Ansicht zu erhalten, und ich nicht weiss, ob die hiesige Bibliothek solches hat, so steht Ihnen mein eignes Exemplar
\clearpage\SourceLeaf{109}\HistoricalHead{100}{L}{VARIA.}
\noindent mit Vergnügen auf einige Wochen zu Diensten und übersende ich dasselbe hiebei. Vielleicht ists Ihnen lieb auf eine merkwürdige Stelle p. 17, so wie auf die hin und wieder beigeschriebenen Änderungen, die K. zur Ausgleichung angebracht hat u[nd] die aus Vergleichung mit dem \textit{Tableau définitiv} zusammengelesen werden\SourceUncertain{,}{;} aufmerksam gemacht zu werden. Einige Abänderungen sind sehr stark z. B. bei der Station Onstwedde\SourceUncertain{,}{-} p. 83.

Dieser Tage habe ich von München den schon im vorigen Jahre bestellten 8zolligen Theodolithen erhalten, der sehr schön ausgefallen ist. Den später, mit dem Ihrigen zugleich bestellten 12zolligen verspricht \textsc{Ertel}, so wie den Ihrigen, Ende Julii zu vollenden, falls er \textls[120]{mit der Optik nicht zu sehr aufgehalten werde}, d. i. falls er aus dem \textsc{Utzschneider}schen Institut die Gläser zeitig genug erhält.

Es ist gegenwärtig einer der unter meiner Leitung arbeitenden Officiere im Hildesheimschen beschäftigt, wobei er auch einen oder ein Paar Plätze auf Braunschweigschen Gebiet zu Winkelmessungen nöthig hat. Einer ist auf dem Schildberge bei Seesen, wo er mit Erlaubniss des Eigenthümers einen mässigen Pfahl zur Bezeichnung des Platzes u[nd] Rückvisirung eingeschlagen hat. Er schrieb mir neulich er habe erfahren, dass der dortige Bürgermeister \textsc{Dieterichs} dies sehr anstössig gehalten habe u[n]d den Pfahl, auf fremdem Gebiet errichtet, habe ausreissen lassen wollen, aber durch Zureden von Freunden des Officiers noch davon abgehalten sei. So viel ich weiss, ist seinerseits dieser Pfahl von den andern Stationen auch schon wieder eingeschnitten; allein da es für Sie jedenfalls nützlich sein kann, dass dieser Platz, der sehr scharf bestimmt ist, conservirt werde, so könnten Sie oder die Vermessungs-Commission wohl veranlassen, dass dieser Pfahl dem Schutz des dortigen Magistrats besonders empfohlen werde. Ein zweiter Platz wird vielleicht noch in der Gegend von Gandersheim zu besetzen sein.

Hoffentlich haben Sie doch Ihre frühere Idee, einen Hauptplatz auf dem Elm zu wählen, nicht aufgegeben. Er würde mit Lichtenberg u[nd] dem Brocken (wo mein Platz nahe am Centrum des Thurms und seine Lage gegen die Peripherie bestimmt ist) ein gutes Dreieck bilde[n], u[nd] wahrscheinlich würde er wieder mit dem Brocken u[nd] einem Platz auf dem Schlossberge von Blankenburg ein schönes Dreieck formiren, dessen Winkel sich durch Heliotroplicht leicht messen lassen. In Huyseburg fürchte ich, werden Sie
\clearpage\SourceLeaf{110}\HistoricalHead{101}{R}{BRAUNSCHWEIGISCHE LANDESVERMESSUNG.}
\noindent für die Aufstellung noch viel grössere Schwierigkeit finden, als auf dem Andreasthurm in Braunschweig.

Der Platz bei Broizen ist mir wohl bekannt; ich habe daselbst schon A[nn]o 1803---1805 mit einem Sextanten die Winkel gemessen, u[nd] kann Ihnen demnächst, wenn Sie mit dem Theodolithen eine reichere u[nd] genauere Erndte gehalten haben, alle sichtbaren Punkte namhaft machen, die entferntern auf der Ostseite etwa ausgenommen.

Ich selbst werde den grössten Theil des Sommers in Göttingen anwesend sein, vielleicht nur einmal Ende dieses oder im nächsten Monat einen Ausflug nach Westphalen auf 10---14 Tage, und im September einen etwas längern machen.

\noindent\hspace*{\parindent}Hochachtungsvoll beharrend\par
\noindent\hspace*{0.55\linewidth}Ewr. Wohlgeboren\par
\noindent\hspace*{\parindent}Göttingen, den 18. Junius 1829.\hfill ergebenster Diener\hspace*{1em}\par
\noindent\hfill C. F. \textsc{Gauss}.\hspace*{3em}\par

\bigskip
\begin{center}[4.]\end{center}
\noindent\hspace*{0.24\linewidth}Wohlgeborner Herr\par
\noindent\hspace*{0.24\linewidth}Hochzuehrender Herr Professor.\par

Die Nachricht in Ihrem geehrten Schreiben von dem bevorstehenden wirklichen Anfange der trigonometrischen Vermessung des Herzogthums Braunschweig habe ich mit um so lebhafterm Vergnügen erfahren, je mehr die obwaltenden Umstände die Ausführung jetzt zweifelhaft zu machen schienen; ich wünsche Ihnen daher herzlich dazu Glück.

Mein Dreieckspunkt auf dem Brocken war die Mitte des Thurms auf dem Wirthshause, oder richtiger die Mitte der Marmorplatte, die oben den Dorn der Wendeltreppe bedeckt. Ich habe damals die Radien von diesem Centrum bis zu mehrern Punkten der äussern Peripherie gemessen; unglücklicherweise ist das Blatt, welches die Resultate darstellt, in diesem Augenblick verlegt --- das Suchen danach hat meine Antwort etwas verzögert --- ich bin indess gewiss, dass es noch vorhanden sein muss; jedenfalls lässt es sich aus den Originalabmessungen wiederherstellen und werde ich es Ihnen in der Folge mittheilen. Übrigens beträgt diese Abweichung des Centrum des Instruments vom Centrum des Thurms nur wenig über einen Zoll.
\clearpage\SourceLeaf{111}\HistoricalHead{102}{L}{VARIA.}
Es wird mir sehr erwünscht sein, von dem Fortgang Ihrer Messung weitere Nachricht und von den gemessenen Winkeln Mittheilung zu erhalten. Ich lasse in diesem Jahr die Messungen \textls[120]{östlich} von meinen Gradmessungsdreiecken anfangen. In diesem Gebiete werden ohne Zweifel mehrere Punkte sich finden, die sich vortheilhaft mit Ihrem Elmplatz verbinden liessen, daher mir demnächst die baldige Kenntniss der Winkel, die diesen Platz bestimmen, erwünscht sein würde. Ist daselbst ein Signal errichtet und von welcher Form?

Die Messungen des G[ene]ral v. \textsc{Müffling} fangen in der Gegend von Coblenz an, wo sie sich an \textsc{Tranchots} Dreiecke anschliessen; wie weit sie sich in diesem Augenblicke erstrecken, weiss ich nicht; ich besitze die Dreiecke bis Berlin. Der Brocken u[nd] der Nördliche Domthurm von Magdeburg sind die einzigen Punkte dieser Kette, die in dem Bereich Ihrer Messungen liegen.

Ich füge Ihnen die Azimuthe einiger Punkte von Brocken aus gesehen hier bei; es sind eigentlich nicht die wahren Azimuthe, sondern die Winkel mit einer Parallele mit dem Göttinger Meridian:

\noindent\hspace*{\parindent}\begin{tabular}{@{}r@{}c@{\ }l@{}}
\(5^0\,10'\) & & Inselsberg Haus\\
18\phantom{.1}7 & & Struth (Kirchth[urm] b[ei] Mühlhausen\SourceUncertain{)}{faint mark}\\
57.35 & & Hercules\\
63.15 & & Plesse\\
\begin{tabular}{@{}r@{}}97.\phantom{1}8\\97.11\end{tabular} & \(\left.\vphantom{\begin{tabular}{c}A\\A\end{tabular}}\right\}\) & \begin{tabular}{@{}l@{}}Doppelthurm; damals für Gandersheim gehalten, ist aber nicht\\Gandersheim (Ihrer Aufmerksamkeit empfohlen). Vielleicht Gittelde?\end{tabular}\\
141.12 & & Sutmerthurm b[ei] Goslar\\
145.58 & & Otfresen\\
147.15 & & Lichtenberg Dreieckspunkt\\
171.45 & & Heiningen\\
171.53 & & Wolfenbüttel Kirchth[urm]\\
172.19 & & Braunschweig Andreas\\
172.26 & \(\left.\vphantom{\begin{tabular}{c}A\\A\end{tabular}}\right\}\) & \begin{tabular}{@{}l@{}}Sehr hell leuchtendes Object (Ihrer Aufmerksamkeit empfohlen)\\vielleicht Fenster eines Treibhauses\end{tabular}\\
176.53 & & Spitzer Thurm\\
\begin{tabular}{@{}r@{}}235.13\\\(*\)235.14\end{tabular} & \(\left.\vphantom{\begin{tabular}{c}A\\A\end{tabular}}\right\}\) & Huyseburg\\
\begin{tabular}{@{}r@{}}241.42\\241.43\end{tabular} & \(\left.\vphantom{\begin{tabular}{c}A\\A\end{tabular}}\right\}\) & Magdeburg
\end{tabular}
\clearpage\SourceLeaf{112}\HistoricalHead{103}{R}{BRAUNSCHWEIGISCHE LANDESVERMESSUNG.}
\noindent\hspace*{2.5em}\begin{tabular}{@{}r@{\qquad}l@{}}
249.39 & Halberstadt\\
270.54 & Quedlinburg\\
\llap{\(\ast\)}278.53 & Hüttenrode\\
282.39 & Petersberg b[ei] Halle.
\end{tabular}

Ich bemerke noch, dass ich die beiden mit \(\ast\) bezeichneten Richtungen sehr genau mit den Hauptrichtungen verbunden, oder wie ich es nenne, sie in mein Messungssystem aufgenommen habe; ich würde Ihnen daher anheim geben, dasselbe zu thun, um unsre Messungen desto besser vergleichbar zu machen. Meine Hauptrichtungen waren Inselsberg, Hohehagen, Hils u[nd] Lichtenberg, welche alle vier durch Heliotroplicht sichtbar gemacht werden mussten. Falls Sie also nicht auch etwa den D[reiecks]p[un]kt Lichtenberg durch Heliotroplicht einschneiden, würde, ohne Zuziehung von Huyseburg oder Hüttenrode, ein Verknüpfungspunkt unsrer Messungen fehlen, da ich Braunschweig nur mit einer geringen Anzahl von Repetitionen eingeschnitten habe. Allen Irrthum zu vermeiden, bemerke ich noch, dass bei Huyseburg der Mittelste der Thürme, oder der rechte Theil des Doppelthurms gemeint ist.

\begin{center}
\begin{tikzpicture}[x=0.015cm,y=0.015cm,line width=0.7pt,line cap=round,line join=round]
% base of the building, top edge slightly wavy
\draw (22,60) -- (22,0) .. controls (100,3) and (180,-2) .. (250,2) -- (250,60);
\draw (22,60) .. controls (90,58) and (160,63) .. (250,60);
% short strokes left and right of the roof line
\draw (0,52) -- (22,60);
\draw (255,62) -- (270,45);
% the two pointed towers with the low block between them
\draw (32,60) -- (32,90) -- (40,125) -- (48,90) -- (48,60);
\draw (32,90) -- (48,90);
\draw (48,75) -- (67,75);
\draw (67,60) -- (67,90) -- (77,130) -- (87,90) -- (87,60);
\draw (67,90) -- (87,90);
% the cross above
\draw (77,180) -- (77,205);
\draw (72,199) -- (82,201);
% the domed tower
\draw (202,60) -- (202,95);
\draw (230,60) -- (230,95);
\draw (197,98) -- (237,98);
\draw (197,98) .. controls (198,118) and (236,118) .. (237,98);
\draw (217,116) -- (217,130);
\fill (217,130) circle (2);
% legend
\node[anchor=west,font=\footnotesize] at (320,95) {(aus dem Gedächtnis gezeichnet.)};
\end{tikzpicture}
\end{center}

Auch ich habe in den Jahren 1822---1825 einen sehr grossen Spiegel mit mir geführt, dem ich durch ein höchst einfaches Verfahren mit grösster Schärfe die erforderliche Richtung gab, und der mir besonders bei sehr grossen Entfernungen oder in den mit Moordampf angefüllten Gegenden oft gute Dienste geleistet hat. Sie werden nur sorgfältig darauf achten müssen, dass nicht nur vorher der Hülfsspiegel nach Verhältniss der beiden mathematischen Bedingungen, denen seine Stellung Genüge leisten muss, genau berichtigt sei, sondern auch, dass diese Berichtigung beim Transport nicht wieder derangirt werde. Vielleicht wäre es in dieser Beziehung vortheilhafter, wenn der grosse Spiegel von seinem Stell-Apparat ganz getrennt wäre, oder wenigstens beim Einpacken davon getrennt würde.

\medskip
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\medskip

Ich muss noch einmal auf die Brockenmessungen zurückkommen. Hier sind noch die Azimuthe (so verstanden wie oben) von einigen Plätzen des
\clearpage\SourceLeaf{113}\HistoricalHead{104}{L}{VARIA.}
\noindent Lieutenants \textsc{Hartmann} von vorigem Jahre, an welchen Pfähle errichtet sind, die Sie (in sofern solche noch stehen, was doch wenigstens von einigen zu präsumiren ist) mit dem kräftigen Fernrohr des \textsc{Ertel}schen Theodolithen unter günstigen Umständen wohl werden einschneiden können. Auf dem Festberge steht ohnehin Ihr eignes Signal.

\smallskip
\noindent\hspace*{\parindent}\begin{tabular}{@{}l@{\,}l@{}}
\(150^0\,36'\) & \(\left\{\begin{tabular}{@{}l@{}}Hamberg bei Kniestedt (Platz nahe an der Braunschweigschen\\Grenze, der eine sehr reiche Aussicht beherrscht)\end{tabular}\right.\)
\end{tabular}

\smallskip
\noindent\hspace*{\parindent}\begin{tabular}{@{}l@{\quad}l@{}}
\begin{tabular}{@{}l@{}}181.\ \(9\tfrac{1}{2}\)\\181.43\end{tabular} & \(\left.\begin{tabular}{@{}l@{}}Festberg\\Vorberg\end{tabular}\right\}\) im Braunschweigschen\\[2pt]
167.26 & Harlysberg\\[2pt]
168.\ \ 9 & Platz am Hohen Wege bei Schladen\\[2pt]
148.\ \ 0 & Bärenkopf bei Liebenburg (äusserst reiche Aussicht).
\end{tabular}

Sehr hinderlich ist den Messungen auf dem Brocken die Seltenheit windstiller Tage. Ich habe fast immer einen oder ein Paar Schirme auf der Windseite aufgespannt halten lassen müssen.

Mit ausgezeichneter Hochachtung habe ich die Ehre zu beharren\par
\noindent\hspace*{.52\textwidth}Ewr. Wohlgeboren\par
\noindent\hspace*{\parindent}Göttingen, den 9ten Junius 1830.\hfill gehorsamster Diener\hspace*{1em}\par
\noindent\hfill C. F. \textsc{Gauss}.\hspace*{3em}\par

\bigskip\bigskip
\begin{center}[5.]\end{center}
\noindent\hspace*{.3\textwidth}Wohlgeborner Herr\par
\noindent\hspace*{.3\textwidth}Hochzuehrender Herr Professor.\par

\smallskip
Eine fast unabsehbare Menge von Arbeiten hat mich in meiner ganzen Correspondenz ausserordentlich zurückgesetzt und ich bin noch auf eine grosse Anzahl von Briefen mit der Antwort im Rückstande. Entschuldigen Sie es daher, dass ich auf Ihren gütigen Brief so spät antworte.

Für die Mittheilung der von Ihnen gemessenen Winkel auf Lichtenberg und dem Festberge danke ich bestens. Ich finde, dass sie sehr gut zu den diesseitigen passen, mit Ausnahme des Schnitts von Barwede auf dem Festberge, welcher über einen Grad unrichtig ist. Allein dies liegt natürlich nur an einer Verwechslung des Objects, und es ist sogar nach den Untersuchungen, die mein Sohn in Barwede, obwohl nur bei einem kurzen Aufenthalt und unter
\clearpage\SourceLeaf{114}\HistoricalHead{105}{R}{BRAUNSCHWEIGISCHE LANDESVERMESSUNG.}\HistoricalFoot{XII.}{14}
\noindent sehr ungünstigen Witterungsumständen angestellt hat, sehr wahrscheinlich geworden, dass Barwede und Festberg gar nicht gegenseitig sichtbar sind, sondern dass ein Holz bei Möhrse (unweit Fallersleben) dazwischen liegt. Im nächsten Jahre werden darüber genauere Nachforschungen angestellt werden: Vorläufig ist aber der Platz von Bawerde schon sehr gut bestimmt.

Dann muss ich noch bemerken, dass bei den Schnitten auf dem Festberge, welche mein Sohn auf Ihren Wunsch maass, zum Theil unrichtige Namen gebraucht sind. Ich kann die Verbesserung jetzt mit Zuversicht machen, da die betreffenden Punkte bereits vor einem Jahre in Folge der Messungen des H[errn] Lieutenant \textsc{Hartmann} von mir ausgemittelt sind. Es ist nemlich

\noindent\hspace*{\parindent}
\begin{tabular}{@{}r@{\ }r@{\ }r@{\ }p{0.68\textwidth}@{}}
\(14^0\) & \(28'\) & \(27\overset{\prime\prime}{,}813\) & der Winkel zwischen Brocken und \textls[120]{Lengde} (nicht Achim)\\
\(19\) & \(10\) & \(27,863\) & .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad Bornum\\
\(15\) & \(\underline{36}\) & \(9,688\) & (nicht \(13\ 26\ 9,688\) wie durch einen Schreibfehler in der Handschrift stand) W[inkel] zw[ischen] Brocken und \textls[120]{Borsheim} (nicht Hornburg).
\end{tabular}

Was die Bestimmungsstücke der Seite Lichtenberg-Brocken betrifft, so bin ich ungewiss, in welcher Form Sie solche wünschen. Ich gebe sie daher in doppelter, wie ich überhaupt die Berechnung der Gradmessungsdreiecke auf zwei ganz von einander unabhängige Arten geführt habe.

1) Der Logarithm der Entfernung Lichtenberg-Brocken, den Erdmeridian zu 40\,000\,000 Meter gerechnet und \textsc{Walbecks} Erddimensionen zum Grunde gelegt (vergl. meine Breitenbest[immung] von Göttingen und Altona), ist
\[
4,6015606.
\]
\noindent\begin{tabular}{@{}l@{\quad}r@{\ }r@{\ }r@{}}
Das Azimuth des Brockens auf Lichtenberg & \(327^0\) & \(30'\) & \(59\overset{\prime\prime}{,}257.\)\\
Das Azimuth von Lichtenberg auf dem Brocken & \(147\) & \(46\) & \(36,286.\)
\end{tabular}

\noindent Ferner ist für

\noindent\hspace*{\parindent}\begin{tabular}{@{}l@{\quad}l@{\ }r@{\ }r@{\ }r@{\quad}l@{\ }r@{\ }r@{\ }r@{}}
Brocken & Breite & \(51^0\) & \(48'\) & \(1\overset{\prime\prime}{,}999\) & Lange östl. von Göttingen & \(0^0\) & \(40'\) & \(23\overset{\prime\prime}{,}071\)\\
Lichtenberg & & \(52\) & \(7\) & \(22,171\) & & \(0\) & \(20\) & \(33,348.\)
\end{tabular}

\noindent Dagegen

2) in meinem Verfahren, die Plätze der Punkte durch Coordinaten relativ gegen Göttingen anzugeben, wovon freilich die vollständige Theorie eine eigne Abhandlung erfordert, sind die Coordinaten
\[
\begin{array}{l@{\quad}l@{\qquad}l}
\text{vom Brocken} & x=-30310\overset{\mathrm{m}}{,}087, & y=-46418\overset{\mathrm{m}}{,}626\\
\text{von Lichtenberg} & x=-66001,353, & y=-23458,424.
\end{array}
\]
\clearpage\SourceLeaf{115}\HistoricalHead{106}{L}{VARIA.}
Der Logarithm der geradlinigten Entfernungen zwischen beiden Punkten in \textls[120]{dieser Projection} ist aber 4,6015611;

ferner die Richtungswinkel \textls[120]{dieser geraden Linie} in der Projection gegen den Göttinger Meridian resp.\quad\begin{tabular}[t]{@{}l@{}}\(327^0\,14'\,48\overset{\prime\prime}{,}546\)\\\(147\;\;14\;\;48{,}546.\)\end{tabular}

Endlich sind die beobachteten Richtungen, die sich also nicht auf diese gerade Linie selbst, sondern auf die ersten Elemente der Projection der geodätischen Linie (oder auf die Tangenten an denselben in der Zeichnung beziehen) resp.\qquad\qquad\qquad\begin{tabular}[t]{@{}l@{}}\(327^0\,14'\,45\overset{\prime\prime}{,}733\)\\\(147\;\;14\;\;52{,}050,\)\end{tabular}

\noindent da meine Projectionsart eine solche ist, wobei die Ähnlichkeit in den unendlich kleinen Theilen mit absoluter Schärfe bleibt. Die Formeln, nach denen die Reductionen von letzern auf erstere berechnet werden
\begin{center}diesmal\ \begin{tabular}[t]{@{}r@{}}\(+\,2\overset{\prime\prime}{,}812\)\\\(-\,3{,}504,\)\end{tabular}\end{center}
\noindent stehen Ihnen auf Verlangen gern zu Dienste, so wie alles was Sie nur von den Resultaten meiner Messungen zu haben wünschen.

\begin{tabular}{@{}l@{\qquad}r@{\qquad}r@{}}
Die Coordinaten von Festberg sind & \(-\;\;\;69406{,}765\) & \(-\,47208{,}411\)\\
Braunschweig (Andr[eas]-Th[urm]) & \(-\;\;\;82417{,}632\) & \(-\,39390{,}457\)\\
Wolenberg Signal & \(-\,102753{,}813\) & \(-\,31556{,}860\)\\
Barwede Signal & \(-\,111021{,}4\phantom{00}\) & \(-\,56285{,}3.\phantom{00}\)
\end{tabular}

\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .

Für heute muss ich schliessen. Mein Sohn ist in diesem Augenblick noch hier, da er mir seit 6 Wochen bei Verarbeitung der Lüneburgischen und Westphälischen Messungen (die eine ungeheure Masse bilden) geholfen hat, wird aber nächstens nach Hannover zurück reisen, vielleicht auch zu den mobil gemachten Truppen mit abgehen müssen. Er lässt sich Ihnen bestens empfehlen.

Mit wahrer Hochachtung beharre ich

\noindent\hspace*{.5\textwidth}Ewr. Wohlgeboren

\noindent\hspace*{\parindent}Göttingen, den 6. December 1830.\hfill gehorsamster Diener\hspace*{2em}

\noindent\hfill C. F. \textsc{Gauss}.\hspace*{4em}

P.\,S. Ich brauche kaum zu bemerken, dass ich die Mittheilung Ihrer Schnitte (von Huyseburg, Regenstein, Olleberg p.) mit grösstem Dank erkenne u[nd] mit allem was Sie wünschen mögen erwiedern werde.
\clearpage\SourceLeaf{116}\HistoricalHead{107}{R}{BRAUNSCHWEIGISCHE LANDESVERMESSUNG.}\HistoricalFoot{}{14*}
\begin{center}[6.]\end{center}

\noindent\hspace*{8em}Wohlgeborner Herr\\
\hspace*{8em}Hochgeehrtester Herr Professor.

Mit Vergnügen erfülle ich Ihr Verlangen, indem ich Ihnen das mir zugesandte Blatt mit Ausfüllung der Coordinaten, die aus meinen oder meiner Gehülfen Messungen abgeleitet sind, zurückgehen lasse. Die Unterschiede sind meistens klein, und ich habe nichts dagegen, in den meisten Fällen selbst den grössern Theil ihres Betrags auf meine Rechnung zu nehmen. Bei zwei Plätzen Wolfelbüttel Schlossthurm und Dungelbeck sind die Differenzen hingegen grösser; ich habe noch nicht Zeit gehabt, nachzusehen, auf welche Messungen meine Bestimmungen gegründet sind, und ob die Schnitte vielleicht der Art sind, dass eine solche Ungewissheit übrig bliebe. Abbenrode gehörte in eine solche Kategorie, da nur zwei einen \textls[120]{sehr} spitzen Winkel mit einander machende Schnitte vorhanden waren; gleichwohl ist auch hier der Unterschied klein. Noch über zwei Punkte habe ich etwas zu merken: nemlich Duttenstedt stand ursprünglich in meinem Verzeichniss mit \(-90575{,}2\) \(-24625{,}7\), ex post ist aber corrigirt \(-90854{,}3\) \(-24139{,}6\); ferner Königslutter habe ich \(-80083{,}2\) \(-59506{,}0\). Auch bei diesen beiden Punkten kann ich in diesem Augenblick die Ursache dieser Discrepanz nicht untersuchen, und habe die Coordinaten auf dem Blatt nicht mit angesetzt. In Königslutter sind, meine ich, mehrere Thürme.

Mit Verlangen sehe ich der gütigst versprochenen Mittheilung Ihrer vollständigen Coordinaten[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{In \textsc{Gauss}' Nachlass befindet sich eine Abschrift des umfangreichen Ergebnisses »\textit{Des weiland Professor Dr. Spehrs geodätische Messungen im Herzogthume Braunschweig}«.]}\endgroup] entgegen, wodurch ohne Zweifel auch viele von unsern Schnitten, über welche sich nichts mit Wahrscheinlichkeit conjecturiren liess ihre Benennung erhalten werden. Sehr oft findet sich dann auf solche Weise, dass wirklich manche Punkte zweimahl geschnitten sind, was man aber vorher keinen bestimmten Grund hatte anzunehmen.

Mit besonderer Hochachtung verharre ich stets

\noindent\hspace*{18em}Ewr. Wohlgeboren

Göttingen, den 17. Februar 1832.\hfill gehorsamster Diener\hspace*{1em}

\noindent\hfill C. F. \textsc{Gauss}.\hspace*{2em}
\clearpage\endgroup

%% ---- begin parts/varia_21_ocean_117.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{117}\NoSourceHead
\pdfbookmark[0]{21. Flächeninhalt des grossen Oceans und einiger Länder.}{orig-div-varia_21_ocean_117-0}\hypertarget{orig-div-varia_21_ocean_117-0}{}\zlabel{orig-div-varia_21_ocean_117-0}\begin{center}{\large\textbf{21. Flächeninhalt des grossen Oceans und einiger Länder.}}\end{center}

\begin{center}[1.]\end{center}

\begin{center}{\small [Aus einer Besprechung des Werkes von E. A. W. v. \textsc{Zimmermann}, \textit{Australien und der Grosse Ocean}, Hamburg 1810, in \textsc{Bertuchs} Allgemeinen geographischen Ephemeriden, Bd. 35, S. 48\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Bei der Angabe des Oberflächeninhalts des grossen Ozeans im Text des v. \textsc{Zimmermann}schen Buches S. 11 ist in einer Fussnote bemerkt, dass die Berechnung von \textsc{Gauss} ausgeführt worden ist. Auch das Manuskript zu seinem Werk, \textit{Frankreich und die Freistaaten von Nordamerika, Vergleichung beider Länder, ein Versuch}, Berlin 1795, liess v. \textsc{Zimmermann} von \textsc{Gauss} durchsehen; denn in einem im Braunschweigischen Landes-Hauptarchiv befindlichen Originalbrief von \textsc{Gauss} an v. \textsc{Zimmermann} vom 19. Oktober 1795 macht \textsc{Gauss} auf eine Reihe von Irrtümern in den angegebenen statistischen Zahlen aufmerksam.]}\endgroup].}\end{center}

\{Der Verf[asser] sucht nun den grossen Ocean . . . . . zu begränzen, . . . . Dieses grosse Wasserbecken erstreckt sich demnach von . . . . bis . . . . . ., und beträgt nach den besten Karten, zu Folge der Berechnung des Prof. \textsc{Gauss}, 2834000 geogr[aphische] \(\square\)Meilen, folglich über \SourceUncertain{\(\frac{1}{4}\)}{\(\frac{1}{3}\)} der ganzen Erdoberfläche, wenn man diese \textsc{Klügels} Berechnung zu Folge \(=\) 8400165 annimmt.\}

\bigskip
\begin{center}[2.]\end{center}

\begin{center}{\small [E. A. W. v. \textsc{Zimmermann}, \textit{Australien und der Grosse Ocean}, Hamburg 1810.\\(Aus der Vorrede.)]}\end{center}

\{Um kein Werk zu liefern, welches einem solchen Unternehmen gänzlich unwürdig wäre, suchte ich einige vorzügliche Männer auf, mir hierbei die Hand zu bieten. Der Herr Professor \textsc{Gaus}[s], dessen Name jede weitere Anpreisung unnütz macht, übernahm aus vieljähriger Freundschaft die Berechnung der Grösse mehrerer der wichtigsten Länder Australiens nach einigen der neuesten Karten. Er schuf sich hierzu eigene Methoden, worüber er gelegentlich etwas Bestimmtes bekannt machen wird.\}

\begin{center}\rule{4cm}{0.4pt}\end{center}
\clearpage\endgroup

%% ---- begin parts/varia_22_hilfsmittel_118_119a.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{118}\NoSourceHead
\pdfbookmark[0]{22. Über ein neues Hilfsmittel für die magnetischen Beobachtungen.}{orig-div-varia_22_hilfsmittel_118_119a-0}\hypertarget{orig-div-varia_22_hilfsmittel_118_119a-0}{}\zlabel{orig-div-varia_22_hilfsmittel_118_119a-0}\begin{center}{\large\textbf{22. Über ein neues Hilfsmittel für die magnetischen Beobachtungen.}}\end{center}
\begin{center}\rule{.55\textwidth}{.4pt}\end{center}
\begin{center}{\small Vorgelesen in der Sitzung der k. Societät am 19. Sept. 1837 [\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vergl. Werke V, S. 352---356.]}\endgroup].}\end{center}
\bigskip

Zu der Feier der Georgia Augusta tritt unsere Societät, wie beim goldenen Feste der Mutter die Tochter erscheint, nicht, um in zierlicher Rede ihre Gefühle auszusprechen, sondern um die Freude des Hauses zu theilen, und eine bescheidene Gabe zu überreichen. Wohl bringt nach heimischer Sitte die Tochter eine einfache in nächtlichen Stunden gefertigte Arbeit ihrer Hände, oder eine im eignen Garten selbst gezeitigte Frucht. Aber die Gefühle der Tochter am Ehrentage der geliebten Mutter, der sie Dasein, Pflege und Gedeihen verdankt, die Gefühle dankbarer freudiger Rührung, sind zu sehr Eins mit ihrem Wesen, um der Worte zu bedürfen. Der Ehrentag der Mutter ist ja auch der Ehrentag der Tochter.

Indem mir die Ehre zu Theil wird, in diesem festlichen Moment und vor einer so glänzenden Versammlung die erste Sitzung unsrer Societät in den neuen Räumen in diesem Sinn mit einem Vortrage zu eröffnen, bin ich mir wohl bewusst, wie sehr ich dabei auf eine wohlwollende Nachsicht in mehr als Einer Beziehung rechnen muss. Ein Vortrag aus dem Gebiete der strengen Wissenschaften, an sich schon wenig verträglich, und jedenfalls unter meinen Händen unbekleidet mit dem Schmuck der Rede, kann im günstigsten Fall eine besondere Theilnahme nur bei denen erregen, die mit ähnlichen Bestrebungen selbst näher befreundet sind. Um so dankbarer wird es anzuerkennen sein, wenn auch solche, die von diesen Wissenschaften entfernter stehen, ihre ehrende Aufmerksamkeit einem Vortrage nicht versagen, von dem ich mehrere ihnen vielleicht trocken erscheinende Entwicklungen nicht wohl trennen kann, ohne oberflächlich, oder selbst unverständlich zu werden.
\clearpage\SourceLeaf{119}\HistoricalHead{110}{L}{VARIA.}
Der Gegenstand meines Vortrags ist ein neues Hilfsmittel für die magnetischen Beobachtungen.

[Von hier an ist der Wortlaut identisch mit dem der in Werke V, S. 357 ff. abgedruckten Abhandlung: \textit{Über ein neues, zunächst zur unmittelbaren Beobachtung der Veränderungen in der Intensität des horizontalen Theils des Erdmagnetismus bestimmtes Instrument.}]

\bigskip\bigskip
\begin{center}BEMERKUNG.\end{center}
{\small Die öffentliche Sitzung der Gesellschaft der Wissenschaften am 19. September 1837 fand zur Feier des hundertjährigen Bestehens der Universität Göttingen statt. E. \textsc{Schering} berichtet (Abhandlungen der Ges. d. Wiss. Bd. 34, 1887, Mathem. Classe, S. 1 ff., abgedruckt in \textsc{Scherings} Werken II, S. 234), \textsc{Gauss} habe den Vortrag in der öffentlichen Sitzung auf den ausgesprochenen Wunsch von \textsc{Alexander v. Humboldt} übernommen, der auch bei jener Sitzung anwesend war. Die vorstehend abgedruckten einleitenden Sätze des von \textsc{Gauss} gehaltenen Vortrags sind der im \textsc{Gauss}archiv (Abteilung D, Manuskripte gedruckter Abhandlungen) befindlichen Originalhandschrift entnommen.\par
\hfill\textsc{Schlesinger}.\hspace*{2em}\par}

\bigskip\bigskip
\begin{center}\rule[.5ex]{1em}{.4pt}\hspace{8em}\rule[.5ex]{.4em}{.4pt}\end{center}
\bigskip\bigskip
\clearpage\endgroup

%% ---- begin parts/varia_23_extrait_119b_123a.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{orig-native-119b}{}\HistoricalHead{110}{L}{VARIA.}
\pdfbookmark[0]{23. Extrait d'un mémoire, contenant une nouvelle theorie des attractions d'un corps homogene de figure spheroïdique elliptique: lequel paraitra dans le 2. Volume des Nouveaux Memoires de la Societé royale de Göttingen.}{orig-div-varia_23_extrait_119b_123a-0}\hypertarget{orig-div-varia_23_extrait_119b_123a-0}{}\zlabel{orig-div-varia_23_extrait_119b_123a-0}\noindent\textbf{23. Extrait d'un mémoire, contenant une nouvelle theorie des attractions d'un corps homogene de figure spheroïdique elliptique: lequel paraitra dans le 2. Volume des Nouveaux Memoires de la Societé royale de Göttingen.}

Je commence par établir trois théoremes generaux. Soit \(\partial s\) un element de la surface d'un corps de figure quelconque; \(PQ\), \(PM\), \(PX\), \(PY\), \(PZ\) des droites tirées de cet element, la premiere perpendiculairement à la surface et dans le sens de dehors, la seconde au point attiré \(M\). la troisieme, quatrieme et cinquieme parallelement aux axes des coordonnées. Soit \(r\) la distance du point \(M\) à l'element \(\partial s\), de plus \(MQ\) l'angle entre les droites \(PM\) et \(PQ\), \(QX\) l'angle entre les droites \(PQ\) et \(PX\) et ainsi de suite, \(\pi\) le rapport de la peripherie au diametre, \(X\) l'attraction que le corps entier exerce sur le point \(M\) parallelement à l'axe des coordonnées \(x\). On aura

\medskip
\noindent\hspace*{\parindent}I.\hfill\(\displaystyle\int\frac{\partial s.\cos MQ}{rr}=-4\pi\quad\text{ou}=0\)\hfill\hbox{}
\clearpage\SourceLeaf{120}\HistoricalHead{111}{R}{ATTRACTION D'UN CORPS SPHÉROÏDIQUE.}
\noindent selon que le point \(M\) est interieur ou exterieur au corps.

\medskip
\noindent\hspace*{1.5em}II.\hfill\(\displaystyle\int\frac{\partial s\,.\cos QX}{r}=X.\)\hfill\null

\smallskip
\noindent\hspace*{1.5em}III.\hfill\(\displaystyle\int\frac{\partial s\,.\cos MQ\,.\cos MX}{r}=-X.\)\hfill\null

\medskip
\noindent Les integrales doivent s'étendre par la surface entiere du corps. Je supprime la demonstration de ces théorèmes, qui est aisée à trouver.

Pour un spheroide elliptique, dont les trois axes principales sont \(A\), \(B\)\SourceUncertain{.}{,} \(C\), les coordonnées \(x\), \(y\), \(z\) d'un point quelconque de la surface sont liées par l'equation
\[
\frac{xx}{AA}+\frac{yy}{BB}+\frac{zz}{CC}=1.
\]
\noindent En designant le radical \(\surd\Bigl(\frac{xx}{A^4}+\frac{yy}{B^4}+\frac{zz}{C^4}\Bigr)\) par \(\rho\), on trouve aisément
\[
\cos QX=\frac{x}{AA\rho},\quad\cos QY=\frac{y}{BB\rho},\quad\cos QZ=\frac{z}{CC\rho}.
\]
\noindent De plus, \(a\), \(b\), \(c\) étant les coordonnées du point \(M\), on a
\[
r=\sqrt{(a-x)^2+(b-y)^2+(c-z)^2},
\]
\noindent et
\[
\cos MX=\frac{a-x}{r},\quad\cos MY=\frac{b-y}{r},\quad\cos MZ=\frac{c-z}{r}.
\]
\noindent Enfin
\[
\cos MQ=\frac{1}{\rho r}\left(\frac{(a-x)x}{AA}+\frac{(b-y)y}{BB}+\frac{(c-z)z}{CC}\right).
\]

Pour exprimer \(\partial s\), nous introduisons deux indeterminées \(p\), \(q\) telles qu'on ait
\[
\begin{aligned}
x&=A\cos p\\
y&=B\sin p\cos q\\
z&=C\sin p\sin q
\end{aligned}
\]
\noindent où, pour embrasser la surface entiere, \(p\) doit s'étendre de 0 a \(180^0\) et \(q\) de 0 a \(360^0\). On trouvera, par des procedés connûs, qu'on doit faire
\[
\partial s=\partial p\,.\,\partial q\,.\,ABC\,.\,\rho\,.\sin p.
\]
\noindent Ainsi, nos trois théorèmes nous fournissent

\medskip
\noindent\hspace*{1.5em}(1.)\hfill\(\displaystyle\int\!\!\int\frac{\partial p\,.\,\partial q\,.\sin p}{r^3}\left(\frac{(a-x)x}{AA}+\frac{(b-y)y}{BB}+\frac{(c-z)z}{CC}\right)=-\frac{4\pi}{ABC}\quad\text{ou}=0,\)\hfill\null
\clearpage\SourceLeaf{121}\HistoricalHead{112}{L}{VARIA.}
\noindent selon que \(M\) est en dedans de l'ellipsoide ou en dehors.
\[
\text{(2.)}\qquad\int\!\!\int\frac{\partial p\,.\,\partial q}{r}\cdot BC\,.\cos p\sin p=X
\]
\[
\text{(3.)}\qquad-\int\!\!\int\frac{\partial p\,.\,\partial q\,.\,ABC\,.\sin p}{r^{\SourceUncertain{3}{8}}}(a-x)\left(\frac{(a-x)x}{AA}+\frac{(b-y)y}{BB}+\frac{(c-z)z}{CC}\right)=X.
\]

Les integrales (2) et (3) ne pouvant être obtenues par les méthodes \SourceUncertain{connûes}{connúes, connues}, j'y parviens de la maniere suivante. En faisant \(X=ABC\xi\), nous avons
\[
\text{(4.)}\qquad\xi=\quad\int\!\!\int\frac{\partial p\,.\,\partial q\,.\cos p\,.\sin p}{Ar}
\]
\[
\text{(5.)}\qquad\xi=-\int\!\!\int\frac{\partial p\,.\,\partial q\,.\sin p}{r^3}(a-x)\left(\frac{(a-x)x}{AA}+\frac{(b-y)y}{BB}+\frac{(c-z)z}{CC}\right).
\]

Maintenant je considere \(A\), \(B\), \(C\) comme des valeurs particulieres de trois variables \(\alpha\), \(\beta\), \(\gamma\), liées entre elles par la condition, que \(\alpha\alpha-\beta\beta\), \(\alpha\alpha-\gamma\gamma\) soient des quantités constantes. On conclut facilement de l'équation (4), que \(\alpha\) croissant à l'infini, \(\xi\) diminuera continuellement: on a donc, pour \(\alpha\) infini, \(\xi=0\). Je differentie l'équation (4) par rapport aux variables \(\alpha\), \(\beta\), \(\gamma\), d'où il s'ensuit, en emploïant la characteristique \(\delta\),
\begin{align*}
\alpha\delta\xi+\xi\delta\alpha&=-\int\!\!\int\frac{\partial p\,.\,\partial q\,.\cos p\,.\sin p\,.\,\delta r}{rr}\\
&=\delta\alpha\int\!\!\int\frac{\partial p\,.\,\partial q\,.\,x\sin p}{r^3}\left(\frac{(a-x)x}{\alpha\alpha}+\frac{(b-y)y}{\beta\beta}+\frac{(c-z)z}{\gamma\gamma}\right)
\end{align*}
\noindent ou, mettant pour \(\xi\) sa valeur, tirée de l'équation (5),
\[
\alpha\delta\xi=\delta\alpha\,.\int\!\!\int\frac{\partial p\,.\,\partial q\,.\,a\,.\sin p}{r^3}\left(\frac{(a-x)x}{\alpha\alpha}+\frac{(b-y)y}{\beta\beta}+\frac{(c-z)z}{\gamma\gamma}\right).
\]
\noindent Cette équation, comparée à l'équation (1), nous donne
\[
\text{(6.)}\qquad\qquad\qquad\qquad\delta\xi=-\frac{4a\pi\delta\alpha}{\alpha\alpha\beta\gamma},
\]
\noindent tandisque \(M\) est en dedans du corps, et
\[
\text{(7.)}\qquad\qquad\qquad\qquad\delta\xi=0,
\]
\noindent tandisque \(M\) est en dehors du corps. L'équation (7) nous enseigne, que \(\xi\) reste constante, ou l'attraction proportionelle à la masse, pour tous les spheroïdes, dont les ellipses principales ont les mêmes foïers, pourvùque le point
\clearpage\SourceLeaf{122}\HistoricalHead{113}{R}{ATTRACTION D'UN CORPS SPHÉROÏDIQUE.}\HistoricalFoot{XII.}{15}
\noindent \(M\) ne devienne pas interieur. Le probleme de l'attraction d'un spheroïde sur un point externe quelconque se reduit donc à l'évaluation de l'attraction d'un autre spheroïde, decrit des mêmes foïers et passant par le point attiré. Pour la determiner, passons à l'autre cas, où le point attiré est interieur. Comme on a \(\beta\beta=\alpha\alpha+BB-AA.\) \(\gamma\gamma=\alpha\alpha+CC-AA,\) nous substituerons ces valeurs dans l'équation (6), en faisant en même tems \(\tfrac{A}{\alpha}=t\). De la nous tirons
\[
\delta\xi=\frac{4a\pi tt\delta t}{A^3\surd\Bigl\{\Bigl(1-\Bigl(1-\tfrac{BB}{AA}\Bigr)tt\Bigr)\Bigl(1-\Bigl(1-\tfrac{CC}{AA}\Bigr)tt\Bigr)\Bigr\}},
\]
\noindent ou en remettant la characteristique \(\partial\)
\[
\xi=\tfrac{4a\pi}{A^3}\int\frac{tt\partial t}{\surd\Bigl\{\Bigl(1-\Bigl(1-\tfrac{BB}{AA}\Bigr)tt\Bigr)\Bigl(1-\Bigl(1-\tfrac{CC}{BB}\Bigr)tt\Bigr)\Bigr\}},
\]
\noindent l'intégral étant determiné de maniere, qu'il s'evanouisse pour \(t=0\) et étendu jusqu'à \(t=1\), pour le spheroïde determiné. On a donc
\[
\text{(8.)}\qquad\qquad \mathrm{X}=\tfrac{4a\pi BC}{AA}\int\frac{tt\partial t}{\surd\Bigl\{\Bigl(1-\Bigl(1-\tfrac{BB}{AA}\Bigr)tt\Bigr)\Bigl(1-\Bigl(1-\tfrac{CC}{AA}\Bigr)tt\Bigr)\Bigr\}}.
\]

Cette équation donne donc l'attraction pour tous les points, qui ne sont pas exterieurs, et puisqu'elle doit être juste jusqu'à la surface même, est que l'attraction sur un point exterieur est deja reduite à l'attraction sur un point de la surface, \textbf{le problême est complettement resolu}\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Il est superflu de remarquer, que l'attraction parallele aux deux autres axes se trouve immediatement, en échangeant \(a\), \(A\) en \(b\), \(B\) ou en \(c\), \(C\).}\endgroup.

L'équation (8) montre de plus, que pour un point interieur, l'attraction de tous les spheroïdes \textbf{semblables} et semblablement posés est identique. En supposant donc un tel spheroïde partagé en couches, dont les surfaces exterieures et interieures soient semblables, il est évident que toutes les couches exterieures au point attiré produisent une attraction égale à zéro, de sorte qu'il ne reste que l'attraction du noïau, dont la surface passe par le point attiré.

\medskip
\noindent\hspace*{\parindent}Göttingen, le 5. Novembre 1812.\hfill\textsc{Ch. F. Gauss}.\hspace*{2em}
\clearpage\SourceLeaf{123}\HistoricalHead{114}{L}{VARIA.}
\begin{center}BEMERKUNG.\end{center}
Über die Entstehungsweise der vorstehend abgedruckten Notiz orientiert der Werke X, 1, S. \SourceUncertain{378}{376}, 379 wiedergegebene Brief von \textsc{Gauss} an \textsc{Laplace} vom 5. November 1812, wo es in bezug auf die der Gesellschaft der Wissenschaften vorzulegende Abhandlung über die Attraktion eines elliptischen Sphäroïds (Werke V, S. 1 ff.) heisst: »J'ai l'honneur de vous offrir ici un Extrait de ce qui est essentiel au problème cité . . .« Diesen Auszug hat \textsc{Laplace}, dem Wunsche von \textsc{Gauss} gemäss, den dafür interessierten Mitgliedern des Französischen Instituts mitgeteilt (siehe das Antwortschreiben von \textsc{Laplace} vom 20. November 1812, Werke X, 1, S. 380, 381); das Manuskript ist später in der Besitz von M. \textsc{Chasles} übergegangen, der es dann J. \textsc{Bertrand} geschenkt hat. Dieser berichtet nämlich in seinem \textit{Éloge historique de Michel Chasles}, Paris 1892, das folgende: . . . \textsc{Chasles} m'apportait en échange un précieux autographe de \textsc{Gauss}. C'était le résumé inédit, écrit pour \textsc{Laplace}, du beau mémoire sur l'attraction des ellipsoides. La démonstration est réduite au plus petit nombre de lignes qu'il soit possible; il semble que \textsc{Gauss} ait voulu, à l'avance, vaincre en simplicité le mémoire tant admiré de \textsc{Chasles} sur le même sujet [\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{M. \textsc{Chasles}, \textit{Solution synthétique du problème de l'attraction des ellipsoides etc.}, Comptes rendus \textbf{6}, 1838, S. 902---915 auch \textsc{Liouville}s Journal de Mathém. \textbf{5}, 1840, S. 465---488.]}\endgroup]. Ce petit chef-d'oeuvre calligraphié par son illustre auteur avec une sorte de coquetterie, se trouve aujourd'hui à Stockholm parmi les papiers laissés par Mme. \textsc{de Kowalewski}, qui l'avait admiré, et à qui j'en avait fait don«. Nach einer Mitteilung von G. \textsc{Mittag-Leffler} an den Unterzeichneten vom 8. Okt. 1917 hat \textsc{Sophie Kowalewski} das in Rede stehende Manuskript noch bei ihren Lebzeiten an \textsc{Mittag-Leffler} weitergegeben, der es in seiner Bibliothek zu Djursholm aufbewahrt und \SourceUncertain{die}{dle} Güte hatte, für das \textsc{Gauss}archiv eine photographische Nachbildung davon anfertigen zu lassen. Diese Nachbildung ist dem vorstehenden, buchstabengetreuen Abdruck zugrunde gelegt worden.

\hfill\textsc{Schlesinger}.

\bigskip
\begin{center}\rule{5em}{.4pt}\end{center}
\bigskip\bigskip
\clearpage\endgroup

%% ---- begin parts/varia_24_benzenberg_123b_126a.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{orig-native-123b}{}\HistoricalHead{114}{L}{VARIA.}
\pdfbookmark[0]{24. Zwei Briefe von Gauss an Joh. Friedr. Benzenberg.}{orig-div-varia_24_benzenberg_123b_126a-0}\hypertarget{orig-div-varia_24_benzenberg_123b_126a-0}{}\zlabel{orig-div-varia_24_benzenberg_123b_126a-0}\begin{center}{\Large\textbf{24. Zwei Briefe von Gauss an Joh. Friedr. Benzenberg}}\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Vgl. hierzu die Anzeige von \textsc{Benzenberg}s Schrift »\textit{Über die Daltonsche Theorie}«, Göttingische Gelehrte Anzeigen, Dezember 1830, Werke V, S. 583---591.]}\endgroup{\Large\textbf{.}}\end{center}
\begin{center}\rule{16em}{.4pt}\\[2pt]
[Handschriften in der Stadtbibliothek zu Bremen.]\\[-4pt]
\rule{16em}{.4pt}\end{center}
\begin{center}[1.]\end{center}
\begin{center}{\textsc{Gauss} an \textsc{Benzenberg}.\quad Göttingen, 25. August 1830.}\end{center}
\begin{center}{Hochgeschätzter Herr Professor.}\end{center}
{Die von Ihnen gütigst übersandte Schrift habe ich erhalten, und sage Ihnen meinen gehorsamsten Dank dafür. Ich habe die darin enthaltenen}
\clearpage\SourceLeaf{124}\HistoricalHead{115}{R}{GAUSS AN BENZENBERG.}\HistoricalFoot{}{15*}
\noindent Zusammenstellungen mit Vergnügen, obwohl bisher nur sehr flüchtig, gelesen, wenn ich gleich mich mit der \textsc{Dalton}schen Hypothese nicht befreunden kann. Nach meiner Ansicht können barometrische Messungen von Berghöhen schwerlich etwas darüber entscheiden, weil die Rechnungsconstanten, welche bei Berechnung solcher Messungen zum Grunde gelegt werden sollten, eben aus solchen Messungen selbst erst abgeleitet werden müssen (wenigstens halte ich die andern Methoden durch Abwägen von Luft u[nd] Quecksilber nicht der gleichen Genauigkeit fähig). Ich dächte, die Erfahrung, dass wir Kanonenschüsse in bedeutenden Entfernungen \textls[120]{nicht} als 4 von einander ganz getrennte Knälle hören, sei eine vollständige Widerlegung von \textsc{Daltons} Hypothese.

\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par

Ihrem Verlangen zufolge habe ich mir von der hiesigen Universitätsbibliothek den Band des Journal de physique, worin \textsc{d'Aubuissons} Messungen[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{J. F. \textsc{d'Aubuisson},. \textit{Mémoire sur la mésure des hauteurs à l'aide du baromètre}. Journal de physique, t. 70, janvier 1810, S. 434---475, t. 71, juin 1810, S. 1---42 ter.}\endgroup] stehen, für Sie auf 14 Tage ausgebeten und schicke solchen hierneben; bei der Zurücksendung wollen Sie sich bloss der Addresse
\begin{center}\textls[120]{An die Königliche Sternwarte zu Göttingen}\end{center}
\noindent bedienen.

Ihren Unfall beklage ich mit herzlicher Theilnahme. Auch mich würden Sie seit den 9 Jahren, wo ich Sie mit Hrn. Prof. \textsc{Brandes} hier sah, wol bedeutend verändert finden. Glücklich, bei wem nur die Gesetze der materiellen Welt das Altern beschleunigen.

Leben Sie wohl\hfill\textsc{Gauss}.\hspace*{2em}

Göttingen, den 25. August 1830.

Ich ersuche Sie das Paket unfrankirt zurückzusenden, wo es sicherer geht.
\clearpage\SourceLeaf{125}\HistoricalHead{116}{L}{VARIA.}

\bigskip\Needspace{13\baselineskip}
\begin{center}[2.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Benzenberg}.\quad Göttingen, 27. Oktober 1830.\end{center}
\begin{center}Hochzuehrender Herr Doctor.\end{center}
Ich war eben im Begriffe, Sie an die Zurücksendung des Journal de physique zu erinnern, um welches ich, da ich es nur auf einige Wochen geborgt hatte, bereits gemahnt war, als ich das Paket erhielt.\quad .\ .\ .\ .\ .\ .\ .\ .

Den zweiten Band des J[ournal] d[e] ph[ysique] hatte ich nicht mitgeschickt, um das Paket nicht unnützerweise zu vergrössern, da ich vermuthete, dass nur der erste, die Thatsachen enthaltende Theil besonderes Interesse für Sie haben könne. Da Sie jedoch so grossen Werth darauf zu legen scheinen, so habe ich es Ihnen nicht abschlagen wollen, Ihnen jetzt auch diesen Theil zuzufertigen, muss Sie aber dringend ersuchen, ihn baldmöglichst wieder zurückzusenden.

Übrigens darf ich Ihnen nicht verschweigen, dass ich bei genauerer Prüfung Ihrer Schrift Ihre Berechnung der Barometerhöhen in \textsc{Daltons} Hypothese unrichtig befunden habe, und dass diese Hypothese, von welcher Sie den H[errn] Dr. \textsc{Olbers} mit Unrecht für einen Anhänger halten, weit entfernt, die barometrische Höhe des Monte Gregorio der von \textsc{d'Aubuisson} gemessenen trigonometrischen näher zu bringen, sie sogar noch etwas weiter davon entfernt. Bei mässigen Höhen ist der Unterschied in \textsc{Daltons} Hypothese von der gewöhnlichen Rechnung ganz unmerklich und würde bei einer Höhe von 400 Fuss nicht \(-\,0{,}9\) Fuss, sondern \(+\,0{,}01\) Fuss betragen. Sie brauchen sichs also in dieser Rücksicht nicht gereuen zu lassen, Ihr Project mit dem Michaelisthurm aufgegeben zu haben.

Ich bin so sehr mit Arbeiten überhäuft, dass ich mich auf diese Anzeige jetzt einschränken muss, zumahl da ich nicht weiss, ob Ihnen die umständlichere Auseinandersetzung angenehm sein würde. Sollten Sie jedoch solche wünschen, und mir Ihren Wunsch bei Zurücksendung des Journal de physique zu erkennen geben, so bin ich dazu erbötig, sobald ich Zeit gewinnen kann, und zweifle nicht, Ihnen den Irrthum vollkommen evident zu machen.

\medskip
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\clearpage\SourceLeaf{126}\HistoricalHead{117}{R}{GAUSS AN BENZENBERG.\quad STEINHEIL AN GAUSS.}
\begin{center}BEMERKUNG.\end{center}
{\small Bei Gelegenheit der im Jahre 1924 durch Vermittlung des Oberbibliothekars H. \textsc{Schneider} (damals an der Landesbibliothek zu Wolfenbüttel) geführten Verhandlungen mit dem Bremer Staatsarchiv wegen der oben S. 73 ff. abgedruckten Handschriften wurden wir durch das Staatsarchiv darauf hingewiesen, dass sich auch im Besitz der Bremer Stadtbibliothek einige \textsc{Gauss}handschriften befinden. Es sind dies ausser den beiden vorstehend abgedruckten beiden Briefen an \textsc{Benzenberg} noch ein Brief an Dr. \textsc{Christian Focke} \SourceUncertain{(}{}den Schwiegersohn von \textsc{Olbers}) vom 2. Juni 1831 und die Originalhandschrift der Abhandlung \textit{Summarische Übersicht der zur Bestimmung der Bahnen der beiden neuen Hauptplaneten angewandten Methoden} (Werke VI, S. 148 ff.); auf die letztgenannte Handschrift wird weiter unten noch zurückzukommen sein. Die Stadtbibliothek hat die Erlaubnis erteilt, dass von diesen Handschriften photographische Nachbildungen für das \textsc{Gauss}archiv angefertigt werden; diese sind dem Abdruck der beiden Briefe zugrunde gelegt worden.\par}
\begin{flushright}{\small\textsc{Schlesinger}.}\end{flushright}

\bigskip\bigskip
\clearpage\endgroup

%% ---- begin parts/varia_25_steinheil_126b_147a.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{orig-native-126b}{}\HistoricalHead{117}{R}{GAUSS AN BENZENBERG.\quad STEINHEIL AN GAUSS.}
\pdfbookmark[0]{25. Briefwechsel zwischen Gauss und Karl August v. Steinheil.}{orig-div-varia_25_steinheil_126b_147a-0}\hypertarget{orig-div-varia_25_steinheil_126b_147a-0}{}\zlabel{orig-div-varia_25_steinheil_126b_147a-0}\begin{center}\textbf{25. Briefwechsel zwischen Gauss und Karl August v. Steinheil.}\end{center}
\begin{center}[1.]\end{center}
\begin{center}\textsc{Steinheil} an \textsc{Gauss}.\end{center}
\begin{flushright}\(\{\)München, den 3ten December 1835.\end{flushright}
\noindent\hspace*{12em}Ew. Hochwohlgeboren\par
\noindent beehre ich mich beifolgend die Variationsbeobachtungen des letzten Haupttermines, wie wir sie hier anzustellen im Stande waren, in Original zu übersenden.

Das Observationslocale war im Saale des phys[ikalischen] Staatscabinetes von nahe 50 Fuss Länge und \(40'\) Br[eite], im Gebäude der Kgl. Akademie gelegen. Die Erschütterungen, welche vorüberfahrende Wagen in den Mauern hervorbringen, sind sehr bedeutend; doch haben sie bei der von Ew. Hochwohlgeboren gewählten Aufhängung der Nadel auf diese keinen sichtbaren Einfluss, weil sie in verticaler Richtung wirken. Der Theodolit wurde so aufgestellt, dass er von dem Fussboden getrennt ist. Auch bei ihm wirken die Erschütterungen senkrecht, und ändern, wie sich aus den Beobachtungen ergab, das Azimut nicht. Der 4-pfündige Magnetstab wurde an einem Stahl-
\clearpage\SourceLeaf{127}\HistoricalHead{118}{L}{VARIA.}
\noindent draht von 15 Fuss Länge und \(0\overset{\prime\prime\prime}{,}0937\) Par[iser] Duod[ecimal] Linien Dicke mittels der Schraubensuspension aufgehängt, und bis auf wenige Minuten mit seiner mechanischen Axe horizontal gelegt, dann mit dem vor Luftzug schützenden Kasten umgeben. Die Scala am Stativtische des Theodoliten befestigt, ist \(7\overset{\mathrm{m}}{,}3745\) (Scala-Mètre) von der Spiegelebene entfernt. Mittels des Theodoliten ergab sich der Werth eines Scalatheiles d.\ i. eines Scala-Millimètres \(=13\overset{\prime\prime}{,}985\) Bogen. Die optische Kraft des Theodolitenfernrohres war unter diesen Umständen zu gering, um mit Bequemlichkeit noch \({}^{1}\!/\!{}_{10}\) Scalatheil schätzen zu können. Desshalb wurde ein \textsc{Fraunhofer}sches Fernrohr von \(29'''\) Öffnung und 60 maliger Vergrösserung mit einer Theodoliten-Axe versehn, und benutzt. Der Planspiegel der Nadel ist so vollkommen, dass das Scalabild bei dieser starken Vergrösserung und bedeutenden Entfernung noch völlig scharf erscheint. Die Schwingungsdauer der Nadel betrug ohne aufgelegtes Gewicht, d.\ h. bloss Schiffchen und Spiegel tragend, \(27\overset{\prime\prime}{,}49\). Der grössern Bequemlichkeit beim Notiren der Zeit wegen, brachte ich durch Auflegen der virga transversalis und kleiner Gewichte die Schwingungszeit auf \(29\overset{\prime\prime}{,}715\) m[ittlere] Zeitsecunden. Dann wurde von \(30''\) zu \(30''\) die Lage der Scala notirt. Zur Beruhigung der Nadel habe ich eine eigene Vorrichtung getroffen, die sich als sehr zweckmässig bewährte. Ich befestigte nämlich einen 4-pfündigen Magnetstab mit hölzerner Klammer in seiner Mitte auf einer Axe, welche parallel mit der magnetischen Axe der Nadel liegt, so, dass sich der Magnetstab um diese Axe drehen lässt und dabei eine Ebene beschreibt, welche mit der Spiegelebene der Nadel parallel ist. Wird dieser Magnetstab vertical gestellt, so influenzirt er bekanntlich nicht auf die Nadel; er gewinnt aber um so grössern Einfluss, je mehr er nach beiden Seiten geneigt wird, bis er in horizontaler Lage sein Maximum erreicht. Man hat es daher völlig in seiner Gewalt, durch horizontale Lagen des Stabes grossen Schwingungen rasch entgegen zu wirken, in dem Maasse aber, in welchem die Schwingungen kleiner werden, durch kleine Neigungen des Stabes auch nur kleine magnetische Gegenkräfte zu benutzen. Die Drehungsaxe dieses Beruhigungsstabes liegt in der Colimations-Ebene, und ist an dem Stativtische des Theodoliten befestigt, so dass der Beobachter ohne mit dem Auge das Fernrohr zu verlassen, in jedem Augenblicke beruhigen kann. --- Dass diess aber während der Beobachtungen nicht geschehen darf und auch nicht ge-
\clearpage\SourceLeaf{128}\HistoricalHead{119}{R}{STEINHEIL AN GAUSS.}
\noindent schah, versteht sich von selbst. Noch habe ich zu bemerken, dass der Theodolit \textls[120]{südlich} von der Nadel aufgestellt ist, die Mire aber nördlich und etwas höher steht. Zur Beleuchtung der Scala bei Tag benützte ich einen Hohlspiegel von Glas, der 2 Fuss Durchmesser hat\SourceUncertain{.}{,} und das Bild des nahe liegenden Fensters auf die Scala bringt. Dennoch ist nachts durch 2 grosse \textsc{Argand}'sche Lampen die Erleuchtung noch angenehmer. Ganz nahe zur rechten Seite des Beobachters ist eine \textsc{Liebherr}'sche Halbsecunden-Uhr aufgestellt, deren Abfall sehr vernehmlich ist. So schien mir für Bequemlichkeit und Sicherheit gehörig gesorgt.

Ich forderte nun mehrere meiner Freunde und Leute des Faches zur Theilnahme an den Terminbeobachtungen auf, und sie entsprachen alle mit grosser Bereitwilligkeit. Doch waren nur wenige Tage zu Vorübungen gegeben und Manche des Beobachtens überhaupt noch unkundig. Jeden Falles wird es in Zukunft besser gehn. \textsc{Siber} ist mein specieller College als Professor der Physik, zudem jetzt Prorector der Universität; er konnte daher nicht wohl umgangen werden. \textsc{Pauli} ist Director der Polytechnischen Schule dahier. \textsc{Lamont}, wie Ew. Hochwohlgeboren bekannt, Conservator der Sternwarte in Bogenhausen; \textsc{Schröder}, \textsc{Hierl}, \textsc{Zuccarini} sind Professoren an hiesiger Hochschule. \textsc{Lippolt} ist mein Mechanikus, \textsc{Schleicher} mein Cabinetsdiener, welche letzten beide während der ganzen Beobachtungszeit für den Nothfall oder unvorhergesehner Ereignisse wegen zugegen sein mussten.

Recht neugierig sind wir alle, die gleichzeitigen Beobachtungen an andern Orten zu sehn. Dürfte ich wohl Ew. Hochwohlgeboren bitten, mir durch Freund \textsc{Weber} einen Abdruck der Curven, oder wenigstens der Göttinger Curve zukommen zu lassen?

Ich hoffe in Kurzem einen 2ten magnetischen Apparat auf dem Observatorio des hohen Peissenberges aufgestellt zu haben, wo ebenfalls an den Terminbeobachtungen Theil genommen werden soll. Zu absoluten Bestimmungen werde ich wohl erst in einiger Zeit kommen, so wie zu dem Versuche mit der autographischen Construction der magn[etischen] Abweichungen.

Bald werde ich auch Ew. Hochwohlgeboren eine kleine optische Arbeit zusenden können, worin ich zeige, dass man die Kugelaberration und Farbenzerstreuung der Fernröhren durch 3 Linsen mit 2 \textls[120]{variabeln Abständen}, empirisch in aller Schärfe heben kann, wenn die Linsen nur nahezu
\clearpage\SourceLeaf{129}\HistoricalHead{120}{L}{VARIA.}
\noindent die von der analytischen Rechnung verlangten Krümmungshalbmesser haben. Für die Praxis — namentlich bei der Construction grosser Refractoren — scheint dieser Gegenstand von einigem Belang. In wenig Wochen wird das erste Fernrohr dieser Art vollendet sein. — Entschuldigen Ew. Hochwohlgeboren die Eile in diesen Mittheilungen.

Mit der Versicherung der unbegrenztesten Verehrung\par
\noindent\hspace*{16em}Ew. Hochwohlgeboren\par
\noindent\hspace*{22em}ergebenst gehorsamster\par
\noindent\hspace*{25em}\textsc{Steinheil}.\,\}

\bigskip\Needspace{13\baselineskip}
\begin{center}[2.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Steinheil}.\end{center}
\noindent\hspace*{7em}Hochwohlgeborner Herr\par
\noindent\hspace*{7em}Hochgeehrtester Herr Professor.

Für die gütige Mittheilung der dortigen magnetischen Beobachtungen sage ich Ihnen meinen verpflichtetsten Dank. Ich kann nicht läugnen, dass es mich eben so sehr gewundert als gefreut hat, dass schon dieser erste Versuch so vortrefflich ausgefallen ist, obgleich Ihre Cooperatoren nur erst eine so kurze Anweisung genossen hatten. Machen Sie doch sämmtlichen Theilnehmern darüber mein dankbares aufrichtiges Compliment.

Nur einer geringfügigen Kleinigkeit will ich erwähnen. Sie zählen die Scalentheile \SourceUncertain{als}{als'} Centimeter, während wir hier, und eben so die Beobachter an allen andern Orten die Gewohnheit angenommen haben, die Millimeter zu zählen. Ich vermuthe, dass Sie sich eben so leicht an diese zweite Zählart oder Schreibart gewöhnen \SourceUncertain{werden,}{werden.} und für uns, die wir oft die Beobb. von vielen Orten neben einander vor uns haben, würde dadurch die freilich nur sehr unbedeutende und nur durch ihre hundertfache Wiederkehr etwas fühlbare Mühe des Überspringens aus einem Register in ein anderes (wie \textsc{Lichtenberg} so etwas einmahl nannte) erspart.

Hr. \textsc{Meierstein} wird Ihnen die Abschrift des Extracts aus den hiesigen Beobachtungen zugeschickt, und Sie werden daraus mit Vergnügen die ausserordentliche Übereinstimmung ersehen haben. Nur sind die absoluten Grössen
\clearpage\SourceLeaf{130}\HistoricalHead{121}{R}{GAUSS AN STEINHEIL.}\HistoricalFoot{XII.}{16}
\noindent in München meistens bedeutend kleiner, wie sich früher in ähnlichen Fällen auch immer schon gezeigt hat. Es scheint daher, dass die mysteriösen Ursachen solcher Phänomene grösstentheils im hohen Norden ihren Sitz haben mögen. Wie interessant wird es sein, wenn in Zukunft die Beobachtungen in Upsala zutreten. Diesmahl hatte unser Freund \textsc{Svanberg} seinen Apparat noch nicht aufstellen können, da erst einige Baueinrichtungen ausgeführt werden mussten. Hoffentlich werden diese fortan keine Verzögerung leiden. Auch ist Hoffnung, dass späterhin noch zwei andere nordliche Plätze zutreten werden, Helsingfors und Lund. — Für Hr. \textsc{Airy}, bisher in Cambridge\SourceUncertain{.}{,} künftig in Greenwich, habe ich unlängst einen Apparat bei Hr. \textsc{Meierstein} bestellen müssen, wie Ihnen dieser vielleicht selbst gemeldet haben wird.

Vom letzten Termin sind ausser den Münchner Beobachtungen bisher nur noch die von Marburg und vom Haag (Obs. Dr. \textsc{Wenkbach}) eingelaufen. Erstere sind vortrefflich, und die vom Haag lassen zwar noch manches zu desideriren,, sind aber bei allem dem, als erster Versuch, und unter Berücksichtigung mehrerer nicht günstiger Umstände, schon sehr schätzbar. Hr. \textsc{Wenkbach} hatte nur eine Einpfündige Nadel, ein schwaches Fernrohr mit einem Menschenhaar im Focus, und wie es scheint keine Versicherungsmarke. Wegen des zweiten Umstandes sind immer nur ganze Scalentheile (Millimeter) ohne Bruch angesetzt, und der dritte Umstand scheint Schuld zu sein\SourceUncertain{.}{,} dass verglichen mit den andern Örtern die Curve für Haag sich allmählig immer mehr herunter senkt, einmahl sogar unverkennbar plötzlich. Bei allem dem ist die Übereinstimmung im einzelnen zwischen allen vier Örtern überraschend gross. Ich bin nicht abgeneigt, diesen Termin lithographiren zu lassen, besonders wenn noch interessante Beobachtungen von andern Orten einlaufen, namentlich Copenhagen, Leipzig, Freiberg, Mailand und Sicilien. Das wird also erst noch eine Zeitlang abgewartet werden müssen.

Electromagnetische Versuche sind seit Ihrem Hiersein noch mehrere interessante vorgekommen. Die Inductionsstösse gingen, wenn der menschliche Körper, etwa mit angefeuchteten Händen, in die Kette gebracht war, auch durch diesen, wie das Magnetometer zeigte, aber ohne eine merkliche Empfindung. Es ergab sich aber zugleich, dass der Hauptwiderstand (der den Strom schwächt) an der Oberhaut war; denn die Stärke des Stroms war nach Ausweis des Magnetometers fast eben so gross, wenn er von einer Hand zur
\clearpage\SourceLeaf{131}\HistoricalHead{122}{L}{VARIA.}
\noindent andern durch den Körper gehen musste, als wenn er an einem Punkte einer Hand eintrat und an einem andern Punkte derselben Hand wieder austrat. Daraus wurde geschlossen, dass der Strom viel stärker ausfallen würde, wenn Ein- und Austritt an solchen Theilen des Körpers geschähe, wo die Haut viel dünner ist. Dies bestätigte wieder das Magnetometer vollkommen, zugleich aber war nun auch die Empfindung sehr merklich. Am Zahnfleisch, Zunge oder Gaumen angebracht, sah man zugleich starke Blitze; an wundgelegten Stellen der Arme angebracht, war die Empfindung äusserst schmerzhaft. Die allerwichtigste Bemerkung aber scheint mir die zu sein, dass, an beiden Lippen angebracht, man auf das bestimmteste die \textls[120]{Richtung} des Stroms unterscheidet, was bei vielen hundert Versuchen nie gefehlt hat. Immer empfindet man den Strom an \textls[120]{der} Lippe, wo der negative Strom eintritt, und zwar an dieser Lippe \textls[120]{allein}, (etwa wie einen scharfen Wind), insofern der Strom eine mässige Stärke hat; oder wenigstens ganz überwiegend vorherrschend, falls der Strom sehr stark wird\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup. Höchst merkwürdig ist noch, dass, während die Wirkung auf die Magnetnadel fast ganz gleiche Grösse behält, man möge die Rolle schnell oder langsam bewegen, (wie solches der Theorie gemäss und von mir schon früher wiederholt öffentl[ich] ausgesprochen ist), die physiologische Wirkung von der Schnelligkeit der Manipulation wesentlich abhängt, so dass man nach Gefallen von völliger Unmerklichkeit bis zu unerträglicher Stärke steigen kann. Dadurch wird nun auch über das Verhalten der gewöhnlichen (Reibungs)electricität mehr Licht verbreitet. Wir haben über die electromagnetische Wirkung der letzteren auch viel experimentirt (bekanntlich hatte \textsc{Colladon}[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\endgroup] zuerst [diese] Wirkung gesehen, die jedoch anfangs vielfach bezweifelt, aber später auch von \textsc{Faraday}[\begingroup\GaussNewcommand{\thefootnote}{\dag)}\footnotemark\endgroup] bestätigt ist). Unsere Experimente gelangen vortrefflich,\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotetext{Man könnte diesen Umstand für die magnetische Telegraphie benutzen, so dass eine Depesche, anstatt in positiven u[nd] negativen Zuckungen \textls[120]{gesehen} zu werden, \textls[120]{aufgeschmeckt} werden könnte[**)]. Unter schicklichen mechanischen Einrichtungen könnte zu eben dem telegraphischen Zweck auch eine auf der folgenden Seite angeführte neue Bemerkung benutzt werden.}\endgroup\begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Vergl. hierzu auch die Briefe von \textsc{Gauss} an \textsc{Olbers} vom 11. Nov. 1835, \textit{Briefwechsel usw.}, II. Abt. S. 627, und an \textsc{Schumacher} vom 13. Sept. \SourceUncertain{1835}{1836}, \textit{Briefwechsel usw.}, Bd. II, S. 417.]}\endgroup\begingroup\GaussNewcommand{\thefootnote}{[***)}\footnotetext{\textsc{Jean Daniel Colladon}, \textit{Déviation de l'aiguille aimantée par le courant d'une machine électrique ordinaire, et par l'électricité des nuages}, Annales de chimie et de physique t. XXXIII, 1826, S. 62---75.]}\endgroup\begingroup\GaussNewcommand{\thefootnote}{[\dag)}\footnotetext{M. \textsc{Faraday}, \textit{Experimental researches in electricity}, Series III, 1833, artt. 288---308; deutsch in \textit{Ostwalds Klassikern} Nr. 86, S. 11 ff.]}\endgroup
\clearpage\SourceLeaf{132}\HistoricalHead{123}{R}{GAUSS AN STEINHEIL.}\HistoricalFoot{}{16*}
\tolerance=9999\emergencystretch=6em
\noindent und die Reibungselectricität geht (unter \textls[120]{gehöriger} \penalty0 \textls[120]{Vorsicht}) ebenso sicher durch unsere ganze Kette vom phys[ikalischen] Cab[inet] zur Sternwarte, und eben so ohne merklichen oder erheblichen Verlust, wie ein hydrogalvanischer oder ein Inductionsstrom.

Seit einigen Wochen habe ich nun meinen Inductor abermahls verstärken lassen (von 3537 Umwindungen auf etwa 6800)\SourceUncertain{,}{.} wo nun alles in noch helleres Licht tritt. Die physiologische Wirkung durch den Körper (von Hand zu Hand\SourceUncertain{,}{.} ohne Wundlegung, bloss mit einiger Befeuchtung\SourceUncertain{,}{.} ja bei Dr. \textsc{Goldschmidt} ohne alle Befeuchtung) ist nicht nur sehr merklich, sondern bei sehr schneller Bewegung fast unerträglich. Am interessantesten aber ist mir gewesen, dass es mir seit einigen Tagen gelungen ist, \textls[120]{Funken} zu erzeugen\SourceUncertain{,}{.} indem eine sehr feine Nadelspitze einer Metallplatte gegenübersteht, in \textls[120]{fester} Distanz, was ich dem Gebrauch von Quecksilber vorziehe, insofern die Funken in demselben Saal hervorkommen sollen, wo die Inductionsbewegungen gemacht werden, weil dann durch diese das Quecksilber immer in einige Bewegung kommt. Daher gelingen die Versuche bei meiner Einrichtung, nachdem die Nadel Einmahl gestellt ist\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup), nachher jedesmahl unausbleiblich wieder (was beim Gebrauch des Quecksilbers nicht der Fall ist) bis etwa die Spitze der Nadel abgeschmolzen ist, was schon öfters vorgekommen. Der merkwürdigste Umstand aber bei diesen Versuchen ist, dass die Funken eine nach der Richtung des Stroms verschiedene Farbe haben, nemlich wenn der positive Strom durch die Nadel zur Platte geht, ist der Funken gelb oder gelbgrün; geht hingegen der negative Strom aus der Nadel zur Platte, so ist der Funken violett. Unter hunderten von Versuchen hat dies nicht ein einziges mahl gefehlt, wenn nur die Funken nicht gar zu schwach ausfielen.
\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotetext{Die Entfernung der Spitze von der Platte muss \textls[120]{sehr} klein sein, vermuthlich wenigstens unter \(\tfrac{1}{1000}\) Zoll. Ich bewirke sie mit einer feinen Schraube, die \(\tfrac{1}{8000}\) Zoll unmittelbar angibt, und hoffe ihre Grenzen künftig schärfer bestimmen zu können. Ich habe oben schon bemerkt, dass diese Versuche erst aus den letzten Tagen sind[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\endgroup].}\endgroup
\begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Diese Note ist im Original mit Bleistift geschrieben.]}\endgroup

Schliesslich noch eine Kleinigkeit die magnetischen Beob[achtungen] betreffend. Nemlich in den Nebenterminen wird hier und anderwerts von 3 zu 3 Minuten beobachtet, da gerade Hauptzweck dieser Nebentermine ist, die
\tolerance=1000\emergencystretch=3em
\clearpage\SourceLeaf{133}\HistoricalHead{124}{L}{VARIA.}
\noindent Bewegungen in ihren kleinsten Details sorgfältig zu verfolgen. Ich bitte daher, es dort künftig eben so zu halten, und immer gerade zu den Nebenterminen die am meisten geübten Beobachter zu wählen.

Ich unterzeichne mich mit hochachtungsvoller freundschaftlicher Ergebenheit

\noindent\hspace*{\parindent}Göttingen, 20. December 1835.\hfill\textsc{Gauss}.\hspace*{\parindent}

\medskip
N. S. Sollten Sie von dem Inhalt dieses Schreibens etwas der k. Akademie, deren Mitglied ich zu sein die Ehre habe, mitzutheilen für angemessen halten, so steht dies ganz bei Ihnen.

\bigskip\Needspace{13\baselineskip}
\begin{center}[3.]\end{center}
\begin{center}\textsc{Steinheil} an \textsc{Gauss}.\end{center}
\noindent\hfill\{München, den 10ten Februar 1836.\hspace*{\parindent}\par
\noindent\hspace*{8\parindent}Hochwohlgeborener Herr!\par
\noindent\hspace*{8\parindent}Hochverehrtester Herr Hofrath!\par
Der Vorstand unserer Akademie, Geheimrath \textsc{von Schelling}, hat mich beauftragt, Ew. Hochwohlgeboren im Namen der Akademie den verbindlichsten Dank auszudrücken für die gefällige Mittheilung Ihrer so höchst interessanten und wichtigen Entdeckungen. Die math[ematisch-]physik[alische] Classe hat sich durch Dero Güte eben so sehr geschmeichelt, als von wissenschaftlichem Interesse ergriffen gefühlt, und erwartet mit wahrer Sehnsucht die letzten Apparate aus Göttingen, welche es möglich machen werden, auch hier Dero belehrende und anziehende Versuche zu wiederholen.

Empfangen Ew. Hochwohlgeboren auch meinen ergebensten Dank für die Güte Ihrer Mittheilung und die Nachsicht, womit unsere ersten Variationsbeob[achtungen] aufgenommen wurden, endlich aber ganz besonders für die gefällige Überlassung der beiden grossen Magnetstäbe, die hier glücklich angekommen sind und durch die Kraft, welche sie besitzen, vielseitiges Erstaunen erregt haben.

Ew. Hochwohlgeboren werden die Verspätung der beifolgenden letzten Terminbeobachtungen gütigst entschuldigen. Eine Verzögerung bei der Ab-
\clearpage\SourceLeaf{134}\HistoricalHead{125}{R}{STEINHEIL AN GAUSS.}
\noindent schrift, die wir jedesmal hier zurückbehalten, ist Ursache daran. Ich habe mich auch sehr zu entschuldigen wegen einiger Versehn, welche vorgefallen sind. Es scheint, dass einige der Herrn Theilnehmer zu sehr auf die früher erlangte Übung bauten und die Sache diessmal leichter nahmen als sie zu nehmen ist. Hoffentlich kann diess in Zukunft vermieden werden.

Unter den neu hinzugetretenen Beobachtern habe ich Ew. Hochwohlgeboren die Studierenden \textsc{Mielach} und \textsc{Recht}, welche sich bis zum nächsten Termin wohl noch besser einüben werden, dann Herrn \textsc{Pohrt} zu nennen, welcher letztere bei \textsc{Struve} in Dorpat Gehülfe an der Sternwarte war und nun hier ist, um sich in der prakt[ischen] Mechanik bei \textsc{Ertel} auszubilden. Dieser junge Mann scheint mir sehr fähig und mit den nöthigen Eigenschaften zum Beobachter begabt. Desshalb habe ich ihm auch die Beobachtung der beiden Nebentermine anvertraut, und die Übereinstimmung der Beob[achtungen] unter sich scheint meine Wahl zu rechtfertigen. Ich habe bei dem Haupttermin die Uhr nahezu nach Göttinger Zeit gerichtet, um einen etwaigen Versuch der Längendifferenzbestimmung aus beiden Beobachtungsreihen zu erleichtern. Auffallend scheint mir die Abweichung der hiesigen Curve von der Göttinger zwischen \(0^{\mathrm{h}}\) und 2 Uhr. Wenn die übrigen Beobachtungsreihen hierüber keinen Aufschluss geben, so ist vielleicht bei uns der Grund zu suchen, indem sehr nahe bei der Akademie eine bedeutende Eisenhandlung ist, welche besonders Samstags ihre Speditions-Geschäfte macht.

Einen galvanischen Telegraphen habe ich hier im Kleinen jetzt zu Stande gebracht, und er dient wenigstens zur Erläuterung der Sache, um welche sich bereits hohe Herrschaften interessirt haben, so dass ich hoffe, meinen Plan wenigstens vorläufig zwischen hier und Augsburg mit dem Entstehn der neuen Eisenbahn in Ausführung zu bringen. Bei dieser Gelegenheit habe ich die Erfahrung gemacht, dass man den Magnetstab durch gehörige Anwendung des Commutators \textls[120]{ungemein rasch} und beinahe ebenso gut als mit dem 2\,ten Magnetstabe beruhigen kann. In 5 bis 6 Secunden bringe ich den Stab zum Stehn oder wenigstens zu Schwingungen, die nur einige Millimètres betragen. Ich lasse gegenwärtig in der Werkstätte des physikalischen Cabinetes (die ich allerhöchster Gnade verdanke) einen neuen Inductor ausführen, welcher durch \textls[120]{Rotation} zwischen Magnetstäben, wie ich erwarte, bedeutende galvanische
\clearpage\SourceLeaf{135}\HistoricalHead{126}{L}{VARIA.}
\noindent Ströme hervorbringen wird. Der Multiplicator ist um einen ringförmigen hohlen Körper gewunden, dessen äussere und innere cylindrische Fläche bei den feststehenden Magnetstäben vorübergeht und so den Strom erregt, etwa wie die Figur zeigt:

\begin{center}

\end{center}

Die Axe des Multiplicators ist durchbrochen und zur Aufnahme der \textls[120]{Enden} bestimmt, welche als drehende Axe in Quecksilbergefässe geleitet werden. Statt der 2 Magnetstäbe \textit{aa} kann ein ganzer Kranz von Stäben angebracht werden; eben so statt der Stäbe \textit{bb}; auch kann eine 2te Multiplicatorrolle auf der Axe befestigt werden, welche im entgegengesetzten Sinne umwickelt ist und also durch Drehung an den südlichen Polen der Stäbe einen Strom \textls[120]{derselben Richtung im Draht} hervorbringt. Jede Rolle kann leicht 50\,000 Umgänge erhalten und dann noch in der Secunde etwa 20 Umgänge machen. Wenn also das magnetische Magazin gross ist, muss die Wirkung exorbitant werden. ---

Das Fernrohr mit veränderlichen Abständen der Objectiv-Linsen, wovon ich Ew. Hochwohlgeboren das letzte mal sprach, ist gegenwärtig ausgeführt. Bei 28 Zoll Länge erträgt es 37 Linien Öffnung --- selbst bei 150 mal[iger] Vergr[össerung] --- vollkommen gut. Das Bild ist besonders in der Nähe der Axe so vollkommen scharf und achromatisch, dass es einen Vergleich mit einem vorzüglichen \textsc{Fraunhofer} von 42 Zoll Brennweite rühmlich besteht. Doch ist das Gesichtsfeld kleiner als bei \textsc{Fraunhofer}. Die Farbenzerstreuung ausser der Axe ist durch das Okular gehoben.

Entschuldigen Ew. Hochwohlgeboren, dass ich Dero kostbare Zeit so
\clearpage\SourceLeaf{136}\HistoricalHead{127}{R}{GAUSS AN STEINHEIL.}
\noindent lange in Anspruch genommen habe. Mit der Versicherung der unbegrenztesten Hochachtung

\hspace*{\fill}Ew. Hochwohlgeboren\hspace*{8em}\par
\hfill ergebenst gehorsamster\hspace*{1em}\par
\hfill\textsc{Steinheil}.\SourceUncertain{]}{\}}\hspace*{4em}\par

\bigskip
\begin{center}[4.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Steinheil}.\end{center}
Ich kann unsern \textsc{Weber} nicht nach München reisen lassen, ohne ihm einige Zeilen an Sie, mein hochgeschätzter Freund, mitzugeben. Zuvörderst meinen verbindlichsten Dank für Ihr letztes gütiges Schreiben und für die Mittheilung der Münchner Beobachtungen von dem Januartermin, wovon die Ausbeute alles, was früher vorgekommen, übertrifft. Wie herrlich die Beobachtungen von sieben Orten, Haag, Göttingen, Marburg, Leipzig, München, Mailand und Catania harmoniren, wird Ihnen \textsc{Weber} ausführlicher sagen. Einmal (30. Jan. Nachm. \(1^{\mathrm{h}}\)) ist ein zwar nicht sehr beträchtliches, aber doch hinlänglich prononcirtes Herabsinken in München, was sich an den andern Orten nicht findet, und man möchte wirklich, nach Ihrer Vermuthung, darin den Einfluss der Wegführung einer bedeutenden Eisenmasse aus der Nachbarschaft des Beobachtungslocals zu erkennen geneigt sein.

Mit vielem Interesse habe ich die sinnreiche von Ihnen angegebene Vorrichtung, die Induction durch eine schnelle Rotationsbewegung kräftig hervortreten zu lassen, gelesen, und ich erwarte das Resultat der Versuche mit desto grösserem Verlangen, weil es zu einer Prüfung der Richtigkeit meiner Theorie dienen kann. Ist nemlich meine Theorie richtig, so müssen (insofern Sie nicht noch eine wesentliche Abänderung anbringen) die in den den Magnetpolen nächsten Drähten hervorgebrachten galvanischen Strömungen durch die in den gleichzeitig auf der andern Seite liegenden Drähten hervorgebrachten entgegengesetzten Strömungen \textls[120]{vollkommen} compensirt oder destruirt werden, also schlechterdings \textls[120]{gar keine Wirkungen erfolgen}[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Am Rande steht die Bemerkung:] Verzeihung für die ungeschickte Einschachtelungs Construction, in Eile.}\endgroup]. Jedenfalls hat die Idee etwas sehr captiöses. Sollte sie sich aber als noch mehr als captiös ausweisen, d. i. sollte wirklich eine erhebliche Wirkung erfolgen, so würde mir diess
\clearpage\SourceLeaf{137}\HistoricalHead{128}{L}{VARIA.}
\noindent höchst wichtig sein, und ich bitte dann mich baldmöglichst von solchem Erfolg, besonders wo möglich mit allen quantitativen Verhältnissen erläutert, zu benachrichtigen. Meine Theorie ist mir allerdings werth, aber unendlich viel mehr: die \textls[120]{Wahrheit}.

Ganz vorzüglich begierig bin ich aber auf die Erfolge Ihrer höchst interessanten Versuche mit einer abgeänderten Einrichtung der achromatischen Fernröhre, und ich hoffe dass unser \textsc{Weber} bei seiner Rückkehr mir davon recht viel berichten wird.

Da Sie, wie ich von Hr. Doctor \textsc{Goldschmidt} verstehe, so gütig sind, auch auf meine unbedeutenden Impressa einen Werth zu legen, so bitte ich Sie, das 1808 gedruckte und nicht in den Buchhandel gekommene Programm[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textit{Methodum peculiarem elevationem poli determinandi explicat simulque praelectiones suas proximo semestri habendas indicat} D. \textsc{Carolus Fridericus Gauss}. Gottingae, MDCCCVIII, Werke VI, S. 37—49.]}\endgroup], dessen Inhalt freilich höchst unbedeutend ist, in dem auf jene Veranlassung noch aufgesuchten Exemplare gütigst anzunehmen.

\noindent\hspace*{\parindent}Mich Ihrem freundschaftlichen Andenken\par
\noindent\hspace*{\parindent}Göttingen, d. 16. März 1836.\hfill bestens empfehlend\hspace*{1.5em}\par
\noindent\hfill\textsc{Gauss}.\hspace*{5em}\par

\bigskip
\begin{center}[5.]\end{center}
\begin{center}\textsc{Steinheil} an \textsc{Gauss}.\end{center}
\begin{flushright}\SourceUncertain{\{}{[}München, den 5ten April 1836.\hspace*{1.5em}\end{flushright}
\noindent\hspace*{8em}Hochwohlgeborener Herr!\par
\noindent\hspace*{8em}Hochverehrtester Herr Hofrath!\par
Empfangen Ew. Hochwohlgeboren vor Allem meinen innigsten Dank für Dero gütiges Schreiben, welches mir Freund \textsc{Weber} bei seiner Ankunft überbrachte, so wie für das schöne und seltene Geschenk, womit mich Ew. Hochwohlgeboren erfreuten. Dass die Induction ohne Commutation \textls[120]{nicht} gehn würde, hat die Theorie vollkommen richtig vorausgesagt. Ich erhielt \textls[120]{keine Spur} von galvanischem Strome selbst dann, wenn bei 50 Umgängen in einer Secunde der Inductor in entgegengesetzten Richtungen während mehrern Minuten auf das Galvanometer wirkte. Wenn also die Theorie von Ew. Hochwohlgeboren noch einer fernern Bestätigung bedurft hätte, so wäre sie aus diesem Versuche auf glänzende Weise hervorgegangen. Jeden Falles aber
\clearpage\SourceLeaf{138}\HistoricalHead{129}{R}{STEINHEIL AN GAUSS.}\HistoricalFoot{XII.}{17}
\noindent habe ich um Entschuldigung zu bitten, dass ich Ew. Hochwohlgeboren einen so unreifen und falsch bedachten Gegenstand zur Vorlage brachte. Die März-Termine, welche ich die Ehre habe Ew. Hochwohlgeboren beifolgend in Abschrift zu überschicken, sind weniger interessant ausgefallen als die vorhergehenden. In der That bietet der Anblick der 7 gleichzeitig beobachteten Curven, die auch bis in die kleinsten Details grosse Ähnlichkeit und Analogie besitzen, ein höchst anziehendes und überraschendes Resultat. Gewiss tritt durch dieses Beispiel das Bedürfniss noch klarer hervor, diesen ganzen Reichthum von Ergebnissen in \textls[120]{einer} Schrift zur Publicität zu bringen, und ich habe daher mit ganz besonderem Interesse den schönen Vorschlag, für messende Physik eine eigene Schrift zu gründen, mit Freund \textsc{Weber} besprochen und in Überlegung gezogen. Es braucht wohl kaum erwähnt zu werden, wie sehr ehrenvoll es für uns Südteutsche sein würde, wenn sich ein solches literarisches Band mit dem gelehrten Norden knüpfen würde. Auch haben wir von dem Vorstande der hiesigen Akademie nicht nur die Bezeugung des grössten Interessens vernommen, sondern auch die Zusicherung materieller Unterstützung, falls sie nöthig werden sollte, erhalten. Glaubten Ew. Hochwohlgeboren wohl, dass der Titel »Beiträge zur messenden Physik, herausgegeben von Mitgliedern der Kgl. Hannöverschen und Kgl. Bayerschen Akademie der Wissenschaften« geeignet wäre? Dürften wir Ew. Hochwohlgeboren um Dero gütige Ansicht hierüber bitten?

Die Absendung der Terminbeobachtungen hat sich um einige Tage verzögert, weil \textsc{Weber} noch eine absolute Intensitäts-Messung und vorläufige Declinationsbestimmung für München beifügen wollte. Beide sind in dem Locale angestellt, wo die Variations-Beobachtungen gemacht werden. Wir hoffen später mit dem grössern Appar[at]e zuverlässigere Resultate zu erlangen.

Die Abänderung in der Form der Terminbeobachtungen --- dass nämlich nur die Mittel angeführt sind --- dann, dass sie für die Nebentermine von Minute zu Minute bestimmt wurden, hat Freund \textsc{Weber} veranlasst, und daher toute auch die Verantwortung übernommen.

\indent Mit der Versicherung der unbegrenztesten Hochachtung\par
\noindent\hspace*{.45\textwidth}Ew. Hochwohlgeboren\par
\begin{flushright}ergebenst gehorsamster\\[2pt]
\textsc{Steinheil}.\}\end{flushright}
\clearpage\SourceLeaf{139}\HistoricalHead{130}{L}{VARIA.}

\bigskip
\begin{center}[6.]\end{center}
\begin{center}\textsc{Steinheil} an \textsc{Gauss}.\end{center}
\noindent\hspace*{11em}\{Hochwohlgeborner Herr!\\
\hspace*{12em}Hochverehrtester Herr Hofrath!

Gestern haben wir mit der Legung der Drähte des galvanischen Telegraphen nach Bogenhausen begonnen. Wir können durch die ganze Stadt d. h. circa 6000 Fuss lang, unterirdische Wasserkanäle benutzen und werden von da aus die Drähte durchgängig unter die Erde legen. Ich habe Eisendraht gewählt, denselben ausglühen und mit Leinöhl abbrennen lassen, wodurch er einen Überzug bekömmt, der ihn wenigstens einige Jahre vor Oxydation schützen wird. Da der ganze Versuch einem grösseren Unternehmen dieser Art blos als belehrendes Beispiel vorangehen soll, so scheint die hiedurch erlangte Verminderung der Ausgabe zweckdienlich.

Bei dieser Gelegenheit hat sich eine Erscheinung gezeigt, welche mir so überraschend war, dass ich sie gleich im ersten Beginne Ew. Hochwohlgeboren mittheilen zu müssen glaube, und die eigentlich Veranlassung dieses Schreibens ist.

Ich liess die Arbeiter vor dem Hinweggehen die Kette schliessen, um durch Induktionsstösse zu erkennen, ob alle Verbindungen gehörig ausgeführt sind und wie gross der Kraftverlust sei. Da bemerkte ich, dass die Scala des Galvanometer um 10 Scala-Theile im Mittel anders steht, wenn die Kette in, als wenn sie ausser der Verbindung war. Beim Vertauschen der Multiplicatorsdrähte erhielt auch diese Abweichung das entgegengesetzte Zeichen. Als ich der Ursache dieses galvanischen Stromes, der nothwendig aus dem neugelegten Theil der Kette kommen musste, nachforschte, war mir die Nähe eines Blitzableiterdrahtes an den Drähten der Kette bemerklich.

Der Abstand betrug für den einen Draht nur circa 4 Zoll. Um zu untersuchen, ob die bemerkte Ablenkung von dieser Nachbarschaft herrühre, verband ich beide Drähte metallisch. In demselben Augenblick erhielt der Galvanometer eine so rasche Ablenkung, dass die Zahlen nicht mehr erkannt wurden und die Scala nicht mehr in's Gesichtsfeld zurückkehrte. Ich untersuchte den Blitzableiter (von vielfach gewundenem Messingdraht) in Bezug auf
\clearpage\SourceLeaf{140}\HistoricalHead{131}{R}{STEINHEIL AN GAUSS.}\HistoricalFoot{}{17*}
\noindent Elektricität mittelst des sehr empfindlichen \textsc{Bohnenberger}schen Elektroscopes. Allein es zeigte sich auch bei Anwendung des Condensators kaum die leiseste Spur von Elektricität. Solches wäre zu erwarten gewesen, da sich in Osten Gewitterwolken zeigten. Beim Wechseln der Kette verschwand die Scala im entgegengesetzten Sinne. Ich vermuthete thermo-magnetische Wirkungen; aber auch diese bestätigten sich bis \textls[120]{jetzt} nicht.

Dieselben Erscheinungen zeigten sich auch heute Morgen, nachdem die Kette von den Arbeitern zur Weiterführung \textls[120]{geöffnet} war. Um die Ablenkung messbar zu machen, sah ich mich genöthigt, dem Galvanometer einen Magnet so nahe zu bringen, dass die Schwingungszeit der Nadel des Galvanometers, die früher \(32''\) betrug, nun auf \(14''\) herunterkam. Dabei betrug die Ablenkung für den Polwechsel des Multiplicators circa 800 Scala-Theile. Der Draht, welcher aus der Erde kömmt, entspricht dem der Zinkplatte, der Draht vom Blitzableiter dem der Kupferplatte einer galvanischen Batterie. Der Blitzableiterdraht, mit welchem die Communication hergestellt, ist einer von sechsen, die von dem Blitzableiter selbst zur Erde führen; wie der Draht, welcher zur Erde führt, ausgelöset und ebenfalls mit dem Blitzableiter verbunden wird, hört die Ablenkung auf.

Den ganzen Tag über habe ich die Erscheinungen beobachtet und ganz ähnliche momentane Störungen wahrgenommen wie bei den Termin-Beobachtungen. Nur waren die Ablenkungen weit grösser (ungeachtet des vorgelegten Magnetes) ja manche fast momentane Stösse von 30 Scala-Theilen und darüber.

Woher rührt dieser wie es scheint constante Quell so starker galvanischer Ströme bei nicht geschlossener Kette? Mir ist keine Beobachtung dieser Art bekannt und ich wünschte sehr, recht bald von Ew. Hochwohlgeboren Belehrung über diese die Aufmerksamkeit besonders reizende Erscheinung. Noch dürfte angeführt werden, was diesen Strom als galvanisch bezeichnet, dass er durch eine Wasserschichte von weniger als \({}^{1}\!/_{100}\) Linie Dicke fast gänzlich unterbrochen wurde.

Ich werde natürlich dieses Phänomen weiter modif[ic]iren und alles numerisch zu bestimmen suchen. Das Urtheil hierüber von Ew. Hochwohlgeboren zu vernehmen, bin ich auf das Äusserste gespannt.

Entschuldigen Ew. Hochwohlgeboren, dass ich, um Zeit für diese Beob-
\clearpage\SourceLeaf{141}\HistoricalHead{132}{L}{VARIA.}
\noindent achtungen zu gewinnen, heute dieselbe Hand wie bei den Helligkeits-Messungen zu dieser Mittheilung benutze.

Mit der Versicherung der unbegrenztesten Hochachtung verharre ich

\noindent\hspace*{.45\linewidth}Ew. Hochwohlgeboren

\noindent\hfill gehorsamst ergebener

\noindent\hspace*{\parindent}München, den 18ten Juni 1836.\hfill\textsc{Steinheil}.\}

\bigskip\Needspace{13\baselineskip}
\begin{center}[7.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Steinheil}.\end{center}
Für die gütige Mittheilung Ihrer interessanten Beobachtung die Wirkung des mit Ihrem Multiplicator in Verbindung gebrachten Blitzableiters betreffend habe ich Ihnen, mein hochgeschätzter Freund, noch meinen verbindlichsten Dank abzustatten. Es würde schon früher geschehen sein\SourceUncertain{.}{,} ohne die Hoffnung, Ihnen Erfolg von ähnlichen, längst beabsichtigten Versuchen über die atmosphärische Electricität mittheilen zu können, deren Anstellung jedoch bisher immer noch durch mancherlei andere Geschäfte gehindert ist. Vielleicht kann jedoch etwas der Art in Kürze vorgenommen werden. Einstweilen würde es mir sehr interessant sein, Theils über den weiteren Erfolg Ihrer Versuche, Theils über verschiedene damit in Zusammenhang stehende Umstände näheres zu erfahren, z. B. von wie vielen Spitzen die Luftelectricität in die Ableitung geführt wird, wie hoch über der Erde, ob das Dach selbst mit Metall gedeckt ist, ob \textls[120]{mehrere} Ableitungen an verschiedenen Stellen in die Erde geführt sind u. dergl.[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vergl. den weiter unten folgenden \textbf{\textit{Anhang}} [a.] S. 136.]}\endgroup].

Unser Haupttermin ist vollständig wahrgenommen. Am Sonnabend war der Verlauf fast ganz regelmässig, aber nach Mitternacht traten stärkere Anomalien ein u[nd] Sonntag Vormittags wurden recht schroffe beobachtet, besonders ein schnelles Steigen von \(21^{\mathrm{h}}\,20'\) bis \(21^{\mathrm{h}}\,35'\) und ein noch stärkeres Fallen von da bis \(21^{\mathrm{h}}\,45'\), die sich vielleicht selbst zu genäherten Längenbestimmungen qualificiren werden. Recht sehr verlangt mich diesmal nach den Upsaler Beob[achtungen] wo vermuthlich das erste mahl der Haupttermin beobachtet sein wird. Die Nebentermine zum Mai hatte \textsc{Svanberg} (wie \textsc{Schumacher} mir schrieb) schon beobachtet, aber vermuthlich, weil darin gar nichts Besonderes vorge-
\clearpage\SourceLeaf{142}\HistoricalHead{133}{R}{GAUSS AN STEINHEIL.}
\noindent kommen war, die Einsendung nicht der Mühe werth gehalten. Vielleicht haben Sie die Anzeige und Aufforderung des H[errn] v. \textsc{Humboldt} in der Preussischen Staatszeitung No. 209 gelesen, nemlich dass ein Franzose (dessen Namen ich vergessen habe) zu Reikiavik in Island die magnetische Variation 8 Tage hindurch von 15 Min[uten] zu 15 Minuten mit einem \textsc{Gambey}schen Instrument beobachten wolle vom 10.~August---18.~August u[nd] dass H[err] v. \textsc{H[umboldt]} die Besitzer magnetischer Apparate an anderen Orten auffordert, dabei ein Paar Tage mitzuwirken. Schwerlich wird irgend jemand sich entschliessen, während dieser ganzen Zeit auf die nemliche Weise wie jener Franzose zu beobachten. Und wenn dagegen einige von unserm Verein nur zu Zeiten und ohne weitere Verabredung Aufzeichnungen machen wollten, so scheint mir, würde diess ziemlich ohne allen Nutzen sein. Durch eine verabredete Zusammenwirkung mehrerer Mitglieder unseres Vereins würde dagegen allerdings etwas Nützliches erreicht werden können, namentlich die Nothwendigkeit enger Beobachtungszeiten (die freilich \textls[120]{für uns} längst erwiesen ist) auch dem unkundigen noch einleuchtender zu machen.

Wir haben daher hier beschlossen noch einen Haupttermin extra abzuhalten und zwar übrigens genau in derselben Art wie wir es sonst thun (von \(5'\) zu \(5'\)) und während 24 Stunden. Da hier bloss Angehörige der Universität beobachten, die an den andern Wochentagen sich schwerer vereinigen lassen, so bleiben wir auch hierin bei unserer gewohnten Einrichtung, Sonnabend Mittag anzufangen, zumahl da auch in Leipzig (wo gerade jene Einrichtung zuerst gewünscht war) u[nd] München, wahrscheinlich auch an andern Orten diese Tage die leichteste Ausführung gestatten werden. Nach diesen Prämissen bliebe also gar keine Wahl weiter. Der Tag würde gerade zwei Wochen nach unserm eben geendigten Haupttermin fallen müssen, nemlich von \Saturn{} den 13.~August bis \Sun{} den 14.~August.

Ich lade Sie, mein werthester Freund, nun ein, auch in München die Beob[achtungen] einzuleiten und bitte nur, in dem unwahrscheinlichen Fall, dass es \textls[120]{nicht angeht} dort Theilzunehmen, uns bald Nachricht zu geben. Wir werden dieselbe Aufforderung und Bitte nach Leipzig gelangen lassen, und im Fall wir auch nur von Einem Orte guter correspondirender Beob[achtungen] gewiss sind, die Beobachtungen unfehlbar machen. Hoffentlich wird es aber an beiden geschehen, ja vermuthlich selbst an mehreren; wenigstens wird \textsc{Weber} auch nach Haag
\clearpage\SourceLeaf{143}\HistoricalHead{134}{L}{VARIA.}
\noindent u[nd] Upsala die Aufforderung gelangen lassen. In Marburg wird wohl nicht beobachtet werden können, da Prof. \textsc{Gerling} diesen Sommer von da abwesend ist. Ob diesem Extra-Haupttermine auch noch \PlanetMars{} u[nd] \PlanetMercury{} am 16. und 17. August Abends Nebentermine beigefügt werden, habe ich vergessen mit \textsc{Weber} zu besprechen und will nicht gern diesen Brief einen Posttag aufhalten. Ich vermuthe, dass \textsc{Goldschmidt} es gern thun wird, und mögen Sie es also damit nach Gefallen halten. Von der einen Seite sind, meine ich, 24 Stunden zureichend das Beabsichtigte ins gehörige Licht zu setzen, von der andern ist auch am Ende zwei oder 4 Stunden Arbeit kein so grosses Object, dass man solches nicht allenfalls auch aufs Ungewisse wagen könnte. Vielleicht ist es am zweckmässigsten die Nebentermine noch nachzunehmen, in dem Fall, wo unglücklicherweise 13.—\SourceUncertain{14}{11}. Aug. gar keine erhebliche Anomalien vorgekommen sein sollten, im entgegengesetzten es aber dabei bewenden zu lassen[\begingroup\GaussNewcommand{\thefootnote}{\SourceUncertain{*)}{*}}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vergl. den Anhang [d.] und [e.], S. 137, 138.]}\endgroup].

Für das mir durch Freund \textsc{Weber} übergebene Exemplar Ihrer schönen photometrischen Preisschrift[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{C. A. \textsc{Steinheil}, \textit{Elemente der Helligkeitsmessungen am Sternenhimmel}, Abhandlungen der mathem.-physikal. Classe der kön. bayr. Academie der Wissenschaften, Bd. 2, 1837, S. 1—140; vergl. auch \textsc{Gauss} Werke XI, 1, S. 168—170.]}\endgroup] habe ich noch meinen verbindlichsten Dank nachzuhohlen.

Dass in \textsc{Humboldts} Briefe an den Herzog v. \textsc{Sussex} unsere Termine ganz unrichtig angegeben sind, welcher Irrthum auch in \textsc{Brewsters} Übersetzung jenes Briefes übergegangen ist, brauche ich Ihnen nicht zu sagen. Zu \textsc{Schumachers} Astronomischen Nachrichten habe ich, obwohl für alle Theilnehmer überflüssig)\SourceUncertain{,}{.} ein Paar Worte zur Berichtigung gegeben[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{Vergl. den Anhang [b.] und [c.], S. 136, 137.]}\endgroup].

Stets mit bekannter freundschaftlicher Gesinnung

\noindent\hspace*{\parindent}Göttingen, den 1. August 1836.\hfill\begin{tabular}[b]{c}Ihr ergebenster\\ C. F. \textsc{Gauss}.\end{tabular}\hspace*{1.5em}

\medskip
Den Extract der hiesigen Terminsbeob[achtungen] werden Sie demnächst erhalten.

Darf ich um gütige Abgabe der Einlage bitten?
\clearpage\SourceLeaf{144}\HistoricalHead{135}{R}{GAUSS AN STEINHEIL.}
\begin{center}[8.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Steinheil}.\end{center}
Für die gütige Mittheilung der Münchner Beobachtungen vom letzten magnetischen Termin, statte ich Ihnen, mein hochgeschätztester Freund, den verbindlichsten Dank ab. Von neuem bestätigt sich die schöne Übereinstimmung auch der Intensitätsbewegungen zwischen Göttingen\SourceUncertain{,}{.} München und Leipzig, und sind starke Bewegungen in diesem Termin überall nicht vorgekommen. --- Dagegen scheinen die von \textsc{Weber} in London angeordneten (ohne seine Theilnahme aber --- \textls[120]{nach} seiner Abreise --- ausgeführten) Intensitätsbeobachtungen gänzlich misrathen zu sein.

Von Ihrer schönen Entdeckung, das starke galvanische Leitungsvermögen der Erde betreffend, hatte ich schon durch die Zeitungen etwas erfahren, und demzufolge selbst einen Versuch im Kleinen gemacht --- soweit in dem Augenblick mein Drahtvorrath reichte --- d.~i. auf etwa 500 Fuss Entfernung mit gleichem Erfolge wie Sie. Die Sache ist mit der Theorie völlig harmonisch, und man braucht dem Erdreich nur ein kleineres Leitungsvermögen als Wasser hat beizulegen, um die Erscheinung zu erklären, obwohl Letzteres schon mehrere hunderttausendmahl kleiner ist, als das Leitungsvermögen der Metalle. Gleichermassen ist es der Theorie conform, dass wenn dem in Erde zwischen \(A\) und \(B\) gehenden Strome durch zwei andere \(ab\), etwas abgefangen wird, so zwar

\medskip
\noindent\begin{minipage}[c]{.40\textwidth}
\begin{tikzpicture}[x=1cm,y=1cm]
\draw[thick] (0,0.6) -- (0,2) -- (4.6,2) -- (4.6,0.5);
\draw[thick] (0.55,1.0) -- (0.55,1.75);
\draw[thick] (0.85,1.0) -- (0.85,1.75);
\draw[thick,dashed] (0,2.05) .. controls (0.3,2.9) and (0.8,3.0) .. (1.4,3.0) -- (3.6,3.0) .. controls (4.1,3.0) and (4.5,2.6) .. (4.6,2.05);
\draw[densely dotted] (0.55,2.05) .. controls (0.6,2.35) and (0.8,2.35) .. (0.85,2.05);
\node[font=\sffamily] at (0.55,0.75) {a};
\node[font=\sffamily] at (0.85,0.75) {b};
\node[font=\sffamily] at (0,0.3) {A};
\node[font=\sffamily] at (4.6,0.2) {B};
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[c]{.58\textwidth}
\begin{tabular}{@{}r@{\ }l@{\ }p{.66\linewidth}@{}}
Dass & 1) & \(AB\) eine sehr grosse Entfernung\\
 & 2) & \(ab\) eine gegebene kleine\\
 & 3) & \(ab\) viel näher bei \(A\) als bei \(B\) eingesetzt werde\\
 & 4) & und so dass \(AabB\) nahe in Einer Richtung (oder wenigstens \(Aab\))
\end{tabular}
\end{minipage}
\medskip

\noindent der partielle Strom, übriges gleichgesetzt, dem Quadrate der Entfernung des \(ab\) von \(A\) verkehrt proportional sein muss. Doch scheint mir, kann man bei diesen Versuchen schon wegen der Ungleichheit des Terrains in Beziehung auf Feuchtigkeit nicht viel Übereinstimmung erwarten, und die Übereinstimmung würde ohne Zweifel viel grösser werden, wenn \(Aab\) etwa in einem See, nicht \textls[120]{gar} zu nahe am Ufer eingesetzt würde.
\clearpage\SourceLeaf{145}\HistoricalHead{136}{L}{VARIA.}
Übrigens haben meine kleinen Versuche noch etwas anderes gelehrt, was mir sehr interessant scheint, nemlich dass wenn Platten von \textls[120]{ungleichem} Metall an den beiden Enden eingesetzt werden, ein kräftiger hydrogalvanischer Strom entsteht. Es ist doch überraschend, dass an die Stelle eines \textonehalf\ Linie dicken, mit gesäuertem Wasser getränktem Tuchlappens eine 500 Fuss dicke Erdschicht treten kann mit, wenn auch nicht gleich grossem, doch ganz ähnlichem Erfolg. Ich zweifle nicht, dass Sie bei Ihren viel grössern Entfernungen doch das gleiche finden werden. Da Freund \textsc{Weber} so eben wieder zurückgekommen ist, so hoffe ich, dass auch wir die Versuche hier bald in etwas grösserem Maassstabe und mit lehrreichen Abänderungen werden machen können.

\noindent\hfill Stets mit aufrichtiger Hochschätzung\hspace*{1em}\par
\noindent\hspace*{4em}Göttingen, den 28. August 1838.\hfill und Freundschaft\hspace*{5em}\par
\noindent\hfill C. F. \textsc{Gauss}.\hspace*{7em}\par

\bigskip\bigskip
\begin{center}\textls[200]{Anhang zu} [7.]\end{center}
\begin{center}\rule{.75\linewidth}{.4pt}\\[-1pt]
{\footnotesize Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher}, III, Altona 1861, S. 73, 106.}\\[-4pt]
\rule{.6\linewidth}{.4pt}\end{center}
\begin{center}[a.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}\SourceUncertain{,}{.} Göttingen den 24. Juni 1836.\end{center}
\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\ .\ .\ . \textsc{Steinheil} führt jetzt (als Probeversuch für künftig weiter zu erstreckende magnetische Telegraphie) eine Drahtleitung von München nach Bogenhausen, bei welcher Gelegenheit er schon eine interessante Bemerkung gemacht hat --- meinem Vermuthen nach in der atmosphärischen Electricität begründet, welche sich also an Magnetom\SourceUncertain{ê}{e}tern ausserordentlich stark sichtbar machen lässt.\ .\ .\ .\ .\ .\ .\ .

\bigskip
\begin{center}[b.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}, Göttingen den 31. Julius 1836.\end{center}
\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ . Dabei fällt mir noch eine der Unrichtigkeiten des \textsc{Humboldt}schen Aufsatzes ein, die ich freilich schon damals bemerkte, aber ihre Berichtigung der Mühe nicht werth hielt, indem ich glaubte, dass jeder der
\clearpage\SourceLeaf{146}\HistoricalHead{137}{R}{GAUSS AN SCHUMACHER.}\HistoricalFoot{XII.}{18}
\noindent Theilnehmer sie sogleich von selbst erkennen würde. Da jedoch der Irrthum jetzt weiter verbreitet wird, so überlasse ich Ihnen, ob Sie, gleichviel ob in Ihrem oder in meinem Namen, die auf der andern Seite stehende Berichtigung abdrucken lassen wollen, in dieser oder in irgend einer andern Fassung, was ich Ihnen selbst ganz überlasse. . . . . . .

P.\,S. Da ich \textsc{Brewsters} Journal nicht im Hause habe und vor Absendung des Briefes nicht nachsehen kann, so bemerke ich, dass ich nicht ganz gewiss bin, ob der eigentliche Titel \textit{Philosophical Journal} oder \textit{Philosophical magazine} heisst. Sie werden dies eventuell leicht verbessern können. Es ist eines der allerneuesten Stücke, ich glaube etwa Nr. 50 oder 51 oder 52.

\bigskip\Needspace{8\baselineskip}
\begin{center}[c.]\end{center}
\begin{center}\large\textls[120]{Berichtigung.}\end{center}
\begin{center}\small\rule{.7\textwidth}{.2pt}\\[2pt]Astronomische Nachrichten, XIV. Band, Altona 1837, Nr. 316, Spalte 53, 54.\\[-2pt]\rule{.7\textwidth}{.2pt}\end{center}
In Folge der seit November 1834 genommenen Verabredung fallen die Termine für die gemeinschaftlichen Beobachtungen der magnetischen Variation immer auf den letzten Sonnabend (von Mittag Göttinger M. Z. bis zum folgenden Mittag) in jedem \textls[120]{ungeraden Monat} des Jahrs, wie auch in den A[stronomischen] N[achrichten] Nr. 276 angezeigt ist. Unter ungeraden Monaten sind aber der erste, dritte, fünfte, siebente, neunte und eilfte verstanden, und \textls[120]{nicht} wie in dem Aufsatz von Herrn \textsc{von Humboldt} (A.\,N. Nr. 306) die Monate, die eine ungerade Anzahl Tage enthalten. Diese Berichtigung ist vielleicht nicht überflüssig, da das Missverständniss des Herrn \textsc{von Humboldt} auch in die englische Übersetzung übergegangen ist, welche in dem Philosophical Magazine, Julius 1836 von jenem Aufsatz gegeben ist.

\hfill\textsc{Gauss}.\hspace*{2em}

\bigskip
\begin{center}\small\rule{.75\textwidth}{.4pt}\\[2pt][Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher}, III, Altona 1861, S. 407, 112.]\\[-2pt]\rule{.75\textwidth}{.4pt}\end{center}
\Needspace{6\baselineskip}
\begin{center}[d.]\end{center}
\begin{center}\textsc{Schumacher} an \textsc{Gauss}. Altona den 5. August 1836.\end{center}
\{. . . . . . Unser König hat es mit Recht nicht gut aufgenommen, dass Herr v. \textsc{Humboldt} und die Franzosen, ohne vorzufragen, ein magnetisches
\clearpage\SourceLeaf{147}\HistoricalHead{138}{L}{VARIA.}
\noindent Observatorium auf Island etabliert haben. So viel als er für Wissenschaften thut, hätte dies doch wohl einer vorläufigen Bitte bedurft, und eigentlich hätte man ihn ersuchen sollen, es selbst zu tun. . . . . .\SourceUncertain{\}}{]}

\bigskip\Needspace{13\baselineskip}
\begin{center}[e.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}, Göttingen den 17. August 1836.\end{center}
\noindent\hspace*{\parindent}. . . . . . Auf \textsc{Humboldts} Bitte, um Mitwirkung zu den isländer Beob[achtungen], habe ich einen Extratermin veranstaltet, der von heute Mittag bis morgen Mittag abgehalten wird; es nehmen daran auch Auswärtige Theil (vermuthlich 5). Ich habe eben \(10'\) hindurch in der Sternwarte beobachtet, aber nur kleine Bewegungen gefunden. Hoffentlich gibt es Abends u[nd] Nachts mehr. . . . .

\bigskip\bigskip
\begin{center}\small BEMERKUNGEN.\end{center}
{\small Von dem vorstehend wiedergegebenen Briefwechsel zwischen \textsc{Gauss} und \textsc{Carl August v. Steinheil} (1832—1849 ord. Professor der Physik und Mathematik an der Universität München, später Ministerialrat im bayr. Handelsministerium, Begründer der optisch-astronomischen Werkstätte \textsc{C. A. Steinheil Söhne}) sind die Briefe 1., \SourceUncertain{3.,}{3..} 5., 6. \textsc{Steinheils} an \textsc{Gauss} nach den im \textsc{Gauss}archiv befindlichen Handschriften, die Briefe 2., 4., 7., 8. von \textsc{Gauss} an \textsc{Steinheil} nach (durch \textsc{Schering} beglaubigten) Abschriften abgedruckt worden; jedoch war der gegenwärtige Inhaber der Firma \textsc{Steinheil}, Professor Dr. \textsc{Rudolf Steinheil} in München so gütig, den Abdruck der vier Briefe von \textsc{Gauss} mit den im Besitz der Firma befindlichen Originalhandschriften zu kollationieren.

Der Franzose, dessen Namen \textsc{Gauss} vergessen hatte (oben S. 133), war V. \textsc{Ch. Lottin}, Astronom der Corvette »la Recherche«, von dem es in der Nr. 209 der »Allgemeinen Preussischen Staatszeitung« ausdrücklich heisst, dass er die von \textsc{Gauss} erwähnten Versuche in Reikiavik gemacht habe.

\hfill\textsc{Schlesinger}.\par}

\bigskip\bigskip\bigskip\Needspace{8\baselineskip}
\clearpage\endgroup

%% ---- begin parts/varia_26_hansteen_147b_153.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{orig-native-147b}{}\HistoricalHead{138}{L}{VARIA.}
\pdfbookmark[0]{26. Ein Brief von Gauss an Christopher Hansteen.}{orig-div-varia_26_hansteen_147b_153-0}\hypertarget{orig-div-varia_26_hansteen_147b_153-0}{}\zlabel{orig-div-varia_26_hansteen_147b_153-0}\begin{center}\large\textbf{26.\quad Ein Brief von Gauss an Christopher Hansteen.}\end{center}
\begin{flushright}Göttingen, den 29. Mai 1832.\end{flushright}
\begin{center}Hochgeehrtester Herr Professor.\end{center}
Ihr gütiges Schreiben vom 14. April hat mir viele Freude gemacht. Schon seit vielen Jahren habe ich an den Erscheinungen des Erdmagnetismus
\clearpage\SourceLeaf{148}\HistoricalHead{139}{R}{GAUSS AN CHRISTOPHER HANSTEEN.}\HistoricalFoot{}{18*}
\noindent ein lebhaftes Interesse genommen, allein seit vorigem Winter ist dies Interesse durch mancherlei zufällige Umstände wieder besonders angeregt und vergrössert, wohin ich auch vorzüglich die freundliche Willfährigkeit rechne, mit der mir mein trefflicher College \textsc{Weber} das Anstellen eigner Versuche erleichtert hat. Um so schätzbarer ist es mir nun, mit Ihnen in Verbindung zu treten, dem dieser Zweig der Naturkunde so ungemein viel verdankt, und der mit allen Thatsachen vertrauter ist, als irgend ein anderer.

Es scheint mir nicht, dass die \textsc{Oerstedt}sche Entdeckung und deren weitere Entwickelungen uns berechtigen, noch weniger zwingen, von der Voraussetzung abzugehen, dass die Erscheinungen des Erdmagnetismus zur Hauptursache Anziehungen und Abstossungen haben, die von (sehr unregelmässig vertheilten) magnetisch polarisirten Molecules des festen Erdkörpers ausgehen und deren Intensitäten in Beziehung auf jedes Molecule dem Quadrate der Entfernung umgekehrt proportional sind. Meiner Meinung nach bestätigt sich dies Gesetz überall auf das schönste\SourceUncertain{,}{.} und in seiner Art eben so gut wie das Gesetz der Gravitation in den astronomischen Phänomenen.

Wie unregelmässig nun auch jene Molecules vertheilt sein mögen, so weiset doch die Analyse gewisse Bedingungen oder Relationen nach, die zwischen den magnetischen Erscheinungen auf der Erdoberfläche Statt finden müssen, lediglich schon in Folge der Voraussetzung, dass jene Phänomene nur die Gesammtwirkung von Elementaren Anziehungen u[nd] Abstossungen nach obigem Gesetze sind. Ich werde weiter hin eine der schönsten aus diesen Relationen anführen, die in den Thatsachen nachzuweisen von ungemein grossem Interesse sein würde.

Meine Absicht geht nun dahin, die magnetischen Erscheinungen auf der Erdoberfläche bloss aus jenem Gesichtspunkte auf- u[nd] so zu sagen in Eine Formel zusammenzufassen, die freilich, um sich an alle solche Anomalien anzuschliessen, die nicht bloss örtlich, d. i. auf eine kleine Fläche beschränkt sind, viele Glieder wird enthalten müssen, ungefähr wie die Mondstafeln aus einer grossen Anzahl Gleichungen bestehen. Eine Hypothese von zwei oder vier Polen, die ich nach dem obigen nicht angemessen halten kann\SourceUncertain{,}{.} wird also ausgeschlossen; aber das ganze Geschäft wird auf eine streng geregelte Art durchzuführen sein, so bald nur die Thatsachen in einer dazu bequemen Form vorliegen. Dies muss aber, zu \textls[120]{diesem Zweck}, die Form der drei partiellen
\clearpage\SourceLeaf{149}\HistoricalHead{140}{L}{VARIA.}
\noindent Kräfte (gegen Nadir, Nord- u[nd] Westpunkt jedes Orts\SourceUncertain{)}{,} sein, wie ich bereits in meinem Briefe an \textsc{Schumacher}[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vom 3. Mai 1832, im Auszug wiedergegeben Werke XI, 1. S. 73 ff., wo auch (bis S. 115) noch andere, aus derselben und späterer Zeit stammende Briefstellen über Erdmagnetismus zusammengestellt sind; man \SourceUncertain{vergleiche}{vergleiohe} auch die daselbst gegebenen Literaturnachweise.]}\endgroup] angegeben habe. Eine graphische Darstellung ist zwar an sich nicht nothwendig, aber man wird doch schwerlich ohne solche \textls[120]{das} erhalten können, was um die Rechnung ausführbar zu machen nöthig ist. Nemlich um diese Rechnung zu führen, bedarf ich jene drei Elemente für eine bedeutende Anzahl \textls[120]{regelmässig} auf der Erde vertheilter Punkte, nemlich so dass sie sich in mehrere Systeme ordnen z. B. 1) alle Punkte im Äquator in gleichen Intervallen z. B. von \(30^0\) zu \(30^0\) Längendifferenz, 2) ähnliche Punkte für eine Anzahl anderer Parallelkreise wenigstens von \(30^0\) zu \(30^0\), also \(30^0\), \(60^0\) Nördl[ich] u[nd] Südlich. Insofern \(60^0\) südlich wohl bis jetzt noch zu dürftig ausfallen wird, ist zu wünschen, dass diejenigen Parallelkreise, für welche man die erforderlichen Zahlen ausmittelt, etwas enger als \(30^0\) liegen. --- Freilich wird noch viel fehlen, für alle solche Punkte die erforderlichen Data mit Zuverlässigkeit anzugeben. Allein immerhin mag dabei \textls[120]{vorerst} einiges nach dem sonst kenntlichen Zuge der Linien supplirt werden. Übrigens bemerke ich, dass der Besitz der Data für die solchergestalt regelmässig vertheilten Punkte an sich nicht unumgänglich nothwendig\SourceUncertain{,}{.} sondern dass es \textls[120]{theoretisch} betrachtet möglich ist, die Eliminationen aus einer grossen Zahl beliebig liegender Punkte zu führen; allein die Arbeit würde dann 100 mal grösser sein, und ich würde davon abstrahiren. Man hat vorerst nur auf jene Art gleichsam die erste Annäherung zu machen; die spätere Ansfeilung wird sich lediglich auf die einzelnen unmittelbar durch Beob[achtungen] bekannten Punkte stützen müssen.

Sehr zu wünschen wäre nun freilich, wenn Sie selbst eine solche Darstellung, wenn nicht von allen 3 Kräften, doch von Einer vornähmen. Kann dies aber für jetzt nicht geschehen, so könnte ich vielleicht einen Versuch dazu auf anderem Wege machen lassen, wenn nur die zuverlässigen Grunddata vorlägen. Dann können Sie sich also die Berechnung der 3 partiellen Kräfte ersparen, und hätte ich dann nur um Mittheilung der Grunddata zu bitten. Dabei brauche ich kaum zu bemerken, dass es zu \textls[120]{diesem} Zweck wenig Werth hat, aus irgend einem vergleichungsweise kleinen Theile der
\clearpage\SourceLeaf{150}\HistoricalHead{141}{R}{GAUSS AN CHRISTOPHER HANSTEEN.}
\noindent Erdoberfläche \textls[120]{sehr} viele Angaben zu haben, für ganz Europa werden z. B. drei oder vier recht zuverlässige hinreichend sein.

Vielleicht spricht Sie noch mehr als jene drei graphischen Darstellungen eine vierte auf einem andern Princip beruhende an, die ich schon lange gewünscht habe, und die mit einer oben angedeuteten Relation zusammenhängt, nemlich eine Darstellung einer Anzahl von Linien auf der Erdoberfläche, die an jedem Punkt den magnetischen Meridian senkrecht durchschneiden (also ein specieller Fall von loxodromischen Linien, die sich auf den magnetischen Meridian beziehen). Es lässt sich nemlich a priori (unter der oben angeführten Voraussetzung, dass der Erdmagnetismus das Aggregat von unendlich vielen partiellen Wirkungen ist, die von Punkt zu Punkt gehen, und deren Intensität nach einerlei Gesetz von der Entfernung abhängt, selbst wenn dies nicht das verkehrte der Quadrate wäre) beweisen:

1) dass jede solche Linie \textls[120]{genau} in sich selbst zurückkehren muss,

2) dass in einer (streng genommen unendlich schmalen) Zone zwischen zwei solchen Linien die Intensität des horizontalen Magnetismus verkehrt der Breite der Zone proportional ist, z. B. die Intensität zwischen \(A\) u[nd] \(B\) (am genauesten, wenn die Breite der Zone \(AB\) nicht unbeträchtlich ist, in der Mitte) verhält sich zu der zwischen \(C\) und \(D\) wie \(\frac{1}{AB}:\frac{1}{CD}\).

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm]
\draw[line width=1pt] (0,0.52) -- (0.8,0.5);
\draw[line width=1pt] (1.0,0.5) .. controls (3,0.55) and (5,1.0) .. (6.6,1.25);
\draw[line width=1pt] (0,0.25) .. controls (2,0.18) and (4,0.25) .. (6.9,0.3);
\draw[line width=0.8pt] (1.5,0.5) -- (1.5,0.21);
\draw[line width=0.6pt] (1.44,0.4) -- (1.56,0.3) (1.44,0.3) -- (1.56,0.4);
\draw[line width=0.8pt] (5.95,1.16) -- (5.95,0.28);
\draw[line width=0.6pt] (5.89,0.78) -- (6.01,0.66) (5.89,0.66) -- (6.01,0.78);
\node at (1.5,0.82) {\textsf{A}};
\node at (1.5,-0.08) {\textsf{B}};
\node at (5.95,1.5) {\textsf{C}};
\node at (5.95,0.0) {\textsf{D}};
\end{tikzpicture}
\end{center}

Es wäre höchst interessant, diess in den Thatsachen nachzuweisen und ich sollte glauben, dass man wenigstens grosse Stücke solcher Linien zu ziehen viele hinlängliche Data müsste zusammenbringen können. Ich brauche nicht zu erinnern, dass wenn die Zeichnung nach Mercators (oder auch einer andern in den kleinsten Theilen ähnlichen) Darstellung gemacht wird, diese Linien mit den Erdparallelen überall solche Winkel machen, die der Declination gleich sind.

So viel heute über die theoretischen Ansichten. Über meine eignen praktischen Versuche könnte ich einen sehr langen Brief oder vielmehr schon ein kleines Buch schreiben; allein da ich noch nicht ganz mit meinen Einrichtungen fertig bin, so sehe ich alle meine bisherigen Versuche nur erst als provisorische an. Inzwischen denke ich \textls[120]{bald} jene Einrichtungen hinläng-
\clearpage\SourceLeaf{151}\HistoricalHead{142}{L}{VARIA.}
\noindent lich vollkommen zu haben, und werde Ihnen dann ausführliche Mittheilungen machen. Vorläufig heute nur noch ein Paar Worte über die absolute Intensität.

Ich habe es damit auf alle verschiedenen Arten versucht, und finde die Benutzung des Gleichgewichtszustandes vortheilhafter als die der Schwingungen, obwohl auch letztere nicht unbrauchbar sind. \textls[120]{Eine} Art den Gleichgewichtszustand\vadjust{\smallskip\centerline{\begin{tikzpicture}[x=1cm,y=1cm]\draw[thick] (0,0) rectangle (7,2.6);\draw[thick,rounded corners=0.5cm] (0.3,0.25) rectangle (1.6,2.35);\foreach \a in {60,75,90,105,120} \draw (0.95,1.0)++(\a:1.0) -- ++(\a:0.2);\foreach \a in {240,255,270,285,300} \draw (0.95,1.6)++(\a:1.0) -- ++(\a:0.2);\draw[thick,-latex] (0.95,0.55) -- (0.95,2.2);\fill (0.95,1.52) -- (1.03,1.4) -- (0.95,1.28) -- (0.87,1.4) -- cycle;\draw[thick] (4.5,1.35) rectangle (6.1,1.5);\node at (4.5,1.0) {\sffamily\bfseries N};\node at (6.1,1.0) {\sffamily\bfseries S};\end{tikzpicture}}\smallskip} zu benutzen war, eine bewegliche Nadel (über einen Gradbogen spielend) mit dem einwirkenden Stabe auf Einem Brett zu haben, letztern so zu legen, dass er rechtwinklich gegen denjenigen Radius des Gradbogens liegt, mit dem die Richtung der Nadel coincidirte, \textls[120]{ehe} der Stab hingelegt war, und dann das Ganze zu drehen bis die Nadel wieder auf denselben Punkt kommt. Die Drehung des Bretts muss gemessen werden, und man findet leicht Mittel, solches auf \(1'\) genau zu thun. Offenbar braucht auch kein Gradbogen sondern nur ein Index da zu sein. Man verdoppelt die Genauigkeit, wenn man den Stab in zwei entgegengesetzten Lagen auflegt (\(N\) u[nd] \(S\) vertauscht), wo man sich dann um die Stellung des Bretts, bei welcher die Nadel mit dem Index ohne Zuziehung des Stabs coincidirt, gar nicht zu bekümmern braucht; man vervierfacht die Genauigkeit, wenn man anstatt Eines Stabes zwei anwendet:
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm]
\node at (0,1.3) {\small 1.};
\node at (-1.9,0) {\(N\)};\node at (-0.5,0) {\(S\)};\node at (0.5,0) {\(N\)};\node at (1.9,0) {\(S\)};
\draw[dashed] (-1.7,0.2) -- (-0.7,0.2);\draw[dashed] (0.7,0.2) -- (1.7,0.2);
\draw[dashed] (0,-0.15) -- (0,0.55);\draw[-latex] (0,0.55) -- (0,0.9);
\draw (2.57,-0.35) -- (2.57,1.5);\draw (2.63,-0.35) -- (2.63,1.5);
\begin{scope}[xshift=5.2cm]
\node at (0,1.3) {\small 2.};
\node at (-1.9,0) {\(S\)};\node at (-0.5,0) {\(N\)};\node at (0.5,0) {\(S\)};\node at (1.9,0) {\(N\)};
\draw[dashed] (-1.7,0.2) -- (-0.7,0.2);\draw[dashed] (0.7,0.2) -- (1.7,0.2);
\draw[dashed] (0,-0.05) -- (0,0.55);\draw[-latex] (0,0.55) -- (0,0.9);
\end{scope}
\end{tikzpicture}
\end{center}
\noindent und man \textls[120]{versechsfacht} sie, wenn man vier Stäbe gebraucht:
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm]
\node at (0,2.4) {\small 1.};
\node at (-0.9,1.6) {\(S\)};\node at (0.9,1.6) {\(N\)};\draw[dashed] (-0.7,1.6) -- (0.7,1.6);
\node at (-2.1,0) {\(N\)};\node at (-0.6,0) {\(S\)};\node at (0.6,0) {\(N\)};\node at (2.1,0) {\(S\)};
\draw[dashed] (-1.9,0.2) -- (-0.8,0.2);\draw[dashed] (0.8,0.2) -- (1.9,0.2);
\draw (0,-0.3) -- (0,0.4);\draw[-latex] (0,0.4) -- (0,0.85);
\node at (-0.9,-1.2) {\(S\)};\node at (0.9,-1.2) {\(N\)};\draw (-0.7,-1.2) -- (0.7,-1.2);
\draw (2.77,-1.5) -- (2.77,2.6);\draw (2.83,-1.5) -- (2.83,2.6);
\begin{scope}[xshift=5.6cm]
\node at (0,2.4) {\small 2.};
\node at (-0.9,1.6) {\(N\)};\node at (0.9,1.6) {\(S\)};\draw[dashed] (-0.7,1.6) -- (0.7,1.6);
\node at (-2.1,0) {\(S\)};\node at (-0.6,0) {\(N\)};\node at (0.6,0) {\(S\)};\node at (2.1,0) {\(N\)};
\draw[dashed] (-1.9,0.2) -- (-0.8,0.2);\draw[dashed] (0.8,0.2) -- (1.9,0.2);
\draw[dashed] (0,-0.3) -- (0,0.15);\draw[-latex] (0,0.45) -- (0,0.85);
\node at (-0.9,-1.2) {\(N\)};\node at (0.9,-1.2) {\(S\)};\draw (-0.7,-1.2) -- (0.7,-1.2);
\end{scope}
\end{tikzpicture}
\end{center}
\noindent nemlich in gleichen Entfernungen wirkt ein südlich oder nördlich liegender Stab nur halb soviel als ein in Ost oder West liegender.

Die Versuche sind in verschiedenen Distanzen gemacht, die aber immer
\clearpage\SourceLeaf{152}\HistoricalHead{143}{R}{GAUSS AN CHRISTOPHER HANSTEEN.}
\noindent ein bedeutendes Vielfache der Längen der Nadel u[nd] der Stäbe sein müssen, und wobei die Wirkung\SourceUncertain{,}{.} ganz comme il faut\SourceUncertain{,}{.} dem Cubus der Entfernung verkehrt proportional wird.

Indessen habe ich jetzt die Sache etwas anders eingerichtet. Allein da meine Versuche bisher nur vorläufige sind, so behalte ich mir eine nähere Anzeige auf einen spätern Brief vor. Doch geben auch diese vorläufigen Versuche ein Resultat\SourceUncertain{,}{.} das ich schon als sehr genähert betrachte\SourceUncertain{,}{.} nemlich Intensität des horizontalen Erdmagnetismus in Göttingen \(=\frac{1}{55}\), wenn man 1 Milligramm, 1 Millimeter und die Schwere in Göttingen als Einheit nimmt. Ich habe Ursache zu glauben, dass der Nenner 55 schwerlich mehr als eine Einheit ungewiss ist zwei Versuche mit ganz verschiedenen Nadeln gaben der Eine 54, der andere 56\begingroup\GaussNewcommand{\thefootnote}{*}\footnotemark\GaussNewcommand{\thefootnote}{*)}\footnotetext{Eine grosse Menge anderer vorläufiger Versuche mit weniger vollkommnen Einrichtungen und Nadeln von den allerungleichsten Dimensionen, gaben immer nur wenige Einheiten anders.}\endgroup, auch sind noch nicht alle kleinen Correctionen z. B. wegen der Torsion des Fadens, mit in Rechnung genommen, obgleich ich die Elemente dazu habe; denn wie gesagt, diese Versuche, die bei einer wenig soliden Aufstellung gemacht sind, nur um meine erste Neugierde zu befriedigen, werden künftig ganz cassirt, und ich hoffe mit Zuversicht, dann eine \textls[120]{viel} grössere Genauigkeit zu erhalten. Von H[errn] \textsc{Riessers}[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Gemeint ist wohl \textsc{Peter Riess}, siehe \textsc{L. Moser} und \textsc{P. Riess}, \textit{Über die Messung der Intensität des tellurischen Magnetismus}, \textsc{Poggendorffs} Annalen 18, 1830, S. 226.]}\endgroup] Zahlen in Berlin weicht dies toto coelo ab, und H[errn] \textsc{Ermanns}[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{\textsc{Paul Erman}, \textit{Über die magnetischen Verhältnisse der Gegend von Berlin}, Abhandlungen der k. Akademie d. Wiss. zu Berlin für 1828, 1831, S. 97 ff.]}\endgroup] Zahl gibt, auf meine Einheiten reducirt, einen Nenner, der fast um die Hälfte grösser ist.

Den Tadel, der gegen die Zulässigkeit Ihrer Annäherung in den Göttingischen Anzeigen gemacht ist, finde ich unpassend (der Verf[asser] jener Re[cension] ist leicht zu erkennen). Dagegen aber möchte ich die Zulässigkeit Ihrer Voraussetzung über die Vertheilung des Magnetismus in der Nadel (\(\varphi x=xx\)) bestreiten. \textsc{Coulombs} Versuche geben eine Art logarithmischer Linien. Allein ich glaube nicht, dass man in allen Nadeln einerlei Vertheilung annehmen darf, auch wenn man sie auf gleiche Art gestrichen hat, und
\clearpage\SourceLeaf{153}\HistoricalHead{144}{L}{VARIA.}
\noindent halte für unumgänglich nöthig, jedes Verfahren von der Kenntnis der Vertheilung so viel möglich unabhängig zu machen. Damit ist nun übrigens auch von selbst die Richtigkeit Ihrer Bemerkung über \textsc{Biots} Verfahren, aus \textsc{Coulombs} Versuchen das Gesetz \(\frac{1}{rr}\) zu deduciren, anerkannt.

Ich möchte wohl wissen, wo die Originalangabe Ihrer Bestimmung der thermometrischen Correction, die verschiedentlich z. B. von \textsc{Quetelet} gebraucht wird, und die ich nicht habe auffinden können, steht[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Siehe \textsc{Chr. Hansteen}, \textit{Über Beobachtungen der magnetischen Intensität bei Berücksichtigung der Temperatur, sowie über den Einfluss des Nordlichtes auf die Magnetnadel,} \textsc{Poggendorffs} Annalen 9, 1827, S. 161.]}\endgroup]. Ich habe mir vorgesetzt, auch hierüber künftig Versuche zu machen, was ich eben auf den Winter verspare, wo man sich leichter grosse Temperaturverschiedenheiten verschaffen kann. Ich werde dann immer wenigstens zwei Nadeln gleichzeitig, die eine in einem warmen, die andere in einem kalten Locale schwingen lassen, und sie nachher umtauschen. Nur so, deucht mir, kann man die stündlichen Variationen (die bei meinen Versuchen ganz unabhängig von Temperaturänderungen auf das deutlichste hervortreten) von dem Einflusse der Temperatur trennen.

Sehr würde mich freuen, von Ihnen die im Anfang dieses Briefes angezeigten Mittheilungen zu erhalten. Ich möchte Ihnen aber zugleich anheim geben, ob es nicht gut wäre, von Zeit zu Zeit, etwa alle 5 oder 10 Jahre, gleichsam neue Ausgaben von den Tafeln zu geben, die wie in Ihrem Werke den Zustand unserer Kenntnisse von den zuverlässigsten Bestimmungen der 3 magnetischen Elemente darlegen, ungefähr so, wie alle Jahr in der Conn[aissance] des T[ems] ein Verzeichniss der geographischen Positionen gegeben wird.

Ich schliesse mit dem Ausdruck meiner aufrichtigsten Hochachtung und Ergebenheit
\begin{flushright}C. F. \textsc{Gauss}.\qquad\end{flushright}
\clearpage\endgroup

%% ---- begin parts/varia_27_harding_154a.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{154}\HistoricalHead{145}{R}{GAUSS AN HARDING UND AN J. G. REPSOLD.}\HistoricalFoot{XII.}{19}
\pdfbookmark[0]{27. Gauss an Carl Ludwig Harding.}{orig-div-varia_27_harding_154a-0}\hypertarget{orig-div-varia_27_harding_154a-0}{}\zlabel{orig-div-varia_27_harding_154a-0}\begin{center}\textbf{27. Gauss an Carl Ludwig Harding.}\end{center}
\begin{flushright}Braunschweig, 28. November 1806.\end{flushright}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent Wie gross setzen Sie die \textls[120]{Declination} der Magnetnadel zu Göttingen? Können Sie mir nicht die Declinationen für diejenigen Örter nachweisen, für die H[err] \textsc{von Humboldt} im Nov[emberheft] der M[onatlichen] C[orrespondenz] die Inclinationen gibt? Oder auch für einige von denen, wofür \textsc{Humboldt} im IV. Bande der A[llgemeinen] G[eographischen] E[phemeriden] die Inclination angab? Declination und Inclination \textls[120]{zugleich} für eine beträchtliche Anzahl von Örtern auf sehr verschiednen Punkten der Erde, z. B. dem Kap, Batavia, in Südamerika, dem Südmeere\SourceUncertain{,}{.} Nordamerika u[nd] Egypten würden für mich einen ungemein grossen Werth haben. Ich wünschte, dass jemand aus den vielen in den neuesten Zeiten gemachten Reisen Beobachtungen dieser Art in einem eignen Werke sammelte. Ich glaube, in diesem Felde werden sich noch höchst interessante Resultate ziehen lassen, die bisher noch ganz im Dunkeln liegen. Sobald die Göttingische Bibliothek die kleine v[on] \textsc{Humboldt} angekündigte Schrift erhält, werden Sie mich sehr durch eine Mittheilung der darin enthaltenen numerischen Resultate verpflichten.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .

\begin{center}\rule{2em}{0.4pt}\end{center}
\bigskip
\clearpage\endgroup

%% ---- begin parts/varia_28_repsold_154b_157.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{orig-native-154b}{}\HistoricalHead{145}{R}{GAUSS AN HARDING UND AN J. G. REPSOLD.}
\pdfbookmark[0]{28. Zwei Briefe von Gauss an Johann Georg Repsold in Hamburg.}{orig-div-varia_28_repsold_154b_157-0}\hypertarget{orig-div-varia_28_repsold_154b_157-0}{}\zlabel{orig-div-varia_28_repsold_154b_157-0}\begin{center}\textbf{28. Zwei Briefe von Gauss an Johann Georg Repsold in Hamburg}\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vergl. die Briefstellen \textsc{Gauss} an \textsc{Schumacher} Werke XI, 1, S. 145—149.]}\endgroup.\end{center}
\begin{center}[1.]\end{center}
\begin{flushright}Braunschweig, den 30. Sept. 1807.\end{flushright}
\indent Auf Veranlassung eines Schreibens von Ihrem Herrn Onkel[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Cand. theol. G. C. \textsc{Böhmer}, ein Bruder von \textsc{Repsolds} Mutter, der mit \textsc{Gauss} bekannt war. Vgl. \textsc{Joh. A. Repsold}, \textit{Vermehrte Nachrichten über die Familie Repsold u.\,s.\,w.} 2. Ausgabe, Hamburg, 1915.]}\endgroup] habe ich den \textsc{Klügel}schen Aufsatz über die Dimensionen eines Doppelobjectivs in \textsc{Hindenburgs} Archiv[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{G. S. \textsc{Klügel}, \textit{Angabe eines Doppelobjectivs, das von aller Zerstreuung der Strahlen frey ist,} Archiv der r. u. a. Mathematik, 6. Heft, 1797, S. 141—161.}\endgroup] durchgesehen: diesen Zweig der Mathematik habe ich
\clearpage\SourceLeaf{155}\HistoricalHead{146}{L}{VARIA.}
\noindent zwar bisher noch zu keiner Hauptbeschäftigung gemacht, und mancherlei meine Zeit jetzt beschränkende Arbeiten verbieten mir, in diesem Augenblick tief in diesen Gegenstand einzugehen, indessen glaube ich doch Ihre Fragen, mein theuerster Herr \textsc{Repsold}, ziemlich befriedigend beantworten zu können.

\textls[120]{Erstlich} wenn die Dicke des vorhandnen Glases zu den von \textsc{Klügel} vorgeschriebnen Dimensionen nicht zureicht, so kann man allenfalls die Linsen so viel dünner schleifen\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Wovon denn freilich die natürliche Folge ist, daß die Convexlinse eine verhältnissmässig kleinere Öffnung erhält.}\endgroup{} und übrigens die Dimensionen der Krümmungen beibehalten. \textsc{Klügel} erklärt selbst S. 154, dass dadurch kein sehr bedeutender Fehler entstehen könne. Um aber nichts zu wünschen übrig zu lassen, habe ich für dünnere Linsen die Dimensionen eines Objectivs berechnet, von dem ich versichern kann, dass es völlig so gut ist als das von \textsc{Klügel} angegebne und \textls[120]{in der Voraussetzung dass die Zerstreuungskräfte der beiden Glasarten den S. 151 angegebnen Datis entsprechen}, sowohl die Abweichung wegen der Farben als die wegen der Gestalt vollkommen hebt.

\medskip
\noindent\hspace*{1.5em}\begin{tabular}{@{}p{24em}@{\quad}r@{\ }l@{}}
Brennweite der Doppelobjektivs von der hintern Fläche & & \\
\hspace*{6em}an gerechnet \hfill .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ . & 31938 & Theile\\
Brennweite des Convexglases \hfill .\ .\ .\ .\ .\ .\ .\ .\ .\ . & 9962 & \\
Brennweite des Concavglases \hfill .\ .\ .\ .\ .\ .\ .\ .\ .\ . & & \\
Halbmesser der Vorderfläche beim Convexglase \hfill .\ .\ .\ . & 6943 & \\
\hspace*{11em}Hinterfläche \hfill .\ .\ .\ .\ .\ .\ .\ .\ .\ . & 22712 & \\
Halbmesser der Vorderfläche beim Concavglase \hfill .\ .\ .\ . & 14938 & \\
\hspace*{11em}Hinterfläche \hfill .\ .\ .\ .\ .\ .\ .\ .\ .\ . & 18709 & \\
Dicke des Convexglases \hfill .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ . & 100 & \\
Ganze Öffnung des Convexglases \hfill .\ .\ .\ .\ .\ .\ .\ .\ . & 2055 & \\
Dicke des Concavglases (in der Axe) \hfill .\ .\ .\ .\ .\ .\ . & 35 & \\
Distanz der innern Flächen der beiden Gläser \hfill .\ .\ .\ . & 80 & \\
\end{tabular}
\medskip

Der Theorie nach muss dies Glas für 8 Fuss Brennweite eine wirkliche Öffnung von 5½ Zoll vollkommen vertragen. Schlimm ists nur, dass man schwerlich darauf rechnen kann, dass die Zerstreuungskräfte der beiden Glasarten vollkommen mit den vorausgesetzten Zahlen übereinstimmen, und dass
\clearpage\SourceLeaf{156}\HistoricalHead{147}{R}{GAUSS AN J. G. REPSOLD.}\HistoricalFoot{}{19*}
\noindent man von der andern Seite die vorgeschriebnen Krümmungen nie aufs \textls[120]{allerschärfste} in der Praxis wird ausführen können. Gerade dieser Umstand aber gibt die Antwort

\indent auf Ihre \textls[120]{zweite} Frage. An sich ist allerdings keineswegs nothwendig, dass die beiden Gläser durch einen Zwischenraum getrennt sind. Allein die Absicht warum bei der Rechnung einer gelassen ist, geht dahin um einigen Spielraum zu gewinnen, so dass man durch Verringerung oder Vergrösserung der Distanz demjenigen durch Probiren nachhelfen könne, was an der Beschaffenheit der Glasarten und der Ausführung der verlangten Krümmungen etwa noch fehlen kann. Die Engländer leisten dieses Nachhelfen nicht durch Verschieben der Gläser, sondern dadurch, dass sie aus einer sehr grossen Menge von Linsen diejenige aussuchen, die den besten Effect thut. Könnten Sie mir einerseits die Brechungs- und Zerstreuungsverhältnisse Ihrer Glasarten haarscharf angeben und zweitens gewiss sein, die vorgeschriebnen Krümmungen eben so haarscharf auszuführen, so wäre es ein leichtes die Dimensionen zu dem besten Objectiv, wo die Linsen sich berühren, anzugeben. Allein bei den kleinen doch immer unvermeidlichen Unvollkommenheiten ist es dem, der nicht unter Hunderten von Linsen aussuchen kann, nothwendig, sich gleichsam den Rücken frei zu erhalten, um wenigstens durch eine kleine Verschiebung der beiden Linsen das gefehlte wieder einzubringen zu suchen. Ob übrigens nach Hrn. \textsc{Klügels} Vorschriften schon ein Glas ausgeführt ist, weiss ich nicht: aber gewiss glaube ich, dass man durch zweckmässige Benutzung der Theorie vor der \textls[120]{blossen} Empirie einen sichern Vorsprung müsste erhalten können.

\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent Mit ausgezeichne[te]r Achtung und unter vielen Empfehlungen an Ihren Herrn Onkel verharre ich
\begin{flushright}Ihr ergebenster\\ C. F. \textsc{Gauss}.\end{flushright}

\bigskip
\begin{center}[2.]\end{center}
\begin{flushright}Göttingen, den 2. September 1809.\end{flushright}
Mit vielem Vergnügen höre ich heute von Hrn. Dr. \textsc{Schumacher}, dass Sie, werthester Freund, mir bald über die Brechungs- und Zerstreuungsver-
\clearpage\SourceLeaf{157}\HistoricalHead{148}{L}{VARIA.}
\noindent hältnisse der beiden Glasarten die Resultate Ihrer eignen Versuche mittheilen wollen. Schon die mitgetheilten Dimensionen der zwei Fernrohre sind mir schätzbar, obwohl sie noch nicht zureichend oder nicht durchgehends genau genug sind, um die Verhältnisse daraus rückwerts abzuleiten. Ich habe so eben aus der mitgetheilten Brennweite des Kronglases bei dem grössern Fernrohre (21 Zoll) die ohne Zweifel für die \textls[120]{mittlern} Strahlen gilt? das correspondirende Brechungsverhältniss abgeleitet und finde wie 1 : 1,4918, welches doch wohl etwas zu wenig ist. Allein eine kleine Abänderung in der Brennweite ändert hier schon viel, und das Verhältniss würde schon merklich stärker ausfallen, wenn wie ich vermuthe jene Brennnweite etwa einen halben Zoll kleiner wäre. Es wäre also schon von Werth, wenn Sie die Brennweite sowohl des Convexglases für sich (die 21 Zoll) als die Brennweite des ganzen Objectivs (61 Zoll) nicht in runden Zollen, sondern in Theilen von Zollen bestimmen wollten, und allenfalls nach \textsc{Jeaurats}[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{E. S. \textsc{Jeaurat}, \textit{Détermination de la réfraction et de la dispersion des rayons dans le crown-glass et le verre de Venise et dans le flint-glass ou cristal blanc d'Angleterre etc.,} Histoire de l'Académie royal des sciences, Paris 1770, S. 461 ff.]}\endgroup] Manier zugleich für beide Fälle untersuchten, was erfolgte, wenn Sie nahe an der Stelle des Bildes durch ein vorgehaltnes rothes und ein violettes Blendglas die übrigen Strahlen separirten. Alsdann werde ich mit Vergnügen untersuchen, in wie fern bei der daraus folgenden Beschaffenheit der Gläser, das Objectivglas etwa noch vollkommner eingerichtet werden könnte und zweitens, wie es zu berechnen sei, damit das Concavglas die möglich kleinste Dicke erhalte. Sicherer wäre es freilich, an Ihrem eignen Glasvorrathe erst Versuche zu machen, weil doch vielleicht ein kleiner Unterschied Statt haben könnte. Die Brennweiten bitte ich immer so anzugeben, wie sie von der \textls[120]{nächsten} Glasfläche gemessen werden.

\medskip
\noindent .\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\par
\medskip
\noindent\hspace*{4em}Mit grösster Achtung und Ergebenheit\par
\noindent\hspace*{.62\textwidth}Ihr\par
\noindent\hfill gehorsamster Diener\hspace*{2em}\par
\noindent\hfill C. F. \textsc{Gauss}.\hspace*{5em}\par

\bigskip
\begin{center}\rule{.3\textwidth}{.4pt}\end{center}
\clearpage\endgroup

%% ---- begin parts/varia_29_kellner_158_160a.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{158}\HistoricalHead{149}{R}{ÜBER KELLNERS OKULAR.}
\pdfbookmark[0]{29. Urteil über Kellners orthoskopisches Okular.}{orig-div-varia_29_kellner_158_160a-0}\hypertarget{orig-div-varia_29_kellner_158_160a-0}{}\zlabel{orig-div-varia_29_kellner_158_160a-0}\begin{center}\textbf{\large 29. Urteil über Kellners orthoskopisches Okular.}\end{center}

\begin{center}[1.]\end{center}
\begin{center}\rule{.75\textwidth}{.4pt}\\[2pt]
{\small [Handschriftliche Bemerkung von \textsc{Gauss} auf dem Briefe von \textsc{Carl Kellner},\\ Wetzlar, den 14. Januar 1850.]}\\[-2pt]
\rule{.75\textwidth}{.4pt}\end{center}
\begin{center}Am \textsc{Merz}schen Fernrohr ist diess Ocular bei der Stellung 79 anzubringen.\\ Gesichtsfeld \(27'\,30''\).\end{center}

\bigskip
\begin{center}[2.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, den 22. Februar 1850.\end{center}
\begin{center}{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher}, VI, Altona 1865, S. 67. 68.]}\\[-2pt]
\rule{.75\textwidth}{.4pt}\end{center}
\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ Wegen \textsc{Kellners} Ocular haben Sie mir nicht geantwortet[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Siehe den Brief von \textsc{Gauss} an \textsc{Schumacher} vom 5. Februar 1850, \textit{Briefwechsel} VI, S. 59; vergl. auch ebenda SS. 73, 80---83.]}\endgroup]. Ich habe eines, was recht gute Dienste leistet; am \textsc{Merz}schen Fernrohr 96-mal vergrössert. Das Gesichtsfeld hat 27\textonehalf{} Min[uten] Durchmesser und ist ziemlich in der ganzen Ausdehnung gleich deutlich. Das \textsc{Merz}sche Ocular von dieser Vergrösserung hat nur 18 Min. 25 Sec. Durchmesser. Wahrscheinlich wird letzteres bei einem 1\textonehalf-mal weiteren Gesichtsfelde gegen den Rand zu merklich undeutlicher werden.

\bigskip
\begin{center}[3.]\end{center}
\begin{center}\textsc{Carl Kellner} an \textsc{Gauss}.\quad Wetzlar, den 12. März 1850.\end{center}
\noindent\hspace*{\parindent}\{.\ .\ .\ .\ .\ Wie Ihnen bekannt sein wird, erscheint in Giessen ein \textit{Jahresbericht über die Fortschritte der Chemie}, \textit{Physik usw.} Der Professer der Mathematik daselbst, Dr. [\textsc{Friedrich Georg Carl}] \textsc{Zamminer}, der auch die Optik vorträgt, interessirt sich sehr für meine Arbeiten und will als Mitarbeiter obigen Jahresberichts mein Ocular in demselben anführen. Weil aber in dieser Sache nur das Urtheil grosser Astronomen Gewicht hat, so würde ich
\clearpage\SourceLeaf{159}\HistoricalHead{150}{L}{VARIA.}
\noindent Ihnen zum grössten Danke verpflichtet sein, wenn Sie mir Ihr Urtheil, soweit Sie es bis jetzt gefällt haben, gütigst mittheilen wollten. . . . . .\}

\bigskip\Needspace{8\baselineskip}
\begin{center}[4.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Kellner}.\quad Göttingen, zwischen dem 14. und 17. März 1850.\end{center}
\begin{center}\small [Jahresbericht über die Fortschritte der .\,.\,. Chemie, Physik, Mineralogie und Geologie .\,.\,.\\ herausgegeben von \textsc{Justus Liebig} und \textsc{Hermann Kopp}. Für 1849. Giessen 1850. S. 134.]\end{center}
\noindent\hspace*{\parindent}. \ . . . Das Ocular vergrössert, an das \textsc{Merz}sche Fernrohr angebracht, 96\,mal und steht daher in dieser Beziehung ganz einem der vorhandenen \textsc{Merz}schen Oculare gleich. In der Deutlichkeit und Farblosigkeit des Bildes habe ich keine entschiedene Ungleichheit bemerken können. Aber Ihr Ocular hat ein Gesichtsfeld von \(27'\,36''\) Durchmesser, das \textsc{Merz}sche nur \(18'\,25''\). Es ist mithin die Fläche des Gesichtsfeldes bei Ihrem Ocular mehr als doppelt so gross, als unter gleicher Vergrösserung bei dem \textsc{Merz}schen. Die Deutlichkeit des Sehens ist bei Ihrem Ocular bis zum Rande des Gesichtsfeldes, wenn nicht ganz, doch gewiss fast gleich gut. . . . . .

\bigskip\Needspace{8\baselineskip}
\begin{center}[5.]\end{center}
\begin{center}\textsc{Carl Kellner} an \textsc{Gauss}.\quad Wetzlar den 19. März 1850.\end{center}
\noindent\hspace*{\parindent}\{. . . . . Aus Ihrem mir sehr werthen Briefe, womit ich dieser Tage beehrt wurde, habe ich mit Freude ersehen, dass Sie mit den Leistungen des orthosk[opischen] Okulars wohl zufrieden sind. . . . Ihrem schwerwiegenden Rathe zufolge, hätte ich besser gethan, wenn ich die Berechnung meiner Okulare offen vorgelegt hätte. . . . .

Die gewünschte Quittung folgt einliegend.\}

\bigskip\Needspace{8\baselineskip}
\begin{center}[6.]\end{center}
\begin{center}\textsc{Carl Kellner} an \textsc{Gauss}.\quad Wetzlar, den 13. Mai 1850.\end{center}
\noindent\hspace*{\parindent}\{. . . . . Den richtigen Empfang der acht Thaler ergebenst anzeigend, verfehle ich nicht, . . . nochmals meinen innigsten Dank abzustatten. . . . und
\clearpage\SourceLeaf{160}\HistoricalHead{151}{R}{DAS GAUSSSCHE OBJEKTIV.}
\noindent ich erfülle mit Vergnügen Ihren Wunsch, Ihnen Aufschluss über das Zusammenleimen der Linse zu geben.\ .\ .\ .\ .\}

\bigskip\bigskip
\begin{center}BEMERKUNG.\end{center}
{\small Über das in Rede stehende Okular vergl. \textit{Das orthoscopische Ocular usw., eine verbesserte Construction der Objectivgläser, nebst Anleitung zu richtiger Beurtheilung und Behandlung optischer Instrumente} von C. \textsc{Kellner}, Optiker in Wetzlar; mit einem Anhang von M. \textsc{Hensoldt} .\ .\ ., Braunschweig 1849. --- Im \textsc{Gauss}archiv befinden sich die oben erwähnten vier Briefe \textsc{Kellners} an \textsc{Gauss}. --- Die Handschriften der Briefe von \textsc{Gauss} an \textsc{Kellner} haben sich trotz dankenswerter Bemühungen des Chefs der Firma E. \textsc{Leitz} in Wetzlar --- der Nachfolgerin C. \textsc{Kellners} --- weder bei der Firma, noch bei den Nachkommen \textsc{Kellners} auffinden lassen; wir mussten uns daher damit begnügen, den bereits veröffentlichten Auszug [4.] und einige Stellen der Briefe von \textsc{Kellner}, in denen von dem Inhalt der \textsc{Gauss}schen Briefe die Rede ist, wiederzugeben.\hfill\textsc{Schlesinger}.\par}

\bigskip
\begin{center}\rule{.15\textwidth}{.4pt}\end{center}
\bigskip\bigskip
\clearpage\endgroup

%% ---- begin parts/varia_30_steinheil_objektiv_160b_161.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{orig-native-160b}{}\HistoricalHead{151}{R}{DAS GAUSSSCHE OBJEKTIV.}
\pdfbookmark[0]{30. Schreiben des Herrn Ministerialraths v. Steinheil an den Herausgeber [der Astronomischen Nachrichten].}{orig-div-varia_30_steinheil_objektiv_160b_161-0}\hypertarget{orig-div-varia_30_steinheil_objektiv_160b_161-0}{}\zlabel{orig-div-varia_30_steinheil_objektiv_160b_161-0}\begin{center}\textbf{\large 30. Schreiben des Herrn Ministerialraths v. Steinheil\\ an den Herausgeber [der Astronomischen Nachrichten].}\end{center}
\begin{center}\rule{.42\textwidth}{.4pt}\\[2pt]
{\small Astronomische Nachrichten, Bd. 53, 1860, Spalte 305.}\\[-2pt]
\rule{.42\textwidth}{.4pt}\end{center}

\begingroup\GaussNewcommand{\thefootnote}{*)}%
\{Das neue (nahezu \textsc{Gauss}ische\footnotemark) Objektiv \(\genfrac{}{}{0pt}{}{36'''}{46''}\) ist fertig und verglichen. Es ist entschieden achromatischer und schärfer als irgend ein \textsc{Fraunhofer}. Auch das Gesichtsfeld ist wenigstens ebenso gut, als bei \textsc{Fraunhofers} Construction. Die secundären Farben scheinen mir dünner, durchsichtiger. Ein künstlicher Stern (Sonnenreflex auf Stahlkugel \(9'''\) Durchm[esser] und \(60'\) Abstand) erscheint auf schwärzerem Grunde umgeben mit ganz feinen Lichtringchen. Es erträgt gut eine 300malige Vergrösserung. Ich habe das Sonnenbild durch ein Prisma zerlegt und das Bild successive in allen Farben auf der Stahlkugel reflectirt. Zum deutlichsten Sehen ist keine Ocular-Verstellung erforderlich (eine Verstellung von \(0\overset{\prime\prime\prime}{,}02\) ist bemerklich). Ebenso behauptet das Ocular seine Stellung, wenn man bis auf 1 Zoll Öffnung diaphragmirt und excentrisch bis zum Rande des Objectivs mit der freien Öffnung fortwirkt. Es sind daher
\footnotetext{S. \textsc{Bohnenbergers} Zeitschr. f. Astron. 4. Bd. XXX, p. 345---351 [vgl. Werke V, S. 504.]}\endgroup
\clearpage\SourceLeaf{161}\HistoricalHead{152}{L}{VARIA.}
\noindent Farben erster Ordnung und Kugelgestalt streng gehoben. Eine ringförmige Objectiv-Öffnung erträgt es ebensowenig, als der \textsc{Fraunhofer}. Offenbar ist Beugung des zerlegten Lichtes Ursache. Die Erscheinung verdient aber noch besonders studirt zu werden.

Ich konnte mir nicht versagen, Ihnen vorläufig diese Notiz zu geben, da es mir eine überaus grosse Freude macht, eine Arbeit von \textsc{Gauss}, die bisher nicht verstanden und verkannt war, zur vollen Geltung zu bringen, woran ich nach dem vorliegenden Erfolge nicht mehr zweifeln kann.

Dieser erste Versuch zeigt, dass man das \textsc{Gauss}ische Objectiv ohne Abweichung für die Zwischenstrahlen (\SourceUncertain{\(\frac{3}{4}\)}{\(\frac{3}{4}\) or \(\frac{3}{8}\) or \(\frac{7}{8}\)} der Öffnung herstellen kann. Da nun hier der mittlere und der farbige Strahl über die ganze Öffnung beisammen liegen\SourceUncertain{,}{.} die Zwischenabweichung aber auch noch gehoben werden könnte, wenn sie viel grösser wäre, so bin ich der festen Meinung, dass es gelingen wird, das neue Objectiv mit weit grösserer Öffnung als das \textsc{Fraunhofer}'sche herzustellen, und ich habe deshalb ein zweites in Arbeit, welches 54 Linien Öffnung und nur 48 Zoll Brennweite bekömmt. Gelingt auch dieses, dann ist für die Dioptrik viel gewonnen. Dann werden wir alle grossen Objective so construiren müssen, auch schon wegen der Durchbiegung in verschiedenen Lagen, die hier wegen der starken Krümmung (\(g'={}^{1}\!/_{10}\) Brennweite) fast ganz unschädlich wird.

Ergänzend zu meiner letzten Mittheilung über Reflexe, habe ich noch beizufügen, dass eine Glaskugel ein Ocular bildet, welches \textls[120]{ganz frei} ist von Reflexen. Natürlich sind aber dabei die andern Bedingungen nicht erfüllt. Indessen zeigt die Kugel als Ocular in der Mitte des Gesichtsfeldes sehr scharf, so dass sie besonders bei starken Vergrösserungen und für das Filarmicrometer gewiss mit Vortheil angewendet werden kann.

\noindent\hspace*{\parindent}München, 1860 Mai 20.\hfill C. A. \textsc{Steinheil}.\}
\clearpage\endgroup

%% ---- begin parts/varia_31_repsold_normalpfunde_162_164.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{162}\HistoricalHead{153}{R}{GAUSS AN A. UND G. REPSOLD.}\HistoricalFoot{XII.}{20}
\vspace*{3\baselineskip}
\pdfbookmark[0]{31. Ein Brief von Gauss an Adolf und Georg Repsold in Hamburg.}{orig-div-varia_31_repsold_normalpfunde_162_164-0}\hypertarget{orig-div-varia_31_repsold_normalpfunde_162_164-0}{}\zlabel{orig-div-varia_31_repsold_normalpfunde_162_164-0}\begin{center}\textbf{31. Ein Brief von Gauss an Adolf und Georg Repsold in Hamburg.}\end{center}
\begin{flushright}Göttingen, den 23. September 1836.\end{flushright}
\noindent\hspace*{8em}Ewr. Wohlgeboren\par
beeile ich mich anzuzeigen, dass das Hannoversche Pfund des Herrn Etatsrath \textsc{Schumacher}, welches Sie in dessen Auftrag hieher geschickt haben, wohlbehalten angekommen ist. Da unter allen meinen Gabeln, deren ich eine ziemliche Anzahl habe, keine für den Hals dieses Gewichts weit genug war, und Hr. \textsc{Meierstein} von einer Reise, auf der er begriffen ist, erst in ein Paar Tagen zurückkommen wird, so habe ich nur Einen Wägungsversuch einstweilen gemacht, wobei ich das Gewicht mit Handschuhen aufsetzte. Nach diesem vorläufigen Versuche war dieses Gewicht gegen 3 Milligramm leichter, als dasjenige preussische Pfund, welches ich aus Berlin erhalten habe. Da jedoch nach Hrn. Etatsrath \textsc{Schumachers} Angabe das specifische Gewicht jenes Pfundes bedeutend geringer ist, als nach meiner eignen Abwägung im Wasser das des letztern, und nach einem Überschlage jenes in der Luft etwa \(2\frac{1}{2}\) Milligramme mehr verlieren muss als letzteres, so würde (so viel man aus einer einmaligen nicht unter günstigen Umständen gemachten Abwägung schliessen darf\SourceUncertain{,}{)} das wahre (im Vacuum gedachte) Gewicht des von Ihnen verfertigten Pfundes kaum \(\frac{1}{2}\) Milligramm von dem wahren Gewicht des aus Berlin erhaltenen differiren. Ich bin in der That neugierig, zu erfahren, nach was für einem Standard Sie jenes Pfund dargestellt und wie Sie haben justiren können, ohne dass an dem so überaus eleganten Kunstwerke eine Spur davon zu erkennen ist.

Was dann die von Ihnen schon vor einigen Monaten übersandte Wage betrifft, so habe ich es zwar höchst dankbar erkannt, dass Ihre überaus grosse Güte es mir überliess, ob ich sie käuflich oder borgweise annehmen wollte, und ich hätte Ihnen allerdings meinen Dank dafür sogleich selbst bezeugen sollen. Dass ich zuvörderst erst Hrn. Etatsrath \textsc{Schumacher} damit beauftragte, wollen Sie gütigst mit der Verlegenheit entschuldigen, die daraus entsprang, dass ich damals ausser Stande war, wegen jener Alternative eine bestimmte
\clearpage\SourceLeaf{163}\HistoricalHead{154}{L}{VARIA.}
\noindent Erklärung abzugeben. Das Geschäft wobei ich die Wage brauche (in gar keinem Zusammenhange mit meiner Stelle als Professor oder Director der Sternwarte) und die Fonds, woraus die Kosten bestritten werden müssen, relevirt von einem ganz andern Ministerium, mit dem ich sogar nicht einmal direct, sondern nur durch Vermittlung einer Commission communicire. Da ich nun aber einerseits Ihre grosse Güte nicht missbrauchen wollte, und auch andererseits mir \textls[120]{einige} (ich weiss freilich noch nicht, ob gegründete?) Hoffnung mache, dass nach Vollendung des Geschäfts die Wage der Sternwarte geschenkt werden könnte, die nur eine (ohne Vergleich schlechtere) von \textsc{Rumpf} besitzt, so habe ich mir die Autorisation ausgewirkt\SourceUncertain{,}{.} Ihre Wage käuflich zu behalten, und bitte in dieser Beziehung, dass Sie mir den Preis unter Anfügung der Kosten für die zwei Halbkilogramme, welche Sie durch Vermittlung des Hrn. Etatsrath \textsc{Schumacher} für mich anzufertigen die Güte haben, melden, oder durch Hrn. Et[ats]r[ath] \textsc{Sch[umacher]} demnächst anzeigen lassen.

Übrigens wird Ihnen Herr Etatsrath \textsc{Schumacher} gemeldet haben, dass nach meinen bisherigen Versuchen diese Wage eine Genauigkeit gibt, mit der ich auch völlig zufrieden sein kann, obgleich ich natürlich mir es gern gefallen lassen will, wenn Sie demnächst die Wage gegen eine andere umtauschen wollen. Bloss, auf dem Agatplättchen zeigt sich auf dem hintern Theile unter der Schneide ein schwacher Strich, vermuthlich dadurch entstanden, dass beim Transport der hintere Theil der Schneide aufgesessen hat. Ob die Harmonie der Wägungen, mit der ich wie gesagt auch jetzt völlig zufrieden sein kann, ohne diesen Strich noch grösser sein würde, wage ich nicht zu entscheiden.

\parshape 9 0pt \linewidth 0pt \linewidth 2.1cm \dimexpr\linewidth-2.1cm\relax 2.1cm \dimexpr\linewidth-2.1cm\relax 2.1cm \dimexpr\linewidth-2.1cm\relax 2.1cm \dimexpr\linewidth-2.1cm\relax 2.1cm \dimexpr\linewidth-2.1cm\relax 2.1cm \dimexpr\linewidth-2.1cm\relax 0pt \linewidth
\indent\begin{tikzpicture}[overlay,line width=0.9pt]\begin{scope}[shift={(0.49cm-\parindent,-2*\baselineskip-0.15cm)}]\draw (0.305,-2.03) -- (0,-1.29) -- (0,0) -- (0.85,0) -- (0.85,-0.44) -- (0.19,-0.44) -- (0.19,-1.26) -- (0.70,-2.07) arc[start angle=40,end angle=-226,radius=0.26] -- cycle;\draw (0.50,-2.24) circle (0.10);\node at (1.12,-2.28) {\large A};\end{scope}\end{tikzpicture}%
Bei einer neuen Wage würde ich nur bei Einer Kleinigkeit eine Abänderung wünschen, nemlich dass das Ohr \(A\) in dem Hakenförmigen Theil worin vermittelst eines \(S\) jede Wagschale hängt, \textls[120]{scharfe Kante} hätte, während diese Kanten jetzt abgerundet sind. Früher hatte ich zwar auch den Wunsch, dass die Arme des Wagebalckens eine feine Eintheilung hätten, um ein Laufgewichtchen anbringen zu können, dessen Moment sich dadurch scharf evaluiren lassen würde; allein ich lege gegenwärtig darauf eben keinen Werth mehr, nachdem ich durch Erfahrung mich überzeugt habe, dass ich mir durch Golddraht, wovon 37
\clearpage\SourceLeaf{164}\HistoricalHead{155}{R}{GAUSS AN A. UND G. REPSOLD.}\HistoricalFoot{}{20*}
\noindent engl[ische] Fuss ein Gramm wiegen, \textls[120]{kleine} Gewichtchen mit grösster Leichtigkeit und Zuverlässigkeit verschaffen kann.

Mit grosser Hochachtung habe ich die Ehre zu beharren

\begin{flushright}Ewr. Wohlgeboren\\ergebenster Diener\\C. F. \textsc{Gauss}.\end{flushright}

\bigskip
\begin{center}{\small BEMERKUNG.}\end{center}
{\small Der vorstehend (Nrn. 24---31) abgedruckten Auswahl von noch nicht veröffentlichten, physikalisch interessanten Teilen des Briefwechsels von \textsc{Gauss} reihen sich noch an: die im II. Bande der \textit{Correspondance de H. C. Örsted avec divers savants} publiée par M. C. \textsc{Harding}, Copenhague 1920, auf S. 347---353 wiedergegebenen Briefe von \textsc{Gauss} an \textsc{Örsted} vom 10. November 1834, 21. Januar 1835 und 6. Juli 1837, deren Handschriften in der Universitätsbibliothek zu Kopenhagen aufbewahrt werden, sowie die ebenda auf S. 623---631 abgedruckten Briefe von \textsc{Örsted} an \textsc{Gauss} vom 3. November und 23. Dezember 1834, 31. Januar, 17. April und 14. Juli 1835 sowie vom 2. Februar 1837, deren Handschriften sich im \textsc{Gauss}archiv befinden.\par}
\begin{flushright}{\small\textsc{Schlesinger}.}\end{flushright}

\vspace{6\baselineskip}
\begin{center}\rule{.35\textwidth}{.4pt}\end{center}
\clearpage\endgroup

%% ---- begin parts/varia_32_theoria_motus_165_172a.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{165}\NoSourceHead
\pdfbookmark[0]{32. Deutscher Entwurf der Einleitung zur Theoria motus corporum coelestium.}{orig-div-varia_32_theoria_motus_165_172a-0}\hypertarget{orig-div-varia_32_theoria_motus_165_172a-0}{}\zlabel{orig-div-varia_32_theoria_motus_165_172a-0}\begin{center}\textbf{32. Deutscher Entwurf der Einleitung zur Theoria motus corporum coelestium.}\end{center}
\begin{center}\textls[120]{Einleitung.}\end{center}
Nachdem \textsc{Kepler} die Gesetze entdeckt hatte, nach denen sich die Planeten um die Sonne bewegen, wusste sein fruchtbares Genie sich auch Mittel zu schaffen, um die Elemente der Bahnen der einzelnen Planeten zu bestimmen. \textsc{Tycho Brahe} hatte die Beobachtungskunst zu einer bis dahin unbekannten Vollkommenheit gebracht; er hatte alle Planeten eine lange Reihe von Jahren hindurch sorgfältig und anhaltend beobachtet, und aus diesem reichen Schatze von Erfahrungen durfte \textsc{Kepler} nur auswählen, was sein Scharfsinn zu seiner jedesmaligen Absicht am zweckmässigsten fand, wobei ihm überdiess die sehr genaue Kenntniss, die man von den mittlern Bewegungen der Planeten vermittelst der Beobachtungen der Alten bereits hatte, ungemein zu Statten kam.

So wie in den folgenden Zeiten die Beobachtuugen immer zahlreicher und immer vollkommner wurden, liessen sich die Planetenbahnen auch immer schärfer bestimmen. Diejenigen Astronomen, die sich nach \textsc{Kepler} damit beschäftigten, hatten dieselben oder noch grössere Vortheile zu Gebote. Sie brauchten nicht ganz unbekannte Elemente von Anfang auszumitteln, sondern nur schon ziemlich genau bekannte Elemente schärfer zu bestimmen, und zwar mit Hülfe von Beobachtungen, die sie, wie es ihnen am bequemsten war, auswählen konnten.

\textsc{Newton} entdeckte das Princip der allgemeinen Schwere, aus welchem a priori folgte, dass die Bewegungen \textls[120]{aller} Himmelskörper, insofern sie nur unter dem Einflusse der Sonne stehen, den \textsc{Kepler}schen Gesetzen, mit geringen Modificationen, unterworfen sein müssen. \textsc{Kepler} hatte gefunden, dass die Bahnen der Planeten Ellipsen sind, dass die Sonne in einem Brennpunkte
\clearpage\SourceLeaf{166}\HistoricalHead{157}{R}{EINLEITUNG ZUR THEORIA MOTUS.}
\noindent derselben stehe, dass die von einem Planeten um die Sonne beschriebenen Flächenräume im Verhältnisse der Zeiten stehen, endlich dass die Quadrate der Umlaufszeiten in verschiedenen Ellipsen sich wie die Würfel der halben grossen Axen der Bahnen verhalten. Nach dem Princip der allgemeinen Schwere müssen alle Weltkörper, durch den Einfluss der Sonne gelenkt, überhaupt Kegelschnitte beschreiben, die nur unter den Umständen, worin sich die Planeten befinden, Ellipsen werden, unter andern Umständen hingegen eben so gut Parabeln oder Hyperbeln werden können; dass die Sonne allemal in einem Brennpunkte des Kegelschnitts sich befindet; dass die Flächenräume, die Ein und derselbe Weltkörper um die Sonne in verschiedenen Zeiten beschreibt, diesen Zeiten proportional sind; endlich dass die Flächenräume, die verschiedene Weltkörper in einerlei Zeiten um die Sonne beschreiben, sich wie die Quadratwurzeln aus den halben Parametern ihrer Bahnen verhalten: dieses letztere Gesetz, das sich auch bei Parabeln und Hyperbeln anwenden lässt, wo von Umlaufszeit nicht die Rede sein kann, ist für Ellipsen mit dem letztgenannten \textsc{Kepler}schen identisch. Jetzt war der Leitfaden gefunden, an den man sich bei Untersuchung der bis dahin unerklärlich gewesenen Bewegungen der \textls[120]{Kometen} zu halten hatte. Bei allen Kometen, von denen man hinreichende Beobachtungen hatte, fand man nach angestellter Prüfung, dass man nur voraussetzen dürfe, ihre Bahnen seien \textls[120]{Parabeln}, um ihre beobachteten oft sehr bizarren Bewegungen mit den \textsc{Kepler}schen Gesetzen in vollkommener Übereinstimmung zu finden. Dadurch wurde \textsc{Newtons} grossen Entdeckungen die Krone aufgesetzt; die aus dem Princip der allgemeinen Schwere abgeleiteten Lehren erhielten die schönste Bestätigung. Nach gleichen ewigen Gesetzen sah man die Planeten in ihren Ellipsen und die Kometen in ihren Parabeln um die Sonne laufen, und die bisher so widerspenstig gewesenen Erscheinungen der letztern schmiegten sich unterwürfig dem Calcül.

Die Bestimmung der parabolischen Bahnen der Kometen aus ihren beobachteten Erscheinungen war nun hauptsächlich deswegen bei weiten schwerer als die Berechnung der Planetenbahnen, weil jene nur eine kurze Zeit sichtbar sind, und man die Beobachtungen nicht so wie bei den Planeten seiner Bequemlichkeit nach auswählen kann, sondern sie so nehmen muss, wie gerade die Lage desjenigen Stücks ihrer Bahnen, worin sie sichtbar gewesen sind, gegen die gleichzeitigen Örter der Erde und andere zufällige Umstände es
\clearpage\SourceLeaf{167}\HistoricalHead{158}{L}{VARIA.}
\noindent mit sich bringen. \textsc{Newton} selbst, der erste Geometer seines Jahrhunderts, erkannte die Schwierigkeit dieses Problems an, und wusste sie zu besiegen. Viele Geometer haben sich, seit \textsc{Newton}, mit eben diesem Probleme mit mehr oder weniger Glück beschäftigt, und gegenwärtig ist die Auflösung desselben zu einem verhältnissmässigen Grade von Leichtigkeit gebracht, der nicht viel zu wünschen übrig lässt.

Inzwischen muss bei dieser Aufgabe ein Umstand nicht übersehen werden, der viel dazu beiträgt, sie einfacher und leichter zu machen; der nemlich, dass Ein Element (die halbe grosse Axe, die unendlich gross ist) schon als bekannt angesehen wird. Alle möglichen Parabeln, abgesehen von ihrer Lage, unterscheiden sich bloss durch den verschieden[en] Abstand des Brennpunkts vom Scheitel: hingegen findet unter Kegelschnitten überhaupt eine unendlich grössere Mannichfaltigkeit Statt. Man war zwar nicht berechtigt zu behaupten, dass die Bahnen der Kometen im strengsten Sinn wirklich Parabeln sind: im Gegentheil hatte man alle Ursache, dies für höchst unwahrscheinlich zu halten. Allein man wusste, dass die Erscheinungen eines Weltkörpers, der sich in einer Ellipse oder Hyperbel von einer im Verhältniss gegen den Parameter sehr langen grossen Axe bewegt, in der Nähe des Periheliums wenig von den Erscheinungen verschieden sind, die die Bewegung in einer Parabel von demselben Abstande des Brennpunkts vom Scheitel darbietet, und um so genauer damit übereinstimmen, je länger jene grosse Axe ist. Wenn man also fand, wie dies wirklich fast bei allen Kometen der Fall war, dass zwischen den Erscheinungen, wie man sie in der Voraussetzung einer parabolischen Bahn berechnet hatte, und den beobachteten eben keine grösseren Unterschiede sich äusserten, als man aus den unvermeidlichen und bei Kometen ohnehin gewöhnlich ziemlich beträchtlichen Fehlern der Beobachtungen erklären konnte, so schloss man mit Recht, dass die vorhandenen Hülfsmittel durchaus nicht hinreichten, zu entscheiden, ob und in wie fern die Bahn von einer Parabel verschieden sei, und begnügte sich demnach mit der gefundenen Parabel. Der \textsc{Halley}sche Komet macht davon eine Ausnahme. Durch seine zu oft wiederholten malen beobachtete Wiederkehr zur Sonnennähe war man zur Kenntniss seiner Umlaufszeit gelangt; die Berechnung der elliptischen Elemente hatte nun aber, da die halbe grosse Axe bereits bekannt war, im Grunde wenig mehr Schwierigkeit, als die Berechnung von parabolischen Elementen.
\clearpage\SourceLeaf{168}\HistoricalHead{159}{R}{EINLEITUNG ZUR THEORIA MOTUS.}
\noindent Man hat freilich auch bei einigen andern Kometen, deren Sichtbarkeit von etwas längerer Dauer als gewöhnlich gewesen war, aus den Beobachtungen zu bestimmen versucht, in wie fern die Bahn von einer Parabel abwiche. Allein immer lag doch bei den zu dieser Absicht ersonnenen und angewandten Methoden die Voraussetzung zum Grunde, dass diese Abweichung nicht sehr beträchtlich sei, daher man bei diesen Versuchen die schon vorher berechnete Parabel und die dadurch erlangte schon ziemlich genaue Kenntniss von den übrigen Bestimmungsstücken der Bahn benutzen konnte. Überdies muss man noch hinzusetzen, dass eigentlich alle diese Versuche noch bei keinem einzigen Kometen (man müsste denn den von 1770 ausnehmen) etwas entschiedenes gelehrt haben.

Sobald man den 1781 entdeckten Uranus für einen Planeten erkannt hatte, berechnete man seine Bahn zuerst in der Voraussetzung, dass sie ein Kreis sei. Dies führt auf sehr leichte und einfache Rechnungen. Glücklicherweise ist wirklich die Bahn dieses Planeten nicht sehr excentrisch; man konnte daher die aus dieser Hypothese gefolgerten Resultate immer schon als eine brauchbare Annäherung bei der späterhin berechneten elliptischen Bahn benutzen. Ausserdem waren hier die sehr langsame Bewegung des Planeten und die sehr geringe Neigung seiner Bahn gegen die Ekliptik in mehr als Einer Rücksicht günstige Umstände. Sie erleichterten nicht allein die Rechnung sehr und verstatteten die Anwendung von Methoden, die man in andern Fällen nicht hätte anwenden können; sie schützten auch, verbunden mit dem ziemlich hellen Lichte dieses Planeten vor der Besorgniss, durch seine Unsichtbarkeit von einem Jahre zum andern seine Spur zu verlieren, daher man mit der Berechnung der elliptischen Elemente füglich warten konnte, bis ein Vorrath von Beobachtungen vorhanden war, aus dem man zu dieser Rechnung solche auswählen konnte, die die meiste Bequemlichkeit darboten.

Man sieht, dass in allen Fällen, wo man die Bahnen von Himmelskörpern berechnete, Umstände obwalteten, die die Anwendung von speciellen Methoden begünstigten: der Umstand vornehmlich, dass man durch hypothetische Voraussetzungen immer schon zu einer genäherten Kenntniss von einigen Elementen hatte gelangen können, ehe man die Berechnung einer elliptischen Bahn unternahm. Daher scheint es gekommen zu sein, dass dem allgemeinen Problem
\clearpage\SourceLeaf{169}\HistoricalHead{160}{L}{VARIA.}
\begin{list}{}{\setlength{\leftmargin}{2.5em}\setlength{\rightmargin}{0pt}\setlength{\topsep}{.3\baselineskip}}\item[]\itshape\hspace*{2.5em}Die wahre Bahn eines Weltkörpers, ohne weitere hypothetische Voraussetzungen, als dass er sich nach den Keplerschen Gesetzen um die Sonne bewege, unmittelbar aus Beobachtungen zu bestimmen, die einen zu kurzen Zeitraum umfassen, als dass man solche aus ihnen auswählen könnte, die \textls[120]{specielle} Vortheile darbieten (z. B. lauter Oppositionen)\end{list}
\noindent bis zu Ende des vorigen Jahrhunderts gar keine ernstliche Bearbeitung gewidmet worden ist, so viel Anziehendes dasselbe auch schon von analytischer Seite hat. In der That hielt man bis dahin dafür, dass dies durch eine kurze Reihe von Beobachtungen zu erreichen unmöglich sei\SourceUncertain{,}{.} eine freilich ganz falsche Meinung, da man jetzt weiss, dass bei der Vollkommenheit unsrer heutigen praktischen Astronomie die Beobachtungen eines Himmelskörpers während eines Zeitraums von wenigen Wochen, worin er einen heliocentrischen Bogen von wenigen Graden beschrieben hat, hinreichend sein können\SourceUncertain{,}{.} eine genäherte Kenntniss von allen Bestimmungsstücken seiner Bahn ohne irgend eine hypothetische Voraussetzung zu geben.

Es war im Sommer 1801\SourceUncertain{,}{.} als ich auf die ersten Grundideen zu der im gegenwärtigen Werke vorgetragenen Auflösung des gedachten Problems kam, und zwar bei Gelegenheit einer ganz andern Beschäftigung. Nicht selten lässt man in einem solchen Falle Ideenverbindungen, die näher ins Auge gefasst fruchtbar an wichtigen Folgen sein könnten, ungenützt vorbeigehen, um nicht von einer interessanten Untersuchung zu weit abgezogen zu werden. Auch jene Grundideen hätten vielleicht ein solches Schicksal gehabt, wären sie nicht ganz zufällig in einen Zeitpunkt gefallen\SourceUncertain{,}{.} der für ihre Erhaltung nicht günstiger hätte sein können. Gerade um diese Zeit kamen nemlich die ersten genauern Nachrichten über den von \textsc{Piazzi} am 1. Januar 1801 entdeckten neuen Planeten ins Publikum. Noch niemals war in der Astronomie ein Fall eingetreten, wo das Bedürfniss einer von allen Hypothesen unabhängigen Methode, die Bahn eines Planeten aus einer kurzen Reihe von Beobachtungen mit möglichster Genauigkeit zu bestimmen, so fühlbar und so dringend gewesen wäre als damals, wo nach einer ansehnlichen Zwischenzeit die Wiederauffindung und fernere Erhaltung eines äusserst kleinen, nur durch gute Fernröhre sichtbaren Planetenatoms nur von einer schon sehr genäherten Kenntniss seiner Bahn abhing. Keinen entscheidendern Probirstein konnte ich folglich für die Wichtigkeit und praktische Brauchbarkeit meiner Ideen finden, als wenn ich
\clearpage\SourceLeaf{170}\HistoricalHead{161}{R}{EINLEITUNG ZUR THEORIA MOTUS.}\HistoricalFoot{XII.}{21}
\noindent davon eine Anwendung auf die Bestimmung der Bahn der Ceres machte, die in den wenigen Wochen ihrer ersten Sichtbarkeit eine nur drei Grad betragende geocentrische Bewegung gezeigt hatte, und nun ein Jahr nachher in einer ganz verschiedenen Himmelsgegend aufgesucht werden musste. Diese erste Anwendung der Methode wurde im October 1801 gemacht, und die Ceres wurde in der ersten heitern Nacht, wo man sie mit Hülfe der daraus abgeleiteten Resultate aufsuchte, wiedergefunden\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Den 7. December 1801 durch H[err]n \textsc{von Zach}.}\endgroup. Ein zweiter, ein dritter und ein vierter neuer Planet haben nicht lange darauf die allgemeine Brauchbarkeit der Methode von neuen zu bewähren Gelegenheit gegeben.

Bald nach der Wiederauffindung der Ceres wurde ich von mehrern geschätzten Astronomen aufgefordert, die von mir gebrauchten Methoden öffentlich bekannt zu machen; allein theils mancherlei andere Abhaltungen, theils der Wunsch, diesen Gegenstand mit Ausführlichkeit zu behandeln, theils endlich die Hoffnung, dass die fortgesetzte Beschäftigung mit diesen Arbeiten Gelegenheit geben würde, die verschiedenen Theile der Methode zu einem höhern Grade von Vollkommenheit, Allgemeinheit und Leichtigkeit zu bringen, sind die Ursachen, dass ich dem Wunsche dieser Freunde erst jetzt Genüge leiste. Ich schmeichle mir, dass man mit dieser Verspätung nicht unzufrieden zu sein Ursache haben wird. Ich habe in dieser Zwischenzeit nach und nach so vieles an meinen zuerst gebrauchten Methoden abgeändert, so manches hinzugesetzt, und für manche Theile ganz neue Wege eingeschlagen, dass sich zwischen der Art, wie ich Anfangs die Planetenbahnen wirklich berechnete und der im gegenwärtigen Werke vorgetragenen nur noch geringe Ähnlichkeit finden würde. Obgleich es nun freilich nicht in meinem Plane lag, von allen diesen meinen Untersuchungen eine vollständige Nachricht zu geben, so habe ich doch auch manche meiner frühern, nachher mit andern vertauschten Methoden nicht ganz unterdrücken zu müssen geglaubt, zumal wenn sie die Auflösung von besonders interessanten Aufgaben betrafen. Vielmehr habe ich neben den eigentlich leichtesten und brauchbarsten Auflösungsmethoden des gedachten Hauptproblems, von allem was ich bei meiner nun schon ziemlich langen Beschäftigung mit den die Bewegung der Himmelskörper betreffenden Rechnungen merkwürdig und praktisch bewährt gefunden habe, hier zusammen-
\clearpage\SourceLeaf{171}\HistoricalHead{162}{L}{VARIA.}
\noindent gestellt. Jedoch habe ich hiebei das mir Eigenthümliche immer ausführlicher behandelt und das schon bekannte nur in so fern es zur Vollständigkeit des Ganzen nothwendig war, berührt.

Auf diese Weise zerfällt dieses Werk von selbst in zwei Abtheilungen. Die \textls[120]{erste} ist dazu bestimmt, alle die interessantesten und brauchbarsten Relationen zwischen den verschiedenen Grössen zu untersuchen, die auf die Bewegung der Himmelskörper um die Sonne nach [den] \textsc{Kepler}schen Gesetzen Bezug haben. Diese Untersuchungen geben unter andern auch zu mehrern eigenthümlichen Verfahrungsarten Anlass, die geocentrischen Erscheinungen aus den Elementen abzuleiten. Diese Erscheinungen sind das Resultat einer künstlich verwickelten Combination der Elemente, und man muss sich daher erst eine vertraute Bekanntschaft mit allen einzelnen Verflechtungen in diesem Gewebe erwerben, ehe man die einzelnen Fäden wiederum zu entwirren, und das Ganze in seine ursprünglichen Bestandtheile glücklich zu zerlegen hoffen darf. In der \textls[120]{zweiten} Abtheilung wird es dann um so leichter, dieses umgekehrte Problem aufzulösen, nemlich die Elemente aus den Erscheinungen abzuleiten, da der grösste Theil der hiezu erforderlichen einzelnen Operationen bereits aus dem ersten Theile bekannt ist, und es nur hauptsächlich darauf ankommt, sie zu sammeln, zu ordnen und zu einem Ganzen zu verbinden.

Ich habe die meisten Aufgaben mit Beispielen begleitet, und zwar, wo es geschehen konnte, mit solchen, die von wirklichen Fällen hergenommen sind. Dies wird hoffentlich dazu dienen, die praktische Brauchbarkeit der Auflösungen zu bewähren und anschaulicher zu machen, und durch die vergrösserte Leichtigkeit, womit auch weniger geübte sich mit dem Ganzen werden vertraut machen können, die Zahl der Freunde dieser Berechnungen zu vermehren, die einen der vornehmsten und schönsten Theile der theorischen Astronomie ausmachen.

\bigskip\bigskip
\begin{center}BEMERKUNGEN.\end{center}
{\small Im Herbst 1806 begann \textsc{Gauss} mit der Ausarbeitung seiner »\textit{Theorie der Bewegung der Himmelskörper nach den Keplerschen Gesetzen}« und etwa im April 1807 war das Werk in deutscher Sprache vollendet (vgl. die Briefe an \textsc{Olbers} vom 29. September 1806 und vom 28. April 1807); einen Verleger für das Werk hatte er noch nicht. \textsc{Olbers} wandte sich in dieser Sache an den Buchhändler \textsc{Perthes} in Hamburg, der erst ablehnte, dann aber sich zur Herausgabe des Werkes in \textls[120]{lateinischer} Sprache bereit erklärte (vgl. die Briefe von \textsc{Olbers} an \textsc{Gauss} vom 21./22. April und vom 6./7. Mai 1807). \textsc{Gauss} wurde}
\clearpage\SourceLeaf{172}\HistoricalHead{163}{R}{ZUSATZ ZUR »SUMMARISCHEN ÜBERSICHT«.}\HistoricalFoot{}{21*}
\noindent mit \textsc{Perthes} einig und begann \SourceUncertain{sogleich}{sogle[ink blot]h} mit der Übersetzung (vgl. den Brief an \textsc{Olbers} vom 26. Mai 1807). Im November 1807 begann der Druck (vgl. den Brief an \textsc{Olbers} vom 29. Oktober 1807), der indessen nur langsam vonstatten ging und erst im Juni 1809 vollendet wurde (vgl. den Brief an \textsc{Olbers} vom 27. Juni 1809).

Von der ursprünglichen Handschrift in deutscher Sprache ist nur noch die \textit{Einleitung} vorhanden, die vorstehend abgedruckt ist.

\begin{flushright}\textsc{Brendel}.\end{flushright}

\begin{center}\rule{12em}{0.4pt}\end{center}

\bigskip
\clearpage\endgroup

%% ---- begin parts/varia_33_zusatz_summarische_uebersicht_172b_174a.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{orig-native-172b}{}\HistoricalHead{163}{R}{ZUSATZ ZUR »SUMMARISCHEN ÜBERSICHT«.}
\pdfbookmark[0]{33. Zusatz zu der Abhandlung „Summarische Übersicht der zur Bestimmung der Bahnen der beiden neuen Hauptplaneten angewandten Methoden“.}{orig-div-varia_33_zusatz_summarische_uebersicht_172b_174a-0}\hypertarget{orig-div-varia_33_zusatz_summarische_uebersicht_172b_174a-0}{}\zlabel{orig-div-varia_33_zusatz_summarische_uebersicht_172b_174a-0}\begin{center}{\large\bfseries 33. Zusatz zu der Abhandlung „Summarische Übersicht der zur Bestimmung der Bahnen der beiden neuen Hauptplaneten angewandten Methoden“\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Siehe Werke VI, S. 148 ff.}\endgroup.}\end{center}

\begin{center}Beilagen.\end{center}

Verschiedene Formeln zur theoretischen Astronomie gehörig, die bisher nicht bekannt zu sein scheinen.

\begin{center}\rule{5em}{0.4pt}\end{center}

Reduction der Länge in der Bahn \(=v\) auf die Länge in der Ekliptik \(=\lambda\). Neigung der Bahn \(=i\), Knoten \(=\AscNode\), Breite \(=\beta\).
\[
\begin{aligned}
\sin(v-\lambda) &= \mathrm{tg}\,\tfrac{1}{2}i\,.\,\mathrm{tg}\,\beta\,.\,\cos(v-\AscNode)\\
&= \mathrm{tg}\,\tfrac{1}{2}i\,.\,\sin\beta\,.\,\cos(\lambda-\AscNode).
\end{aligned}
\]
Herr \textsc{Schubert} sucht in seiner \textit{Astronomie}[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{\textsc{Fr. Th. Schubert}, \textit{Theoretische Astronomie}, St. Petersburg und Riga 1798, II. Theil, § 80.]}\endgroup] die \textls[120]{Tangente} der Reduction, die er durch eine Reihe ausdrücken muss.

\begin{center}\rule{5em}{0.4pt}\end{center}

Für die grösste Mittelpunktsgleichung ist folgendes eine sehr bequeme Näherung, solange die Eccentr[icität] nicht gar zu gross ist.

\noindent\hspace*{6em}Eccentricität \(=\sin\varphi\)\par
\noindent\hspace*{6em}Äq[uatio] Centr[i] Max[ima] \(=\varphi+e+\tfrac{3}{8}(\varphi-e)\)[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{***)}\footnotetext{Die Handschrift hat, wohl infolge eines Schreibfehlers: \(\varphi+e+\tfrac{3}{8}(\varphi+e)\), vgl. Werke VII, S. 291.]}\endgroup]\par
\noindent\(e\) wird in Sekunden ausgedrückt, d. i. mit 206\,265 multiplicirt.

\begin{center}\rule{8em}{0.4pt}\end{center}

Um aus der mittlern Anomalie die wahre \(=A\) zu finden, bediene ich mich stets der indirecten Methode, die ich ohne Vergleich bequemer finde
\clearpage\SourceLeaf{173}\HistoricalHead{164}{L}{VARIA.}
\noindent als irgend eine andere. Zumal wenn man viele Örter berechnet, kann man immer den Unterschied der eccentrischen Anomalie \(=E\) von der mittl[ern] auf 1 oder ein Paar Sekunden voraus wissen. Die gewöhnl[ichen] Formeln wären hier[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Die Anomalien sind vom Aphel gezählt.]}\endgroup]
\[
\begin{aligned}
E&=m-e\sin E\\
\mathrm{tg}\,\text{½}\,A&=\mathrm{tg}\,\text{½}\,E\,.\sqrt{\frac{1-e}{1+e}}=\mathrm{tg}\,\text{½}\,E\,.\,\mathrm{tg}\,(45-\text{½}\,\varphi)\\
r&=\frac{k}{1-e\cos A}\,.
\end{aligned}
\]
\noindent Ich habe folgende, theils weil sie bei gleich genau geführter Rechnung schärfer sind, oder um gleiche Schärfe zu erhalten weniger Genauigkeit in der Rechnung erfordern, theils weil sie bequemer scheinen und wegen der leichten Kontrole vor Rechnungsfehlern eher schützen, vorgezogen:
\[
\begin{gathered}
E=m-e\sin E,\qquad\frac{r}{a}=1+e\cos E\\
\sin\text{½}\,(E-A)=\frac{\sin E\,.\,\sin\text{½}\,\varphi}{\sqrt{\dfrac{r}{a}}}.
\end{gathered}
\]
Zur Kontrole dient
\[
\frac{\sin E}{\dfrac{a}{r}}=\frac{\sin A}{\cos\varphi}.
\]
Oben kommt die umgekehrte Aufgabe vor, wo aber \(r\) schon bekannt ist; da stehen die Formeln so
\[
\sin\text{½}\,(E-A)=\sin A\,.\,\sin\text{½}\,\varphi\,.\sqrt{\frac{r}{k}}\,.
\]
\noindent\hspace*{\parindent}Zur Kontrole:\qquad\(\begin{aligned}[t]\sin A\cdot\frac{r}{k}&=\frac{\sin E}{\cos\varphi},\\ m&=E+e\sin E.\end{aligned}\)

\bigskip
\begin{center}BEMERKUNGEN.\end{center}
{\small Wie bereits S. 117 bemerkt worden ist, befindet sich im Besitz der Stadtbibliothek zu Bremen eine Handschrift des Aufsatzes »\textit{Summarische Übersicht der zur Bestimmung der beiden neuen Hauptplaneten angewandten Methoden}«, der in der »Monatlichen Correspondenz zur Beförderung der Erd- und Himmelskunde«, September 1809 (Werke VI, S. 148) abgedruckt ist.\par}
\clearpage\SourceLeaf{174}\HistoricalHead{165}{R}{ZUSATZ ZUR »SUMMARISCHEN ÜBERSICHT«.}
\SourceUncertain{Über}{Uber} die Entstehung und das Schicksal dieser Handschrift geben die folgenden Briefstellen Aufschluss: \textsc{Gauss} an \textsc{Olbers} am 6. August 1802: »Ich habe daher einige Stunden angewandt, um einen ganz summarischen Abriss derselben zu Papier zu bringen. Sie finden indess darin alles Wesentliche; was bei der Entwicklung der Rechnung fehlt, werden Sie leicht ergänzen, und was ich sonst noch bei meinen Rechnungen Eigenthümliches habe, ist von geringerer Bedeutung. Ich habe, um Sie noch in Rehburg zu treffen, so sehr geeilt, dass ich mir nicht die Zeit genommen habe, es nochmals ins Reine zu schreiben. Sie verzeihen es der Ursache der Eile, dass ich Ihnen also ein blosses Brouillon schicke, das ich mir künftig einmal, wenn ich an eine ausführliche Bearbeitung denken kann, zurück erbitten werde.« \textsc{Olbers} an \textsc{Gauss} am 2. November 1805: Hier erhalten Sie den vortrefflichen kleinen Aufsatz über die Bestimmung der Planetenbahnen, für den ich nochmals recht herzlich danke, zurück. Zwar hat Herr \textsc{Bessel} ihn mir abgeschrieben, aber als ein Andenken von Ihrer Hand möchte ich ihn doch gerne, wenn Sie ihn garnicht mehr brauchen, zurückhaben.« Den Abdruck in der Monatlichen Correspondenz begleitet der Herausgeber, v. \textsc{Lindenau}, mit den Worten: »Als ich vor einiger Zeit die persönliche Bekanntschaft des Hrn. Prof. \textsc{Gauss} zu machen zu Glück hatte, sah ich unter dessen Papieren den hier folgenden, schon vor mehreren Jahren entworfenen und noch nirgends bekannt gemachten Aufsatz, der die frühere Methode des Verfassers zu Bestimmung der Planetenbahnen enthält.«

Die Bremer Handschrift, die uns von dem Direktor der Bremer Stadtbibliothek, Dr. \textsc{Knittermeyer}, freundlichst zur Verfügung gestellt wurde, trägt den Vermerk: »am 21. Februar 1840 durch Herrn Dr. med. \textsc{Wilhelm Olbers} der Bibliothek geschenkt. Nach desselben Erklärung eigenhändig verfertigtes Manuskript des Verfassers Professor \textsc{Gauss}, und Geschenk desselben an Herrn Dr. \textsc{Olbers}. E. \textsc{Meyer}, Bibliothekar.« Eine Vergleichung der Handschriften in Verbindung mit den angeführten Briefstellen lässt aber keinen Zweifel, dass es sich hier nicht um die Originalhandschrift von \textsc{Gauss}, sondern um die \textsc{Bessel}sche Abschrift handelt, umsomehr als das Schriftstück sehr sorgfältig und sauber geschrieben ist und keineswegs als ein »blosses Brouillon« bezeichnet werden kann. Dieses letztere dürfte vielmehr in den Händen v. \textsc{Lindenaus} geblieben sein. Man vergleiche auch den Aufsatz über \textsc{Gauss} astronomische Arbeiten, Band XI, 2. Die oben abgedruckten »Beilagen« befinden sich am Schluss der Bremer Handschrift und werden hier zum ersten Male veröffentlicht.

\hfill\textsc{Brendel}.

\bigskip
\begin{center}\rule{.25\textwidth}{.4pt}\end{center}
\vspace{3\baselineskip}
\clearpage\endgroup

%% ---- begin parts/varia_34_bertrand_174b_176a.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{orig-native-174b}{}\HistoricalHead{165}{R}{ZUSATZ ZUR »SUMMARISCHEN ÜBERSICHT«.}
\pdfbookmark[0]{34. Über einen Brief von Gauss an J. Bertrand, betreffend eine Stelle in der Theoria Motus.}{orig-div-varia_34_bertrand_174b_176a-0}\hypertarget{orig-div-varia_34_bertrand_174b_176a-0}{}\zlabel{orig-div-varia_34_bertrand_174b_176a-0}\begin{center}{\Large\bfseries 34.\enspace Über einen Brief von Gauss an J. Bertrand, betreffend eine Stelle\\ in der Theoria Motus.}\end{center}

\begin{center}\rule{.7\textwidth}{.4pt}\\[2pt]
[Comptes rendus de l'Académie des Sciences, tome 40, p. 1082, Paris 1855.\\
Lettre de M. J. \textsc{Bertrand}.]\\[-2pt]
\rule{.7\textwidth}{.4pt}\end{center}

{\large \{M. \textsc{Valson}, professeur au lycée de Marseille, vient de soumettre au jugement de l'Académie un Mémoire intéressant sur un cas d'exception que présente la méthode à l'aide de laquelle M. \textsc{Gauss} détermine l'orbite d'une}
\clearpage\SourceLeaf{175}\HistoricalHead{166}{L}{VARIA.}
\noindent planète[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Ein Auszug der Abhandlung von \textsc{Valson}: \textit{Examen de la méthode de M. Gauss pour la détermination des orbites planétaires} .\ .\ .\ .\ .\ . befindet sich in dem gleichen Bande der Comptes rendus, p. 1023.]}\endgroup]. J'avais indiqué ce cas d'exception dans une leçon au Collège de France, en signalant à mes auditeurs le passage du \textit{Theoria motus}, auquel M. \textsc{Valson} fait allusion, comme une tache regrettable dans un ouvrage aussi parfait.

Ayant eu, peu de temps après, occasion d'écrire à M. \textsc{Gauss}, je crus pouvoir lui soumettre les doutes que j'avais conçus sur l'exactitude du paragraphe 160 de son livre. L'illustre géomètre a bien voulu répondre à mon objection par une Lettre datée du 22 janvier 1855. Je crois devoir transmettre à l'Académie un passage de cette Lettre, qui peut-être est la dernière que \textsc{Gauss} ait écrite.\}

».\ .\ .\ .\ . Vous mentionnez des scrupules concernant un cas exceptionnel dans le \textit{Theoria motus corporum coelestium}, dans lequel les méthodes exposées dans cet ouvrage cessent d'être applicables. Je parle[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Werke VII, S. 217].}\endgroup] du cas où une orbite devrait être déterminée par trois lieux géocentriques dont le troisième coïncide avec le premier. Comment avez-vous pu me prêter l'idée absurde que, dans ce cas, l'orbite deviendrait indéterminée \textls[120]{en elle-même}? Il n'est question dans le lieu cité que de la solution du problème: \textls[120]{trouver une première approximation}, et il est clair comme le jour que, dans ce cas, la méthode générale ne donne rien: mais il n'en est pas moins vrai que les \textls[120]{data} ne laisseraient pas l'orbite indéterminée, et le problème de la déterminer aurait beaucoup d'intérêt pour la théorie, quoique peut-être assez peu pour la pratique; du moins, je présume que, généralement, il existe deux solutions peu différentes et énormément affectées des erreurs inévitables des observations.

Je reçus votre Lettre dans un temps où l'état de ma santé fut très-maladif, ce qui me disposa à en différer la réponse de semaine en semaine; mais mes espérances d'une restauration prompte ne se sont pas accomplies; au contraire, ma santé se détériorant de plus en plus, j'ai cru devoir ne plus tarder à me purger d'une accusation tout à fait injuste.«

\{On voit par ces dernières lignes quelle importance M. \textsc{Gauss} attachait à ne pas être soupçonné d'une erreur même légère et portant sur un point
\clearpage\SourceLeaf{176}\HistoricalHead{167}{R}{GAUSS AN BERTRAND.\quad GAUSS AN STRUVE.}
\noindent secondaire de son oeuvre. Cette préoccupation chez un homme aussi éminent n'a rien qui doive surprendre. M. \textsc{Gauss} se distinguait, en effet, entre les géomètres du premier ordre, par le soin qu'il a toujours eu de ne livrer au public que des ouvrages longuement médités. Aussi, tout en sachant que des inadvertances de détail n'auraient rien ôté à l'admiration qu'inspirait son rare génie, on conçoit qu'il se montrât cependant jaloux de joindre au mérite d'avoir fait tant d'immortels travaux, le mérite beaucoup moindre, quoique fort rare, de ne s'être jamais trompé.\}

\bigskip\bigskip
\begin{center}BEMERKUNG.\end{center}
\begingroup\small
In einem »Paris 2 mai 1877« datierten Briefe schreibt J. \textsc{Bertrand} an E. \textsc{Schering}: »J'ai reçu moi même trois lettres de C. F. \textsc{Gauss} mais deux d'entre elles ont été brûlées dans l'incendie de la commune en 1871 en même temps qu'une lettre adressée à \textsc{Arago} qui était entre mes mains. L'une des trois lettres qui m'ont été adressées est entre les mains de M. \textsc{Chasles} à qui je l'ai donnée, mais il ne l'a pas encore retrouvée et à l'age de 84 ans sa mémoire lui fait souvent défaut. Je m'empresserai dès qu'il l'aura retrouvée de vous en envoyer la copie. Une des lettres que \textsc{Gauss} m'a fait l'honneur de m'écrire a précédé sa mort de quelques semaines seulement et elle était relative à une inadvertance que j'avais cru remarquer dans le \textit{theoria motus corporum coelestium} et contre laquelle il proteste energiquement. Je l'ai inserée dans les comptes rendus de l'académie des sciences tome 40, 1855 en supprimant seulement ce qui n'était pas relatif à la science.«

Hieraus geht mit ziemlicher Sicherheit hervor, dass die Handschrift des Briefes, den \textsc{Gauss} am 22. Januar 1855 an \textsc{Bertrand} gerichtet hatte, zu denen gehört, die beim Brande im Jahre 1871 vernichtet worden sind. Dies wird auch in einer Mitteilung des Sohnes von J. \textsc{Bertrand}, Colonel J. \textsc{Bertrand}, an N. E. \textsc{Nörlund} vom 12. Juli 1927 als sehr wahrscheinlich bezeichnet.

\begin{flushright}\textsc{Brendel}.\quad \textsc{Schlesinger}.\hspace*{2em}\end{flushright}
\par\endgroup

\bigskip
\begin{center}\rule{6em}{0.3pt}\end{center}
\bigskip\bigskip
\clearpage\endgroup

%% ---- begin parts/varia_35_struve_176b_178.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{orig-native-176b}{}\HistoricalHead{167}{R}{GAUSS AN BERTRAND.\quad GAUSS AN STRUVE.}
\pdfbookmark[0]{35. Ein Brief von Gauss an W. v. Struve.}{orig-div-varia_35_struve_176b_178-0}\hypertarget{orig-div-varia_35_struve_176b_178-0}{}\zlabel{orig-div-varia_35_struve_176b_178-0}\begin{center}\textbf{\large 35.\quad Ein Brief von Gauss an W. v. Struve.}\end{center}
\begin{flushright}Göttingen, 2. März 1820.\hspace*{2em}\end{flushright}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent Der nächste Zweck meines heutigen Schreibens ist, Sie zur Theilnahme an gewissen Mondsbeobachtungen einzuladen, die ich mit den Herren \textsc{En[c]ke}, \textsc{Nicolai} und \textsc{Soldner} verabredet habe, und die auch bereits seit einiger Zeit im Gange sind. Wir vergleichen die Rectascension des Mondes mit verab-
\clearpage\SourceLeaf{177}\HistoricalHead{168}{L}{VARIA.}
\noindent redeten nahe stehenden Sternen, um die Längendifferenzen unsrer Sternwarten hiedurch zu bestimmen. Obgleich die Bestimmung von Einem Tage derjenigen, die durch eine gut beobachtete Sternbedeckung erhalten wird, an Genauigkeit nicht ganz gleich kommt, so hat doch dagegen jenes Verfahren wieder mehrere bedeutende Vorzüge vor dem andern, die Unabhängigkeit von nicht ganz aufs Reine gebrachten Rechnungselementen und von den doch an vielen Stellen sehr ansehnlichen Ungleichheiten des Mondsrandes, und die Leichtigkeit, womit man, im Besitz eines guten Mittagsfernrohrs, in kurzer Zeit nach jenem Verfahren eine grosse Menge Bestimmungen erhalten kann. Bisher haben wir uns fast ganz auf den ersten Mondsrand beschränkt, in den Sommermonaten werden wir aber auch einige Nächte nach dem Vollmonde hinzunehmen. Um Ihr Vertrauen für diese Methode zu gewinnen, setze ich Ihnen von den bisher berechneten Unterschieden die zwischen Göttingen und Mannheim, und die zwischen Göttingen und Bogenhausen her:
\begin{center}
Längenunterschied\\[2pt]
\begin{tabular}{rlrcr@{\hspace{4em}}lrcr}
\multicolumn{5}{c}{Göttingen-Mannheim} & \multicolumn{4}{c}{Bogenhausen-Göttingen}\\
1819 & Sept. & 28 & . . . . & \(353\overset{\prime\prime}{,}5\) & Sept. & 28 & . . . . & \(399\overset{\prime\prime}{,}2\)\\
 & Oct. & 1 & . . . . & 357,1 & Oct. & 1 & . . . . & 403,7\\
 & & 2 & . . . . & 354,0 & & 2 & . . . . & 406,7\\
1820 & Jan. & 22 & . . . . & 355,4 & Jan. & 21 & . . . . & 404,9\\
 & & 23 & . . . . & 347,9 & & 23 & . . . . & 406,1\\
 & & 24 & . . . . & 354,0 & & 24 & . . . . & 401,7\\
 & & 25 & . . . . & 351,2 & & 25 & . . . . & 406,7\\
 & Febr. & 22 & . . . . & 357,2 & & 26 & . . . . & 400,8\\\cline{6-9}
 & & 23 & . . . . & 354,1 & \multicolumn{2}{r}{Mittel} & . . . . & 403,7\\\cline{2-5}
 & \multicolumn{2}{r}{Mittel} & . . . . & 353,5 & & & & \\
\end{tabular}
\end{center}
\noindent Sie sehen, dass bei Mannheim der grösste Unterschied vom Mittel nur \(5\overset{\prime\prime}{,}6\) und bei Bogenhausen nur \(4\overset{\prime\prime}{,}5\) ist; jener setzt einen Unterschied der in Göttingen und Mannheim beobachteten Ascensionaldifferenzen, wenn sie auf Einen Zeitpunkt reducirt wären, von \(3''\) Bogen voraus, so dass jeder Beobachter nur \(0\overset{\prime\prime}{,}75\) in Bogen bei Mond und Sternen in entgegengesetztem Sinn gefehlt zu haben braucht, um dies zu erklären.

Ich schicke Ihnen beigehend das Verzeichniss der von Herrn \textsc{Nicolai} für die Monate März und April ausgewählten Sterne und hoffe, dass es früh
\clearpage\SourceLeaf{178}\HistoricalHead{169}{R}{GAUSS AN STRUVE.}\HistoricalFoot{XII.}{22}
\noindent genug in Dorp[a]t ankommen wird, dass Sie, wenn Sie anders Lust dazu haben, auch noch die erstern, wenigstens zum Theil, werden beobachten können. Auch \textsc{Bessel} schicke ich dieses Verzeichniss. Für May und Junius wird nächstens auch H[er]r \textsc{En}[c]\textsc{ke} die Sterne auswählen. H[er]r \textsc{Nicolai} hat bisher die Arbeit der Berechnung der gemachten Beobachtungen über sich genommen, und Sie können demnächst die Ihrigen an ihn oder an mich oder H[er]rn \textsc{En}[c]\textsc{ke} einsenden. Das Verzeichniss ist übrigens von selbst verständlich; die Zahlen der ersten Columne enthalten die ungefähre AR. des ersten Mondsrandes für Göttingen; bei Ihnen wird sie ein Paar Zeitminuten kleiner sein. Vielleicht setzen wir ein ähnliches Verzeichniss für alle Monate des Jahrs 1821 in das nächste astronomische Jahrbuch, um die Mühe des öftern Abschreibens zu ersparen, und vielleicht noch einige andere Astronomen zur Theilnahme zu veranlassen. Bei Einsendung Ihrer Beobachtungen können Sie die Reductionen, die von der Stellung des Instruments u[nd] dem Gange der Uhr abhangen, selbst machen, so dass nur die \textls[120]{Unterschiede} der wahren Culminationszeiten nach wahrer Sternzeit angegeben werden; Sie werden aber gebeten, bei jedem Stern u[nd] dem Mond die Anzahl der Fäden anzugeben; beim Mond selbst werden Sie, insofern es irgend möglich ist, suchen, keinen Faden zu verfehlen, weil die Reduction der einzelnen Fäden sonst leicht einige Unsicherheit behält, indem die dazu nöthigen Elemente mit der Genauigkeit, wie sie hiezu erforderlich sind, nicht ohne einige Weitläuftigkeit erhalten werden können.

\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .

\begin{flushright}
Hochachtungsvoll\hspace*{9em}\\
Ihr ganz ergebenster\hspace*{1em}\\
C. F. \textsc{Gauss}.\hspace*{3em}
\end{flushright}

\begin{center}\rule{8em}{.4pt}\end{center}
\clearpage\endgroup

%% ---- begin parts/varia_36_chronometer_179_181a.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{179}\HistoricalHead{170}{L}{VARIA.}
\pdfbookmark[0]{36. Prüfung eines von dem Uhrmacher Herrn I. C. Hanneke zu Bremerlehe verfertigten Chronometers.}{orig-div-varia_36_chronometer_179_181a-0}\hypertarget{orig-div-varia_36_chronometer_179_181a-0}{}\zlabel{orig-div-varia_36_chronometer_179_181a-0}\begin{center}\textbf{\large 36. Prüfung eines von dem Uhrmacher Herrn I. C. Hanneke zu Bremerlehe verfertigten Chronometers.}\end{center}
\begin{center}\rule{.6\textwidth}{.4pt}\\[2pt]
{\small [Mittheilungen des Gewerbe-Vereins für das Königreich Hannover,\\ Jahrgang 1844—1845, Hannover 1845, S. 63.]}\\[-2pt]
\rule{.6\textwidth}{.4pt}\end{center}

\{Dieses Chronometer, dessen oben in der Rubrik »Angelegenheiten des Vereins« gedacht wurde, ist von H[er]rn Hofrath \textsc{Gauss} in Göttingen auf seinen Gang untersucht worden, der darüber folgenden Bericht erstattete:\}

Ich beehre mich, hierneben das mit den nöthigen Erläuterungen begleitete Register über den Gang des von \textsc{Hanneke} in Bremerlehe angefertigten Chronometers zu übersenden. Da die Vergleichungen einen Zeitraum von fast dritthalb Monaten umfassen, so scheint es nicht nöthig, sie noch länger fortzusetzen.

Es ergibt sich daraus, dass der Gang des Chronometers zunächst nach seiner Ankunft fast genau mittlere Zeit hielt, aber fortwährend, so lange es in \textls[120]{geheitztem} Lokal aufbewahrt wurde, sich beschleunigte, so dass die Uhr zuletzt täglich 8 bis 9 Sekunden gewann. In \textls[120]{nicht geheitztem} Lokale zeigte sich der Gang sofort um ein Paar Sekunden langsamer, und wurde dann täglich langsamer, so dass er am Schluss ungefähr wieder auf den ursprünglichen, der mittlern Zeit konformen Gang zurückgekommen war.

Es ist also zwar nicht zu verkennen, dass das Chronometer während dieser Zeit nicht geleistet hat, was Chronometer von \textls[120]{erster} Güte von den ersten Künstlern wie \textsc{Kessels}, \textsc{Dent} u. A. leisten, die aber auch bekanntlich einen etwa dreimal so grossen Preis haben wie den, welchen \textsc{Hanneke} für sein Chronometer angesetzt hat; allein die \textls[120]{Allmäligkeit} in den Veränderungen des Ganges lässt einerseits vermuthen, dass daran nicht sowohl das Werk, als eine äussere Ursache, und wahrscheinlich das Oel hauptsächlich Schuld hat; anderseits aber ist ein Chronometer, welches solche doch immer geringe und ohne Sprünge ganz allmälig eintretende Veränderungen des Ganges zeigt, für die meisten Anwendungen fast ebenso brauchbar, wie ein noch vollkommeneres, selbst für die nautischen Anwendungen, wenn nur die eigentlich chronometrischen Längen-Bestimmungen, nach grösseren Zeit-Intervallen, ausgenommen werden.

Es wäre daher dem wackern Künstler eine Aufmunterung wohl zu wünschen.
\clearpage\SourceLeaf{180}\HistoricalHead{171}{R}{PRÜFUNG EINES CHRONOMETERS.}\HistoricalFoot{}{22\textsuperscript{*}}
\providecommand{\TableBetween}[1]{\raisebox{-.5\normalbaselineskip}[0pt][0pt]{#1}}
\begin{center}{\large Register über Stand und täglichen Gang eines Chronometers von \textsc{Hanneke}.}\end{center}
\begin{center}\small
\begin{tabular}{lr|r@{\ }r|r@{\hspace{\tabcolsep}\vrule width 1.2pt\hspace{\tabcolsep}}lr|r@{\ }r|r}
\hline\hline
\multicolumn{2}{c|}{\begin{tabular}{@{}c@{}}{\scriptsize 1844}\\[6pt] Mittag\end{tabular}} & \multicolumn{2}{c|}{\begin{tabular}{@{}c@{}}Stand gegen\\ mittlere\\ Göttinger\\ Zeit\end{tabular}} & \begin{tabular}{@{}c@{}}Täglicher\\[6pt] Gang\end{tabular} & \multicolumn{2}{c|}{\begin{tabular}{@{}c@{}}{\scriptsize 1844}\\[6pt] Mittag\end{tabular}} & \multicolumn{2}{c|}{\begin{tabular}{@{}c@{}}Stand gegen\\ mittlere\\ Göttinger\\ Zeit\end{tabular}} & \begin{tabular}{@{}c@{}}Täglicher\\[6pt] Gang\end{tabular}\\
\hline\hline
Januar & 12 & $-9'$ & $11\overset{\prime\prime}{.}2$ & \TableBetween{$+0''5$} & Februar & 17 & $-6'$ & $52\overset{\prime\prime}{.}9$ & \TableBetween{$+6''5$}\\
 & 13 & 9 & 10.7 & \TableBetween{0.0} & & 18 & 6 & 46.4 & \TableBetween{6.0}\\
 & 14 & 9 & 10.7 & \TableBetween{0.8} & & 19 & 6 & 40.4 & \TableBetween{6.2}\\
 & 15 & 9 & 9.9 & \TableBetween{0.7} & & 20 & 6 & 34.2 & \TableBetween{6.4}\\
 & 16 & 9 & 9.2 & \TableBetween{0.9} & & 21 & 6 & 27.8 & \TableBetween{7.7}\\
 & 17 & 9 & 8.3 & \TableBetween{2.3} & & 22 & 6 & 20.1 & \TableBetween{6.6}\\
 & 18 & 9 & 6.0 & \TableBetween{3.3} & & 23 & 6 & 13.5 & \TableBetween{7.0}\\
 & 19 & 9 & 2.7 & \TableBetween{3.0} & & 24 & 6 & 6.5 & \TableBetween{8.3}\\
 & 20 & 8 & 59.7 & \TableBetween{3.1} & & 25 & 5 & 58.2 & \TableBetween{7.2}\\
 & 21 & 8 & 56.6 & \TableBetween{3.6} & & 26 & 5 & 51.0 & \TableBetween{7.3}\\
 & 22 & 8 & 53.0 & \TableBetween{3.7} & & 27 & 5 & 43.7 & \TableBetween{5.9}\\
 & 23 & 8 & 49.3 & \TableBetween{3.8} & & 28 & 5 & 37.8 & \TableBetween{6.4}\\
 & 24 & 8 & 45.5 & \TableBetween{3.8} & & 29 & 5 & 31.4 & \TableBetween{7.4}\\
 & 25 & 8 & 41.7 & \TableBetween{3.9} & März & 1 & 5 & 24.0 & \TableBetween{6.3}\\
 & 26 & 8 & 37.8 & \TableBetween{4.1} & & 2 & 5 & 17.7 & \TableBetween{7.4}\\
 & 27 & 8 & 33.7 & \TableBetween{4.1} & & 3 & 5 & 10.3 & \TableBetween{7.5}\\
 & 28 & 8 & 29.6 & \TableBetween{4.2} & & 4 & 5 & 2.8 & \TableBetween{7.7}\\
 & 29 & 8 & 25.4 & \TableBetween{4.4} & & 5 & 4 & 55.1 & \TableBetween{7.6}\\
 & 30 & 8 & 21.0 & \TableBetween{4.4} & & 6 & 4 & 47.5 & \TableBetween{7.5}\\
 & 31 & 8 & 16.6 & \TableBetween{4.4} & & 7 & 4 & 40.0 & \TableBetween{7.7}\\
Februar & 1 & 8 & 12.2 & \TableBetween{4.6} & & 8 & 4 & 32.3 & \TableBetween{8.2}\\
 & 2 & 8 & 7.6 & \TableBetween{4.9} & & 9 & 4 & 24.1 & \TableBetween{8.9}\\
 & 3 & 8 & 2.7 & \TableBetween{4.9} & & 10 & 4 & 15.2 & \TableBetween{8.4}\\
 & 4 & 7 & 57.8 & \TableBetween{4.7} & & 11 & 4 & 6.8 & \TableBetween{8.0}\\
 & 5 & 7 & 53.1 & \TableBetween{4.9} & & 12 & 3 & 58.8 & \TableBetween{8.2}\\
 & 6 & 7 & 48.2 & \TableBetween{4.3} & & 13 & 3 & 50.6 & \TableBetween{5.5}\\
 & 7 & 7 & 43.9 & \TableBetween{4.9} & & 14 & 3 & 45.1 & \TableBetween{4.7}\\
 & 8 & 7 & 39.0 & \TableBetween{5.1} & & 15 & 3 & 40.4 & \TableBetween{4.5}\\
 & 9 & 7 & 33.9 & \TableBetween{5.3} & & 16 & 3 & 35.9 & \TableBetween{3.8}\\
 & 10 & 7 & 28.6 & \TableBetween{4.8} & & 17 & 3 & 32.1 & \TableBetween{3.6}\\
 & 11 & 7 & 23.8 & \TableBetween{4.9} & & 18 & 3 & 28.5 & \TableBetween{3.3}\\
 & 12 & 7 & 18.9 & \TableBetween{5.2} & & 19 & 3 & 25.2 & \TableBetween{2.6}\\
 & 13 & 7 & 13.7 & \TableBetween{4.8} & & 20 & 3 & 22.6 & \TableBetween{2.3}\\
 & 14 & 7 & 8.9 & \TableBetween{5.5} & & 21 & 3 & 20.3 & \TableBetween{1.3}\\
 & 15 & 7 & 3.4 & \TableBetween{4.9} & & 22 & 3 & 19.0 & \TableBetween{0.0}\\
 & 16 & 6 & 58.5 & \TableBetween{5.6} & & 23 & 3 & 19.0 & \TableBetween{0.5}\\
 & 17 & 6 & 52.9 & & & 24 & 3 & 18.5 & \\
\end{tabular}
\end{center}
\clearpage\SourceLeaf{181}\HistoricalHead{172}{L}{VARIA.}
Bemerkungen.\quad Das Chronometer wurde jeden Tag zwei Mal, nämlich Vormittags 9 Uhr und Nachmittags 3 Uhr, verglichen: das Mittel aus beiden Vergleichungen ist in vorstehender Tafel als der Stand im Mittage angesetzt. Das Minuszeichen (\(-\)) bei dem Stande bedeutet, dass das Chronometer während des ganzen Zeitraums gegen die mittlere Zeit der Sternwarte \textls[120]{zurück} war; das Pluszeichen (\(+\)) bei dem Gange hingegen, dass es \textls[120]{schneller} ging als nach mittlerer Zeit.

Während der ersten zwei Monate, oder genauer bis Mittag den 13. März, wurde das Chronometer in einem geheitzten Zimmer aufbewahrt und die Temperatur an dem Platze, wo es stand, wird immer nahe auf \(15^0\) Reaumur zu schätzen sein, mit Ausnahme der späteren Nachtstunden, wo sie einige Grade tiefer herabgegangen sein mag. In eine tiefere Temperatur kam das Chronometer nur während der wenigen Minuten, wo es zur Vergleichung mit der Hauptuhr der Sternwarte in diese gebracht wurde.

Vom 13. März an hingegen blieb das Chronometer ununterbrochen in der Sternwarte, wo die Temperatur während des betreffenden Zeitraums (bis 24. März) sich immer sehr nahe auf \(3^0\) gehalten hat.

Aufgezogen wurde das Chronometer jeden Tag zu gleicher Stunde.

\bigskip
\begin{center}\rule{.22\textwidth}{.4pt}\end{center}
\bigskip\bigskip\Needspace{13\baselineskip}
\clearpage\endgroup

%% ---- begin parts/varia_37_dangos_181b_185.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{orig-native-181b}{}\HistoricalHead{172}{L}{VARIA.}
\pdfbookmark[0]{37. Über den d'Angosschen Kometen.}{orig-div-varia_37_dangos_181b_185-0}\hypertarget{orig-div-varia_37_dangos_181b_185-0}{}\zlabel{orig-div-varia_37_dangos_181b_185-0}\begin{center}{\large\textbf{37.\quad Über den d'Angosschen Kometen.}}\end{center}
\begin{center}[1.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}, Göttingen den 30. Mai 1846.\end{center}
\begin{center}\rule{.75\textwidth}{.4pt}\\[1pt]
{\footnotesize Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher}, V, Altona 1863, S. 163, 159.}\\[-4pt]
\rule{.75\textwidth}{.4pt}\end{center}
\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\ .\ Seit langer Zeit habe ich vielfältigst erfahren, dass bei brieflichen Discussionen über Streitfragen selten etwas herauskommt, als der Verdruss, Zeit und Mühe verschwendet zu haben.\ .\ .\ .\ .\ .\ Eine mir unvergessliche Ausnahme machte unser \textsc{Olbers}, mit dem ich sehr oft solche kleine Scharmützel gehabt habe, die allemahl (den Fall von \textsc{Dangos} Betrug abgerechnet, den
\clearpage\SourceLeaf{182}\HistoricalHead{173}{R}{ÜBER DEN D'ANGOSSCHEN KOMETEN.}
\noindent\textsc{Olbers} als durch \textsc{Encke} \textls[120]{erwiesen} ansah, ich nur wie zu einem gewissen Grade von Wahrscheinlichkeit gebracht, \textls[120]{weit} entfernt von Gewissheit\ .\ .\ .\ .\ .) auf eine befriedigende Art zum Ziele kamen.\ .\ .\ .\ .\ .

\bigskip\Needspace{13\baselineskip}
\begin{center}[2.]\end{center}
\begin{center}\rule{.6\textwidth}{.3pt}\\[2pt]{\small Astronomische Nachrichten, Bd. 66, 1866, Nr. 1574, Spalte 219---222.}\\[-4pt]\rule{.6\textwidth}{.3pt}\end{center}
\begin{center}\textls[120]{Schreiben des Herrn C.} \textsc{Behrmann} \textls[120]{an den Herausgeber.}\end{center}
\{In N. 1555 der Astron. Nachrichten[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Astronomische Nachrichten, Bd. 65, herausgegeben von C. A. F. \textsc{Peters}, 1865, Spalte 288---296.]}\endgroup] findet sich ein Aufsatz über den zweiten Cometen von 1784 von Herrn Prof. \textsc{d'Arrest}. In einer Anmerkung[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{a. a. O. Spalte 295, 296.]}\endgroup] thuen Sie der \textsc{Gauss}schen Ansicht Erwähnung, wie derselbe sich in einem Briefe an \textsc{Schumacher}[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{Siehe die vorstehend unter 1. abgedruckte Briefstelle.]}\endgroup] in dieser Sache geäussert. Es wird vielleicht Ihnen und den Lesern der Astronomischen Nachrichten angenehm sein, im folgenden kleinen Aufsatze etwas Näheres über die \textsc{Gauss}sche Ansicht zu erfahren. Es stammt diese Schrift aus dem letzten Decennium seines Lebens und scheint ganz zum Drucke oder zu sonstiger Mittheilung fertig zu sein; irgend ein unbekannter Umstand muss ihn von der Veröffentlichung abgehalten haben. Ich theile Ihnen das Manuscript hier wörtlich mit:\}

\begin{center}\textbf{Über den Dangosschen Cometen.}\end{center}
In von \textsc{Zachs} Correspondance Astronomique T. 4 p. 456\,ff. hat \textsc{Encke} gezeigt[\begingroup\GaussNewcommand{\thefootnote}{\textdagger)}\footnotemark\GaussNewcommand{\thefootnote}{[\textdagger)}\footnotetext{\textit{Imposture astronomique grossière du Chevalier D'Angos.} Dévoilée par J. F. \textsc{Encke} à Gotha. Correspondance astronomique, géographique, hydrographique et statistique du \textsc{Baron de Zach}, vol. IV, 1820, S. 456---469, Notes S. 470---474. Der Teil des \textsc{Encke}schen Aufsatzes, der einen Brief von \textsc{Olbers} wiedergibt, ist abgedruckt in \textsc{Olbers} \textit{Werken} Bd. I, 1894, S. 185---189. Vgl. auch ebenda, S. 189, 190.]}\endgroup], dass um \textsc{Dangos} angebliche Beobachtungen mit dessen parabolischen Elementen in Übereinstimmung zu bringen, ein allgemeiner Rechnungsfehler vorausgesetzt werden müsse, der alle Distanzen des Cometen von der Sonne zehnfach vergrössert habe.

\textsc{Encke} führt zugleich seine vergeblichen Versuche an, die Beobachtungen durch eine parabolische, elliptische oder hyperbolische Bahn zu erklären, und zieht daraus den Schluss, dass die Beobachtungen garnicht gemacht, sondern
\clearpage\SourceLeaf{183}\HistoricalHead{174}{L}{VARIA.}
\noindent die Positionen nur nach willkürlich angenommenen Elementen berechnet, und zum Unglück des Falsarius, unrichtig berechnet seien.

In Folge dieser Discussion hat \textsc{Olbers} in seinem 18.. gedruckten Cometenverzeichniss[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textit{Astronomische Abhandlungen} herausg. von \textsc{Schumacher} I, 1823, S. 50.]}\endgroup] den in Rede stehenden Cometen als eine schändliche Erdichtung des Ritter \textsc{d'Angos} bezeichnet, welcher Ausdruck auch buchstäblich in \textsc{Galles} Cometentafel von 1847 aufgenommen ist.

Ich gestehe, dass mir immer durch das, was von \textsc{Enckes} Untersuchung \textls[120]{vorliegt}, eine solche vernichtende Brandmarkung eines längst verstorbenen Astronomen nicht hinlänglich gerechtfertigt geschienen hat. Immerhin mag durch jene, zumal in Verbindung mit andern aus \textsc{d'Angos} Persönlichkeit geschöpften Umständen, ein solches Urtheil auf einen überaus hohen Grad von Wahrscheinlichkeit gebracht sein. Aber um dasselbe in so schneidender Entschiedenheit aussprechen zu können, musste doch die absolute Unmöglichkeit, die bekannt gemachten Beobachtungen durch eine wirkliche Bahn in richtiger Rechnung zu erklären, in ein \textls[120]{viel} helleres Licht erst gesetzt sein, als durch \textsc{Enckes} Aufsatz geschehen ist.

Dass \textsc{d'Angos} Elemente dies nicht leisten, kann als gewiss betrachtet und \textsc{Enckes} Nachweisung eines Rechnungsfehlers darf garnicht bezweifelt werden. Aber \textls[120]{das} ist gar kein Beweis für eine Erdichtung, sondern nur ein Indicium. Denn in der That, wie oft hat man wahre Facta durch falsche Hypothesen erklärt. Weiset man in einer solchen Erklärung einen wesentlichen Fehlschluss nach, so folgt daraus zunächst nur die Verwerflichkeit der Hypothese\SourceUncertain{,}{.} und noch nicht die der Thatsachen selbst. Um diese für erdichtet erklären zu können, muss erst ihre Unverträglichkeit mit feststehenden Wahrheiten nachgewiesen werden.

Alles was \textsc{Encke} von seinen in dieser Absicht geführten Rechnungen mittheilt, besteht nur in der Andeutung von 5 verschiedenen von ihm berechneten Bahnen, wobei er für die Distanz von der Erde am 15. April die Werthe 0,42, \SourceUncertain{0,25}{0.25}, 0,15, 0,051, 0,0013, successive annimmt, und dazu solche correspondirende Distanzen für den 29. April bestimmt, dass der an die Positionen dieser beiden Tage sich anschliessende Kegelschnitt die Länge des 22. April darstelle; die Abweichungen in der Breite werden in diesen 5 Bahnen 16, 14, 13, 12, \(2\tfrac{1}{2}\) Minuten. Die beiden ersten Bahnen sind Hyperbeln, die drei
\clearpage\SourceLeaf{184}\HistoricalHead{175}{R}{ÜBER DEN D'ANGOSSCHEN KOMETEN.}
\noindent letzten Ellipsen. Dass eine Bahn mit so grosser Annäherung an die Erde, wie die letzte, unzulässig ist, mag durch das was \textsc{Encke} darüber beibringt als hinlänglich erwiesen erscheinen. Wenn er aber sagt, »dass aus jener Übersicht erhelle, dass mit Vergrösserung der Distanz auch der Fehler in der Breite zunehme«, so ist doch klar, dass dieser Schluss nur so weit gültig ist, als die Versuche reichen und man bleibt ganz im Ungewissen, ob nicht bei weiterer Vergrösserung der Distanz jener Breitenfehler wieder abnehmen und vielleicht bei irgend einer Distanz auf 0 kommen könne.

Um hierüber bessere Einsicht zu erlangen, habe ich Herrn \textsc{Gould} veranlasst, eine unabhängige Bahnbestimmung nach der allgemeinen Methode zu versuchen. Seine auf die Beobachtungen vom 10., 16., 22. April gegründete Rechnung führte zu der Hauptgleichung:
\[
(9.9616862)\sin z^4=\sin(z+19^0\,37'\,39''12)
\]
\noindent welche nur die beiden reellen Auflösungen zulässt:
\[
\begin{aligned}
z&=159^0\,35'\,51''646\\
z&=340\quad 57\quad 57{,}288
\end{aligned}
\]
\noindent beide unbrauchbar, da \(\delta'=100^0\,35'\,16''21\).

Die Grösse \(\frac{\sin z^4}{\sin(z+19^0\,37'\,39''1)}\) hat einen Maximalwerth bei \(z=97^0\,12'\,31''\), dessen Logarithm \(=0{,}03\).

Es fehlt demnach nicht viel daran, dass hier noch eine oder zwei reelle Wurzeln stattfinden, die eben der grossen Annäherung an die Erde entsprechen würden.

Was die Hypothese \textls[120]{grosser} Distanzen betrifft, so dient folgendes dazu, sie ins Licht zu setzen. Bei solchen müsste die geocentrische Bahn gegen den hel[iocentrisch]en Ort der Erde concav sein; sie ist aber den Beobachtungen zufolge convex. Der grösste Kreis durch die Örter vom 10. und 22. April trifft die Ekliptik in \(270^0\,33'\,58''\) mit Neigung \(42^0\,56'\,23''\). Die Breite in diesem grössten Kreise bei Länge \(296^0\,48'\,41''\) wird \(30^0\,36'\,56''\), also Fehler \(-5'\,5''\).

Ein grösster Kreis durch die Örter vom 10. April und 1. Mai trifft die Ekliptik in \(270^0\,57'\,24''21\) mit Neigung \(43^0\,4'\,32''57\), log tang \(\ldots\) 9,9708064. Für die Längen der übrigen Tage werden die correspondirenden Breiten in diesem grössten Kreise:
\clearpage\SourceLeaf{185}\HistoricalHead{176}{L}{VARIA.}
\begin{center}
$
\begin{array}{@{}l@{\ \ }r@{\qquad}r@{\ }r@{\ }r@{\qquad}r@{\ }r@{\ }r@{\qquad}l@{\,}r@{\ }r@{}}
\text{April} & 14 & 315^0 & 3' & 12'' & 33^0 & 2' & 52''65 & - & 8' & 47''35\\
 & 15 & 312 & 31 & 1 & 31 & 48 & 37{,}51 & - & 10 & 32{,}59\\
 & 16 & 310 & 3 & 24 & 30 & 31 & 36{,}31 & - & 10 & 24{,}69\\
 & 17 & 307 & 39 & 49 & 29 & 11 & 57{,}14 & - & 11 & 10{,}86\\
 & 18 & 305 & 23 & 48 & 27 & 52 & 7{,}63 & - & 11 & 52{,}37\\
 & 22 & 296 & 48 & 41 & 22 & 10 & 57{,}52 & - & 11 & 3{,}48\\
 & 23 & 294 & 41 & 2 & 20 & 37 & 2{,}67 & - & 11 & 47{,}33\\
 & 25 & 290 & 59 & 59 & 17 & 46 & 3{,}93 & - & 8 & 54{,}07\\
 & 26 & 289 & 12 & 21 & 16 & 19 & 10{,}37 & - & 7 & 39{,}63\\
 & 28 & 285 & 47 & 48 & 13 & 28 & 1{,}07 & - & 4 & 57{,}93\\
 & 29 & 284 & 11 & 31 & 12 & 4 & 57{,}60 & - & 3 & 27{,}40\\
 & 30 & 282 & 37 & 17 & 10 & 42 & 17{,}36 & - & 13 & 23{,}64
\end{array}$
\end{center}
Der Ort der Erde war (nach Herrn \textsc{Gould}):
\begin{center}
$\begin{array}{@{}l@{\ \ }r@{\qquad}r@{\ }r@{\ }r@{}}
\text{April} & 10 & 201^0 & 49' & 20''5\\
 & 16 & 207 & 43 & 4{,}4\\
 & 22 & 213 & 33 & 2{,}8
\end{array}$
\end{center}
\noindent woraus also ersichtlich ist, dass die Convexität der geocentrischen Bahn dem heliocentrischen Ort der Erde zugekehrt war.

Nimmt man an, die Bahn sei geradlinig in unendlicher Entfernung, die die Längen vom 10., 22., 31., darstellt, so ist Perihel:
\begin{center}April 18,65700, in Arg. der Breite \(43^0\,24'\,44''\).\end{center}
\noindent Für eine andere Zeit: \(\mathrm{tang}\,v=[8{,}64187]\,(t-18{,}65700)\).
\begin{center}
$\begin{array}{@{}r@{\qquad}r@{\ }r@{\ }r@{\qquad}r@{\ }r@{\ }r@{\qquad}r@{\,}r@{\ }r@{}}
f & \multicolumn{3}{c}{\text{Ber. Arg. der Breite}} & \multicolumn{3}{c}{\text{Länge}} & \multicolumn{3}{c}{\text{Error}}\\[-3pt]
\multicolumn{1}{c}{$\downbracefill$} & \multicolumn{3}{c}{$\downbracefill$} & \multicolumn{3}{c}{$\downbracefill$} & \multicolumn{3}{c}{$\downbracefill$}\\
10{,}60619 & 19^0 & 26' & 24'' & 325^0 & 53' & 15'' & \multicolumn{3}{c}{0}\\
16{,}63819 & 5 & 33 & 28 & 310 & 28 & 15 & + & 24' & 51\\
22{,}62407 & 350 & 8 & 3 & 296 & 47 & 56 & \multicolumn{3}{c}{0}\\
26{,}66678 & 340 & 39 & 4 & 289 & 1 & 20 & - & 11 & 1\\
31{,}61826 & 330 & 23 & 38 & 281 & 7 & 58 & \multicolumn{3}{c}{0}
\end{array}$
\end{center}
Göttingen, 1866 Febr. 10.
\begin{flushright}C. \textsc{Behrmann}.\end{flushright}
\begin{center}\rule{12em}{0.4pt}\end{center}
\clearpage\endgroup

%% ---- begin parts/varia_38_antrittsvorlesung_186_208.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{186}\HistoricalHead{177}{R}{ASTRONOMISCHE ANTRITTSVORLESUNG.}\HistoricalFoot{XII.}{23}
\pdfbookmark[0]{38. Astronomische Antrittsvorlesung.}{orig-div-varia_38_antrittsvorlesung_186_208-0}\hypertarget{orig-div-varia_38_antrittsvorlesung_186_208-0}{}\zlabel{orig-div-varia_38_antrittsvorlesung_186_208-0}\begin{center}\textbf{38. Astronomische Antrittsvorlesung.}\end{center}
Es wird nicht unzweckmässig sein, --- wenn ich gleich bei Eröffnung dieser Vorlesungen mich über den Gesichtspunkt erkläre, aus dem ich sie betrachte\SourceUncertain{.}{,} damit Sie im Voraus wissen, was Sie davon zu erwarten haben. Die Kenntnisse, deren Inbegriff die Astronomie ausmacht, sind die Ausbeute von mehr als 2000jährigen Arbeiten über einen der allerreichhaltigsten Gegenstände des menschlichen Wissens, wobei die ersten Köpfe aller Zeiten alle Ressourcen des Genies und des Fleisses aufgeboten haben: selten oder nie hat man in diesem grossen Geschäfte \textls[120]{Rückschritte} gemacht; sogar die dunkeln Jahrhunderte des Mittelalters, wo die Wissenschaften doch bei den Arabern einen Zufluchtsort fanden, waren für das Fortschreiten der Astronomie nicht ganz verloren, und besonders in den beiden letztern Jahrhunderten, wo so vieles sich vereinigte, die Riesenschritte der Wissenschaft zu beschleunigen, ist sie zu einer solchen Höhe gestiegen, dass es kaum noch Einem Menschen möglich ist, ihrer in ihrem ganzen Umfang Meister zu sein. Es versteht sich also von selbst, dass wir in den wenigen Stunden, die wir in diesen Vorlesungen der Astronomie widmen, nicht dasjenige \textls[120]{erschöpfen} können, wozu kaum ein Menschenleben zureicht; dass wir nicht darauf ausgehen können, das \textls[120]{ganze} grosse Gebiet der Astronomie nach allen Details aufs vollständigste und genaueste kennen zu lernen; dass Sie nicht erwarten können, nach Anhörung dieser Vorlesungen, und wenn Sie auch kein Wort davon verlören, nun von \textls[120]{allem}, was der menschliche Geist zu Tage gefördert hat, ganz au fait zu sein. Überdiess gründen sich auch besonders die feinern Untersuchungen auf so viele und so tiefe Vorkenntnisse der reinen Mathematik, die ich wohl noch nicht durchgängig bei Ihnen voraussetzen dürfte, und endlich ist es auch nicht Ihr Zweck, sich gerade zu eigentlichen Astronomen von Profession zu bilden, was begreiflich auch hier eben so wenig oder vielmehr noch weniger als bei andern Wissenschaften durch Vorlesungen geschehen kann. --- Lassen Sie uns also die \textls[120]{Absichten}, die man bei Anhörung astronomischer Vorlesungen haben kann, etwas näher ins Auge fassen. Ich stelle mir vor, dass man in dieser Rücksicht vorzüglich \textls[120]{drei} Klassen von Zuhörern
\clearpage\SourceLeaf{187}\HistoricalHead{178}{L}{VARIA.}
\noindent unterscheiden kann. Einige wünschen, von den allgemein interessantesten Wahrheiten der Astronomie eine deutliche Einsicht zu erhalten, weil es eines gebildeten Menschen unwürdig ist, ganz Fremdling darin zu sein, weil diese Wahrheiten für eine sehr natürliche Wissbegierde einen so hohen Reiz haben; es fehlt ihnen aber zu sehr an tiefern mathematischen Vorkenntnissen, als dass sie in das Innere der Untersuchungen eindringen könnten, und sie sind daher zufrieden, von solchen Nachforschungen, deren Detail ihnen unzugänglich ist, nur die Hauptresultate zu wissen und eine Idee von der Art zu erhalten, \textls[120]{wie} sie haben gefunden werden können. Die Forderungen und Wünsche dieser Klasse, welche man die Klasse der th[eoretischen] Dilett[anten] nennen könnte, werden hauptsächlich auf eine recht klare und ausführliche Behandlung der Elementargegenstände und auf die Auswahl von solchen Wahrheiten und Lehren gehen, die interessant sind, ohne schwer zu sein, so wie auf die Weglassung von allem, was ihnen unverständlich und also unnütz sein würde. Zu einer zweiten Klasse rechne ich diejenigen, die sich nicht bloss auf das theoretische Wissen des Allgemein Interessantesten einschränken, sondern sich zugleich zu einer gewissen praktischen Thätigkeit vorbereiten wollen, ohne darum weder eigentliche praktische Astronomen werden, noch die tiefsten Geheimnisse der Theorie ergründen zu wollen. Dies wären die praktischen Dilettanten. Unter praktischer Thätigkeit verstehe ich hier nicht das blosse indolente Besehen der eclatantesten Gegenstände des Himmels, als des Mondes und seiner Flecken, der Planeten, der Sonne, der Nebelsterne u.\ dergl.\ durch Fernröhre, denn dies wäre noch mehr die Sache des \textls[120]{bloss} theoretischen Dilettanten, indem dazu weiter eben keine besondern Kenntnisse oder Fertigkeiten gehören, sondern ich verstehe darunter die Beschäftigungen mit solchen Beobachtungen, die zu einem gewissen Zwecke führen, und die selbst für den Astronomen ihren Werth, und manchmal einen grossen Werth haben können, wozu also wenigstens gehört, dass man im Stande sei, genaue Zeitbestimmungen zu machen, die Polhöhe zu bestimmen, genaue Mittagslinien zu ziehen, auch wohl Planeten- und Kometenörter zu beobachten u.\ dergl., ferner dass man es im astronomischen Kalkül so weit gebracht habe, um die gemachten Beobachtungen selbst berechnen und Resultate daraus ziehen zu können. Wer sich zu dieser Klasse zählt, wird nun auch schon tiefer einzudringen und von viel mehrern Gegenständen gründlich belehrt zu sein wünschen: die meisten
\clearpage\SourceLeaf{188}\HistoricalHead{179}{R}{ASTRONOMISCHE ANTRITTSVORLESUNG.}\HistoricalFoot{}{23*}
\noindent Theile der sphärischen Astronomie werden ihm unentbehrlich sein, wenn er bei seinen Beschäftigungen nicht bloss mechanisch zu Werke gehen, sondern auch die Gründe seiner Operationen gehörig einsehen will. Er wird zugleich wünschen, die brauchbarsten astronomischen Werkzeuge, ihre Einrichtung und Behandlungsart nicht bloss theoretisch, sondern auch praktisch kennen zu lernen: es muss ihm also Gelegenheit gegeben werden, selbst Hand anzulegen, selbst zu beobachten und aus der Beobachtung durch den Kalkül Resultate zu ziehen. Um sich aber auch \textls[120]{Fertigkeit} in solchen praktischen Beschäftigungen zu erwerben, ist freilich die Zeit eines Kollegiums, das alle Haupttheile der Astronomie befassen soll, viel zu kurz, und begreiflich kann jene nur nach und nach durch fortgesetzte Übung erlangt werden. Zu der dritten Klasse endlich werden diejenigen zu rechnen sein, die sich selbst bei ihrem Studium der Astronomie keine Schranken setzen, und sich also nicht scheuen, sich alle nötigen Hülfskenntnisse zu erwerben, um von allen Theilen der Astronomie eine möglichst gründliche und vollständige Kenntniss zu erhalten. Nach dem, was ich gleich anfangs erklärt habe, wird diess nur durch anhaltend fortgesetztes eignes Studium geschehen können, und nicht durch blosse Vorlesungen. Der mündliche Unterricht soll bloss zum Wegweiser bei den ersten Schritten dienen, soll verhüten, dass sich irrige Ansichten nicht anfangs festsetzen und dass man nicht unrechte und unzweckmässige Wege einschlage, soll Gelegenheit geben, das mathematische Vorstellungsvermögen und das \textls[120]{eigene} Nachdenken zu üben, mit einem Worte, der mündliche Unterricht soll bis dahin führen, von wo aus man durch eignes Studium weiter fortgehen kann. Über einen \textls[120]{gewissen} Punkt hinaus ist in den mathematischen Wissenschaften der mündliche Unterricht nicht bloss überflüssig, sondern sogar schädlich: man muss nicht von Anfang bis zu Ende seiner Bahn einen Hofmeister nöthig haben, sondern mit der Zeit selbst mündig werden; gewiss ist es hundertmal mehr werth, wenn man sich eine Schwierigkeit durch eigne Anstrengung löset, als wenn man immer und immer fremder Zurechtweisung bedarf, eben so wie die gelungenen Resultate des eignen Nachdenkens immer hundertmal mehr werth sind, als alle erborgte fremde Weisheit. Freilich muss man auch von der andern Seite sich nicht zu früh der Nothwendigkeit mündlicher Belehrung überhoben glauben: so lange man bei dem Studium von Schriften, die nicht notorisch fehlerhaft, dunkel und undeutlich geschrieben sind, noch
\clearpage\SourceLeaf{189}\HistoricalHead{180}{L}{VARIA.}
\noindent oft anstösst und Schwierigkeiten findet, die man sich nicht selbst heben kann, ist die mündliche Belehrung immer noch unentbehrlich.

Der Lehrer der Astronomie, der bloss Zuhörer aus \textls[120]{einer} dieser Klassen von ganz gleichen Vorkenntnissen und von gleichen Absichten hat, wird nun leicht die Auswahl der Gegenstände den Wünschen und Bedürfnissen derselben gemäss treffen und den Vortrag danach einrichten können. Inzwischen lassen sich zwischen jenen Klassen noch vielerlei Abstufungen denken, und bei einem gemischten, wenn auch nicht zahlreichen Auditorium wird nicht bei allen eine völlige Gleichheit in Vorkenntnissen und Übung vorauszusetzen sein. Der Lehrer, der ohnehin hierüber nicht genau unterrichtet sein kann, wird also suchen müssen, nach Möglichkeit allen Genüge zu leisten, aber eben deswegen muss auch jeder einzelne Zuhörer billig genug sein, den Vortrag nicht bloss nach \textls[120]{seinen} individuellen Wünschen eingerichtet zu verlangen. Der Geübtere muss sich gefallen lassen, dass auch öfters Gegenstände ausführlich entwickelt werden, die er vielleicht schon nach einigen Winken fasst oder schon weiss; der weniger Geübte darf nicht verlangen, dass schlechterdings alle Untersuchungen ausgeschlossen werden, die über seine Zwecke hinaus liegen, oder dass diejenigen nur oberflächlich behandelt werden, wozu ihm die Vorkenntnisse fehlen[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Der hier endende, mit den Worten »Der Lehrer der Astronomie« beginnende Absatz ist in der Handschrift mit der Bemerkung »fällt weg« versehen.]}\endgroup].

Dies m[eine] H[erren] sind meine Ansichten über den Vortrag der Astronomie überhaupt, und ich werde den meinigen so anzuordnen suchen, wie es mir nach dem, was ich von Ihren Absichten und Vorkenntnissen weiss, am zweckmässigsten scheint. Sie haben alle in den mathematischen Vorkenntnissen schon einen guten Grund gelegt, und ich werde daher nicht nöthig haben, weder bei den leichtern Gegenständen gar zu ausführlich, noch bei den schwierigern gar zu furchtsam zu sein, und darin bei oberflächlichem Halbwissen stehen zu bleiben. Bei unsrer beschränkten Zeit werden freilich viele Untersuchungen nur summarisch vorgenommen werden können; in solchen Fällen werde ich Sie immer mit den besten Schriften bekannt machen, und solche, die ich in meiner eigenen Sammlung habe, selbst vorlegen, damit Sie sich, wenn Sie Zeit und Lust haben, künftig selbst weiter unterrichten können. Sollte ich hie und da Sätze voraussetzen müssen, die Ihnen nicht allen be-
\clearpage\SourceLeaf{190}\HistoricalHead{181}{R}{ASTRONOMISCHE ANTRITTSVORLESUNG.}
\noindent kannt oder geläufig wären, oder sollte Ihnen sonst in meinem Vortrage etwas dunkel und unverständlich gewesen sein, so rechne ich darauf, dass Sie mir es anzeigen, und immer werde ich mir ein Vergnügen daraus machen, Ihnen die nöthigen Erläuterungen zu geben.

Zunächst ist diese Vorlesung eigentlich freilich nur der \textls[120]{theoretischen} Astronomie gewidmet; inzwischen sollen Sie doch die Erscheinungen des Himmels nicht bloss vom Hörensagen sondern durch eigene Anschauung kennen lernen; auch würde selbst die theoretische Einsicht mangelhaft bleiben, ohne einige Bekanntschaft mit der Einrichtung u[nd] Theorie derjenigen Messwerkzeuge, die nach dem heutigen Zustande der Astronomie die brauchbarsten sind, und da Ihre Anzahl so klein ist, so wird es füglich angehn. dass Sie sich durch eigenes Handanlegen mit dem Gebrauch der Instrumente noch bekannter machen. Um sich aber für die eigentliche Praxis zu bilden, ist wie Sie begreifen, die Zeit in diesem Kollegio viel zu kurz und dazu bedarf es nothwendig einer länger fortgesetzten Übung.

Ich habe bisher von den Zwecken gesprochen, die man durch astronomische Vorlesungen überhaupt und durch die gegenwärtige insbesondere zu erreichen erwarten kann; hieran schliesst sich nun sehr natürlich die Frage, welches ist die zweckmässigste Ordnung, in der die verschiedenen Haupttheile der Astronomie vorgetragen werden können? Um dies zu entscheiden, werden wir also den Anfang mit den Fragen machen müssen: was \textls[120]{ist} die Astronomie überhaupt und welches sind die verschiedenen Haupttheile der Astronomie?

\begin{center}--\end{center}

Der Gegenstand der \textls[120]{Astronomie} oder \textls[120]{Sternkunde} sind die sämmtlichen Weltkörper, insofern \textls[120]{wir} eine wissenschaftliche Kenntniss von ihnen haben. Die Definition würde zu vermessen sein, wenn wir unbedingt sagen wollten, \textls[120]{alle} Weltkörper seien der Gegenstand der Astronomie, denn es ist nicht bloss möglich, sondern höchst wahrscheinlich, dass es manche Weltkörper von ganz eigener Art geben kann, deren Existenz uns ganz unbekannt bleibt. Also nach dem heutigen Zustande der Wissenschaft beschäftigt sie sich mit der Sonne, mit den 10 Hauptplaneten, wozu auch unsere Erde selbst, insofern sie den übrigen Hauptplaneten ganz ähnlich ist, als der 11-te kommt, dem Monde, den Monden oder Trabanten der andern Planeten, den Saturnsringen, den Kometen, den Fixsternen und Nebelflecken. Von allen diesen
\clearpage\SourceLeaf{191}\HistoricalHead{182}{L}{VARIA.}
\noindent Weltkörpern gehört nun aber eigentlich in die Astronomie nur das, was wir wirklich \textls[120]{wissen}, was auf zuverlässige Beobachtung gegründet, durch reiflich durchdachtes Raisonnement und strengen Calcül daraus gefolgert und durch vollkommene, niemals gestörte Übereinstimmung unwidersprechlich bestätigt ist. Nicht aber schlecht begründete Vermuthungen, müssige Träume und aus der Luft gegriffene Hypothesen. Über die natürliche Beschaffenheit der Weltkörper wissen wir aber im Grunde nur sehr wenig, und die Astronomie als exacte Wissenschaft kann daher von den Vermuthungen darüber nur wenige und nur solche aufnehmen, die mit grosser Vorsicht den Regeln der Analogie gemäss gebildet sind. Das \textls[120]{Meinen} in der Astronomie hört erst da auf und das eigentliche Wissen fängt bei den Gegenständen an, die einer mathematischen Behandlung fähig sind: und das sind die Grösse und Gestalt der H[immels-]K[örper], ihre Entfernungen, ihre gegenseitigen Lagen und ganz \textls[120]{vorzüglich} die Veränderungen in den gegenseitigen Lagen oder mit andern Worten, die \textls[120]{Bewegungen}. In der That, ist die Untersuchung der Bewegung der H[immels-]K[örper] verglichen mit dem, was wir sonst von ihnen wissen, von einem solchen überwiegenden Umfange, dass einige Schriftsteller dadurch veranlasst sind, die Astronomie schlechthin als die Wissenschaft von der Bewegung der H[immels-]K[örper] zu definiren, nach dem Grundsatze, a potiori fit denominatio. Diese Definition ist nun freilich für unsere heutige Astronomie zu enge, indess bei der Alten Astronomie war dies weniger der Fall, da wir unsre Kenntnisse von der Grösse und Gestalt der W[elt-]K[örper] nur der Erfindung der Fernröhre verdanken, die den Alten unbekannt waren. Die Alten mussten sich also bloss auf die Bewegung der W[elt-]K[örper] und die Erforschung ihre Gesetze einschränken, daher auch der Name Astronomie sehr schicklich gewählt war. Der Name Sternkunde ist auch sehr gut gewählt, insofern das Wort Sterne in weiterer Bedeutung genommen wird und alle H[immels-]K[örper] darunter verstanden werden. Der deutsche Sprachgebrauch ist hier etwas unbestimmt; im engern Verstande braucht man sonst Stern nur für Fixstern, und dann pflegt man für den allgemeinern Begriff das Wort Gestirn zu gebrauchen; indess ist der Sprachgebrauch auch hierin schwankend und manche verstehen unter Gestirn den Inbegriff gehörig nahe zusammenstehender Fixsterne, oder was man sonst ein Sternbild nennt\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Französisch: astre, étoile; lateinisch: sidus, stella.}\endgroup.
\clearpage\SourceLeaf{192}\HistoricalHead{183}{R}{ASTRONOMISCHE ANTRITTSVORLESUNG.}
Insofern nun die Bewegungen der H[immels-]K[örper] der Hauptgegenstand der Astronomie sind, ist klar, dass diese Wissenschaft uns auf folgende 3 Fragen die Antwort geben muss:
\begin{list}{}{\setlength{\leftmargin}{3.2em}\setlength{\labelwidth}{1.4em}\setlength{\labelsep}{.5em}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}\setlength{\topsep}{0pt}}
\item[1.] Welches sind die Bewegungen der Himmelskörper und nach was für Gesetzen geschehen sie,
\item[2.] Welches sind die Ursachen dieser Bewegungen und wie sind sie es;
\item[3.] Was für Erscheinungen haben diese Bewegungen zur Folge.
\end{list}
Wenn es bloss die Absicht wäre, die Lehren der Astronomie oder die Antwort, die sie auf diese 3 Fragen gibt zu \textls[120]{wissen}, so würde es am zweckmässigsten sein, diese drei Fragen entweder in derselben Ordnung, wie ich sie aufgestellt habe vorzunehmen oder auch statt der ersten, mit dem 2\textsuperscript{ten} Theile anzufangen, nämlich von dem Princip der allgemeinen Schwere (welches eben die Antwort der zweiten Frage ist) auszugehen, zu zeigen, was für Bewegungen hieraus nothwendig erfolgen müssen und endlich zu untersuchen, was für Phänomene diese Bewegungen \textls[120]{uns} darbieten müssen, insofern wir sie aus einem selbst bewegten Standorte betrachten. Diese Ordnung, welche man die synthetische nennen könnte, ist auch wirklich von verschiedenen Schriftstellern gewählt: indess ist es aus zwei Gründen nicht rathsam, sie beim ersten Unterrichte zu befolgen. \textls[120]{Einmal} weil dann gerade bei den ersten Schritten schon sehr feine mathematische Kenntnisse nöthig sind, noch mehr aber \textls[120]{zweitens} des wegen, weil man auf diesem Wege nicht sieht, auf welche Art man zu den Kenntnissen gelangt ist und also auch von ihrer Wahrheit keine recht vollständige und lebendige Überzeugung erhält. Zur Erreichung \textls[120]{dieses} Zwecks wird es vortheilhafter sein, ein gerade umgekehrtes also analytisches Verfahren zu befolgen: Man wird also 1) von den Phänomenen der scheinbaren Bewegungen ausgehen, und zwar von solchen, welche das Resultat der einfachsten Beobachtung sind, ohne sich durch eine zu scrupulöse und detaillirte Erschöpfung aller etwaigen kleinen Anomalien oder Modificationen zu zerstreuen; hiernächst 2) durch eine sorgfältige Zergliederung dieser scheinbaren Bewegungen, die wahren Bewegungen und ihre Gesetze entwickeln, durch deren genaue Kenntniss man dann im Stande sein wird, die vorher nur in unvollkommenen Umrissen bekannten scheinbaren Bewegungen vollständiger und schärfer zu bestimmen, und also durch stets fortgesetzte Vergleichung der Theorie und der beobachteten Erscheinung jene (die Theorie) zu prüfen,
\clearpage\SourceLeaf{193}\HistoricalHead{184}{L}{VARIA.}
\noindent immer neu zu bestätigen und so auf den Gipfel der Gewissheit zu bringen: endlich 3) wird man durch die Betrachtung der Gesetze, welche allen Bewegungen der H[immels-]K[örper] zum Grunde liegen, auf die Spur des grossen Princips geleitet werden, aus dem jene alle wie aus Einer Quelle abstammen, man wird sich zu dem allgemeinen Gravitations-Princip erheben, und darin den Ursprung nicht allein von allen Bewegungsgesetzen sondern auch von den kleinern Anomalien und Störungen erkennen, die die Beobachtung vorher wohl ahnen liessen, die aber solange ein Räthsel bleiben mussten, als man mit ihrer Quelle unbekannt war.

Das ist eine gedrängte Darstellung des zu befolgenden Ganges, welcher soviel als möglich derselbe sein wird, wie die Lehren der Astronomie entweder wirklich gefunden sind, oder wie sie hätten gefunden werden können, wenn man allemal den kürzesten und geradesten Weg eingeschlagen hätte: ein solches Verfahren ist natürlich am lehrreichsten und zugleich am angenehmsten, indem man dabei stets wenigstens etwas ähnliches von dem Gefühl der ersten Erfinder haben wird, dagegen das synthetische Verfahren, wo man ganz den Faden der Entdeckung verliert, und von der Menge und Grösse der Wahrheiten gleichsam erdrückt wird, etwas demüthigendes haben muss. Durch die Darstellung, die ich so eben gemacht habe, werden nun auch die Grenzen der 3 Haupttheile der Astronomie sichtbar werden. Die Phänomene der scheinbaren Bewegungen der Himmelskörper oder der Veränderungen in der relativen Lage der Himmelskörper gegen die Erde entstehen aus der Kombination der absoluten Bewegungen der H[immels-]K[örper] mit den Bewegungen der Erde. Diese letzteren sind aber, wie wir in der Folge sehen werden, oder vielmehr, wie Sie bereits wissen, zwiefach, nämlich eine tägliche Umwälzung um ihre Axe (Rotation) und eine progressive jährliche um die Sonne. Diejenigen Phänomene nun\SourceUncertain{,}{.} die bloss in der täglichen Umwälzung der Erde um ihre Axe ihren Grund haben, und welche wegen der Schnelligkeit ihres Entstehens und Vergehens zuerst auch dem rohesten Beobachter in die Sinne fallen, sind Gegenstand der \textls[120]{sphärischen} Astronomie. Da werden also betrachtet der Aufgang und Untergang der Gestirne, ihre verschiedenen scheinbaren Bewegungen in Beziehung auf den Horizont und Meridian und die Umstände, wovon diese Bewegungen abhängig sind, oder wodurch sie modificirt werden. Unter diese Umstände gehören also die Polhöhe
\clearpage\SourceLeaf{194}\HistoricalHead{185}{R}{ASTRONOMISCHE ANTRITTSVORLESUNG.}\HistoricalFoot{XII.}{24}
\noindent des Ortes, das Allgemeine von der Gestalt der Erde, die Parallaxe, die Refraction, die Lage der Himmelskörper gegen einander und gegen gewisse Ebnen, als den Äquator, folglich ihre gerade Aufsteigung und Abweichung, Länge und Breite, endlich die Anwendung jener scheinbaren Bewegungen zur Abmessung der Zeit.

Von denjenigen Erscheinungen der H[immels-]K[örper], die in der jährlichen Bewegung der Erde um die \(\odot\) und in der eigenen Bewegung der W[elt-]K[örper] selbst ihren Grund haben, nimmt die sphärische Astronomie nur ganz im Allgemeinen einige auf, ohne welche die ihr eigenthümlichen Lehren nicht wohl verständlich sein würden, als z. B. das allgemeine von der jährlichen scheinbaren Bewegung der Sonne. Die nähere Erörterung dieser Erscheinungen hingegen überlässt sie dem 2\textsuperscript{ten} Theile der Astronomie, der \textls[120]{theorischen} Astronomie, weil das eigenthümliche Geschäft dieser, nämlich die Ausmittelung der wahren Bew[egungen] der H[immels-]K[örper] selbst, mit der Betrachtung der Erscheinungen, worauf sich jene gründen muss, gar zu genau verwebt ist. Der dritte Theil endlich, die physische Astronomie zeigt, wie die a posteriori aus den Erscheinungen abgeleiteten Gesetze der Bewegungen alle nur die Folgen Einer grossen, allgemein verbreiteten und überall auf gleiche Art wirkenden Naturkraft sind. Indem sie sich nicht darauf einlässt[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{In der Handschrift steht \textls[120]{einzulassen}.]}\endgroup] die Ursache dieser Kraft weiter erklären zu wollen, sondern bloss ihr Dasein als durch die Erscheinung unwidersprechlich bewiesen annimmt, ist ihr Geschäft die \textls[120]{Wirkungen} derselben mit Hilfe der feinsten Analyse zu entwickeln: zuerst die Bewegung der H[immels-]K[örper] in Kegelschnitten nach den \textsc{Kepler}schen, in der theorischen Astronomie gefundenen Gesetzen als die nothwendige Wirkung der wechselseitigen Anziehung 2\textsuperscript{er} Weltkörper zu zeigen, sodann die Störungen in jenen Bewegungen, die eine Folge der wechselseitigen Anziehung \textls[120]{mehrerer} W[elt-]K[örper] sind zu bestimmen, also die Perturbationen der Hauptplaneten unter einander, die allmählige Vorrückung ihrer Bahnen, die Ungleichheiten in der Bewegung des Mondes, endlich auch die Gestalt der Weltkörper, deren Theile sich nach den Gesetzen der wechselseitigen Anziehung in einen Zustand des Gleichgewichts gesetzt haben, [sowie] die Störungen der Rotation durch Veränderung der Lage der Ro-
\clearpage\SourceLeaf{195}\HistoricalHead{186}{L}{VARIA.}
\noindent tationsaxe zu entwickeln. Diese Untersuchungen sind der Triumph des menschlichen Verstandes, allein sie gehören zu den schwersten der Astronomie, erfordern die Anwendung der feinsten Kunstgriffe der Analyse und sind von einem solchen Umfang, dass uns schwerlich in unserem Collegio Zeit bleiben wird, in das innere derselben einzudringen.

Erlauben Sie mir nun noch, über die gegebenen Erklärungen einige Anmerkungen hinzuzufügen. Zuerst muss ich ein Paar Worte über den Ausdruck \textit{scheinbar} sagen. Nach dem gewöhnlichen deutschen Sprachgebrauche hängt diesem Worte der Nebenbegriff des \textls[120]{Irrthums} an: man denkt bei scheinbar immer an Schein, an Täuschung; also das Scheinbare denkt man sich immer als im \textls[120]{Widerspruch} mit dem Wahren. Wer diesen Begriff mit dem Worte verbindet, muss sich billig wundern, wenn die Astronomen die sphärische Astr[onomie] als die Lehre von den scheinbaren Bewegungen und die theorische als die Lehre von den wahren Bewegungen definiren; er wird natürlich fragen, ob es denn durchaus nothwendig sei, sich den Weg zur Wahrheit durch den Irrthum zu bahnen, und noch mehr, ob es nothwendig sei, sogar eine ganze \textls[120]{Hauptabtheilung} bloss dazu zu widmen, den Irrthum zu lehren. Allein dies Räthsel löst sich sogleich durch die Bemerkung auf, dass die Astronomen mit dem Worte scheinbar den Nebenbegriff des Irrthums \textls[120]{nicht} verbinden; \textls[120]{ihnen} ist das Scheinbare an einem Phänomen, das, was unmittelbar durch die Sinne wahrgenommen wird, \textls[120]{ohne} Einmischung eines Urtheils, dagegen im gemeinen Sprachgebrauch darunter verstanden wird, das, was die Sinne wahrnehmen \textls[120]{mit} Einmischung eines Urtheils und zwar eines irrigen Urtheils: der Astronom braucht das Wort in \textls[120]{seinem} Sinn, weil die Sprache kein besseres hat. Die ausländischen Sprachen, die lateinische, französische, englische, italienische, sind hierin glücklicher, indem den Wörtern \textls[120]{apparens} etc. der Nebenbegriff des falschen nicht anklebt. Ist demnach z. B. von scheinbarer Bewegung die Rede, so wird damit nicht gesagt, wenigstens liegt es nicht in den Worten, dass die Bewegung nur Schein, nur eingebildet ist, sondern dass die Sinne eine Bewegung, d. h. \textls[120]{hier bloss} eine Veränderung der Lage gegen unsere Erde wahrnehmen; lediglich dies einfache Factum wird bezeichnet, ohne hier zu entscheiden, ob diese Erscheinung von wirklicher absoluter Bewegung des Gegenstandes oder von Bewegung der Erde oder von Bewegung beider herrühre; in sofern ist also hier von
\clearpage\SourceLeaf{196}\HistoricalHead{187}{R}{ASTRONOMISCHE ANTRITTSVORLESUNG.}\HistoricalFoot{}{24*}
\noindent Irrthum oder falschem Schein nicht die Rede, denn die \textls[120]{Sinne} urtheilen nie falsch, sondern gar nicht. Um also das Resultat dieser Bemerkung kurz zusammenzufassen, so versteht man in der Astr[onomie] unter scheinbar das, was und wie es \textls[120]{erscheint}, im gem[einen] Leben hingegen das, was bloss zu sein \SourceUncertain{\textls[120]{scheint}}{scheint}.

Eine zweite Bemerkung betrifft die Grenzlinie zwischen der sphärischen und theorischen Astronomie überhaupt. Es ist zwar nicht zu leugnen, dass ganz \textls[120]{scharfe} Grenzen zwischen den verschiedenen Abtheilungen einer Wissenschaft nicht immer möglich sind, und wenn es auch möglich wäre, ganz scharfe Grenzen wirklich zu ziehen und genau zu bestimmen, wo diese Wahrheit in die eine und jene in eine andere Abtheilung zu setzen ist, so würde es doch wenigstens in einer rationellen Wissenschaft, wo immer ein Satz auf den andern gegründet werden muss, nicht immer ausführbar sein, solche Grenzlinien aufs strengste zu respectiren und in einer vorhergehenden Abtheilung durchaus nichts zu berühren, was eigentlich erst in eine spätere gehört. Aus diesem Grunde würde es also eine Art von Mikrologie sein, wenn man es mit diesen Abtheilungen gar zu genau nehmen wollte: wenn indessen viele Schriftsteller auch in Hauptpunkten nicht consequent und ihrer eigenen Definition nicht treu bleiben, so verdient dies wohl, dass man die Aufmerksamkeit einige Augenblicke darauf richte, zumal da durch dergleichen Betrachtungen die Begriffe selbst noch mehr aufgehellet und geordnet werden. Eine solche Inconsequenz finde ich nun beinahe bei allen Schriftstellern in den Erklärungen der sphärischen und theorischen Astronomie. Jene definiren sie nämlich als die Lehre von den scheinbaren Bewegungen, diese als die Lehre von den wahren Bewegungen. Da nun die wahren, d.\ i. absoluten Bewegungen durchaus kein Gegenstand der Beob[achtungen] sind, sondern bloss durch \textls[120]{Schlüsse} aus den scheinbaren Bewegungen, welche \textls[120]{allein} die Erfahrung hergibt, abgeleitet werden müssen, so muss man nach jener Definition natürlich schliessen, dass die sphärische Astronomie der wissenschaftlich geordnete Inbegriff \textls[120]{alles} dessen sei, was die Beobachtungen über die scheinbaren Bewegungen darbieten, dass sie so zu sagen den Stoff liefern, welchen nachher die theorische Astronomie als blosse rationelle Wissenschaft verarbeitet, um die Kenntniss der wahren Bewegungen daraus abzuleiten. Wenn Sie nun aber nach der Hand nachsehen, \textls[120]{was} alle Schriftsteller in der sphä-
\clearpage\SourceLeaf{197}\HistoricalHead{188}{L}{VARIA.}
\noindent rischen Astronomie vortragen, so werden Sie finden, dass jene Voraussetzung gar nicht Statt hat. Allerdings beschäftigt sich die sph[ärische] A[stronomie] mit scheinbaren Bewegungen und \textls[120]{bloss} mit sch[einbaren] Bew[egungen], aber keineswegs umfasst sie vollständig das \textls[120]{ganze} Gebiet der sch[einbaren] Bew[egungen]; diejenigen \textls[120]{die} sie betrachtet, sind zwar allerdings die am meisten in die Augen fallenden (nämlich die, die mit der scheinbaren täglichen Bewegung zusammenhängen), aber doch im Grunde nur die allereinfachsten; hingegen um die viel intricateren und eben deswegen viel merkwürdigeren sch[einbaren] Bew[egungen], die von der eigenen Bewegung der H[immels-]K[örper] und von der jährlichen Bewegung der \SignEarth{} abhängen, als z. B. das scheinbare Vor- und Rückwärtsgehen und Stillstehen der Planeten, die bizarren scheinbaren Bewegungen der Kometen, die feineren Phänomene in den sch[einbaren] B[ewegungen] des \SignMoon{} und der \SignSun, bekümmert sie sich entweder gar nicht, oder entlehnt nur einige allgemeine Resultate davon, ohne welche die ihr eigenthümlichen Lehren unvollständig sein würden. Alle jene scheinbaren Bewegungen kommen erst in der theorischen Astronomie vor, aber nicht etwa als abgesonderte erste Abtheilung derselben (denn sonst würde ja nichts hindern, sie der Definition zu folge mit in die sphärische Astronomie zu nehmen) sondern in genauer Verbindung mit den daraus abgeleiteten wahren Bewegungen, so dass also die theorische Astr[onomie] halb Erfahrungs-Wissenschaft, halb rationelle Wissenschaft ist.

Durch diese Bemerkung wird die Erklärung, die \textls[120]{ich} vorhin von den drei Hauptabschnitten der Astr[onomie] gegeben habe, mehr ins Licht gesetzt[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Die Handschrift hat »setzen«.]}\endgroup]; ich füge nun noch eine dritte Bemerkung hinzu, über den Ausdruck \textls[120]{physische Astronomie}. Nach meiner vorhin gegebenen Darstellung verstehen wir darunter die Entwicklung der wahren Bewegungen als Folgen des Princips der allgemeinen Schwere, und diesen Begriff verbinden mit jenem Ausdruck alle bessern Schriftsteller: indess findet man, dass einige Schriftsteller --- freilich nur solche, denen \textls[120]{jene} phys[ische] Astron[omie] eine terra incognita ist --- das Wort phys[ische] Astron[omie] in einem ganz und gar verschiedenen Sinne gebrauchen und darunter das wenige, was wir über die physikalische Beschaffenheit der Weltkörper selbst, ihre Oberfläche, Atmosphäre, über die Sonnen-
\clearpage\SourceLeaf{198}\HistoricalHead{189}{R}{ASTRONOMISCHE ANTRITTSVORLESUNG.}
\noindent flecken etc., das wenige sage ich, was wir über diese Gegenstände wissen, und das viele, was darüber vermuthet und geträumt, erdichtet und gefaselt ist, verstehen. Es ist immer gut, diesen Solöcismus zu kennen\SourceUncertain{,}{.} weil sonst leicht lächerliche Missverständnisse entstehen können.

Ich beschliesse diese Auseinandersetzung über die 3 Haupttheile der Astr[onomie] mit einem nicht übel gewählten Gleichnisse von \textsc{Schubert} (Pop[uläre] Ast[ronomie, Theil I], p. 152)[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{In \textsc{Friedrich Theodor Schubert}, \textit{Populäre Astronomie}, erster Theil, Hamburg, bei \textsc{Perthes} \& \textsc{Besser} 1804 (neue wohlfeile Ausgabe 1834) S. 152 heisst es: »Die Himmels-Sphäre, mit den unzähligen Bewegungen, die in ihrem Innern verrichtet werden und sich uns nur an ihrer Oberfläche zeigen, ist die grosse Uhr des Universums, eine Maschine aus unzähligen Rädern zusammengesetzt, die in der That die einzige vollkommen gleichförmige Bewegung darbietet, wodurch wir die Zeit genau messen können: sie ist der grosse Regulator, nach dem alle von Menschen Händen verfertigten Uhren geprüft und berichtigt werden müssen. Die Oberfläche der Sphäre ist das Zifferblatt, die scheinbaren oder sphärischen Bewegungen sind die Zeiger, die durch ihren Umlauf Secunden, Minuten, Stunden, und Jahrtausende anzeigen: die wahren Bewegungen, die im Inneren dieser Maschine vorgehen, sind das Räderwerk, dessen einfachste und zweckmässigste Anordnung zur Erkenntniss des wahren Welt-Systems führt: die physische Kraft endlich, die alle diese Räder treibt, und dadurch den Zeiger in Bewegung setzt, ist die Schwere, der Pendel, oder die Federkraft der Uhr. Die sphärische Astronomie betrachtet bloss das Zifferblatt und den Gang der Zeiger, und lehrt, wie jede wahre Zeit dadurch angegeben wird: die theorische nimmt die Uhr auseinander, um die Zusammensetzung ihres Räderwerks zu untersuchen; die physische Astronomie findet endlich die erste, alles in Bewegung setzende Kraft der Schwere. Diese Vergleichung scheint am deutlichsten zu zeigen, nach welcher Ordnung der Mechanismus des Weltbaus studirt werden müsse. Wer den Bau einer Uhr untersuchen will, fängt mit dem Zifferblatt und der Bewegung der Zeiger an, betrachtet dann die Räder, die den Zeigern am nächsten sind, oder mit ihnen in unmittelbarer Verbindung stehen, und geht nach und nach zu den entferntern Rädern fort, bis er endlich durch diese analytische Methode zu dem letzten Rade kömmt, das unmittelbar vom Pendel in Bewegung gesetzt wird.«]}\endgroup]. Dies Gleichniss ist allerdings ganz glücklich gewählt, indess freilich darf man bei der Ähnlichkeit zwischen der grossen H[immels-]Uhr und unsern Werkzeugen nicht zu sehr ins Einzelne gehn, sonst zeigt sich auch hier das Omne simile claudicat. Wir können, wenn ich in \textsc{Schuberts} Metapher mich ausdrücken darf, die grosse Welten-Uhr und ihre einzelnen Räder \textls[120]{nicht} aus einandernehmen, wie unsere Taschen-Uhren, sondern wenn das Zifferblatt einmal die scheinbare Bewegung vorstellen soll, so ist dieses das einzige, was wir besehen dürfen, und woraus allein wir durch scharfsinnige Combinationen auf die Beschaffenheit der Räder \textls[120]{schliessen} können. Soll ich nun das Gleichniss weiter fortsetzen, so ist nachdem, was ich vorhin erklärt habe, die sphärische Astronomie nicht sowohl die Kenntniss des ganzen Zifferblattes, als vielmehr die Kenntniss von \textls[120]{einem}
\clearpage\SourceLeaf{199}\HistoricalHead{190}{L}{VARIA.}
\noindent der Zeiger, der am schnellsten und regelmässigsten umläuft und am ersten in die Sinne fällt; die Betrachtung der kleinern und verstecktern Zeiger, deren Bewegung weit künstlicher ist, gehört in die Theorische Astronomie, wo sie gleichsam den Schlüssel zur Enträthselung des Innern geben muss.

Sie erinnern sich, dass ich für den zweckmässigsten Vortrag der Theile der Astr[onomie] diejenige Ordnung erklärt habe, wie die Wahrheiten entweder gefunden sind, oder doch hätten gefunden werden können, indem immer das vorhergehende zur Begründung des folgenden dienen muss. Eine solche Ordnung werden auch wir nach Möglichkeit befolgen. Abweichungen davon werden wir uns freilich oft erlauben müssen, besonders im Praktischen; denn da ich wünsche, Sie mit den vornehmsten und merkwürdigsten Himmels-Erscheinungen durch eigene Ansicht bekannt zu machen, und diese sich da, wo man sie im Vortrage braucht, nicht nach Gefallen citiren lassen, so müssen wir die Gelegenheit wahrnehmen, wo wir sie finden; gibts z.\,B. an den Jupiterstrabanten etwas zu observiren, so werden wir nicht damit warten, bis wir in der Astr[onomie] selbst bis dahin gekommen sind, weil gegen die Zeit der \jupiter{} vielleicht gar nicht mehr sichtbar sein möchte. Solche Abweichungen werden indess nichts zu bedeuten haben, da ohnehin die Hauptlehren der Astr[onomie] Ihnen nicht ganz fremd sein werden.

Verschiedene Verfasser astronomischer Systeme und Lehrbücher haben ihren Schriften einen kurzen Auszug aus denjenigen mathematischen Hülfskenntnissen vorausgeschickt, die sie beim Vortrage der Astr[onomie] selbst voraussetzen, natürlich blosse abgerissene Sätze ohne System, Verbindung und Beweis. Ich zweifle, dass ein solches Verfahren sonderlichen Nutzen haben kann; denn, wer mit diesen Hülfsmitteln schon vertraut ist, für den ist eine solche magere Darstellung überflüssig, und wer mit den Hülfswissenschaften noch ganz unbekannt ist, für den ist sie doch unzulänglich. Ich werde also ein solches Verfahren nicht nachahmen. Nur von diesen und jenen Formeln, die etwa häufig gebraucht werden und die vielleicht dem Gedächtnisse noch nicht geläufig sind, kann es vielleicht gut sein, eine gedrängte Zusammenstellung zu machen, damit man immer da, wo man sie braucht, sie gleich zur Hand habe; immer wird aber vorausgesetzt, dass man die Theorie, worauf sie beruhen, schon gefasst habe: Ich werde daher vielleicht zu seiner Zeit in der sph[ärischen] Astr[onomie], wo dergleichen Fälle am meisten vorkommen,
\clearpage\SourceLeaf{200}\HistoricalHead{191}{R}{ASTRONOMISCHE ANTRITTSVORLESUNG.}
\noindent Ihnen eine solche erleichternde Übersicht von den Fundamentalformeln der sph[ärischen] Astr[onomie] mittheilen. In Ansehung anderer Hülfskenntnisse würde uns freilich ein solches Verfahren zu weit von unserm Hauptgegenstande abführen; ich werde aber alles weniger bekannte, was ich etwa entlehnen muss, so vortragen, wie ich glaube, dass es sich am leichtesten und natürlichsten an die Ihnen geläufigen Vorkenntnisse anschliesst. Hier beim Eingange mag es genug sein, die nöthigen Hülfskenntnisse nur summarisch aufzuzählen. Dass man in einer Wissenschaft\SourceUncertain{,}{.} wo stündlich gerechnet oder gemessen wird, die Elementare Arithmetik und Geometrie, Fertigkeit im numerischen Kalkül gar nicht entbehren kann, springt von selbst in die Augen. Die Überschrift, die ein alter Philosoph über den Eingang seines Hörsaals setzte, \GreekText{Μητις αγεωμετρητος εισιτω} lässt sich mit noch viel grösserm Rechte auf die Astronomie anwenden. Aber auch ohne die ebene und sphärische Trigonometrie, besonders die letztere, ziemliche Fertigkeit im trigonometrischen und analytischen Kalkül und mancherlei Kenntnisse der höhern Geometrie, kann man in dieser Wissenschaft nicht weit kommen. Die \textls[120]{tiefern} und \textls[120]{feinern} Untersuchungen besonders der phys[ischen] Ast[ronomie] setzen freilich noch weit mehr voraus, und sind daher nur denen zugänglich, die in das Heiligthum der Analyse eingedrungen sind. Bei dergleichen Untersuchungen aber tief ins Detail einzugehn, dazu wird natürlich in \textls[120]{unserm} Collegium ohnehin nicht der Ort sein. Eben so nöthig sind Kenntnisse in den optischen Wissenschaften, wenn man sich Einsicht in die Beobachtungsmethoden, und noch mehr wenn man sich praktische Fertigkeiten darin erwerben will. Mit der Dynamik muss man völlig vertraut sein, um in der physischen Astronomie fortkommen zu können.

In den Prolegomenis einer jeden Wissenschaft ist es so hergebracht, dass man sich auch mit der Frage beschäftigt hat, wozu nützt die Wissenschaft? Es ist kein gutes Zeichen von dem Geiste der Zeit, wenn man eine solche Frage oft und immer wieder aufwerfen hört. Es spricht sich darin theils ein unseliges Missverhältniss zwischen den nothwendigen oder für nothwendig gehaltenen Bedürfnissen des Lebens und den Ressourcen, ihnen Genüge zu leisten, aus: es ist ein stillschweigendes Eingeständniss eines wahrlich nicht ehrenvollen Grades von Abhängigkeit von jenen Bedürfnissen, wenn man \textls[120]{alles} auf unsere physischen Bedürfnisse beziehen zu müssen glaubt, wenn man für die
\clearpage\SourceLeaf{201}\HistoricalHead{192}{L}{VARIA.}
\noindent Beschäftigung mit einer Wissenschaft gleichsam eine Rechtfertigung verlangt und nicht begreifen kann, dass es Leute gibt, die studiren, \textls[120]{bloss} weil das Studiren selbst ihnen auch ein Bedürfniss ist. Aber nicht bloss unsere Armuth documentirt eine solche Art zu urtheilen, sondern zugleich eine kleinliche, engherzige und träge Denkungsart, eine Disposition, immer den Lohn jeder Kraftäusserung ängstlich zu calculiren, einen Kaltsinn und eine Gefühllosigkeit gegen das Grosse und den Menschen Ehrende. Man kann es leider sich nicht verheelen, dass man eine solche Denkungsart in unserm Zeitalter sehr verbreitet findet, und es ist wohl völlig gewiss, dass gerade diese Denkart mit dem Unglück, was in den letzten Zeiten so viele Staaten betroffen hat, in einem sehr genauen Zusammenhange steht; verstehen Sie mich recht, ich spreche nicht [von] dem so häufigen Mangel an Sinn für die Wissenschaften an sich, sondern von der Quelle, woraus derselbe fliesst, von der Tendenz überall zuerst nach dem Vortheil zu fragen, und alles auf physisches Wohlsein zu beziehen, von der Gleichgültigkeit gegen grosse Ideen, von der Abneigung gegen Kraftanstrengung bloss aus reinem Enthusiasmus für eine Sache an sich: ich meine, dass solche Charakterzüge, wenn sie sehr vorherrschend sind, einen starken Ausschlag bei den Katastrophen, die wir erlebt haben, gegeben haben können. Es gibt Wissenschaften, die bei einer solchen Denkungsart gar nicht gedeihen können, zu deren Studium man durch die Betrachtung von Nutzen im gewöhnlichen Sinne, durch die Aussicht von Vortheilen für die physische Existenz nicht aufgemuntert wird, zu denen man bloss durch eine reine, uninteressirte Freude am Studium selbst hingezogen werden muss. Die Astronomie gehört zwar nicht eigentlich unter diese Wissenschaften; man vergisst wohl zuweilen, aber es springt doch bei dem mindesten Nachdenken sogleich in die Augen, dass die menschliche Societät in einem kläglichen Zustande sein würde, wenn es gar keine Astronomie gäbe und nie gegeben hätte: allein ich behaupte, dass die wahre, ächte Wärme für die Wissenschaft nicht durch \textls[120]{solche} Betrachtungen hervorgebracht wird. Die glücklichen grossen Geister, die die Astronomie eben so wie die andern schönern Theile der Mathematik geschaffen und erweitert haben, wurden gewiss nicht durch die Aussicht des künftigen Nutzens angefeuert: sie suchten die Wahrheit um ihrer selbst willen und fanden in dem Gelingen ihrer \SourceUncertain{Anstrengungen}{Anctrengungen} allein schon ihren Lohn und ihr Glück. Ich kann nicht umhin,
\clearpage\SourceLeaf{202}\HistoricalHead{193}{R}{ASTRONOMISCHE ANTRITTSVORLESUNG.}\HistoricalFoot{XII.}{25}
\noindent Sie hier an \textsc{Archimedes} zu erinnern, den seine Zeitgenossen am meisten nur wegen seiner künstlichen Maschinen, wegen der zauberhaft scheinenden Wirkungen derselben bewunderten, der aber auf alles dieses in Vergleichung mit seinen herrlichen Entdeckungen im Felde der reinen Mathematik, die an und für sich nach dem gewöhnlichen Sprachgebrauch wenigstens \textls[120]{damals} meistens gar keinen sichtbaren Nutzen hatten, einen so geringen Werth legte, dass er uns über jene nichts aufzeichnete, während er diese in seinen unsterblichen Werken mit Liebe entwickelt hat. Sie kennen gewiss alle das schöne Gedicht von \textsc{Schiller} [\textit{Archimedes und der Schüler}]. Lassen Sie uns auch die erhabene Astronomie am liebsten aus diesem schönern Gesichtspunkte betrachten. Welches edlere Gemüth hat nicht schon früh beim Anblick des gestirnten Himmels den lebhaften Wunsch empfunden, mit diesem herrlichen Schauspiel näher bekannt zu werden, seine wunderbaren Phänomene und wo möglich selbst seine verborgenen Geheimnisse zu ergründen, so weit es wenigstens sein individueller Beruf und seine Verhältnisse verstatten: wer hat nicht beim Lesen der schönen \textsc{Ovid}schen Verse [P. \textsc{Ovidii Nasonis} \textit{Fastorum} lib. I, 297 squ.]
\begin{list}{}{\setlength{\leftmargin}{8em}\setlength{\topsep}{.3\baselineskip}}\item[]\begin{otherlanguage}{latin}Felices animos, quibus haec cognoscere primis,\\
Inque domos superas scandere cura fuit!\\
Credibile est illos pariter vitiisque locisque\\
Altius humanis exseruisse caput.\\
Non Venus et vinum sublimia pectora fregit,\\
{[}Officiumve fori, militiaeve labor.\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Dieser Pentameter fehlt in der \textsc{Gauss}schen Handschrift.]}\endgroup]\\
Nec levis ambitio, perfusaque gloria fuco,\\
Magnarumve fames sollicitavit opum.\\
Admovere oculis distantia sidera nostris,\\
Aetheraque ingenio supposuere suo.\end{otherlanguage}\end{list}
\noindent von ganzem Herzen eingestimmt?

Dieser erhabene Genuss, den dies Studium der Astr[onomie] gewährt, die eigenthümliche Satisfaction, welche die Beschäftigung mit den ernsten Wissenschaften gibt, und welche sich nicht beschreiben sondern nur empfinden lässt, wenn man anders den Sinn dafür hat, das wohlthätige Abziehen von der
\clearpage\SourceLeaf{203}\HistoricalHead{194}{L}{VARIA.}
\noindent manchmal nicht erfreulichen Aussenwelt durch stille, keine Leidenschaften aufregende Contemplation, endlich die Grösse und Erhabenheit der Gegenstände selbst, die unsre Weltansicht erweitert, und sovieles, was uns in dem feindseligen Treiben auf unserm unruhigen Planeten gross und wichtig dünkt. klein erscheinen lässt, und, warum wollten wir es nicht bekennen, die Beruhigung, in der wunderbaren Anordnung des Weltbaus immer die Spuren einer ewigen Weisheit wiederzufinden, die unsre Kurzsichtigkeit eben bei jenem feindseligen Treiben wohl manchmal aus dem Gesichte zu verlieren glaubt: dieses sind nach meinem Gefühl die würdigen Antworten auf die Frage, wozu nützt das Studium der Astronomie? Die Sonnen sind, um mich eines schönen Worts unseres unvergleichlichen \textsc{Jean Paul} zu bedienen, zu etwas Höherem da, als bloss um zu Schrittzählern und Wegweisern für zurückkehrende Pfefferflotten zu dienen, und die Bestimmung der Musen ist eine höhere, als die. bloss Mägde unserer Bedürfnisse zu sein.

Wenn diese Seite des Werths der Astronomie, von der ich sie Ihnen so eben vorgestellt habe, auch die schönere ist, wenn auch diese allein schon die Astronomie zu einem würdigen Gegenstande unseres Studiums macht, so wollen wir darum doch auch die andern Seiten derselben nicht übergehen, wo sich dieselbe auch in Ansehung ihres Einflusses auf das Wohl des physischen Menschen auf eine sehr glänzende Art zeigt. Manchen von diesen wohlthätigen Einflüssen haben wir freilich ganz zu schätzen \textls[120]{verlernt}, gerade dadurch, dass wir sie schon zu lange und immer geniessen, weil wir selten Veranlassung haben, uns in die Lage derer zu versetzen, die ihrer entbehren müssen. Dahin rechne ich vorzüglich die Befreiung von dem schimpflichen und ängstigenden Aberglauben, welchen die Unwissenheit so leicht erzeugt. Was für alberne Vorurtheile haben nicht manche alte Nationen, und haben nicht noch jetzt uncultivirte neuere von Sonnen- und Mondfinsternissen?

Wie manchmal haben Schlauköpfe solche Vorurteile benutzt, um die davon befangenen hinters Licht zu führen? Wie oft haben nicht Cometen, deren Erscheinung den Astronomen so willkommen ist, die Nichtunterrichteten in Angst und Schrecken gesetzt. Ja selbst in unsern Zeiten geben solche ungewöhnliche Erscheinungen dem aufmerksamen Beobachter noch oft Gelegenheit zu bemerken, wie sehr viel noch an der allgemeinen Verbreitung des Lichts der Wissenschaften fehlt, wie unsinnige Vorstellungen der grosse
\clearpage\SourceLeaf{204}\HistoricalHead{195}{R}{ASTRONOMISCHE ANTRITTSVORLESUNG.}\HistoricalFoot{}{25*}
\noindent Haufen und selbst solche, die sich zu den Gelehrten zählen, davon haben, und wie leicht es sein würde, noch heute eine solche terreur panique zu verbreiten, wie \textsc{Lalande} unschuldigerweise im Jahre 1773 in Paris erregte. ---

Erinnern wir uns also immer dankbar, dass nur die Aufklärungen des Astronomen es sind\SourceUncertain{,}{.} die uns so schimpflichen und unwürdigen Besorgnissen entreissen können.

Ein \textls[120]{zweiter} Nutzen, den uns die Astr[onomie] täglich leistet, und den wir ebendeswegen hinnehmen, ohne ihn sonderlich zu schätzen, ist die Bestimmung der Zeit. \textls[120]{Wir} brauchen uns, um einen Tag der längst verflossenen Vergangenheit oder der spätesten Zukunft aufs unzweideutigste zu designiren, nur auf unsern Jedermann bekannten Kalender zu beziehen. \textls[120]{Wir} können, wenn uns daran liegt, mit Leichtigkeit erfahren oder bestimmen, ob an einem solchen Tage Vollmond oder Neumond u. s. w. gewesen ist oder sein wird: wir wissen dies einmal nicht anders, aber \textls[120]{schaden} kann es nicht, wenn wir uns einmal erinnern, dass die Völker des Alterthums\SourceUncertain{,}{.} ehe die astronomischen Kenntnisse so weit ausgebildet waren, es nicht so gut hatten, als wir. Die meisten Nationen des Alterthums, die vielleicht gerade darum eine besondere Wichtigkeit darauf legten, die Erscheinung der \MoonSign-Gestalten voraus zu bestimmen, weil es ihnen schwerer wurde als uns, hatten \MoonSign-Monate angenommen und mussten also, da 12 \MoonSign-Monate für ein Sonnenjahr zu kurz\SourceUncertain{,}{.} und 13 zu lang sind, bald Jahre von 12, bald von 13 Monaten gebrauchen; dadurch wurde ihre Zeitrechnung sehr confus und willkürlich und in Griechenland, wo \textsc{Meton} endlich durch Erfindung seiner 19jährigen Periode das schwankende Jahr fixirte, wurde [er] als ein Mann gepriesen, der sich um ganz Griechenland höchst verdient gemacht hatte. Noch viel verworrener ging es bei den Römern her. Diese Nation, deren Grösse im Erobern und im Verderben der neben ihnen bestehenden Sta[a]ten bestand, die aber für die Wissenschaften wenig oder Nichts gethan hat, war viele Jahrhunderte hindurch in Ansehung astronomischer Kenntnisse in der krassesten Ignoranz. \textsc{Romulus} gab seinen Bürgern ein Jahr von 10 Monaten oder von 300 Tagen: eine solche Unwissenheit ist sogar bei einer grösstentheils aus Räubern zusammengesetzten Menschenmasse kaum begreiflich; \textsc{Numa} wurde als ein Weiser verehrt, dass er 2 Monate hinzusetzte und dem Jahr eine Länge von 354 oder 355 Tagen gab, wodurch es ein vollkommenes \MoonSign-Jahr wurde: dass das Jahr auch so noch viel zu kurz
\clearpage\SourceLeaf{205}\HistoricalHead{196}{L}{VARIA.}
\noindent war, musste freilich bald durch Vorrückung der Jahreszeiten sichtbar werden, man musste um dieser Inconvenienz abzuhelfen, von Zeit zu Zeit [Monate] einschalten; aber ganz charakteristisch für dieses nur im Kriege und als Bürger grosse, aber alle feinere Kultur verachtende Volk ist es, dass sie über 700 Jahr sich mit dieser höchst confusen Jahresrechnung begnügten und das Einschalten der Monate dem Gutdünken ihrer Priester überliessen. Wir wissen aus der Geschichte, dass diese oftmals ihre Einschaltungs-Monate für Geld feil hatten; Magistratspersonen, die gern noch etwas länger im Amte bleiben wollten, liessen sich von ihnen einen Monat einschalten, wenn nicht etwa die neuen Kandidaten durch grössern Kredit oder mehr Geld das Gegentheil bewirkten. Erst \textsc{Julius Cäsar} machte dem Unwesen ein Ende, aber mit fremder Hilfe: ein Egypter, \textsc{Sosigenes}, musste ihm einen verbesserten Kalender angeben, den wir noch unter \textls[120]{seinem} Namen als den Julianischen kennen.

Aber nicht bloss die grosse Abtheilung der Zeit in Jahre, auch die kleinere Abtheilung des Tages in Stunden verdanken wir lediglich der Astronomie. Die Alten hatten keine Uhren wie wir, sie hatten bloss höchst unvollkommene Wasseruhren. In Rom hatte man eine solche Wasseruhr auf dem Markte, wohin man einen Sklaven schickte, wenn man wissen wollte, welche Stunde es sei. Erst da die Sonnenuhren bekannt wurden, konnte man in die für das bürgerliche Leben so nothwendigen und wichtigen Zeitabtheilungen eine etwas grössere Genauigkeit bringen.

In Rom wurden diese etwa um 300 J. vor Ch. durch \textsc{Papirius Cursor} bekannt, in Griechenland hatte man sie 250 Jahre früher. Noch zu \textsc{Plautus} Zeiten muss die allgemeine Verbreitung der Sonnenuhren ziemlich neu gewesen sein, wie man aus dem Fragment eines seiner Lustspiele sieht, wo ein Parasit sich darüber auf eine sehr possirliche Art beklagt ([J. F.] \textsc{Montucla}, [\textit{Histoire des Mathématiques}, nouvelle édition. an VII] I, p. 718)[\begingroup\GaussNewcommand{\thefootnote}{*}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{Montucla} zitiert a. a. O. das Fragment \textit{Boeotia} des \textsc{Plautus}, wo es heisst:\par\hspace*{11em}\begin{tabular}[t]{@{}l@{}}Ut illum dii perdant, primus qui horas repperit,\\ Quique adeo primus statuit hic solarium,\\ Qui mihi comminuit misero articulatim diem!\\ Nam me puero venter erat solarium,\\ Multo omnium istorum optumum et verissumum.\\ Ubi is te monebat, esses, nisi quom nihil erat;\\ Nunc etiam quod est non estur, nisi Soli lubet.\end{tabular}}\endgroup]. Dass die
\clearpage\SourceLeaf{206}\HistoricalHead{197}{R}{ASTRONOMISCHE ANTRITTSVORLESUNG.}
\noindent Theorie der Sonnenuhren oder die Gnomonik eine bloss astronomische Wissenschaft ist, liegt in der Natur der Sache. Wir sind nun freilich durch Erfindung der Pendeluhren im Besitz der Mittel einer viel genauern Zeitbestimmung, allein begreiflich kann die Stellung und Berichtigung derselben immer wieder nur durch Sonnenuhren oder durch andere astronomische Beobachtungen geschehen.

Auch für die historische Chronologie ist die Astronomie von grosser Bedeutung. Die alten Geschichtsschreiber sind in ihrer Zeitrechnung so nachlässig, und ausserdem ist die Anzahl der verschiedenen Zeitrechnungen bei den verschiedenen Völkern so gross, dass es nicht möglich sein würde\SourceUncertain{,}{.} Licht hineinzubringen, wenn nicht zugleich manche Himmelsbegebenheiten, besonders Finsternisse, angeführt würden, nach denen wir noch jetzt zurückrechnen können, und so feste Punkte erhalten, woran sich Begebenheiten anreihen. Wir würden dieser Hülfe ganz entbehren, wenn es nicht schon im Alterthum Astronomen gegeben hätte, die solche Phänomene aufzeichneten, und wenn unsere heutige Astronomie nicht so vollkommen wäre\SourceUncertain{,}{.} dass wir damit mehrere Jahrtausende zurückrechnen können.

Noch 2 der allerwichtigsten Anwendungen sind zurück, nämlich die Anwendung auf die Geographie und auf die Schifffahrt. Die Kenntniss von der Gestalt und Grösse der Erde verdanken wir lediglich der Astronomie. Dass wir jetzt von so vielen Ländern so genaue Karten besitzen, haben wir bloss der Vervollkomnung der Astronomie und der Beobachtungsmethoden, der Leichtigkeit, womit wir jetzt Längen- und Breitenbestimmungen machen, zu verdanken. Man braucht bloss einen Blick auf die ältern Karten zu werfen, die zu einer Zeit gemacht sind, wo die Beobachtungsmethoden noch nicht so vollkommen waren, um die Verzerrung und Entstellung ganzer Länder, ihre ganz unrichtig dargestellten Grössenverhältnisse sogleich zu bemerken. Auch nicht einmal eine kleine Specialkarte, deren Entwerfung sich etwa auf geometrische oder trigonometrische Vermessung gründet, kann man richtig orientiren, ohne astronomische Kenntnisse, ohne Ziehung einer genauen Mittagslinie. Von grossen Reichen, wie zum Beispiel das Russische, deren trigonometrische Vermessung unerschwingliche Summen kosten würde, erhält man\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{\begin{center}Itaque adeo iam oppletum oppidum est solariis:\\ Maior pars populi aridi reptant fame.\end{center}\noindent Der vorstehende Text nach T. \textsc{Macci Plauti} \textit{Comoediae,} rec. \textsc{Lindsay}, t. II, Oxonii, s. d. a.]}\endgroup
\clearpage\SourceLeaf{207}\HistoricalHead{198}{L}{VARIA.}
\noindent durch zahlreiche astronomisch-geographische Bestimmungen mit geringen Kosten in kurzer Zeit brauchbare Karten, auf die man ohne jene ganz hätte Verzicht leisten müssen.

Und nun endlich, was wäre die Schifffahrt ohne Astronomie? Der Kompass und die Logleine sind schätzbare Hülfsmittel, aber sehr unzureichende bei weiten Seereisen. Die Sterne sind es, die den Schiffer durch das Meer von einem Welttheile zum andern leiten und immer sicher leiten. Wie sehr die Schifffahrt der Hülfe der Astronomie und zwar der feinsten Astronomie bedürftig ist, kann man schon aus den hohen Preisen schliessen, die die erste seefahrende Nation der Welt, die Britten, auf die Verbesserung der Methode zur Erforschung der Meereslänge gesetzt haben. Und jetzt sind denn auch diese Methoden zu einem solchen Grade von Vollkommenheit gebracht, dass wenig zu wünschen und fast nichts zu hoffen übrig bleibt. Die Mondtafeln, die Sternverzeichnisse, die Messwerkzeuge haben eine Stufe von Genauigkeit erreicht, die das non plus ultra zu sein scheint, wenn nicht in Zukunft noch ganz neue Mittel entdeckt werden, wovon wir jetzt noch gar keine Idee, gar keine Ahnung haben. Der wohlunterichtete Schiffer fährt, auf seinen Sextanten, auf seine Seeuhr, auf seine Ephemeriden sich verlassend, fast eben so sicher den geraden Weg über das Meer, wie der Fuhrmann seine Chaussee; wir haben Beispiele, dass Schiffe die ganze Erde umsegelt, unterwegs an mehr als einer Küste planmässig ihre Geschäfte gemacht haben und in weniger als einem Jahr in den europäischen Hafen zurück gekommen sind. Vergleichen Sie damit das unsichere Herumtappen bei ältern Seereisen, die Verzögerungen, Gefahren und das Unglück, dem sie so oft bloss aus Unkunde ihres eigentlichen Weges ausgesetzt waren, die tragikomischen Abentheuer, die man noch jetzt öfters von schlecht unterrichteten Schiffern hört, so werden Sie lebhaft fühlen, dass alle Staaten, die nicht ganz von Seehandel und Schifffahrt abgeschnitten sind, die grösste Ursache haben, die Fortschritte der Astronomie ihrer Aufmerksamkeit und ihrer Unterstützung auch aus diesem Gesichtspunkte sehr würdig finden [zu] müssen.

\bigskip\bigskip
\begin{center}BEMERKUNGEN.\end{center}
{\small Die Handschrift des vorstehend abgedruckten Aufsatzes besteht aus 36 eng beschriebenen Kleinoktavseiten und gehört zu den im Besitz der Nachkommen von \textsc{Gauss} ältestem Sohne, \textsc{Joseph}, befindlichen}
\clearpage\SourceLeaf{208}\HistoricalHead{199}{R}{ASTRONOMISCHE ANTRITTSVORLESUNG.}
\noindent Familienpapieren, die (wie z. B. auch das \textit{Tagebuch}, vergl. Werke X, 1, S. \SourceUncertain{485}{465}) gemäss der Verfügung von \textsc{Carl Gauss} (dem am 22. Januar 1927 in Hameln verstorbenen Sohne von \textsc{Joseph} G.) dauernd im \textsc{Gauss}archiv aufbewahrt werden. In der Handschrift folgen auf den oben wiedergegebenen Text noch Literaturangaben und einige Stichworte zur sphärischen Astronomie, deren Abdruck unterlassen wurde.

In Nr. 35 der Vierteljahrsschrift der Naturforschenden Gesellschaft in Zürich vom Jahre 1890 (S. 236 ff.) berichtet \textsc{Rudolf Wolf} über ein Kollegheft, das \textsc{Peter Merian} aus Basel im Sommer 1815 nach einer Vorlesung von \textsc{Gauss} über die \textit{Elemente der Astronomie} nachgeschrieben hat. Der Geologe \textsc{Bernhard Studer} sei im Jahre 1816 mit \textsc{Merian} in Göttingen bekannt geworden und habe mit \textsc{Merians} Erlaubnis sich eine Abschrift des Kollegheftes angefertigt, die nach einer letztwilligen Verfügung \textsc{Studers} in der historischen Sammlung der Züricher Sternwarte aufbewahrt wird. Die von \textsc{Wolf} a.\,a.\,O. abgedruckten Stellen aus dem Heft decken sich \textls[120]{inhaltlich} zum Teil mit der vorstehend abgedruckten Handschrift. Man darf wohl annehmen, dass \textsc{Gauss} diese für seine erste astronomische Vorlesung angefertigt und auch später bei seinen Vorlesungen über allgemeine Astronomie benutzt hat, woraus sich die Bezeichnung des Aufsatzes als »Antrittsvorlesung« rechtfertigen dürfte.

Nach den Ankündigungen der Vorlesungen in den Gött. Gelehrten Anzeigen hat \textsc{Gauss} für das Sommersemester 1808, in dem er wohl zum ersten Male las, kurzweg \textit{Astronomie} als einzige Vorlesung angekündigt, und im oben erwähnten Sommer 1815, \textit{Theoretische Astronomie} ferner \textit{Art und Weise, die Bewegungen der Kometen zu berechnen} und \textit{Praktische Astronomie, privatissime}. Der Titel keiner dieser Vorlesungen deckt sich genau mit dem des \textsc{Merian}schen Kollegheftes; doch ist anzunehmen, dass dieses sich auf die \textit{Theoretische Astronomie} bezieht.

In Bezug auf das Zitat aus \textsc{Jean Paul} (oben S. 194\,\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Es heisst in \textsc{Jean Pauls} \textit{Hesperus}, zu Anfang des 13. \textit{Hundposttages} (Sämmtl. Werke VII, Berlin 1926, S. 237): ».\ .\ .\ Diese Menschen .\ .\ .\ ehren .\ .\ .\ in der erhabenen Astronomie nur die Verwandlung der Sonnen in Schrittzähler und Wegweiser für Pfefferflotten .\ .\ .«.}\endgroup) ist es von Interesse, dass \textsc{Charles de Villers} (der von 1811 bis 1814 Professor in Göttingen war) in einem Briefe an \textsc{Jean Paul} vom 2. Januar 1813, dessen Handschrift sich in der Preussischen Staatsbibliothek befindet, schreibt: »Unter Ihren wärmsten Anbetern hier ist auch zu zählen der Himmel- und Zahl- und Sideral-Mann, Prof. \textsc{Gauss}. Der stille, sanfte, geistreiche \textsc{Gauss} liest und liebt Sie beinahe so leidenschaftlich als ich; --- diese gemeinschaftliche Neigung hat gegenseitige Neigung zwischen uns gestiftet und ich habe den Freund Ihnen zu danken, mit dem ich vielleicht sonst wenig Berührungspunkte gehabt hätte.« --- Wir verdanken diese Briefstelle einer freundlichen Mitteilung von \textsc{Eduard Berend} in Berlin.

\begin{flushright}\textsc{Brendel}.\quad \textsc{Schlesinger}.\qquad\end{flushright}

\begin{center}\rule{8em}{0.4pt}\end{center}
\clearpage\endgroup

%% ---- begin parts/varia_39_encke_209_210a.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{209}\NoSourceHead
\pdfbookmark[0]{39. Gauss an Encke.}{orig-div-varia_39_encke_209_210a-0}\hypertarget{orig-div-varia_39_encke_209_210a-0}{}\zlabel{orig-div-varia_39_encke_209_210a-0}\begin{center}\textbf{39.\quad Gauss an Encke.}\end{center}
\begin{flushright}Göttingen, 25. Februar 1819.\end{flushright}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
Ich beschäftige mich jetzt mit Untersuchungen aus der Wahrscheinlichkeitsrechnung, wodurch die sogenannte Methode der kleinsten Quadrate auf eine neue Art begründet wird\SourceUncertain{.}{,} unabhängig von dem Gesetz der Fehler und der Voraussetzung einer grossen Zahl der Beobachtungen. Auf ersterm beruhete meine Begründung in der \textit{Th}[\textit{eoria}] \textit{M}[\textit{otus}] \textit{C}[\textit{orporum}] \textit{C}[\textit{oelestium}], auf der andern die \textsc{Laplace}sche. Ausserdem werde ich einige Untersuchungen weiter ausführen oder specieller behandlen, da ich bemerkt habe, dass häufig die Methode der kl[einsten] Quadrate auf eine Art angewandt wird, die dem eigentlichen Geiste nicht ganz gemäss ist. Eine Berichtigung eines bis jetzt ganz allgemeinen Irrthums will ich hier besonders anführen. Ich habe in der Z[eitschrift] f[ür] A[stronomie\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Zeitschrift für Astronomie herausg. von B. \textsc{von Lindenau} und J. G. F. \textsc{Bohnenberger}, Bd. I, 1816, S. 185; Werke IV, S. 109 ff.]}\endgroup] gezeigt, wie man aus \(n\) wirklich begangnen Beobachtungsfehlern \(\varepsilon\), \(\varepsilon'\), \(\varepsilon''\), \(\varepsilon'''\) \dots\ den wahrscheinlichen (\textsc{Littrow} nennt ihn unpassend wahrscheinlichsten) Beobachtungsfehler ableiten kann, welcher \(=0{,}67\sqrt{\frac{\varepsilon\varepsilon+\varepsilon'\varepsilon'+\varepsilon''\varepsilon''+\text{etc.}}{n}}\) wird. Dies hat seine Richtigkeit, wenn \(\varepsilon\), \(\varepsilon'\) etc. die wirklichen Beobachtungsfehler sind. Ich habe als solche in meinem Beispiel die Differenzen der jedesmaligen Beob[achtungen] von \textls[120]{dem Mittel} angenommen, und bei einer so grossen Anzahl Beob[achtungen] hat dies auch weiter nichts zu sagen. Aber streng ist es nicht. Nach der strengen Theorie muss man, wenn \(\varepsilon\), \(\varepsilon'\), \(\varepsilon''\) etc. nicht die Beobachtungsfehler, sondern die Differenzen zwischen den beobachteten Grössen und denjenigen, die aus den nach der M[ethode] d[er] kl[einsten] Q[uadrate] bestimmten Werthen der unbekannten Grössen, berechnet werden, bedeuten, nicht mit \(n\) sondern mit \(n-m\) divi-
\clearpage\SourceLeaf{210}\HistoricalHead{201}{R}{GAUSS AN ENCKE.}\HistoricalFoot{XII.}{26}
\noindent diren, wenn \(n\) die Anzahl der Beobachtungen, \(m\) die Anzahl der unbekannten Grössen bedeuten. Dies Resultat ist eben so praktisch wichtig als es elegant ist. Man sieht, dass wenn \(m\) gegen \(n\) beträchtlich ist, durch das unrichtige Verfahren \textls[120]{sehr} unrichtige Resultate entstehen. So sind die wahrscheinlichen Fehler der Resultate bei Ihrem Cometen von 1812 jetzt in dem Verhältnisse von \(\surd 2:\surd 5\) zu vergrössern. Übrigens ist dieses Resultat meiner Untersuchung, wenn nur eine kleine Modification im Ausdruck angebracht wird, auch von dem Fehlergesetz unabhängig. Allein die Bestimmung der dem wahrscheinlichen Fehler selbst beizulegenden Genauigkeit ist es nicht, dies ist auch eine nicht ganz leichte Aufgabe. Sehr merkwürdig aber ist\SourceUncertain{.}{,} dass wenn die Formel \(e^{-hhxx}\) angenommen wird, jene Bestimmung des wahrscheinlichen Beobachtungsfehlers gerade eben so zuverlässig ist\SourceUncertain{.}{,} als wäre sie auf \(n-m\) wirklich bekannte Beobachtungsfehler gegründet. Sie sehen daraus zugleich, dass diese Zuverlässigkeit bei Ihrem Cometen aus den 5 Normalörtern nur sehr gering wird. --- So sind unter andern auch die wahrscheinlichen Fehler der \textsc{Bessel}schen Beobachtungen rücksichtlich der einzelnen Fadenantritte, welche \textsc{Littrow} bestimmt hat, in dem Verhältniss von \(\surd 2:\surd 3\) zu vergrössern.

\vspace{5\baselineskip}\Needspace{12\baselineskip}
\clearpage\endgroup

%% ---- begin parts/varia_40_fries_210b_215a.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{orig-native-210b}{}\HistoricalHead{201}{R}{GAUSS AN ENCKE.}
\pdfbookmark[0]{40. Zwei Briefe an Jakob Friedrich Fries.}{orig-div-varia_40_fries_210b_215a-0}\hypertarget{orig-div-varia_40_fries_210b_215a-0}{}\zlabel{orig-div-varia_40_fries_210b_215a-0}\begin{center}{\large\textbf{40. Zwei Briefe an Jakob Friedrich Fries.}}\end{center}
\begin{center}[1.]\end{center}
\begin{center}\textsc{Wilhelm Weber} an \textsc{Fries}.\quad Göttingen, 12. Februar 1841.\end{center}
\noindent\hspace*{12em}\{Verehrter Freund,

Ihren gütigen Brief vom 28\textsuperscript{ten} v. M. habe ich sogleich Herrn Hofrath \textsc{Gauss} mitgetheilt, der die Güte hatte, über die Fragen, die Sie darin wegen der Wahrscheinlichkeitsrechnung vorlegen, sich ausführlich mündlich zu äussern. Ich werde versuchen, so gut ich kann, seine Meinung wiederzugeben.

Er gab Ihnen gleich von Anfang darin Recht, dass in den Anwendungen der Wahrscheinlichkeitsrechnung sehr gefehlt werden könne, wenn man nur auf die Zahlen bauet, welche wiederholte Beobachtungen geben, und nicht
\clearpage\SourceLeaf{211}\HistoricalHead{202}{L}{VARIA.}
\noindent jeder andern Kenntniss, die man sich von der Natur der Sache und deren Verhältnissen verschaffen kann, ihr Recht widerfahren lässt, so schwer dies oft auch sei. In dieser Hinsicht könne nicht genug Vorsicht empfohlen werden. Die französischen Mathematiker hätten wohl diese Vorsicht nicht immer genug beobachtet; \textsc{Gauss} hat diese Vorsicht bei allen Anwendungen\SourceUncertain{,}{.} die er gemacht, nie aus dem Auge gelassen, und hat beim Vortrag immer vorausgeschickt: die Wahrscheinlichkeitsrechnung habe den Zweck, nur in solchen Fällen eine bestimmte Auskunft zu geben, wo man ausser den Beoachtungszahlen nichts weiter von der Sache \textls[120]{wisse} oder berücksichtigen \textls[120]{wolle}.

\textsc{Gauss} erwähnte einen Fall, wo \textsc{Laplace} durch Mangel an jener Vorsicht einen Fehler begangen, der von Niemand bemerkt zu sein scheint. \textsc{Laplace} sucht nämlich die Wahrscheinlichkeit einer Ursache zu bestimmen, welche die Ebenen der Kometenbahnen den Ebenen der Planetenbahnen genähert habe. Er zählt die Kometen, deren Bahnen mit der Erdbahn einen Winkel zwischen \(0^0\) und \(45^0\) und zwischen \(45^0\) und \(90^0\) machen, findet ihre Zahl nahe gleich und schliesst daraus, dass keine solche Ursache wahrscheinlich Statt gefunden habe. \textsc{Laplace} hat dabei ausser Acht gelassen, dass\SourceUncertain{,}{.} wenn jede Lage der Bahn gleiche Wahrscheinlichkeit besässe, die Wahrscheinlichkeit, dass eine Bahn mit der Erdbahn einen Winkel von \(0^0\) bis \(45^0\) mache, viel kleiner ist, als die eines Winkels von \(45^0\) bis \(90^0\). Zieht man nämlich vom Mittelpunkt einer Kugel senkrecht gegen die Kometenbahn eine gerade Linie nach der einen oder andern Seite, je nachdem die Bahn vorwärts oder rückwärts durchlaufen wird, und nennt den Durchschnittspunkt mit der Kugelfläche den Pol der Bahn, so würde, wenn man diese Fläche in gleiche Theile theilt, der Pol in jedem Theile mit gleicher Wahrscheinlichkeit vermuthet werden. Nun ist aber der Theil vom Pol der Erdbahn bis zu \(45^0\) Abstand nicht dem Theile von \(45^0\) bis \(90^0\) Abstand gleich, sondern es muss \(60^0\) statt \(45^0\) gesetzt werden, um beide Theile gleich zu machen. Berücksicht man dies geometrische Gesetz, so muss man das Gegentheil schliessen von dem, was \textsc{Laplace}.

\medskip
In allen Fällen, welche Sie anführen als solche, wo die Wahrscheinlichkeitsrechnung keine Anwendung finde, stimmt \textsc{Gauss} Ihnen im Wesentlichen bei und führt den Grund immer darauf zurück, dass Kenntnisse vorhanden sind, die in den der Rechnung zum Grunde zu legenden Beobachtungszahlen
\clearpage\SourceLeaf{212}\HistoricalHead{203}{R}{WILHELM WEBER AN FRIES.}\HistoricalFoot{}{26*}
\noindent nicht enthalten sind: z. B. wenn es sich bei Leibrenten um eine bestimmte Person handelt, von deren Constitution und Lebensart wir im Vergleich zur Mehrzahl der Menschen eine gewisse Vorstellung haben.

Der hohe Werth der Wahrscheinlichkeitsrechnung besteht aber darin, dass sie gerade in den Fällen, wo gar keine andern Kenntnisse vorliegen, die uns leiten können, irgend eine Richtschnur an die Hand gibt: z. B. bei der Einrichtung einer Leibrentenanstalt.

Ebenso kann die Wahrscheinlichkeitsrechnung dem Gesetzgeber eine Richtschnur für die Bestimmung der Zahl der Zeugen und der Richter geben, wenn sie auch für den einzelnen Fall nichts lehrt. Sie gibt eine Richtschnur für Wetten, in welchem Verhältnis die wahren und unwahren Nachrichten in einem Zeitungsblatte sich verhalten werden, wenn Zählungen aus längerer Zeit vorliegen. Sobald es sich aber von einem bestimmten Fall handelt, so gilt von Zeugen dasselbe, wie von einer Zeitungsnachricht, die wir vor Augen haben, von der wir viel mehr wissen, als was jene Zählungen enthalten.

Eine Angabe kann durch Vermehrung der Beobachtungen, denen aus subjectiven Gründen gleiches Vertrauen geschenkt wird, der Wahrheit immer näher gebracht werden, d. h. demjenigen Werthe, welcher nach der angewandten Beobachtungsweise ohne Beobachtungsfehler erhalten werden würde. Ist aber die Beobachtungsweise irrig, was aus objectiven Gründen, z. B. nach den dabei in Betracht kommenden Naturgesetzen zu beurtheilen ist, so geht ein constanter Fehler durch alle Beobachtungen, welcher durch Wiederholung der Beobachtung nicht herauszubringen ist.

Bei der Wiederkehr des Sonnenaufgangs kommt nicht bloss die wiederholte Erfahrung in Betracht, sondern weit mehr noch die Kenntniss der Gesetze, welche macht, dass diese und ähnliche Fälle in der Natur ganz anders beurtheilt werden müssen, als die wiederkehrenden Erscheinungen in der organischen Natur, wo man von solchen Gesetzen nichts weiss. Dort folgt aus dem Ausbleiben einer erwarteten Erscheinung, dass man ein in der Natur wirkendes Element übersehen hat: wir würden also die Wahrscheinlichkeit eines solchen Übersehens vorher zu schätzen haben. Ganz anders verhält es sich z. B. mit der Verbindung der Thiere, aus der junge Thiere hervorgehen, man weiss nicht wie. Hier hält man sich bloss an die wiederholte Beobachtung des Factums, und die Wahrscheinlichkeit wächst mit der Wiederholung.
\clearpage\SourceLeaf{213}\HistoricalHead{204}{L}{VARIA.}
\noindent Der Erfahrene unterscheidet hier Wahrscheinlichkeiten, wo der Unerfahrene keinen Unterschied macht. Dort hält aber bloss der ungebildete Mann, der nichts von Gesetzen weiss, die künftige Wiederkehr der Sonne bloss der bisherigen Erfahrung wegen für wahrscheinlich.

\textsc{Gauss} hätte selbst wohl einige Zeilen beigelegt, wenn er etwas zu sagen gehabt, dessen Ausdruck, um nichts an Präcision zu verlieren, schwieriger gewesen wäre. Er lässt Sie vielmals grüssen. Eine Anzeige hat ihn mit Ihrer \textit{Geschichte der Philosophie}[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{J. \textsc{Fr. Fries}, \textit{Geschichte der Philosophie}, 2 Bände, Heidelberg 1837—40.]}\endgroup] bekannt gemacht, wodurch er sehr begierig geworden, sie näher kennen zu lernen, vorzüglich was die Verirrungen des menschlichen Geistes betreffe, welche neuerlich vorgekommen.

Mit der Bitte, mich Ihrer Frau Gemahlin gütigst zu empfehlen, verharre ich\par\noindent\hspace*{.55\textwidth}Ihr\par
\noindent\hspace*{.58\textwidth}ganz ergebener\par
\begin{flushright}\textsc{Wilhelm Weber}.\}\end{flushright}

\bigskip\Needspace{13\baselineskip}
\begin{center}[2.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Fries}.\quad Göttingen, 11. Mai 1841.\end{center}
\noindent\hspace*{.24\textwidth}Verehrtester Herr Hofrath\par
\indent Für die gewogentliche Übersendung Ihrer \textit{Geschichte der Philosophie} und das gütige Schreiben, womit Sie dieselbe begleitet haben, bin ich Ihnen noch meinen herzlichsten Dank schuldig. Ich habe von jeher grosse Vorliebe für philosophische Speculation gehabt, und freue mich nun um so mehr, in Ihnen einen zuverlässigen Führer bei dem Studium der Schicksale der Wissenschaft von den ältesten bis auf die neuesten Zeiten zu haben, da ich bei eigner Lecture der Schriften mancher Philosophen nicht immer die gewünschte Befriedigung gefunden habe. Namentlich haben die Schriften mehrerer \textls[120]{viel}genannter (vielleicht besser, \textls[120]{so}genannter) Philosophen. die seit \textsc{Kant} aufgetreten sind, mich mitunter an das Sieb des Bockmelkers[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Vergl. die Briefstelle \textsc{Gauss} an \textsc{Schumacher} vom 21. April 1836, Werke X\,1, S. 467, wo \textsc{Gauss} davon spricht »was die Römer hircum mulcere nannten«, und die zugehörige \textit{Bemerkung}, daselbst S. 468. — Zu der ganzen Briefstelle 2. vergl. \textsc{Gauss} an \textsc{Schumacher} vom 1. Dezember 1844, S. 62, 63 dieses Bandes.]}\endgroup] erinnert, oder, um anstatt des antiken ein modernes Bild zu gebrauchen, an \textsc{Münchhausens}
\clearpage\SourceLeaf{214}\HistoricalHead{205}{R}{GAUSS AN FRIES.}
\noindent Zopf, woran er sich selbst aus dem Wasser zog. Der Dilettant würde nicht wagen, vor dem Meister ein solches Bekenntniss abzulegen, wäre es ihm nicht vorgekommen, als ob dieser nicht viel anders über jene Verdienste urtheilte. Ich habe oft bedauert, nicht mit Ihnen an Einem Orte zu leben, um aus der mündlichen Unterhaltung mit Ihnen über philosophische Gegenstände eben so viel Vergnügen als Belehrung schöpfen zu können.

Da Sie auch die Astronomie von Ihren Beschäftigungen nicht ausschliessen, so hat folgende Notiz für Sie einiges Interesse. Vor mehr als 50 Jahren glaubte \textsc{Herschel} einen brennenden Vulkan im Monde zu wiederholten malen gesehen zu haben; in Deutschland wollte man aber nicht recht daran glauben. Die interessanteste Beobachtung dieser Art ist die, welche \textsc{Olbers} am 5. Februar 1821 gemacht hat; aus einem Berichte darüber in einem Briefe an mich habe ich damals einen Auszug in den Göttingischen Gelehrten Anzeigen (1821, S. 449) gegeben[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Werke VI, S. 436.]}\endgroup]; \textsc{Olbers} hält das Phänomen für reflectirtes Erdenlicht von einer sehr glatten Felswand, vielleicht im oder in der Nähe vom Aristarch. \textsc{Kater} hatte dasselbe Phänomen beobachtet (Philosophical Transactions F. 1821, part I), und nennt es noch geradezu einen Mondvulkan. Ist \textsc{Olbers}' Erklärung (wie wohl nicht zu zweifeln ist) die richtige, so hat man Grund, bei ähnlichen Librationsverhältnissen die Wiederkehr einer ähnlichen Erscheinung zu erwarten. Ich finde nun nach einem flüchtig gemachten Überschlage, dass die Librationsverhältnisse am Abend des 24. Mai d. J., und noch etwas mehr die vom 20. Junius, denen vom 5. Februar 1821 ziemlich nahe kommen. Es versteht sich von selbst, dass man auch schon einen Tag früher Acht geben mag, zumal da \textsc{Kater} schon am 4. Februar 1821 beobachtet hatte; seine Beschreibung weicht übrigens etwas von der des Dr. O[\textsc{lbers}] ab, und am 5., wo er selbst abgehalten war und sein Fernrohr einigen Freunden überlassen hatte, scheint in London das Phänomen auch nicht ganz so markirt gewesen zu sein, wie in Bremen. Vielleicht lassen Sie sich durch diese Notiz anreizen, wenn das Wetter in Jena günstig ist, mit einem Fernrohr nach der immer seltenen Erscheinung auszuschauen.

\noindent\hspace*{\parindent}Ihrem freundlichen Andenken mich\par
\noindent\hspace*{.3\linewidth}in hochachtungsvoller Ergebenheit empfehlend\par
\noindent\hspace*{\parindent}Göttingen, 11 Mai 1841.\hfill C. F. \textsc{Gauss}.
\clearpage\SourceLeaf{215}\HistoricalHead{206}{L}{VARIA.}
\begin{center}BEMERKUNGEN.\end{center}
Der Brief [1.] ist die Antwort auf eine Anfrage, die J. \textsc{Fr. Fries} durch Vermittlung von W. \textsc{Weber} an \textsc{Gauss} richtete, als er mit den Vorarbeiten zu seinem \textit{Versuch einer Kritik der Wahrscheinlichkeitsrechnung,} Braunschweig 1842, beschäftigt war. Die Briefe [1.] und [2.] sind bereits veröffentlicht in den \textit{Abhandlungen der Fries'schen Schule,} Neue Folge, Heft III, \SourceUncertain{Gottingen}{Göttingen} 1906, S. 434—439 durch \textsc{Leonard Nelson}. Ebendort ist noch ein früherer Brief von \textsc{Gauss} an \textsc{Fries} abgedruckt, in dem \textsc{Gauss} seinen Dank ausspricht für die Übersendung von \textsc{Fries}' 1822 in Heidelberg erschienenem Werke \textit{\SourceUncertain{Mathematisehe}{Mathematische} Naturphilosophie.} Auf \textsc{Gauss}' Urteil über dieses Werk bezieht sich eine Äusserung von M. J. \textsc{Schleiden} in dem Aufsatze \textit{Über den Materialismus in der neueren deutschen Naturwissenschaft,} Leipzig 1863, wo man auf S. 43 folgendes liest: »Als ich (1830—1834) in Göttingen studirte, kam einer der gediegeneren Studenten zu \textsc{Gauss}, sah auf dessen Tische das genannte Werk und sagte .\ .\ .\ .\ Aber Herr Professor, geben Sie sich denn auch mit dem confusen philosophischen Zeug ab? Worauf sich \textsc{Gauss} sehr ernst an den Frager wendete mit den Worten: Junger Mann, wenn Sie es in Ihrem Triennium dahin bringen, dass Sie dieses Buch würdigen und verstehen \SourceUncertain{konnen}{können}, so haben Sie Ihre Zeit bei weitem besser angewendet als die meisten Ihrer Commilitonen.« Vergl. auch L. \textsc{Koenigsberger}, \textit{Zur Erinnerung an Jacob Friedrich Fries,} Sitzungsberichte der Heidelberger Akademie der Wissenschaften, Mathem.-naturw. Klasse, Jahrgang 1911, \SourceUncertain{9}{0}. Abhandlung, S. 11 und 27.

Die Handschriften der Briefe [1.] und [2.] befinden sich im Nachlass von \textsc{Fries}; sie waren uns unzugänglich.

\begin{flushright}\textsc{Schlesinger}.\end{flushright}

\vspace{3\baselineskip}
\clearpage\endgroup

%% ---- begin parts/varia_41_hellwig_215b_226.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{orig-native-215b}{}\HistoricalHead{206}{L}{VARIA.}
\pdfbookmark[0]{41. Ein Brief von Gauss an Joh. Chr. Ludwig Hellwig.}{orig-div-varia_41_hellwig_215b_226-0}\hypertarget{orig-div-varia_41_hellwig_215b_226-0}{}\zlabel{orig-div-varia_41_hellwig_215b_226-0}\begin{center}{\large\bfseries 41. Ein Brief von Gauss an Joh. Chr. Ludwig Hellwig.}\end{center}
\begin{center}[1.]\end{center}
{\large
\noindent\hspace*{2em}\{Aus\par
\noindent\hspace*{2.5em}J. \SourceUncertain{H.}{II.} \textsc{Uflakkers} \textit{Exempelbuch für Anfänger und Liebhaber der Algebra}\par}
{\small
\noindent\hspace*{.28\textwidth}erste Auflage 1793; zweite Auflage 1799;\par
\noindent\hangindent=.31\textwidth\hspace*{.28\textwidth}dritte Auflage, nach dem Tode des Verfassers, des Pastors \textsc{Uflakker} zu Ohrum im Hildesheimschen, herausgegeben von \textsc{Joh. Chr. Ludwig Hellwig}, Prof. der Mathematik und der Naturgeschichte am Collegium Carolinum und am Catharinen-Gymnasium zu Braunschweig, 1804.\par
\noindent\hspace*{.28\textwidth}In der Schulbuchhandlung.\par}
{\large
\noindent Aufgabe 250 [Seite 88 der dritten Auflage].

Ein Fleischer hat für 100 Thaler [100] Schaafe von dreierlei Sorte gekauft. Ein Stück von der mittleren Sorte kostet 24 Gr. 7 Pf. mehr als eins von der kleinen und die grössern kosten alle 2 Thlr. 21 Gr. weniger als die mittlern. Wie viel Stück hat er von jeder Sorte und wie theuer jedes Stück gekauft?\par}
\clearpage\SourceLeaf{216}\HistoricalHead{207}{R}{GAUSS AN HELLWIG.}
Antwort: Er kann unter andern gekauft haben:

\begingroup\GaussNewcommand{\thefootnote}{*)}
\begin{center}\begin{tabular}{@{}r@{\ \ }l@{\ \ }l@{\ \ }r@{\ }l@{\ \ }r@{\ }l@{\ \ }l@{\ \ }r@{\ }l@{\ \ }r@{\ }l@{}}
33 & grosse & zu & 1 & Thlr. & 12 & Gr., & thun & 44 & Thlr. & & \\
43 & mittlere & zu & 1 & Thlr. & 3 & Gr., & thun & 46 & Thlr. & 21 & Gr. \\
24 & kleinere & zu & 14 & Gr. & 1 & Pf., & thun & 9 & Thlr. & 15 & Gr.\,[\footnotemark] \\ \hline
100 & Schaafe & \multicolumn{6}{c}{.\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .} & 100 & Thlr.\SourceUncertain{]}{\}} & & \\
\end{tabular}\end{center}
\GaussNewcommand{\thefootnote}{[*)}\footnotetext{1 Thlr. \(=\) 36 Gr.; 1 Gr. \(=\) 8 Pf.]}\endgroup

\bigskip\Needspace{13\baselineskip}
\begin{center}[2.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Hellwig}.\quad Braunschweig, 28. Juli 1800.\end{center}
Den folgenden Bemerkungen über die \textsc{Uflacker}ische Aufgabe muss ich sogleich die Entschuldigung vorausschicken, dass ich sie in grosser Eile niederschreibe, theils um Ihrem Verlangen, verehrungswürdigster Herr Professor, sogleich zu willfahren, theils weil ich selbst in diesen Tagen sehr pressirt bin, da nächsten Dienstag von meinen \textit{Disquisitiones} eine Correctur kommt, der ich bei der Zurücksendung für einen Bogen neues M[anu]s[kri]pt beifügen muss, über eine Materie, die erst nach der Hand hinzugekommen und daher in meiner ersten Ausarbeitung des Werkes noch nicht enthalten ist. --- Diess zur Entschuldigung, wenn Sie in dem Folgenden hin und wieder von derjenigen Ordnung und Klarheit, die man von ausgearbeiteten Aufsätzen verlangt, etwas vermissen, welches indess hier von keinem Belang sein wird, da Sie selbst darüber gearbeitet haben.\ \ Folgende Bemerkungen sollen Alles, was ich bei dem Problem, als H[err] \textsc{Hildesheimer} es mir zeigte, gedacht habe, enthalten (wenn nicht vielleicht irgend ein damals gebrauchter, weniger bedeutender Kunstgriff meiner Erinnerung entgeht), und in gewisser Rücksicht noch mehr, nnd es würde mich sehr freuen, wenn Sie darunter etwas finden, was Sie Ihrer Aufmerksamkeit nicht ganz unwerth halten.

\bigskip\bigskip
Ich glaube, und auch Sie scheinen dieser Meinung zu sein, dass man eine unbestimmte Aufgabe, \textls[120]{welche nur eine endliche Anzahl von Auflösungen zulässt}, als aufgelöset ansehen kann, wenn man entweder aus Einer der vorgeschriebenen \textls[120]{Bedingungen} oder aus der geschickten Combi-
\clearpage\SourceLeaf{217}\HistoricalHead{208}{L}{VARIA.}
\noindent nation mehrerer, Grenzen für jede der unbekannten Grössen hergeleitet hat, zwischen denen sie nothwendig enthalten sein müssen, oder durch irgend ein Mittel die Anzahl der zu machenden Versuche auf eine \textls[120]{endliche} Anzahl reducirt hat. Alles, was man ausserdem thun kann, ist nicht sowohl ad soluendum problema sondern nur ad melius soluendum oder ad contrahendam solutionem, und eines der zweckmässigsten Hülfsmittel ist in solchen Fällen, wenn man von den anzustellenden Versuchen sogleich einen Theil als untauglich ausschliessen kann.

Die einfachste Darstellung der Aufgabe, wenn man sie von dem Nichtmathematischen entkleidet hat, scheint mir diese zu sein: »Man sucht \textls[120]{zwei} ganze positive Zahlen \(x\) und \(y\) die folgenden drei Bedingungen Genüge thun:

I. \(x+y<100\) oder \(100-x-y\) eine positive Zahl \(=z\) (eine \textls[120]{ganze} Zahl wird \(z\) von selbst wenn \(x\) u[nd] \(y\) es sind).

II. Der Werth von \(\frac{29544-398y}{x+2y}\) soll gleichfalls eine ganze positive Zahl werden \(=m\) (Preis eines Stückes von \(x\)).

III. Der Werth von \(\frac{y(m+199)-744}{z}\) gleichfalls ganz u[nd] positiv \(=A\)\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Es kommt mir vor, als wenn die Art, wie Sie sagen, auf diese Bedingung Rücksicht genommen zu haben, doch noch nicht zureichend wäre; denn wenn gleich \(z\), eben so wie \(x\), \(y\), \(m\) ganze Werthe bekommen, so kann doch ganz füglich \(A\) ein Bruch werden; der Gewohnheit der Rechenmeister nach scheint aber doch tacite bei der Aufgabe vorausgesetzt zu werden, dass auch die Preise jedes einzelnen Stücks keinen Bruch enthalten; wollte man sich dispensiren, \(A\) zu einer ganzen Zahl zu machen, so hätte man eben das Recht mit \(m\), u[nd] dann liesse sich die ganze Auflösung mit ein Paar Worten abthun.}\endgroup{} Preis \textls[120]{Eines} Stückes von \(z\)).

Ich behalte geflissentlich für alle Grössen die von Ihnen gebrauchten Buchstaben bei. Diese drei Bedingungen erschöpfen das Problem ganz und enthalten auch nichts Überflüssiges; jede Auflösung der Aufgabe muss den Bedingungen Genüge thun, und umgekehrt, alle mit diesen Bedingungen übereinstimmende Werthe von \(x\) u[nd] \(y\) geben eine brauchbare Auflösung der Aufgabe.

\bigskip
Gewissermassen enthält nun schon die erste Bedingung die Auflösung;
\clearpage\SourceLeaf{218}\HistoricalHead{209}{R}{GAUSS AN HELLWIG.}\HistoricalFoot{XII.}{27}
\noindent da nemlich die Summe der ganzen positiven Grössen \(x\) u[nd] \(y\) kleiner als 100 sein soll, so wird schon dadurch die Anzahl aller Werthe von \(x\) und \(y\) auf eine endliche Anzahl beschränkt; man könnte also dem \(x\) der Reihe nach alle Werthe von 1 bis 98 inclus[ive] beilegen, und für jeden derselben \(y\) nach und nach die Werthe \(1,\ 2\ldots\) bis \(99-x\) incl[usive] geben, jede dieser Combinationen (deren Anzahl \(=4851\)) mit den zwei übrigen Bedingungen zusammenhalten, diejenigen, die mit einer derselben oder beiden nicht zusammenstimmen, aussch[l]iessen, so würden die zurückbleibenden die vollständige Auflösung geben.

Diese Auflösungsart wird schon um ein Beträchtliches abgekürzt durch die aus II. folgende Bemerkung, dass \(y<\frac{\SourceUncertain{29541}{29544}}{398}<74\,\frac{46}{199}\)\SourceUncertain{,}{.} also höchstens \(=74\); legte man also der Reihe nach dem \(y\) die Werthe \(1\ldots 74\), dem \(x\) aber, für jeden Werth von \(y\), diese \(1,\ 2,\ 3\ldots 99-y\) bei, so würde die Anzahl der zu machenden Versuche auf 4551 gebracht. --- Allein man sieht leicht, dass es nicht nöthig ist, bei einem bestimmten Werthe von \(y\) dem \(x\) alle Werthe zwischen jenen Grenzen beizulegen und sie mit den Bedingungen II., III. zusammenzuhalten; nach II. muss \(x+2y\) ein Factor von \(29544-398y\) werden; ferner muss \(x+2y>2y\) und \(<x+2y+z\) d.~i. \(<100+y\) sein, woraus man dann schliesst, dass, wenn man alle Factoren von \(29544-398y\), welche zwischen den Grenzen \(2y\) und \(100+y\) liegen (exclus[ive]), der Reihe nach \(=x+2y\) setzt und daraus \(x\) bestimmt, man alle Werthe von \(x\) und \(y\), die den beiden ersten Bedingungen Genüge leisten, vollständig bekommen werde. Diess ist das Verfahren, was ich Ihnen als das kürzeste angegeben habe, wenn bloss die Bedingungen I., II. erfüllt werden sollen. Alle Auflösungen der Aufgabe lassen sich dann daraus ableiten, wenn man diejenigen Werthe von \(x\) u[nd] \(y\) allein zurückbehält, die auch der dritten Bedingung Genüge thun. --- Übrigens lassen sich diejenigen Werthe von \(x\) u[nd] \(y\), die bloss I., II. erfüllen, auch durch folgende Methoden finden, und ich glaube behaupten zu können, dass sich keine Methode erdenken lasse (immer abstractione facta a conditione tertia), die nicht mit einer derselben im \textls[120]{Wesentlichen} übereinstimmte.

\bigskip
\begin{center}\textls[120]{Zweite Methode.}\end{center}

Man setze \(x\) der Reihe nach \(=1,\ 2,\ 3\ldots 98\); für jeden bestimmten \(\left\{\begin{array}{@{}l@{}}\text{\small geraden}\\\text{\small ungeraden}\end{array}\right\}\) Werth von \(x\) sammle man alle diejenigen \(\left\{\begin{array}{@{}l@{}}\text{\small geraden}\\\text{\small ungeraden}\end{array}\right\}\) respective Fac-
\clearpage\SourceLeaf{219}\HistoricalHead{210}{L}{VARIA.}
\noindent toren der Zahl \(29544+199x\), die zwischen den Grenzen \(x+1\) und \(x+149\) exclus[ive] liegen, und setze dieselben \(=x+2y\) und bestimme daraus \(y\).

\begin{center}\textls[120]{Dritte Methode.}\end{center}
Man setze \(z\) der Reihe nach \(=1,\ 2,\ 3\ldots98\); für jeden bestimmten Werth von \(z\) sammle man alle Factoren der Zahl \(69344-398z\), welche zwischen \(100-z\) und \(75-z\) excl[usive] liegen, wenn \(z<25\); oder zwischen \(100-z\) und \(100-2z\), wenn \(z>25\) (für \(z=25\) sind jene Grenzen diesen gleichgültig); setze dieselbe[n] \(=t\) und bestimme daraus \(x\) und \(y\) vermittelst der Gleichungen \(x=200-t-2z\), \(y=t+z-100\). Alle diese drei Methoden stimmen im Wesentl[ichen] überein; verschieden davon ist die

\begin{center}\textls[120]{Vierte Methode.}\end{center}
Man lege der Grösse \(t\) nach und nach die Werthe \(3,\ 4,\ 5\ldots173\) bei; für jeden \(\left\{\begin{smallmatrix}\text{geraden}\\\text{ungeraden}\end{smallmatrix}\right\}\) Werth von \(t\) bestimme man, wenn es möglich ist, einen \(\left\{\begin{smallmatrix}\text{geraden}\\\text{ungeraden}\end{smallmatrix}\right\}\) von \(x\) so, dass \(29544+199x\) durch \(t\) theilbar werde\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Dieses Problem gehört in die \textls[120]{Höhere Arithmetik}, ist eines der \textls[120]{leichtesten} derselben; auch hat man das, worauf die Auflösung beruhet, schon im vorigen Jahrhunderte gewusst. Es kommt auch, wiewohl in andren Ausdrücken, in meinen \textit{Disquis}[\textit{itione}]\textit{s} vor. Hier würde es zu weitläufig sein, mehr davon zu sagen.}\endgroup{} und \(x\) zwischen die Grenzen
\[
\left\{\begin{array}{c@{\quad}c@{\quad}r}
0 & \text{und} & t-1\\
0 & \text{und} & 199-t\\
t-149 & \text{und} & 199-t
\end{array}\right\}
\]
\noindent exclusive liege, je nachdem die eine oder die andere Grenze am \textls[120]{engsten} sind, d. i. je nachdem \(t\)
\[
\left\{\begin{array}{l@{\quad}r@{\quad}c@{\quad}r}
\text{zwischen} & 3 & \text{und} & 100\\
\text{zwischen} & 100 & \text{und} & 149\\
\text{zwischen} & 149 & \text{und} & 174
\end{array}\right\}.
\]
\noindent Aus \(x\) und \(t\) folgte dann \(y\) vermittelst der Gleichung \(y={}^{1}\!/\!{}_{2}(t-x)\). Diejenigen Werthe von \(t\), bei welchen eine solche Bestimmung von \(x\) nicht möglich ist, werden weggeworfen.

\begin{center}\textls[120]{Fünfte Methode.}\end{center}
Man mache wie vorher nach und nach \(t=3,\ 4,\ 5\ldots173\); bestimme, wenn es möglich, für jedes \(t\), \(y\) so, dass \(29544-398y\) durch \(t\) theilbar werde
\clearpage\SourceLeaf{220}\HistoricalHead{211}{R}{GAUSS AN HELLWIG.}\HistoricalFoot{}{27*}
\noindent und \(y\) zwischen den Grenzen
\[
\left\{\begin{array}{ccl}
0 & \text{und} & \tfrac{1}{2}t\\
t-100 & \text{und} & \tfrac{1}{2}t\\
t-100 & \text{und} & 75
\end{array}\right\}
\]
\noindent liege, je nachdem die ersten, zweiten oder dritten die engsten sind oder je nachdem \(t\) zwischen
\[
\left\{\begin{array}{rcl}
3 & \text{und} & 100\\
100 & \text{und} & 150\\
150 & \text{und} & 173
\end{array}\right\};
\]
\noindent \(x\) bestimmt sich alsdann durch die Gleichung \(x=t-2y\).

\begin{center}\textls[120]{Sechste Methode.}\end{center}
Man mache wie vorher \(t\) nach und nach \(=3,\ 4\ \ldots\ 173\); für jeden bestimmten Werth von \(t\) bestimme man \(z\) wo möglich so, dass \(69344-398z\) durch \(t\) theilbar werde und \(z\) zwischen den Grenzen
\[
\left\{\begin{array}{ccl}
100-t & \text{und} & 100-\tfrac{1}{2}t\\
0 & \text{und} & 100-\tfrac{1}{2}t\\
0 & \text{und} & 175-t
\end{array}\right\}\ \text{liege, je nachdem $t$ zwischen}\ \left\{\begin{array}{rcl}
3 & \text{und} & 100\\
100 & \text{und} & 150\\
150 & \text{und} & 173
\end{array}\right\};
\]
\noindent \(x\) u[nd] \(y\) folgen aus \(t\) u[nd] \(z\) durch die bei der dritten Methode angegebenen Gleichungen.

\bigskip
Diese drei letzten Methoden stimmen wieder unter sich ganz überein; a priori ist klar, dass alle sechs nothwendig ganz einerlei Resultate geben müssen; die drei letzten könnte man für \textls[120]{directer} halten, als die ersten, weil dabei kein Aufsuchen von Factoren nöthig ist; auch gewähren sie den Vortheil, dass man aus ihnen mit Sicherheit schliessen kann, dass die Anzahl aller Auflösungen (die die Bedingung I., II. erfüllen) gewiss nicht grösser als 171 sein kann, weil aus Principien der Höhern Arithmetik folgt, dass für ein bestimmtes \(t\) entweder nur ein \(x\) oder gar keines gefunden werden kann, das die Eigenschaften in der 4\textsuperscript{ten} Auflös[un]g hat. Weil es viele \(t\) gibt, wofür kein solches \(x\) gefunden werden kann, so ist die Anzahl beträchtlich kleiner. Hier sind die Auflösungen alle (Ihre Anzahl ist 100)
\clearpage\SourceLeaf{221}\HistoricalHead{212}{L}{VARIA.}
\noindent{\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|r|r|r||r|r|r|r||rrrr||rrrr|rrrr}
\hline\hline
$t$ & $x$ & $y$ & $z$ & $t$ & $x$ & $y$ & $z$ & $t$ & $x$ & $y$ & $z$ & $t$ & $x$ & $y$ & $z$ & $t$ & $x$ & $y$ & $z$\\
\hline
7 & 1 & 3 & 96 & 32 & 8 & 12 & 80 & 60 & 24 & 18 & 58 & 86 & 62 & 12 & 26 & 113 & 27 & 43 & 30\\
9 & 3 & 3 & 94 & 34 & 20 & 7 & 73 & 62 & 50 & 6 & 44 & 88 & 24 & 32 & 44 & 114 & 36 & 39 & 25\\
10 & 4 & 3 & 93 & 35 & 29 & 3 & 68 & 63 & 57 & 3 & 40 & 90 & 84 & 3 & 13 & 115 & 59 & 28 & 13\\
13 & 11 & 1 & 88 & 36 & 12 & 12 & 76 & 64 & 40 & 12 & 48 & 92 & 36 & 28 & 36 & 116 & 20 & 48 & 32\\
14 & 8 & 3 & 89 & 38 & 36 & 1 & 63 & 66 & 24 & 21 & 55 & 93 & 81 & 6 & 13 & 119 & 71 & 24 & 5\\
15 & 9 & 3 & 88 & 40 & 24 & 8 & 68 & 68 & 20 & 24 & 56 & 94 & 6 & 44 & 50 & 120 & 24 & 48 & 28\\
16 & 8 & 4 & 88 & 42 & 36 & 3 & 61 & 70 & 64 & 3 & 33 & 96 & 72 & 12 & 16 & 122 & 14 & 54 & 32\\
\end{tabular}}

\bigskip
Es scheint auffallend dass die Anzahl gerade hundert ist; doch ist dies \textls[120]{gewiss} ein blosser Zufall.

Dies wäre also die vollständige Auflösung der zwei, mir von Ihnen vorgelegten Gleichungen. Von allen diesen 100[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Die Handschrift hat hier versehentlich 98 statt 100.]}\endgroup] Auflösungen sind aber nur diejenigen als Auflösungen der \textsc{Uflakker}schen Aufgabe anzusehen, die zugleich der dritten Bedingung gemäss sind. Diese will ich also etwas näher betrachten.

\bigskip
Wenn man in dem Werthe von \(A\) den von \(m\) substituirt, so wird
\[
A=\frac{199xy-744x+28056y}{z(x+2y)};
\]
\noindent setze ich \(x+2y=t\), so wird \(x=200-t-2z\), \(y=t+z-100\); daraus nach
\clearpage\SourceLeaf{222}\HistoricalHead{213}{R}{GAUSS AN HELLWIG.}
\noindent den gehörigen Substitutionen
\[
\mathrm{A}=\frac{-199tt-597tz-398zz+88500t+109144z-6934400}{tz}.
\]
\noindent Der Werth dieses Bruches muss also eine ganze Zahl sein. Diess ist nun gerade diejenige Seite der Aufgabe, wo sie mit wichtigern Untersuchungen in Verbindung steht. Es folgt sogleich daraus, dass der Zähler des Bruchs sowohl durch \(t\) als durch \(z\) theilbar sein muss: es muss also auch der Zähler, wenn man die Theile, die \(z\) enthalten, weglässt, noch durch \(z\) theilbar sein, also
\[
199tt-88500t+6934400=N
\]
\noindent durch \(z\) theibar. Nun wird
\[
199N=(199t-44250)^2-578116900;
\]
\noindent diess muss also durch \(z\), und daher auch durch jeden Divisor von \(z\) theilbar sein. Hieraus lassen sich nach Principien der Höhern Arithmetik\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Eine nähere Entwickelung dieser Ableitung wäre hier ohne die grösste Weitläuftigkeit nicht wohl möglich, da dieser Abschnitt der Höhern Arithmetik seine eigenthümlichen Gründe hat. Ich habe ihm in meinen \textit{Disquis}[\textit{itione}]\textit{s} ein eignes Kapitel [sectio quarta] gewidmet, das die quadratischen Reste der Zahlen, oder die Divisoren solcher Ausdrücke \(xx-a\) betrifft. Es ist einer der interessantesten Theile dieser Wissenschaft.}\endgroup{} folgende wichtige Folgen ableiten, die mir vornehmlich gedient haben, die dem jungen \textsc{Hildesheimer} mitgetheilten Auflösungen zu finden:

1) Ist \(z\) gerade, so muss auch \(t\) gerade sein.

2) Ist \(z\) durch 3 theilbar, so darf \(t\) nicht durch 3 theilbar sein.

3) Wäre \(z\) durch 5 theilbar, so müsste auch \(t\) es sein; da nun aber (S. 6\textsuperscript{te} Auflösung) \(69344-398z\) durch \(t\) theilbar ist, so wäre es auch durch 5 theilbar, welches, wie man leicht sieht, nicht möglich ist. \textls[120]{Daraus folgt also, dass} \(z\) \textls[120]{nicht durch 5 theilbar sein dürfe.}

4) Ist \(z\) durch 7 theilbar, so muss entweder \(t+2\) oder \(t+3\) durch 7 theilbar sein.

5) Ist \(z\) durch 9 theilbar, so muss auch entweder \(t+2\) oder \(t+4\) es sein.

6) Ist \(z\) durch 4 theilbar, so muss \(t\) es auch sein.

7) Ist \(z\) durch 11 theilbar, so muss auch entweder \(t\) oder \(t+6\) es sein.

8) Ist \(z\) durch 13 theilbar, so muss entweder \(t+2\) oder \(t+12\) es auch sein.
\clearpage\SourceLeaf{223}\HistoricalHead{214}{L}{VARIA.}
Auf diese Art kann man für jeden Divisor von $z$ (die H[öhere] A[rithmetik] lehrt, dass man nur auf solche Divisoren zu sehen braucht, die Primzahlen oder Potenzen von Primzahlen sind) die Bedingung finden, unter der
\[
(199t-44250)^2-578116900
\]
\noindent durch $z$ theilbar sein kann, und so diejenigen Werthe[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Die Handschrift hat »denjenigen Werthen«.]}\endgroup] von $t$ u[nd] $z$, die diesen Bedingungen nicht gemäss sind, sogleich übergehen. --- So bleiben z. B. von obigen 100 Auflösungen nur folgende 39[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Die Handschrift hat 40 statt 39.]}\endgroup] übrig, wenn man diejenigen, die einer der vorhergehenden 8 Bedingungen nicht gemäss sind, weglässt:

\begin{center}
\begin{tabular}{r|rr|r||rrrr||rrrr||rrrr}
\hline\hline
$t$ & $x$ & $y$ & $z$ & $t$ & $x$ & $y$ & $z$ & $t$ & $x$ & $y$ & $z$ & $t$ & $x$ & $y$ & $z$\\
\hline\hline
10 & 4 & 3 & 93 & 44 & 24 & 10 & 66 & 64 & 40 & 12 & 48 & 110 & 24 & 43 & 33\\
14 & 8 & 3 & 89 & 46 & 36 & 5 & 59 & 68 & 20 & 24 & 56 & 115 & 59 & 28 & 13\\
16 & 8 & 4 & 88 & 48 & 24 & 12 & 64 & 74 & 4 & 35 & 41 & 116 & 20 & 48 & 32\\
28 & 8 & 10 & 82 & 50 & 44 & 3 & 53 & 77 & 57 & 10 & 33 & 128 & 40 & 44 & 16\\
30 & 24 & 3 & 73 & 51 & 3 & 24 & 73 & 80 & 24 & 28 & 48 & 130 & 24 & 53 & 23\\
34 & 20 & 7 & 73 & 52 & 24 & 14 & 62 & 82 & 4 & 39 & 57 & 131 & 51 & 40 & 9\\
36 & 12 & 12 & 76 & 54 & 48 & 3 & 49 & 88 & 24 & 32 & 44 & 132 & 24 & 54 & 22\\
40 & 24 & 8 & 68 & 56 & 8 & 24 & 68 & 96 & 72 & 12 & 16 & 134 & 32 & 51 & 17\\
42 & 36 & 3 & 61 & 58 & 20 & 19 & 61 & 98 & 50 & 19 & 31 & 145 & 49 & 48 & 3\\
43 & 19 & 12 & 69 & 60 & 24 & 18 & 58 & 104 & 24 & 40 & 36 & & & & \\
\end{tabular}
\end{center}

\noindent Ich entwickele noch einige Bedingungen für solche Divisoren von $z$, die hier mehrere male vorkommen:

\begin{center}
\begin{tabular}{c@{\qquad\qquad}l}
Ist $z$ theilbar durch & so ist es auch\\
\hline
17 & $t+\phantom{1}9$ oder $t+11$\\
19 & $t+16$ oder $t+18$\\
23 & $t+\phantom{1}3$ oder $t+\phantom{1}8$\\
31 & $t+\phantom{1}5$ oder $t+25$\\
\end{tabular}
\end{center}

\noindent Ferner zeigt die H[öhere] Arithmetik, dass $z$ durch 73 nicht theilbar sein kann; lässt man die Auflösungen weg, die hienach wegfallen, so bleiben
\clearpage\SourceLeaf{224}\HistoricalHead{215}{R}{GAUSS AN HELLWIG.}
\noindent folgende 29:
\begin{center}
\begin{tabular}{rrrr||rrrr||rrrr||rrrr}
\hline
\multicolumn{1}{c}{$t$} & \multicolumn{1}{c}{$x$} & \multicolumn{1}{c}{$y$} & \multicolumn{1}{c||}{$z$} & \multicolumn{1}{c}{$t$} & \multicolumn{1}{c}{$x$} & \multicolumn{1}{c}{$y$} & \multicolumn{1}{c||}{$z$} & \multicolumn{1}{c}{$t$} & \multicolumn{1}{c}{$x$} & \multicolumn{1}{c}{$y$} & \multicolumn{1}{c||}{$z$} & \multicolumn{1}{c}{$t$} & \multicolumn{1}{c}{$x$} & \multicolumn{1}{c}{$y$} & \multicolumn{1}{c}{$z$}\\
\hline
14 & 8 & 3 & 89 & 48 & 24 & 12 & 64 & 77 & 57 & 10 & 33 & 128 & 40 & 44 & 16\\
16 & 8 & 4 & 88 & 50 & 44 & 3 & 53 & 80 & 24 & 28 & 48 & 130 & 24 & 53 & 23\\
28 & 8 & 10 & 82 & 54 & 48 & 3 & 49 & 88 & 24 & 32 & 44 & 131 & 51 & 40 & 9\\
40 & 24 & 8 & 68 & 58 & 20 & 19 & 61 & 96 & 72 & 12 & 16 & 132 & 24 & 54 & 22\\
42 & 36 & 3 & 61 & 60 & 24 & 18 & 58 & 104 & 24 & 40 & 36 & 145 & 49 & 48 & 3\\
43 & 19 & 12 & 69 & 64 & 40 & 12 & 48 & 110 & 24 & 43 & 33 & & & & \\
44 & 24 & 10 & 66 & 68 & 20 & 24 & 56 & 115 & 59 & 28 & 13 & & & & \\
46 & 36 & 5 & 59 & 74 & 4 & 35 & 41 & 116 & 20 & 48 & 32 & & & & \\
\end{tabular}
\end{center}

Es ist nicht der Mühe werth, noch andre Bedingungen, wie vorher, aufzusuchen, sondern am bequemsten, diese 29 Auflösungen der Reihe nach zu prüfen, ob sie ein ganzes \(A\) geben. Lässt man alsdann diejenigen weg, wo \(A\) ein Bruch wird, so bleiben folgende 11 Auflösungen, deren Bedeutung durch das erste Schema dargestellt wird:
\begin{center}
\begin{tabular}{|c|l|}\hline $z$ & $A$\\ $y$ & $m+199$\\ $x$ & $m$\\\hline\end{tabular}\qquad
\begin{tabular}{|r|r|}\hline 88 & 8\\ 4 & 1946\\ 8 & 1747\\\hline\end{tabular}\quad
\begin{tabular}{|r|r|}\hline 68 & 90\\ 8 & 858\\ 24 & 659\\\hline\end{tabular}\quad
\begin{tabular}{|r|r|}\hline 69 & 124\\ 12 & 775\\ 19 & 576\\\hline\end{tabular}\quad
\begin{tabular}{|r|r|}\hline 48 & 131\\ 12 & 586\\ 40 & 387\\\hline\end{tabular}\quad
\begin{tabular}{|r|r|}\hline 56 & 198\\ 24 & 493\\ 20 & 294\\\hline\end{tabular}

\medskip
\begin{tabular}{|r|r|}\hline 36 & 346\\ 40 & 330\\ 24 & 131\\\hline\end{tabular}\quad
\begin{tabular}{|r|r|}\hline 33 & 384\\ 43 & 312\\ 24 & 113\\\hline\end{tabular}\quad
\begin{tabular}{|r|r|}\hline 13 & 716\\ 28 & 359\\ 59 & 160\\\hline\end{tabular}\quad
\begin{tabular}{|r|r|}\hline 23 & 576\\ 53 & 264\\ 24 & 65\\\hline\end{tabular}\quad
\begin{tabular}{|r|r|}\hline 9 & 1264\\ 40 & 303\\ 51 & 104\\\hline\end{tabular}\quad
\begin{tabular}{|r|r|}\hline 3 & 4088\\ 48 & 271\\ 49 & 72\\\hline\end{tabular}
\end{center}

Welche von diesen elf Auflösungen, die das ganze Problem erschöpfen, bei den zehn, welche ich H[errn] \textsc{Hildesheimer} gegeben habe, fehlt, weiss ich nicht, da ich keine Abschrift zurückbehalten habe.

Übrigens war ich, als ich das Problem zum ersten male auflösete, einen etwas verschiedenen Weg gegangen. Ich hatte damit angefangen, eine weit grössere Anzahl solcher Bedingungen zu entwickeln, wie ich oben einige angegeben habe; dann legte ich dem \(z\) nach und nach alle Werthe bei von 1---98, diejenigen ausgeschlossen, die einer der Bedingungen nicht gemäss waren (z. B. die durch 5 theilbaren Zahlen, die Zahl 73 und noch einige andere]; für jedes dieser \(z\) untersuchte ich auf der Stelle (nach der dritten
\clearpage\SourceLeaf{225}\HistoricalHead{216}{L}{VARIA.}
\noindent Methode oben), ob es ein \(t\) gebe, was sowohl den bei jener Methode angegebenen Bedingungen, als den speciellen Bedingungen, die aus den Prim-Divisoren von \(z\) folgten\SourceUncertain{,}{.} gemäss sei; bei denen es der Fall war, berechnete ich \(A\), welches dann in den meisten Fällen schon von selbst eine ganze Zahl wurde. Dass ich damals nur 10 Auflösungen fand, muss von einem Versehen hergerührt haben.

Schwerlich wird also eine nähere Erwähnung meiner Verfahrungsart in Ihren Plan passen. Vielleicht wäre es am zweckmässigsten, eine der erstern drei Methoden zu erklären; die daraus entspringenden 100 Auflösungen entweder selbst aufzuführen (freilich in einer andern Ordnung, wie die gewählte Methode sie gäbe), oder nur ihre Anzahl mit einem Worte anzuzeigen und dann hinzuzusetzen, dass sich aus der Zusammenhaltung derselben mit der dritten Bedingung ergebe, dass von jenen 100 nur die 11, welche selbst hinzuzufügen vielleicht nicht unpassend wäre, vollständige Auflösungen der Aufgabe sei[e]n.

Verzeihen Sie gütigst, dass diese Blätter so schlecht und mit vielen Änderungen geschrieben sind; ich habe alles, der grossen Eile wegen, gleich hinschreiben müssen, ohne vorher einen Brouillon machen zu können. Ich verharre mit vollkommenster Verehrung

\noindent\hspace*{.46\textwidth}Ihr

\noindent\hspace*{.43\textwidth}ganz gehorsamster Fr[eund] u[nd] Diener

\noindent\hspace*{.6\textwidth}C. F. \textsc{Gauss}.

\medskip
\noindent\hspace*{\parindent}Br[aunschweig] 28 Jul. 1800.

\bigskip\bigskip
\begin{center}BEMERKUNG.\end{center}
{\small
Die Handschrift des vorstehend abgedruckten Briefes ist im Besitz der Treptow-Sternwarte zu Berlin und besteht aus 9 eng beschriebenen Quartseiten. Auf dem Umschlag lautet die Anschrift: »Sr. Wohlgeboren Hrn. Professor \textsc{Hellwig}, gehorsamst«. Eine mit freundlicher Genehmigung der Direktion der Treptow-Sternwarte angefertigte photographische Nachbildung der Handschrift befindet sich im \textsc{Gauss}archiv; sie liegt dem vorstehenden Abdruck zu Grunde. In dem von \textsc{Hellwig} verfassten, aber anonym erschienenen Werke

\smallskip
{\leftskip=3em\noindent\textit{Allgemeine und besondere Auflösungen der in Uflakkers algebraischem Exempelbuche vorkommenden Aufgaben, denen noch andere beygefügt worden.} Braunschweig bey \textsc{Carl Reichard} 1801.\par}

\smallskip
\noindent liest man auf S. 183 in Bezug auf die hier behandelte Aufgabe aus \textsc{Uflakker} das folgende:\par}
\clearpage\SourceLeaf{226}\HistoricalHead{217}{R}{GAUSS AN HELLWIG.}\HistoricalFoot{XII.}{28}
\noindent\hspace*{\parindent}»[Aufgabe] 280.\par
\noindent\hspace*{\parindent}Es sey die Anzahl der kleinern Sorte \(=x\); ein Stück koste \(m\) Pfennige, also alle \(mx\).\par
\noindent\hspace*{4em}die Anzahl der mittlern[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{In dem Buche steht hier noch einmal »kleinern«.]}\endgroup] Sorte \(=y\); ein Stück koste \(m+199\) Pf., also alle \((m+199)y\).\par
\noindent\hspace*{4em}die Anzahl der grössern Sorte \(=z\); alle kosten \((m+199)y-744\) Pf.\par
\begin{flushright}Daher ein Stück \(\dfrac{(m+199)y-744}{z}\).\hspace*{8em}\end{flushright}
\noindent\hspace*{\parindent}Nach der Aufgabe ist ferner \(x+y+z=100\)\hfill I.\hspace*{6em}\par
\noindent\hspace*{4em}und \(mx+(my+199y)+(my+199y-744)=28\,800\)\hfill II.\hspace*{6em}\par
\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\noindent Bey allen Hülfsmitteln, deren man sich in Anwendung dieser Methode auf die vorliegende Aufgabe bedienen kann, schien dem Herausgeber dieser Auflösungen doch der Weg, den er hiernach gehn sollte, zu lästig. Er legte sie daher dem Herrn D[octor] \textsc{Gauss} vor, dem die feinsten Kunstgriffe der Analysis so sehr zu Gebote stehn, wovon er, in einem bald erscheinenden Werke, der Welt die schönsten Beweise vorlegen wird. Er hatte die Gütigkeit, mir sechs Methoden mitzutheilen. Die bereits angegebene war von der zweyten und dritten Methode nicht wesentlich verschieden; die vierte, fünfte und sechste Methode stimmen wiederum im wesentlichen überein. Da sie aber die Gründe der höhern Arithmetik voraussetzen, so wird man von selbst einsehen, dass hier nicht der Ort sey, sie beyzubringen.\ .\ .\ .\ .\ [Es folgen die oben, S. 215 von \textsc{Gauss} angegebenen 11 Auflösungen], von welchen nur die Resultate aus [der] VII. in \textsc{Uflakkers} \textit{Algebraischem Exempelbuche} angegeben worden.«

\begin{flushright}\textsc{Schlesinger}.\end{flushright}
\clearpage\endgroup

%% ---- begin parts/varia_42_preisaufgaben_227_236.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{227}\NoSourceHead
\pdfbookmark[0]{42. Preisaufgaben.}{orig-div-varia_42_preisaufgaben_227_236-0}\hypertarget{orig-div-varia_42_preisaufgaben_227_236-0}{}\zlabel{orig-div-varia_42_preisaufgaben_227_236-0}\begin{center}{\large\textbf{42. Preisaufgaben.}}\end{center}
\begin{center}\textls[120]{A. Für die Philosophische Fakultät.}\end{center}
\noindent\hrulefill\par
\begin{center}\small[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher}, Bd. IV, S. 53, 67; Bd. VI, S. 17.]\end{center}
\noindent\hrulefill\par
\begin{center}[1.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen 25. Januar 1842.\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent Die Veranlassung, die mich auf die Aufgabe den geom[etrischen] Ort betreffend[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Siehe die Briefe \textsc{Gauss} an \textsc{Schumacher} vom 29. Dezember 1841, \textsc{Schumacher} an \textsc{Gauss} vom 3. Januar 1842, \textsc{Gauss} an \textsc{Schumacher} vom 6. Januar 1842, Werke VIII, S. 292—294.]}\endgroup] führte, war der Umstand, dass bald an mir die Reihe sein wird, Preisfragen für unsere Studirenden abseiten der philos. Facultät vorzuschlagen; jetzt zum 3\textsuperscript{ten} mahle. Ich liebe nicht, historische Aufgaben zu stellen, sondern mag lieber die eigne Thätigkeit beschäftigen. Aus diesem Gesichtspunkte waren meine Aufgaben von 1829 u[nd] 1834[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Vergl. weiter unten. Dass \textsc{Gauss}, der am \SourceUncertain{9}{9 or 0}. Juli 1807 zum Professor der Astronomie ernannt worden war, in den ersten 20 Jahren seiner Tätigkeit keinen Anteil an den Geschäften der Fakultät nehmen, also auch keine Preisaufgaben stellen konnte (vergl. in dem Brief an \textsc{Bessel} vom 10. Februar 1811, \textit{Briefwechsel}, S. 136 »Ich selbst bin nicht in der Fakultät, habe also keine Stimme . .«) lag daran, dass er erst am 3. November 1828 zum wirklichen Mitglied der Fakultät ernannt worden ist.]}\endgroup] gestellt, die resp. \textsc{Goldschmidt} u[nd] \textsc{Deahna} gewonnen haben. Ich dachte an die in Rede stehende Aufgabe, nicht wissend, ob sie schon sonst behandelt sei; allein, da ich hinterdrein fand, dass es \textls[120]{möglich} ist, sie auf Einer, oder ein Paar Seiten erschöpfend abzumachen, so qualificirt sie sich nicht zu jenem Zweck. Können Sie mir einige geeignete Fragen vorschlagen, so werden Sie mich verpflichten; es wird gerade keine Verwerflichkeit sein, wenn dieselben schon einmahl in Kopenhagen aufgegeben wären, da solche Schriften doch nicht ins Publicum kommen.\quad .\ .\ .\ .
\clearpage\SourceLeaf{228}\HistoricalHead{219}{R}{PREISAUFGABEN, FAKULTÄT.}\HistoricalFoot{}{28*}
\begin{center}[2.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 8. April 1842.\end{center}
\noindent\hspace*{\parindent}. . . . Bei den Preisfragen für unsre Studenten ist es fast ausschliesslich Sitte, historische Aufgaben zu stellen; ich glaube, die beiden 1829 u[nd] 1834 von mir gestellten, wo es umgekehrt nur galt, einige Selbstthätigkeit zu zeigen, sind vielleicht die einzigen Ausnahmen gewesen. Die letztere Art hat allerdings die Inconvenienz, dass man nicht immer sicher ist, ob die Aufgabe nicht irgendwo gedruckt schon gelöset ist, oder während der Zeit öffentlich gelöset wird. Eine ganz artige Aufgabe ist mir noch eingefallen, ich bitte aber, falls Sie sie etwa Hrn. \textsc{Clausen} mittheilen, zugleich aus obigem Grunde ihn zu ersuchen, sie, falls sie hier als Preisaufgabe gestellt würde, nicht \textls[120]{öffentlich} zu behandeln. Man soll ein sphärisches rechtwinkliges ungleichschenkliches \SourceUncertain{[}{}Dreieck] angeben, dessen übrige 5 Stücke alle rationale Sinus und Cosinus haben, nach einer Methode, die auch fähig ist, unendlich viele solche \(\Delta\Delta\) zu liefern. Eine \SourceUncertain{\textls[120]{ganz}}{ganz} allgemeine, \textls[120]{alle} möglichen Beantwortungen direct liefernde Methode wird schwerlich zu erreichen sein[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vergl. weiter unten 1842, Mai 23, 1).]}\endgroup].

Übrigens muss der Proponent immer \textls[120]{mehrere} Aufgaben vorschlagen, in der Regel wenigstens 3, aus denen die übrigen Mitglieder der Facultät eine auswählen. . . .

\bigskip
\begin{center}[3.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 17. April 1849.\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent P.\,S. Können Sie mir nicht ein oder einige Sujets vorschlagen, die sich zu Preisfragen für Studenten eignen? Es ist wieder die Reihe an mir, nächstens solche vorzulegen und diejenigen, welche mir bisher eingefallen sind, lassen wenig Aussicht, dass sie eine genügende Beantwortung finden würden. Die letzte von mir aufgegebene Frage war die das Pentagon betreffende, für deren Beantwortung \textsc{Wichmann} den Preis erhielt[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Vergl. weiter unten 1842, Mai 23, 2).]}\endgroup].
\clearpage\SourceLeaf{229}\HistoricalHead{220}{L}{VARIA.}
\begin{center}[4.]\end{center}
\begin{center}{\large\textls[120]{Von \textsc{Gauss} vorgeschlagene Preisaufgaben.}}\end{center}
\begin{center}\rule{.4\textwidth}{.4pt}\\[2pt]{\small [Ein Zettel in R Personalia.]}\\[-2pt]\rule{.4\textwidth}{.4pt}\end{center}

\noindent\hspace*{6\parindent}\underline{\textls[120]{1830,} Mai 6.}

\indent 1. Eruatur criterium generale resolubilitatis trinomii differentialis
\[
p\,dx^2+2q\,dx\,dy+r\,dy^2
\]
\noindent in duos factores quorum uterque sit differentiale completum.

\indent 2. Gewählt.

\hspace*{2\parindent}[Determinetur inter lineas duo puncta data iungentes ea, quae circa axem datam revoluta gignat superficiem minimam\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Nach Vol. 113, 1830, der Akten der Philosophischen Fakultät zu Göttingen, vergl. Göttingische Gelehrte Anzeigen 1830, 106. Stück, 8. Juli, S. 1051. Den Preis erhielt C. W. B. \textsc{Goldschmidt}; die Preisschrift \textit{Determinatio superficiei minimae} etc. ist 1831 in Göttingen gedruckt.]}\endgroup.]

\indent 3. Exponatur indoles curvae, in qua radius curvaturae ubique reciproce proportionalis sit longitudini curvae.

\indent 4. Describantur progressus atque status hodiernus cognitionum nostrarum circa stellas periodice variabiles, adiectis earum, quae forte recentioribus temporibus neglectae sunt, observationibus propriis, quatenus nudis oculis institui possunt.

\indent 5. Demonstretur per methodos rigorosas atque concinnas aequalitas quae intercedit inter seriem infinitam
\[
1+\left(\frac{1}{2}\right)^3x+\left(\frac{1\,.\,3}{2\,.\,4}\right)^3xx+\left(\frac{1\,.\,3\,.\,5}{2\,.\,4\,.\,6}\right)^3x^3+\left(\frac{1\,.\,3\,.\,5\,.\,7}{2\,.\,4\,.\,6\,.\,8}\right)^3x^4+\text{etc.}
\]
\noindent atque quadratum seriei infinitae
\[
1+\left(\frac{1}{4}\right)^2x+\left(\frac{1\,.\,5}{4\,.\,8}\right)^2xx+\left(\frac{1\,.\,5\,.\,9}{4\,.\,8\,.\,12}\right)^2x^3+\left(\frac{1\,.\,5\,.\,9\,.\,13}{4\,.\,8\,.\,12\,.\,16}\right)^2x^4+\text{etc.\,[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\endgroup].}
\]
\begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Vergl. Werke X, 1, S. 273, Fussnote; im art. 9. einer aus der Scheda Ac (1799) abgedruckten Abhandlung, Werke X, 1, S. 191---193, gibt \textsc{Gauss} zwei verschiedene Beweise für die in Rede stehende Reihenidentität.]}\endgroup

\noindent\hspace*{6\parindent}\underline{\textls[120]{1834,} Mai 21.}

\indent 1. Gewählt.

\hspace*{2\parindent}[Eruantur singulorum quinque corporum regularium momenta inertiae respectu axis cuiuslibet per centrum transeuntis\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{Nach Vol. 117, 1833/34 der Fakultätsakten, vergl. Gött. Gel. Anz. 1834, 106. St., 3. Juli, S. 1054. Den Preis erhielt H. W. F. \textsc{Deahna}; die Preisarbeit \textit{Momenta inertiae} etc. wurde 1835 in Göttingen gedruckt.]}\endgroup.]
\clearpage\SourceLeaf{230}\HistoricalHead{221}{R}{PREISAUFGABEN\SourceUncertain{,}{.} FAKULTÄT.}
2. Enarrentur variae methodi, problema \textsc{Kepleri} solvendi, imprimis per series infinitas, revoceturque gradus convergentiae, quam hae offerunt, ad mensuram accuratam[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vergl. Werke X\,1, S. 445 Fussnote \(\dagger\)).]}\endgroup].

3. Dieselbe wie oben [1830,] 3.

\medskip
\noindent\hspace*{3\parindent}\underline{1842, Mai 23.}
\medskip

1. Doceantur methodi ad inveniendum quot libuerit triangula sphaerica rectangula talia, quorum latera et anguli habeant sinus et cosinus rationales.

2 Evolvantur proprietates maxime insignes quas sistit tum pentagonum sphaericum cuius singulae quinque diagonales quadranti sunt aequales, tum eiusdem proiectio centralis in planum[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Wurde gewählt, Vol. 125 für 1841/42 der Fakultätsakten, vergl. Gött. Gel. Anz. 1843, 113. St., 17. Juli, S. 1123; im gedruckten Text heisst es: Ut evolverentur proprietates maxime insignes pentagoni sphaerici, cuius singulae diagonales quadranti aequales sunt, eiusque projectionum in planum tum centralis, tum stereographicae. Den Preis erhielt M. L. G. \textsc{Wichmann}; die Preisarbeit \textit{Proprietates maxime insignes} etc. ist 1843 in Göttingen gedruckt. Zu dem Thema vergl. Werke III, S. 481---490 und VIII, S. 106.]}\endgroup].

3. (Gleich mit 1830, 4, jetzt so ausgesprochen:)

\hspace*{\parindent}Delineentur e fontibus progressus atque status hodiernus cognitionum nostrarum circa stellas periodice variabiles.

\medskip
\noindent\hspace*{3\parindent}\underline{1849, Mai 6.}
\medskip

1. Evolvantur radices aequationum algebraicarum e ternis terminis constantium, puta quae sunt formae
\[
x^{m+n}+ax^{m}+b=0,
\]
\noindent in series infinitas, ita quidem, ut methodus ad \textls[120]{omnes} radices talium aequationum inveniendas pateat, series semper sint convergentes, et secundum legem perspicuam procedant[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{Gewählt, Vol. 132, 1848/49 der Fakultätsakten, vergl. Nachrichten von der Georg-August-Universität etc. 1849, Nr. 5, Mai 28, S. 67. Den Preis erhielt J. G. \textsc{Westphal}; die Preisarbeit \textit{Evolutio radicum} etc. wurde 1850 in Göttingen gedruckt.]}\endgroup].

2. wie 1, 1830.

3. Exponatur indoles methodorum praecipuarum ad determinandas orbitas stellarum duplicium circa centrum gravitatis commune hactenus propositarum, adiecto recensu succinto elementorum quae hucusque inde redundaverunt.
\clearpage\SourceLeaf{231}\HistoricalHead{222}{L}{VARIA.}
\bigskip
\begin{center}\large\textbf{B.\ \textls[150]{Für die Gesellschaft der Wissenschaften.}}\end{center}
\begin{center}\rule{.36\textwidth}{.4pt}\\[2pt]{\small\textbf{[Mehrere Zettel in R Personalia.]}}\\[-4pt]\rule{.36\textwidth}{.4pt}\end{center}
\begin{center}[1.]\end{center}
\begin{center}\large Vorschläge von 1819 Oct[ober 7.\end{center}
1) Unsre Kenntniss der Lage des Sonnenaequators und der Rotationsperiode der Sonne hat seit geraumer Zeit keine neue Berichtigung erhalten. Obgleich der Umstand, dass manche Sonnenflecken ihren wirklichen Platz auf der Sonnenoberfläche und ihre Gestalt ändern, der Genauigkeit solcher Bestimmungen gewisse Grenzen setzt, so scheint es doch, dass jetzt, bei der Vervollkommnung der Werkzeuge und der Rechnungsmethoden, zuverlässigere Resultate, oder wenigstens bestimmtere Aufklärungen über jene Veränderungen zu erreichen sind. Die königl. Societät setzt daher zur Preisfrage:
\par\begingroup\leftskip=5.5em\noindent Eine auf neue, hinlänglich genaue und zahlreiche Beobachtungen von Sonnenflecken gegründete und dem gegenwärtigen Zustande des mathematischen Calcüls angemessene Bestimmung der Lage des Aequators und der Rotationszeit der Sonne.\par\endgroup
\medskip
2) Die mathematische Theorie der Abweichung des Loths von der senkrechten Lage, wenn das Gewicht nur zum Theil in eine in ein Gefäss eingeschlossene Flüssigkeit eingetaucht ist.
\medskip

3) Eine Hauptbedingung bei Entwerfung der Charten ist, dass das Bild \textls[120]{in den kleinsten Theilen} der abgebildeten Fläche ähnlich sei. Bei der Darstellung von Theilen der Kugelfläche auf einer Ebene thun bekanntlich die stereographische und die Mercatorsche Projection dieser Bedingung Genüge, auch ist \textls[120]{für diesen Fall} die allgemeine Auflösung, welche diese beiden Projectionsarten mit unter sich begreift, längst bekannt. Die königl. Societät wünscht diese Aufgabe zur höchsten Allgemeinheit gebracht zu sehen, indem sie verlangt:
\par\begingroup\leftskip=5.5em\noindent die allgemeine Auflösung der Aufgabe, eine gegebene Fläche auf einer andern gegebenen Fläche so abzubilden, dass die Abbildung dem Abgebildeten in den kleinsten Theilen ähnlich sei, so dass\par\endgroup
\clearpage\SourceLeaf{232}\HistoricalHead{223}{R}{PREISAUFGABEN, GES. D. WISSENSCH.}
\noindent\hangindent=2.4em\hangafter=0 jede Art, dieser Bedingung Genüge zu leisten\SourceUncertain{,}{.} unter der Auflösung begriffen sei[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vergl. den Brief von \textsc{Gauss} an \textsc{Schumacher} vom 5. Juli 1816, Werke VIII, S. 370 (auch IX, S. 345). Die Bemerkung von \textsc{Gauss}] »Bei der hiesigen [Societät] kommt die Reihe des Aufgebens [von Preisfragen] nur alle 12 Jahre an mich« [bestätigt sich; er hat 1819, 1831, 1843 und 1854 Aufgaben gestellt. Eine Lösung der Aufgabe 3) enthält die Kopenhagener Preisschrift von \textsc{Gauss}, Werke IV, S. 189—216.]}\endgroup].

\noindent\hspace*{1.2em}4) Gewählt.\quad [Siehe Werke XI\,1, S. 405.]

\bigskip\Needspace{13\baselineskip}
\begin{center}[2.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Olbers}.\quad Göttingen, 31. Januar 1829.\end{center}
\begin{center}\rule{.65\textwidth}{.4pt}\\[2pt]{\small [W. \textsc{Olbers}, \textit{Sein Leben und seine Werke}, Bd. II, 2, S. 516—520.]}\\[-2pt]\rule{.65\textwidth}{.4pt}\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Die der nachfolgend wiedergegebenen Stelle unmittelbar vorangehenden Teile dieses Briefes sind Werke XI, 1, S. 20—22 abgedruckt.]}\endgroup]\,Die im November v[origen] J[ahres] von hiesiger Societät aufgegebene Preisfrage[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{Siehe Göttingische Gelehrte Anzeigen 189. Stück vom 24. November 1828, S. 1886—7; der dort befindliche Text der »Preisfrage für den November 1829 von der mathematischen Classe« stimmt wörtlich mit dem Werke XI, 1, S. 168 abgedruckten Wortlaut der für November 1831 gestellten Aufgabe überein.]}\endgroup] ist von \textsc{Harding}. Allerdings war an ihm die Reihe; allein so wie er seit seiner Aufnahme in die Societät sich nie als Mitglied gerirt hat, so war er auch, so oft sonst die Reihe, Preisfragen vorzuschlagen, an ihm gewesen wäre, von der Zumuthung frei geblieben. Allein diesmahl bestand \textsc{Blumenbach} darauf, und da H[\textsc{arding}] sich dadurch in grosse Verlegenheit gesetzt fand, u[nd] mich dringend bat, ihm Fragen anzugeben, so habe ich ihm bloss solche an die Hand geben können, die von seinen eignen Beschäftigungen nicht zu entfernt zu liegen schienen. Auch hat er das Verdienst der Einkleidung ganz allein. Es ist mir jetzt lieb, dass es so gekommen ist; wäre es mir wieder zugeschoben, so hätte ich unter andern gerade die Fragen der Capillaraction betreffend mit vorgeschlagen, zu deren eigner Bearbeitung ich nun freie Hände behalten habe. Die Reihe des Aufgebens wird nun erst 1831 an mich kommen, wenn ich nicht früher dahin abberufen werde, wo höhere Fragen gelöset werden.

\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\clearpage\SourceLeaf{233}\HistoricalHead{224}{L}{VARIA.}
\begin{center}[3.]\end{center}
[Der Text der Aufgabe, auf deren Beantwortung für den November 1831 der »Hauptpreis« gesetzt war, und das Urteil über die eingegangenen beiden Bewerbungsschriften ist abgedruckt Werke XI,\,1, S. 168—170.]

\bigskip\Needspace{13\baselineskip}
\begin{center}[4.]\end{center}
\begin{center}\textsc{Gauss} an W. v. \textsc{Struve} (Pulkowa).\quad Göttingen, 14. August 1843.\end{center}
\noindent\hspace*{9em}Hochverehrter Freund,\par
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
Der Umstand, dass Sie von einer Anzahl junger rüstiger unterrichteter und geschickter Astronomen umgeben sind, veranlasst mich, noch einen Gegenstand vertraulich gegen Sie zu berühren. Die Preisfragen, welche die gelehrten Gesellschaften aufgeben, besonders aus den exacten Wissenschaften, finden nicht oft eine genügende Beantwortung, häufig gar keine. Auch bei unserer Societät ist dies oft der Fall gewesen[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{In der Handschrift steht »gegeben«.]}\endgroup]. Die Preise sind in der That nicht erheblich genug, als dass \textls[120]{sie} zur Unternehmung einer viel Arbeit kostenden Untersuchung sonderlich anreizen könnten, zu der man nicht schon \textls[120]{vorher}, ehe sie zur Preisfrage gestellt war, sich hingezogen fühlte. Wo aber eine solche specielle Hinneigung zu einer bestimmten Untersuchung sich schon vorher vorfindet, kann wohl eine Preisaufgabe den Ausschlag geben.

Es würde mir sehr angenehm sein, wenn auf diese Weise die von der mathem[atischen] Classe der hiesigen Societät in Kurzem zu stellende Preisfrage irgend eine der Astronomie wichtige Arbeit befördern könnte. Sollten Sie mir also einen oder einige passende Gegenstände vorschlagen können, von denen Sie Ursache hätten anzunehmen, dass einer Ihrer jüngern Astronomen sie mit Liebe zu bearbeiten geneigt wäre, so würde ich solche bei den der Societät demnächst zu machenden Vorschlägen mit Vergnügen berücksichtigen. Es versteht sich von selbst, dass Sie mir bloss die Sujets, nicht aber die Astronomen nennen, von denen Sie praesumiren, dass sie sich einlassen würden. Doch möchte ich wünschen, Ihre etwaigen Winke \textls[120]{bald} zu erhalten.\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .
\clearpage\SourceLeaf{234}\HistoricalHead{225}{R}{PREISAUFGABEN, GES. D. WISSENSCH.}\HistoricalFoot{XII.}{29}
Genehmigen Sie die Bezeugung der unwandelbaren freundschaftlichen Ergebenheit

\indent Göttingen, 14. August 1843.\hfill Ihres C. F. \textsc{Gauss}.\hspace*{2em}

\bigskip\bigskip
\begin{center}[5.]\end{center}

\indent\hspace*{4em}November 1843.

1) Die Lehre von dem Gleichgewicht und den schwingenden Bewegungen schwimmender Körper sind zwar von Geometern ersten Ranges so ausgebildet, dass in mathematischer Beziehung wenig zu wünschen übrig bleibt: aber die feinern theoretischen Untersuchungen sind bisher für die Ausübung wenig fruchtbar gewesen. Zur Vermittlung einer engern Verbindung zwischen Theorie und Praxis würden zunächst Methoden wünschenswerth sein, nach welchen für die einfachen Oscillationen schwimmender Körper von kleinen und grossen Dimensionen die Dauer und die Weite der Schwingungen durch Versuche mit einer ähnlichen Schärfe bestimmt werden könnten, wie für andere Arten von Schwingungen erreichbar ist. Die königl. Societät stellt daher als Gegenstand einer Preisfrage, die Angabe dazu dienlicher Methoden, die Bewährung ihrer Brauchbarkeit durch angemessen sorgfältige und zahlreiche Versuche, namentlich auch an Schiffen in stillem Wasser, verbunden mit der Entwicklung der Art, wie solche Versuche zur genauern Bestimmung derjenigen Umstände benutzt werden können, von welchen die Stabilität schwimmender Körper abhängt.

2) Unter den Methoden, den genäherten Werth eines einfachen Integrals zwischen gegebenen Grenzwerthen der Veränderlichen zu bestimmen, oder was dasselbe ist, eine krummlinige Figur zu quadriren, zeichnen sich durch Bequemlichkeit und Schärfe besonders zwei aus: die vermittelst der sogenannten \textsc{Cotes}ischen Quadraturcoefficienten, und die ihr verwandte, im dritten Bande der Commentationes recentiores der königl. Societät entwickelte[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textit{Methodus nova integralium valores per approximationem inveniendi,} Werke IV, S. 163---196.]}\endgroup]. Es wird verlangt, für die genäherte Bestimmung \textls[120]{doppelter} Integrale, oder für die Cubatur, Methoden anzugeben, welche jenen analog sind[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Anscheinend wurde keine von diesen beiden Aufgaben gewählt.]}\endgroup].
\clearpage\SourceLeaf{235}\HistoricalHead{226}{L}{VARIA.}
\begin{center}[6.]\end{center}
\noindent\hspace*{4\parindent}[Für November 1855.]

[1)] Obgleich wir über den Einfluss der Temperatur auf die Elasticität fester Körper einige auf Schallschwingungen beruhende Versuche besitzen, so bleibt hier doch ein weites Feld für die Forschungen übrig. Die königl. Societät wünscht daher, dass dieser Gegenstand auch auf andern Wegen sorgfältig bearbeitet werde, namentlich bei festen Körpern im Zustande der Biegung und der Torsion durch Methoden, welche die Veränderungen der Elasticitätscoefficienten bei veränderten Temperaturen mit grosser Schärfe erkennen lassen. Die Versuche sollen nicht über den Zust\(\llcorner\)and\(\lrcorner\) der vollk\(\llcorner\)ommenen\(\lrcorner\) Elastic\(\llcorner\)ität\(\lrcorner\) hinausgehen, allein sie müssen zahlreich und mannigfaltig genug sein, dass über das gleichmässige Fortschreiten der Werthe des Elasticitätscoefficienten mit der Temperatur, und über den Grad der Zuverlässigkeit der Resultate mit Bestimmtheit geurtheilt werden könne. Endlich wird gewünscht, dass ausser den einer vollkommenen Elasticität fähigen Metallen auch das Glas den geeigneten Versuchen unterworfen werde.

[2)] Die königl. Soc[ietät] wünscht neue Versuche über die Menge des von ebenen, gut polirten Flächen fester Körper und von der Oberfläche flüssiger, zurückgeworfenen Lichts, im gleichen über die Menge des durch durchsichtige Körper durchgehenden Lichts. Die Versuche haben sich auf unpolarisirtes Licht zu beschränken; es wird aber erwartet, dass sie mit derjenigen Sorgfalt, und in so grosser Mannigfaltigkeit (rücksichtlich der verschiedenen anzuwendenden Körper) und zahlreicher Wiederholung angestellt werden, wie gegenwärtig von allen Versuchen über quantitative, zu einem Abschluss zu bringende Verhältnisse gefordert werden.

\bigskip\bigskip
\begin{center}BEMERKUNGEN.\end{center}
{\small
Von den beiden vorstehenden Aufgaben, die \textsc{Gauss} für 1855 vorgeschlagen hatte, wurde die erste gewählt; siehe Nachrichten von der Georg-August-Universität und der königl. Gesellschaft der Wissenschaften zu Göttingen, 1854, Nr. 14, S. 207, wo der deutsche Text der Aufgabe, von dem obigen etwas abweichend, wie folgt lautet:

Für die nächsten Jahre sind von der Königlichen Gesellschaft der Wissenschaften folgende Preisfragen bestimmt:

\begin{center}Für den November 1855 von der mathematischen Classe:\end{center}
\begin{list}{}{\leftmargin=2.5em\rightmargin=0pt\itemindent=2.5em\topsep=0pt}\item[]
Obgleich wir über den Einfluss der Temperatur auf die Elasticität fester Körper einige auf Schallschwingungen beruhende Versuche besitzen, so bleibt hier doch noch ein weites Feld für die Forschung
\end{list}
}
\clearpage\SourceLeaf{236}\HistoricalHead{227}{R}{PREISAUFGABEN, GES. D. WISSENSCH.}\HistoricalFoot{}{29*}
\begin{quote}
\noindent übrig. Die Königliche Societät wünscht daher, dass dieser Gegenstand auch auf andern Wegen sorgfältig bearbeitet werde, namentlich bei festen Körpern im Zustande der Biegung und der Torsion, durch Anwendung von Methoden, welche die Veränderungen der Elasticität bei veränderten Temperaturen mit grosser Schärfe erkennen lassen. Die Versuche dürfen nicht über die Grenzen der Elasticität hinausgehen, müssen aber zahlreich und mannigfaltig genug sein, um über das gleichmässige Fortschreiten der Werthe des Elasticitätscoefficienten mit der Temperatur, und über den Grad der in den Resultaten erreichten Zuverlässigkeit ein bestimmtes Urtheil zu begründen. Es wird gewünscht, dass ausser den einer vollkommenen Elasticität fähigen Metallen auch das Glas den geeigneten Versuchen unterzogen werde.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\end{quote}

Die Preisaufgabe wurde gelöst von A. \textsc{Th. Kupffer}, dessen mit dem Preise gekrönte Arbeit unter dem Titel: \textit{Über den Einfluss der Wärme auf die elastische Kraft der festen Körper und insbesondere der Metalle} (lu le 3 déc. 1852) in den Mémoires de l'Académie de St. Pétersbourg, Sciences math. et phys. 6. Sér. t. VI, 1857, S. 399---494 erschienen ist. \textsc{Kupffer} hatte schon früher über diesen Gegenstand gearbeitet. So befindet sich eine Note \textit{Recherches expérimentales relatives à l'élasticité des métaux} par A. T. \textsc{Kupffer} (lu le 1 déc. 1848) aus dem t. VII, No. 19 des Bulletin de la Classe physico-mathém. der Petersburger Akademie im Nachlass von \textsc{Gauss} und dieser Note sind beigelegt 13 von \textsc{Gauss}' Hand geschriebene Kleinoktavseiten »Notate zu der Preisschrift«; auf der 14. Seite heisst es:
\begin{quote}
\large\noindent »\textsc{Kupf[f]ers} Endresultat: Die Nachwirkung nimmt immer mit der Temperaturerhöhung zu; nach vorübergehender Erhitzung findet sich gewöhnlich die Nachwirkung vermindert, wenn die Glühhitze nicht erreicht ist; sonst bei wenigen Metallen vermehrt«.
\end{quote}
\noindent Man vergl. auch den Werke XI, 1, S. 48 abgedruckten Brief von \textsc{Gauss} an \textsc{Olbers}.

\begin{flushright}\textsc{Schlesinger}.\end{flushright}
\clearpage\endgroup

%% ---- begin parts/varia_43_I_bessel_237.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{237}\NoSourceHead
\pdfbookmark[0]{43. Nachträge zu den gedruckten Briefwechseln.}{orig-div-varia_43_I_bessel_237-0}\hypertarget{orig-div-varia_43_I_bessel_237-0}{}\zlabel{orig-div-varia_43_I_bessel_237-0}\begin{center}\textbf{\large 43.\ \ Nachträge zu den gedruckten Briefwechseln.}\end{center}
\pdfbookmark[0]{I. Zum Briefwechsel Gauss-Bessel.}{orig-div-varia_43_I_bessel_237-1}\hypertarget{orig-div-varia_43_I_bessel_237-1}{}\zlabel{orig-div-varia_43_I_bessel_237-1}\begin{center}\textbf{I.\ \ Zum Briefwechsel Gauss-Bessel.}\end{center}
\begin{center}\textsc{Gauss} an \textsc{Bessel}.\quad Göttingen, 28. Oktober 1843.\end{center}
\indent\hspace*{2em}\textbf{Nr. 188a.}

. . . . . \textsc{Goldschmidt} hat eine ziemliche Anzahl Uranusrectascensionen vor u[nd] nach der letzten \Opposition{} beobachtet, die von den mir von \textsc{Rümcker} mitgetheilten, alle in einerlei Sinn, durchschnittlich \(0^{\prime\prime}20\) in Zeit abweichen. Da \textsc{Rümcker}, so viel ich weiss, einige Gehülfen hat, so wäre es möglich, dass in Hamburg \Uranus{} und \({}^{*}{}_{*}{}^{*}\)[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Die Zeichen bedeuten: Uranus und die Anschlusssterne.]}\endgroup] von \textls[120]{verschiedenen} Beobachtern beobachtet wären, woraus sich die Sache am leichtesten erklären liesse. Ich werde nun zwar deswegen Erkundigungen einziehen, würde Ihnen jedoch dankbar sein, wenn Sie mir auch die vielleicht in Königsberg gemachten Uranusbeobachtungen gütigst mittheilen wollten. . . . . . .

Bei Inspicirung der \textsc{Goldschmidt}schen Beobachtungen finde ich, dass unter den Zeitbestimmungs-Sternen zwei sind, die immer in einerlei Sinn von den andern abweichen, nämlich Sirius und Castor, wo die Beobachtung immer \textls[120]{grössere} Rectascensionen gibt, als \textsc{Enckes} \textit{Jahrbuch}. Werden Sie uns nicht auch bald mit einer neuen Edition der Rectascensionen der Fundamentalsterne beschenken?\hfill Der Ihrige\hspace*{2em}

\hspace*{\parindent}Göttingen, den 28. October 1843.\hfill C. F. \textsc{Gauss}.

\bigskip
\begin{center}\small BEMERKUNG.\end{center}
{\small Die vorstehend wiedergegebene Briefstelle entstammt einer Handschrift, die Ende Mai 1927 als »Briefausschnitt« von einer Berliner Auktionsfirma angezeigt und durch einen Privatsammler erworben wurde. Dieser, H. v. \textsc{Socher} in Berlin, hatte die Freundlichkeit, dem \textsc{Gauss}archiv eine photographische Nachbildung der Handschrift zu überlassen. --- Der Brief, aus dem dieses Bruchstück herrührt, fehlt in der von der Preuss. Akademie der Wissenschaften veranstalteten Ausgabe des \textit{Briefwechsel zwischen Gauss und Bessel} (Berlin 1880) auf S. 559, wo er zwischen den Nummern 188 und 189 seinen Platz haben sollte.\par}
\hfill{\small\textsc{Schlesinger}.}

\begin{center}\rule{8em}{0.4pt}\end{center}
\clearpage\endgroup

%% ---- begin parts/varia_43_II_bolyai_238_242.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{238}\NoSourceHead
\pdfbookmark[0]{II. Zum Briefwechsel Gauss-Wolfgang Bolyai.}{orig-div-varia_43_II_bolyai_238_242-0}\hypertarget{orig-div-varia_43_II_bolyai_238_242-0}{}\zlabel{orig-div-varia_43_II_bolyai_238_242-0}\begin{center}\textbf{II. Zum Briefwechsel Gauss-Wolfgang Bolyai.}\end{center}

\begin{center}[1.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Bolyai}.\quad Göttingen, 18. Juli 1798.\end{center}

\hspace*{3.5em}Nr. II\,a.

Deinen Äusserungen nach scheinst Du die physikalische Gesellschaft für etwas Orden-artiges zu halten, für eine Sache, womit nichts zu thun zu haben Du Dich bei Deiner Immatrikulation verbindlich gemacht hast. Ob ich gleich von dieser Gesellschaft weder gutes noch Böses weiss, so bin ich doch überzeugt, dass das nicht der Fall ist, und dass Du ohne Bedenken dieselbe frequentiren kannst. Ich weiss, das \textsc{Fulda} (von welchem ich einige mal bei Dir mit \textsc{Eichhorn} sprach) und der nicht bloss ein Mensch von gutem Kopf u[nd] vielen Kenntnissen, sondern auch gutem Herzen war, Mitglied derselben war: auch glaube ich ist der \textsc{Persoon} darin. Der einzige Grund, weswegen Du Bedenken tragen könntest, wäre also, dass es Dich vielleicht an Zeit u[nd] Geld mehr kosten würde, als die Sache werth wäre, denn ich muss freilich gestehen, dass ich glaube, dass die Physik von allen Wissenschaften gerade die ist, die von einer solchen Verbindung junger Leute am wenigsten gewinnen könne. Indess Geldausgaben, wenn es überall welche gibt, woran ich zweifle, da zu der Versamml[un]g kein besonderer Saal gemietet ist, können höchstens sehr unerheblich sein und Zeitaufwand gleichfalls, da Du als \textls[120]{extraordinäres} Mitglied nicht verpflichtet sein wirst, an \textls[120]{jeder} Zusammenkunft Theil zu nehmen oder zu bestimmten Zeiten Aufsätze mit beizutragen. Ich sollte denken, dass Du wenigstens manche literarische Neuigkeit da erfahren könntest, u[nd] ich rathe also, gleich der heutigen Zusammenkunft beizuwohnen.

Wenn du kannst, so sei um 2 Uhr zu Hause. Ich habe eben einen Brief von \textsc{Zimmermann} u[nd] zugleich einen Korrekturbogen, weswegen ich auch
\clearpage\SourceLeaf{239}\HistoricalHead{230}{L}{VARIA.}
\noindent noch auf die Bibliothek muss, u[nd] einen Brief, den ich an \textsc{Kaestner} abgeben soll. Ich habe daher von heute Nachmittag höchstens eine halbe Stunde zu meiner Disposition. Den \textit{Telemac} habe ich nicht.

\noindent\hfill\textsc{Gauss}.\hspace*{2em}

\bigskip\Needspace{13\baselineskip}
\begin{center}[2.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Bolyai}.\quad Göttingen, ohne Datum.\end{center}
\noindent\hspace*{4em}Nr. IIb.
\begin{center}Lieber \textsc{Bolyai}\end{center}
Ich machte den dummen Streich, das Couvert zu erbrechen, ehe ich wusste, was ich damit machen sollte. Ich schliesse also ein andres Couvert mit der verlangten Aufschrift bei, worin du den Brief legen kannst.

\noindent\hfill\textsc{Gauss}.\hspace*{2em}

P. S. Das Couvert, das ich machen wollte. ist zu klein ausgefallen, ich schicke dir gleich ein anderes, weil ich deine Antwort nicht zu lange aufhalten will.

\bigskip\Needspace{13\baselineskip}
\begin{center}[3.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Bolyai}.\quad Braunschweig, 11. März 1799.\end{center}
\noindent\hspace*{4em}Nr. VIIIa.

Was \textsc{Stoikowitsch} Dir von \textsc{Negenborn} gesagt hat, ist nur halb wahr, nemlich:

1) Schickt \textsc{Negenborn} keine Mumme[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Eine Art Bier, das in Braunschweig gebraut wird.]}\endgroup] weg, ohne vorher die Bezahlung bekommen zu haben.

2) Kann er nicht immer versprechen, sie binnen 8 Tagen nach G[öttingen] zu liefern, sondern es kann zuweilen länger als 14 Tage dauern.

Das ist gerade der gegenwärtige Fall. Es fährt nur \textls[120]{Ein} Fuhrmann regelmässig nach Göttingen und dieser war gerade an dem Tage von hier abgefahren, als ich \textsc{Negenborn} deinen Brief übergab.

Wie man in dem Hause, wo der Fuhrmann einkehrt, sagt, soll er künf-
\clearpage\SourceLeaf{240}\HistoricalHead{231}{R}{GAUSS AN BOLYAI.}
\noindent tigen Sonntag, d[en] 17-ten wieder kommen u[nd] den 19-ten wieder abfahren: allein ich weiss aus eigener Erfahr[un]g, dass man sich auf dergleichen Bestimmungen niemals verlassen kann. Da es also sein könnte, dass du die Mumme erst nach Ostern bekommen könntest, so weiss ich nicht, ob es dann nicht schon zu spät sein würde.

Du wirst also am besten thun (wenn Du anders alsdann noch welche haben willst), wenn Du Dich selbst nach dem Fuhrmann dort erkundigst (er heisst \textsc{Salge}, aus Steinlage u[nd] logirt in \textsc{Michaelis} Hause gegen der Jacobi-Kirche über, nicht weit von der Post, oder wenn er da nicht logiren sollte\SourceUncertain{.}{,} wirst Du doch in diesem Hause sein Logis leicht erfahren können\SourceUncertain{)}{]}, wenn er wieder von Cassel zurückkommt, und selbst mit ihm sprichst (das musst Du aber gleich thun, wenn Du diesen Brief bekommst, nemlich diesen Dienstag). Wenn er Dir dann verspricht, früh genug für dich von Braunsch[weig] nach Gött[ingen] zurückzukommen, u[nd Du] die Mumme hab[en] willst, so gibt es drei Wege:

1) Du gibst das Geld dem Fuhrman \textsc{Salge} im Voraus.

2) Du machst mit \textsc{Salge} aus, dass er hier bezahlt u[nd] Du ihm bei Überliefer[un]g das Geld wiedergibst, oder

3) Du schreibst mir, dass \textls[120]{ich} es hier bezahlen soll.

Übrigens beträgt das Geld für Mumme u[nd] Fass 2 Thaler 2 gg (Zwei Thaler, zwei Gutegroschen), ausserdem muss[t] Du noch die Fracht beza[h]len, die auch wol einen halben Thaler oder einen Guld[en] betragen könnte. --- (Auf der Post es zu schicken ist aus mehrer[n] Gründen nicht thunlich, das Porto würde vielleicht über 2 T. kommen u[nd] Du riskirtest in ungleich höherm Grade, dass das Fass verunglückte).

Grüsse mein[e] Bekannte.\hfill G.\hspace*{2em}

In grosser Eile.

\bigskip\Needspace{8\baselineskip}
\begin{center}[4.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Bolyai}.\quad Braunschweig, 5. April 1799.\end{center}
\indent\hspace*{4em}Nr. IX\,a.\hfill Braunschweig, d[en] 5-ten April 1799.\hspace*{2em}

Ich bitte dich, gleich nach Empfang dieses zu dem Kaufmann \textsc{Knieriem} in Göttingen zu gehen, ihm \textls[120]{zwanzig Gute Groschen} auszuzahlen und ihm
\clearpage\SourceLeaf{241}\HistoricalHead{232}{L}{VARIA.}
\noindent zu sagen, dass er dafür \textls[120]{mit der nächsten fahrenden Post} (also den Sonntag) an den H[er]r[n] Hofrath v. \textsc{Zimmermann} hieselbst die \textls[120]{Farbe zum Reinigen des Leders nebst zugehöriger Bürste} zu schicken. Ich brauche Dir bloss zu sagen, dass Du dadurch dem Hofrath Z[\textsc{immermann}] und eo ipso mir einen sehr grossen Gefallen thust; er würde das Geld gleich selbst schicken, wenn reitende Posten Geld annähmen, und wartete er bis zur nächsten fahrenden, so bekäme er die Farbe 8 Tage später.

Die 20 gg. wird dir \textsc{Ide}, der schon künftige Woche zurückreiset, wieder mitbringen. Ich würde Dir jetzt mehr schreiben, wenn nicht die Post gleich abginge u[nd] ich hoffte, Deinem Versprechen gemäss Dich recht bald zu sehen.\hfill\textsc{Gauss}.\hspace*{2em}

Empfiel mich bei \textsc{Seyffer} u[nd] danke ihm in meinem Namen für die Bekanntschaft des H[er]r[n] \textsc{Lieb}.

\bigskip\bigskip
\begin{small}
\begin{center}BEMERKUNGEN.\end{center}
\textsc{Wolfgang Bolyai} schreibt in einem an W. \textsc{Sartorius von Waltershausen} am 13. Juli 1855 gerichteten Briefe (siehe \textit{Briefwechsel zwischen C. F. Gauss und Wolfgang Bolyai}, herausgegeben von \textsc{Franz Schmidt} und \textsc{Paul Stäckel}, Leipzig 1899, S. 147—155) in bezug auf die Briefe, die er (\textsc{Bolyai}) von \textsc{Gauss} empfangen hatte (a. a. O., S. 153) das folgende:
\begin{list}{}{\leftmargin=2.5em\rightmargin=0pt\listparindent=4em\itemindent=4em\parsep=0pt}
\item[] »Das hiemit geschickte ist:

\noindent.\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .

5. Seine Briefe; ausgenommen die blos comissionell, nichts interessantes enthalten und einen interessanten [vom 6. März 1832], den ich dazumal meinem Sohne [\textsc{Johann Bolyai}] hingab, welcher jetzt zur Sauerbrunnenkur abwesend ist. . . . Den Brief gab ich dazumal meinem Sohne . . . . weil er zugleich seines Werkes Recension enthielt, welches ich als eine \textit{Appendix} des ersten Bandes meines \textit{Tentamen}\,[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\footnotetext{Das \textit{Tentamen juventutem studiosam in elementa matheseos . . . . introducendi} erschien anonym zuerst 1832, dann in zweiter Ausgabe 1897—1904; eine Auswahl in deutscher Übersetzung gibt P. \textsc{Stäckel} im II. Teil seines Werks über die beiden \textsc{Bolyai} (Leipzig 1913), ebenda findet sich auch eine zum grossen Teil von \textsc{Johann Bolyai} selbst herrührende deutsche Fassung seiner im Text erwähnten \textit{Appendix scientiam spatii absolute veram exhibens}.}\endgroup] drucken liess.«
\end{list}
\noindent Und in dem Briefe an denselben Empfänger vom 26. August 1855 schreibt W. \textsc{Bolyai} (a. a. O. S. 158):
\begin{list}{}{\leftmargin=2.5em\rightmargin=0pt\listparindent=0pt\itemindent=-1em\parsep=0pt}
\item[] »Mein Sohn (vom Bade zurückgekommen) hat den Brief [vom 6. März 1832] abgeschrieben und die Copie schicke ich hiemit — der Brief ohngefähr von 1802 oder 1803 könnte in obiger Hinsicht\,[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\footnotetext{Es handelt sich um die Geschichte der Entdeckung der Methode der kleinsten Quadrate (vergl. Werke VIII, S. 136—141 und X, 1, S. 373—374 und 380).}\endgroup] Bescheid geben, aber er ist nebst vielem andern bey dem barbarischen Einsturz [1848] verbrannt, kaum habe ich das übrige retten können.«
\end{list}
\end{small}
\clearpage\SourceLeaf{242}\HistoricalHead{233}{R}{GAUSS AN BOLYAI.}\HistoricalFoot{XII.}{30}
Die von \textsc{Bolyai} zurückbehaltenen »comissionellen« Briefe und auch die Urschrift des Briefes vom 6. März 1832 haben sich im Nachlasse des 1905 verstorbenen Professors am reformierten Kollegium zu Klausenburg (Siebenbürgen) \textsc{Samuel Szabó} gefunden, der sie wahrscheinlich nach dem Tode von \textsc{Johann Bolyai} (1860) in Verwahrung genommen hatte. Sie wurden von \textsc{Peter Szabó} (dem Sohne \textsc{Samuels}) zuerst im 25. Bande des »Mathematikai es Természettudományi Értesitö« (Budapest 1907, S. 326---338) und dann im 25. Bande der »Mathematischen und Naturwissenschaftlichen Berichte aus Ungarn« \SourceUncertain{1909}{1908}, S. 226---240 veröffentlicht; eine photographische Nachbildung des Briefes vom 6. März 1832 liegt diesen Veröffentlichungen bei. Im Bande VIII der Werke ist S. 220---224 der auf die \textit{Appendix} bezügliche Teil des letztgenannten Briefes nach der von \textsc{Johann Bolyai} 1855 angefertigten Abschrift (die auch dem Abdruck im \textit{Briefwechsel} zugrunde lag) wiedergegeben; die Vergleichung mit der Urschrift gibt als einzige bemerkenswerte Abweichung, dass es S. 223 von Bd. VIII im »VII. Lehrsatz« heissen muss »Der Flächeninhalt eines Dreiecks \textit{Z}«. In den \textit{Bemerkungen} \textsc{Stackels}, a. a. O. S. 225, wäre also der vorletzte Absatz zu berichtigen, auch muss es ebenda im dritten Absatz (Zeile 10 des Textes) statt »Maros-Vásárhely« heissen »Hermannstadt«.

Die Stellen, wo die wiederaufgefundenen Briefe in den \textit{Briefwechsel} einzureihen wären, sind die folgenden: 1. und wahrscheinlich auch 2. hinter S. 4, zwischen den Briefen II. und III.; 3. hinter S. 17, zwischen den Briefen VIII. und IX.; 4. hinter S. 18, zwischen den Briefen IX. und X. --- Die Datierung des Briefes [1.] ergibt sich aus der (bei \textsc{Peter Szabó} a. a. O., S. 232 abgedruckten) Einladung der Physikalischen Gesellschaft an W. \textsc{Bolyai}, in der es heisst: »Die nächste Versammlung ist kommenden Mittewochen d. 18. Jul.«.

Die Handschriften hat P. \textsc{Szabó} im Jahre 1909 dem \textsc{Gauss}archiv zum Geschenk gemacht, so dass dieses jetzt den gesamten Briefwechsel zwischen \textsc{Gauss} und W. \textsc{Bolyai} --- mit Ausnahme des 1848 vernichteten Briefes von \textsc{Gauss} (siehe oben) --- besitzt.

\begin{flushright}\textsc{Schlesinger}.\end{flushright}

\vspace{6\baselineskip}
\begin{center}\rule{8em}{0.4pt}\end{center}
\clearpage\endgroup

%% ---- begin parts/varia_43_III_olbers_243_264.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{243}\NoSourceHead
\pdfbookmark[0]{III. Zum Briefwechsel Gauss-Olbers.}{orig-div-varia_43_III_olbers_243_264-0}\hypertarget{orig-div-varia_43_III_olbers_243_264-0}{}\zlabel{orig-div-varia_43_III_olbers_243_264-0}\begin{center}\textbf{III. Zum Briefwechsel Gauss-Olbers.}\end{center}
\begin{center}[1.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Olbers}.\quad Göttingen\SourceUncertain{,}{.} 12. März 1811.\end{center}
\begin{center}{\cyrillicfont\bfseries [ЖУРНАЛ ЧИСТОГО И ПРИКЛАДНОГО ЗНАНИЯ, ОТДЕЛ ФИЗИКО-МАТЕМАТИЧЕСКИХ И ТЕХНИЧЕСКИХ НАУК, ТОМ \GaussLatin{I}-ВЫПУСК \GaussLatin{I},}\\{\small\bfseries Odessa 1921, S. 3, 4.]}\end{center}
\bigskip
\noindent\hspace*{4\parindent}Nr. 239a.\hfill Göttingen, d. 12. März 1811.

Ich bin Ihnen, mein theuerster und verehrtester Freund, noch für Ihre zwei letzten lieben Briefe und für Ihr Memoire über die Cometen den verbindlichsten Dank schuldig und ich kann die Gelegenheit der Abreise Ihres H[er]rn Sohnes nicht vorbeigehen lassen\SourceUncertain{,}{.} ohne mich an Ihr freundschaftliches Andenken zurückzurufen. Welchen lebhaften Antheil ich an dem Ereignisse, das das Schicksal von Br[emen] bestimmt hat, genommen habe, brauche ich Ihnen nicht zu sagen: ich habe selbst gesehen, wie glücklich Sie sich in Ihrer bisherigen Verfassung fühlten, und kann es lebhaft denken, mit welchen Empfindungen Sie diese Katastrophe erfahren. Möchte der wunderbare Lauf der Weltbegebenheiten in Zukunft von andern Seiten Ersatz dafür darbieten können.

Von meinen Untersuchungen über die Störungen der Pallas werden Sie in unsern gel[ehrten] Anz[eigen\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textbf{Siehe Werke VI, S. 61---64, 322---324.]}}\endgroup] und im Januarhefte der M[onatlichen] C[orrespondenz\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{\textbf{Siehe Werke VI, S. 325, \textsc{Gauss} an \textsc{von Lindenau}.]}}\endgroup] gelesen haben. Mit der allgemeinen Theorie habe ich einen kleinen Anfang gemacht; aber es ist abschreckend, wie wenig dies noch gegen das Ganze ist. Sehr fleissig bin ich freilich noch nicht daran gewesen; aber wenn ich \textls[120]{nur eben so} fortführe und dann dem angefangenen Plane nach mich ausdehnte, so
\clearpage\SourceLeaf{244}\HistoricalHead{235}{R}{GAUSS AN \SourceUncertain{OLBERS}{ÒLBERS}.}\HistoricalFoot{}{30*}
\noindent würden leicht zwei Jahre bis zur Vollendung erforderlich sein können. Vielleicht liesse sich aber in der Folge, wenn die Resultate sich erst mehr übersehen lassen, vieles streichen. Auf alle Fälle denke ich meine Arbeit soweit fortzuführen, dass ich die allgemeine Theorie der Störungen der mittlern Bewegung aufstellen, und eben dadurch dann die wirkliche mittlere Bewegung mit grosser Schärfe angeben, also vielleicht entscheiden kann, ob sie grösser oder kleiner ist, als die der Ceres. Meine Methode hat, wie ich Ihnen schon gesagt habe, das Besondere, dass man nicht wohl einzelne Resultate (über Säcularänderungen z. B.) geben kann, ohne die ganze Theorie, oder doch einen grossen Theil derselben entwickelt zu haben: ich kann ungefähr ein Drittel derselben als vollendet ansehen, ehe ich es dahin bringe die mittlere Bewegung angeben zu können. Aber \textls[120]{gewiss} bin ich, auf dem gewählten Wege alle nur irgend merkliche Gleichungen, die von der ersten Potenz der störenden Masse abhängen, zu erhalten: ich fürchte aber, dass auch die Quadrate derselben, wenigstens beim \Jupiter, noch beträchtliche Gleichungen gäben, die schwer zu finden sein werden. 4\,000\,000 Ziffern mögen wohl geschrieben werden müssen, ehe die Arbeit vollendet ist.

Haben sie die Bedeckung von \(\alpha\) Tauri am 1. März beobachtet? Ich nur den Austritt, aber die Bedeckung von o Leonis am 7. März vollständig[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Werke XI, 1, S. 272.]}\endgroup].
\begin{center}
\begin{tabular}{@{}l l r r r r c l@{}}
1811 & März & 1 & \(9^{\mathrm{h}}\) & \(47'\) & \(16\overset{\prime\prime}{,}4\) & M.\,Z. & Austritt \(\alpha\) Tauri\\
 & & 7 & 11 & 42 & 43,8 & .\ \ . & Eintritt o Leonis\\
 & & » & 12 & 52 & 58,2 & .\ \ . & Austritt .\ .\ .\ .\ .
\end{tabular}
\end{center}

Die Connaissance des tems 1812 ist mir noch nicht zu Gesichte gekommen. Haben Sie sie schon? Wie ich höre soll Hr. \textsc{Delambre} meine \textit{Theoria} darin angegriffen haben.

Ich habe in diesem Winter ein Paar geschickte und fleissige junge Leute zu Zuhörern gehabt, besonders einen Hamburger Namens \textsc{Gerling}, den ich wohl der Astronomie erhalten zu sehen wünschte. Ein \textsc{Bessel} ist er freilich nicht, die sind selten, aber ein geschickter und brauchbarer Mann kann er werden.

Die Nothwendigkeit, zur Zeitbestimmung oft correspondirende Sonnenhöhen zu nehmen, hat mich schon vor längerer Zeit zur Berechnung einer besondern Hülfstafel veranlasst, da die gewöhnlichen Tafeln mit doppelten
\clearpage\SourceLeaf{245}\HistoricalHead{236}{L}{VARIA.}
\noindent Eingängen sehr beschwerlich sind. H[er]rn \textsc{von Zachs} Tafeln gefallen mir nicht; seine beiden Hülfswinkel, die gar keine Bedeutung haben, sind ohne alle Noth herbeigezogen. Nach meiner Tafel rechnet man sehr bequem, wenn man eine Ephemeride für das Jahr hat\ \ Ich habe sie jetzt durch H[er]rn \textsc{Gerling} mit mehr Detail neu berechnen lassen und an H[er]rn \textsc{von Lindenau} geschickt. Letztern erwarte ich in Kurzem hier zu einem Besuch. Er wird mir ein Stativ für den Sextanten mitbringen, welches ich im Winter habe machen lassen.

Von der Pal[l]as und Ceres habe ich ganz gute Beob[achtungen]. Für die \Opposition{} [der] Vesta hat H[er]r \textsc{von Lindenau} auch schon beobachtet, wie er schreibt, aber die Juno nicht finden können.

Mit \textsc{Bessels} Promotion geht es doch vielleicht noch nach Wunsch.

Leben Sie wohl, theurer \textsc{Olbers}, und erfreuen Sie bald wieder mit einem Briefe
\begin{flushright}Ihren C. F. G.\hspace*{2em}\end{flushright}

\bigskip\Needspace{13\baselineskip}
\begin{center}[2.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Olbers}.\quad Göttingen, 20. März 1812.\end{center}
\noindent\hspace*{3em}Nr. 256a.\hfill Göttingen März 20, 1812.\par
\indent Ich kann Ihren Sohn, \SourceUncertain{theuerster}{theuerstar} Freund, nicht abreisen lassen, ohne Ihnen meine Theilnahme an Ihrer Freude \SourceUncertain{auszudrücken,}{auszudrücken.} die Ihnen seine Rückkehr und seine vielseitige Ausbildung machen muss: allgemein wird hier der Abgang dieses liebenswürdigen Jünglings bedauert werden. Ihnen danke ich zugleich für Ihren letzten gütigen Brief, wodurch Sie mir eine grosse Freude gemacht haben. Da Sie noch immer unsre gel[ehrten] Anz[eigen] nicht erhalten, so schicke ich Ihnen hier ein Paar Blätter \SourceUncertain{davon,}{davon.} zugleich einen Abdruck der Abhandlung über die Pallas[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textit{Disquisitio de elementis ellipticis Palladis} etc., Werke VI, S. 1---24.]}\endgroup], die ich bei Ihrem zu flüchtigen Hiersein Ihnen zu überreichen bloss vergessen haben muss: ich hatte in der That geglaubt, sie Ihnen damals gegeben zu haben, und sehe nur aus der Anführung des Auszuges in der M[onatlichen] C[orrespondenz], dass diess nicht der Fall gewesen ist. Die Abhandlung über die Transsc[endenten] Functionen[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{\textit{Disquisitiones generales circa seriem} etc., Werke III, S. 123---162.]}\endgroup] ist noch nicht abge-
\clearpage\SourceLeaf{246}\HistoricalHead{237}{R}{GAUSS AN OLBERS.}
\noindent druckt: die Tafel für \(\log\Pi z\) und für \(\Psi z\) ist mit grösster Sorgfalt, jene auf 20 Decimalen von mir\SourceUncertain{,}{.} diese auf 18 Decimalen von H[er]rn \textsc{Nicolai} unter meiner Leitung berechnet, und beide gehen, nicht wie in den gel[ehrten] Anz[eigen\,\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Werke III, S. 197—202; daselbst S. 202 ist der im weiteren Brieftext gerügte Druckfehler berichtigt.]}\endgroup] durch einen Druckfehler steht, von \(z=1\) bis \(z=2\)\SourceUncertain{,}{.} sondern von \(z=0\) bis \(z=1\). Die Rechnungen waren schon meistens vollendet, als ich durch einen Brief von unserm \textsc{Bessel} erfuhr, dass auch er eine ähnliche Tafel für \(\log\frac{\Pi z}{\sqrt{\pi}}\) berechnet habe, obwol nur auf 10 Decimalen; die grössere Ausdehnung der meinigen und der Wunsch, zugleich H[er]rn \textsc{Nicolais} Tafel abdrucken zu lassen, bestimmten mich, unsre Tafeln nicht zu unterdrücken. Sobald der Druck vollendet ist, werde ich bei erster Gelegenheit das Vergnügen haben, Ihnen ein Exemplar zu übersenden.

Seit der Vollendung dieser Arbeit habe ich mich wieder an die Störungen der Pallas gemacht und darin bereits grosse Fortschritte gethan. Ich habe Ihnen bereits gemeldet, dass ich vor einem halben Jahre zwei Elemente, nemlich Neigung und Knotenlänge abgethan, und dafür zusammen einige 80 Gleichungen[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Vergl. Werke VII, S. 518—524.]}\endgroup] gefunden hatte: seitdem habe ich wieder zwei Elemente vollendet, die mittlere Distanz und die Excentricität\SourceUncertain{,}{.} und bin mit dem Erfolg zufrieden; für jene habe ich 60, für diese 70 Gleichungen[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\endgroup]\SourceUncertain{,}{.} ohne die Säculargleichung der letztern, die sehr beträchtlich ist, und in einer jährlichen Abnahme des Winkels \(\varphi\) von \(11\overset{\prime\prime}{,}13\) besteht. Besonders die Untersuchungen über die mittlere Distanz haben mir schon einige sehr merkwürdige Resultate geliefert. Ich finde den mittlern Werth, \(\log\cdot\cdot=0{,}4426282\). Ich halte es also 1) für entschieden, dass die mittlere Bewegung der Pallas langsamer ist, als die der Ceres. Zweitens wird eine grosse Gleichung von etwa \(50'\) Statt haben, die von \(5\Jupiter-2\Pallas\) abhängt, und deren Periode etwa 82 Jahr ist[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\endgroup]. Drittens ist die 7fache mittlere Bewegung der Pallas der 18fachen des Jupiter fast genau gleich. Es muss daher also \textls[120]{entweder} eine ungeheure Gleichung, von \(7\Pallas-18\Jupiter\) abhängig, entstehen, \textls[120]{oder} beide werden vollkommen gleich sein[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{Vergl. Werke VII, S. 421 und 557.]}\endgroup]. Ich halte das letztere für \textls[120]{viel} wahrscheinlicher (ungefähr so, wie man ähnliche Phänomene an der Rotation des Mondes und an den Jupiterstrabanten
\clearpage\SourceLeaf{247}\HistoricalHead{238}{L}{VARIA.}
\noindent hat); allein entscheiden werde ich erst dann darüber können, wenn meine Arbeit noch einmal mit verbesserten Elementen in doppelter Ausdehnung ausgeführt ist. Diess letztere ist übrigens durchaus unerlässlich und ich werde daher meine bisherige Arbeit, die in 2 Monaten vollendet sein wird, wenn ich dabei bleiben kann, (um noch die Länge des Perihels und die Epoche hinzuzusetzen, welche Elemente noch weit mehr Arbeit machen, als die 4 bisher bearbeiteten Elemente) nicht an das Institut schicken: ob ich aber zu jener Wiederhohlung in doppelter Ausdehnung mich werde entschliessen können, weiss ich noch nicht, eine solche Arbeit[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Diese zweite Rechnung der Pallasstörungen hat \textsc{Gauss} tatsächlich ausgeführt; sie ist aus dem Nachlass Werke VII, S. 529—561 veröffentlicht.]}\endgroup] ist in der That ein grosses Opfer, wofür der ausgelobte Preis kein Ersatz[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Über den Pariser Preis vergl. Werke VII, S. 413, 415, 416, 419—420, 426, 427 (!), 433.]}\endgroup] ist, und zu dem man nur durch das Interesse an der Sache selbst aufgemuntert werden kann. Die Hülfe, die ich bei diesen Rechnungen von den H[e]rr[e]n \textsc{Nicolai}, \textsc{Gerling} und \textsc{Harding} haben kann, macht verhältnissmässig doch nur einen \textls[120]{sehr} kleinen Theil des Ganzen: ich habe diese Herren dazu gebraucht\SourceUncertain{,}{.} die numerischen Werthe der Störungen der 2 genannten Elemente für die 7 bisher beobachteten Oppositionen zu berechnen, und sie damit fast 14 Tage beschäftigt, hätte ich die von mir selbst gemachten Rechnungen unter sie vertheilen wollen, so würden sie bloss für die mehrgedachten Elemente jeder einiger Monate bedurft haben. Den geschicktesten, H[er]rn \textsc{Nicolai}\SourceUncertain{,}{.} entbehre ich auch jetzt ganz, da er auf 6 Wochen verreiset ist, so wie auch H[er]r \textsc{Wachter}, der sonst auch etwas helfen könnte; es bleibt mir also, da \textsc{Harding} so unsicher rechnet, dass ich doch selbst alles nachrechnen und 10 p[ro] C[ent] corrigiren muss, und ihn also zu Rechnungen, deren Theile nicht ganz unabhängig von einander sind, gar nicht brauchen kann, nur H[er]r \textsc{Gerling}, der zwar gut rechnet und willig ist, aber dem ich doch nur von Zeit zu Zeit solche mechanische, an sich nicht instructive Rechnungen zumuthen kann. Hätte ich ein Bureau von einem Dutzend solcher jungen Leute wie \textsc{Gerling} und \textsc{Nicolai}, über deren Zeit ich ganz disponiren könnte, so wollte ich mich anheischig machen, die sämmtlichen Störungsgleichungen der Pallas durch Jupiter, deren Zahl nahe an 400 betragen wird, binnen einem Viertel Jahre zu liefern.

Der geringe Unterschied zwischen der mittlern Bewegung der \Pallas{} und \Ceres{}
\clearpage\SourceLeaf{248}\HistoricalHead{239}{R}{GAUSS AN OLBERS.}
\noindent wird in den Bewegungen beider Planeten eine Störung hervorbringen, deren Periode etwa 2000 Jahre betragen wird; theoretisch betrachtet wird man, wenn ihre Werthe durch Beobachtungen nach 2000 Jahren ausgemittelt werden können, daraus die Massen der Pallas und Ceres bestimmen können; allein ob diess praktisch möglich sein wird, lasse ich noch dahingestellt sein, denn wenn die Massen dieser Planeten etwa nur \(\frac{1}{1000000}\) so gross wären wie die des \Jupiter, so würden die Gleichungen \textls[120]{vielleicht} kaum 1\(''\) betragen können\SourceUncertain{,}{.} allein, wie gesagt, ich müsste erst etwas genauere Überschläge machen, um darüber mit mehr Bestimmtheit sprechen zu können.

An unsrer Sternwarte wird jetzt wieder gebauet, die Mauern stehen beinahe und die Einschnitte sind fertig; der Architect denkt nachgerade an die Kuppel. Hier ist er nun in einer Verlegenheit, worüber ich Sie, theuerster Freund, um Ihren gütigen Rath bitte. Er weiss nemlich noch nicht, auf welche Weise der Verschluss des Spalts in dem Drehdache am zweckmässigsten zu bewerkstelligen sein wird. Ich habe an einen Schieber gedacht, der\vadjust{\medskip\noindent\begin{tikzpicture}[x=0.75cm,y=0.75cm,line width=0.5pt]
\draw (0.45,0) -- (0.45,2.45);
\draw (0.68,0) -- (0.68,2.35) -- (0.45,2.35);
\draw (4.55,0) -- (4.55,2.45);
\draw (4.32,0) -- (4.32,2.35) -- (4.55,2.35);
\draw (0.45,2.45) arc[start angle=180,end angle=0,x radius=2.05,y radius=1.27];
\draw (0.68,2.45) arc[start angle=180,end angle=0,x radius=1.82,y radius=1.10];
\draw[line width=2.2pt] (0.40,2.35) -- (0.45,2.45) arc[start angle=180,end angle=97,x radius=2.05,y radius=1.27];
\draw[->,>=stealth] (2.75,3.82) to[bend left=3] (3.45,3.78);
\end{tikzpicture}\medskip} sich seiner Länge nach bewegte. Wahrscheinlich haben Sie die Einrichtungen, die in dieser Hinsicht auf den Pariser Sternwarten sind, so wie die ganze Art\SourceUncertain{,}{.} die Kuppel zu drehen, besehen, und Sie verbinden uns daher sehr, wenn Sie uns Ihren Rath darüber mittheilen. Die Kuppel soll nicht halbkugelförmig werden, um wegen der Grösse des Durchmessers, (den ich gern um ein Drittel kleiner gewünscht hätte, wenn nicht schon die ganze ursprüngliche Einrichtung des Fundaments auf eine so grosse Kuppel berechnet gewesen wäre) das Gewicht wenigstens etwas zu vermindern. Sollte also meine Idee in Ansehung der Klappe ausführbar sein, so dürfte der Bogen der Kuppel nicht elliptisch, sondern müsste ein Kreissegment sein.

Noch einmal auf die Pallas zurückzukommen: ich bin äusserst begierig zu sehen, wie die Ephemeride diess Jahr übereinstimmen wird, bisher hat aber das unerträglich schlechte Wetter die Aufsuchung noch nicht erlaubt. Sollten Sie bald einmal vom Wetter besser begünstigt werden und eine Viertelstunde daran wenden wollen, so würden Sie mich sehr durch baldige Mittheilung der Beobachtung verpflichten. Ich \textls[120]{hoffe}, dass die Ephemeride nicht viel über eine Minute abweichen kann.
\clearpage\SourceLeaf{249}\HistoricalHead{240}{L}{VARIA.}
Ich habe das Vergnügen, Ihnen noch einen Abdruck der \textsc{Wachter}schen Tafel für die Sonnencoordinaten zu überschicken, da Sie doch das Januarheft der M[onatlichen] C[orrespondenz] erst später erhalten. Ich hoffe\SourceUncertain{.}{,} dass Ihnen der Gebrauch derselben Vergnügen machen wird.

Sie haben einmahl die Güte gehabt, mir Ihre Abhandlung \textit{de Mutationibus Oculi Internis} zu schenken, leider aber bin ich durch den seitdem verstorbenen Professor \textsc{Heyer} in Braunschweig darum gekommen. Sollten Sie noch ein Exemplar davon übrig haben, das Sie mir bei Gelegenheit einmal schicken könnten, so würde ich Ihnen sehr verpflichtet sein.

Leben Sie wohl, mein theuerster Freund, und erfreuen Sie bald wieder mit einem Briefe\hfill Ihren treuergebensten\hspace*{1.5em}\par
\noindent\hfill C. F. \textsc{Gauss}.\hspace*{4.5em}\par

\medskip
P. S. So eben habe ich mit den Störungen der Länge des Perihels den Anfang gemacht, und zwar zuvörderst die Säcularbewegung berechnet. Ich finde sie sehr klein, und zwar (siderisch) jährlich \(=-2\overset{\prime\prime}{,}096\) in der Bahn, oder \(-8\overset{\prime\prime}{,}22\) nach gewöhnlicher Manier dargestellt. So kann man also jetzt schon mit ziemlicher Genauigkeit berechnen, wie viel die kleinste Distanz der Ceresbahn von der Pallasbahn sich jährlich ändert, ob sie zu- oder abnimmt. Ich sehe so eben mit Erstaunen\SourceUncertain{.}{,} wie enorm \textsc{Carlinis}, wahrscheinlich nach \textsc{Laplace}'s Methoden berechnete, Säcularänderungen\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{M[onatliche] C[orrespondenz], XVI, [1812, S.] 549.}\endgroup{} von den meinigen abweichen. Ob er falsch gerechnet hat, oder ob die Schuld an der Methode liegt --- was sehr wohl sein könnte --- kann ich nicht entscheiden: aber für meine Resultate, wenigstens in Beziehung auf Knoten, Neigung und Excentricität, kann ich einstehen.

\begin{center}
\begin{tabular}{l@{\quad}l@{\qquad\qquad}l}
 & \hspace*{1em}\textsc{Gauss} & \textsc{Carlini}\\
Neigung & \(+\phantom{0}4\overset{\prime\prime}{,}98\) & \(+\phantom{0}0{,}81\)\\
Knoten & \(-35{,}23\) & \(-57{,}2\)\\
\(\varphi\) & \(-11\overset{\prime\prime}{,}13\) & \(-\phantom{0}1\overset{\prime\prime}{,}4\)\\
Perihelium\ \raisebox{-.5\baselineskip}[0pt][0pt]{\(\left\{\vphantom{\begin{array}{l}0\\0\end{array}}\right.\)} & \(-\phantom{0}2{,}10\) & \(+56{,}1\)\\
 & \(-\phantom{0}8{,}22.\) & \\
\end{tabular}
\end{center}
\clearpage\SourceLeaf{250}\HistoricalHead{241}{R}{GAUSS AN OLBERS.}\HistoricalFoot{XII.}{31}
\begin{center}[3.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Olbers}.\quad Göttingen, 31 März 1812.\end{center}

Nr. 258a.

Recht vielen Dank, theuerster \textsc{Olbers}, für Ihren gütigen Brief vom 28. Ich \SourceUncertain{freue}{fieue} mich über die Aufmerksamkeit, die Sie meiner \textit{Disqu}[\textit{isitio}] \textit{de el}[\textit{ementis}] \textit{P}[\textit{alladis}] geschenkt haben, und danke Ihnen für die Mittheilung Ihrer Methode, die Gleichungen aufzulösen. Es ist mir sehr klar, dass Sie bei deren Anwendung schneller zum Ziele kommen, aber, mein allertheuerster Freund, es ist mir nicht so klar, dass durch dieses Verfahren der Bedingung der kleinsten Summe der Quadrate Genüge geleistet wird. Nehme ich nur zwei Gleichungen und Eine unbekannte Grösse
\[
n+ap=0,\quad n'+a'p=0,
\]
\noindent\makebox[.4\textwidth][l]{so gibt mein Verfahren}\(p=-\frac{an+a'n'}{aa+a'a'}\),\par
\noindent\makebox[.4\textwidth][l]{das Ihrige}\(p=-\frac{a'n+an'}{2aa'}\)\,.\par
\noindent Also letzteres, wenn die Grössen \(a\), \(a'\) sehr ungleich sind, und beiden Gleichungen nicht genau Genüge geleistet werden kann, ein sehr verschiednes Resultat von dem erstern. Ich gestehe Ihnen, dass ich, da Sie selbst sagen, »\textls[120]{es sei klar, dass durch Ihr Verfahren jener Bedingung Genüge geschehe}«, fürchte, letztres nicht recht verstanden zu haben, und bitte daher angelegentlichst um Belehrung hierüber, da auch ich fast täglich jene Methode anzuwenden Gelegenheit habe, und es mir also sehr erwünscht sein würde, an die Stelle meines Verfahrens ein noch kürzeres setzen zu können.

Mit der Säcularbewegung des Perihels der Pallas hängt es so zusammen:

\begingroup\GaussNewcommand{\thefootnote}{*)}%
\par\medskip\noindent
\begin{tikzpicture}[x=0.9cm,y=0.9cm,font=\sffamily\bfseries\small]
\path (0.2,0.3) (15.5,-1.9);
\draw (0.95,-0.10) -- (3.95,-1.68);
\node at (0.95,-0.10) {$\ast$};
\node[anchor=west] at (1.05,0.05) {Pct.\ fixum};
\node[rotate=-28] at (1.80,-0.92) {Ecliptica};
\draw (2.40,-0.85) -- (10.65,-0.85);
\node at (2.45,-0.60) {\AscNode};
\draw[dashed] (3.20,-1.28) -- (9.35,-1.28);
\node at (3.05,-1.55) {\AscNode$'$};
\draw[densely dotted] (5.90,-0.85) -- (5.90,-1.28);
\node at (5.90,-0.62) {Q};
\node at (6.60,-0.62) {P};
\fill (6.60,-0.85) circle (0.03);
\node at (5.95,-1.58) {P$'$};
\draw[-latex,line width=1.5pt] (9.90,-0.88) -- (11.60,-0.88);
\node[align=center,font=\normalfont] at (13.9,-0.65) {Directio motus\\sec. ordinem\\signorum\footnotemark.};
\end{tikzpicture}%
\footnotetext{Die Figur sollte für die wirkliche Pallas eigentlich so gezeichnet sein:\par\noindent
\begin{tikzpicture}[x=0.9cm,y=0.9cm,font=\sffamily\bfseries\small]
\path (0.2,0.3) (15.5,-1.4);
\draw (2.90,0.15) -- (4.70,-1.40);
\draw[dashed] (2.55,-0.35) -- (11.30,-0.35);
\draw (2.40,-0.90) -- (11.50,-0.90);
\fill (11.50,-0.90) circle (0.04);
\draw (3.42,-0.38) .. controls (3.48,-0.55) and (3.60,-0.58) .. (3.68,-0.66) .. controls (3.80,-0.76) and (3.92,-0.80) .. (4.02,-0.90);
\draw[-latex] (9.57,-0.90) -- (9.57,-0.37);
\node at (3.62,-0.05) {\AscNode$'$};
\node at (9.57,-0.05) {A$'$};
\node[anchor=east] at (2.42,-0.85) {35$''$};
\node at (3.95,-1.20) {\AscNode};
\node at (9.57,-1.20) {Q};
\node at (10.50,-1.18) {4$''$8};
\node at (11.50,-1.18) {A};
\node[anchor=west,font=\normalfont] at (11.95,-1.18) {(Aphelium).};
\end{tikzpicture}}%
\endgroup
\clearpage\SourceLeaf{251}\HistoricalHead{242}{L}{VARIA.}
\noindent Man betrachtet erst die Ebne der Pallasbahn für sich und stellt sie durch einen grössten Kreis \(\AscNode P\) . . vor. Ist das Perihel jetzt in \(P\), die Ebne kommt nach einem Jahre in die Lage der Punctirten Linie, das Perihel ist dann in \(P'\), und \(P'Q\) senkrecht auf \(\AscNode P\), so nenne ich \(PQ\) das absolute Rückwärtsgehen des Perihels, welches \(=-4\overset{\prime\prime}{,}787\) ist. Allein die gewöhnliche Art, die Lage des Perihels anzugeben, geschieht durch die Beziehung auf die Ekliptik, also durch den Ausdruck \(\ast\AscNode+\AscNode P\), und nach einem Jahre durch \(\ast\AscNode'+\AscNode'P'\). Nun ist, \(\AscNode\AscNode'=\partial\AscNode\) gesetzt, \(\AscNode'P'=\AscNode Q-\cos i\,.\,\partial\AscNode\), also die Änderung der Länge des Perihels in Einem Jahre
\[
=-4\overset{\prime\prime}{,}787+(1-\cos i)\,\partial\AscNode,
\]
\noindent also, weil
\[
\begin{aligned}
\partial\AscNode&=-35\overset{\prime\prime}{,}227\\
1-\cos i&=\phantom{-3}0,1768,
\end{aligned}
\]
\noindent\begin{tabular}{@{}l@{\ \ }l@{}}
motus annuus perih. \textls[120]{sider.} & \(=-4\overset{\prime\prime}{,}787-6\overset{\prime\prime}{,}228=-11\overset{\prime\prime}{,}015\)\\
und die tropische Bewegung & \(=+39\overset{\prime\prime}{,}1.\)
\end{tabular}

Seit meinem letzten Briefe habe ich die Rechnungen mit grosser Anstrengung fortgesetzt und das Perihel ganz abgethan, ich habe 85 Gleichungen, die über \(1''\) gehen, die grösste ist \(785''\)[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vergl. Werke VII, S. 520.]}\endgroup]. Ausserdem habe ich auch schon die Störungen der Epoche ungefähr zur Hälfte vollendet, wofür ich etwa 120---130 Gleichungen erhalten werde, die sich aber in etwa 66 werden verschmelzen lassen,
\begin{center}
\begin{tabular}{@{}l@{\ \ }l@{\ \ }r@{}}
also dann & Neigung & 41\\
 & Knoten & 41\\
 & grosse Axe & 60\\
 & Excentricit[ät] & 71\\
 & Perihel & 85\\
 & Epoche & 66\\\cline{3-3}
 & & 364
\end{tabular}
\end{center}
\noindent Ich habe aber in den Vorbereitungen (die übrigens der grössere Theil der Arbeit waren u[nd] mich ungefähr ½ Jahr beschäftigten) meinen Zuschnitt nur so gemacht, dass ich nicht mit Genauigkeit diejenigen Gleichungen berechnen
\clearpage\SourceLeaf{252}\HistoricalHead{243}{R}{GAUSS AN OLBERS.}\HistoricalFoot{}{31\textsuperscript{*}}
\noindent kann, die von der mehr als 11fachen \Jupiter{} Länge abhängen, und doch sind solcher Gleichungen, die von der 11fachen \Jupiter{} Länge abhängen\SourceUncertain{.}{,} noch 5 beim Perihel gewesen, u[nd] bei \AscNode{} und Neigung war ich nur bis zur 8fachen \Jupiter{} Länge fortgeschritten. Ich bin daher gewiss, dass bei einer vollständigern Rechnung die Anzahl aller Gleichungen über 400 gehen wird, auch selbst, wenn man bei dem Perihel diejenigen unterdrückt, die unter \(2''\) sind --- (zwischen \(1''\) und \(3''\) hatte ich 27). Binnen 8 Tagen hoffe ich nun so weit zu sein, dass ich allenfalls auf 100 Jahre voraus oder zurück\SourceUncertain{,}{.} einen Pallasort auf ein Paar Minuten genau berechnen könnte. Die einzelnen Gleichungen werden sich freilich bei einer zweiten Rechnung nach verbesserten Elementen zum Theil noch bedeutend ändern, und die Störungen von \Saturn{} und \Mars{} mögen auch nicht ganz unbedeutend sein. Die grosse von \(5\Jupiter-2\Pallas\) abhängende Gleichung, deren Periode 83 Jahr ist, steigt auf \(56'\) und ich bin jetzt beinahe so gut wie gewiss, dass \(18\Jupiter\) und \(7\Pallas\) \textls[120]{genau} gleich sind. Mir scheint diess eine der merkwürdigsten\SourceUncertain{,}{.} in unserm Sonnensystem seit einiger Zeit gemachten Entdeckungen zu sein, \textls[120]{die ich aber noch} \textbf{ganz} \textls[120]{für sich zu behalten bitte}. Meine Rechnungen geben mir[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vergl. Werke VII, S. 604.]}\endgroup]
\begin{center}\begin{tabular}{l@{\qquad}l}
mot.\ med.\ diurn.\ sid.\ \Pallas & \SourceUncertain{\(769''20208\)}{\(769\overset{\prime\prime}{,}20208\)}\\
\ 7fach\ .\ .\ .\ .\ .\ . & 5384,41455\\
18\,\Jupiter\ \ .\ .\ .\ .\ .\ . & 5384,39227.
\end{tabular}\end{center}
\noindent sie könnten 100mal mehr verschieden ausfallen, und doch würde sich durch die Einwirkung [von] \Jupiter{} die \textls[120]{vollkommene} \textbf{mittlere} Gleichheit von selbst herstellen müssen, wenn mein Überschlag richtig ist. Mit Ungeduld erwarte ich daher die Wiedererscheinung der \Pallas{} in diesem Jahre, um die mittlere Bewegung aus den Beobachtungen noch schärfer zu bestimmen.

Worin besteht denn \textsc{Bessels} Entdeckung? Ich weiss davon kein Wort. Ich sehe aus \textsc{Piazzis} Katalog[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{G. \textsc{Piazzi}, \textit{Praecipuarum stellarum inerrantium positiones mediae, ineunte seculo} XIX; \textit{ex observationibus habitis in specula panorm. ab} 1791 \textit{ad} 1802. Panormi 1803.]}\endgroup], dass 61 Cygni von \textsc{Flamsteed} \(10'\) anders als von P[\textsc{iazzi}] angesetzt ist: haben also die \textsc{Bradley}schen Beobachtungen vielleicht gezeigt, dass dies kein Fehler, sondern Folge einer starken eignen Bewegung ist? Doch hierin kann die Entdeckung wol nicht bestehen, wenigstens nicht allein, da man ja auch schon andere Sterne von starker eigner Bewegung
\clearpage\SourceLeaf{253}\HistoricalHead{244}{L}{VARIA.}
\noindent hat, wie eben \textsc{Bessel} dies, so viel ich weiss, von mehr als einem Sterne in der Cassiopea aus \textsc{Bradleys} Beobachtungen geschlossen hat. Ich bitte Sie also recht sehr, theuerster Freund, mir recht bald etwas mehr darüber mitzutheilen.

Noch einmal auf die Pallas zu kommen: meine Bemerkung wird in der Folge die Einrichtung der Tafeln sehr abzukürzen dienen können, denn alle Gleichungen, vom \Jupiter{} herrührend, werden Perioden haben, die submultipla von 83 Jahren sind, und man kann daher für jedes Element sämmtliche Gleichungen durch Eine einzige Tafel darstellen, zu der noch eine Variatio saecul[aris] kommen muss. Ist diese Tafel einmal da (wozu aber eine vieljährige Arbeit, wenn Eine Person sie herstellen soll, nöthig sein wird), so kann man auf mehrere 1000 Jahre die Pallasörter (abgesehen von den \Saturn{} und \Mars{} Störungen) fast eben so schnell berechnen, als nach rein elliptischen Elementen. Aber welch eine mehr als herkulische Arbeit, erst dahin zu gelangen![\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vergl. Werke VII, S. 565 ff.]}\endgroup]

Den Cometen habe ich seit dem 2. Febr[uar] nicht wieder gesehen. Im März war es einmal heiter, aber ich war nicht im Stande, an dem Platze, welchen ihm die Ephemeride anwies, oder in der Nähe, eine Spur des Kometen wahrzunehmen.

Zu meiner Abhandlung \textit{de elem}[\textit{entis}] \textit{ell}[\textit{ipticis}] \textit{P}[\textit{alladis}] hatte ich noch etwa ein halb Dutzend Druckfehler bemerkt, die ich H[er]rn v. \textsc{Lindenau} mittheilte: er hat aber unterlassen, sie in der M[onatlichen] C[orrespondenz] besonders anzuzeigen, und nur in seinem Auszuge Gebrauch davon gemacht. Falls also in diesem nicht neue Druckfehler eingeschlichen sind, so wird dessen Vergleichung, in Rücksicht der Formeln, mit der Abhandlung zur Verbesserung der letztern dienen können.

Leben Sie recht wohl, theuerster \textsc{Olbers}, und erfreuen Sie doch recht bald wieder mit einigen Zeilen\hfill Ihren ganz eigenen\hspace*{4em}
\begin{flushright}C. F. G.\hspace*{1em}\end{flushright}

\medskip
P.\,S. Soeben sehe ich noch in \textsc{Piazzis} Catalog, dass 61 Cygni ein Doppelstern ist. Hat vielleicht \textsc{Bradley} den Nebenstern mitbeobachtet\SourceUncertain{,}{.} und ist dieser mit fortgerückt? also \textsc{Herschels} Hypothese, dass mehrere Fixsterne zusammengehören können, bestätigt? Habe ich recht gerathen? Dann wäre ich sehr neugierig auf die relative Bewegung des Comes gegen 61. Ich warte
\clearpage\SourceLeaf{254}\HistoricalHead{245}{R}{GAUSS AN OLBERS.}
\noindent mit Verlangen auf nähere Nachricht, und werde, da in 19 Jahren die eigne Bewegung von 61 sehr merklich sein muss, sobald es heiter wird, nachsehen, ob die Sterne jetzt eben so gegen einander stehen, wie \textit{Hist. Cel.}\,[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{Jos. Jérôme de Lalande}, \textit{Histoire céleste française, contenant les observations faites par plusieurs astronomes français,} Paris 1801.]}\endgroup] p. 14. Schade, dass \textsc{Piazzi}, der nicht mit \textit{Hist. Cel.} zu stimmen scheint, das Jahr seiner Beobachtungen nicht angemerkt hat. Eilig.

Hat \textsc{Bessel} vielleicht auch eine jährliche Parallaxe von 61 gefunden?

Mein armer \textsc{Gerling} ist jetzt in grosser Verlegenheit, dass er mit zur Nationalgarde gezogen werde. Könnte ihm doch davon geholfen werden!

\bigskip\Needspace{13\baselineskip}
\begin{center}[4.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Olbers}, Göttingen 20. April 1812.\end{center}
\noindent\hspace*{4em}Nr. 259\,a.

Mit der lebhaftesten Theilnahme habe ich durch H[er]rn \textsc{von Lindenau} die Nachricht erhalten, dass Sie mein allertheuerster Freund zum Mitgliede des französischen Gesetzgebungs Corps ernannt sind; empfangen Sie dazu meinen herzlichen Glückwunsch. Aus einem Briefe Ihres H[er]rn Sohns an \textsc{Harding} schliesse ich, dass Sie schon in diesem Sommer dadurch zu einer Reise nach Paris veranlasst werden: richten Sie es dann doch ja so ein, dass Sie Ihre Rückreise über Göttingen nehmen, und sich einige Zeit bei uns aufhalten. Erfüllen Sie mir doch ja diesen sehnlichen Wunsch, lieber \textsc{Olbers}! Erlauben es dann meine Amtsgeschäfte, so begleite ich Sie bis Bremen.

Für die Mittheilung Ihrer Pallasbeobachtung danke ich sehr. Auch ich hatte sie am 4. April aufgefunden, aber erst am 9. und auch nur unvollständig beobachtet. Sind Sie gegen die Zeit der Opposition noch in Bremen, so verpflichten Sie mich sehr, wenn Sie bei Gelegenheit einige Beobachtungen machen: mit festen Instrumenten wird sie, wie ich wegen ihres schwachen Lichts fürchte, schwerlich diess Jahr beobachtet werden, und für unser Local kommt sie in den kurzen Sommernächten zu hoch.

Es ist mir eben nicht wahrscheinlich, dass ausser der Pallas auch die andern neuen Planeten in Rücksicht ihrer mittlern Bewegung ein rationales
\clearpage\SourceLeaf{255}\HistoricalHead{246}{L}{VARIA.}
\noindent Verhältniss zur Jupitersbewegung haben. Bei der Ceres wird die Gleichung von \(7\Ceres-18\Jupiter\) abhängig schwerlich \textls[120]{Eine} Secunde betragen; \textls[120]{vielleicht} ist bei der Juno etwas ähnliches, dass \(7\Juno=19\Jupiter\), aber wahrscheinlich ists nicht, und es müsste erst eine Arbeit von einem Jahre ausgeführt werden, um darüber etwas zu entscheiden. Vielleicht unternimmt der junge \textsc{Nicolai} unter meiner Aufsicht die Störungen der Juno durch Jupiter.

\textls[120]{Einen kleinen} Anfang, d.\,i. eine Arbeit von 15 Tagen, täglich etwa 8 Stunden, habe ich mit der zweiten Störungsrechnung[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vergl. Werke VII, S. 529 ff.]}\endgroup] gemacht, aber jetzt, wo ich wieder Collegia lesen muss, werde ich sie liegen lassen müssen. Ich müsste alle andern Arbeiten liegen lassen, wenn sie in einem Jahre vollendet werden sollte; so werden vielleicht 2 oder 3 Jahre darüber hingehen, oder sie bleibt ganz liegen und ich mache nur die Methode bekannt. An meiner Vorlesung über die Reihe [\(F(\alpha,\beta,\gamma,x)\)] wird jetzt gedruckt.

Auf Ihre Bemerkungen über die Methode der kleinsten Quadrate muss ich noch folgendes erwidern. Sie nehmen drei Bestimmungen, durch gleich gute Beobachtungen, von einer und derselben Grösse an:
\[
\begin{aligned}
x&=n\\
2x&=n'\\
3x&=n''.
\end{aligned}
\]
\noindent Es fragt sich nun, soll man
\[
x=\frac{n+n'+n''}{6}\quad\text{oder}\quad x=\frac{n+2n'+3n''}{15}
\]
\noindent setzen? Es ist klar, dass die Genauigkeit der drei Werthe \(n\), \(\tfrac{1}{2}n'\), \(\tfrac{1}{3}n''\) in dem Verhältnisse der Zahlen 1, 2, 3 steht, aber mein theuerster Freund, ich sehe nicht ein, worauf Sie die Folgerung stützen, dass man wirklich den wahrscheinlich\textls[120]{sten} Werth erhalte, wenn man jene Werthe mit diesen Zahlen multiplicirt, und mit deren Summe die Summe der Producte dividirt. Sie nehmen diess stillschweigends \textls[120]{gleichsam als Axiom} an, aber als ein solches ist es mir nicht einleuchtend, sondern mir deucht, um zu entscheiden, welcher Werth wirklich der wahrscheinlichste sei, müsse man tiefer in die Theorie der Wahrscheinlichkeit der Ursachen aus den Erfolgen eindringen, und dann auch nothwendig das Gesetz der Wahrscheinlichkeit der grössern und kleinern
\clearpage\SourceLeaf{256}\HistoricalHead{247}{R}{GAUSS AN OLBERS.}
\noindent Fehler kennen. Aber in Concreto werden wir ein solches mathematisch genau richtiges Gesetz nie kennen; und wenn meine Theorie im III. Abschnitt des II. Buches der \textit{Th}[\textit{eoria}] \textit{M}[\textit{otus}\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vergl. Werke VII, S. 238, wo die im Text weiter unten folgende richtige Formel angegeben ist.]}\endgroup] richtig ist, so kann die Vorschrift

»Wenn mehrere Werthe Einer Grösse, \(N\), \(N'\), \(N''\) etc. die relative Genauigkeit \(\alpha\), \(\alpha'\), \(\alpha''\) etc. haben, so ist der wahrscheinlichste Werth
\[
\frac{\alpha N+\alpha'N'+\alpha''N''+\text{etc.}}{\alpha+\alpha'+\alpha''+\text{etc.}}\text{«}
\]
\noindent nicht bestehen, sondern steht mit sich selbst in Widerspruch. Denn lässt man sie, wie ich gethan habe, für \(\alpha=\alpha'=\alpha''\) etc. gelten, so setzt man eben dadurch ein solches Gesetz der Wahrscheinlichkeit der Fehler, woraus allgemein der wahrscheinlichste Wert im obigen Falle
\[
\frac{\alpha\alpha N+\alpha'\alpha'N'+\alpha''\alpha''N''+\text{etc.}}{\alpha\alpha+\alpha'\alpha'+\alpha''\alpha''\ [+\text{etc.}]}\quad\text{\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\endgroup}
\]
\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotetext{Nimmt man ein anderes Gesetz für die Wahrscheinlichkeit der Fehler an, so kommen auch andere Resultate, aber kein Gesetz kann die Formel
\[
\frac{\alpha N+\alpha'N'+\alpha''N''\,[+\text{etc.}]}{\alpha+\alpha'+\alpha''\,[+\text{etc.}]}
\]
\noindent geben.}\endgroup
\noindent folgt.

Wollen wir die Frage nicht so streng von der Seite der Wahrscheinlichkeit betrachten, sondern fragen nur nach Zweckmässigkeit, so zeigt vielleicht folgende Betrachtung, dass es auch nicht so zweckmässig sei, im Allgemeinen die Regel zu geben \(\frac{\alpha N+\alpha'N'+\cdots}{\alpha+\alpha'+\cdots}\) als die \(\frac{\alpha\alpha N+\alpha'\alpha'N'+\cdots}{\alpha\alpha+\alpha'\alpha'+\cdots}\). Nehmen wir an, man habe drei Bestimmungen der Algolsperiode \(N\), \(N'\), \(N''\), die erste aus 10 Intervallen, die zweite und dritte jede aus Einem Intervall. (Ich setze noch voraus, dass sie getrennt und unabhängig von einander beobachtet werden, z. B. an 3 verschiednen Orten gemacht, deren Längenunterschied ganz unbekannt sei, denn sonst müssten sie auf eine andre Art in Rechnung genommen werden.) Soll man nun
\[
\frac{10N+N'+N''}{12}\quad\text{oder}\quad\frac{100N+N'+N''}{102}
\]
\noindent nehmen? Mir scheint klar, dass man sich bei der ersten Formel in einem auffallenden Grade der Gefahr aussetzt, den Werth \(N\), anstatt ihn zu ver-
\clearpage\SourceLeaf{257}\HistoricalHead{248}{L}{VARIA.}
\noindent bessern, zu verderben. Ist z. B. bei \(N'\) und \(N''\) ein Fehler von \(15'\) noch möglich und allenfalls noch etwas mehr, so ist bei \(N\) der Fehler von \(1\text{½}'\) gerade eben so leicht möglich, und man hat dann zu besorgen, dass
\[
\frac{10N+N'+N''}{12}
\]
\noindent vielleicht doch um \(3\text{¾}'\) unrichtig wäre. So scheint also, auch ohne in die Probabilitätsrechnung tiefer einzudringen, die Multiplication mit Coeffizienten in grösserm Verhältnisse als dem der relativen Genauigkeit, sich rechtfertigen zu lassen, obwol man, wie mich dünkt, ohne jene nicht weit kommt. \textsc{Laplace} hat zu dieser Theorie neulich den schönen Zusatz gemacht\SourceUncertain{,}{.} dass \textls[120]{wenn die Anzahl der Beobachtungen sehr gross ist}\SourceUncertain{.}{,} das Resultat, was die Methode der kleinsten Quadrate gibt, das wahrscheinlichste ist, das Gesetz der Wahrscheinlichkeit der Fehler sei welches es wolle.

Den \textsc{Christian Mayer}[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{Christian Mayer}, \textit{Gründliche Vertheidigung neuer Beobachtungen von Fixsterntrabanten} usw. Mannheim 1779, vergl. den Brief Nr. 258 \textsc{Olbers} an \textsc{Gauss} vom 29. März 1812.]}\endgroup] werde ich in der \textsc{Beckmann}schen Auction für Sie kaufen.

Unser \textsc{Gerling} wird vielleicht in unserm Königreiche eine Anstellung als Lehrer der Mathematik bei einem Lyceum erhalten.

Leben Sie wohl, mein theuerster Freund, und erfreuen Sie bald wieder mit einigen Zeilen\hfill Ihren ganz eigenen\hspace*{3em}\par
\noindent\hfill C. F. G.\hspace*{2em}\par
Göttingen, 20 April 1812.

Über Ihr Pathgen will meine Frau noch ein Paar Worte beifügen.

\medskip
\noindent[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Von hier an Handschrift von Frau \textsc{Gauss}.]}\endgroup]\,Recht dankbar bin ich meinem Mann, dass er für mich in diesem Brief etwas Raum liess, um Ihnen selbst meinen herzlichen Glückwunsch zu Ihrer Ernennung --- als Mitglied des Gesetzgebungs Corps --- zu sagen. Ich darf es Ihnen aber nicht verhehlen, dass eigenes Interesse diese Freude noch sehr vermehrt hat, denn ich schmeichle mich der angenehmen Hoffnung, dass uns Ihre, dadurch veranlasste Reise nach Paris das Glück verschafft, Sie diesen Sommer auf einige Tage bei uns zu sehen; und glauben Sie es mir, dass die Erfüllung dieses Wunsches uns einen höchst glücklichen Sommer bereiten würde. Ich sage Ihnen daher auch nichts über Ihr kleines Pathgen, Sie
\clearpage\SourceLeaf{258}\HistoricalHead{249}{R}{GAUSS AN OLBERS.}\HistoricalFoot{XII.}{32}
\noindent müssen selbst kommen und sehen, dass es ein kleines liebes Wesen ist, die mit ihren schönen blauen Augen alles für sich einnimmt. Wüssten Sie nun nicht schon durch \textsc{Gauss}, wer sich erdreistet hat, durch diese Zeilen Ihnen einige Augenblicke zu rauben, dann sollten Sie rathen, und schwerlich würden Sie der grossen \textsc{Minna} diese Kühnheit zu trauen.

\bigskip\Needspace{13\baselineskip}
\begin{center}[5.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Olbers}.\quad Göttingen, 25. Mai 1812.\end{center}
\indent Nr. 260a.\par
Indem ich Ihnen, theuerster Freund, für Ihren so eben erhaltenen Brief vom 12 Mai verbindlichst danke, eile ich, mit der heutigen bald abgehenden Post, Ihrem Wunsche gemäss, ein Paar Stücke von der Ephemeride der Pallas und Juno abzuschreiben. Ceres lasse ich weg, weil doch ohne Zweifel \textsc{Bodes} Jahrbuch für 1812 oder [die\SourceUncertain{]}{] or ,} Mailänder Ephemeriden in Paris sein werden \SourceUncertain{(}{( or no sign}wie kommts, dass das Jahrbuch für 1814 oder die Mon[atliche] Corr[espondenz] 1811 nicht in Paris ist?), und Vesta, weil die Ephemeride erst mit dem 16. Julius anfängt und die \Opposition{} erst gegen Ende Octobers eintritt.

\begin{center}
\begin{tabular}{@{}l r @{\qquad} r@{\ \ }r @{\quad} r@{\ \ }r l @{\qquad} r@{\ \ }r @{\quad} r@{\ \ }r l@{}}
\multicolumn{2}{@{}l}{Mittern. in G.} & \multicolumn{5}{c}{\textls[120]{Pallas}} & \multicolumn{5}{c@{}}{\textls[120]{Juno}}\\
Mai & 29 & \(264^0\) & \(43'\) & \(24^0\) & \(35'\) & Nord. & \(283^0\) & \(27'\) & \(5^0\) & \(1'\) & Südl.\\
Juni & 2 & 263 & 54 & 24 & 50 & & 282 & 54 & 4 & 51 & \\
 & 6 & 263 & 4 & 25 & 1 & & 282 & 17 & 4 & 43 & \\
 & 10 & 262 & 13 & 25 & 6 & & 281 & 36 & 4 & 37 & \\
\cline{1-11}
 & 14 & 261 & 22 & 25 & 6 & & 280 & 50 & 4 & 32 & \\
 & 18 & 260 & 31 & 25 & 2 & & 280 & 2 & 4 & 30 & \\
 & 22 & 259 & 41 & 24 & 52 & & 279 & 12 & 4 & 30 & \\
 & 26 & 258 & 54 & 24 & 38 & & 278 & 20 & 4 & 33 & \\
\cline{1-11}
 & 30 & 258 & 10 & 24 & 20 & & 277 & 27 & 4 & 38 & \\
Jul. & 4 & 257 & 28 & 23 & 57 & & 276 & 34 & 4 & 45 & \\
 & 8 & 256 & 50 & 23 & 31 & & 275 & 41 & 4 & 54 & \\
 & 12 & 256 & 17 & 23 & 0 & & 274 & 50 & 5 & 6 & \\
\end{tabular}
\end{center}

\noindent\Pallas\ \Opposition{} vom Herrn \textsc{Nicolai} im vorigen Jahre berechnet\par
\noindent\begin{tabular}{@{\hspace{2.5em}}l r@{\ \ }r l@{}}
1812 Jun. 10. \(3^{\mathrm{u}}\,27'\,35''\) M.\,Z. Göttingen & \(259^0\) & \(28'\,51''\) & Länge,\\
 & 48 & \(16\ \ 36\) & Geoc. Breite\\
\end{tabular}
\clearpage\SourceLeaf{259}\HistoricalHead{250}{L}{VARIA.}
\noindent Die Pallas habe ich dreimal beobachtet und mit \textsc{Piazzi}schen Sternen verglichen. Die Elemente geben die AR am 2. und 4. Mai um \(53''\) zu gross, die Declination, nach einer Beob[achtung] \(5''\) zu klein, nach der andern, weniger zuverlässigen einige Secunden zu gross. Juno habe ich erst einmal gesucht, konnte aber nichts thun, als ein Paar Dutzend Sterne bis zur 11. u[nd] 12. Grösse in ein kleines Kärtchen tragen, und seitdem ist es noch nicht wieder heiter gewesen, daher ich gar nicht weiss, wie viel die Ephemeride fehlt. Ich zweifle auch\SourceUncertain{,}{.} dass man sie dies Jahr mit festen Instrumenten wird sehen können. Nach der Ceres habe ich mich noch gar nicht umgesehen\SourceUncertain{,}{.} wünsche aber sehr, dass \textsc{Bouvard} sie auch beobachten möge.

Dass Sie mir so wenig Hoffnung geben, hier einen etwas längeren Aufenthalt zu machen, schlägt mich sehr nieder\SourceUncertain{,}{.} um so mehr, da die Möglichkeit, Sie nach Bremen zu begleiten, wegfallen wird, wenn Ihre Rückreise ausser unsrer Ferienzeit fällt. Wenigstens vor Anfang Septembers würden mir zwei Collegia, die ich diesen Sommer zu lesen habe, keine Entfernung erlauben.

Diese Pfingstferien bin ich sehr thätig an den Pallasstörungen gewesen, obgleich 8 Tage immer nur ein Tropfen im Ocean sind. Nach einem Überschlage werden die Störungen durch Jupiter, insofern sie nur von der ersten Potenz der störenden Masse abhangen (aber dann alle diese in einer Vollständigkeit, die ich absolut nennen kann) bei meiner Art zu rechnen, wo mehr als die Hälfte im Kopfe geschieht, etwa 1 Million Zahlen zu schreiben erfordern (wenn die Vergleichung mit sämmtlichen 8 Oppositionen durch meine Schüler ausgeführt und also abgerechnet werden kann --- leider verliere ich aber meinen \textsc{Gerling} bald, der als Lehrer der Mathematik ans Lyceum in Cassel kommt), davon sind bis jetzt etwas über 100\,000 geschrieben. --- Die Differenz der Elemente in diesem Jahre von \(50''\) schreibe ich hauptsächlich den noch vernachlässigten Saturns u[nd] Mars Wirkungen zu. Erstere werde ich auch berechnen[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vergl. den folgenden Brief und Werke VII, S. 578 ff.]}\endgroup], da sie nicht \({}^{1}/_{10}\) so viel Arbeit kosten wie die vom \jupiter, aber zu den vom \mars{} herrührenden, die \textls[120]{sehr viel} Arbeit machen und doch, weil die \mars{} Masse unbekannt ist, noch wenig lehren\SourceUncertain{,}{.} habe ich keine Lust[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Diese von \textsc{Gauss} doch unternommene, allerdings unvollendete Arbeit siehe Werke VII, S. 587 ff.]}\endgroup]; das mögen nachher andere thun. Ich glaube\SourceUncertain{,}{.} die neuen Planeten und besonders Vesta werden uns die beste Auskunft über die \mars{} Masse in Zukunft geben.
\clearpage\SourceLeaf{260}\HistoricalHead{251}{R}{GAUSS AN OLBERS.}\HistoricalFoot{}{32*}
Meine Vorlesung über die transsc[endenten] Functionen ist schon seit einiger Zeit abgedruckt\SourceUncertain{,}{.} ich möchte sehr gern den Pariser Geometern Exemplare davon schicken, wenn ich nur Gelegenheit finde. Die Tafel für
\[
\log\Pi x\ \ (\Pi x=1\,.\,2\,.\,3\,.\,.\,.\,.\,x)\ \ \text{auf 20 Decimalen und für}\ \ \frac{d\Pi x}{\Pi x\,.\,dx}
\]
\noindent auf 18 Decimalen ist, glaube ich, eine verdienstliche Arbeit. Der zweite Theil der Abhandlung, welchen auszuarbeiten ich aber vorerst nicht Zeit habe, wird noch mehr interessante Wahrheiten über diese Gegenstände enthalten.

Es ist hohe Zeit zu schliessen. Empfehlen Sie mich den dortigen Geometern und Astronomen angelegentlichst und denken auch in Paris zuweilen\par
\noindent\hspace*{\fill}an Ihren ganz eigenen\hspace*{5em}\par
\indent Göttingen, den 25 Mai 1812.\hfill C. F. \textsc{Gauss}.\hspace*{2em}

\bigskip\Needspace{13\baselineskip}
\begin{center}[6.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Olbers}.\quad Göttingen, 6.---11. September 1812.\end{center}
\indent Nr. 263a.

Recht herzlichen Dank, theuerster Freund, für Ihre beiden gütigen Briefe, wovon ich den letzteren vom 18. Jul[ius], erst heute erhalten habe. H[er]r \textsc{Palm} hat sich wider seine Absicht einen Monat in Frankfurt aufgehalten. Verzeihen Sie, dass ich nicht früher geantwortet habe, die Ursache war lediglich, dass ich nach Ihrem ersten Briefe (der von Paris bis Göttingen zu kommen 18 Tage gebraucht hatte) es für unwahrscheinlich halten musste, dass meine Antwort Sie noch in Paris antreffen würde. Seitdem wurde hier mehreremale versichert, dass Sie nächstens zurückkommen würden, ja einmal hatte \textsc{Harding} schon die Nachricht, dass Sie bereits wieder in Bremen angekommen wären. So erwartete ich also posttäglich, von Ihnen selbst aus Bremen einen Brief und unterliess das Schreiben. Für die Pallasbeobachtungen sage ich Ihnen und H[er]rn \textsc{Burckhardt} recht herzlichen Dank. Eine kleine Notiz über die Resultate [Werke VI, S. 357] finden Sie beiliegend. Juno habe ich selbst 4mal beobachtet; es ist kein Wunder, dass sie sonst nirgends beobachtet ist, sie hatte nur die 11. Grösse und war in einer sehr sternereichen Gegend. Die Resultate werde ich nächstens H[er]rn \textsc{von Lindenau} schicken; die letzten Elemente weichen um \({}^{1}\!/\!{}_{2}\) Min[ute] ab.
\clearpage\SourceLeaf{261}\HistoricalHead{252}{L}{VARIA.}
\textsc{Laplace} bitte ich vorläufig für das schöne Geschenk des \textit{Traité des probabilités} meinen besten Dank zu sagen, den ersten Band habe ich noch nicht, erwarte ihn aber nebst andern Büchern von \SourceUncertain{H[er]rn}{H er]rn} \textsc{von Lindenau}, der seit wenigen Tagen wieder in Gotha ist.

Mit dem grössten Vergnügen höre ich von H[er]rn \textsc{Palm}, dass Sie doch Ihre Rückreise über Göttingen machen werden. Ich denke doch, dass Sie mir wenigstens einige Tage bei mir zuzubringen nicht abschlagen werden.

Ihre Gründe aus der Wahrscheinlichkeitsrechnung, dass bei der grossen Neigung der Pallasbahn ausserordentliche Umstände mitgewirkt haben müssen, scheinen mir in der That auch von grossem Gewicht. Ich habe, da jetzt die Säcularänderungen der \Ceres{} u[nd] \Pallas-Bahn bekannt sind, vor einigen Tagen die Radien der \Ceres{} u[nd] \Pallas{} in der gemeinschaftlichen Knotenlinie und ihre Säcularänderungen durch einen sehr geschickten Schüler von mir, H[er]rn \textsc{En}[c]\textsc{ke}, berechnen lassen; er findet

\begin{center}
\begin{tabular}{@{}c@{\ \ }c@{\ \ }c@{\ }l@{\qquad}l@{\qquad}l@{}}
 & & & 808 & 1808 & 3475\\[3pt]
$\left.\begin{tabular}{@{}c@{}}\AscNode{} der \Pallas{} bahn auf der\\ \Ceres{} bahn\end{tabular}\right\}$ & \SourceUncertain{R[ad.]}{R ad.]} V[ect.] der & \begin{tabular}{@{}r@{}}\Pallas\\ \Ceres\end{tabular} & \begin{tabular}{@{}l@{}}2,37780\\ 2,67612\end{tabular} & \begin{tabular}{@{}l@{}}2,40346\\ 2,59569\end{tabular} & \begin{tabular}{@{}l@{}}2,49163\\ 2,57987\end{tabular}\\[12pt]
$\left.\begin{tabular}{@{}c@{}}\DescNode{} der \Pallas{} bahn auf der\\ \Ceres{} bahn\end{tabular}\right\}$ & R[ad.] \SourceUncertain{V[ect.]}{V[ect.;} der & \begin{tabular}{@{}r@{}}\Pallas\\ \Ceres\end{tabular} & \begin{tabular}{@{}l@{}}2,70322\\ 2,82294\end{tabular} & \begin{tabular}{@{}l@{}}2,84945\\ 2,92427\end{tabular} & \begin{tabular}{@{}l@{}}2,95743\\ 2,95374\end{tabular}
\end{tabular}
\end{center}

\noindent Hiernach würden sich also die (mittleren) Bahnen im \DescNode{} etwa im Jahre 3397 wirklich schneiden: der Zerspringungszeitpunkt nach Ihrer Hypothese müsste demnach gewiss schon vor ein Paar Myriaden von Jahren Statt gefunden haben, denn ein Paar Tausend Jahre hindurch müssen doch die \textls[120]{jetzigen} Säcularänderungen wenigstens als Näherungen gelten können. ---

An den Störungen der Pallas durch \SourceUncertain{\Jupiter}{\Jupiter.} habe ich diesen Sommer viel beschickt; kann ich im nächsten Winter auch Zeit darauf wenden, so denke ich im Frühjahr 1813 fertig zu werden. Ich mache mir oft über die schöne Zeit, die ich mit diesen mechanischen Rechnungen tödte, Vorwürfe, aber ich bin schon zu weit vorgerückt, um sie ganz liegen zu lassen. \textsc{Nicolai} soll inzwischen die Störungen durch \Saturn{} berechnen, aber die durch \Mars{} werden noch beträchtlicher u[nd] weit mühsamer zu berechnen sein, als die durch \Saturn, die mögen dann andere nachholen. Sie wissen, dass ich die Elemente als variabel behandle; für den \AscNode, der jetzt zu meiner völligen Zufriedenheit abgethan ist,
\clearpage\SourceLeaf{262}\HistoricalHead{253}{R}{GAUSS AN OLBERS.}
\noindent habe ich 103 Gleichungen, die über \SourceUncertain{\(0''1\)}{\(0\overset{\prime\prime}{,}1\)} gehen, alle Elemente werden etwa 800---1000 Gleichungen fourniren. Die numerische Berechnung aller Gleichungen für alle 8 Oppositionen ist für Einen Menschen eine Arbeit von 2 Monaten. Ich halte mich übrigens überzeugt, dass keine andere Methode die 1000 Gleichungen so vollständig u[nd] so scharf in so kurzer Zeit (von 1 Jahre) geben kann, wie die meinige.

Die Beobachtung des H[er]rn \textsc{Schübler} in Stuttgardt würde sehr interessant sein, obwohl ich mit Ihnen ihre Zuverlässigkeit zu bezweifeln noch geneigt sein möchte. Ich bin überaus begierig auf Ihre Erklärung durch 4 magnetische Pole der Erde. Zu meiner grossen Beschämung muss ich indess bekennen, dass ich selbst nicht einsehe, wie man durch Zusammensetzung zweier Nadeln (vorausgesetzt, dass sie Eine gerade Linie bilden) jede Declination hervorbringen kann; ich begreife wohl, dass eine solche Nadel weniger magnetische Intensität haben, also langsamere Schwingungen machen muss, aber woher eine andere Inclination oder Declination erfolgen müsse, ist mir nicht recht klar. Da Sie jetzt an der Quelle unserer bewährtesten Kenntnisse von der Richtung der Magnetnadel sind, so würden Sie mich \textls[120]{unendlich} verpflichten, wenn Sie mir eine Anzahl vollständiger und recht zuverlässiger, \textls[120]{ungefähr} gleichzeitiger Bestimmungen an sehr voneinander entlegenen Punkten der Erde durch H[er]rn v. \textsc{Humboldt} oder \textsc{Biot} verschaffen könnten, wäre es auch nur ein halbes Dutzend. Aber Vollständigkeit (Decl[ination] u[nd] Inclination zugleich) ist die Hauptsache. Ich habe einige besondere Ideen über diesen Gegenstand, die ich auf diese Weise gern prüfen möchte, aber das Zusammensuchen würde mir erst sehr viele Arbeit kosten. Wird denn die schon so lange versprochene Arbeit von \textsc{Biot} über diesen Gegenstand nicht bald erscheinen, oder ist sie vielleicht schon erschienen?

Wenn Sie sich gelegentlich einmal nach der Bewegung u[nd] hauptsächlich nach dem \textls[120]{Verschluss} der Drehdächer auf den Sternwarten in Paris umsehen wollen, so erzeigen Sie uns damit eine sehr grosse Gefälligkeit.

Über den Kometen, den H[er]r \textsc{Bouvard} entdeckt haben soll, weiss ich noch nichts näheres, wir haben hier einige Nächte im Luchs herumgesucht, ohne etwas zu finden.

\noindent\hspace*{3\parindent}\underline{Vom 11. Sept.}

Durch einen Zufall war die Absendung des Vorstehenden nach Paris
\clearpage\SourceLeaf{263}\HistoricalHead{254}{L}{VARIA.}
\noindent einige Tage verschoben, was mir jetzt sehr lieb ist, nachdem ich Ihren Brief aus Bremen so eben erhalten habe. Meinen herzlichen Glückwunsch zu Ihrer Zurückkunft. Dass Sie nicht über Göttingen haben zurückreisen können, bedaure ich jetzt um so mehr, da ich \textsc{Lindenau}, der auch seit kurzem von seiner Reise zurück ist und mich sehr angelegentlich zu einem Besuche nach Gotha eingeladen hatte, bereits vor Empfang Ihres Briefes zugesagt hatte und also diesmal wieder Ihre gütige Erlaubniss, Sie in Bremen zu besuchen, nicht benutzen kann. Sind nächste Ostern keine dringenden Abhaltungen, so behalte ich mir diesen Besuch auf die Frühlingsferien vor, die dann glücklicherweise schon in eine angenehme Jahrszeit fallen.

Den 8. Sept[ember] habe ich auch, nachdem ich durch \textsc{Lindenau} von der Bewegung des Kometen etwas näheres erfahren hatte, diesen zum erstenmale beobachtet. Indess ist diese Beobachtung noch nicht reducirt, was nothwendig mit Rücksicht auf Refraction geschehen muss. Ungefähr war
\[
\text{Sept. 8.}\qquad 15^{\mathrm{h}}\,40'\qquad\text{AR.}\ \ 128^0\,13'\qquad\text{D.}\ +14^0\,55'.
\]
\noindent Ich werde wol die Beobachtungen meistens andern überlassen, da er zu einer gar zu unbequemen Zeit sichtbar ist, zumal für einen Astronomen, der nicht in seiner Sternwarte selbst wohnt. Eine einzige Beobachtung kostet mich einen ganzen Tag, da ich in Abwesenheit meiner geübtesten Schüler alle Reductionen selbst machen muss.

Das Blatt von den G[öttinger] G[elehrten] Anzeigen[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Werke VI, S. 356---357.]}\endgroup] lege ich zwar noch bei, es wird Ihnen aber jetzt überflüssig sein, da eine umständlichere Nachricht bereits im August Heft der M[onatlichen] C[orrespondenz\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Werke VI, S. 354---356.]}\endgroup] abgedruckt ist. H[er]r Dr. \textsc{Gerling}, dessen Probeschrift über die bei uns ringförmige \(\odot\)finsternis von 1820 jetzt abgedruckt ist[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{\textsc{Chr. L. Gerling}, \textit{Methodi proiectionis orthographicae usum ad calculos parallacticos facilitandos explicavit}\ .\ .\ ., Göttingen, 1812.]}\endgroup], kommt als Lehrer der Mathematik an das Lyceum zu Cassel und wird diese Stelle auf Michaelis antreten.

Ich muss eilig schliessen, da der König noch heute Morgen hier ankommt. Leben Sie wohl, verehrtester theuerster Freund, und erfreuen bald wieder mit einem Briefe\hfill Ihren ganz eigenen\hspace*{4em}\par
\noindent\hfill C. F. \textsc{Gauss}.\hspace*{1em}
\clearpage\SourceLeaf{264}\HistoricalHead{255}{R}{GAUSS AN OLBERS.}
\begin{center}BEMERKUNG.\end{center}
Die Handschrift des vorstehend unter [1.] abgedruckten Briefes wurde im Jahre 1921 durch D. \textsc{Grawe} und seinen Assistenten A. A. \textsc{Karamischew} in einem Buche der Bibliothek der Kiewer Sternwarte aufgefunden. Den Kern dieser Bibliothek bildet eine Sammlung von Büchern, die aus dem Nachlass von \textsc{Olbers} stammen und von den Erben an die Sternwarte zu Kiew verkauft worden sind. \textsc{Grawe} hat den Brief in dem in Odessa erscheinenden \textit{Journal \SourceUncertain{für}{fur} reine und angewandte Wissenschaft, Abteilung \SourceUncertain{für}{fur} die physikalischen, mathematischen und technischen Wissenschaften}, Band I, Heft 1, 1921, S. 3, 4 zuerst veröffentlicht. --- Die Handschriften der Briefe [2.] bis [6.] wurden im Mai 1925 durch Frau Professor \textsc{Sattler} geb. \textsc{Focke}, eine Ururenkelin von \textsc{Olbers}, in einer bis dahin verschlossen gewesenen kleinen Brieftasche unter Familienpapieren aufgefunden und durch Vermittlung von Dr. H. \textsc{Schneider} (damals Direktor der Landesbibliothek zu Wolfenbüttel) von Frau \textsc{Sattler} der Universitätsbibliothek zu Göttingen geschenkt. --- In der \textsc{Schilling-Kramer}schen Ausgabe des Briefwechsels \textsc{Gauss-Olbers} (W. \textsc{Olbers}, \textit{Sein Leben und seine Werke}, Band II, 1, 2 fehlen die vorstehenden 6 Briefe im Bande II, 1 an folgenden Stellen\SourceUncertain{:}{·} 1. auf S. 466 zwischen den Nrn. 239 und 240; 2. auf S. 496 zwischen den Nrn. 256 und 257\SourceUncertain{,}{;} 3. auf S. 500 zwischen den Nrn. 258 und 259\SourceUncertain{,}{;} 4. auf S. 502 zwischen den Nrn. 259 und 260; 5. auf S. 504 zwischen den Nrn. 260 und 261; 6. auf S. 510 zwischen den Nrn. 263 und 264.

Die Mitteilungen über \textsc{Gauss}' Berechnung der Störungen der Pallas in den vorstehenden Briefen befinden sich in voller Übereinstimmung mit den aus dem Nachlass im VII. Band der Werke ausführlich zusammengestellten Rechnungen und Ergebnissen. Im besonderen bestätigt sich, nach dem Briefe vom 31. März 1812 (S. \SourceUncertain{213}{218}), die in Band VII (S. 604) abgedruckte Überschlagsrechnung über das rationale Verhältnis der mittleren Bewegungen von Jupiter und Pallas, über die weitere Untersuchungen von \textsc{Gauss} nicht vorliegen.

\begin{flushright}\textsc{Brendel}, \textsc{Schlesinger}.\end{flushright}
\clearpage\endgroup

%% ---- begin parts/varia_43_IV_schumacher_265_317.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{265}\NoSourceHead
\pdfbookmark[0]{IV. Zum Briefwechsel Gauss-Schumacher.}{orig-div-varia_43_IV_schumacher_265_317-0}\hypertarget{orig-div-varia_43_IV_schumacher_265_317-0}{}\zlabel{orig-div-varia_43_IV_schumacher_265_317-0}\begin{center}\textbf{IV. Zum Briefwechsel Gauss-Schumacher.}\end{center}

\bigskip
\begin{center}[1.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 3. November 1823.\end{center}

\indent Nr. 189\,a.\par
Nur mit zwei Worten zeige ich Ihnen heute nochmals an\SourceUncertain{,}{.} theuerster Freund, dass ich unter dem heutigen Dato einen Wechsel auf \(4^{\mathrm{m}}\)/M.\,Gold a vista zahlbar an die Ordre des H[er]rn Archivraths G. \textsc{Kestner} in Hannover\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{ein Sohn von Werthers Lotte.}\endgroup{} zahlbar ausgestellt habe\SourceUncertain{,}{.} und bitte nochmals um Entschuldigung, dass ich Ihnen dadurch bis zum Empfang des Geldes für die Medaille einen kleinen Vorschuss zugemuthet habe.

\noindent\hspace*{\fill}Ganz der Ihrige\hspace*{3em}\par
\noindent\hspace*{\parindent}Göttingen 3. Nov. 1823.\hfill C. F. \textsc{Gauss}.\par

\bigskip\bigskip
\begin{center}[2.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 23. December 1824.\end{center}

\indent Nr. 228\,a.\par
Seit langer Zeit habe ich keine so betrübte Überraschung gehabt, wie vorgestern Abend durch den jungen \textsc{Klausen}. Er wurde mir angemeldet als ein Fremder, der mich allein zu sprechen verlange. Er meldete mir, er sei von Ihnen entlassen, wisse gar nicht\SourceUncertain{,}{.} was er anfangen solle, und sei nach Göttingen gekommen, meinen Rath zu erhalten. Meine erste Frage betraf natürlich die Ursache seiner Entlassung; er gestand dann, dass er das Unglück gehabt habe, das \textsc{Fortin}sche Barometer zu zerbrechen. Allein so empfindlich dieser Verlust Ihnen auch sein muss, so war ich doch überzeugt, dass
\clearpage\SourceLeaf{266}\HistoricalHead{257}{R}{GAUSS AN SCHUMACHER.}\HistoricalFoot{XII.}{33}
\noindent dies unmöglich die einzige Ursache sein konnte, und drang also in ihn, vollkommen aufrichtig und vollständig mir alles zu sagen\SourceUncertain{,}{.} da ich sonst gar nicht rathen könne. Er bekannte dann ein Paar Vorfälle mit Prof. \textsc{Hansteen}, die freilich verriethen, dass er wol oft seine Stellung vergessen und bei seinem gänzlichen Mangel an Weltbildung und Lebensart Ihnen wol manche harte Gedultsprobe aufgelegt haben mag. Übrigens aber meinte er, sei er sich nicht bewusst, jemals etwas Schlechtes gethan zu haben. Von Ihren Verdiensten um ihn sprach er dagegen mit dankbarer Rührung.

Da ich gar keine Möglichkeit sah, wie er auf längere Dauer hier seine Subsistenz hätte finden können, so schien es mir nicht rathsam zu veranlassen\SourceUncertain{,}{.} dass er so lange hier bliebe, bis auf einen Brief an Sie eine Antwort einlaufen könnte. Als ich aber diesen Punkt auch nur zu berühren anfing, erklärte er, dass dies gar nicht seine Meinung sei\SourceUncertain{,}{.} vielmehr wolle er auf der Stelle wieder zurück; es sei sein sehnlichster Wunsch, nur Ihre Gewogenheit wieder zu gewinnen, und dass er in seiner Rathlosigkeit mich nur um mein Fürwort hätte bitten wollen.

Nachdem ich diese Umstände überlegt hatte, sagte ich ihm, dass wenn seine Erzählung aufrichtig gewesen sei, ich hoffe, sein Fall würde nicht beyond redress sein, und dass ich ihm verspreche, meine Bitte mit der seinigen zu vereinigen. Zugleich aber schärfte ich ihm auf das Nachdrücklichste ein, dass er gewiss nicht \textls[120]{auf die Dauer} auf die Erneuerung Ihres Wohlwollens rechnen könne, wenn er in Zukunft nicht sich zusammennähme und über sich wachte, jenes immer zu verdienen u[nd] seine Stellung nie aus den Augen zu setzen. Dies hat er mir denn auch angelobt, indem er selbst bemerkte, wie sehr er fühle, dass schon die Dankbarkeit ihn dazu verpflichte, und er ist abgereiset u[nd] wird sich wol bald nach Eingang dieses Briefes Ihnen vorstellen, um sein Urtheil zu empfangen. Ich habe Ihnen alles erzählt, was ich selbst weiss. Da ich ihn in Apensen und hier nur eine so kurze Zeit gesehen habe, so kann ich natürlich über ihn nicht so \textls[120]{gründlich} urtheilen, wie Sie selbst, doch vielleicht in so fern unbefangener, als \textls[120]{Sie} wol oft durch seinen Mangel an Bildung zu leiden gehabt haben und ich nicht. \textls[120]{Mir} schien er ein argloses ungebildetes Naturkind zu sein, auch hat er \textls[120]{mir gar keine} Spur von Arroganz und Dünkel gezeigt. Dass er ausgezeichnete Talente hat, darüber sind wir beide einig. Ob er damit Charakter[-]\textls[120]{Energie} verbindet, werden Sie am besten wissen.
\clearpage\SourceLeaf{267}\HistoricalHead{258}{L}{VARIA.}
Lieber \textsc{Schumacher}! Sie haben sich bisher seiner wahrhaft väterlich angenommen, ist es also möglich, so lassen Sie ihn nicht sinken. Ohne Ihren Beistand möchten seine Anlagen für die Wissenschaft wol ganz verloren gehen.

Indessen, wenn Sie, wie ich hoffe, ihn auch jetzt wieder annehmen, so bin ich doch in Sorge, was einmahl künftig aus ihm werden soll. Die Geschichte mit dem Barometer, die vielleicht nicht die einzige ist, lässt mich fürchten, dass es ihm an Geschick für \textls[120]{praktische} Astronomie fehlt. Diese aber u[nd] der Lehrstand sind ja jetzt in Europa fast das Einzige, wie ein Mathematiker, der keine eignen Mittel hat, seine Subsistenz sichern kann. Sie wissen, wie unsre Akademien jetzt beschaffen sind, u[nd] nur wenn er etwas \textls[120]{ganz} Eminentes leistete, wäre einige Hoffnung, dass er einmahl in einer Akademie eine Versorgung finde, und \textls[120]{selbst} dann ist 99 gegen 1 zu wetten, dass das nicht glückt. Ob er nun einmahl ein Professoramt bekleiden kann, weiss ich nicht; Sie werden dies besser beurtheilen können. Fürchten Sie aber, dass er auch dazu sich nicht eignet, so weiss ich nicht, ob er nicht am besten thäte, irgend einen andern Beruf zu erwählen, z. B. als Militär oder sonst, und dann seine Musse nach Gefallen der Mathematik widmete. In der That, wenn man einmahl einen Brotberuf dabei nöthig hat, so ist es ziemlich einerlei, welcher es ist, ob man Anfängern das abc der Wissenschaften vorträgt, oder Schuhe macht. Die Frage bleibt eigentlich nur, bei welcher Arbeit man die meiste und sorgenfreieste Zeit übrig behält.

Nur das Eine will ich noch hinzusetzen\SourceUncertain{.}{,} dass wenn Züchtigung Besserung hervorbringen kann, die 2 oder 3 für ihn gewiss sehr harten Wochen ihm auf immer eine Lection sein werden.

Um heute die Post nicht zu verfehlen, muss ich schliessen und kann nur noch weniges hinzufügen. Meinen letzten Brief haben Sie hoffentlich erhalten. Ihre Kinder haben, hoffe ich, damals die Masern glücklich überstanden. Jetzt ist mein 2-ter Sohn davon befallen, u[nd] es steht zu erwarten, dass auch meine beiden jüngsten Kinder sie bekommen. Am meisten beunruhigt mich der Umstand, dass auch meine Frau sie noch nicht gehabt hat.

Es ist nun entschieden, dass ich nicht nach Berlin gehe. Mehr davon ein andermahl

\medskip\noindent\hspace*{.45\linewidth}von Ihrem stets treu ergebenen\par
\indent Göttingen den 23. Dezember 1824.\hfill C. F. G.\hspace*{2em}
\clearpage\SourceLeaf{268}\HistoricalHead{259}{R}{GAUSS AN SCHUMACHER.}\HistoricalFoot{}{33*}
\begin{center}[3.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Varrel\SourceUncertain{,}{.} 23 Jun[ius] 1825.\end{center}
\noindent\hspace*{4em}Nr.\ 253\,a.\par
Zu meinem Verdruss bemerke ich erst jetzt\SourceUncertain{,}{.} mein theuerster Freund, dass ich Ihnen die Richtung von Neuwerk nach Langwarden ganz unrichtig angegeben habe. Ich hatte die Azimuthe in Beziehung auf eine Parallele mit dem Göttinger Meridian angesetzt:

\noindent\hspace*{6em}\begin{tabular}{@{}r@{.}l@{\quad}l}
159&6 & Langwarden\\
191&3 & Eiderstedt\\
263&50 & Marne\\
351&48 & Bremerlehe
\end{tabular}\par
\noindent und daraus Ihnen die Richtungen vermuthlich in folgender Form angegeben:

\noindent\hspace*{6em}\begin{tabular}{@{}r@{.}l@{\quad}l@{\hspace{8em}}l}
\multicolumn{1}{r@{\phantom{.}}}{0} & & Langwarden & \\
31&57 & Eiderstedt & immer von der linken\\
104&44 & Marne & zur rechten zählend\\
192&42 & Bremerlehe. &
\end{tabular}\par
\noindent Allein das Azimuth von Langwarden ist durch Versehen ganz unrichtig und [es] soll[t]e das Complement zu \(180^0\) stehen, also

\noindent\hspace*{6em}\begin{tabular}{@{}r@{.}l@{\quad}l}
20&54 & Langwarden\\
191&3 & Eiderstedt\\
263&50 & Marne\\
351&48 & Bremerlehe.
\end{tabular}\par
\noindent Also, von Langwarden aus gezählt \textls[120]{sollte sein}:

\noindent\hspace*{6em}\begin{tabular}{@{}r@{.}l@{\quad}l}
\multicolumn{1}{r@{\phantom{.}}}{0} & & Langwarden\\
170&9 & Eiderstedt\\
242&56 & Marne\\
330&54 & Bremerlehe.
\end{tabular}\par
Das Wetter ist mir hier erstaunlich ungünstig; in den 3 Tagen seit meinem letzten Briefe habe ich für die Hauptwinkel nicht das allergeringste machen können. Vor dem 27. kann ich also nicht in Langwarden sein, und dann auch nur in dem Fall, wenn von jetzt an das Wetter gut wird. Die Nächte sind oft hell und die Vormittage, wo aber nichts gescheites zu sehn ist, die Nachmittage aber fast beständig trübe.
\clearpage\SourceLeaf{269}\HistoricalHead{260}{L}{VARIA.}
\indent Mit meinem Befinden noch wenig besser. Dass es Ihnen besser gehe wünscht herzlich\hfill\hbox to .36\textwidth{Ihr ganz eigener\hfill}\par
\noindent\hfill C. F. G.\hspace*{2em}\par

\bigskip\bigskip
\begin{center}[4.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Ohne Datum\SourceUncertain{,}{.} etwa 20. Januar 1830.\end{center}
\indent Nr. 374a.\par
Anliegend übersende ich Ihnen, mein theuerster Freund, denn auch das Blatt, welches mir \textsc{Tychsen} über die Inschrift auf dem Armbande zugestellt hat. Es ist ganz unnöthig, das Armband selbst zu sehen\SourceUncertain{,}{.} da Ihre Versicherung, dass die Copie mit Genauigkeit gemacht ist, zureicht. Jch weiss hier in Göttingen keinen andern Orientalisten, von dem eine Entzif[f]erung erwartet werden konnte.

Recht sehr danke ich für die gefällige Übersendung der Cambridge-Probleme und des Microscops[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vergl. \textsc{Schumacher} an \textsc{Gauss} vom 30. Dezember 1829 und 5. Januar 1830, Werke XI, 1, S. 53, 54; es handelte \SourceUncertain{sioh}{sich} um ein Mikroskop zur Sichtbarmachung der \textsc{Brown}schen Molekularbewegungen.]}\endgroup]. Bis jetzt habe ich mit letzterm keinen ordentlichen Versuch anstellen können, da ich theils in der letzten Zeit sehr mit Geschäften überhäuft gewesen bin, theils das Wetter immer sehr trübe gewesen ist. Dem letztern Umstande schreibe ichs zu, dass ich bei einem Versuche (an dem Tage, wo ich es empfing u[nd] wo es auch schon sich der Dämmerung etwas näherte) keine Bewegung der Theilchen bemerken konnte. Beim ersten kräftigen Tageslichte will ich aber den Versuch wiederhohlen.

Es ist mir sehr lieb, dass Sie Ihre Messungen bis an den Sund ausdehnen wollen. Damit wir uns in Beziehung auf Ihre Fragen meine Methode betreffend verstehen, muss ich bemerken, dass ich meine Hauptdreiecke auf zwei unter sich ganz und gar verschiedene Arten berechnet habe, die mir beide eigenthümlich sind, die eine wenigstens rücksichtlich der Rechnungsmethoden, die andere auch ihrem ganzen Wesen nach. Es handelt sich nemlich von der Frage, wie man die eigentlichen Resultate der Messungen darstellen soll, d. i. durch was für zwei Grössen man den Platz eines jeden vorkommenden Punkts ausdrücken soll. Es liesse sich hier eine grosse Mannigfaltigkeit von Arten angeben, die \textls[120]{alle} ihren besondern Werth haben, so dass zu einem Zweck diese,
\clearpage\SourceLeaf{270}\HistoricalHead{261}{R}{GAUSS AN SCHUMACHER.}
\noindent zu einem andern eine andere vortheilhafter sein kann. Die zwei Arten, die ich bei meinen Dreiecken vollständig durchgeführt habe, sind

\indent\phantom{I}I) Darstellung eines jeden Punktes durch seine Länge und Breite,

\indent II) Darstellung eines jeden Punktes durch zwei Zahlen \(x\), \(y\), die als Coordinaten in plano aufgetragen\SourceUncertain{,}{.} eine in den kleinsten Theilen dem Original ähnliche Figur geben. — Diese letztere Bedingung lässt sich bekanntlich auf unendlich viele Arten erfüllen. Für meine Zwecke war es am meisten angemessen, die Willkür so zu bestimmen, dass Ein gegebener Meridian 1) durch eine gerade Linie und 2) nach seiner ganzen Länge in einerlei Maassstab dargestellt werden soll. Unter andern Umständen würde ich eine andere Auflösung gewählt haben.

Was nun \textls[120]{Sie} betrifft, so hängt die Frage\SourceUncertain{,}{.} ob es vortheilhafter für Sie ist I und II zu wählen (falls Sie nemlich nicht beide anwenden wollen)\SourceUncertain{,}{.} davon ab,

{\leftskip=2.5em\hangindent=2.5em\hangafter=1\noindent ob Sie es \textls[120]{bloss mit den Hauptdreieckspunkten zu thun haben} und jedenfalls von allen diesen Punkten Länge und Breite haben wollen\SourceUncertain{.}{,}\par}

{\leftskip=2.5em\hangindent=2.5em\hangafter=1\noindent oder ob sie es bloss mit den Hauptdreieckspunkten zu thun haben\SourceUncertain{,}{.} aber bloss Längen und Breiten eines Theils derselben ein Interesse haben, z. B. der letzten,\par}

{\leftskip=2.5em\hangindent=2.5em\hangafter=1\noindent oder ob sie es auch noch mit manchen anderen Punkten zu thun haben\SourceUncertain{,}{.} an deren Länge und Breite Ihnen gar nichts gelegen ist.\par}

Im ersten Fall wäre die Methode I allein anzurathen und es wäre thöricht, Nro II anzuwenden.

Im zweiten Fall wird es ziemlich gleichgültig sein, welche von beiden Sie wählen, und im dritten wird die Methode II um so entschiedener den Vorzug haben, je grösser die Anzahl der Punkte ist, an deren Länge und Breite Ihnen nichts gelegen ist.

Die Behandlung der Messungen nach der Methode II ist fast eben so leicht, als ob alles wirklich in Einem Plano wäre, insofern jene sich nicht gar zu weit von dem Fundamental[-]Meridian nach Ost oder West erstrecken. Wird der Göttingen-Altonasche Meridian gewählt, so liegt Copenhagen noch nicht zu weit östlich (circa 166\,000 Meter) (meine westlichsten, Bentheim etc.,
\clearpage\SourceLeaf{271}\HistoricalHead{262}{L}{VARIA.}
\noindent liegen weiter, ohne dass die Rechnung aufgehört hätte, bequem zu sein\SourceUncertain{)}{]}. Die Modificationen beruhen auf sehr einfachen Formeln, die ich Ihnen demnächst gern mittheilen werde. Eben so ist auch die Berechnung der Länge u[nd] Breite eines Orts und des Winkels, welchen dessen wirklicher Meridian mit der Abscissenlinie macht, aus den Coordinaten, so wie die Berechnung der wirklichen Länge einer Dreiecksseite (die in der Darstellung unvermeidlich immer desto mehr vergrössert wird, je mehr man sich vom Grundmeridian entfernt) nach meinen Methoden ganz leicht, sobald man die erforderlichen Hülfstafeln\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{die bloss von der Abplattung abhängen, d. i. nicht mit von der absoluten Grösse des Erdsphäroids.}\endgroup{} construirt hat. Ich habe dergleichen für \textsc{Walbecks} Abplattung zu meinem Gebrauch berechnet und berechnen lassen, werde sie aber mit der Zeit für \textsc{Schmidts} neueste Abplattung umarbeiten.

Eben so gehören auch zu meiner Methode I einige Hülfstafeln, von denen das vorige gilt. Allein ich muss zugleich bemerken, dass diese Hülfstafeln in ihrer Ausdehnung nur in so fern nöthig sind, als man geodätische Messungen aus \textls[120]{meinem} Gesichtspunkte betrachtet. Ich sehe nemlich als Ideal-Ziel an, dass die gegenseitige Lage so genau dargestellt werden soll, als es nur heut zu Tage der Zustand der Kunst verstattet\SourceUncertain{,}{.} in so fern ist aber bei Länge und Breite die Rücksicht auf diejenige Genauigkeit\SourceUncertain{,}{.} die man durch astronomische Beobachtung erreichen kann, eine völlige Verrückung des Gesichtspunktes, und gibt einen ganz falschen Maassstab. Der Astronom ist zufrieden, wenn er Breite auf \(1''\) höchstens \SourceUncertain{\(0''5\)}{\(0\overset{\prime\prime}{,}5\)}, Länge auf \(3''\)---\(5''\) bestimmen kann, weiter gehn seine Mittel nicht. Das wäre aber eine Barbarei bei dem Geodäten. Mein Princip ist, wenn Längen und Breiten zur Darstellung der Plätze gewählt sind, so müssen diese so scharf berechnet werden\SourceUncertain{.}{,} dass man aus ihnen wieder rückwerts die Messungen wenigstens eben so genau berechnen könnte, als sie angestellt sind. Also z. B. aus Länge und Breite \(\lambda\), \(\beta\)\SourceUncertain{;}{:} \(\lambda'\), \(\beta'\); \(\lambda''\), \(\beta''\) von drei Plätzen, etwa so weit von einander entfernt, wie die kleinern Seiten in grossen Dreieckssystemen zu sein pflegen, soll man rückwerts wieder die Winkel des Dreiecks wenigstens auf eine halbe oder viertel Secunde genau berechnen können. Zu \textls[120]{dem} Zweck aber müssen Längen und Breiten wenigstens auf 3 bis 4 Decimalen genau mit Sicherheit berechnet werden können:
\clearpage\SourceLeaf{272}\HistoricalHead{263}{R}{GAUSS AN SCHUMACHER.}
\noindent wenigstens erfordert die Würde der Theorie\SourceUncertain{,}{.} dass die Mittel dazu vorhanden sind (und wo möglich mit \textls[120]{Leichtigkeit} angewandt werden können). Das leisten meine Methoden\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{D. i. der \textls[120]{Gebrauch} ist immer leicht, aber die ächte \textls[120]{Ableitung} der Formeln beruhet grossentheils auf sehr subtilen Untersuchungen.}\endgroup; wer sich aber mit einer Decimale in Länge und Breite begnügen will\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{oder mit einer Genauigkeit nicht viel grösser als die der sonst üblichen Methoden.}\endgroup, wird aller oder der meisten solcher Hülfstafeln ganz entbehren können.

Besitzt man die Resultate in der Form II, so ist von der Projectionsart einer Carte natürlich keine Frage mehr\SourceUncertain{;}{:} man hat die Data unmittelbar, und braucht nur etwa noch die Coordinaten von einem Dutzend Kreuzungspunkten des Längen und Breitennetzes zu haben, die sich leicht berechnen lassen (wieder mit Hülfstafeln, wenn es sehr scharf sein soll). Hat man aber die Resultate in der Form I, so wird man eine beliebige Projection wählen; im \textls[120]{Allgemeinen} ist die Stereographische jeder andern vorzuziehen\SourceUncertain{;}{:} aber bei einer \textls[120]{kleinen} Fläche werden \textls[120]{alle} Projectionen die homöomör sind (in den kleinsten Theilen ähnlich) auf dem Papier sich gar nicht von einander unterscheiden.

\begin{flushright}Stets und ganz\hspace*{7em}\\
der Ihrige\hspace*{1em}\\
C. F. G.\hspace*{1.6em}\end{flushright}

P.S. Noch eine Anfrage: Vor einigen Tagen war einer Namens \textsc{Dunker} aus Hamburg bei mir u[nd] berief sich auf eine Empfehlung, die Sie mir seinethalben geschrieben hätten. Ich erinnere mich einer solchen nicht. Was ist an diesem \textsc{Dunker}?

\bigskip\bigskip\Needspace{10\baselineskip}
\begin{center}[5.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 3. September 1830.\end{center}
\noindent\hspace*{4em}Nr. 383a.
\begin{center}Theuerster \textsc{Schumacher}.\end{center}
Ich eile Ihnen anzuzeigen, dass der Aufenthalt meines Sohnes entdeckt ist. Er ist in Nienburg. Er ist nicht ganz so tief gesunken, wie Sie viel-
\clearpage\SourceLeaf{273}\HistoricalHead{264}{L}{VARIA.}
\noindent leicht aus meinem Briefe schliessen konnten: allein seine Existenz in Europa ist verscherzt, gründliche Besserung ist nur möglich, wenn er in fremdem Welttheile ohne den Rückhalt der Hoffnung, dass ich mich seiner weiter annehmen werde, bloss auf sein eigenes Betragen angewiesen ist.

Ich bin im Begriff, ihn selbst nach Bremen zu bringen, als dem nächsten Orte, wo ich eine baldige Überfahrt nach Nordamerika, gleichviel nach welchem Orte, für ihn hoffen kann. Ich würde vielleicht gleich nach Hamburg mit ihm gegangen sein, wo solche Gelegenheiten ohne Zweifel noch häufiger sind, wenn ich nicht ängstlich gewesen wäre, dass Sie vielleicht gar nicht mehr dort oder in der Nothwendigkeit sein könnten, bald abzureisen, und ohne Ihre kräftige Mitwirkung und Rath würde ich in Hamburg ganz verlassen gewesen sein. Immer aber bitte ich Sie, eventualiter auf den Fall, dass in Bremen Gelegenheiten der Art gar zu selten sein sollten, sich in Hamburg nach dem Erforderlichen umzuhören. Sehr wichtig würde mir, insofern ich Auswahl hätte, auch die Persönlichkeit des Kapitains oder der sonstigen Schiffsgesellschaft sein --- doch wozu das Einzelne! Sie denken sich vielleicht in meine Lage und die obwaltenden Bedürfnisse hinein. Wenn Sie mir schreiben, so adressieren Sie an \textsc{Olbers}.

Mit zerrissenem Herzen\par
\noindent\hfill der Ihrige\hspace*{3em}\par
\indent den 3. September 1830.\hfill G.\hspace*{1.5em}\par

\bigskip\Needspace{13\baselineskip}
\begin{center}[6.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 6. Mai 1836.\end{center}
\noindent\hspace*{3\parindent}Nr\textperiodcentered\ 533\,a.\par
Von Herrn \textsc{Peters} habe ich heute, mein theuerster Freund, die magnetischen Probebeobachtungen erhalten.

Ich sehe, dass diese darin bestehen: dass immer sechs mahl von \(20''\) zu \(20''\) der Stand aufgezeichnet, dann aus allen das Mittel genommen und als der für das Mittel der Zeiten giltige Stand betrachtet ist.

Weitere, zur Sache nöthige Erklärungen sind nicht beigefügt.

Dieses Verfahren ist aber schlechthin unzulässig.

1) Das Beobachten von \(20''\) zu \(20''\) ist nur dann erlaubt, wenn \textls[120]{wirklich}
\clearpage\SourceLeaf{274}\HistoricalHead{265}{R}{GAUSS AN SCHUMACHER.}\HistoricalFoot{XII.}{34}
\noindent\textls[120]{die Schwingungsdauer} der Nadel \(20''\) oder nur einige Zehntel einer Secunde davon verschieden ist.

Die Schwingungsdauer hat aber H[err] \textsc{Peters} gar nicht mitgetheilt.

Früher war sie, wie ich mich erinnere, \textls[120]{viel} kleiner und es ist nicht wahrscheinlich, dass sie so viel zugenommen hat. Auch finde ich bei näherer Discussion der Beob[achtungen] innere Gründe genug, um durchaus nicht für glaublich zu halten, das \(20''\) die Schwingungsdauer ist.

Das Aufzeichnen in Intervallen, die von der Schwingungsdauer \textls[120]{erheblich} verschieden sind, gibt aber Resultate, die schlechterdings unbrauchbar sind.

Mit der wenigstens ziemlich scharfen Bestimmung der Schwingungsdauer muss, ehe irgend sonst etwas geschehen kann, der \textls[120]{Anfang} gemacht werden. Es versteht sich von selbst, dass man zu diesem Zweck die Nadel \textls[120]{grosse} Schwingungen machen lassen und die Vorübergänge vor einem, nahe bei der Mitte des Bogens liegenden Theilstrich beobachten muss. Die Behandlung ist dann diese: Wären solche Vorübergänge z. B.

\begin{center}
\begin{tabular}{@{}l@{\quad}l@{\qquad}l@{\qquad}r@{}}
\(a\) & steigend & \multicolumn{2}{l}{so würde\SourceUncertain{,}{.} Beobachtung als absolut genau betrachtet,}\\[2pt]
\(b\) & fallend & \(\tfrac{1}{2}\,(a+b)\) & \\[2pt]
\(a'\) & steigend & \(\tfrac{1}{2}\,(b+a'\) & in arithmetischer Progession\\[2pt]
\(b'\) & fallend & \(\tfrac{1}{2}\,(a'+b'\) & fortgehen, deren Differenz die\\[2pt]
\(a''\) & steigend & \(\tfrac{1}{2}\,(b'+a''\) & verlangte Schwingungsdauer ist.\\[2pt]
\multicolumn{2}{c}{etc.} & \hspace*{1.5em}etc. & \\
\end{tabular}
\end{center}

\noindent Aus dem ersten halben Dutzend sucht man aber nur den genäherten Werth\SourceUncertain{.}{,} überlässt dann die Nadel sich selbst, geht nach \(\tfrac{1}{4}\) oder \(\tfrac{1}{2}\) Stunde wieder dabei, macht ähnliche Aufzeichnungen, deren Resultate man dann leicht an die ersten \textls[120]{anknüpfen}, d. i. beurtheilen kann, \textls[120]{wieviel} Schwingungen dazwischen gewesen, woraus sich dann die Dauer Einer Schwingung schärfer ergibt.

Ist \(\theta\) die Schwingungsdauer, oder vielmehr die nächste runde Zahl an Secunden oder \textls[120]{Uhrschlägen} (wenn man nicht an einer Secunden Uhr beobachtet), so sind zu den Terminsbeob[achtungen], die zur Bestimmung des Standes
\clearpage\SourceLeaf{275}\HistoricalHead{266}{L}{VARIA.}
\noindent für die Zeit \(T\) dieneu sollen, die Aufzeichnungen in den Momenten
\begin{center}
\begin{tabular}{l|c|cl}
\(T-\tfrac{5}{2}\theta\) & \multicolumn{1}{c}{} & \(\alpha\) & \\
\(T-\tfrac{3}{2}\theta\) & \multicolumn{1}{c}{anzustellen,} & \(\beta\) & \\
\(T-\tfrac{1}{2}\theta\) & \multicolumn{1}{c}{} & \(\gamma\) & \\
\(T+\tfrac{1}{2}\theta\) & \raisebox{.6\baselineskip}[0pt][0pt]{welche Scalen-} & \(\delta\) & \raisebox{.6\baselineskip}[0pt][0pt]{\qquad bezeichnen will.}\\
\(T+\tfrac{3}{2}\theta\) & theile ich mit & \(\varepsilon\) & \\
\(T+\tfrac{5}{2}\theta\) & & \(\zeta\) &
\end{tabular}
\end{center}

2) Müssen aber auch diese Aufzeichnungen selbst anders behandelt werden. Man setzt nämlich
\[
\begin{array}{l@{\;=\;}l}
\tfrac{1}{2}(\alpha+\beta) & p\\
\tfrac{1}{2}(\beta+\gamma) & q\\
\tfrac{1}{2}(\gamma+\delta) & r\\
\tfrac{1}{2}(\delta+\varepsilon) & s\\
\tfrac{1}{2}(\varepsilon+\zeta) & t
\end{array}
\qquad\qquad
\begin{array}{c}
\text{und hat dann das Endresultat}\\[6pt]
=\dfrac{p+q+r+s+t}{5}\,.
\end{array}
\]
\noindent Die partiellen Mittel \(p\), \(q\), \(r\), \(s\), \(t\) dürfen, ausserordentliche Fälle abgerechnet, von einander nicht mehr als einige Zehntel differiren\SourceUncertain{,}{.} sonst hat man schlecht beobachtet.

Wenn ich die eingesandten Beob[achtungen] auf diese Art behandle, so zeigen sich zuweilen enorme Differenzen, z. B. von \(10^{\mathrm{h}}\,15'\,43''\ .\ .\ .\ 10^{\mathrm{h}}\,17'\,23''\)
\[
\begin{array}{rl@{\qquad\qquad}rl}
441.0 & =\alpha & & \\
 & & 459.0 & =p\\
477.0 & =\beta & & \\
 & & 459.25 & =q\\
441.5 & =\gamma & & \\
 & & 458.15 & =r\\
474.8 & =\delta & & \\
 & & 465.05 & =s\\
455.3 & =\varepsilon & & \\
 & & 467.15 & =t\text{[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup]}\\
479.0 & =\zeta & &
\end{array}
\]
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{In der Handschrift ist die Zahl für \(\varepsilon\) in 435.3, die für \(s\) in 455.05 und die für \(t\) in 457.65 mit Bleistift korrigiert und an den Rand\SourceUncertain{,}{.} ebenfalls mit Bleistift, eine zusammenfassende Klammer mit der Zahl 457.82 geschrieben. Diese Bleistiftzahlen scheinen von \textsc{Schumacher}s Hand herzurühren.]}\endgroup
Man kann bei so ungeheuren Differenzen wie hier zwischen \(r\) und \(t\) (falls nicht grobe Schreibfehler gemacht sind) kaum zweifeln\SourceUncertain{,}{.} dass \(20''\) nicht die rechte Schwingungsdauer gewesen.
\clearpage\SourceLeaf{276}\HistoricalHead{267}{R}{GAUSS AN SCHUMACHER.}\HistoricalFoot{}{34*}
Sehen Sie, wie die nahe gleichzeitigen Beobachtungen für das Moment quaest[ionis] hier harmoniren. Ich sage \textls[120]{nahe} gleichzeitigen Beobachtungen, insofern der \textls[120]{Stand} der Uhr \(-\,1'\,27''\,96\ .\ .\ .\ 1'\,21''\,32\) [war], was ich so verstehe, dass die Uhr zu wenig gezeigt hat.

\begin{center}Göttingen für \(10^{\mathrm{h}}\,18\).\end{center}
\[
\left.\begin{aligned}
p&=651.50\\
q&=651.35\\
r&=651.15\\
s&=651.25\\
t&=651.25
\end{aligned}\right\}\ \text{Mittel }651.30
\]

Eine Abschrift aller hiesigen Resultate machen zu lassen, wäre diesmahl ganz unnöthig\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Ich lege doch noch die eben von Dr. \textsc{Goldschmidt} erhaltene Abschrift des Extracts bei.}\endgroup, da die dortigen Beob[achtungen], wenn eine falsche Schwingungsdauer zum Grunde liegt, als nicht vorhanden angesehen werden müssen\SourceUncertain{,}{.} da sich gar nichts daraus schliessen lässt.

Es ist endlich auch dafür zu sorgen, dass die Nadel keine so sehr grossen Schwingungen macht, wie in dem angeführten Beispiel. 36 Scalentheile ist \textls[120]{weit} über dem erlaubten. Kommen durch Zufälle grössere Schwingungen in die Nadel, so muss solc heerst mit einem Hilfsstabe beruhiget werden. Dies ist aber allerdings eine Kunst, die gelernt sein will, und sich nicht in einem kurzen Briefe entwickeln lässt. Ich brauche dazu bei meinen mündlichen Vorträgen immer ein Paar Stunden.\hfill Stets der Ihrige\hspace*{4em}

Göttingen, den 6. Mai 1836.\hfill C. F. \textsc{Gauss}.

\begin{center}Äusserst eilig.\end{center}

\bigskip\bigskip
\begin{center}[7.]\end{center}
\begin{center}\textsc{Schumacher} an \textsc{Gauss}.\quad Altona, 22. September 1836.\end{center}

\hspace*{2\parindent}Zu Nr. 564, {\small [Briefwechsel, Band III, S. 123, Nachschrift.]}

\{\textsc{Rümcker} schickt mir eben ein artiges Problem, welches ich nicht kannte. Ist es sonst schon bekannt?
\clearpage\SourceLeaf{277}\HistoricalHead{268}{L}{VARIA.}
Es ist eine Ellipse und in ihrer Ebene ein Punkt ausserhalb gegeben. Aus dem Punkte Tangenten an die Ellipse zu ziehen, ohne einen Zirkel zu gebrauchen

\noindent\begin{minipage}[c]{0.39\textwidth}\centering
\begin{tikzpicture}[x=0.0085cm,y=-0.0085cm,line width=0.6pt,font=\sffamily\small]
\draw (309,708) ellipse [x radius=269,y radius=153];
\draw (78,910)--(300,370)--(205,950);
\draw (300,370)--(440,940);
\draw (300,370)--(553,885);
\draw (220,567)--(220,857);
\draw (119,815)--(269,560);
\draw (345,555)--(515,808);
\draw (396,565)--(415,840);
\draw (22,648)--(598,633);
\node at (328,362) {A};
\node at (203,545) {b};
\node at (283,538) {c};
\node at (320,535) {d};
\node at (405,540) {e};
\node at (40,623) {F};
\node at (568,603) {G};
\node at (210,686) {f};
\node at (413,684) {g};
\node at (96,826) {b'};
\node at (537,810) {e'};
\node at (233,880) {c'};
\node at (401,873) {d'};
\node at (100,915) {B};
\node at (226,940) {C};
\node at (458,920) {D};
\node at (563,868) {E};
\end{tikzpicture}
\end{minipage}\hfill\begin{minipage}[c]{0.58\textwidth}
\noindent \(A\) sei der Punkt, man ziehe 4 beliebige, die Ellipse schneidende Linien durch den Punkt \(A\)
\begin{center}\(AB\), \(AC\), \(AD\), \(AE\),\end{center}
\noindent verbinde dann die Punkte \(b\,c'-b'c-d\,e'-d'e\) mit Linien, die sich in \(f\), \(g\) schneiden. Eine Linie durch \(f\), \(g\) gezogen schneidet die Ellipse in den gesuchten Berührungspunkten \(F\), \(G\). Ich möchte glauben, dass es von ihm selbst wäre; denn offenbar hat er eine Linie zuviel gezogen und kann mit 3 Linien durch \(A\), welche die Ellipse schneiden, ausreichen.\}
\end{minipage}

\bigskip\Needspace{13\baselineskip}
\begin{center}[8.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen 28. September 1836.\end{center}
\indent\qquad Nr.\ 564\,a.

Für die Mittheilung des artigen \textsc{Rümcker}schen Satzes danke ich ergebenst, ich erinnere mich nicht, ihn sonst wo gelesen zu haben.

Sie bemerken mit Recht, dass \textsc{R[ümcker]} zu viel Linien zieht, und dass man anstatt mit 4 Linien, mit dreien ausreiche.

\noindent\begin{minipage}[c]{0.38\textwidth}\centering
\begin{tikzpicture}[x=0.0085cm,y=-0.0085cm,line width=0.6pt,font=\sffamily\small]
\draw[rotate around={-22:(465,250)}] (465,250) ellipse [x radius=135,y radius=70];
\draw (350,80)--(402,337);
\draw (350,80)--(518,315);
\draw (65,400)--(430,195);
\draw (65,400)--(518,315);
\draw (381,223)--(518,315);
\draw (430,195)--(402,337);
\draw[dashed] (65,400)--(590,175);
\node at (355,50) {P};
\node at (50,425) {p};
\node at (353,205) {A};
\node at (437,168) {B};
\node at (402,365) {a};
\node at (540,340) {b};
\node at (433,285) {Q};
\node at (338,283) {o};
\node at (600,155) {O};
\end{tikzpicture}
\end{minipage}\hfill\begin{minipage}[c]{0.6\textwidth}
\indent Ich bemerke dazu noch, dass auch das noch zuviel ist und dass man mit zweien ausreicht. Sind diese \(PAa\) und \(PBb\), ferner \(p\) der Durchschnitt von \(AB\) und \(ab\), \(Q\) der Durchschnitt von \(Ab\) und \(Ba\), so sind \(o\), \(O\) (die Durchschnitte der Ellipse mit \(PQ\)) die gesuchten Punkte.

\indent\qquad Mit herzlichen Grüssen
\end{minipage}

\noindent\hspace*{\parindent}Göttingen 28. September 1836.\hfill G.\hspace*{2em}
\clearpage\SourceLeaf{278}\HistoricalHead{269}{R}{SCHUMACHER AN GAUSS.}
\begin{center}[9.]\end{center}
\begin{center}\textsc{Schumacher} an \textsc{Gauss}.\quad Altona, 5. Januar 1838.\end{center}
\indent Zu Nr. 603, {\small [Briefwechsel, Band III, S. 191 am Anfang ist einzufügen\SourceUncertain{],}{]:}}

\{Ich war grade bei dem Empfange Ihres letzten Briefes, mein theuerster Freund, im Begriff einen Brief an Herrn v. \textsc{Humboldt} zu senden, mit dem ich jetzt wegen einer unangenehmen Streitsache in Correspondenz bin, habe aber den Brief nach reiferer Überlegung cassirt und von neuem geschrieben. Dies hat meine Antwort an Sie verzögert. Die Streitsache betrifft \textsc{Bessel} und \textsc{Encke}. Der letzte hat gegen den ersten seit einiger Zeit sein Betragen auf eine auffallende Art verändert. Sie wissen, dass er seine Anstellung in Berlin hauptsächlich \textsc{Besseln} verdankt. Er verdankt ihm noch mehr, denn ich war bei meiner vorletzten Anwesenheit in Berlin selbst bei einer Unterredung zugegen, in der \textsc{Bessel} den damaligen Plan, \textsc{Argelandern} mit \textsc{Encke} vereint an der Berliner Sternwarte anzustellen (den einen für Beob[achtungen], den andern für Rechnungen) auf das heftigste bestritt und darauf drang, dass \textsc{Encke} \textls[120]{allein} die Direction haben müsse. Dem ohnerachtet behauptet \textsc{Encke}, \textsc{Bessel} habe \textsc{Argelandern} an der Berliner Sternwarte anbringen wollen, er wolle ihn (\textsc{Encken}) unterdrücken, behandele ihn mit Superiorität u. s. w. Da Sie \textsc{Bessel} kennen, so werden Sie leicht einsehen, dass \textsc{Encke} sich irrt. Superiorität ist allerdings auf \textsc{Bessels} Seite, aber die Sucht, sie fühlen zu lassen, hat \textsc{Bessel} gewiss nicht. Der eigentliche Grund mag wohl darin liegen, dass \textsc{Bessel} die \textls[120]{Nothwendigkeit} eines Fluidums im Weltraume (Herr v. \textsc{Humboldt} nennt dies Fluidum sehr treffend \textsc{Enckes} Lebens-Fluidum nicht anerkennt und die Erscheinungen auch aus andern Gründen erklären zu können glaubt, ohngefähr wie Sie mir einmal sagten, \textsc{Dangos} Cometenbeob[achtungen] liessen sich gegen \textsc{Enckes} Behauptung, dass er sich in der Kennziffer eines Logarithms geirrt habe, vertheidigen[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vergl. oben Nr. 37, S. 172ff.]}\endgroup]. Bisher blieben die Äusserungen dieser Verstimmung nur in Privatbriefen und Privatmittheilungen, jetzt hat \textsc{Encke} aber im Jahrbuch für 1839[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Astronomisches Jahrbuch für 1839, Berlin 1837, S. 269.]}\endgroup] \textsc{Bessel} öffentlich angegriffen, und behauptet, eine ihm von \textsc{Bessel} mitgetheilte Erklärung des Mangels an Festigkeit der \textsc{Repsold}schen Passageninstrumente (dieser Mangel an Festigkeit lag nicht in
\clearpage\SourceLeaf{279}\HistoricalHead{270}{L}{VARIA.}
\noindent dem Instrumente, sondern in der Art, wie \textsc{Bessel} es aufstellte und verschwand als er sein früheres Verfahren änderte) scheine ihm \textls[120]{inneren Widerspruch} zu enthalten, ohne dabei \textsc{Bessels} Erklärung zugleich mit der Anklage bekannt zu machen. \textsc{Bessel} konnte zu einer solchen Beschuldigung nicht schweigen und hat mir einen Aufsatz für die astron[omischen] Nachrichten gesandt, der jene Erklärung enthält und ein paar nicht eben verbindliche Schlussworte für \textsc{Encke} hat.

Herr v. \textsc{Humboldt} und ich haben uns alle Mühe gegeben, \textsc{Encken} zu einer Erklärung zu bewegen, dass er sich geirrt habe, aber bisher, und wohl auch für immer, ohne Erfolg, obgleich es scheint, dass er einsieht, dass in \textsc{B[essels]} Erklärung kein Widerspruch lag, und so wird denn \textsc{Bessels} Aufsatz wohl gedruckt[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{F. W. \textsc{Bessel}, \textit{Eine Bemerkung über die Aufstellungsart beweglicher Instrumente,} Astronomische Nachrichten Bd. 15, 1838, Nr. 344, Spalte 121---126.]}\endgroup]. Das ist der Gegenstand meiner jetzigen Correspondenz mit Herrn v. \textsc{Humboldt}. Er schreibt mir, dass er sich Stundenlang mit \textsc{Encken} Mühe gegeben habe, aber\par
\noindent\hspace*{\parindent}»der raisonnirte\SourceUncertain{,}{.} halb philosophische Ingrimm sei der unbezwinglichste«.\}

\bigskip\Needspace{8\baselineskip}
\begin{center}[10.]\end{center}
\begin{center}\textsc{Schumacher} an \textsc{Gauss}.\quad Altona, 8. Januar 1838.\end{center}
\noindent\hspace*{3\parindent}Zu Nr. 605, {\small [Briefwechsel, Band III, S. 195, vor dem letzten Absatz ist einzufügen:]}\par
\indent\{.\ .\ .\ .\ \textsc{Bessels} Brief enthält noch einen andern Punkt, über den ich mir eine vertrauliche Antwort erbitte. Ich schrieb Ihnen in meinem vorigen Briefe von der Spannung zwischen ihm und \textsc{Encke}. Er meldet mir in diesem, er habe Beweise, dass \textsc{Encke} verstümmelte Äusserungen aus seinen früheren Gesprächen mit ihm benutzt habe, um ihm in Berlin Feinde zu machen, und er glaube auch, dass er dasselbe bei Ihnen gethan habe, vorzüglich in Bezug auf Ihre magnetischen Einrichtungen, denen er im Anfang, weil er sie zu wenig kannte, nicht die verdiente Wichtigkeit beigelegt habe. Alles übrigens, was er damals darüber gesagt haben könne, sei natürlich nur von der Art gewesen, dass er es \textls[120]{in seinem Zusammenhange} in Ihrer Gegenwart hätte sagen können, es sei aber sehr leicht möglich, dass einzelne Äusserungen aus
\clearpage\SourceLeaf{280}\HistoricalHead{271}{R}{SCHUMACHER AN GAUSS.}
\noindent dem Zusammenhang gerissen, einen ganz andern Charakter anzunehmen scheinen. Nun vermuthe ich, dass \textsc{Bessel}, durch irgend einen Berliner Correspondenten gereizt, sich irrt und \textsc{Encken} Unrecht thut, und es ist grade in dem Falle, wenn meine Vermuthung richtig ist, dass ich Sie bitte, meine Ansicht zu bestätigen. Ich bin dann im Stande, \textsc{Besseln} zu versichern, dass \textsc{Encke} unschuldig sei, und so wenigstens \textls[120]{einen} Stein des Anstosses wegzuräumen. Hat \textsc{Bessel} dagegen Recht, so erwarte ich weder, dass Sie, Ihnen im Vertrauen gemachte Äusserungen mir mittheilen sollten, noch würde eine solche Mittheilung mir von Nutzen sein, da ich, weit entfernt das Feuer anzuschüren, nichts mehr wünsche, als es löschen zu können.\}

\bigskip\Needspace{13\baselineskip}
\begin{center}[11.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 15. Januar 1838.\end{center}
\indent Zu Nr. 608, {\small [Briefwechsel, Band III, S. 198, vor dem vorletzten Absatz ist einzufügen.]}\par
\indent Wenn ich nicht im Irrthum bin, so ist in E[\textsc{nckes}] Briefen an mich seit vielen Jahren selbst B[\textsc{essels}] Name nie vorgekommen, wenigstens kann ich mit Gewissheit sagen, dass er nie Privatgespräche gegen mich erwähnt, noch weniger entstellt hat, wozu er gewiss ganz unfähig ist. Es nimmt mich Wunder, dass B[\textsc{essel}] solchen Klatschereien sein Ohr leihet.

\bigskip\Needspace{13\baselineskip}
\begin{center}[12.]\end{center}
\begin{center}\textsc{Schumacher} an \textsc{Gauss}.\quad Altona, 28. März 1838.\end{center}
\indent Nr. 609a.\par
\indent \{Ich habe Sie, mein theuerster Freund, um Ihre Entscheidung zu bitten, auf die compromittirt ist.

Der unglückliche Streit zwischen \textsc{Encke} und \textsc{Bessel} hätte mich fast mit dem letztern entzweit, obgleich sich niemand mehr Mühe gegeben hat als ich, wenigstens den öffentlichen Ausbruch zu verhüten. \textsc{Bessel} meint, ich hätte \textsc{Enckes} Aufsatz[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{J. F. \textsc{Encke}, \textit{Über einige Äusserungen von Bessel} usw., Astronomische Nachrichten, Bd. 15, 1838, Nr. 346, Spalte 173---178.]}\endgroup] gar nicht aufnehmen sollen. \textsc{Encke} habe \textls[120]{ihn} angegriffen (im Berl[iner] Jahrbuch) nicht \textls[120]{er} \textsc{Encken}. Er habe sich gegen den An-
\clearpage\SourceLeaf{281}\HistoricalHead{272}{L}{VARIA.}
\noindent griff vertheidigt, und damit hätte ich die Sache als geschlossen betrachten und \textsc{Enckes} weitere Erklärungen zurückweisen sollen. Ich antwortete ihm, dass ich es als die einfachste Forderung der Gerechtigkeit betrachte, dem, gegen den etwas in meinem Journale gesagt ist (und das war gegen \textsc{Encke} von \textsc{Bessel} geschehen) auch in \textls[120]{demselben} Journale einen Platz zur Antwort einzuräumen, und dass es in dieser Hinsicht einerlei sei, wer den Streit angefangen habe. Übrigens würde ich gerne als Redacteur manche Veränderungen in \textsc{Enckes} Aufsatz gemacht haben, dessen Fassung ich keineswegs billige, wenn nicht \textsc{Encke} ausdrücklich und dringend unveränderten Abdruck verlangt habe. Meine Gründe haben ihn freilich nicht überzeugt, dass \textsc{Enckes} Aufsatz überhaupt hätte gedruckt werden sollen, aber doch soviel bewürkt, dass er mir es nicht zur Last legt\SourceUncertain{,}{.} bei dem Abdrucke \textls[120]{meiner} Überzeugung gefolgt zu sein.

Wenn so dieser Differenzpunkt als beseitigt zu betrachten ist, so bleibt noch ein anderer nach, über den wir noch verschiedener Meinung sind. \textsc{Bessel} glaubt, er könne es nicht mit seiner Ehre vereinigen, in ein Journal, in dem grade »auf seine Ehre niederträchtige Angriffe geführt seien«, künftig wieder seine Arbeiten einzurücken. Ich habe ihm darauf geantwortet, dass ich allerdings Grund zu einem solchen Entschlusse sähe, wenn der Herausgeber direct oder indirect an diesen Angriffen Theil genommen habe, nicht aber, wenn er statt dies zu thun, alles was in seiner Macht stand gethan habe, um den Angriff zu verhüten (\textsc{Humboldt} ward von mir sogar dazu aufgefordert, bemühte sich aber vergebens), und nur die Einrückung nicht verweigert habe, weil er es als unerlässliche Pflicht betrachtete, sie zu gestatten. Man kann dagegen freilich sagen, dass das Publikum diese Umstände nicht kennt und dass es also \textsc{Bessels} Ehre erfordert, die Sache nicht wie sie ist\SourceUncertain{,}{.} sondern wie man sie allgemein aufnimmt zu betrachten; indessen scheint mir auch dieser Einwurf nicht haltbar. Wir sind also übereingekommen, die Sache Ihrer und \textsc{Olbers} Entscheidung anheimzustellen, um die ich Sie bitte, nachdem ich Ihnen die Exposition so treu und unpartheiisch als ich kann gemacht habe. Wenn Ihre Antwort so eingerichtet wäre, dass ich Sie \textsc{Besseln} im Original zusenden könnte, würde es mir um so lieber sein. Ich muss noch bekennen, dass \textsc{Bessel} in seinem Zurücktreten eine Aufopferung sieht, weil er dadurch der Mittel beraubt wird, seine Arbeiten bekannt zu machen, und dass ich diesen Ent-
\clearpage\SourceLeaf{282}\HistoricalHead{273}{R}{GAUSS AN SCHUMACHER.}\HistoricalFoot{XII.}{35}
\noindent schluss als einen Schaden betrachtete, den die astronomischen Nachrichten erleiden, und der Meinung bin, dass er immer noch Mittel genug habe, um seine Arbeiten in die Welt zu bringen.

\textsc{Hansen} ward durch den Lauf der Diligencen verhindert nach Göttingen zu kommen, und hat Ihnen \textsc{Kessels} Antwort mit der Post zugesandt\SourceUncertain{,}{.} was in der That nicht der Mühe werth war. Es ist nichts als ein Scherz, den man vielleicht bei Gelegenheit mittheilt, der sich aber zu keiner eignen Versendung eignet. Die Zeitungen sagen, dass \textsc{Ewald} in Tübingen angestellt sei; ich bin aber so gewohnt, darin nur Unwahrheiten zu lesen\SourceUncertain{,}{.} dass ich auch diesmal keine besondere Rücksicht darauf genommen habe.

\begin{flushright}Von Herzen Ihr\hspace*{6em}\end{flushright}
\noindent\hspace*{\parindent}Altona 1838, März 28.\hfill\textsc{Schumacher}.\SourceUncertain{]}{\textbar}

\bigskip\Needspace{13\baselineskip}
\begin{center}[13.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen 30. März 1838.\end{center}
\noindent\hspace*{4em}Nr. 609b.

Ich kann Ihnen, mein theuerster Freund, in der bewussten Sache keinen für B[\textsc{essel}] ostensiblen Brief schreiben. Namens meiner können Sie ihm bloss melden, dass ich, in einem Zeitpunkte, wo für mich selbst so wichtige Lebensfragen, Lebensfragen vielleicht im buchstäblichen Sinn, auf dem Spiele stehen, mich leider gar zu weit von dem ruhigen Gemüthszustand entfernt fühle, um ein Schiedsrichteramt zu übernehmen, dass ich aber nichts herzlicher wünsche, als dass er uns andern die gewohnte Mittheilung seiner stets willkommenen Arbeiten nicht entziehen möge.

Ihnen selbst aber, obwohl nur natürlich im engsten Vertrauen, will ich nicht anstehen, meine Ansicht mitzutheilen.

Zuerst muss ich bekennen, dass ich die Zeilen in \textsc{En[c]kes} Jahrbuch 1839[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Siehe die Fussnote **) auf S. 269.]}\endgroup], die \textsc{Bessel} als einen Angriff betrachtet, zu seiner Zeit gelesen habe, ohne \textls[120]{im Mindesten} Arges dabei zu denken. Ich hatte sie rein und gänzlich vergessen, als ich später durch Ihre Briefe, die die Empfindlichkeit \textsc{Bessels} darüber erwähnten, wieder darauf geleitet wurde. Ich habe aber auch dann
\clearpage\SourceLeaf{283}\HistoricalHead{274}{L}{VARIA.}
\noindent durchaus nichts beleidigendes darin gefunden, sondern nur \textls[120]{in so fern} unpassendes, als es für keinen Menschen ein \textls[120]{Interesse} haben konnte, zu lesen. dass \textsc{Bessel} in einem Briefe an \textsc{E[ncke]} etwas behauptet habe, worin \textsc{E[ncke]} einen innern Widerspruch finde, und worüber man das Nähere nicht kannte. Der richtige Gang der Sache damals wäre also der gewesen, dass \textsc{B[essel]} ganz \textls[120]{ruhig und ohne alle Anzüglichkeit} lediglich die Frage selbst abgehandelt und den Astronomen überlassen hätte, auf wessen Seite das Recht sei. Das hat aber \textsc{B[essel]} \textls[120]{nicht} gethan, sondern am Schluss seines Aufsatzes[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Siehe die Fussnote *) auf S. 270.]}\endgroup{} in einem \textls[120]{Tone} gesprochen, den er sich vielleicht in seinem Verkehr mit seinen Untergebenen \textls[120]{angewöhnt} hat, und dessen Unziemlichkeit gegen einen Mann wie \textsc{En[c]ke} er nicht genug fühlt, den aber ich mir gegen Niemand, der selbst weit unter \textsc{En[c]ke} stünde, erlauben würde. Ich wünschte, Sie hätten sich bestimmt geweigert, jenen Aufsatz \textls[120]{in dieser Form} aufzunehmen; nachdem es aber einmahl geschehen war, haben Sie meiner Meinung nach \textls[120]{nur} gethan, was Ihre Pflicht war, indem Sie auch \textsc{En[c]kes} Antwort aufnahmen[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Siehe die Fussnote *) auf S. 271.]}\endgroup]. Wollen Sie mir die freie Äusserung meiner Meinung nicht übelnehmen, so setze ich hinzu, dass \textls[120]{wenn} Sie jetzt einen neuen Artikel von \textsc{B[essel]} in dieser beklagenswerthen Sache aufnähmen, Sie auch \textsc{E[ncke]} das letzte Wort nicht werden verweigern \textls[120]{dürfen}.

Zweierlei will ich noch dabei bemerken

1) \textsc{En[c]ke} hat mir bis diese Stunde auch nicht Eine Zeile diese Sache betreffend geschrieben; ja auch früher enthalten seine Briefe auch nicht eine Zeile, woraus ich nur hätte ahnen können, dass er in einem andern, als dem freundschaftlichsten Verhältnisse zu \textsc{B[essel]} stehe.

2) Die Äusserung von \textsc{E[ncke]} über die jetzt so häufigen Lobhudeleien sind mir selbst aus der Seele geschrieben. Natürlich sage ich diess nicht in Beziehung auf \textsc{Repsold}, den ich nach allem, was ich von ihm weiss, für einen ganz vortrefflichen Künstler halte (wenn ich auch gerade die Einrichtung an den Fussplatten des Passage-Instruments, die zu dem jetzigen Streite Anlass gegeben hat, nicht sonderlich billigen möchte) --- sondern hauptsächlich auf \textls[120]{literarische} Lobhudeleien. Mir scheint, dass \textsc{B[essel]} davon durchaus nicht frei zu sprechen ist. \textbf{Unter uns} z. B. scheint mir die Arbeit von \textsc{Argelander}
\clearpage\SourceLeaf{284}\HistoricalHead{275}{R}{SCHUMACHER AN GAUSS.}\HistoricalFoot{}{35*}
\noindent über die eigene Bew[egung] der Sterne mit einer unverantwortlichen Nachlässigkeit gemacht zu sein. Sie wissen vielleicht, dass ich selbst schon vor 16 Jahren manche Rechnung über diesen Gegenstand gemacht habe, auf die ich jetzt, eben durch \textsc{Argelanders} Buch\,[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{Fr. Argelander}, \textit{Über die eigene Bewegung des Sonnensystems, hergeleitet aus den eigenen Bewegungen der Sterne}, Mémoires présentés à l'Académie de St. Pétersbourg par divers savants, St. Petersburg 1837, 45\,p. Vergl. den Brief von \textsc{Gauss} an \textsc{Argelander} vom 16. Februar 1838, Werke XI,\,1, S. 433---437 und die zugehörige Bemerkung von O. \textsc{Birck}, ebenda, S. 501.]}\endgroup] veranlasst\SourceUncertain{,}{.} zurückgekommen bin. Bei dieser Gelegenheit finde ich, dass das Tableau S. 33---38 von Rechnungsfehlern wimmelt. Auf Verlangen steht Ihnen ein Extract zu beliebiger eigener Prüfung zu Dienste. Da jedoch A[\textsc{rgelander}] selbst an den ungebührlichen Lobhudeleien, die \textsc{Struve} und \textsc{Bessel} über ihn ausgegossen haben\SourceUncertain{,}{.} ganz unschuldig ist, so werde ich, falls ich demnächst meine eigne Arbeit bekannt mache, ihn gewiss solches nicht entgelten lassen, sondern die Sache auf die schonendste Art berühren.

Die Nachricht von E[\textsc{wald}] ist zwar \textls[120]{bis jetzt} nicht buchstäblich wahr; aber wenn nicht ein Deus ex machina dazwischen kommt\SourceUncertain{,}{.} habe ich doch wenig oder keine Hoffnung mehr, meine T[ochter] hier zu behalten. Verliere ich dann auch meinen geliebten W[\textsc{eber}] --- welchen zu erhalten, die Verhältnisse wieder complicirter u[nd] schwieriger als je geworden sind, --- so sehe ich hier einer höchst trostlosen Zukunft entgegen.

\begin{flushright}Ewig der Ihrige\qquad\qquad\end{flushright}
\noindent\hspace*{4\parindent}Göttingen, den 30. März 1838.\hfill C. F. G.\qquad\par

\bigskip\bigskip\Needspace{8\baselineskip}
\begin{center}[14.]\end{center}
\begin{center}\textsc{Schumacher} an \textsc{Gauss}.\quad Altona, 5. April 1838.\end{center}
\noindent\hspace*{4\parindent}Nr. 609\,c.

\{Ich danke Ihnen, mein theuerster Freund, für Ihren letzten Brief, aus dem ich das, was die Sache betrifft, \textsc{Besseln} mittheilen werde. Da Sie sich blos darin mit dem Gesichtspunkt beschäftigen, unter dem ein Leser der astron[omischen] Nachrichten das Ausbleiben von \textsc{Bessels} Aufsätzen betrachten würde,
\clearpage\SourceLeaf{285}\HistoricalHead{276}{L}{VARIA.}
\begin{quote}
\noindent (»dass ich aber nichts herzlicher wünsche, als dass er \textls[120]{uns andern} die gewohnte Mittheilung seiner stets willkommenen Arbeiten nicht entziehen möge«)
\end{quote}
\noindent so wird er wahrscheinlich daraus schliessen, Sie hätten den Punct, ob es mit seiner Ehre verträglich sei, noch seine Beiträge zu liefern, — und dies ist der eigentliche Fragepunct, — absichtlich nicht berührt, weil sie es selbst bezweifelten. Er kann freilich sich sagen, dass Sie unmöglich etwas herzlich wünschen können, wodurch er prostituirt werde, ich weiss aber nicht, ob er sich diesen Einwurf nicht auch durch irgend eine Subtilität wegerklären kann. Was mich betrifft, so will ich ruhig den Erfolg erwarten. Ich kann weiter nichts thun, als ihm offen, wie es gegen einen Freund gebührt, meine Meinung sagen, nämlich, dass ich seine Ehre dabei auch nicht im geringsten für compromittirt halte, und dann ruhig den Erfolg erwarten. Seine Briefe sind übrigens seit einiger Zeit mit einer so krankhaften Reizbarkeit geschrieben\SourceUncertain{,}{.} dass ich ernstlich für seine Gesundheit fürchte. Wie es damit steht, werde ich bald aus eigener Ansicht beurtheilen können. Er ist schon in Berlin und ich reise dahin den 14ten ab (leider kann ich nicht eher), um mit ihm die letzten Operationen zur Ausgleichung unseres Fussmaasses zu machen. Wenn ich in 14 Tagen alles beendigen kann, so würde ich sehr gerne über Göttingen zurück gehen. Muss ich aber länger in Berlin bleiben, so sehe ich keine Möglichkeit\SourceUncertain{,}{.} meinen Wunsch auszuführen. Ich soll nämlich noch vor der Reise des Königs nach Jütland (Anfang Juni) nach Kopenhagen und ihm dort allerhand die Messungen und das Maasssystem betreffendes vortragen, und seine Entscheidungen erhalten.

Wenn Sie den ganzen Zusammenhang der Sache zwischen \textsc{Encke} und \textsc{Bessel} kennten, so würden Sie wahrscheinlich den Schluss seines Aufsatzes nicht so unerklärlich finden als jetzt; allein diese Exposition ist für einen Brief zu weitläuftig und ich muss sie mir, wenn Sie sonst Interesse daran finden, bis auf die Zeit vorbehalten, wo ich die Freude habe, Sie zu sehen; nur, was mich selbst betrifft, erlaube ich mir ein paar Bemerkungen.

\textsc{Bessels} Antwort hatte erst einen noch heftigeren Schluss als der, der gedruckt ist. Ich bewog ihn, den zu ändern. So entstand nach einiger Correspondenz der abgedruckte. Als ich hier nicht weiter Aussicht sah, etwas zu ändern, bat ich \textsc{Besseln} alles zu unterdrücken, wenn \textsc{Encke} in ein paar
\clearpage\SourceLeaf{286}\HistoricalHead{277}{R}{SCHUMACHER AN GAUSS.}
\noindent Worten erkläre, er habe sich geirrt, wenn er früher in \textsc{Bessels} Erklärung einen inneren Widerspruch zu sehen geglaubt habe. Jetzt wandte sich auf meine Bitte \textsc{Humboldt} an \textsc{Encke} und that sein Möglichstes, ihn zu einer Erklärung zu bewegen, die den öffentlichen Ausbruch des Streits unterdrückt hätte, und die er unbedenklich geben konnte, da, \textsc{Bessels} Erklärung mag richtig oder unrichtig sein, in ihr selbst \textls[120]{kein innerer Widerspruch} ist. Ich meine, Jeder soll, wo er sich geirrt hat, auch den Muth haben, es zu sagen.

\textsc{Encke} schlug aber alles ab, er wünsche, sagte er, nach \textsc{Humboldts} Brief, im Gegentheil, dass \textsc{Bessels} Antwort gedruckt werde. Was \textsc{Bessel} sage, sei ihm einerlei u. s. w. u. s. w.

Sie sehen, mein theuerster Freund, dass ich, nachdem alle meine Mühe, den Scandal zu unterdrücken, vergeblich war, nichts thun konnte, als das zu erlauben, was zu verhindern nicht in meiner Macht stand. \textsc{Bessels} zweite Antwort finden Sie im nächsten Stücke[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Siehe Astronomische Nachrichten Bd. 15, 1838, Nr. 349, Spalte 231, 232.]}\endgroup]. Ich habe wiederum bei dieser correspondirt, um ihr eine ruhigere Fassung zu geben, und diesmal mit mehr Glück. Mir scheint, dass \textsc{Encke} nichts darauf zu erwidern hat, und in dieser Überzeugung habe ich ihn gebeten, wenn er dennoch etwas sagen wolle, dies in seinem Jahrbuch zu thun. \textsc{Bessel} sagt darin weiter nichts als: \textsc{Encke} halte es für seine (\textsc{Bessels}) Pflicht, sich über seine Arbeit zu erklären, er erkläre also hiemit, dass er die Berliner Pendelbeob[achtungen] für eine seiner besten Arbeiten halte. Er selbst halte es aber für Pflicht, auf keine ferneren Angriffe des Herrn Professors zu antworten. Ich glaube Sie werden mir Recht geben, wenn ich damit die Sache als für die astronomischen Nachrichten geschlossen betrachte. Übrigens wäre dies nach der ursprünglichen Fassung ganz anders geworden. Im Original stand »\textls[120]{des würdigen Herrn Professors}«.

Sollten Sie, mein theuerster Freund, mir nach Berlin schreiben, so bitte ich es unter Couvert des Geheimenraths W. \textsc{Beer}, Heilige Geiststrasse zu thun. Ich weiss noch nicht recht, wo ich logiren werde.

\begin{flushright}Von ganzem Herzen Ihr\hspace*{6em}\end{flushright}
\noindent\hspace*{\parindent}Altona 1838, April 5.\hfill\textsc{Schumacher}.\SourceUncertain{]}{\}}
\clearpage\SourceLeaf{287}\HistoricalHead{278}{L}{VARIA.}
\begin{center}[15.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen 18. April 1838.\end{center}
\noindent\hspace*{2\parindent}Zu Nr. 611, {\small [Briefwechsel, Band III, S. 200, nach dem ersten Absatz ist einzufügen:]}\par
\indent Ich möchte Sie wohl vertraulich um einen Dienst ersuchen. Ich weiss nicht, ob Sie den dortigen Prof[essor \textsc{Heinrich Wilhelm}] \textsc{Dove} sonst schon kennen. Aber jedenfalls wird es Ihnen nicht schwer sein, in Erfahrung zu bringen, theils was seine Persönlichkeit betrifft, theils ob er wohl auf \textsc{Webers} hiesige Stelle reflectirt oder eventuell sie annehmen würde, oder aber vielleicht in eine Unterhandlung sich im Grunde nur deshalb einlassen würde, um sich in Berlin selbst dadurch Vortheile zu verschaffen. Ich muss aber ausdrücklich hinzufügen, dass Ihr etwaiges auf den Busch schlagen in dieser Beziehung keinen Schein von Absichtlichkeit haben dürfte, noch viel weniger dürften Sie sich merken lassen, dass \textls[120]{ich} Sie dazu veranlasst habe. Ich würde Ihnen in der That die Bitte gar nicht stellen, wenn ich nicht überzeugt wäre, dass Sie die zuletzt genannten Theile derselben buchstäblich erfüllen, natürlich also auch in Ihren etwanigen Erkundigungen nicht weiter gehen, als damit verträglich ist. Zugleich muss ich aber noch \textls[120]{die} Bitte hinzufügen, dass Sie hieraus vor der Hand \textls[120]{gar keine} Schlüsse ziehen, indem diejenigen, die Ihnen am nächsten zu liegen scheinen könnten, vielleicht gerade ganz falsch sein möchten.

Weniger leicht möchte es wohl sein, dass Sie mir auch ganz ähnliche Nachrichten in Beziehung auf den Professor [\textsc{Ludwig Friedrich}] \textsc{Kämtz} in Halle mitbringen könnten. Ich erwähne es aber, da Sie doch vielleicht zufällig in B[erlin] einige Gelegenheit dazu finden. Übrigens steht dieser Wunsch ganz unter denselben Restrictionen, wie der erste.

Die nähern Erklärungen darüber, die sich nicht wohl für gegenwärtigen Brief eignen, behalte ich mir mündlich vor.

\bigskip
\begin{center}[16.]\end{center}
\begin{center}\textsc{Schumacher} an \textsc{Gauss}.\quad Altona, 25. August 1838.\end{center}
\noindent\hspace*{2\parindent}Nr. 613a.\par
\indent\{Ich muss noch einmal, mein theuerster Freund, auf eine alte Sache zurückkommen. Es ist im vorigen Jahre mit \textsc{Cotta} regulirt, dass er für die
\clearpage\SourceLeaf{288}\HistoricalHead{279}{R}{GAUSS AN SCHUMACHER.}
\noindent Aufsätze im Jahrbuche von 1838 an ein Honorar von 10 Thalern pr. Bogen bezahlt. Dabei hat er mich jetzt ersucht, Sie zu fragen, oder eigentlich zu bitten, ob Sie nicht erlaubten, dass er Ihnen dies Honorar auch für Ihren Aufsatz im Jahrbuche 1836 [\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textbf{\textit{Erdmagnetismus und Magnetometer}}, Jahrbuch für 1836 herausgegeben von \textsc{Schumacher}, Stuttgart und Tübingen 1836; Werke V, S. 315—344.]}\endgroup] bezahle, der bekanntlich, nicht blos nach der chronologischen Folge, der erste von allen in den Jahrbüchern gedruckten Aufsätzen ist. Da Sie von mir keine Erstattung annehmen wollten, oder richtiger gesagt kein Zeichen des Wunsches, Erstattung geben zu können, so möchte dies gegen \textsc{Cottas} Bitte zu sprechen scheinen; ich hoffe aber, dass Sie einen Buchhändler, den das Gewissen rührt, nicht gleich von vorne herein in seinen guten Vorsätzen durch eine abschlägliche Antwort stören werden.

Ist gar keine Hoffnung, dass Sie Ihren alten Freund, der nun schon mehreremale bei Ihnen gewesen ist, auch einmal besuchen? Wäre namentlich es nicht möglich, dass Sie die Herbstferien dazu benutzten, und dass wir beide am 11. October einen Abstecher nach Bremen machten, um vielleicht den letzten Geburtstag unsers vortrefflichen \textsc{Olbers} bei ihm zu feiern?

\begin{flushright}Ihr\hspace*{4em}\end{flushright}
\noindent\hspace*{\parindent}Altona 1838, August 25.\hfill\textsc{Schumacher}.\SourceUncertain{]}{\}}

\bigskip\Needspace{13\baselineskip}
\begin{center}[17.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 28. August 1838.\end{center}
\noindent\hspace*{3\parindent}Nr. 613b.

Ihrer gütigen Einladung zu einem Besuche bei Ihnen, mein theuerster Freund, kann ich in den bevorstehenden Ferien nicht Folge leisten, da während dieser Zeit meine Tochter aus Tübingen mich mit einem Besuche erfreuen wird.

Der Ausarbeitung des Aufsatzes in Ihrem Jahrbuche hatte ich mich, wie Sie wissen, nur aus Gefälligkeit für Sie unterzogen. Zur Antwort an H[errn] \textsc{Cotta} wird wohl am angemessensten sein, wenn Sie ihm erwidern, dass Sie nicht glauben, mir das in Rede stehende Honorar anbieten zu können.

\begin{flushright}Stets der Ihrige\hspace*{2em}\end{flushright}
\noindent\hspace*{\parindent}Göttingen 28. August 1838.\hfill C. F. \textsc{Gauss}.
\clearpage\SourceLeaf{289}\HistoricalHead{280}{L}{VARIA.}
\begin{center}[18.]\end{center}
\begin{center}\textsc{Schumacher} an \textsc{Gauss}.\quad Altona, 2. September 1838.\end{center}
\indent Zu Nr. 614, {\small [Briefwechsel, Band III, S. 203, am Anfang ist einzufügen:]}\par
\{Ihr letzter Brief, mein theuerster Freund, ist so kurz, dass ich fast befürchte, Sie haben es Ihrem alten und treuen Freunde übel genommen, dass er Ihnen \textsc{Cottas} Anerbieten nur mitgetheilt hat. Ich würde es gewiss nicht gethan haben, wenn ich diesen Erfolg hätte voraus sehen können. Mir schien das Factum, dass ein Buchhändler Honorar anbietet, wo er nicht dazu verbunden ist, doch der Erwähnung zu verdienen. Ich weiss sehr wohl, dass das angebotene als solches nicht als auch eine nur grobe Näherung angesehen werden kann, aber ich hoffte, Sie würden nur auf die Bedingungen der Aufgabe sehen, wie sie einmal festgesetzt sind. Auf jeden Fall bitte ich Sie herzlich um Verzeihung, wenn ich Ihnen, gewiss nicht mit Absicht, einen verdriesslichen Augenblick gemacht habe, und füge noch die Bitte hinzu, mir zu erlauben, an \textsc{Cotta}, der wohl auch keine schlimme Absicht gehabt hat\SourceUncertain{,}{.} nichts weiter zu schreiben, als dass Sie den Aufsatz nur für Ihren Freund geschrieben hätten und sein Anerbieten nicht annehmen könnten.

Meine Bitte in Bezug auf Ihren Besuch nehme ich sogleich zurück, wenn Sie Ihre Frau Tochter erwarten\SourceUncertain{,}{.} aber ich behalte es mir vor, wiederkommen zu dürfen.

\bigskip\bigskip
\begin{center}[19.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 7. März 1839.\end{center}
\indent Nr. 630 a.\par
Ihren Auftrag, mein theuerster Freund, an Herrn Dr. \textsc{Peters} kann ich nicht ausrichten. Ich wundere mich, dass er Ihnen vorigen Sommer als er von Flensburg nach Göttingen zurückkehrte, sein mit Herrn \textsc{Sartorius} eingegangenes Engagement nicht angezeigt hat. Sie sind (wenn ich mich recht erinnere, im September v. J.) nach Italien abgereiset. Wo sie in diesem Augenblick sind, kann ich nicht sagen; im December v[origen] Jahres hat mir H[er]r \textsc{Sartorius} aus Catania geschrieben. Seitdem sind auch sonst keine Briefe meines Wissens von ihm hier angekommen.
\clearpage\SourceLeaf{290}\HistoricalHead{281}{R}{GAUSS AN SCHUMACHER.}\HistoricalFoot{XII.}{36}
Sie erwähnen meines letzten Briefes und der darin enthaltenen Bitte nicht; hoffentlich wird Ihnen derselbe richtig zugekommen sein.

\begin{flushright}Stets der Ihrige\hspace*{4em}\end{flushright}
\noindent\hspace*{\parindent}Göttingen 7. März 1839.\hfill C. F. \textsc{Gauss}.

\bigskip\Needspace{13\baselineskip}
\begin{center}[20.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 13. April 1840.\end{center}
\noindent\hspace*{\parindent}Nr. 691\,a.

Mit vielem Bedauern habe ich aus Ihrem letzten Briefe, mein theuerster Freund\SourceUncertain{,}{.} die Zurücknahme der frühern Zusage, dass H[er]r \textsc{Repsold} das Inclinatorium vor Ende Junii liefern werde\SourceUncertain{,}{.} entnommen. Ich habe Ihnen schon früher den einzig zulässigen Gesichtspunkt angegeben\SourceUncertain{,}{.} dass ich in dem laufenden Rechnungsjahr eine extraordinaire Summe auf Anschaffung verwenden könne; in einem Briefe lässt sich nicht näher auseinandersetzen, dass ich dies nur benutzen, aber ohne mich in eine falsche Stellung zu bringen, keinerlei Modificationen \textls[120]{erbitten} kann. Das höchste, was ich auf mich nehmen könnte, wäre, die Eingabe meiner Rechnung um \SourceUncertain{1}{4} Wochen zu verzögern. Könnte also H[er]r \textsc{Repsold} mit Gewissheit, oder an solche grenzende Wahrscheinlichkeit, versprechen, bis dahin das Inclinatorium abzuliefern, so würde ich gern bei der Bestellung beharren. Im entgegengesetzten Fall würde ich zwar sehr gern sehen, wenn H[er]r \textsc{Repsold} ein Inclinatorium unternimmt, aber als \textls[120]{bestimmt für mich bestellt} könnte es nicht angesehen werden\SourceUncertain{,}{.} weil ich später über bestimmte Mittel nicht mit Gewissheit zu disponiren habe. Jedenfalls aber müsste ich auch im ersten Fall eine Erklärung haben, weil ich sonst, um die Gelegenheit nicht \textls[120]{ganz} unbenutzt zu lassen, doch bald auf eine oder die andere sonstige Anschaffung denken müsste.

Unter den von \textsc{Boguslawsky} geschickten Instrumenten ist vermuthlich auch ein s[o]g[enanntes] Verticalforce Magnetometer gewesen. Haben Sie es wohl näher angesehen u[nd] können Sie mir nicht eine nähere Beschreibung geben? Ich hatte \textsc{Sabine} schon vor 3 Monaten in einem durch Ihre Hände gegangenen Briefe um eine solche Beschreibung und um Angabe der Leistungen, die bisherige Erfahrungen ergeben haben, gebeten, aber bis dato noch keine Antwort erhalten.
\clearpage\SourceLeaf{291}\HistoricalHead{282}{L}{VARIA.}
Für die Porcellan-Tafeln werde ich Ihnen, wenn Sie sie selbst gar nicht brauchen, sehr dankbar sein. Grössere, als ich schon eine habe, sind mir ganz recht. Es will mich übrigens bedünken, als ob, nachdem ich letztere vielleicht ein Dutzend mahl voll geschrieben, das Wegwischen immer schwerer würde, und als ob ich immer stärker reiben müsste, als anfangs. Sollte sich vielleicht der Graphit bei längern Gebrauch gleichsam mehr einfressen? Oder liegt es an dem Schwamme, womit ich abreibe? obwohl ich denselben jedesmahl sorgfältig wieder auswasche. \textls[120]{Mit} gehörig starkem Reiben bringe ich aber übrigens doch die ursprüngliche Weisse vollkommen wieder hervor.

Das Verlangen des H[errn] \textsc{Struve} will ich zwar nicht unbedingt abweisen, allein jedenfalls muss mir Zeit vergönnt werden. Ich lebe in dieser Zeit in grosser Bekümmerniss wegen Krankheit meiner Tochter, die schon einige Wochen bettlägerig ist und bin daher und aus mancherlei andern Gründen jetzt nicht aufgelegt, einem Maler zu sitzen. Der hiesige Professor \textsc{Osterley} gilt für einen der ausgezeichnetsten Maler unserer Zeit, und gibt sich auch wohl mit Porträtmalen ab. Nach einigen Aussagen soll er auch \textls[120]{gut} treffen --- nach andern nicht allemahl. Ich selbst habe keine Porträts von ihm gesehen. Vermuthlich setzt er sehr hohe Preise, wonach ich mich gelegentlich erkundigen werde. Seine historischen Stücke werden immer mit Hunderten von Louisdor bezahlt. Wird auch Rahmen verlangt, u[nd] was für einer?\hfill Stets der Ihrige\hspace*{3em}\par
\indent Göttingen, 13. April 1840.\hfill C. F. \textsc{Gauss}.\hspace*{1em}

\bigskip
P.\,S. Durch die Bearbeitung der trigonometrischen Messungen, welche \textsc{Müller} im vorigen Jahre im Bremischen gemacht hat, und womit ich jetzt beschäftigt bin, habe ich die Plätze der 5 ersten Punkte der Hamburger Telegraphenlinie bestimmen können (1. bei Cuxhafen, Leuchtthurm; 2. Otterndorf; 3. Fahlberg N.\,O. der Wingst; 4. Bülteberg-Johannisberg-Loomühlen; 5. Östl. unweit Stade, auf oder nahe dem Schwarzenberg). Nr. 6, welcher vermuthlich unweit Wedel liegt, ist bloss einseitig von Stade aus geschnitten. Besitzen Sie vielleicht Schnitte vom rechten Elbufer her für diesen 6\,ten Telegraphen, so bitte ich um die Mittheilung.
\clearpage\SourceLeaf{292}\HistoricalHead{283}{R}{GAUSS AN SCHUMACHER.}\HistoricalFoot{}{36*}
\begin{center}[21.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 20. Juni 1840.\end{center}
Nr. 697\,a.

Beigehend, mein theuerster Freund, schicke ich Ihnen den \textsc{Clausen}schen Aufsatz zurück. Ich habe ihn mit Vergnügen gelesen, wenn gleich derselbe, seinem \textls[120]{wesentlichen} Gehalt nach nur eine analytische Einkleidung desjenigen Prinzips ist, welches ich im letzten (24.) Artikel meiner Schrift von 1799 in \textls[120]{geometrischer} Form angedeutet habe, so wie ich auch dort (Ende des 23. Art.) bemerkt habe, dass der Nerv davon eigentlich mit dem \textsc{d'Alembert}ischen Prinzip coincidirt. Indessen macht die Tournure die H[err] \textsc{Clausen} ihm gegeben hat, ihn der Aufnahme in die A[stronomischen] N[achrichten] zweifelsohne vollkommen würdig. Ganz befriedigend und dem Rigor antiquus genügend ist übrigens die Ausführung nicht, indem daraus allein, dass eine Grösse [sich] unaufhörlich in einerlei Sinne ändert, z. B. wie bei \textsc{Clausen} eine reale negative, die immer noch weiter (absolut) abnehmen kann, noch nicht evident ist, dass sie jeden auf dem Wege liegenden Werth wirklich erreichen kann, also in \textsc{Clausens} Falle den 0 Werth erreichen. Ich habe diesen Umstand in den letzten Zeilen jener Schrift selbst angemerkt, so wie zugleich, dass er sich allerdings heben lässt, aber gerade weil diess im \textls[120]{Geiste des Rigor antiquus}, nicht ohne einige Umständlichkeit geschehen kann, habe ich später dieses Verfahren nicht selbst ausgeführt[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Soweit ist der Brief schon in Werke X, 1, S. 108 abgedruckt.]}\endgroup]. Sehr nett ist, was Sie in Ihrem Briefe über den Bruch der \textsc{Bernoulli}schen Zahlen anführen; nehmen Sie doch ja diesen Artikel (versteht sich mit gehöriger Begründung) auf.

Ihrem Rathe gemäss habe ich \textsc{Robinson} aufgegeben, das Inclinatorium an H[er]r[n] \textsc{Repsold} zu adressiren, und bitte ich Sie also, diesen in meinem Namen um gefällige Besorgung des Weitern zu bitten.

Das Überlegen der zweckmässigsten Art, die Inclinationsbeobachtungen zu benutzen, hat mich zu einigen Wünschen veranlasst, die vermuthlich an dem \textsc{Robinson}schen \textls[120]{nicht} erfüllt sein werden; es würde mir aber lieb sein, wenn H[er]r \textsc{Repsold} sie an dem seinigen berücksichtigte, falls es noch Zeit ist.

Erstlich wünsche ich, dass die Theilungszahlen von 0 bis \(360^0\) fortlaufen und \textls[120]{nicht} zweimal, vorwärts und rückwärts, von 0 bis \(90^0\), wie vermuthlich
\clearpage\SourceLeaf{293}\HistoricalHead{284}{L}{VARIA.}
\noindent sonst bei allen Inclinatorien üblich ist. Jenes dient zu grösserer Bequemlichkeit, wenn man sich nicht begnügt, immer nur aus correspondirenden Zahlen das Mittel zu nehmen (wie man allgemein gethan hat)\SourceUncertain{,}{.} sondern wenn man im Geiste der neuern Beobachtungskunst verlangt, dass \textls[120]{alle} Zahlen \textls[120]{einzeln} berücksichtigt werden und ihnen ihr Recht wiederfahre, und dann ist es natürlich bequem, wenn die einzelnen Quadranten sich von selbst unterscheiden, ohne dass man nöthig hat, dieses durch Umschweife zu thun.

Zweitens ganz aus demselben Grunde wünsche ich\SourceUncertain{,}{.} dass an jeder Nadel sowohl die eine Spitze von der andern, als der eine Zapfen von dem andern unterschieden werden u[nd] danach also das Protocoll in dieser Beziehung ohne Zweideutigkeit geführt werden könne. Natürlich ist es nicht nöthig, diese Unterscheidung an den Spitzen und Zapfen selbst zu haben\SourceUncertain{,}{.} sondern z. B. irgend ein kenntliches Merkmal auf \textls[120]{Einer Seitenfläche} der Nadel ist zureichend, also z. B. ein feines Pünktchen, wodurch zugleich Eine Spitze von der andern und ein Zapfen von dem andern unterschieden wird.

\begin{center}
\begin{tikzpicture}[line width=.8pt]
\draw (0,0) .. controls (1,.32) and (2.1,.32) .. (3.1,.02) -- (2.95,-.04) .. controls (2,-.32) and (1,-.32) .. (0,0);
\draw (1.55,0) circle (.045);
\node[align=center,font=\scriptsize] at (1.55,-.75) {(oder ein sehr\\schwacher Feilstrich)};
\end{tikzpicture}
\end{center}

Bietet zufällig eine Nadel schon irgend ein solches Merkmal dar, z. B. ein bläuliches Fleckchen, welches nicht zugleich symmetrisch auf den drei übrigen Halbflächen sich befindet, so ist natürlich alles weitere unnöthig. Aber \textls[120]{dasein muss} etwas. Ein Dinte, oder Farbepünktchen dürfte wohl nicht gut gebraucht werden, weil es beim Ummagnetisiren sich abreiben könnte.

Dass Ihre Reise nach Copenhagen zu Ihrer Zufriedenheit ausgefallen ist, hat mir grosse Freude gemacht.

\begin{flushright}Stets der Ihrige\hspace*{3em}\end{flushright}
\noindent\hspace*{\parindent}Göttingen 20. Junius 1840.\hfill C. F. \textsc{Gauss}.\hspace*{1em}

\medskip
Sollte übrigens H[er]r \textsc{Repsold} die Zahlen bereits auf eine andere Art gravirt haben, so ist auch so viel nicht daran gelegen, und mag es dann bleiben wie es einmahl ist.

Von H[er]r[n] \textsc{Merz} habe ich einen Cometensucher erhalten und zugleich eine 15 mahlige Vergrösserung, welche letztere gar nicht zu gebrauchen ist. Sie muss auf einer falschen Berechnung beruhen, denn \SourceUncertain{sie}{s ie (faint)} gibt gar kein Bild. Nehme ich auch das Collectivglas heraus (was doch wohl eigentlich nicht die beabsichtigte Art sein kann\SourceUncertain{,}{.} mit der Vergrösserung zu \SourceUncertain{wechseln}{w.chseln (broken)}), so fehlt auch
\clearpage\SourceLeaf{294}\HistoricalHead{285}{R}{SCHUMACHER AN GAUSS.}
\noindent bei völligem Einschieben der Ocularröhre noch \textls[120]{sehr viel} daran, dass auch nur ein ganz weitsichtiges Auge deutlich sehen könnte, noch viel mehr also für ein kurzsichtiges. Es ist unbegreiflich, wie H[er]r \textsc{Merz} so etwas absenden kann. Auch bei der schwachen Vergrösserung ist für ein kurzsichtiges Auge die Einschiebbarkeit bei Tage \textls[120]{kaum} zureichend und noch weniger bei Nacht, wo ich bedeutend kurzsichtiger bin als bei Tage. \textls[120]{Diesem} Fehler, den ich übrigens auch früher bei \textsc{Fraunhofer}schen \SourceUncertain{K[ometen-Suchern}{K[ometen-]Suchern} wohl angetroffen habe, wird sich indessen leicht abhelfen lassen, wenn ein wenig von der Hülse, in der die Ocularröhre schiebt, abgenommen wird.

\bigskip\Needspace{13\baselineskip}
\begin{center}[22\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Die Briefstellen bezw. Briefe 22. bis 32. beziehen sich auf eine Polemik zwischen W. \textsc{Weber} und J. \textsc{Lamont}. Sie sind, wie so vieles mehr persönliche, in dem gedruckten Briefwechsel weggelassen. Vergl. auch die Anmerkung hinter der Nr. 32.]}\endgroup.]\end{center}
\begin{center}\textsc{Schumacher} an \textsc{Gauss}.\quad Altona, 26. September 1842.\end{center}
\indent Zu Nr. 789, {\small \SourceUncertain{[}{(}Briefwechsel Band IV, S. 90, vor der Unterschrift ist einzufügen}

\SourceUncertain{\{}{]}Ich habe noch über einen andern Punct Ihnen ganz im Vertrauen zu schreiben. \textsc{Weber} und ich fanden es während seiner Anwesenheit hier angemessen, dass \textsc{Lamonts} Anmaassungen und falsche Behauptungen etwas näher beleuchtet würden. Demzufolge schrieb \textsc{Weber} einen Aufsatz für die A[stronomischen] N[achrichten]. Dieser Aufsatz kommt mir nun, je länger ich ihn betrachte, nicht klar und bestimmt genug, ich möchte fast sagen, etwas schwach vor, so dass ich ihn auf meine eigene Autorität allein nicht abzudrucken wage. Unglücklicherweise bin ich mit den magneticis zu wenig bekannt, um ihn ganz umarbeiten zu können, was schon an einigen Stellen mit \textsc{Webers} Einwilligung geschehen ist, und wodurch er vielleicht, was den Styl betrifft, etwas gewinnen könnte. Erlauben Sie, dass ich ihn Ihnen zur Durchsicht sende, und wollen Sie mir dann sagen, ob ich ihn so drucken kann? Unser vortrefflicher Freund darf von meiner Bitte, die eigentlich nur sein Bestes zum Grunde hat, nichts wissen. Es muss ihm selbst im Grunde angenehm sein, wenn ein Aufsatz, über dessen einzelne Stellen er chicanirt\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{Ich meine das Chicaniren nur insoweit, als man vielleicht, weil \textsc{Weber} nicht bestimmt genug gesprochen hat, seinen Worten einen andern Sinn, als den er ihnen giebt, beilegen könnte. Dass das, was er sagen \textls[120]{will}, richtig sei, bezweifle ich nicht.}\endgroup{} werden könnte, nicht gedruckt
\clearpage\SourceLeaf{295}\HistoricalHead{286}{L}{VARIA.}
\noindent wird, und ebenso ist nichts wünschenswerther, als dass er gedruckt werde, wenn gegen den Aufsatz nichts zu erinnern ist, aber dennoch könnte er vielleicht meine Besorgnisse übel nehmen.\}

\bigskip\Needspace{13\baselineskip}
\begin{center}[23.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 12. Oktober 1842.\end{center}
\indent Nr. 790a.

Ich habe Ihnen, mein theuerster Freund, noch meinen besten Dank abzustatten für die gefälligen Mittheilungen über W[\textsc{eber}]. Ich habe übrigens über die Angelegenheit nichts weiter gehört und wird also vermuthlich wol alles nur auf einem Missverständnis beruhen. Es hat dagegen H[er]r \textsc{Littrow} mich mit einem Briefe beehrt, worin er sehr weitläuftig seine Klagen über \textsc{Kreill} und \textsc{Ettingshausen} ausschüttet, ohne mir den Zweck, warum er \textls[120]{mir} diese Mittheilungen macht, klar zu stellen. Er nimmt darin auch Bezug auf die vor länger als einem Jahre geschehene Ernennung des H[errn] \textsc{Kreill} zum Correspondenten der hiesigen Societät, welche in der That mit jener Angelegenheit in gar keiner Verbindung steht, da ich \textls[120]{erst} durch Sie im August d. J. etwas von \textsc{Kreills} u[nd] \textsc{Littrows} Bewerbung um die Stelle an der Wiener Sternwarte etwas erfahren habe. Jene Ernennung war weiter nichts, als eine Anerkennung des von K[\textsc{reill}] bewiesenen rühmlichen \textls[120]{Eifers} für magnetische Beobachtungen.

Was Sie mir von W[\textsc{eber}]s Aufsatze schreiben, setzt mich einigermaassen in Verlegenheit. Aus einem dreifachen Grunde kann ich die Hiehersendung desselben wenigstens jetzt nicht wünschen.

1) weil etwas Verletzendes für W[\textsc{eber}] darin liegt nach meinem Gefühl, welches damit nicht beruhigt wird, dass W[\textsc{eber}] ja nichts davon wisse.

2) weil es durchaus gegen meine Grundsätze ist, mich in irgend eine Polemik einzulassen, die mehr oder weniger meine eignen Arbeiten berührt; ich muss also auch eine solche Mitwissenschaft vermeiden, die mich in den Fall setzen könnte, selbst Abänderungen aus meiner eignen Feder mit beizumischen zu müssen, die mich also zu einem Theilnehmer machen würden.

3) weil es mir gegenwärtig durchaus an der Zeit fehlt, die für solche
\clearpage\SourceLeaf{296}\HistoricalHead{287}{R}{GAUSS AN SCHUMACHER.}
\noindent eventuelle Umarbeitung nöthig sein würde, ja auch nur an der\SourceUncertain{,}{.} um die \textsc{Lamont}schen Sachen vollständig lesen zu können.

Ich dächte übrigens, dass wohl jedenfalls der Abdruck keine besondere Eile hat, und dass, wenn Sie den Aufsatz nicht ganz zurücklegen, doch wenigstens eben nichts daran liegt, ob er ein Paar Monat früher oder später gedruckt wird.

Für alles, was Sie zur Beschleunigung der Ablieferung des Prismenkreises thun, werde ich Ihnen sehr dankbar sein.

Unter herzlichen Wünschen für Ihr Wohlbefinden

\smallskip
\noindent\hfill stets\hspace*{9em}\par
\noindent\hspace*{\parindent}Göttingen 12. October 1842.\hfill Der Ihrige\hspace*{5em}\par
\noindent\hfill C. F. \textsc{Gauss}.\hspace*{1em}\par

\bigskip\Needspace{13\baselineskip}
\begin{center}[24.]\end{center}
\begin{center}\textsc{Schumacher} an \textsc{Gauss}.\quad Altona, 4. Dezember 1842.\end{center}
\noindent\hspace*{2\parindent}Zu Nr. 798, {\small [Briefwechsel, Band IV, S. 101, vor der Unterschrift ist einzufügen\SourceUncertain{:}{}]}

\{Ich habe in dieser Zeit \textsc{Webers} Aufsatz noch einmal durchgelesen, und es scheint mir, dass bei genauerer Durchsicht meine früheren Bedenklichkeiten mehr und mehr verschwinden. Dies würde beweisen, dass der Aufsatz für einen Laien nicht gleich die Deutlichkeit hat, die man bei fortgesetzter Überlegung würklich darin findet. Da nun der Aufsatz eigentlich nicht für Laien geschrieben ist, so sehe ich nicht, dass etwas seiner Publication entgegenstünde, und denke ihn, wenn Sie nichts dagegen haben, drucken zu lassen. Am besten wäre es immer, dass Sie ihn vorher sähen, aber da Sie dies nicht wünschen, und es mir jetzt nicht absolut nothwendig scheint, kann er, meine ich, auch so gedruckt werden. Indessen soll er liegen bleiben, bis ich \textls[120]{Ihre} Meinung weiss.\}

\bigskip\Needspace{13\baselineskip}
\begin{center}[25.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 11. Dezember 1842.\end{center}
\noindent\hspace*{2\parindent}Zu Nr. 800, {\small [Briefwechsel, Band IV, S. 103, Zeile 3 ff. ist einzufügen:]}

1) Ob Sie \textsc{Webers} Aufsatz gegen \textsc{Lamont} abdrucken oder nicht abdrucken lassen wollen, muss ich ganz Ihrem eignen Ermessen überlassen. \textsc{Weber}
\clearpage\SourceLeaf{297}\HistoricalHead{288}{L}{VARIA.}
\noindent selbst hat dieses Aufsatzes gegen mich nie erwähnt, es scheint aber, dass er \textsc{Goldschmidt} davon gesprochen hat, und aus einigen Äusserungen des letztern schliesse ich, dass \textsc{Weber} selbst glaubt, damit eine \textls[120]{scharfe} Zurechtweisung des p. \textsc{Lamont} gegeben zu haben, womit eine frühere Äusserung von Ihnen im Widerspruch zu stehn \textls[120]{scheint}; ich sage scheint, denn \textsc{Weber} ist eine so milde Natur, dass er selbst wohl schon glauben kann, mit Schärfe gerichtet zu haben, da wo andere nur unverdiente Schonung erkennen[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Die folgenden, im gedruckten Briefwechsel mit 1) 2) bezeichneten Absätze tragen in der Handschrift die Bezeichnungen 2) 3).]}\endgroup].

\bigskip\Needspace{13\baselineskip}
\begin{center}[26.]\end{center}
\begin{center}\textsc{Schumacher} an \textsc{Gauss}.\quad Altona, 14. Dezember 1842.\end{center}
\begin{center}Zu Nr. 801, {\small [Briefwechsel, Band IV, S. 105, vor der Unterschrift ist einzufügen:]}\end{center}
\{\textsc{Webers} Aufsatz soll, nachdem ich Ihre Ansicht darüber kenne, gedruckt werden. \textls[120]{Zuviel} hat er gewiss nicht gesagt.\}

\bigskip\Needspace{13\baselineskip}
\begin{center}[27.]\end{center}
\begin{center}\textsc{Schumacher} an \textsc{Gauss}.\quad Altona, 28. Dezember 1842.\end{center}
\begin{center}Zu Nr. 803, {\small [Briefwechsel, Band IV, S. 108, nach der Anrede ist einzufügen:]}\end{center}
\{Ich sende Ihnen sogleich einen Abdruck des \textsc{Weber}schen Aufsatzes, und bekenne Ihnen dabei, dass jetzt da ich ihn \textls[120]{gedruckt} sehe, Alles mir zu weich und zu unbestimmt vorkommt. Er macht fast den Eindruck, als ob W[\textsc{eber}] seiner Sache nicht sicher sei, und man muss W[\textsc{eber}] kennen, um zu wissen, dass das ein ganz falscher Eindruck ist. Woher es kommen mag, dass man oft dasselbe, wenn es gedruckt ist, anders lieset, als vorher, da es geschrieben war, weiss ich nicht.

Ich leide seit einer Woche an Unterleibsbeschwerden (die freilich auch auf mein jetziges Urtheil über W[\textsc{ebers}] Aufsatz Einfluss haben können) . . .\}
\clearpage\SourceLeaf{298}\HistoricalHead{289}{R}{SCHUMACHER AN GAUSS.}\HistoricalFoot{XII.}{37}
\begin{center}[28.]\end{center}
\begin{center}\textsc{Schumacher} an \textsc{Gauss}.\quad Altona, 29. Dezember 1843.\end{center}
\hspace*{3em}Zu Nr. 804, {\small [Briefwechsel, Band IV, S. 109---110 ist einzufügen\SourceUncertain{:]}{]}}

\hspace*{1.5em}{\small [Am Anfang, Seite 109]} \{Mein theuerster Freund,

Ihr Brief vom 27sten kam heute, nachdem ich gestern den mit \textsc{Webers} Aufsatz abgesandt hatte.

\hspace*{1.5em}{\small [Am Schluss, Seite 110 oben]}

Ich hatte \textsc{Webern} die Stelle aus \textsc{Herschels} Astronomie, auf die er sich bezieht, angegeben, aber es scheint mir, dass er sie nicht mit gehöriger Deutlichkeit benutzt hat. \textsc{Herschel} erzählt, dass er auf die Idee gekommen sei, die Schwerkraft, (statt Pendel zu gebrauchen\SourceUncertain{)}{) or no sign} an verschiedenen Stellen der Erde, durch die grössere oder geringere Ausdehnung einer mit einem constanten Gewicht belasteten Spiralfeder zu messen, dass er aber diese Idee wegen der Unvollkommenheiten der Federn und des Einflusses der Temperatur auf ihre Elasticität aufgegeben habe. Dasselbe sagen freilich die von \textsc{Weber} angeführten Worte \textsc{Herschels}, aber die Einleitung ist mir nicht natürlich und deutlich genug.\}

\bigskip\Needspace{13\baselineskip}
\begin{center}[29.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 23. Januar 1843.\end{center}
\hspace*{3em}Zu Nr. 805, {\small [Briefwechsel, Band IV, S. 111, 112, vor der Unterschrift ist einzufügen}

\textsc{Webers} Aufsatz habe ich doch schärfer gefunden, als ich nach Ihren Äusserungen erwartet hatte. Ich meine, es heisst \textls[120]{scharf}, wenn ich jemand sage, er habe vergessen, de tourner le feuillet, wie einst \textsc{Zach} dem \textsc{Delambre} sagte (oder war es umgekehrt?) und ziemlich ähnliches sagt doch \textsc{Weber} dem \textsc{Lamont}. Sobald durch Eine solche Stelle der Tonschlüssel des Stücks indicirt ist, findet man in dem Ganzen eine leicht verschleierte und darum desto wirksamere Ironie. Die von mir oben erwähnte Stelle ist jedenfalls schärfer als alles, was ich vor fast 30 Jahren in einer Recension der C[onnaissance] des temps (G. G. A. 1815, S. 392[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Werke VI, S. 581 ff., siehe insbesondere S. 585, 586.]}\endgroup] über eine Hypothese von \textsc{Arago} gesagt
\clearpage\SourceLeaf{299}\HistoricalHead{290}{L}{VARIA.}
\noindent habe, und was dieser jetzt noch \SourceUncertain{(Comptes rendus Nro.\ 21)}{[Comptes rendus Nro.\ 21]} als séverité bezeichnet.

\bigskip\Needspace{13\baselineskip}
\begin{center}[30.]\end{center}
\begin{center}\textsc{Schumacher} an \textsc{Gauss}.\quad Altona, 8. Februar 1843.\end{center}
Zu Nr. 808, {\small [Briefwechsel, Band IV, S. 118. Der weggelassene Text des Briefes lautet:]}

\{Ich sende Ihnen, mein theuerster Freund, einen Brief von \textsc{Lamont}, den ich natürlich \textls[120]{nicht} abdrucken werde, und meine Antwort (die ich mir mit dem Briefe zurückerbitte), um zu erfahren, ob Sie sie billigen.

Einmal habe ich bei \textsc{Lamonts} Brief gelächelt, nämlich da, wo er sagt, er wolle keine Terminbeob[achtungen] mehr machen. Er sieht voraus, dass man sie nicht beachten würde. Sie können, wenn Sie es passend finden, beide Actenstücke an \textsc{Weber} zeigen.\}

\bigskip\Needspace{13\baselineskip}
\begin{center}[31.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 13. Februar 1843.\end{center}
Zu Nr. 810. {\small [Briefwechsel, Band IV, S. 119, nach der Überschrift ist einzufügen:]}

Ich schicke Ihnen hieneben den \textsc{Lamont}schen Aufsatz u[nd] Ihre Antwort zurück, die ich Ihrem Wunsche zufolge \textsc{Weber} communicirt habe: er billigt dieselbe vollkommen, u[nd] es versteht sich so wohl von selbst, dass ich in demselben Falle bin.

Aus \textsc{Lamonts} Erklärung, er wolle \textls[120]{fortan} keine Terminsbeobachtungen mehr machen, habe ich erst erfahren oder geschlossen, dass er bisher welche gemacht habe. Hätte er solche früher hiehergeschickt, so würde sich daraus durch Vergleichung mit den Beob[achtungen] von andern Orten schon haben erkennen lassen, ob seine Instrumente Vertrauen und wie viel verdienen oder nicht.

Sollte er später Ihnen neue, gegen \textsc{Webers} Aufsatz gerichtete Artikel schicken, die Sie nicht sofort als weiterer Beachtung unwerth erkennten, so wird es wohl, um \textsc{Webers} Urtheil und eventuell Replik einzufordern, das kürzeste sein, wenn Sie es ihm direct nach Leipzig schicken, wohin er nun in Kurzem abgehen wird.
\clearpage\SourceLeaf{300}\HistoricalHead{291}{R}{SCHUMACHER AN GAUSS.}\HistoricalFoot{}{37*}
\begin{center}[32.]\end{center}
\begin{center}\textsc{Schumacher} an \textsc{Gauss}.\quad Altona, 15. Mai 1843.\end{center}

Zu Nr. 834, {\small \SourceUncertain{[}{(}Briefwechsel, Band IV, S. 150, vor der Unterschrift ist einzufügen:}

\{Ich weiss nicht, ob ich Ihnen gemeldet habe, dass unmittelbar auf meine Antwort an \textsc{Lamont}, dieser Herr mich mit einem ziemlich unartigen Briefe beehrt hat, in dem er mir Partheilichkeit vorwirft, und nichts in seiner Entgegnung gegen \textsc{Weber} ändern zu wollen erklärt. Ich habe ohne ein Wort zu antworten alles ad acta gelegt, und werde nun wohl bald in irgend einem Journal mit \textls[120]{etwas} Koth beworfen werden. Ich sage \textls[120]{etwas}, denn \textsc{Weber} wird wohl das Meiste erhalten. Man hat ein dänisches Sprüchwort: wenn es auf den Priester regnet, so tröpfelt es auf den Küster (Naar det regner paa Prästen, saa dropper det paa Degnen), was aber nur wenn es Geld regnet, gebraucht wird, und das ich also eigentlich gegen den Geist der Sprache auf den eventuellen Kothregen \textsc{Lamonts} anwende.\}

\bigskip\bigskip
\begin{OtherRights}{Clemens Schaefer}\relax% 7 lines by Clemens Schaefer are left out of this deposit (their rights are not ours)
\end{OtherRights}
\clearpage\SourceLeaf{301}\HistoricalHead{292}{L}{VARIA.}
\begin{OtherRights}{Clemens Schaefer}\relax% 2 lines by Clemens Schaefer are left out of this deposit (their rights are not ours)
\end{OtherRights}

\bigskip\Needspace{13\baselineskip}
\begin{center}[33.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, den 1. April 1843.\end{center}
\noindent\hspace*{\parindent}\textbf{Nr. 822\,a.}

Die in meinem letzten Briefe an Sie, mein theuerster Freund, vorkommende Abschätzung der Genauigkeit von Elementen, so weit sie von grössern oder kleinern Zwischenzeiten abhängt, bedarf einer kleinen Berichtigung, die freilich in dem vorliegenden Fall ganz unbedeutenden Einfluss hat. Zwei Systeme von Elementen, aus gleich zuverlässigen Beobachtungen, das eine von \(\alpha\) und \(\beta\) Tagen Zwischenzeit, das andere mit den Zwischenzeiten \(\alpha'\) und \(\beta'\) Tage, haben, wenn die Zwischenzeiten überhaupt nur kurz sind, eine Genauigkeit, die man den Grössen
\[
\frac{\alpha\beta(\alpha+\beta)}{\sqrt{\alpha\alpha+\alpha\beta+\beta\beta}}\quad\text{und}\quad\frac{\alpha'\beta'(\alpha'+\beta')}{\sqrt{\alpha'\alpha'+\alpha'\beta'+\beta'\beta'}}
\]
\noindent proportional setzen kann, also in dem vorliegenden Fall von 1\,;\,1 und 5\,;\,3 Tagen, den Grössen \(\dfrac{2}{\sqrt{3}}\) und \(\dfrac{120}{7}\), oder sie verhalten sich wie \(1:15\sqrt{\dfrac{48}{49}}\). Hätten also die von mir gebrauchten Schätzungen gerade \(\dfrac{1}{15\sqrt{\dfrac{48}{49}}}\) so viel Genauigkeit wie die von \textsc{Galle} angewandten, so würde die Zuverlässigkeit der Resultate gleich stehen. Was man sonst Gewicht nennt, ist bekanntlich dem Quadrate der Genauigkeit proportional. Wenn also auch die \textsc{Galle}schen Beobachtungen \textls[120]{viel} mehr als 15 mahl so viel Genauigkeit haben mögen, als die von mir gebrauchten Schätzungen, so scheint doch durch einen solchen Überschlag ein Zweifel an der Zuverlässigkeit der \textsc{Galle}schen Elemente natürlich zu werden; die ganze Frage ist freilich in so fern eine sehr müssige,
\clearpage\SourceLeaf{302}\HistoricalHead{293}{R}{GAUSS AN SCHUMACHER.}
\noindent als sehr bald hinlänglich zuverlässige Bestimmungen da sein werden, vermuthlich von Herrn \textsc{Galle} selbst schon gemacht sind.

Bei den von Ihnen mitgeteilten \textsc{Galle}schen Elementen vermisse ich noch die Angabe, in welcher Ortszeit der Durchgang durch die Sonnennähe angesetzt ist. Bei denjenigen Rechnungen, die ich damit angestellt habe, habe ich angenommen, dass Berliner Zeit gemeint ist.

\begin{center}\small [Der hier folgende Teil des Briefes ist Werke VI, S. 191---193 und VII, S. 371---373 abgedruckt.]\end{center}

Ich habe geglaubt, dass diese Mittheilung Ihnen, mein theuerster Freund, lieb sein werde, und habe nichts dagegen, wenn Sie dieselbe in die A[stronomischen] N[achrichten] aufnehmen wollen (nicht aber das, was ich über die etwaige Unzuverlässigkeit der \textsc{Galle}schen Elemente gesagt habe, weil diese Discussion, wie schon bemerkt, jetzt nur eine müssige wäre). Ich behalte mir vor, Ihnen ein andermahl eine kleine Abkürzung, die ich bei der \textls[120]{ersten} Berechnung einer Cometenbahn mit Vortheil gebrauche, mitzutheilen. Es gehört dazu eine kleine Hilfstafel [\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vergl. Werke VII, S. 331 und die \textit{Bemerkungen}, ebenda S. 374.]}\endgroup], die ich zu meinem Privatgebrauch vorlängst berechnet habe, und zwar auf sieben Decimalen, obwohl sie für jenen Zweck nur auf 5 nöthig ist. Da aber in der Tafel, \textls[120]{wie ich Sie habe}, die 7\,te Zif[f]er um mehr als eine halbe Einheit schwankend sein kann, und ich auch in Kleinigkeiten gern eine Vollendung erreiche, so werde ich in sonst müssigen Stunden sie erst so neu berechnen, dass überall die letzte Zif[f]er, d.~i. die 7\,te, wirklich auf eine halbe Einheit zuverlässig wird, und Ihnen demnächst mittheilen.

\begin{flushright}Stets der Ihrige\hspace*{4em}\end{flushright}
\noindent\hspace*{\parindent}Göttingen, 1. April 1843.\hfill C. F. \textsc{Gauss}.\hspace*{1em}

\medskip
N. S. Sollte wirklich \textsc{Galles} Sonnennähe-Abstand wenigstens der Wahrheit nahe kommen, so möchte man glauben, dass durch die grosse Hitze in der Sonnennähe der grösste Theil des Kerns in den Schweif hinein verflüchtigt ist, und daraus die Winzigkeit des Kopfs erklären, der schwerlich auf einem Raum von einer Anzahl von Quadratminuten so viel Licht hat, wie ein Stern 8\,ter Grösse. Wäre diess aber der Fall, so würde ich mich gerade nicht sehr wundern, wenn sich die Bewegung des Kopfes gar nicht mit den \textsc{Kepler}schen Gesetzen vereinigen liesse. In dieser Beziehung könnte also der
\clearpage\SourceLeaf{303}\HistoricalHead{294}{L}{VARIA.}
\noindent Komet vielleicht besonders interessant werden; hoffentlich werden wir wenigstens aus der südlichen Hemisphäre, vom Kap, der Insel Helena oder aus Brasilien oder Neuseeland u[nd] Vandiemensland eine lange Reihe von Beobachtungen erhalten.

\bigskip\Needspace{13\baselineskip}
\begin{center}[34.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 2. Januar 1844[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Dieser Brief ist abgedruckt in den Astronom. Nachrichten, Bd. 21, 1844, Nr. 494, Spalte 221---222.]}\endgroup].\end{center}
\noindent\hspace*{4em}Nr. 265\,a.

\noindent\hspace*{2em}{\small[Der Anfang dieses Briefes ist abgedruckt Werke XI, 1, S. 279.]}

Da die von H[er]rn \textsc{Petersen} gemachten Versuche, die Bewegung mit einer parabolischen Bahn zu vereinigen, kein genügendes Resultat ergeben hatten, so veranlasste ich Herrn Dr. \textsc{Goldschmidt}, eine von \SourceUncertain{[}{}jeder] Hypothese unabhängige Bahn zu berechnen. Er hat die Beobachtungen vom 24. November, 1. Dec[ember], 9. Dec[ember] zum Grunde gelegt und folgende \textls[120]{elliptische} Elemente erhalten

\medskip
\noindent Epoche der m[ittleren] Länge 1843 December 2,11876 m[ittlere] Berliner Zeit\\
\hspace*{\fill}\(58^0\,31'\,39''\) (scheinb. Aequin.)\hspace*{3.2em}
\begin{center}
\begin{tabular}{@{}l@{\qquad}r@{}}
mittlere tägliche Bewegung & \(535''7079\)\\
Perihel & \(52^0\,32'\,55''\)\\
Excentricitätswinkel & \(31^0\,29'\,39''\)\\
log der halben grossen Axe & 0,5473857\\
Knoten & \(208^0\,21'\,20''\)\\
Neigung & \(10^0\,58'\,58''\)\\
\multicolumn{2}{@{}l@{}}{\hspace*{3em}Bewegung rechtläufig.}
\end{tabular}
\end{center}

Wenn diese auf eine so kurze Zwischenzeit von 15 Tagen gegründeten Elemente schon als eine Annäherung gelten dürfen, so kommt die Bahn dieses Kometen der kreisförmigen viel näher, als die irgend eines andern bekannten, und mit sehr lichtstarken Fernröhren wird man ihn vielleicht in allen oder den meisten Oppositionen beobachten können. Die Vergleichung der Elemente mit den bisherigen Beobachtungen steht nach H[er]rn Dr. \textsc{Goldschmidts} Rechnung so
\clearpage\SourceLeaf{304}\HistoricalHead{295}{R}{GAUSS AN SCHUMACHER.}
\begin{center}Abweichung der Rechnung\\
\(+\) wenn die Rechnung zu gross angibt.\end{center}
\begin{center}
\begin{tabular}{r@{\ }l@{\ }r@{\qquad}r@{\ }r@{\qquad}r@{\ }r@{\qquad}c@{\quad}l}
 & & & \multicolumn{2}{c}{AR} & \multicolumn{2}{c}{Decl.} & \multicolumn{2}{l}{Beobachtungsort}\\[2pt]
1843 & Nov. & 24 & \(-\) & \(0\overset{\prime\prime}{.}4\) & \(-\) & \(4\overset{\prime\prime}{.}4\) & Paris & \\
 & & 26 & \(-\) & \(21.4\) & \SourceUncertain{\(+\)}{\(+\) or \(-\)} & \(6.8\) & --- & \\
 & & 27 & \(-\) & \(13.6\) & \(+\) & \(7.3\) & --- & \\
 & & 28 & \(-\) & \(12.4\) & \(-\) & \(11.8\) & & \\
 & & 29 & \(+\) & \(3.7\) & \(+\) & \(1.1\) & & \\
 & Dec. & 1 & \(+\) & \(3.6\) & \(+\) & \(5.6\) & Altona & \\
 & & 2 & \(+\) & \(0.3\) & \(-\) & \(5.5\) & Paris & \\
 & & 4 & \(+\) & \(5.4\) & \SourceUncertain{\(-\)}{\(-\) or \(+\)} & \(0.2\) & Altona & \\
 & & 9 & \(-\) & \(9.6\) & \(-\) & \(4.9\) & --- & \\
 & & --- & \(-\) & \(5.1\) & \(-\) & \(10.2\) & --- & (Merid. Beob.)\\
 & & 10 & \(-\) & \(13.5\) & \(-\) & \(20.1\) & --- & \\
 & & --- & \(-\) & \(9.3\) & & \(24.8\) & & (M. B.)\\
 & & 11 & \(-\) & \(33.3\) & \(-\) & \(30.9\) & Paris & \\
 & & --- & \(-\) & \(14.0\) & \(-\) & \(24.7\) & Altona & \\
 & & --- & \(-\) & \(14.4\) & \(-\) & \(22.4\) & --- & (M. B)\\
 & & 12 & \(-\) & \(25.8\) & \(-\) & \(38.4\) & Paris & \\
 & & 13 & \(-\) & \(7.3\) & \(-\) & \(27.0\) & Altona & \\
 & & --- & \(-\) & \(23.1\) & \(-\) & \(22.8\) & Göttingen. & \\
\end{tabular}
\end{center}
Seit dem 13. December ist es bis heute hier beständig trübe gewesen.
\begin{flushright}Stets der Ihrige\hspace*{3em}\\
C. F. G.\end{flushright}
Jetzt eben \(5^{\mathrm{h}}\) N[ach] M[ittag] schneit es.

\bigskip\Needspace{13\baselineskip}
\begin{center}[35.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 1. Juni 1844.\end{center}
\indent Nr. 906a.

Beigehend übersende ich Ihnen, mein theuerster Freund, die hiesigen Beobachtungen der gestrigen Mondfinsterniss[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Diese Beobachtungen sind Werke VI, S. 466 abgedruckt.]}\endgroup], die durch einen ununterbrochen
\clearpage\SourceLeaf{305}\HistoricalHead{296}{L}{VARIA.}
\noindent heitern Himmel begünstigt wurden. Ich beobachtete mit dem 6 füssigen \textsc{Merz}, Dr. \textsc{Goldschmidt} mit [dem] 10 f[üssigen] \textsc{Herschel}.

Die sehr beengte Zeit erlaubt mir heute weiter nichts hinzuzufügen, als dass durch ein Versehen bei den Austritten Aristarch vor Keppler geschrieben ist, welchen Fehler gegen die chronologische Ordnung Sie, wenn Sie es der Mühe wert halten, beim Abdruck gefälligst verbessern wollen[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Ist auch Werke VI, S. 466 verbessert.]}\endgroup\ .

\noindent\hfill Stets der Ihrige\hspace*{8em}\par
\noindent\hspace*{\parindent}Göttingen, 1. Junius 1844.\hfill C. F. \textsc{Gauss}.

\bigskip
\begin{center}[36.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen\SourceUncertain{,}{.} 28. Juli \SourceUncertain{1844}{1814}[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Abgedruckt Astronomische Nachrichten, Bd. 22, 1844, Nr. 512, Spalte 115, 116; Werke VI, S. 467 nur erwähnt.]}\endgroup].\end{center}
\noindent\hspace*{4em}Nr. 915a.

Da die bisher mir bekannt gewordenen Elemente des jetzt sichtbaren Cometen alle nur auf \textls[120]{sehr} kurze Zwischenzeiten gegründet sind\SourceUncertain{,}{.} so habe ich Herrn Doctor \textsc{Goldschmidt} aufgefordert, auch seinerseits die Berechnung der parabolischen Elemente auszuführen; er hat dazu die Pariser Beobachtungen vom 7., die Hamburger vom 16., und die meinige vom 23. Julius zum Grunde gelegt und folgende Elemente gefunden

\begin{center}
\begin{tabular}{@{}l@{\qquad}r@{\ \ }r@{\ \ }r@{\ \ }l@{}}
Durchgang durch die Sonnennähe & \multicolumn{4}{l}{1844, Oct. 17,3537 m. Berliner Zeit}\\
Aufsteigender Knoten & \(31^0\) & \(45'\) & \(13''\) & \\
Neigung der Bahn & 48 & 38 & 23 & \\
Länge der Sonnennähe & 180 & 17 & 50 & \\
Logarithm des Abstandes in der & & & & \\
\hspace*{5em}Sonnennähe & \multicolumn{3}{r}{9,9309242} & \\
Bewegung & \multicolumn{4}{l}{rückläufig.}\\
\end{tabular}
\end{center}

Diese Elemente, die erste und letzte Beobachtung genau darstellend, weichen von der Berliner Beobachtung vom 11., von der Hamburger vom 16. und der Hamburger vom 17. ab, in gerader Aufsteigung \(+7''\), \(+24''\), \(+15''\), in der Abweichung \(-6''\), \(-1''\), \(+1''\).

Eine kleine, nach diesen Elementen berechnete, hier beifolgende Ephe-
\clearpage\SourceLeaf{306}\HistoricalHead{297}{R}{GAUSS AN SCHUMACHER.}\HistoricalFoot{XII.}{38}
\noindent meride wird, obwohl zur Auffindung unnöthig, doch zu einiger Erleichterung der Vorbereitungen zu den jedesmaligen Beobachtungen dienen können. Die Lichtstärke ist fortwährend im Zunehmen und am 1. September \(=1{,}72\), wenn sie für den Tag der Entdeckung \(=1\) gesetzt wird.

\begin{flushright}Stets der Ihrige\hspace*{4em}\\ C. F. \textsc{Gauss}.\end{flushright}
\noindent\hspace*{\parindent}eilig.

\bigskip\Needspace{13\baselineskip}
\begin{center}37.\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 8. August 1844.\end{center}
\noindent\hspace*{\parindent}Nr. 915 b.\par
\noindent{\small [Der Anfang dieses Briefes ist abgedruckt Werke VI, S. 467.}\par
\indent Von ihnen, mein theuerster Freund, habe ich seit Ihrem Briefe vom 21. Julius keine Nachricht, auch sonst ist nichts über den Cometen zu meiner Kenntniss gekommen.

Von den A[stronomischen] N[achrichten] ist mir dieser Tage Nro. 510 zugekommen, aber Nro. 509 habe ich noch nicht erhalten.

\begin{flushright}Stets der Ihrige\hspace*{4em}\end{flushright}
\noindent\hspace*{\parindent}Göttingen, 8. August 1844.\hfill C. F. \textsc{Gauss}.

\bigskip\Needspace{13\baselineskip}
\begin{center}38.\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 10. August 1844.\end{center}
\noindent\hspace*{\parindent}Nr. 915c.\par
\noindent{\small [Der Text dieses Briefes ist abgedruckt Werke VI, S. 467.]}\par
\begin{flushright}Stets der Ihrige\hspace*{4em}\end{flushright}
\noindent\hspace*{\parindent}Göttingen, 10. August 1844.\hfill C. F. \textsc{Gauss}.

\medskip
Ich bin nicht ganz gewiss, ob ich in meinem letzten Briefe das \textls[120]{Zeichen} der Differenz von \textsc{Goldschmidts} Elementen für August 7 richtig angegeben habe. Die Rechnung gab, eben so wie gestern, die AR grösser, die Declination kleiner als die Beobachtung.
\clearpage\SourceLeaf{307}\HistoricalHead{298}{L}{VARIA.}
\begin{center}[39.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 18. August 1844.\end{center}

Nr. 918a.

In der Hoffnung, dass Sie mein theuerster Freund, jetzt vollkommen wiederhergestellt sind, schicke ich Ihnen

{\small[Der weitere Text dieses Briefes ist abgedruckt Werke VI, S. 467—468.]\par}

\hfill Stets der Ihrige\hspace*{3em}\par
Göttingen, 18. August 1844.\hfill C. F. \textsc{Gauss}.\par

A[stronomische] N[achrichten] Nro. 509 habe ich jetzt erhalten, auch bereits 511. Spätere fremde Beobachtungen, als die darin enthaltenen, habe ich noch keine gesehen (\textls[120]{woran}\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{i. e. daran, ob ich fremde einige Wochen früher oder später zu sehen bekomme.}\endgroup\ mir übrigens auch nicht viel gelegen ist).

\bigskip
\begin{center}[40.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen\SourceUncertain{,}{.} 1. September 1844.\end{center}

Nr. 918b.

{\small[Abgesehen von der Unterschrift gedruckt Werke VI, S. 468.]\par}

\bigskip
\begin{center}[41.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 3. September 184\SourceUncertain{4}{1}.\end{center}

Nr. 918c.

{\small[Mit Weglassung weniger Worte abgedruckt Werke VI, S. 468—469.]\par}

\bigskip
\begin{center}[42.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 6. September 1844.\end{center}

Nr. 919a.

{\small[Der Anfang dieses Briefes ist abgedruckt Werke VI, S. 469.]\par}

In meinem letzten Briefe habe ich erwähnt, dass die seit 50 Jahren gemachten Beobachtungen von P[\textsc{iazzi}] 13,194 und P[\textsc{iazzi}] 13,208[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{In dem Briefe vom 3. September 1844, Werke VI, S. 468, 469, sind die in Rede stehenden beiden Sterne mit XIII, 194 und 208 bezeichnet, das bedeutet: Stern Nr. 194 bezw. Nr. 208 in 13\textsuperscript{h} Rektaszension.]}\endgroup] den Rect-
\clearpage\SourceLeaf{308}\HistoricalHead{299}{R}{GAUSS AN SCHUMACHER.}\HistoricalFoot{}{38*}
\noindent ascensionsunterschied immer wachsend erscheinen lassen; erinnere ich mich aber recht, so habe ich hinzugesetzt, dass die jährliche Praecession des ersten um ein Paar Hunderttheile einer Secunde grösser ist als des zweiten. Dies ist zwar ganz richtig\SourceUncertain{;}{:} es hätte aber wohl, um augenblickliche Missdeutung zu verhüten, gesagt werden sollen, ein Paar Hunderttheile einer \textls[120]{Bogensecunde}, da der Rectascensionsunterschied der Sterne selbst\SourceUncertain{,}{.} wenn ich nicht irre\SourceUncertain{,}{.} in Zeitsecunden angesetzt war. Es ist aber auch möglich\SourceUncertain{,}{.} dass in meinem Briefe schon ein Paar Hunderttheile einer \textls[120]{Bogen}secunde gestanden hat[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Ist tatsächlich der Fall; siehe Werke VI, S. 469, Zeile 2.]}\endgroup]. --- Wahrscheinlich wird es nun mit den Cometenbeobachtungen nächstens vorbei sein.

\begin{flushright}Stets der Ihrige\hspace*{8em}\end{flushright}
\noindent\hspace*{\parindent}Göttingen, 6. September 1844.\hfill C. F. \textsc{Gauss}.\hspace*{1.5em}\par

\bigskip\Needspace{13\baselineskip}
\begin{center}[43.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 15. August 1847.\end{center}
\noindent\hspace*{\parindent}Nr. 1171 a.\par
Das Herrn \textsc{Meierstein} für Sie, mein theuerster Freund\SourceUncertain{.}{,} mitgegebene Paket werden Sie wohl schon erhalten haben, oder ungefähr gleichzeitig mit diesem Briefe erhalten. Ich erinnere mich nicht mit Gewissheit, ob ich in dem jenem Paket beigefügten Briefe[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Vom 13. August 1847, Briefwechsel Bd. V, S. 340---342.]}\endgroup] meine erste Neptunsbeobachtung Ihnen schon mitgetheilt habe, und will deshalb dieselbe hier zugleich mit den beiden folgenden aufführen.

{\small [Die Beobachtungen sind abgedruckt Werke VI, S. 472.]\par}

\textsc{Goldschmidt} ist von seiner Badereise noch nicht zurück, auch habe ich seit langer Zeit keine Nachricht von ihm.

\begin{flushright}Stets der Ihrige\hspace*{6em}\end{flushright}
\noindent\hspace*{\parindent}Göttingen, 1847 Aug. 15.\hfill \textsc{Gauss}.\hspace*{1.5em}
\clearpage\SourceLeaf{309}\HistoricalHead{300}{L}{VARIA.}
\bigskip\Needspace{13\baselineskip}
\begin{center}44.\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 20. Januar \SourceUncertain{1848}{1818}.\end{center}
\hspace*{\parindent}Nr. 1222a.

Mit vielem Danke schicke ich Ihnen, mein theuerster Freund, die Briefe von \textsc{Olde} u[nd] \textsc{Busch} zurück. Es würde früher geschehen sein, wenn ich nicht gehofft hätte, eine neue Beobachtung der Flora beifügen zu können, welche Hoffnung durch die[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Die Handschrift hat »das«.]}\endgroup] um die Zeit jedesmahl schlechte Witterung vereitelt ist. Einige spätere Beob[achtungen] von \textsc{Rümcker} geben die Abweichung der \textsc{Goldschmidt}schen Elemente
\begin{center}\begin{tabular}{@{}l@{\quad}r@{\qquad}l@{\qquad\qquad}l@{}}
1848 Jan. & 6 & \(+24''\) & \(-3''5\)\\
 & 7 & \(+25.1\) & \(-1.7\)\\
 & 8 & \(+21.1\) & \(+2.3\)
\end{tabular}\end{center}

Wie ich dabei zugleich erfahre, sind in Bonn die Beob[achtungen] discontinuirt, weil man den Planeten nicht hatte finden können; ich bedaure daher, dass die schon vor längerer Zeit Ihnen eingesandte \textsc{Goldschmidt}sche Ephemeride (so wie seine Elemente) noch nicht gedruckt ist.

Auf den Ausgang der Tracasserien in Pulkowa bin ich neugierig. Dass in bez[ug] auf Königsberg, \textsc{Jacobi} gegen den von \textsc{En[c]ke} ausgegangenen Vorschlag ist, wundert mich nicht, da jener nach Allem, was Sie mir früher mitgetheilt haben, gegen \textsc{E[ncke]} wenig freundlich gesinnt ist. \textsc{Galle} empfiehlt sich vielleicht auch durch ein gewandtes sociales Benehmen, wenigstens ist mir so, als hätte ich gelesen, er werde immer in den Soireen der Prinzessin von Preussen eingeladen, welche letztere bekanntlich auch die Stiffterin der öffentlichen Wintervorlesungen in der Singakademie über diverse Sujets ist.

Die hiebei zurückkommende Note des p. \textsc{de Gasparis} könnten Sie, glaube ich, auch dann ungedruckt lassen, wenn sie Ihnen bloss handschriftlich zugeschickt wäre.
\begin{flushright}Stets der Ihrige\hspace*{3em}\end{flushright}
\noindent\hspace*{\parindent}Göttingen, den 20. Januar 1848.\hfill C. F. \textsc{Gauss}.\hspace*{1em}
\clearpage\SourceLeaf{310}\HistoricalHead{301}{R}{GAUSS AN SCHUMACHER.}
\begin{center}[45.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 31. October 1848[\begingroup\GaussNewcommand{\thefootnote}{*}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Mit einigen andern Briefen, die sich \textsc{Schumacher} im Herbst 1848 von den bedeutendsten Astronomen hatte schreiben lassen, um den Fortbestand der durch die politischen Umwälzungen in ihrer Existenz bedrohten Altonaer Sternwarte sichern zu helfen, wurde auch dieser Brief von \textsc{Gauss} in einer sehr kleinen Anzahl von Exemplaren gedruckt und an geeignete Persönlichkeiten verschickt.]}\endgroup].\end{center}
\indent Nr. 1239a.\par
Ich danke Ihnen, mein verehrter Freund, für die gütige Übersendung des Circulars mit der Entdeckung des Cometen durch H[er]rn Dr. \textsc{Petersen}, dem seine oft bewährte Wachsamkeit zur Ehre gereicht. Prof. \textsc{Goldschmidt} hat zwei Nächte vergeblich danach ausgesehen, da der Himmel in der betreffenden Gegend bedeckt blieb.

Es ist lange, dass ich von Ihrem Befinden und Ergehen ohne Nachricht bin. Während des Kriegsgetümmels und so lange bei Ihnen Alles auf der Spitze stand, habe ich immer mit Unruhe an Sie denken müssen, wobei jedoch das ununterbrochene Forterscheinen Ihrer Astronomischen Nachrichten, ausgestattet mit so reichem Inhalt wie je in der friedlichsten Zeit, mich bei guter Hoffnung erhielt. Jetzt, wo dort wieder ein geordneter Zustand eintritt, geleitet von Männern, die, wie ich von mehrern gut unterrichteten Personen berichtet werde, allgemeine Hochachtung geniessen, gebe ich mich gern dem zuversichtlichen Vertrauen hin, dass auch Sie, Ihre Anstalt, und Ihre für die ganze astronomische Welt so wichtige, oder, wie ich füglich sagen kann, unentbehrliche Wirksamkeit sich der Früchte der geregelten Zustände und desselben Schutzes wie unter der Dänischen Regierung erfreuen werden.

Mehrere Dänische Monarchen, wenn man auch einige Jahrhunderte zurückgeht, haben durch ihr Verhalten gegenüber den astronomischen Bestrebungen Plätze in den Annalen dieser Wissenschaft erhalten, und man kann sich nicht enthalten, eine hervortretende Parallele zu ziehen. König \textsc{Friedrich} 2 [1558—1588] förderte \textsc{Tychos} Arbeiten in so grossartigem Styl, wie niemahls vorher oder nachher geschehen ist; sein Nachfolger \textsc{Christian} 4 [1588—1648], oder vielmehr sein Minister, dessen Namen \textsc{Lalande} an eine Schandsäule heftete, liess sichs angelegen sein, jene Schöpfung zu zertrümmern. Der flüchtige Astronom fand zuerst gastliche Aufnahme und Unterstützung
\clearpage\SourceLeaf{311}\HistoricalHead{302}{L}{VARIA.}
\noindent seiner Arbeiten in Ihrem engern Vaterlande Holstein, und bald nachher \SourceUncertain{(}{.}gerade jetzt genau vor ein Viertel-Tausend Jahren) wurde er mit offenen Armen von dem Haupt des Deutschen Reichs, Kaiser \textsc{Rudolf} 2 [1576---1611\SourceUncertain{]}{\textasciigrave} aufgenommen. Ein Contrast, der lange, sehr lange den Dänen ein Gegenstand der Beschämung, und uns Deutschen als ein Gegenstand des Stolzes gedient hat, und wenn man auch wohl auf die allgemeine niedrige Culturstufe des damaligen Zeitalters --- verglichen mit unsrer jetzigen (wahren oder vermeintlichen) Höhe hingewiesen hat, so wird dadurch doch\SourceUncertain{.}{,} soviel an der Dänischen Schuld weggenommen wird, eben unserm Triumph zugelegt. König \textsc{Friedrich} 6 [1808---1839] hat die Scharte auf eine edle Art ausgewetzt. Er gründete in Deutschland und durch einen deutschen Astronomen eine Anstalt, die \textls[120]{ohne Luxus} aber auf solider Basis, wie ein Centralpunkt und ein Bindungsmittel für alle astronomischen Arbeiten auf der ganzen Erde, seit etwa 30 Jahren so wohlthätige Wirksamkeit ausgeübt, und der Nachfolger \textsc{Christian} 8 [1839---1848] hat die Pflege der Anstalt nicht verkümmert. Unmöglich kann jetzt eine rein Deutsche Verwaltung eine solche Zierde des Landes sinken lassen, solange Sie noch der Träger derselben sein können!

Dass \textsc{Ewald} hier wieder eingesetzt ist, werden Sie schon seit längerer Zeit aus öffentlichen Nachrichten wissen; über \textsc{Weber} hat ähnliches auch wohl verlautet, noch \textls[120]{ehe} es eigentlich fest stand: jetzt ist aber seine Wiedereinsetzung \textls[120]{vollkommen} festgestellt, und Ostern 1849 wird er wieder hier eintreten.

\textsc{Bessels} Briefe an mich werde ich gegen die Zeit, wo Sie sie nöthig haben, zusammensuchen, und behalte mir dann das weitere vor.

Möchte doch bald recht erfreuliche Nachrichten von Ihrem Befinden erhalten\hfill Ihr stets treu ergebenster\hspace*{4.5em}\par
\indent Göttingen 31. October 1848.\hfill C. F. \textsc{Gauss}.\hspace*{1em}

\bigskip\Needspace{8\baselineskip}
\begin{center}[46.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 8. Mai 1850.\end{center}
\noindent\hspace*{3em}Nr. 1283\,a.
\begin{center}Mein theuerster Freund.\end{center}
In dem mir gütigst mitgetheilten Briefe des Herrn Prof. \textsc{Peters}, den ich so eben erhalten habe, und hieneben zurück schicke\SourceUncertain{.}{,} äussert dieser, es sei ihm
\clearpage\SourceLeaf{312}\HistoricalHead{303}{R}{GAUSS AN SCHUMACHER.}
\noindent anfangs nicht klar gewesen, warum ich den Unterschied zwischen (1) dem Azimuthe des grössten Kreises, der bei conformer Übertragung der Ellipse auf die Kugel zwei Punkte \(A\,B\) verbindet, und (2) dem des ersten Elemente[s] an \(A\) von der Übertragung der geodätischen Linie suche, da doch eigentlich anstatt (2) des letztern, die (3) Neigung der Ebene, die durch die Verticallinie des Beobachtungsplatzes und den beobachteten Punkt geht, gegen die Meridianebene des Beobachtungsplatzes das geltende sei, [und] erklärt sich am Ende diess so, dass er meint, ich habe die Ungleichheit von (2) und (3) ihrer Kleinheit wegen vernachlässigt.

Hierin ist Herr Prof. \textsc{Peters} ganz im Irrthum.

Ich habe bei meinen eignen Dreiecken (Seitenanzahl \(=75\)) diesen Unterschied \textls[120]{nicht} vernachlässigt, sondern durchgehends auf das sorgfältigste berechnet. Allerdings wäre es der Mühe nicht werth gewesen, denn die grösste dieserhalb zu machende Reduction war bei der Seite (Hohehagen-Inselsberg) nur \(0''00750\). Wenn ich nicht irre, hat auch \textsc{Bessel} irgendwo in den A[stronomischen] N[achrichten] dieses Unterschiedes erwähnt und Formeln dafür gegeben, ich habe eben keine Zeit danach zu suchen, und weiss daher nicht, ob seine Formeln mit den meinigen übereinstimmen.

Es gibt aber ausser dieser Reduction noch eine andere, theoretisch eben so nothwendige, die, so viel ich mich erinnere, \textsc{Bessel} nicht erwähnt hat, und die zwar auch nur sehr klein bleibt, aber doch [bei] meinen Dreiecken fast auf das 6\,fache von jenem Maximum steigt. Die grössten Werthe in meinem System sind

\medskip
\begin{center}
\begin{tabular}{@{}llllll@{}}
Standpunkt & Hils & Zielpunkt & Lichtenberg & Reduction & \(+0''01700\)\\
 & Hils & & Brocken & & \(-0,01815\)\\
 & Hohehagen & & Inselsberg & & \(-0,03690\)\\
 & Hohehagen & & Brocken & & \(+0,04230\)\\
\end{tabular}
\end{center}
\medskip

\textls[120]{Diese} Reduction hängt von der \textls[120]{Höhe} des Zielpunkts über derjenigen Fläche[\begingroup\GaussNewcommand{\thefootnote}{*}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Am Rande steht: Couche de Niveau.]}\endgroup] ab, auf welche man sich alle Punkte projicirt denkt (an sich gleichgültig; ich nehme die Meeresfläche). Da nemlich die Verticallinien zweier Punkte, z. B. Hils u[nd] Lichtenberg, nach unten verlängert nicht zusammenstossen (was nur dann Statt findet, wenn beide Plätze entweder [in]
\clearpage\SourceLeaf{313}\HistoricalHead{304}{L}{VARIA.}
\noindent einerlei Meridian oder in einerlei Parallel liegen\SourceUncertain{.}{,} so erscheinen dem Auge in Hils die verschiedenen Punkte derjenigen Geraden, die in Lichtenberg Eine dortige\SourceUncertain{;}{,} Verticale bildet, nicht in Einerlei Azimuth; daher die Reduction.

Die Formeln für \textls[120]{beiderlei} Reductionen setze ich nicht her\SourceUncertain{.}{,} da H[er]r Prof. \textsc{Peters} sie sich leicht selbst entwickeln kann.

Dass aber der Unterschied zwischen \SourceUncertain{2)}{(2)} und (3) in meiner Abhandl[ung\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textit{Untersuchungen über Gegenstände der höhern Geodaesie,} Werke IV, S. 259 ff.]}\endgroup] nicht erwähnt ist, hat seinen Grund nicht darin, weil ich ihn vernachlässige, sondern weil eine Erwähnung \textls[120]{gar nicht} dorthin gehörte. H[er]r \textsc{Peters} hätte eben so gut Anstoss daran nehmen können, dass ich des etwaigen Centrirens nicht erwähnte. Ich sehe jene beiden Reductionen (\textls[120]{falls} man nicht ihrer Kleinheit wegen sie ignoriren will) eben so gut wie das Centriren, wie nothwendige vorgängige Vorbereitungen an, die schon gemacht sein müssen, ehe man die Winkel wie fertig betrachten darf. In meiner Abhandlung sollte gelehrt werden, was mit den fertigen Winkeln (worunter ich eben die Winkel zwischen den ersten Elementen der geodätischen Linien verstehe\SourceUncertain{)}{,} weiteres geschehen soll, nicht aber was vorher geschehen sein muss. Diess wäre dem Geist der Abhandlung eben so fremdartig gewesen, als wenn man bei Lösung einer Aufgabe der sphärischen oder theorischen Astronomie immer erst lehren wollte, wie man gemessene Zenithdistanzen von der Refraction befreien müsse.

Soviel für Heute nur in grosser Eile
\par\noindent\hspace*{\fill}Stets der Ihrige\hspace*{6em}
\par\indent Göttingen 8. Mai 1850.\hfill C. F. \textsc{Gauss}.\hspace*{1em}

\medskip
Nach dem Kometen habe ich wegen immer bedeckten Himmels mich noch nicht umsehen können.

\bigskip\Needspace{13\baselineskip}
\begin{center}[47.]\end{center}
\begin{center}\textsc{Schumacher} an C. A. F. \textsc{Peters}.\quad Altona, 6. Juni 1850.\end{center}
\noindent\hspace*{3\parindent}Nr. 1289a.

\{\textsc{Gauss} scheint, mein bester Herr Professor, nicht ganz mit Ihren Bemerkungen zufrieden. In einer Antwort, die ich erst heute (Juni 5) erhalten habe, bemerkt er, Sie würden wahrscheinlich keine Antwort erwarten, denn
\clearpage\SourceLeaf{314}\HistoricalHead{305}{R}{SCHUMACHER AN PETERS.}\HistoricalFoot{XII.}{39}
\noindent die Frage käme ungefähr darauf zurück, warum man sich gerade mit einem und nicht mit einem anderen Gegenstande beschäftige? Er fährt fort:\}

»Es scheint mir am natürlichsten, davon auszugehen, dass bei einer grossen Messung ein System von Dreiecken gebildet ist, welches man auf allerlei Wegen weiter behandeln kann. Das vor aller künstlichen Behandlung als schon vorhanden gedachte Dreieck kann, wenn es auf der Fläche des Sphäroids liegen soll, kein anderes sein als das der kürzesten Linien, wenigstens wird jede andere Art etwas ganz willkürliches enthalten müssen.

\noindent\begin{minipage}[t]{.68\textwidth}\setlength{\parindent}{1.2em}\indent Dass man in \(A\) unmittelbar nur den diedrischen Winkel zwischen den beiden Verticalebenen misst, in denen einerseits \(A\) und \(B\), anderseits \(A\) und \(C\) liegen, ist bekannt; aber es ist zugleich klar, dass so kein \textls[120]{Dreieck entsteht}\begingroup\GaussNewcommand{\thempfootnote}{*)}\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup, denn die Verticalebene in \(A\), in welcher \(B\) liegt, und die Verticalebene in \(B\), in welcher \(A\) liegt, sind nicht einerlei, sondern schneiden\end{minipage}\hfill\begin{minipage}[t]{.28\textwidth}\vspace{0pt}\centering\begin{tikzpicture}[scale=.95]
\draw[line width=1pt] (0,0) to[bend left=10] (1.3,1.65) to[bend left=14] (3.25,-1.13) to[bend left=16] (0,0);
\node[left] at (0,-.15) {\sffamily A};
\node[above] at (1.3,1.75) {\sffamily B};
\node[below right] at (3.2,-1.1) {\sffamily C};
\end{tikzpicture}\end{minipage}
\noindent die Ellipsoidfläche in zwei \textls[120]{verschiedenen} elliptischen Bögen. Ohne die geodätischen Linien zu Seiten des ursprünglichen Dreiecks zu nehmen, würde die ganze Untersuchung gleichsam ihre Reinlichkeit\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\endgroup{} verlieren.\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotetext{\{Sie könnten vielleicht antworten: „eben weil kein Dreieck entsteht, will ich lieber Puncte behandeln“.\}}\GaussNewcommand{\thefootnote}{**)}\footnotetext{\{Es ist dies für das, was G[\textsc{auss}] meint, ein glücklich gewählter Ausdruck. Ein Wort steht statt einer langen Umschreibung.\}}\endgroup

Nur insofern kann ich Herrn \textsc{Peters} Äusserung verstehen, als er auf dem Sphäroid selbst gar keine Dreiecke dulden will, sondern nur Systeme von Puncten. Erst nachdem man von diesen eine conforme Darstellung auf die Kugelfläche getragen hat, sollen die so dargestellten Puncte durch grösste Kreisbögen zu Dreiecken verbunden werden. Dass mir meine ganze Auffassung besser gefällt, ist Geschmacksache, und beruhet zum Theil auch darauf, dass jene conforme Übertragung nur eine von unzählich vielen möglichen Behandlungsarten ist, und dass ich gerade darum fordere, dass das zu Behandelnde schon in einer gewissen Substantialität auftrete. Endlich kann noch angeführt werden, dass jene Dreiecksseiten auf dem Sphäroid als kürzeste Entfernungen allemal mit zu den Grössen gehören, deren Bestimmung gefordert wird.«
\clearpage\SourceLeaf{315}\HistoricalHead{306}{L}{VARIA.}
\{Ich bekenne Ihnen offen, mein bester Herr Professor, dass ich \textsc{Gauss}' Geschmack theile, glaube aber nicht, dass wir gut thun. die Discussion weiter fortzuführen, da sie nichts Wesentliches betrifft und es schwer hält, sich über Geschmackssachen, selbst wenn sie sich nur auf \textls[120]{Formen} beziehen\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Bei \textls[120]{Weinen} ist es noch schwerer.}\endgroup, zu vereinigen.

\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .

\noindent\hspace*{\parindent}Mit herzlichen Grüssen\hfill Ihr\hspace*{6em}\par
\noindent\hspace*{\parindent}Altona 1850, Jun. 6.\hfill \textsc{Schumacher}.\}\par

\bigskip
\begin{center}BEMERKUNGEN.\end{center}
{\small
Verzeichnis der Stellen, an denen die vorstehend abgedruckten Briefe in dem von C. A. F. \textsc{Peters} herausgegebenen
\begin{center}\textit{Briefwechsel zwischen C. F. Gauss und H. C. Schumacher}\\
Bde. I bis VI, Altona 1860 bis 1865\end{center}
\noindent einzureihen wären.
\begin{center}
\begin{tabular}{r@{\qquad}r@{\ }l@{\ }r@{\quad}c@{\ }r@{\quad}c@{\quad}r}
1. & Bd. I, & S. & 336 & zwischen Nr. & 189 & und & 190\\
2. & & S. & 418 & » & 228 & & 229\\
3. & II, & S. & 23 & » & 253 & & 254\\
4. & & S. & 224 & » & 374 & & 375\\
5. & & S. & 251 & » & 383 & & 384\\
6. & III. & S. & 56 & » & 533 & & 534\\
7. & & S. & 123 & gehört zu Nr. & 564 & & \\
8. & & S. & 123 & zwischen Nr. & 564 & und & 565\\
9. & & S. & 191 & gehört zu Nr. & 603 & & \\
10. & & S. & 195 & » & 605 & & \\
11. & & S. & 198 & » & 608 & & \\
12. & & S. & 199 & zwischen Nr. & 609 & und & 610\\
13. & & S. & 199 & » & 609 & & 610\\
14. & & S. & 199 & » & 609 & & 610\\
15. & & S. & 200 & gehört zu Nr. & 611 & & \\
16. & & S. & 203 & zwischen Nr. & 613 & und & 614\\
17. & & S. & 203 & » & 613 & & 614\\
18. & & S. & 203 & gehört zu Nr. & 614 & & \\
19. & & S. & 226 & zwischen Nr. & 630 & und & 631\\
20. & & S. & 369 & » & 691 & & 692\\
21. & & S. & 380 & » & 697 & & 698\\
22. & IV, & S. & 90 & gehört zu Nr. & 789 & & \\
23. & & S. & 91 & zwischen Nr. & 789 & und & 790\\
24. & & S. & 101 & gehört zu Nr. & 798 & & \\
\end{tabular}
\end{center}
}
\clearpage\SourceLeaf{316}\HistoricalHead{307}{R}{BEMERKUNGEN.}\HistoricalFoot{}{39*}
\begin{center}
\begin{tabular}{r@{\qquad}r@{\ }l@{\ }r@{\quad}c@{\quad}r@{\quad}c@{\quad}r}
25. & & S. & 103 & gehört zu Nr. & 800 & & \\
26. & & S. & 105 & » & 801 & & \\
27. & & S. & 108 & \SourceUncertain{»}{» or ·} & 803 & & \\
28. & & S. & 109/10 & » & 804 & & \\
29. & & S. & 111,2 & » & 805 & & \\
30. & & S. & 118 & » & 808 & & \\
31. & & S. & 119 & » & 810 & & \\
32. & & S. & 150 & » & 834 & & \\
33. & & S. & 135 & zwischen Nr. & 822 & und & 823\\
34. & & S. & 202 & » & 865 & & 866\\
35. & & S. & 263 & » & 906 & & 907\\
36. & & S. & 281 & » & 915 & & 916\\
37. & & S. & 281 & » & 915 & & 916\\
38. & & S. & 281 & & 915 & & 916\\
39. & & S. & 282 & \SourceUncertain{»}{» or ·} & 918 & & 919\\
40. & & S. & 282 & » & 918 & & 919\\
41. & & S. & 282 & » & 918 & & 919\\
\SourceUncertain{42.}{42. or 12.} & & S. & 284 & » & 919 & & 920\\
43. & V, & S. & 342 & » & 1171 & & 1172\\
44. & & S. & 424 & » & 1222 & & 1223\\
45. & VI, & S. & 4 & » & 1239 & & 1240\\
46. & & S. & 75 & » & 1283 & & 1284\\
47. & & S. & 81 & » & 1289 & & 1290.
\end{tabular}
\end{center}

Diese Briefe zerfallen in drei verschiedene Sorten. Die Briefe 1. bis 6., 8., 19. bis 21. und 44. bis 47. waren anscheinend zur Zeit als der \textit{Briefwechsel} gedruckt wurde nicht bekannt. Die Briefe bezw. Briefstellen 9. bis 14. beziehen sich auf einen Streit zwischen \textsc{Bessel} und \textsc{Encke}, 15. auf zwei Physiker, die wohl 1838 als Ersatz für \textsc{Wilhelm Weber} in Frage kamen, 16. bis 18. auf ein Honorarangebot des Verlegers \textsc{Cotta}, 22. bis 32. auf den Streit zwischen \textsc{Lamont} und \textsc{Wilhelm Weber} und sind mit Rücksicht auf die damals noch lebenden Beteiligten von \textsc{Peters} unterdrückt worden (vergl. das Vorwort des Herausgebers, \textit{Briefwechsel} Bd. I, S. IV). Endlich sind die Briefe 33. bis 43., die im wesentlichen Beobachtungsergebnisse enthalten, von \textsc{Schumacher} in den Astronomischen Nachrichten veröffentlicht worden und mit Ausnahme der Briefe 34. und 37. im Bande VI der Werke wiederabgedruckt. Im vorstehenden sind die Briefe 34. und 37. und von den übrigen die von \textsc{Schumacher} weggelassenen Stellen wiedergegeben.

Die Handschriften der Briefe, mit Ausnahme der zu den Nummern 3., 4., 31. und 43. gehörigen, befinden sich im \textsc{Gauss}archiv. Die Handschriften der Briefe 34. und 43. sind im Besitz der Erben von C. F. A. \textsc{Peters}, dem Abdruck liegen von \textsc{Paul Stäckel} angefertigte Abschriften zugrunde. --- Ferner befindet sich eine Reihe von Briefen von \textsc{Gauss} an \textsc{Schumacher} im Archiv der Dänischen Gradmessung zu Kopenhagen\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Vergl. auch das \textit{Vorwort des Herausgebers} C. A. F. \textsc{Peters} in Bd. I des \textit{Briefwechsels}, S. III.}\endgroup. Es sind dies zunächst die Briefe vom 22. 12. 1827 (abgedruckt im \textit{Briefwechsel Gauss-Schumacher}, Band II, S. 141---145), vom 7. 1. 1828 (abgedruckt ebenda, S. 145---150), vom 28. 1. 1828 (abgedruckt ebenda, S. 152---155), vom 17. 5. 1831 (abgedruckt ebenda, S. 258---261) und vom 25. 6. 1831 (abgedruckt ebenda, S. 263---266). Des weitern ist in Kopenhagen der Brief vom 28. 11. 1824 (abgedruckt ebenda, S. 1---4), und von dem Briefe vom 10. 12. 27 (abgedruckt ebenda, S. 135---139) der erste Teil (im Abdruck S. 135---137,
\clearpage\SourceLeaf{317}\HistoricalHead{308}{L}{VARIA.}
\noindent Zeile 10, endend mit den Worten »subtrahiren«), während die Urschrift des zweiten Teils (S. 137---139 des Abdrucks) sich im \textsc{Gauss}archiv befindet. Endlich aber besitzt die Dänische Gradmessung noch den Brief vom 23. 6. 1825 und einen undatierten Brief, die beide im Abdruck fehlen und die daher oben unter 3. und 4. wiedergegeben sind. Die Vergleichung mit den Briefen Nrn. 371---376 des Abdrucks zeigt, dass der undatierte Brief am 21. oder 22. Januar 1830 in \textsc{Schumachers} Hände gelangt ist. Im Jahre 1920 sind durch die Güte des damaligen Direktors der Dänischen Gradmessung F. A. \textsc{Buchwaldt}, dem \textsc{Gauss}archiv photographische Nachbildungen aller dieser Briefe zum Geschenk gemacht worden.

Die von \textsc{Schumachers} Erben durch Vermittlung von P. \textsc{Stäckel} im Jahre 1898 für das \textsc{Gauss}archiv erworbene Sammlung der Briefe von \textsc{Gauss} an \textsc{Schumacher} wurde später durch die in den Akten der Redaktion der Astronomischen Nachrichten aufgefundenen Briefe 33. bis 42., \SourceUncertain{45}{15}., 46. und 47. ergänzt; die Handschrift des in dem Briefe 47. von \textsc{Schumacher} an \textsc{Peters} auszugsweise wiedergegebenen Briefes von \textsc{Gauss} ist anscheinend verloren.

\begin{flushright}\textsc{Schlesinger}.\end{flushright}
\clearpage\endgroup

%% ---- begin parts/varia_43_V_dirichlet_318_320.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{318}\NoSourceHead
\vspace*{0.3\textheight}
\pdfbookmark[0]{V. Zum Briefwechsel Gauss-Dirichlet.}{orig-div-varia_43_V_dirichlet_318_320-0}\hypertarget{orig-div-varia_43_V_dirichlet_318_320-0}{}\zlabel{orig-div-varia_43_V_dirichlet_318_320-0}\begin{center}\textbf{V.\ \ Zum Briefwechsel Gauss-Dirichlet.}\end{center}
\begin{center}\textsc{Gauss} an P.\ G.\ \textsc{Lejeune Dirichlet}.\quad Göttingen, 2. November 1838.\end{center}
\indent Nr. V\,a.

Ich habe Ihnen, mein hochgeschätztester Freund\SourceUncertain{,}{.} noch meinen verbindlichsten Dank abzustatten, sowohl für die gefällige Mittheilung Ihrer schönen Abhandlungen, als für die freundlichen Zeilen, womit Sie solche begleitet haben. Beklagen muss ich aber, dass die mir gemachte Hoffnung Sie hier zu sehen für diessmahl vereitelt ist, desto mehr, je mehr ein Zusammensein mit Ihnen in dieser trüben Zeit auch zu meiner eignen Aufheiterung beigetragen haben würde.

Sie erwähnen dabei der früher dem Herrn \textsc{Krone} von mir gemachten Mittheilung und der ihm auferlegten Discretion. Ich wünsche, dass Sie das letztere nicht ausdeuten mögen und explanire deshalb, dass ich, indem ich von vorne her ihm die Erwartung anzeigte, dass davon nichts \textls[120]{öffentlich} bekannt gemacht werde, weder unmittelbar, noch mittelbar in Folge weiterer Mittheilung an andere, nur mir die Möglichkeit habe conserviren wollen, meine Untersuchungen selbst zu publiciren, welche Möglichkeit wegfällt, sobald die Ausarbeitung für mich allen Reiz verloren hat. Mit Vergnügen würde ich Ihnen dieselben Gegenstände entwickeln, wozu sich aber jedenfalls \textls[120]{zwei} Umstände verbinden müssten: von Ihrer Seite ein etwas längerer Aufenthalt und von der meinigen hinlängliche Musse (und Heiterkeit), um die Gegenstände in die zur Mittheilung erforderliche Ordnung zu bringen, was um so schwieriger ist, da \textls[120]{weniges}, und gar \textls[120]{nichts Geordnetes} von mir darüber niedergeschrieben vorliegt. Ich kann Ihnen indessen versichern, dass ich selbst sehnlich wünsche, dass die Umstände mir die Ausarbeitung bald verstatten mögen.
\clearpage\SourceLeaf{319}\HistoricalHead{310}{L}{VARIA.}
Zu \textls[120]{allernächst} werde ich freilich die wenige Zeit, die mir von andern Geschäften, die ich nichtwissenschaftlich nennen muss, übrig bleibt, für die Vollendung einer \textls[120]{andern} Untersuchung verwenden müssen, die inzwischen auch für Sie vielleicht nicht ohne alles Interesse sein wird.

Indem Sie in Ihrem Briefe mehrere Gegenstände der Höhern Arithmetik erwähnen, thut mir das Herz weh. Denn je höher ich diesen Theil der Mathematik über alle andern setze und von jeher gesetzt habe, um so schmerzhafter ist es mir, dass --- unmittelbar oder mittelbar durch die \textls[120]{äussern} Verhältnisse --- ich so sehr von meiner Lieblingsbeschäftigung entfernt bin. Meine Theorie der Anzahl der Classen der quadratischen Formen, welche ich bereits 1801 besass, und auf deren Ausarbeitung ich mich als auf ein besonders reizendes Geschäft im Voraus freuete, habe ich von einer Zeit zur andern hinausschieben müssen. Vor etwa 2 oder 3 Jahren glaubte ich aber die rechte Zeit gefunden zu haben, und habe damals wirklich schon ein Stück ausgearbeitet, bei welcher Gelegenheit sich mir mehreres Interessantes, ganz Neues darbot (nicht in Beziehung auf den Bestand der Theorie selbst, welcher seit 1801 vollständig ist, sondern in Beziehung auf die dazu führenden oder einleitenden Wahrheiten). Allein leider musste ich das Geschäft wieder abbrechen und habe es bisher noch nicht wieder aufnehmen können, so schmerzlich mir diess auch gewesen ist. Gewiss wissen Sie übrigens auch selbst aus vielfacher eigner Erfahrung, was dergleichen \textls[120]{Wiederaufnehmen} sagen will; es ist damit nicht wie mit Tagelöhnerarbeiten, in denen man jeden Augenblick abbrechen und jeden Augenblick wieder anfangen kann. Es gehört dann immer erst viel Anstrengung u[nd] viel freie Zeit dazu, um alles wieder in die vorige Frische zu bringen.

Was Sie von Streitigkeiten \textsc{Poinsots} oder \textsc{Poissons} über die Attraction der elliptischen Sphäroide schreiben, ist mir unbekannt geblieben. Ich habe allerdings beim Durchblättern der Com[p]tes Rendus bemerkt, dass von einem solchen Streite die Rede war, aber diese Blätter überschlagen, da mir dergleichen Gezänk zuwider ist. In der That, so wie mir nichts erfreulicher ist, als wenn ich bemerke, dass jemand die Wissenschaft nur um ihrer selbst willen cultivirt, so ist mir nichts widerlicher, als wenn Personen, die ich sonst wegen Ihrer Talente hochschätze, ihre Kleinlichkeit des Charakters zur Schau tragen.
\clearpage\SourceLeaf{320}\HistoricalHead{311}{R}{GAUSS AN DIRICHLET.}
Indem ich Ihnen von unserm geliebten \textsc{Weber} herzliche Grüsse bestelle, empfehle ich mich Ihrem freundlichen Andenken

\noindent\hfill Ganz ergebenst\hspace*{3em}

\noindent\hspace*{\parindent}Göttingen den 2. November 1838.\hfill C. F. \textsc{Gauss}.

\bigskip\bigskip
\begin{center}BEMERKUNGEN.\end{center}
Der vorstehend wiedergegebene Brief befand sich unter anderen zum Nachlass von \textsc{Dirichlet} gehörigen Papieren im Besitz des im Oktober 1927 verstorbenen Göttinger Professors \textsc{Leonard Nelson}, eines Urenkels von \textsc{Dirichlet}, der kurz vor seinem Ableben dem einen von uns von dem Vorhandensein dieses Briefes Mitteilung machte und seinen Abdruck in \textsc{Gauss}' Werken genehmigte. Eine Photographie der Handschrift befindet sich jetzt im \textsc{Gauss}archiv. --- Der Brief gehort als Antwort auf \textsc{Dirichlets} Schreiben an \textsc{Gauss} vom 9. September 1838 in dem Abdruck des \textit{Briefwechsels zwischen Lejeune Dirichlet und Gauss} im II. Bande von \textit{G. Lejeune Dirichlets Werken} (Berlin, 1897), S. 371--387, auf S. 383, zwischen die Briefe V. und VI; vergl. ebenda S. 371 die Fussnote des Herausgebers \textsc{L. Fuchs}.

\begin{flushright}\textsc{Brendel}. \textsc{Schlesinger}.\hspace*{2em}\end{flushright}
\clearpage\endgroup

%% ---- begin parts/varia_43_VI_a_humboldt_321_328.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{321}\NoSourceHead
\pdfbookmark[0]{VI. Zum Briefwechsel Gauss-A. v. Humboldt.}{orig-div-varia_43_VI_a_humboldt_321_328-0}\hypertarget{orig-div-varia_43_VI_a_humboldt_321_328-0}{}\zlabel{orig-div-varia_43_VI_a_humboldt_321_328-0}\begin{center}\textbf{VI. Zum Briefwechsel Gauss-A. v. Humboldt.}\end{center}

\bigskip
\begin{center}[1.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Alexander} v. \textsc{Humboldt}.\quad Göttingen, 13. Juni 1833.\end{center}

\indent Nr. 22a.

Schon längst hätte ich Ihnen, mein innigst verehrter Freund, für Ihren so überaus gütigen Brief und die mir so ehrenvolle Bemühung, die Sie sich mit dem Artikel in den hiesigen G[elehrten] A[nzeigen\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Siehe den Brief A. v. \textsc{Humboldts} an \textsc{Gauss} vom 17. Februar 1833, \textit{Briefe zwischen A. v. Humboldt und Gauss}, herausgegeben von K. \textsc{Bruhns}, Leipzig 1877, S. 22---26. Es handelt sich um die Anzeige der Abhandlung \textit{Intensitas vis magneticae terrestris ad mensuram absolutam revocata}, vom 24. Dezember 1832, Werke V, S. 293---304. Die Abhandlung selbst erschien in den Commentationes soc. reg. sc. Gott. recentiores, vol. VIII, Werke V, S. 79---118.]}\endgroup] gemacht haben, meinen wärmsten Dank abstatten sollen. Ich habe damit gezögert, weil ich wünschte, damit eine \textls[120]{gewisse} Nachricht von dem hiesigen magnetischen Observatorium verbinden zu können. Es wurden dem Bau desselben (obwohl schon im Januar genehmigt) von Seiten der Stadt einige Schwierigkeiten in den Weg gelegt (der gewählte Platz streitig gemacht): jetzt sind dieselben beseitigt, der Bau hat begonnen und wird hoffentlich in kurzer Zeit beendigt werden. Dass von der Übersetzung, deren Sie den gedachten Artikel gewürdigt haben, in Paris ein öffentlicher Gebrauch gemacht sei, ist mir noch nicht bekannt geworden. Inzwischen ist die Abhandlung selbst, obwohl sie erst in den 8-ten Band der Commentationes kommt (und der 7-te ist noch nicht ausgegeben, obwohl fertig), doch ausnahmsweise bereits gedruckt, und ich bitte Sie, das angeschlossene Exemplar mit dem Wohlwollen, woran Sie mich gewöhnt haben, aufzunehmen.

Dass die unbedeutenden Versuche, die ich vor 5 Jahren bei Ihnen zu machen das Vergnügen hatte, mich der Beschäftigung mit dem Magnetismus
\clearpage\SourceLeaf{322}\HistoricalHead{313}{R}{GAUSS AN HUMBOLDT.}\HistoricalFoot{XII.}{40}
\noindent zugewandt hätten, kann ich zwar nicht eigentlich sagen, denn in der That ist mein \textls[120]{Verlangen} danach so alt, wie meine Beschäftigung mit den exacten Wissenschaften überhaupt, also weit über 40 Jahr; allein ich habe den Fehler, dass ich erst dann recht eifrig mich mit einer Sache beschäftigen mag, wenn mir die Mittel zu einem rechten Eindringen zu Gebote stehen u[nd] daran fehlte es früher. Das freundschaftliche Verhältniss, in welchem ich zu unserm trefflichen \textsc{Weber} stehe, seine ungemein grosse Gefälligkeit, alle Hülfsmittel des Physik[alischen] Cabinets zu meiner Disposition zu stellen und mich mit seinem eignen Reichthum an praktischen Ideen zu unterstützen, machte mir die ersten Schritte erst möglich, und den ersten Impuls dazu haben doch wieder \textls[120]{Sie} gegeben, durch einen Brief an \textsc{Weber}, worin Sie (Ende 1831) der unter Ihren Auspicien errichteten Anstalten für Beobachtung der täglichen Variation erwähnten.

Im gegenwärtigen Jahre habe ich meine Apparate hauptsächlich für den Electromagnetismus gebraucht, ferner für die Induction, die sich damit auf das schönste messbar machen lässt. In der allerletzten Zeit sind wir beschäftigt mit galvanomagnetischen Versuchen in Grossem Maassstabe. Eine \textls[120]{Drahtverbindung} zwischen der Sternwarte u[nd] dem Physikalischen Cabinet ist eingerichtet; ganze Drahtlänge circa 5000 Fuss. Unser \textsc{Weber} hat das Verdienst, diese Drähte gezogen zu haben (über den Johannisthurm und Accouchirhaus) ganz allein. Er hat dabei unbeschreibliche Geduld bewiesen. Fast unzähligemale sind die Drähte, wenn sie schon ganz oder zum Theil fertig waren, wieder zerrissen (durch Muthwillen oder Zufall). Endlich ist seit einigen Tagen die Verbindung, wie es scheint, \textls[120]{sicher} hergestellt; statt des frühern feinen Kupferdrahts ist etwas starker Eisendraht (gefirnisst) angewandt. Die Wirkung ist \textls[120]{sehr imponirend}, ja sie ist jetzt zu stark für meine eigentlichen Zwecke. Ich wünsche nämlich zu versuchen, sie zu \textls[120]{telegraphischen} Zeichen zu gebrauchen, wozu ich mir eine Methode ausgesonnen habe; es leidet keinen Zweifel, dass es gehen wird u[nd] zwar wird mit Einem Apparat Ein Buchstabe weniger als 1 Minute erfordern. Will man mehrere Apparate u[nd] Ketten anstellen, so wird man durch Theilung des Geschäfts jede beliebige Geschwindigkeit erlangen können. Ein ganz ähnliches Princip wandte ich neulich zu telegraphischen Zeichen mit dem Heliotrop an, wobei Herr Professor \textsc{Weber} beobachtete. Obgleich wir beide noch wenig eingeübt
\clearpage\SourceLeaf{323}\HistoricalHead{314}{L}{VARIA.}
\noindent waren, wurde doch eine Phrase von 21 Buchstaben binnen etwa 7 Minuten transmittirt u[nd] zwar so, dass durchaus keine Zweideutigkeit Statt fand. Das Telegraphiren mit dem Heliotrop ist auf jede noch so grosse Distanz (wo nur die Erde offene Aussicht darbietet) anwendbar, aber freilich vom Sonnenschein abhängig. Allein dasselbe würde bei Nacht mit Lampen geschehen, und gern Distanzen von 6 oder mehr Meilen angewandt werden können. Dagegen wäre das Telegraphiren mit dem Electrogalvanismus von Wetter u[nd] Tageszeit gänzlich unabhängig und ich bin geneigt zu glauben, dass man mit Einem Schlage ungeheuere Distanzen anwenden könnte. Wäre nur zu den Kosten Rath zu schaffen, so meine ich, würde man \textls[120]{unmittelbar} von Göttingen nach Hannover correspondiren können. Ich habe selbst den Einfall gehabt, ob man in Zukunft, wenn erst Eisenbahnen allgemeiner sind, nicht die \textls[120]{Gleise} selbst (wobei man freilich zwischen den einzelnen Schienen sich dauernder metallischer Berührung versichern müsste) anstatt der Leitungsdrähte gebrauchen könnte. Freilich ist wohl zu besorgen, dass wenn diese Gleise lange Strecken feuchter Erde berühren, ein grosser Theil, wo nicht fast alles vom Strom sich unterwegs zerstreut; inzwischen kann doch nur erst Erfahrung im Grossen hierüber entscheiden. Einige Versuche, die eine ähnliche Tendenz haben, werden wir bald anstellen.

Ich schreibe diesen Brief eben inmitten einer Reihe von Versuchen, wo H[err] Professor \textsc{Weber} im Kabinet in vielfachen Combinationen von Metallen u[nd] Flüssigkeiten) galvanische Ströme durch unsre Drahtkette schickt. um deren Stärke an meinem Apparate zu messen. Ein Halbdutzend sind angestellt, die alle (Eine ausgenommen) das Messungsvermögen meines Apparats weit übersteigen, d.~i. Ausschläge von wenigstens 1000 Scalentheilen zu geben scheinen, während mein Apparat nur von \(-640\) bis \(+640\) geht. Nun, einem \textls[120]{solchen} Fehler wird schon abzuhelfen sein (mein Multiplicator hat 160 Windungen; ich brauche nur eben einen von 50 oder 30 zu substituiren). Während dieser Versuche bemerke ich indessen eine ungewöhnlich starke Schwankung der Nadel; die Declination hat in \textonequarter{} Stunde (von 6\textonehalf---6\textthreequarters{} Uhr, \Jupiter{} [Donnerstag] Jun. 13) c[ir]ca 20 Scalentheile (etwa \(7'20''\)) abgenommen; also irgendwo ein magnetisches Gewitter; eine Nachwirkung der galvanischen Ströme ist es nicht (die ich überhaupt für eine Einbildung halten möchte), denn meine \textls[120]{beiden}
\clearpage\SourceLeaf{324}\HistoricalHead{315}{R}{GAUSS AN HUMBOLDT.}\HistoricalFoot{}{40*}
\noindent Apparate zeigen dasselbe. Ich sehe (etwas später \(7^{\mathrm{h}}\ldots 7\SourceUncertain{\tfrac{1}{2}}{\tfrac{1}{4}}^{\mathrm{h}}\)), dass die Nadeln fast eben so schnell wieder umkehren.

Vielleicht ist Ihnen nicht uninteressant, wenn ich hinzufüge, dass für jene Versuche gar keine starken Säulen nöthig sind; ja heute Mittag wurde ein Versuch mit \textls[120]{Einem} Plattenpaare von nur 1 Zoll Durchmesser gemacht, wo doch der Erfolg noch immer viel zu stark war. Übrigens ist dieser letzte Umstand nicht so wunderbar, wie er anfangs scheint, denn da hier die grosse Drahtlänge den bei weitem grössten Theil des Widerstandes ausmacht, so ist dagegen der Widerstand in der Flüssigkeit auch bei sehr kleinen Platten nur ein Bruch davon und die Wirkung daher wenig stärker, wenn man auch noch so grosse Platten nehmen wollte. Anders verhält es sich aber, wenn man \textls[120]{mehrere} Paare (als Säule) verbindet, da ist die Wirkung beinahe der Anzahl der Plattenpaare proportional.

Soeben hat mir \textsc{Weber} angezeigt, \textls[120]{welche} Combinationen er gemacht hat (übrigens allemahl kleine Zink u[nd] Kupferplatten). In \textls[120]{vier} Versuchen war der Erfolg für mich unmessbar gross; dabei waren genommen:
\begin{center}\begin{tabular}{@{}r@{\ \ }r@{\quad}c@{\quad}c@{\quad}r@{\ \ }l@{\quad}l@{\quad}c@{}}
1) & 10 & Plattenpaare & mit & 10 & p[ro] & c[ent] & Salzwasser\\[2pt]
2) & 20 & \textemdash & \textemdash & 10 & p. & c. & \textemdash\\[2pt]
3) & 10 & \textemdash & \textemdash & 20 & p. & c. & \textemdash\\[2pt]
4) & 5 & \textemdash & \textemdash & 20 & [p. & c.] & \textemdash
\end{tabular}\end{center}
\noindent Dagegen in einem fünften Versuch war die Wirkung zwar anfangs auch noch zu stark, aber nach einigen Minuten hatte die Kraft soweit abgenommen, dass sie messbar wurde: sie betrug 602 Scalentheile (\(3^0\,40'\)), hiebei waren genommen
\begin{center}\begin{tabular}{@{}r@{\ \ }r@{\quad}c@{\quad}c@{\quad}r@{\ \ }l@{\quad}l@{\quad}c@{}}
5) & 5 & Plattenpaare & mit & 10 & p. & c. & Salzwasser.
\end{tabular}\end{center}
\noindent Am merkwürdigsten war der sechste Versuch, wobei der Ausschlag nur mässig war, aber seltsam genug die Intensität beständig \textls[120]{wuchs} von 80 bis 160 Scalentheilen (\(\tfrac{1}{2}\) Grad\,—\,1 Grad). Bei diesem Versuch waren 10 Plattenpaare gebraucht, aber die ganz neuen Tuchscheiben nur mit \textls[120]{destillirtem} Wasser getränkt. Morgen werden wir diese Versuche fortsetzen, auch einen neuen Modus des Telegraphirens, der mir inzwischen eingefallen ist, versuchen. Doch ich darf Sie nicht länger mit meinen zum Theil noch der Reife mangelnden Gedanken
\clearpage\SourceLeaf{325}\HistoricalHead{316}{L}{VARIA.}
\tolerance=9999\emergencystretch=6em
\noindent ermüden und schliesse mich der Fortdauer Ihres Wohlwollens angelegentlichst und gehorsamst empfehlend:

\indent Göttingen den 13. Junius 1833.\hfill C. F. \textsc{Gauss}.

\bigskip\Needspace{13\baselineskip}
\begin{center}[2.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Alexander} v. \textsc{Humboldt}.\quad Göttingen, 9. Juli 1845.\end{center}
\noindent\hspace*{3\parindent}Nr. 35a.

\noindent\hspace*{8\parindent}Hochverehrtester Freund und Gönner!

Da ich durch das Rundschreiben der Königlich Preussischen Ordens-Commission vom 7. Junius d. J. aufgefordert bin, bis zum 14. d. M. ein consultatives Votum in Beziehung auf die Wiederverleihung des pour le mérite Ordens an die Stelle des verstorbenen Professors A. W. v. \textsc{Schlegel} abzugeben: so verfehle ich nicht, dazu
\begin{center}den Herrn Professor \textsc{Dirichlet} in Berlin\end{center}
\noindent in Vorschlag zu bringen. Derselbe hat zwar meines Wissens noch gar kein grosses Werk publicirt, und auch seine einzelnen Abhandlungen füllen noch gerade kein grosses Volumen. Aber sie sind Juwele, und Juwele wägt man nicht mit der Krämerwaage.

Die Aufforderung injungirte zwar, die Vorschläge \textls[120]{unabhängig} \penalty0 \textls[120]{von} \penalty0 \textls[120]{jeder} \penalty0 \textls[120]{Rücksicht} abzugeben; allein aus dem Zusammenhange scheint doch zu folgen, dass damit zunächst gemeint ist, der neue Ritter könne ganz wohl einem ganz andern Fache angehören als der abgegangene. Sollte jene Injunction aber ganz buchstäblich genommen werden müssen, nemlich unabhängig von \textls[120]{jeder} Rücksicht, also auch von der, ob einige Aussicht sei, dass dem Vorschlage, wie ungewöhnlich er auch sei, Folge gegeben werden könne, so bekenne ich, dass mir die Wahl zwischen H[er]r[n] \textsc{Dirichlet} und H[errn] \textsc{Eisenstein} schwer geworden sein würde, da die Arbeiten des letztern in vollem Maasse dasselbe Prädicament verdienen, wie die des erstern. Ich habe aber geglaubt, dieses Bekenntniss jedenfalls hier aussprechen zu müssen, um damit diejenige Empfehlung, mit welcher Sie den hochbegabten jungen Mann vor einem Jahr nach Göttingen begleiteten[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Siehe A. v. \textsc{Humboldts} Brief vom 14. Juni 1844, \textit{Briefe zwischen A. v. Humboldt und Gauss}, herausgegeben von K. \textsc{Bruhns}, Leipzig 1877, S. 51.]}\endgroup], jetzt zu erwidern.
\tolerance=1000\emergencystretch=3em
\clearpage\SourceLeaf{326}\HistoricalHead{317}{R}{GAUSS AN HUMBOLDS.}
Seit jenem Empfehlungsbriefe habe ich von Ihnen\SourceUncertain{,}{.} mein verehrter Freund, keine directen Nachrichten gehabt\SourceUncertain{,}{.} aber öfter in öffentlichen Blättern Ihrer grössern Reisen erwähnt gefunden, woraus ich freudig auf Ihr fortwährendes Wohlbefinden geschlossen habe. Von mir kann ich nicht ganz dasselbe rühmen. Gern hätte ich die Reise nach Cambridge gemacht, es hielt mich aber (freilich auch neben andern Gründen) die Sorge um meine Gesundheit davon ab, und ich freue mich jetzt dieser Verleugnung, da der heurige Sommer so furchtbar heiss ausfällt, dass er mir auch\SourceUncertain{,}{.} wo ich zwischen meinen vier Pfählen bleiben darf, fast unerträglich wird. Das in der vergangenen Nacht hier eingetretene Gewitter scheint einige Linderung zur Folge zu haben. \textsc{Weber} hat, seitdem er 1843 Göttingen verlassen hat, mich schon oft, zuletzt vor einem Monat, mit einem Besuche erfreut. Aber für seine verlorene herumirrende Anwesenheit ist das kein Ersatz und meine Beschäftigungen mit dem mir früher so lieb gewordenen Zweige der Naturwissenschaften sind seit jener Zeit sehr beschränkt oder suspendirt.

Gegenwärtig bin ich ohnehin mit einer ganz heterogenen Arbeit beschäftigt, die für den Geist wenig Reizendes hat und einen sehr grossen Zeitaufwand erfordert, welchen ich aber doch gern bringe, da er sich auf ein wichtiges Institut der Universität[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Es handelt sich um die Professorenwitwenkasse zu Göttingen. Siehe 'das \textit{Votum} von \textsc{Gauss} bei der schriftlichen Abstimmung im Universitätssenat vom 9. Januar 1845, abgedruckt Werke IV, S. 119—125 und die \textit{Untersuchung des gegenwärtigen Zustandes der Professorenwitwenkasse zu Göttingen}, abgedruckt ebenda S. 125—188.]}\endgroup] bezieht, der ich seit 38 Jahren meine äussere Stellung schuldig bin.

Bewahren Sie ferner freundliches Andenken
\begin{flushright}Ihrem\hspace*{10em}\\
innigen Verehrer\hspace*{3em}\end{flushright}
\noindent\hspace*{\parindent}Göttingen 9. Julius 1845.\hfill C. F. \textsc{Gauss}.\hspace*{1em}

\bigskip\Needspace{8\baselineskip}
\begin{center}[3.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Alexander v. Humboldt}.\quad Göttingen, 28. Februar 1851.\end{center}
\noindent\hspace*{3\parindent}Nr. 39\,a.\par
Verzeihen Sie, mein hochverehrter Freund, die Verspätung meiner Antwort auf Ihr gütiges Schreiben. Ich habe erst auf unsrer Bibliothek nach
\clearpage\SourceLeaf{327}\HistoricalHead{318}{L}{VARIA.}
\noindent dem bewussten Buche suchen lassen, obwohl, zu meinem grossen Bedauren, vergeblich[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Am Rande steht von \textsc{Alexander} v.\ \textsc{Humboldts} Hand:] Ich wollte wegen des albernen Planetengesetzes von \textsc{Titius} und \textsc{Bode} eine Übersetzung von [\textsc{Charles}] \textsc{Bonnet} [\textit{Contemplation de la Nature}, Amsterdam 1764---65] durch \textsc{Titius} von 1772 haben.}\endgroup]. Es ist bei unsrer Bibliothek Grundsatz, keine Übersetzungen solcher Werke anzuschaffen, wovon sie die Originale besitzt, und [es] wird davon nur selten abgewichen. Eben so erfolglos sind bisher meine Bemühungen gewesen, das Buch in einer Privatsammlung aufzutreiben. Vielleicht würden Versuche in Leipzig oder Wittenberg mehr Hoffnung geben.

Hohe Freude gewährt mir die Nachricht von Ihrem stets ungestörten Wohlbefinden. Wer könnte eines solchen seltnen Glücks würdiger sein, als Sie. Ich selbst kann nicht dasselbe von mir sagen. Zwar habe ich seit vielen Jahren keine eigentliche Krankheit gehabt. Dagegen habe ich eben so lange allerlei kleine Übel immer mehr wachsen sehen, u.~a. eine fast absolut gewordene Schlaflosigkeit. Verknüpft damit ist die immer gebieterischer werdende Nothwendigkeit der äussersten Schonung und der aller einförmigsten Lebensweise und die grösste Reizbarkeit gegen äussere Einflüsse, psychische vor allem mitgerechnet. So bin ich durch die zwei in den letzten zwei Monaten erlittenen Verluste von \textsc{Schumacher} und \textsc{Goldschmidt}[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{H.~C.~\textsc{Schumacher} starb am 28. Dezember 1850 in Altona, C.~W.~B.~\textsc{Goldschmidt}, Observator an der Sternwarte und a.o. Professor an der Universität \SourceUncertain{Göttingen}{Gottingen}, daselbst am 15. Februar 1851.]}\endgroup] sehr gebeugt und weiss nicht\SourceUncertain{,}{.} ob ich für letztern einen Ersatz werde finden können.

Bewegt hat mich doch auch das mit letzterm fast gleichzeitige Abscheiden \textsc{Jacobis}[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{C.~G.~J.~\textsc{Jacobi} starb am 18. Februar 1851 in Berlin.]}\endgroup], obgleich dieser mir viel weniger nahe gestanden. Ich habe seine Stellung in der Wissenschaft stets für eine sehr hohe gehalten. Ihnen muss es jedenfalls ein angenehmes Gefühl sein, dass Sie es gewesen sind, der sein Talent zuerst hervorzog und ihm in so manchen Wechselfällen (wobei ich seine Verirrungen in den letzten Jahren gern vorzugsweise auf Rechnung seines krankhaften Zustandes setze) eine wirksame Stütze sein konnten. Einigen Antheil lasse ich auch mir selbst nicht nehmen und denke noch mit Vergnügen daran, dass ich den damals 21jährigen jungen Mann Ihnen \textls[120]{zuerst} empfohlen habe, wie ich denn noch (unter sämtlichen übrigen) auch Ihren
\clearpage\SourceLeaf{328}\HistoricalHead{319}{R}{GAUSS AN HUMBOLDT.}
\noindent im Anfang 1827 geschriebenen Brief[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Siehe den Brief A. v. \textsc{Humboldts} an \textsc{Gauss} vom 16. Februar 1827, \textit{Briefe zwischen A. v. Humboldt und Gauss}, herausgegeben von K. \textsc{Bruhns}, Leipzig 1877, S. 19, 20.]}\endgroup] aufbewahre, worin Sie mir dafür \textls[120]{danken}, dass ich Sie auf diess aufkeimende Talent aufmerksam gemacht habe.

Nach einem solchen Abtreten kann ich unmöglich unterlassen, \textls[120]{an ein ganz ähnliches und gewiss nicht geringeres} Talent zu denken. Wahrscheinlich bietet doch jenes die erleichterte Möglichkeit dar, dem jungen \textsc{Eisenstein} eine bessere Stellung zu geben, und ich würde Sie gewiss auf das allerdringendste bitten, sich kräftigst für ihn zu verwenden, wenn ich nicht glauben müsste, dass dies ganz überflüssig sein würde. Denn ich weiss ja, dass Sie früher Ihr Wohlwollen diesem \textls[120]{hochbegabten jungen Mann} reichlich zuwandten, und ich halte es für unmöglich\SourceUncertain{.}{,} dass dasselbe in späterer Zeit durch irgend etwas habe geschwächt werden können.

Wenn Sie ganz wüssten\SourceUncertain{.}{,} wie sehr der Empfang jeder directen Mittheilungen mich erquickt und beglückt, so würden Sie bald wieder einen solchen Festtag bereiten

\noindent\hfill Ihrem treu anhänglichen\hspace*{4em}\par
\noindent\hspace*{2\parindent}Göttingen 28. Februar 1851.\hfill C. F. \textsc{Gauss}.\hspace*{1em}\par

\bigskip
\begin{center}BEMERKUNGEN.\end{center}
{\small Die Handschriften des ersten und dritten der drei vorstehenden Briefe sind im Besitze der Staatsbibliothek zu Berlin, photographische Nachbildungen befinden sich im \textsc{Gauss}archiv; dagegen ist von dem zweiten nur eine aus dem Nachlass C. G. J. \textsc{Jacobis} stammende Abschrift bekannt. In den von K. \textsc{Bruhns} zum hundertjährigen Geburtstage von \textsc{Gauss} am 30. April 1877 herausgegebenen \textit{Briefen zwischen A. v. Humboldt und Gauss}, Leipzig 1877, wären die vorstehenden Briefe an den folgenden Stellen einzufügen: 1. auf S. 26 zwischen den Nrn. 22 und 23; 2. auf S. 51 zwischen den Nrn. 35 und 36; 3. auf S. 59 zwischen den Nrn. 39 und 40. --- Während in der genannten Briefsammlung 30 Briefe A. v. \textsc{Humboldts} an \textsc{Gauss} \SourceUncertain{wiedergegeben}{wiedeigegeben} sind, beträgt die Anzahl der Briefe von \textsc{Gauss} an A. v. \textsc{Humboldt} nur 4, so dass mit den hier zum ersten Male veröffentlichten im ganzen jetzt 7 Briefe von \textsc{Gauss} an A. v. \textsc{Humboldt} bekannt sind. \textsc{Bruhns} sagt darüber in seinem \textit{Vorwort}: »Die geringe Anzahl der Briefe von \textsc{Gauss} an A. v. \textsc{Humboldt} hat darin ihren Grund, dass \textsc{Humboldt} alle Briefe an sich, die er nicht unmittelbar als Manuskript gebrauchte, vernichtete.«\par
\noindent\hfill\textsc{Brendel}.\ \ \textsc{Schlesinger}.\hspace*{1em}\par}

\vspace{2\baselineskip}
\begin{center}\rule{4cm}{0.4pt}\end{center}
\clearpage\endgroup

%% ---- begin parts/varia_43_VII_w_humboldt_329_331.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{329}\NoSourceHead
\pdfbookmark[0]{VII. Zum Briefwechsel Gauss-W. v. Humboldt.}{orig-div-varia_43_VII_w_humboldt_329_331-0}\hypertarget{orig-div-varia_43_VII_w_humboldt_329_331-0}{}\zlabel{orig-div-varia_43_VII_w_humboldt_329_331-0}\begin{center}\textbf{VII. Zum Briefwechsel Gauss-W. v. Humboldt.}\end{center}

\begin{center}\textsc{Gauss} an \textsc{Wilhelm v. Humboldt}.\quad Göttingen, 24. Mai 1810.\end{center}

\noindent\hspace*{4em}Nr. 5a.

\noindent\hspace*{7em}Hochgeborner

\noindent\hspace*{14em}Höchstverehrter Herr Geheime Staatsrath.

Vor allen Dingen muss ich mich bei Ewr. Excellenz entschuldigen, dass ich Ihr[e] mir in so vielfacher Rücksicht höchst angenehme Schreiben so spät beantworte. Eine Reise, die ich gegen Ende Aprils antrat, von der ich erst seit wenigen Tagen zurückgekommen bin und während welcher ich mir keine Briefe nachschicken liess, weil ich anfangs ihre Dauer viel kürzer gedacht hatte, wird mich darüber bei Ihnen rechtfertigen[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{Gauss} war in der Zeit zwischen etwa dem 20. April und dem 15. Mai in Braunschweig.]}\endgroup].

Ich wünschte Worte zu finden, um Ihnen ganz sagen zu können, wie theuer mir theils die ehrenvolle Meinung, die Sie von mir haben, theils der in Ihrer Zuschrift gemachte Antrag sind. So wie von jeher das eigne Arbeiten in meinen Lieblingswissenschaften mein höchster Genuss war, so war es von jeher mein höchster Wunsch, in einer Lage zu sein, wo ich ganz und ungestört von Nebengeschäften, die ich immer als eine Art von Opfer betrachtet habe\SourceUncertain{,}{.} mich meiner Neigung hingeben könnte. Die Lage, die Sie mir in Berlin anbieten, würde meine Wünsche ganz erfüllen. Ich sage, ich wünschte Worte zu finden, die es ganz ausdrückten, wie tief ich das eben gesagte empfinde, um von Ihnen nicht falsch beurtheilt zu werden, wenn ich hinzusetzen muss, dass \textls[120]{für den gegenwärtigen} \textbf{Augenblick} in meinen persönlichen Verhältnissen Umstände liegen, die mir den Wunsch abnöthigen, die Entscheidung, ob ich meine liebste Hoffnung erfüllt sehen soll, noch zu verschieben.
\clearpage\SourceLeaf{330}\HistoricalHead{321}{R}{GAUSS AN W. V. HUMBOLDT.}\HistoricalFoot{XII.}{41}
Unter diesen Verhältnissen möchte dasjenige, in welchem ich zu unserm Gouvernement stehe, wol nicht so schwer zu lösen sein. Ich habe über dasselbe nicht zu klagen; erst vor kurzen hat es mir bei Gelegenheit einer andern Vocation theils solche Verbesserungen, theils solche Zusicherungen gemacht, dass ich, wenn letztre erst zur Ausführung gekommen sein würden, durch das, was ich unmittelbar von Seiten der Regierung geniesse, noch etwa 100 \Thaler{} besser stehen würde, als in Berlin nach den gemachten Anerbietungen. Nehme ich nun dazu, dass erstlich der Aufenthalt in Berlin gewiss kostspieliger ist als der hier, und zweitens, dass mir hier von Anfang an ein sehr bedeutender Witwengehalt (300 \Thaler{} Cassemünze) zugesichert ist, der, im Fall ich mit Tode abgehe ohne eine Witwe zu hinterlassen, auf meine noch unerwachsnen Kinder übergeht: so würde ich es bei unsrer Regierung jetzt nicht gut verantworten können[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Die Handschrift hat \textls[120]{könnte}.]}\endgroup], wenn ich darauf bestände, G[öttingen] zu verlassen, um mich in gewisser Rücksicht zu verschlechtern. \textls[120]{Diese} Schwierigkeiten würden sich aber nach den Winken, die Sie mir gegeben haben, so wie zweitens bei der Langsamkeit, mit der, wie ich fürchte, die oben angedeuteten Zusicherungen (Bau unsrer neuen Sternwarte) in Erfüllung gehen werden, nach einiger Zeit wol heben lassen, wo vielleicht eben diese Langsamkeit einen Theil meiner Rechtfertigung ausmachen würde. Ich muss hinzusetzen, dass die praktisch-astronomischen Beschäftigungen zwar einen ungemein hohen Reiz für mich haben, indess immer nur einen viel geringern, als die theoretischen Arbeiten.

Eine zweite Schwierigkeit liegt in meinen persönlichen Familienverhältnissen[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{\textsc{Gauss} war damals mit \textsc{Minna Waldeck}, seiner nachmaligen zweiten Gattin, verlobt. Vergl. \textit{Carl Friedrich Gauss und die Seinen}, herausgegeb. von \textsc{Heinrich Mack}, Braunschweig 1927, S. 65\,ff.]}\endgroup]. Es ist mir peinlich, da Sie mich von Seiten meiner Denkart gar nicht kennen, dass ich nicht weiss, ob Sie meiner Aufrichtigkeit glauben werden, wenn ich versichere, dass nach aller menschlichen Wahrscheinlichkeit diese Verhältnisse, die ich freilich nicht näher berühren kann, meiner Trennung von Göttingen gar nicht absolut im Wege stehen, sondern vielmehr nach einiger Zeit vielleicht gar dazu mitwirken werden. Es \textls[120]{kann} sein, dass dieser Zeitpunkt \textls[120]{sehr bald} eintritt; aber ich würde zu viel auf das Spiel setzen, wenn ich schon jetzt die Entscheidung wagen wollte.

Bei dem hohen Reiz, den für mich persönlich die Lage in B[erlin] haben
\clearpage\SourceLeaf{331}\HistoricalHead{322}{L}{VARIA.}
\noindent würde, werden Sie mir leicht glauben, dass ich, wenn Sie jetzt keine entscheidende Antwort verlangen, und fortwährend mir Ihre gütigen Gesinnungen bewahren, ich alles, was ich kann und darf, thun werde, um mir die Erfüllung meiner Wünsche vorzubereiten.

Sehr schmeichelhaft nicht nur würde es für mich sein, sondern es würde schon eine Art von Band zwischen mir und der Akademie werden, wenn diese \textls[120]{einstweilen} mich zu ihrem auswärtigen Mitgliede aufzunehmen geneigt wäre.

Empfangen Sie nochmals den Ausdruck meiner höchsten Verehrung und des lebhaftesten Dankes von

\medskip
\noindent\hspace*{.45\linewidth}Ewr. Excellenz\par
\noindent\hspace*{.6\linewidth}unterthänigstem Diener\par
\noindent\hspace*{\parindent}Göttingen den 24 Mai 1810.\hfill C. F. \textsc{Gauss}.\par

\bigskip\bigskip
\begingroup\small
\begin{center}BEMERKUNG.\end{center}
Der vorstehende Brief, dessen Original sich in der Sammlung \textsc{Darmstädter} der Staatsbibliothek zu Berlin befindet (das \textsc{Gauss}archiv besitzt eine photographische Nachbildung), stellt die Antwort von \textsc{Gauss} auf die beiden Briefe \textsc{Wilhelms} v. \textsc{Humboldt} vom 25. und 27. April 1810 dar, die in der Sammlung \textit{Briefe zwischen A. v. Humboldt und Gauss,} Leipzig 1877, als Nrn. 1 und 5, S. 3 bis 5 abgedruckt, und deren Originale im \textsc{Gauss}archiv vorhanden sind.

Der Brief Nr. 5 vom 27. April 1810 ist von W. v. \textsc{Humboldt} eigenhändig geschrieben, während der vom 25. April (Nr. 4), die »Inlage« des ersteren, das offizielle Schreiben der »Sektion für den öffentlichen Unterricht im Ministerio des Innern«, von der Hand eines Kanzelisten geschrieben und von \textsc{Humboldt} nur unterzeichnet ist. --- In dem Abdruck des Briefes Nr. 5, a. a. O., S. 4, 5, finden sich mehrere Abweichungen von d\SourceUncertain{e}{\textperiodcentered}r Handschrift, die offenbar auf Lesefehlern beruhen und die, da sie sinnstörend sind, hier berichtigt werden mögen.

Auf S. 4 müssen die Zeilen 12, 13 des eigentlichen Brieftextes lauten:

\noindent»zu gewinnen, brauche ich nicht zu \textls[120]{rechtfertigen} [statt »entschuldigen«]\SourceUncertain{,}{.} er ist zu gerecht in jeder Rücksicht. \textls[120]{Aber} [statt »Meine«] Pflicht ist es Ihnen zu sagen, warum«.

Auf S. 5 muss es in den Zeilen 14, 15 heissen:

\noindent an mich zu wenden. Sie können sicher überzeugt\SourceUncertain{'}{} sein, dass \textls[120]{was auch immer} [statt »es nie und nimmer«] geschehen könnte, \textls[120]{von mir} [statt »und nie«] geschehen würde. Doch«

und Zeile 22 derselben Seite:

\noindent»hochschätze, wäre es \textls[120]{mir} [statt »nie«] an sich unmöglich \textls[120]{anders zu reden} [statt »uneins zu werden«], und«\hfill\textsc{Brendel}.\quad\textsc{Schlesinger}.\par
\endgroup

\medskip
\begin{center}\rule{4cm}{0.4pt}\end{center}
\clearpage\endgroup

%% ---- begin parts/varia_43_nachtrag_kellner_332_334.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{332}\NoSourceHead\HistoricalFoot{}{41\textsuperscript{*}}
\vspace*{8\baselineskip}
\pdfbookmark[0]{Nachtrag zu der Nr. 29.}{orig-div-varia_43_nachtrag_kellner_332_334-0}\hypertarget{orig-div-varia_43_nachtrag_kellner_332_334-0}{}\zlabel{orig-div-varia_43_nachtrag_kellner_332_334-0}\begin{center}\textbf{Nachtrag zu der Nr. 29.}\end{center}
\begin{center}\textsc{Gauss} an \textsc{Carl Kellner}.\quad Göttingen, 14. März 1850.\end{center}
\noindent\hspace*{10em}Wohlgeborner\\
\hspace*{10em}Hochzuverehrender Herr.\par
Ich darf doch wohl nicht länger verschieben, Ihnen den richtigen Empfang des von Ihnen anhero gefälligst geschickten Oculars anzuzeigen, obwohl die Ursachen, die eine Verzögerung einer solchen Anzeige veranlasst haben, auch jetzt noch fortdauern. Ich beruhigte mich selbst über diese unwillkürliche Verzögerung etwas leichter, weil mir wahrscheinlich ist, dass Sie die richtige Ankunft bereits auf eine indirecte Art erfahren haben. Ich hatte nemlich dem H[er]rn Confer[enz-]Rath \textsc{Schumacher} in Altona gelegentlich ein Paar Worte über die Wirkung, so weit ich sie erprobt, geschrieben, und schloss aus seiner Antwort, dass er vermuthlich auch eine Probe sich von Ihnen kommen lassen werde.

Die Ursachen meiner verzögerten Antwort sind übrigens folgende. Ich liess zuerst eine Fassung machen, um Ihr Ocular an das 6\,füssige \textsc{Merz}sche Fernrohr anschrauben zu können, und die Vollendung dieser Fassung zog sich mehr in die Länge, als ich erwartet hatte. Sodann ist unsere ungünstige Winter-Witterung in diesem Jahre fast noch anhaltender gewesen, als ich mich aus einem frühern Jahre erinnern kann, und dauert noch jetzt fort. Dazu gegen den Schluss des Winterhalbjahrs das Drängen von mancherlei Geschäften, die erst in den Ferien mir erst etwas mehr freie Zeit (obwohl auch schon im Voraus durch vielfach-zurückgesetztes occupirt) verstatten werden.

So ist es gekommen, dass ich ausser einer Probe an einem irdischen Gegenstande nur erst Einmahl eine am Himmel habe vornehmen können, am
\clearpage\SourceLeaf{333}\HistoricalHead{324}{L}{VARIA.}
\noindent Monde, noch dazu unter ungünstigen Umständen, nemlich bei sehr hohem Stande und wallender Luft. Was ich gefunden habe besteht in folgendem: Das Ocular vergrössert, an dieses Fernrohr angebracht, 96\,mahl, und steht also in dieser Beziehung ganz dem einen vorhandenen \textsc{Merz}schen Ocular gleich. In der Deutlichkeit und Farblosigkeit des Bildes habe ich keine entschiedene Ungleichheit bemerken können. Aber Ihr Ocular hat ein Gesichtsfeld von \(27'\,30''\) Durchmesser, das \textsc{Merz}sche nur \(18'\,25''\). Es ist mithin die Fläche des Gesichtsfeldes bei Ihrem Ocular mehr als doppelt so gross, als unter gleicher Vergrösserung bei dem \textsc{Merz}schen. Die Deutlichkeit des Sehens ist in Ihrem Ocular bis zum Rande des Gesichtsfeldes, wenn nicht ganz, doch gewiss fast ganz gleich gut. Dasselbe muss ich allerdings auch von dem \textsc{Merz}schen sagen; allein man darf wohl mit Sicherheit \textls[120]{voraus setzen}, dass, wenn bei letzterm ein Diaphragma von einer solchen Öffnung angebracht wäre, dass das Feld auch \(27'\,30''\) Durchmesser hätte, die Deutlichkeit u[nd] Farblosigkeit gegen den Rand zu eine bedeutende Abnahme zeigen würde.

Dieses ist alles, was ich bisher über Ihr Ocular sagen kann. Ich wünsche dasselbe für die \textls[120]{Sternwarte} zu behalten, zu welchem Zweck es übrigens \textls[120]{nothwendig} ist, dass Sie mir eine förmliche Quittung schicken:
\begin{list}{}{\setlength{\leftmargin}{3em}\setlength{\topsep}{0pt}}\item[]»dass Sie für ein der Königl. Sternwarte z[u] G[öttingen] geliefertes\\
»orthosk[opisches] Ocular den Preis mit .\ .\ .\ von mir ausbezahlt erhalten\\
»hätten.\end{list}
\noindent Falls Sie nicht eine andre Einziehungsart dieses Preises vorziehen, habe ich dann auch nichts dagegen, dass Sie ihn durch Postvorschuss entnehmen.

Späterhin liesse sich vielleicht auch noch auf weitere Benutzung Ihrer Einrichtung an andern Instrumenten denken, namentlich bei solchen, wo ein sehr vergrössertes Gesichtsfeld besondere Wichtigkeit hat (also vorzüglich bei Cometensuchern).

Dass Sie übrigens die Zusammensetzung der Doppellinse zur Zeit noch geheim halten, ist zwar etwas, wozu man Ihnen die Berechtigung nicht absprechen kann; ich zweifle aber, ob es gerade zu Ihrem Vortheil gereicht. Denn Einmahl möchte dadurch mancher eher zu einem Misstrauen bewogen werden, und zweitens kann es auch gar nicht schwer sein, diese Zusammensetzung herauszubringen, wenn man ein Exemplar besitzt, auch ohne die zusammengesetzte Linse zu trennen. In der That hatte ich selbst die Halbmesser
\clearpage\SourceLeaf{334}\HistoricalHead{325}{R}{GAUSS AN KELLNER.}
\noindent der 4 zugänglichen Flächen gleich nach Empfang gemessen, u[nd] eben so die Brennweiten der beiden Linsen einzeln und die des Ganzen; ich wollte die Zahlen Ihnen zu beliebiger Vergleichung schicken, kann aber das Blatt in diesem Augenblick nicht finden. Man wird nun leicht durch Rechnung bestimmen können, wie, jene Grössen als gegeben betrachtet, die zusammengesetzte Linse an der Scheidungsfläche gekrümmt sein muss, um die möglich beste Wirkung zu thun. Für jetzt fehlt es freilich mir dazu an Zeit.

\noindent\hspace*{3em}Hochachtungsvoll beharre ich Ew. Wohlgeboren\par
\noindent\hfill ergebenster Diener\hspace*{7em}\par
\noindent\hspace*{3em}Göttingen den 14. März 1850.\hfill C. F. \textsc{Gauss}.\hspace*{1em}\par

\bigskip\bigskip
\begin{center}BEMERKUNG.\end{center}
{\small Unter den im \textsc{Gauss}archiv befindlichen Briefen von \textsc{Gauss} »an unbekannte Empfänger« fand sich, nachdem die Nr. 29 der \textit{Varia} (siehe oben S. 149---151) bereits ausgedruckt war, eine von E. \textsc{Schering} angefertigte Abschrift des vorstehenden Briefes, der, da er die oben S. 150 unter [4.] aus dem Giessener Jahresbericht für 1849 wiedergegebene Stelle (mit einigen kleineren Abweichungen) enthält, aber auch seinem sonstigen Inhalte nach unzweifelhaft an C. \textsc{Kellner} in Wetzlar gerichtet war. Über den Verbleib der Handschrift hat sich nichts feststellen lassen.\par
\noindent\hfill\textsc{Brendel}.\quad\textsc{Schlesinger}.\hspace*{1em}\par}

\vspace{6\baselineskip}
\begin{center}\rule{0.3\textwidth}{0.4pt}\end{center}
\clearpage\endgroup

%% ---- begin parts/varia_register_335_342.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{335}\NoSourceHead
\pdfbookmark[0]{Register zu den Varia.}{orig-div-varia_register_335_342-0}\hypertarget{orig-div-varia_register_335_342-0}{}\zlabel{orig-div-varia_register_335_342-0}\begin{center}{\Large\textbf{Register zu den Varia.}}\end{center}

\noindent\hfill{\footnotesize\textbf{Seite}}

\noindent 1. \textls[200]{Aus dem Briefwechsel zwischen \textsc{Gauss} und \textsc{Hansen}}\dotfill 3

\noindent\hspace*{1.2em}\textsc{Hansen} an \textsc{Gauss}, 27. Nov. 1825\dotfill 3

\begingroup\leftskip=4em\noindent Über Kartenprojektionen.\quad Eine Stelle der \textit{Encyclop. Britannica}.\par\endgroup

\noindent\hspace*{1.2em}\textsc{Gauss} an \textsc{Hansen}, 11. Dez. 1825\dotfill 6

\begingroup\leftskip=4em\noindent Ähnlichkeit der kleinsten Teile bei Abbildung.\quad Höhere Rechenstufen.\quad Allgemeine Theorie der Flächen.\quad Metaphysik der Raumlehre.\par\endgroup

\medskip
\noindent 2. \textls[200]{Aufgabe}\dotfill 10

\begingroup\leftskip=4em\noindent Lösung eines Systems von Gleichungen.\par\endgroup

\medskip
\noindent 3. \textls[200]{Beziehungen zwischen den Summen der Zahlen und ihrer Würfel}\dotfill 11

\noindent\hspace*{1.2em}\textsc{Gauss} an \textsc{Schumacher}, 26. Sept. 1844\dotfill 11

\begingroup\leftskip=4em\noindent Beweis der Gleichung \((\Sigma a)^2=1+8+\cdots+(a-1)^3+a^3\).\par\endgroup

\noindent\hspace*{1.2em}\textsc{Schumacher} an \textsc{Gauss}, 12. April 1847\dotfill 12

\begingroup\leftskip=4em\noindent Über eine Bemerkung \textsc{Jacobis}.\par\endgroup

\medskip
\noindent 4. \textls[200]{\textsc{Euler}sche (magische) Quadrate}\dotfill 13

\noindent\hspace*{1.2em}\textsc{Schumacher} an \textsc{Gauss}, 12. März 1842\dotfill 13

\noindent\hspace*{1.2em}\textsc{Gauss} an \textsc{Schumacher}, 2. April 1842\dotfill 14

\begingroup\leftskip=4em\noindent \textsc{Euler}sche Quadrate aus 16 Elementen.\quad Ihr Verhältnis zu den magischen Quadraten.\par\endgroup

\noindent\hspace*{1.2em}\textsc{Schumacher} an \textsc{Gauss}, 5. April 1842\dotfill 15

\noindent\hspace*{1.2em}\textsc{Schumacher} an \textsc{Gauss}, 10. August 1842\dotfill 16

\begingroup\leftskip=4em\noindent Über Vermutungen \textsc{Clausens}.\par\endgroup

\medskip
\noindent 5. \textls[200]{Achtköniginnenproblem}\dotfill 19

\noindent\hspace*{1.2em}\textsc{Gauss} an \textsc{Schumacher}, 1. Sept. 1850\dotfill 19

\begingroup\leftskip=4em\noindent Formulierung der Aufgabe.\quad Findet 76 Lösungen.\par\endgroup

\noindent\hspace*{1.2em}\textsc{Schumacher} an \textsc{Gauss}, 4. Sept. 1850\dotfill 20

\noindent\hspace*{1.2em}\textsc{Gauss} an \textsc{Schumacher}, 12. Sept. 1850\dotfill 20

\begingroup\leftskip=4em\noindent Fragen der Symmetrie.\par\endgroup

\noindent\hspace*{1.2em}\textsc{Schumacher} an \textsc{Gauss}, 24. Sept. 1850\dotfill 21

\noindent\hspace*{1.2em}\textsc{Gauss} an \textsc{Schumacher}, 27. Sept. 1850\dotfill 22

\begingroup\leftskip=4em\noindent Arithmetisches Kriterium.\quad Anwendung komplexer Grössen.\par\endgroup

\medskip
\noindent 6. \textls[200]{Interpolationsmethode für halbe Intervalle des Arguments}\dotfill 29

\begingroup\leftskip=4em\noindent Aus \textsc{Schumacher-Warnstorff}, \textit{Sammlung von Hülfstafeln}, 1845.\par\endgroup

\medskip
\noindent 7. \textls[200]{Mechanische Quadratur}\dotfill 31

\noindent\hspace*{1.2em}\textsc{Bessel} an \textsc{Gauss}, 10. Jan. 1816\dotfill 31

\noindent\hspace*{1.2em}\textsc{Gauss} an \textsc{Bessel}, 27. Jan. 1816\dotfill 31

\begingroup\leftskip=4em\noindent Anwendung auf die Störungen der Pallas.\par\endgroup
\clearpage\SourceLeaf{336}\HistoricalHead{327}{R}{REGISTER ZU DEN VARIA.}
\noindent\hangindent=2.5em\hangafter=1\makebox[2.5em][l]{8.}\textls[200]{Zu den \textsc{Weidenbach}schen Tafeln für den Unterschied der Logarithmen von Summe und Differenz zweier Zahlen}\dotfill\ 33\par
\noindent\hspace*{2.5em}\textsc{Gauss} an \textsc{Schumacher}, 4. März 1829\dotfill\ 33\par
\noindent\hspace*{2.5em}Vorwort zur \textsc{Weidenbach}schen Tafel\dotfill\ 35\par
\smallskip
\noindent\makebox[2.5em][l]{9.}\textls[200]{Praxis des numerischen Rechnens}\dotfill\ 37\par
\noindent\hspace*{2.5em}\textsc{Schumacher} an \textsc{Gauss}, 13. Nov. 1841\dotfill\ 37\par
\noindent\hspace*{2.5em}\textsc{Gauss} an \textsc{Schumacher}, 6. Jan. 1842\dotfill\ 37\par
\noindent\hspace*{6em}Nutzen der höheren Arithmetik beim Rechnen.\par
\smallskip
\noindent\hspace*{2.5em}\textsc{Gauss} an \textsc{Schumacher}, 3. Okt. 1844\dotfill\ 38\par
\noindent\hspace*{6em}Addieren und Subtrahieren von links nach rechts.\par
\smallskip
\noindent\hspace*{2.5em}\textsc{Schumacher} an \textsc{Gauss}, 30. Juni 1840\dotfill\ 39\par
\noindent\hspace*{6em}Über \textsc{Dase}.\par
\smallskip
\noindent\hspace*{2.5em}\textsc{Gauss} an \textsc{Schumacher}, 6. Juli 1840\dotfill\ 40\par
\noindent\hspace*{6em}Beweis dass die \((4n+1)\)te Potenz einer Zahl dieselbe Einheit hat, wie die Zahl selbst.\par
\smallskip
\noindent\hspace*{2.5em}\textsc{Gauss} an \textsc{Schumacher}, 10. April 1847\dotfill\ 41\par
\noindent\hspace*{6em}Über \textsc{Dase}.\quad Über taktmässiges Zählen.\par
\smallskip
\noindent\hspace*{2.5em}\textsc{Gauss} an \textsc{Schumacher}, 16. April 1847\dotfill\ 42\par
\noindent\hspace*{6em}Über \textsc{Dase}.\quad Faktorentafeln.\par
\smallskip
\noindent\hspace*{2.5em}\textsc{Gauss} an \textsc{Zacharias Dase}, 7. Dez. 1850\dotfill\ 44\par
\noindent\hspace*{6em}Aus dem Vorwort zu \textsc{Dases} \textit{Faktorentafeln,} 1862.\par
\smallskip
\noindent\makebox[2.5em][l]{10.}\textls[200]{Drei Notizen zur Variationsrechnung}\dotfill\ 49\par
\noindent\hspace*{2.5em}Der homogene Korper der grössten Attraction\dotfill\ 49\par
\noindent\hspace*{6em}Behandlung von vier hierauf bezüglichen Aufgaben.\par
\noindent\hspace*{2.5em}Zur Variationsrechnung\dotfill\ 50\par
\noindent\hspace*{6em}Ableitung der Differentialgleichung für das Problem, \(\int nds\) zu einem Minimum zu machen.\par
\noindent\hspace*{2.5em}Aufgabe\dotfill\ 51\par
\noindent\hspace*{6em}Bestimmung der elastischen Kurve.\par
\smallskip
\noindent\makebox[2.5em][l]{11.}\textls[200]{Inhalt eines Vielecks von \(n\) Seiten}\dotfill\ 53\par
\noindent\hspace*{6em}Allgemeine Inhaltsformel, auch für sich durchsetzende Vielecke.\par
\smallskip
\noindent\makebox[2.5em][l]{12.}\textls[200]{Geometrische Aufgabe}\dotfill\ 54\par
\noindent\hspace*{2.5em}\textsc{Schumacher} an \textsc{Gauss}, 17. Okt. 1847\dotfill\ 54\par
\noindent\hspace*{6em}Problem der drei Schützen aus \textsc{Kastners} \textit{Geschichte der Mathematik.}\par
\noindent\hspace*{2.5em}\textsc{Gauss} an \textsc{Schumacher}, 21. Okt. 1847\dotfill\ 55\par
\noindent\hspace*{6em}Arithmetische Lösung der Aufgabe.\par
\smallskip
\noindent\makebox[2.5em][l]{13.}\textls[200]{Zur Metaphysik der Mathematik}\dotfill\ 57\par
\noindent\hspace*{6em}Grösse, Zahl, Einheit.\quad Arithmetik, Geometrie.\quad Ganzes und Teil.\quad Die vier Spezies.\par
\smallskip
\noindent\makebox[2.5em][l]{14.}\textls[200]{Über Philosophen.}\quad\textls[200]{Schwerpunkt eines Körpers}\dotfill\ 62\par
\noindent\hspace*{2.5em}\textsc{Schumacher} an \textsc{Gauss}, 29. Okt. 1844\dotfill\ 62\par
\noindent\hspace*{6em}Über eine Stelle in \textsc{Wolfs} \textit{Anfangsgründen der Mathematik.}\par
\noindent\hspace*{2.5em}\textsc{Gauss} an \textsc{Schumacher}, 1. Nov. 1844\dotfill\ 62\par
\noindent\hspace*{6em}Verworrenheit in Begriffen und Definitionen bei manchen Philosophen.\par
\smallskip
\noindent\makebox[2.5em][l]{15.}\textls[200]{Mittelpunktsgleichung nach \textsc{Ulughbe} in Zeittertien}\dotfill\ 64\par
\noindent\hspace*{6em}Anwendung der Methode der kleinsten Quadrate im Jahre 1799.
\clearpage\SourceLeaf{337}\HistoricalHead{328}{L}{VARIA.}
\tolerance=9999\emergencystretch=6em
{\leftskip=1.8em\noindent\llap{\makebox[1.8em][l]{16.}}\textls[200]{Ein} \penalty0 \textls[200]{Brief} \penalty0 \textls[200]{an} \penalty0 \textls[200]{\textsc{Encke}.}\dotfill\ 69\par}
{\leftskip=1.8em\noindent\textsc{Gauss} an \textsc{Encke}, 9. Juli 1826\dotfill\ 69\par}
{\leftskip=4.5em\noindent Über das \textit{Supplementum theoriae combinationis observationum.} Schwierigkeit der Wahl der Bezeichnungen.\ \ Über \textsc{Dirichlet}.\par}
\smallskip
{\leftskip=1.8em\noindent\llap{\makebox[1.8em][l]{17.}}\textls[200]{Kindersterblichkeit}\dotfill\ 71\par}
{\leftskip=1.8em\noindent\textsc{Gauss} an \textsc{Schumacher}, 12. Juli 1847\dotfill\ 71\par}
{\leftskip=4.5em\noindent Formel für die Kindersterblichkeit.\par}
\smallskip
{\leftskip=1.8em\noindent\llap{\makebox[1.8em][l]{18.}}\textls[200]{Schriftstücke} \penalty0 \textls[200]{zu} \penalty0 \textls[200]{den} \penalty0 \textls[200]{trigonometrischen} \penalty0 \textls[200]{Messungen} \penalty0 \textls[200]{im} \penalty0 \textls[200]{Bremischen}\dotfill\ 73\par}
{\leftskip=1.8em\noindent Schreiben von W. \textsc{Olbers} an den Senat der Stadt Bremen\dotfill\ 73\par}
{\leftskip=1.8em\noindent\textsc{Gauss} an \textsc{Hoppenstedt}, 5. Febr. 1823\dotfill\ 78\par}
{\leftskip=4.5em\noindent Plan einer Verbindung der dänisch-hannoverschen Gradmessung mit der englisch-französischen.\par}
{\leftskip=1.8em\noindent An den Hohen Senat der freien Stadt Bremen\dotfill\ 80\par}
{\leftskip=4.5em\noindent Bericht über die im Jahre 1824 und früher zur Verbindung der verschiedenen Dreiecksmessungen ausgeführten Arbeiten.\par}
\smallskip
{\leftskip=1.8em\noindent\llap{\makebox[1.8em][l]{19.}}\textls[200]{Zwei} \penalty0 \textls[200]{Briefe} \penalty0 \textls[200]{von} \penalty0 \textls[200]{\textsc{Gauss}} \penalty0 \textls[200]{an} \penalty0 \textls[200]{\textsc{Joh. Georg Soldner}}\dotfill\ 88\par}
{\leftskip=4.5em\noindent Über die Verbindung mit den bayerischen Dreiecksmessungen.\par}
{\leftskip=1.8em\noindent\textsc{Gauss} an \textsc{Soldner}, 12. Nov. 1823\dotfill\ 88\par}
{\leftskip=1.8em\noindent\textsc{Gauss} an \textsc{Soldner}, 21. Jan. 1824\dotfill\ 92\par}
\smallskip
{\leftskip=1.8em\noindent\llap{\makebox[1.8em][l]{20.}}\textls[200]{Sechs} \penalty0 \textls[200]{Briefe} \penalty0 \textls[200]{an} \penalty0 \textls[200]{\textsc{Friedrich Wilhelm Spehr}} \penalty0 \textls[200]{über} \penalty0 \textls[200]{die} \penalty0 \textls[200]{Braunschweigische} \penalty0 \textls[200]{Landesvermessung} \penalty0 \textls[200]{1828—1832}\dotfill\ 96\par}
{\leftskip=4.5em\noindent Vermessungen Braunschweigischer Punkte und Anschluss an die benachbarten Dreiecke.\par}
{\leftskip=1.8em\noindent\textsc{Gauss} an \textsc{Spehr}, 18. Nov. 1828\dotfill\ 96\par}
{\leftskip=1.8em\noindent\textsc{Gauss} an \textsc{Spehr}, 4. April 1829\dotfill\ 99\par}
{\leftskip=1.8em\noindent\textsc{Gauss} an \textsc{Spehr}, 18. Juni 1829\dotfill\ 99\par}
{\leftskip=1.8em\noindent\textsc{Gauss} an \textsc{Spehr}, 9. Juni 1830\dotfill\ 101\par}
{\leftskip=1.8em\noindent\textsc{Gauss} an \textsc{Spehr}, 6. Dez. 1830\dotfill\ 104\par}
{\leftskip=1.8em\noindent\textsc{Gauss} an \textsc{Spehr}, 17. Febr. 1832\dotfill\ 107\par}
\smallskip
{\leftskip=1.8em\noindent\llap{\makebox[1.8em][l]{21.}}\textls[200]{Flächeninhalt} \penalty0 \textls[200]{des} \penalty0 \textls[200]{grossen} \penalty0 \textls[200]{Oceans} \penalty0 \textls[200]{und} \penalty0 \textls[200]{einiger} \penalty0 \textls[200]{Länder}\dotfill\ 108\par}
{\leftskip=4.5em\noindent Beiträge zu dem Werk von E. A. W. \textsc{von Zimmermann}, \textit{Australien und der Grosse Ocean.}\par}
\smallskip
{\leftskip=1.8em\noindent\llap{\makebox[1.8em][l]{22.}}\textls[200]{Über} \penalty0 \textls[200]{ein} \penalty0 \textls[200]{neues} \penalty0 \textls[200]{Hilfsmittel} \penalty0 \textls[200]{für} \penalty0 \textls[200]{die} \penalty0 \textls[200]{magnetischen} \penalty0 \textls[200]{Beobachtungen}\dotfill\ 109\par}
{\leftskip=4.5em\noindent Einleitung zu dem Festvortrag bei der Hundertjahrfeier der Göttinger Universität.\par}
\smallskip
{\leftskip=1.8em\noindent\llap{\makebox[1.8em][l]{23.}}\textls[200]{Extrait} \penalty0 \textls[200]{d'un} \penalty0 \textls[200]{mémoire,} \penalty0 \textls[200]{contenant} \penalty0 \textls[200]{une} \penalty0 \textls[200]{nouvelle} \penalty0 \textls[200]{theorie} \penalty0 \textls[200]{des} \penalty0 \textls[200]{attractions} \penalty0 \textls[200]{d'un} \penalty0 \textls[200]{corps} \penalty0 \textls[200]{homogene} \penalty0 \textls[200]{de} \penalty0 \textls[200]{figure} \penalty0 \textls[200]{spheroïdique} \penalty0 \textls[200]{elliptique:} \penalty0 \textls[200]{lequel} \penalty0 \textls[200]{paraitra} \penalty0 \textls[200]{dans} \penalty0 \textls[200]{le} \penalty0 \textls[200]{2.} \penalty0 \textls[200]{Volume} \penalty0 \textls[200]{des} \penalty0 \textls[200]{Nouveaux} \penalty0 \textls[200]{Memoires} \penalty0 \textls[200]{de} \penalty0 \textls[200]{la} \penalty0 \textls[200]{Societé} \penalty0 \textls[200]{royale} \penalty0 \textls[200]{de} \penalty0 \textls[200]{Göttingen}\dotfill\ 110\par}
{\leftskip=4.5em\noindent Auszug für \textsc{Laplace} aus der Abhandlung über die Attraktion eines Sphäroids.\par}
\smallskip
{\leftskip=1.8em\noindent\llap{\makebox[1.8em][l]{24.}}\textls[200]{Zwei} \penalty0 \textls[200]{Briefe} \penalty0 \textls[200]{von} \penalty0 \textls[200]{\textsc{Gauss}} \penalty0 \textls[200]{an} \penalty0 \textls[200]{\textsc{Joh. Friedr. Benzenberg}}\dotfill\ 114\par}
{\leftskip=1.8em\noindent\textsc{Gauss} an \textsc{Benzenberg}, 25. Aug. 1830\dotfill\ 114\par}
{\leftskip=4.5em\noindent Über die \textsc{Dalton}sche Hypothese.\par}
{\leftskip=1.8em\noindent\textsc{Gauss} an \textsc{Benzenberg}, 27. Okt. 1830\dotfill\ 116\par}
{\leftskip=4.5em\noindent Kritik einer Schrift von \textsc{Benzenberg}.\par}
\smallskip
{\leftskip=1.8em\noindent\llap{\makebox[1.8em][l]{25.}}\textls[200]{Briefwechsel} \penalty0 \textls[200]{zwischen} \penalty0 \textls[200]{\textsc{Gauss}} \penalty0 \textls[200]{und} \penalty0 \textls[200]{\textsc{Karl August v. Steinheil}}\dotfill\ 117\par}
{\leftskip=1.8em\noindent\textsc{Steinheil} an \textsc{Gauss}, 3. Dez. 1835\dotfill\ 117\par}
{\leftskip=4.5em\noindent Magnetische Terminbeobachtungen in München.\par}
{\leftskip=1.8em\noindent\textsc{Gauss} an \textsc{Steinheil}, 20. Dez. 1835\dotfill\ 120\par}
{\leftskip=4.5em\noindent Induktionsbeobachtungen.\par}
\tolerance=1000\emergencystretch=3em
\clearpage\SourceLeaf{338}\HistoricalHead{329}{R}{REGISTER ZU DEN VARIA.}\HistoricalFoot{XII.}{42}
\tolerance=9999\emergencystretch=6em
\begingroup\setlength{\parindent}{0pt}\setlength{\parskip}{2pt plus 1pt}
{\leftskip=1.5em \textsc{Steinheil} an \textsc{Gauss}, 10. Febr. 1836\dotfill\makebox[2em][r]{124}\par}
{\leftskip=4em \rightskip=2em Galvanischer Telegraph. Neuer Induktor. Fernrohr mit veränderlichen Abständen der Objektivlinsen.\par}
{\leftskip=1.5em \textsc{Gauss} an \textsc{Steinheil}, 16. März 1836\dotfill\makebox[2em][r]{127}\par}
{\leftskip=4em \rightskip=2em Über \textsc{Steinheil}s Versuch, einen neuen Induktor herzustellen.\par}
{\leftskip=1.5em \textsc{Steinheil} an \textsc{Gauss}, 5. April 1836\dotfill\makebox[2em][r]{128}\par}
{\leftskip=1.5em \textsc{Steinheil} an \textsc{Gauss}, 18. Juni 1836\dotfill\makebox[2em][r]{130}\par}
{\leftskip=4em \rightskip=2em Galvanischer Telegraph nach Bogenhausen. Atmosphärische Elektrizität.\par}
{\leftskip=1.5em \textsc{Gauss} an \textsc{Steinheil}, 1. August 1836\dotfill\makebox[2em][r]{132}\par}
{\leftskip=4em \rightskip=2em Luftelektrizität. Magnetische Haupttermine.\par}
{\leftskip=1.5em \textsc{Gauss} an \textsc{Steinheil}, 28. August 1838\dotfill\makebox[2em][r]{135}\par}
{\leftskip=4em \rightskip=2em Galvanisches Leitvermögen der Erde.\par}
{\leftskip=1em \makebox[4.5em][l]{Anhang:}\textsc{Gauss} an \textsc{Schumacher}, 24. Juni 1836\dotfill\makebox[2em][r]{136}\par}
{\leftskip=5.5em \textsc{Gauss} an \textsc{Schumacher}, 31. Juli 1836\dotfill\makebox[2em][r]{136}\par}
{\leftskip=5.5em Berichtigung für die magnetischen Termine\dotfill\makebox[2em][r]{137}\par}
{\leftskip=5.5em \textsc{Schumacher} an \textsc{Gauss}, 5. Aug. 1836\dotfill\makebox[2em][r]{137}\par}
{\leftskip=5.5em \textsc{Gauss} an \textsc{Schumacher}, 17. Aug. 1836\dotfill\makebox[2em][r]{138}\par}
{\hangindent=1.5em\hangafter=1 26.\ \textls[120]{Ein} \penalty0 \textls[120]{Brief} \penalty0 \textls[120]{von} \penalty0 \textls[120]{\textsc{Gauss}} \penalty0 \textls[120]{an} \penalty0 \textls[120]{\textsc{Christopher Hansteen}}\dotfill\makebox[2em][r]{138}\par}
{\leftskip=1.5em \textsc{Gauss} an \textsc{Hansteen}, 29. Mai 1832\dotfill\makebox[2em][r]{138}\par}
{\leftskip=4em \rightskip=2em Verteilung des Erdmagnetismus auf der Erde. Einrichtung zu Intensitätsmessungen.\par}
{\hangindent=1.5em\hangafter=1 27.\ \textls[120]{\textsc{Gauss}} \penalty0 \textls[120]{an} \penalty0 \textls[120]{\textsc{Carl Ludwig Harding},} \penalty0 \textls[120]{28.} \penalty0 \textls[120]{Nov.} \penalty0 \textls[120]{1806}\dotfill\makebox[2em][r]{145}\par}
{\leftskip=4em \rightskip=2em Erster Ausblick auf die Theorie des Erdmagnetismus.\par}
{\hangindent=1.5em\hangafter=1 28.\ \textls[120]{Zwei} \penalty0 \textls[120]{Briefe} \penalty0 \textls[120]{von} \penalty0 \textls[120]{\textsc{Gauss}} \penalty0 \textls[120]{an} \penalty0 \textls[120]{\textsc{Johann Georg Repsold}} \penalty0 \textls[120]{in} \penalty0 \textls[120]{Hamburg}\dotfill\makebox[2em][r]{145}\par}
{\leftskip=4em \rightskip=2em Herstellung eines Doppelobjektivs (vergl. Werke XI 1, S. 135).\par}
{\leftskip=1.5em \textsc{Gauss} an \textsc{Repsold}, 30. Sept. 1807\dotfill\makebox[2em][r]{145}\par}
{\leftskip=1.5em \textsc{Gauss} an \textsc{Repsold}, 2. Sept. 1809\dotfill\makebox[2em][r]{147}\par}
{\hangindent=1.5em\hangafter=1 29.\ \textls[120]{Urteil} \penalty0 \textls[120]{über} \penalty0 \textls[120]{\textsc{Kellner}s} \penalty0 \textls[120]{orthoskopisches} \penalty0 \textls[120]{Okular}\dotfill\makebox[2em][r]{149}\par}
{\leftskip=1.5em \textsc{Gauss} an \textsc{Schumacher}, 22. Febr. 1850\dotfill\makebox[2em][r]{149}\par}
{\leftskip=1.5em \textsc{Carl Kellner} an \textsc{Gauss}, 12. März 1850\dotfill\makebox[2em][r]{149}\par}
{\leftskip=1.5em \textsc{Gauss} an \textsc{Kellner}, 14.—17. März 1850\dotfill\makebox[2em][r]{150}\par}
{\leftskip=4em \rightskip=2em Siehe den \textit{Nachtrag} weiter unten S. 320.\par}
{\leftskip=1.5em \textsc{Carl Kellner} an \textsc{Gauss}, 19. März 1850\dotfill\makebox[2em][r]{150}\par}
{\leftskip=1.5em \textsc{Carl Kellner} an \textsc{Gauss}, 13. Mai 1850\dotfill\makebox[2em][r]{150}\par}
{\hangindent=1.5em\hangafter=1 30.\ \textls[120]{Schreiben} \penalty0 \textls[120]{des} \penalty0 \textls[120]{Herrn} \penalty0 \textls[120]{Ministerialraths} \penalty0 \textls[120]{v.} \penalty0 \textls[120]{\textsc{Steinheil}} \penalty0 \textls[120]{an} \penalty0 \textls[120]{den} \penalty0 \textls[120]{Herausgeber} \penalty0 \textls[120]{der} \penalty0 \textls[120]{Astronomischen} \penalty0 \textls[120]{Nachrichten}\dotfill\makebox[2em][r]{151}\par}
{\leftskip=4em \rightskip=2em Über ein \textsc{Gauss}sches achromatisches Objektiv (vergl. Werke XI 1, S. 135).\par}
{\hangindent=1.5em\hangafter=1 31.\ \textls[120]{Ein} \penalty0 \textls[120]{Brief} \penalty0 \textls[120]{von} \penalty0 \textls[120]{\textsc{Gauss}} \penalty0 \textls[120]{an} \penalty0 \textls[120]{\textsc{Adolf}} \penalty0 \textls[120]{und} \penalty0 \textls[120]{\textsc{Georg Repsold}} \penalty0 \textls[120]{in} \penalty0 \textls[120]{Hamburg}, 23. Sept. 1836\dotfill\makebox[2em][r]{153}\par}
{\leftskip=4em \rightskip=2em Normalpfunde. \textsc{Repsold}sche Wage (vergl. Werke XI 1, S. 3 f.).\par}
{\hangindent=1.5em\hangafter=1 32.\ \textls[120]{Deutscher} \penalty0 \textls[120]{Entwurf} \penalty0 \textls[120]{der} \penalty0 \textls[120]{Einleitung} \penalty0 \textls[120]{zur} \penalty0 \textls[120]{Theoria} \penalty0 \textls[120]{motus} \penalty0 \textls[120]{corporum} \penalty0 \textls[120]{coelestium}\dotfill\makebox[2em][r]{156}\par}
{\hangindent=1.5em\hangafter=1 33.\ \textls[120]{Zusatz} \penalty0 \textls[120]{zu} \penalty0 \textls[120]{der} \penalty0 \textls[120]{Abhandlung} \penalty0 \textls[120]{»Summarische} \penalty0 \textls[120]{Übersicht} \penalty0 \textls[120]{der} \penalty0 \textls[120]{zur} \penalty0 \textls[120]{Bestimmung} \penalty0 \textls[120]{der} \penalty0 \textls[120]{Bahnen} \penalty0 \textls[120]{der} \penalty0 \textls[120]{beiden} \penalty0 \textls[120]{neuen} \penalty0 \textls[120]{Hauptplaneten} \penalty0 \textls[120]{angewandten} \penalty0 \textls[120]{Methoden«}\dotfill\makebox[2em][r]{163}\par}
{\leftskip=4em \rightskip=2em Einige in dieser Abhandlung (Werke VI, S. 148) nicht abgedruckte Formeln zur theoretischen Astronomie.\par}
{\hangindent=1.5em\hangafter=1 34.\ \textls[120]{Über} \penalty0 \textls[120]{einen} \penalty0 \textls[120]{Brief} \penalty0 \textls[120]{von} \penalty0 \textls[120]{\textsc{Gauss}} \penalty0 \textls[120]{an} \penalty0 \textls[120]{J.} \penalty0 \textls[120]{\textsc{Bertrand},} \penalty0 \textls[120]{betreffend} \penalty0 \textls[120]{eine} \penalty0 \textls[120]{Stelle} \penalty0 \textls[120]{in} \penalty0 \textls[120]{der} \penalty0 \textls[120]{Theoria} \penalty0 \textls[120]{motus}\dotfill\makebox[2em][r]{165}\par}
{\leftskip=4em \rightskip=2em \textsc{Gauss} verwahrt sich gegen eine angebliche Unrichtigkeit in der \textit{Theoria motus}, art. 160.\par}
\endgroup
\tolerance=1000\emergencystretch=3em
\clearpage\SourceLeaf{339}\HistoricalHead{330}{L}{VARIA.}
\noindent\hangindent=2em\hangafter=1\makebox[2em][l]{\SourceUncertain{35}{85}.}\textls[200]{Ein Brief von \textsc{Gauss} an W. v. \textsc{Struve},} 2. März 1820\nobreak\dotfill\nobreak\,167

\noindent\hangindent=5em\hangafter=1\hspace*{5em}Über die gemeinsame Beobachtung von Mondkulminationen zur Bestimmung des Längenunterschiedes verschiedener Sternwarten (vergl. Werke VI, S. 441, 443).

\smallskip
\noindent\hangindent=2em\hangafter=1\makebox[2em][l]{36.}\textls[200]{Prüfung eines von dem Herrn Uhrmacher I. C. \textsc{Hanneke} zu Bremerlehe verfertigten Chronometers}\nobreak\dotfill\nobreak\,170

\smallskip
\noindent\hangindent=2em\hangafter=1\makebox[2em][l]{37.}\textls[200]{Über den d'\textsc{Angos}schen Kometen}\nobreak\dotfill\nobreak\,172

\noindent\hangindent=5em\hangafter=1\hspace*{5em}\SourceUncertain{Uber}{Über} den Nachweis der Erdichtung von d'\textsc{Angos} Kometenbeobachtungen.

\noindent\hangindent=2em\hangafter=1\hspace*{2em}\textsc{Gauss} an \textsc{Schumacher}, 30. Mai 1846\nobreak\dotfill\nobreak\,172

\noindent\hangindent=2em\hangafter=1\hspace*{2em}Schreiben des Herrn C. \textsc{Behrmann} an den Herausgeber der Astron. Nachrichten\nobreak\dotfill\nobreak\,173

\smallskip
\noindent\hangindent=2em\hangafter=1\makebox[2em][l]{38.}\textls[200]{Astronomische Antrittsvorlesung}\nobreak\dotfill\nobreak\,177

\smallskip
\noindent\hangindent=2em\hangafter=1\makebox[2em][l]{39.}\textls[200]{\textsc{Gauss} an \textsc{Encke},} 25. Febr. 1819\nobreak\dotfill\nobreak\,200

\noindent\hangindent=5em\hangafter=1\hspace*{5em}Über den wahrscheinlichen Beobachtungsfehler.

\smallskip
\noindent\hangindent=2em\hangafter=1\makebox[2em][l]{40.}\textls[200]{Zwei Briefe an \textsc{Jakob Friedrich Fries}}\nobreak\dotfill\nobreak\,201

\noindent\hangindent=2em\hangafter=1\hspace*{2em}\textsc{Wilhelm Weber} an \textsc{Fries}, 12. Febr. 1841\nobreak\dotfill\nobreak\,201

\noindent\hangindent=5em\hangafter=1\hspace*{5em}\textsc{Gauss}' Ansichten über fehlerhafte und richtige Anwendung der Wahrscheinlichkeitsrechnung.

\noindent\hangindent=2em\hangafter=1\hspace*{2em}\textsc{Gauss} an \textsc{Fries}, 11. Mai 1841\nobreak\dotfill\nobreak\,204

\noindent\hangindent=5em\hangafter=1\hspace*{5em}Über Philosophen.\quad Vermeintlicher Mondvulkan (vergl. Werke VI, S. 436).

\smallskip
\noindent\hangindent=2em\hangafter=1\makebox[2em][l]{41.}\textls[200]{Ein Brief von \textsc{Gauss} an \textsc{Joh. Chr. Ludwig Hellwig}}\nobreak\dotfill\nobreak\,206

\noindent\hangindent=2em\hangafter=1\hspace*{2em}\textsc{Gauss} an \textsc{Hellwig}, 28. Juli 1800\nobreak\dotfill\nobreak\,207

\noindent\hangindent=5em\hangafter=1\hspace*{5em}Vollständige Lösung einer arithmetischen Aufgabe aus \textsc{Uflakker}s \textit{Exempelbuch}.

\smallskip
\noindent\hangindent=2em\hangafter=1\makebox[2em][l]{42.}\textls[200]{Preisaufgaben}\nobreak\dotfill\nobreak\,218

\noindent\hangindent=2em\hangafter=1\hspace*{2em}\textls[200]{Für die Philosophische Fakultät}\nobreak\dotfill\nobreak\,218

\noindent\hangindent=2em\hangafter=1\hspace*{2em}\textsc{Gauss} an \textsc{Schumacher}, 25. Jan. 1842\nobreak\dotfill\nobreak\,218

\noindent\hangindent=2em\hangafter=1\hspace*{2em}\textsc{Gauss} an \textsc{Schumacher}, 8. April 1842\nobreak\dotfill\nobreak\,219

\noindent\hangindent=2em\hangafter=1\hspace*{2em}\textsc{Gauss} an \textsc{Schumacher}, 17. April 1849\nobreak\dotfill\nobreak\,219

\noindent\hangindent=2em\hangafter=1\hspace*{2em}Von \textsc{Gauss} vorgeschlagene Preisaufgaben\nobreak\dotfill\nobreak\,220

\noindent\hangindent=5em\hangafter=1\hspace*{5em}Aus den Jahren 1830, 1834, 1842, 1849.

\smallskip
\noindent\hangindent=2em\hangafter=1\hspace*{2em}\textls[200]{Für die Gesellschaft der Wissenschaften}\nobreak\dotfill\nobreak\,222

\noindent\hangindent=2em\hangafter=1\hspace*{2em}Vorschläge von 1819 Okt. 7\nobreak\dotfill\nobreak\,222

\noindent\hangindent=2em\hangafter=1\hspace*{2em}\textsc{Gauss} an \textsc{Olbers}, 31. Jan. 1829\nobreak\dotfill\nobreak\,223

\noindent\hangindent=2em\hangafter=1\hspace*{2em}\textsc{Gauss} an W. v. \textsc{Struve}, 14. Aug. 1843\nobreak\dotfill\nobreak\,224

\noindent\hangindent=2em\hangafter=1\hspace*{2em}Für November 1843\nobreak\dotfill\nobreak\,225

\noindent\hangindent=2em\hangafter=1\hspace*{2em}Für November 1855\nobreak\dotfill\nobreak\,226

\smallskip
\noindent\hangindent=2em\hangafter=1\makebox[2em][l]{43.}\textls[200]{Nachträge zu den gedruckten Briefwechseln}\nobreak\dotfill\nobreak\,228

\noindent\hangindent=4em\hangafter=1\hspace*{2em}\makebox[1.5em][r]{I.}\ \textls[200]{Zum Briefwechsel \textsc{Gauss-Bessel}}\nobreak\dotfill\nobreak\,228

\noindent\hangindent=4em\hangafter=1\hspace*{4em}\textsc{Gauss} an \textsc{Bessel}, 28. Okt. 1843\nobreak\dotfill\nobreak\,228

\noindent\hangindent=7em\hangafter=1\hspace*{7em}Über Uranusbeobachtungen \textsc{Goldschmidt}s.

\smallskip
\noindent\hangindent=4em\hangafter=1\hspace*{2em}\makebox[1.5em][r]{II.}\ \textls[200]{Zum Briefwechsel \textsc{Gauss-Wolfgang Bolyai}}\nobreak\dotfill\nobreak\,229

\noindent\hangindent=4em\hangafter=1\hspace*{4em}\textsc{Gauss} an \textsc{Bolyai}, 18. Juli 1798\nobreak\dotfill\nobreak\,229

\noindent\hangindent=7em\hangafter=1\hspace*{7em}Über die Physikalische Gesellschaft.

\noindent\hangindent=4em\hangafter=1\hspace*{4em}\textsc{Gauss} an \textsc{Bolyai}, o. D.\nobreak\dotfill\nobreak\,230

\noindent\hangindent=4em\hangafter=1\hspace*{4em}\textsc{Gauss} an \textsc{Bolyai}, 11. März 1799\nobreak\dotfill\nobreak\,230

\noindent\hangindent=4em\hangafter=1\hspace*{4em}\textsc{Gauss} an \textsc{Bolyai}, 5. April 1799\nobreak\dotfill\nobreak\,231

\noindent\hangindent=7em\hangafter=1\hspace*{7em}Eine Kommission für Hofrat \textsc{Zimmermann}.
\clearpage\SourceLeaf{340}\HistoricalHead{331}{R}{REGISTER ZU DEN VARIA.}\HistoricalFoot{}{42*}
\noindent III. \textls[120]{Zum Briefwechsel \textsc{Gauss-Olbers}}\dotfill 234

\noindent\hspace*{1.5em}\textsc{Gauss} an \textsc{Olbers}, 12. März 1811\dotfill 234

\noindent\hangindent=4em\hangafter=0 Störungen der Pallas.\quad Sternbedeckung und andere Beobachtungen.

\noindent\hspace*{1.5em}\textsc{Gauss} an \textsc{Olbers}, 20. März 1812\dotfill 236

\noindent\hangindent=4em\hangafter=0 Die Tafeln für \(\log\Pi z\) und \(\Psi z\).\quad Störungen des Pallas.\quad Kuppel der Sternwarte.

\noindent\hspace*{1.5em}\textsc{Gauss} an \textsc{Olbers}, 31. März 1812\dotfill 241

\noindent\hangindent=4em\hangafter=0 Elemente der Pallas.\quad Über 61 Cygni.

\noindent\hspace*{1.5em}\textsc{Gauss} an \textsc{Olbers}, 20. April 1812\dotfill 245

\noindent\hangindent=4em\hangafter=0 Pallas und Juno.\quad Methode der kleinsten Quadrate.

\noindent\hspace*{1.5em}\textsc{Gauss} an \textsc{Olbers}, 25. Mai 1812\dotfill 249

\noindent\hangindent=4em\hangafter=0 Ephemeride von Pallas und Juno.\quad Pallasstörungen.\quad Tafel für \(\log\Pi z\) und \(\Psi z\).

\noindent\hspace*{1.5em}\textsc{Gauss} an \textsc{Olbers}, 6.—11. Sept. 1812\dotfill 251

\noindent\hangindent=4em\hangafter=0 Pallas und Juno.\quad Erdmagnetismus.\quad Kometenbeobachtung.

\noindent IV. \textls[120]{Zum Briefwechsel \textsc{Gauss-Schumacher}}\dotfill 256

\noindent\hspace*{1.5em}\textsc{Gauss} an \textsc{Schumacher}, 3. Nov. 1823\dotfill 256

\noindent\hangindent=4em\hangafter=0 Geldsendung.

\noindent\hspace*{1.5em}\textsc{Gauss} an \textsc{Schumacher}, 23. Dez. 1824\dotfill 256

\noindent\hangindent=4em\hangafter=0 Über den jungen \textsc{Clausen}.

\noindent\hspace*{1.5em}\textsc{Gauss} an \textsc{Schumacher}, 23. Juni 1825\dotfill 259

\noindent\hangindent=4em\hangafter=0 Landesvermessung.

\noindent\hspace*{1.5em}\textsc{Gauss} an \textsc{Schumacher}, 20. Jan. 1830\dotfill 260

\noindent\hangindent=4em\hangafter=0 Armbandinschrift.\quad \textsc{Brown}sche Bewegungen.\quad Darstellung der Resultate geodätischer Messungen.

\noindent\hspace*{1.5em}\textsc{Gauss} an \textsc{Schumacher}, 3. Sept. 1830\dotfill 263

\noindent\hangindent=4em\hangafter=0 Uber \textsc{Eugen Gauss}.

\noindent\hspace*{1.5em}\textsc{Gauss} an \textsc{Schumacher}, 6. Mai 1836\dotfill 264

\noindent\hangindent=4em\hangafter=0 Über \textsc{Peters}' magnetische Probebeobachtungen.

\noindent\hspace*{1.5em}\textsc{Schumacher} an \textsc{Gauss}, 22. Sept. 1836\dotfill 267

\noindent\hangindent=4em\hangafter=0 Eine geometrische Konstruktion von \textsc{Rümcker}.

\noindent\hspace*{1.5em}\textsc{Gauss} an \textsc{Schumacher}, 28. Sept. 1836\dotfill 268

\noindent\hangindent=4em\hangafter=0 Über den Satz von \textsc{Rümcker}.

\noindent\hspace*{1.5em}\textsc{Schumacher} an \textsc{Gauss}, 5. Jan. 1838\dotfill 269

\noindent\hangindent=4em\hangafter=0 Streit zwischen \textsc{Bessel} und \textsc{Encke}.

\noindent\hspace*{1.5em}\textsc{Schumacher} an \textsc{Gauss}, 8. Jan. 1838\dotfill 270

\noindent\hangindent=4em\hangafter=0 Desgl.

\noindent\hspace*{1.5em}\textsc{Gauss} an \textsc{Schumacher}, 15. Jan. 1838\dotfill 271

\noindent\hangindent=4em\hangafter=0 Desgl.

\noindent\hspace*{1.5em}\textsc{Schumacher} an \textsc{Gauss}, 28. März 1838\dotfill 271

\noindent\hangindent=4em\hangafter=0 Desgl.

\noindent\hspace*{1.5em}\textsc{Gauss} an \textsc{Schumacher}, 30. März 1838\dotfill 273

\noindent\hangindent=4em\hangafter=0 Desgl.\quad \textsc{Argelanders} Arbeit über Bewegung der Sterne.\quad \textsc{Ewald} und \textsc{Weber}.

\noindent\hspace*{1.5em}\textsc{Schumacher} an \textsc{Gauss}, 5. April 1838\dotfill 275

\noindent\hangindent=4em\hangafter=0 Streit \textsc{Bessel-Encke}.

\noindent\hspace*{1.5em}\textsc{Gauss} an \textsc{Schumacher}, 18. April 1838\dotfill 278

\noindent\hangindent=4em\hangafter=0 Erkundigung über \textsc{Dove} und \textsc{Kämtz}.

\noindent\hspace*{1.5em}\textsc{Schumacher} an \textsc{Gauss}, 25. Aug. 1838\dotfill 278

\noindent\hangindent=4em\hangafter=0 Honorarangebot \textsc{Cottas}.
\clearpage\SourceLeaf{341}\HistoricalHead{332}{L}{VARIA.}
\noindent\textsc{Gauss} an \textsc{Schumacher}, 28. Aug. 1838\dotfill\SourceUncertain{279}{278}\par
{\leftskip=3em\noindent Desgl.\par}
\noindent\textsc{Schumacher} an \textsc{Gauss}, 2. Sept. 1838\dotfill 280\par
{\leftskip=3em\noindent Desgl.\par}
\noindent\textsc{Gauss} an \textsc{Schumacher}, 7. März 1839\dotfill 280\par
{\leftskip=3em\noindent Über \textsc{Peters} und \textsc{Sartorius}.\par}
\noindent\textsc{Gauss} an \textsc{Schumacher}, 13. April 1840\dotfill 281\par
{\leftskip=3em\noindent \textsc{Repsolds} Inklinatorium.\quad Verticalforce Magnetometer.\quad Porträt für \textsc{Struve}.\par}
\noindent\textsc{Gauss} an \textsc{Schumacher}, 20. Juni 1840\dotfill 283\par
{\leftskip=3em\noindent \textsc{Clausens} Beweis des Fundamentalsatzes der Algebra.\quad Inklinationsbeobachtungen.\quad Kometensucher.\par}
\noindent\textsc{Schumacher} an \textsc{Gauss}, 26. Sept. 1842\dotfill 285\par
{\leftskip=3em\noindent Streit \textsc{Lamont-Weber}.\par}
\noindent\textsc{Gauss} an \textsc{Schumacher}, 12. Okt. 1842\dotfill 286\par
{\leftskip=3em\noindent Desgl. Über \textsc{Littrow} und \textsc{Kreil}.\par}
\noindent\textsc{Schumacher} an \textsc{Gauss}, 4. Dez. 1842\dotfill 287\par
{\leftskip=3em\noindent Streit \textsc{Lamont-Weber}.\par}
\noindent\textsc{Gauss} an \textsc{Schumacher}, 11. Dez. 1842\dotfill 287\par
{\leftskip=3em\noindent Desgl.\par}
\noindent\textsc{Schumacher} an \textsc{Gauss}, 14. Dez. 1842\dotfill 288\par
{\leftskip=3em\noindent Desgl.\par}
\noindent\textsc{Schumacher} an \textsc{Gauss}, 28. Dez. 1842\dotfill 288\par
{\leftskip=3em\noindent Desgl.\par}
\noindent\textsc{Schumacher} an \textsc{Gauss}, 29. Dez. 1842\dotfill 289\par
{\leftskip=3em\noindent Desgl.\par}
\noindent\textsc{Gauss} an \textsc{Schumacher}, 23. Jan. 1843\dotfill\SourceUncertain{289}{290}\par
{\leftskip=3em\noindent Desgl.\par}
\noindent\textsc{Schumacher} an \textsc{Gauss}, 8. Febr. 1843\dotfill 290\par
{\leftskip=3em\noindent Desgl.\par}
\noindent\textsc{Gauss} an \textsc{Schumacher}, \SourceUncertain{13}{18}. Febr. 1843\dotfill 290\par
{\leftskip=3em\noindent Desgl.\par}
\noindent\textsc{Schumacher} an \textsc{Gauss}, 15. Mai 1843\dotfill 291\par
{\leftskip=3em\noindent Desgl.\par}
\noindent\textsc{Gauss} an \textsc{Schumacher}, 1. April 1843\dotfill 292\par
{\leftskip=3em\noindent Abschätzung der Genauigkeit von Elementen.\par}
\noindent\textsc{Gauss} an \textsc{Schumacher}, 2. Jan. 1844\dotfill 294\par
{\leftskip=3em\noindent Berechnung einer Kometenbahn durch \textsc{Goldschmidt}.\par}
\noindent\textsc{Gauss} an \textsc{Schumacher}, 1. Juni 1844\dotfill 295\par
\noindent\textsc{Gauss} an \textsc{Schumacher}, 28. Juli 1844\dotfill 296\par
{\leftskip=3em\noindent Kometenbahn.\par}
\noindent\textsc{Gauss} an \textsc{Schumacher}, 8. Aug. 1844\dotfill 297\par
\noindent\textsc{Gauss} an \textsc{Schumacher}, 10. Aug. 1844\dotfill 297\par
\noindent\textsc{Gauss} an \textsc{Schumacher}, 18. Aug. 1844\dotfill 298\par
\noindent\textsc{Gauss} an \textsc{Schumacher}, 1. Sept. 1844\dotfill 298\par
\noindent\textsc{Gauss} an \textsc{Schumacher}, 3. Sept. 1844\dotfill 298\par
\noindent\textsc{Gauss} an \textsc{Schumacher}, 6. Sept. 1844\dotfill 298\par
\noindent\textsc{Gauss} an \textsc{Schumacher}, 15. Aug. 1847\dotfill 299
\clearpage\SourceLeaf{342}\HistoricalHead{333}{R}{REGISTER ZU DEN VARIA.}
\noindent\hspace*{2em}\textsc{Gauss} an \textsc{Schumacher}, 20. Jan. 1848\dotfill 300\par
\begingroup\leftskip=4.5em\noindent Beobachtung der Flora.\quad Persönliches.\par\endgroup
\noindent\hspace*{2em}\textsc{Gauss} an \textsc{Schumacher}, 31. Okt. 1848\dotfill 301\par
\begingroup\leftskip=4.5em\noindent Für Erhaltung der Altonaer Sternwarte.\par\endgroup
\noindent\hspace*{2em}\textsc{Gauss} an \textsc{Schumacher}\SourceUncertain{.}{,} 8. Mai 1850\dotfill 302\par
\begingroup\leftskip=4.5em\noindent Über die Reduktion von Dreiecksmessungen.\par\endgroup
\noindent\hspace*{2em}\textsc{Schumacher} an C. A. F. \textsc{Peters}, 6. Juni 1850\dotfill 304\par
\begingroup\leftskip=4.5em\noindent Desgl.\par\endgroup
\medskip
\noindent\makebox[2em][r]{V.\ }\textls[120]{Zum Briefwechsel \textsc{Gauss}-\textsc{Dirichlet}}\dotfill 309\par
\noindent\hspace*{2em}\textsc{Gauss} an \textsc{Dirichlet}, 2. Nov. 1838\dotfill 309\par
\begingroup\leftskip=4.5em\noindent Über die Theorie der Anziehung.\quad Klassenanzahl quadratischer Formen.\quad Attraktion der Sphäroide.\par\endgroup
\medskip
\noindent\makebox[2em][r]{VI.\ }\textls[120]{Zum Briefwechsel \textsc{Gauss}-A. v. \textsc{Humboldt}}\dotfill 312\par
\noindent\hspace*{2em}\textsc{Gauss} an \textsc{Humboldt}, 13. Juni 1833\dotfill 312\par
\begingroup\leftskip=4.5em\noindent Über die Anfänge der Beschäftigung mit Erdmagnetismus.\quad Elektrische Telegraphie.\par\endgroup
\noindent\hspace*{2em}\textsc{Gauss} an \textsc{Humboldt}, 9. Juli 1845\dotfill 316\par
\begingroup\leftskip=4.5em\noindent Vorschlag für den Orden pour le mérite.\par\endgroup
\noindent\hspace*{2em}\textsc{Gauss} an \textsc{Humboldt}, 28. Febr. 1851\dotfill 317\par
\begingroup\leftskip=4.5em\noindent Ableben \textsc{Schumachers}, \textsc{Goldschmidts}, \textsc{Jacobis}.\quad Empfehlung \textsc{Eisensteins}.\par\endgroup
\medskip
\noindent\makebox[2em][r]{VII.\ }\textls[120]{Zum Briefwechsel \textsc{Gauss}-W. v. \textsc{Humboldt}}\dotfill 320\par
\noindent\hspace*{2em}\textsc{Gauss} an W. v. \textsc{Humboldt}, 24. Mai 1810\dotfill 320\par
\begingroup\leftskip=4.5em\noindent Über \textsc{Gauss}' erste Berufung nach Berlin.\par\endgroup
\medskip
\noindent\hspace*{0.3em}\textls[120]{Nachtrag zu der Nr.} 20\dotfill 323\par
\noindent\hspace*{2em}\textsc{Gauss} an \textsc{Kellner}, 14. März 1850\dotfill 323\par
\begingroup\leftskip=4.5em\noindent Über das orthoskopische Okular; Probe an irdischen Gegenständen und am Himmel. Zusammensetzung der Doppellinse.\par\endgroup
\clearpage\endgroup

%% ---- begin parts/atlas_title_344.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{344}\NoSourceHead
\pdfbookmark[0]{ATLAS DES ERDMAGNETISMUS NACH DEN ELEMENTEN DER THEORIE ENTWORFEN.}{orig-div-atlas_title_344-0}\hypertarget{orig-div-atlas_title_344-0}{}\zlabel{orig-div-atlas_title_344-0}\begin{center}
{\fontsize{40}{46}\selectfont\textls[400]{ATLAS}}\par
\vspace{1.2\baselineskip}
{\large\textls[300]{DES}}\par
\vspace{1.2\baselineskip}
{\fontsize{34}{40}\selectfont ERDMAGNETISMUS}\par
\vspace{1\baselineskip}
{\large NACH DEN ELEMENTEN DER THEORIE ENTWORFEN.}\par
\vspace{1.5\baselineskip}
\rule[.5ex]{3em}{.3pt}\par
\vspace{2.5\baselineskip}
{\Large\textls[200]{SUPPLEMENT}}\par
\vspace{.6\baselineskip}
{\small ZU DEN}\par
\vspace{.4\baselineskip}
RESULTATEN AUS DEN BEOBACHTUNGEN DES MAGNETISCHEN VEREINS\par
UNTER MITWIRKUNG VON C. W. B. GOLDSCHMIDT\par
\vspace{.8\baselineskip}
{\small\textbf{HERAUSGEGEBEN}}\par
\vspace{.6\baselineskip}
{\small\textbf{VON}}\par
\vspace{.6\baselineskip}
{\LARGE CARL FRIEDRICH GAUSS}\par
\vspace{.6\baselineskip}
{\small\textbf{UND}}\par
\vspace{.6\baselineskip}
{\LARGE WILHELM WEBER.}\par
\vspace{5\baselineskip}
\rule{14em}{.8pt}\\[-.9\baselineskip]
\rule{14em}{.3pt}\par
\vspace{1\baselineskip}
{\Large\textls[250]{LEIPZIG,}}\par
\textls[150]{WEIDMANN'SCHE BUCHHANDLUNG.}\par
\vspace{.3\baselineskip}
{\footnotesize\textbf{LONDON: BLACK AND ARMSTRONG. --- PARIS: BROCKHAUS ET AVENARIUS. --- STOCKHOLM: FRITZE UND BAGGE. --- MAILAND: TENDLER UND SCHAEFER. --- ST. PETERSBURG: W. GRAEFF.}}\par
\vspace{.3\baselineskip}
\textls[250]{1840.}
\end{center}
\clearpage\endgroup

%% ---- begin parts/atlas_vorrede_346_347.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{346}\NoSourceHead\HistoricalFoot{XII.}{43}
\pdfbookmark[0]{Vorrede.}{orig-div-atlas_vorrede_346_347-0}\hypertarget{orig-div-atlas_vorrede_346_347-0}{}\zlabel{orig-div-atlas_vorrede_346_347-0}\begin{center}\textbf{\textls[120]{Vorrede.}}\end{center}

Aus welchem Gesichtspunkte ich den \textls[120]{numerischen} \textls[120]{Theil} meiner im dritten Jahrgange der Resultate des magnetischen Vereins bekannt gemachten \textit{Allgemeinen Theorie des Erdmagnetismus}[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Werke V, S. 119---193.]}\endgroup] von Anfang an selbst betrachtet habe, ist an verschiedenen Stellen jener Abhandlung ausgesprochen. Mein nächster Zweck war, die von allen früher eingeschlagenen Wegen ganz abweichende Methode zu erläutern: von den numerischen Resultaten selbst erwartete ich mehr nicht als eine entfernte Annäherung, da der erste Versuch auf grossentheils höchst dürftige und unzuverlässige Data gegründet werden musste. Indessen hat der Erfolg meine Erwartungen sehr übertroffen. Die in jener Schrift mitgetheilte[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Werke V, S. 158---161.]}\endgroup] und gegenwärtig mit neuen Erweiterungen wieder abgedruckte Tafel der Vergleichungen zwischen den an mehr als hundert Örtern aus allen Theilen der Erde gemachten Beobachtungen und der nach der Theorie geführten Rechnung bietet einen so hohen und allen billigen Erwartungen genügenden Grad von Übereinstimmung dar, dass man die Theorie als der Wahrheit sehr nahe kommend betrachten darf und lebhaft wünschen muss, diese Theorie nicht blos in den zwar inhaltschweren, aber nicht unmittelbar zu den Sinnen sprechenden Zahlenelementen, sondern auch nach allen ihren Beziehungen für die ganze Erdoberfläche in einer \textls[120]{anschaulichen} Übersicht dargestellt zu sehen.

Mein verehrter Freund, Herr Professor \textsc{Weber}, der keine Aufopferung scheuet, wo es gilt, der Wissenschaft einen Dienst zu leisten, unternahm es, eine solche Versinnlichung durch eine Anzahl von Karten zu veranstalten, die in grösster Vollständigkeit alle magnetischen Verhältnisse für die ganze Erd-
\clearpage\SourceLeaf{347}\HistoricalHead{338}{L}{ATLAS DES ERDMAGNETISMUS.}
\noindent oberfläche, so wie jene Theorie sie ergiebt, graphisch darstellen. Er vereinigte sich zu diesem Zweck mit Hrn. Doctor \textsc{Goldschmidt}, der mit nicht minder rühmlichem Eifer Rechnung und Zeichnung für die Karten I---IV\SourceUncertain{.}{,} IX, X, XV---XVIII ausgeführt hat. Auch muss die gefällige Beihülfe der Herren \textsc{Draschussof} und \textsc{Heine} dankbar erwähnt werden, die einen Theil der für die Karten VII und VIII nöthigen Rechnungen übernommen haben, so wie letzterer auch die Zeichnung der Karten V und VI besorgt hat. Die übrige, für die Blätter V---VIII nöthige Arbeit, ingleichen die ganze für die Blätter XI---XIV hatte Hr. Prof. \textsc{Weber} selbst auf sich genommen, so wie die Anordnung und Überwachung des Drucks der Zahlentafeln; auch ist von ihm die ganze folgende Erklärung der Karten abgefasst mit Ausnahme der Paragraphen 21---25, welche von Hrn. Doctor \textsc{Goldschmidt} herrühren. Diese Erklärung erschöpft alles, was zum Verständniss der Karten und zur Beurtheilung des Nutzens, welchen sie leisten können, nöthig ist, so vollständig, dass mir nichts hinzuzusetzen übrig bleibt als der Wunsch, dass diese mühsame und verdienstliche Arbeit bei den Freunden der Naturwissenschaften gerechte Anerkennung finden möge.

\medskip
\hspace*{2\parindent}\textls[120]{Göttingen im Mai 1840.}

\medskip
\begin{flushright}\textsc{Gauss}.\hspace*{4em}\end{flushright}
\clearpage\endgroup

%% ---- begin parts/atlas_erklaerung_348_414.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{348}\NoSourceHead\HistoricalFoot{}{43*}
\tolerance=9999\emergencystretch=6em
\pdfbookmark[0]{Erklärung der Karten und Zahlentafeln.}{orig-div-atlas_erklaerung_348_414-0}\hypertarget{orig-div-atlas_erklaerung_348_414-0}{}\zlabel{orig-div-atlas_erklaerung_348_414-0}\begin{center}\textbf{Erklärung der Karten und Zahlentafeln.}\end{center}

\begin{center}§ 1.\quad \textls[120]{Einrichtung} \penalty0 \textls[120]{der} \penalty0 \textls[120]{Karten.}\end{center}

In den vorliegenden Karten ist die Oberfläche der Erde immer in \textls[120]{drei} \textls[120]{Abtheilungen} zerlegt worden, deren \textls[120]{erste}, nach \textsc{Mercators} Projection, den ganzen Erdgürtel zwischen \(70^0\) nördlicher und \(70^0\) südlicher Breite (den Meridian von Greenwich, von wo die Länge gerechnet wird, in der Mitte), die \textls[120]{zweite} und \textls[120]{dritte}, nach stereographischer Projection, die nördliche und südliche Polargegend bis zum 65sten Breitengrade vorstellt. Die \textls[120]{erste} \penalty0 \textls[120]{Abtheilung} ist für sich auf einer Tafel, die \textls[120]{zweite} \penalty0 \textls[120]{und} \penalty0 \textls[120]{dritte} \penalty0 \textls[120]{Abtheilung} sind auf einer andern zusammen; die \textls[120]{ganze} \penalty0 \textls[120]{Erdoberfläche} also ist auf zwei Tafeln gezeichnet. Auf diese Weise ist die Oberfläche der Erde \textls[120]{neunmal} dargestellt worden, um eine Übersicht zu geben:

{\leftskip=2.5em\noindent\llap{1)\ }von den \textls[120]{magnetischen} \penalty0 \textls[120]{Potenialen}[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Nach der von \textsc{Gauss} gegebenen Definition ist nicht \(\frac{V}{R}\), sondern \(-V\) das magnetische Potential; man liest in bezug auf dieses Versehen \textsc{Weber}s auf S. 36 der Originalausgabe die folgende Bemerkung:]\par {\normalsize Im Text ist immer \(\frac{V}{R}\) mit dem Namen des § 25 erklärten \textls[120]{magnetischen} \textls[120]{Potentials} bezeichnet worden; man verstehe aber darunter \(-V\), d.\,i. das Product von \(\frac{V}{R}\) in den Erdhalbmesser mit entgegengesetztem Vorzeichen. Siehe darüber \textls[120]{Resultate} 1839, S. 4, Art. 3 [Werke V, S. 199, 200] und vergleiche \textls[120]{Resultate} 1838, S. 8, Art. 4 [Werke V, S. 127, 128].}}\endgroup] \(\frac{V}{R}\), deren Bedeutung später erklärt werden wird (\textls[120]{Erste} \penalty0 \textls[120]{Karte} für die Werthe von \(\frac{V}{R}\), Taf. I. II.);\par}

{\leftskip=2.5em\noindent\llap{2)\ }von der idealen Vertheilung der \textls[120]{magnetischen} \penalty0 \textls[120]{Fluida} (\textls[120]{Zweite} \penalty0 \textls[120]{Karte}: Ideale Vertheilung des Magnetismus auf der Erdoberfläche, Taf. III. IV.);\par}

{\leftskip=2.5em\noindent\llap{3)\ }4) und 5) von den \textls[120]{drei} \penalty0 \textls[120]{rechtwinkligen} Componenten der magnetischen Kräfte (\textls[120]{Dritte} \penalty0 \textls[120]{Karte} für die berechneten Werthe der nörd-\par}
\tolerance=1000\emergencystretch=3em
\clearpage\SourceLeaf{349}\HistoricalHead{340}{L}{ATLAS DES ERDMAGNETISMUS.}
\noindent\hangindent=2.2em\hangafter=0 lichen Intensität \(X\), Taf. V. VI. --- \textls[120]{Vierte Karte} für die berechneten Werthe der westlichen Intensität \(Y\), Taf. VII. VIII. --- \textls[120]{Fünfte Karte} für die berechneten Werthe der verticalen Intensität \(Z\), Taf. IX. X.);

\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{6)}von der \textls[120]{horizontalen Intensität} (\textls[120]{Sechste Karte} für die berechneten Werthe der horizontalen Intensität, Taf. XI. XII.);

\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{7)}von der \textls[120]{Declination} durch die isogonischen Linien (\textls[120]{Siebente Karte} für die berechneten Werthe der Declination, Taf. XIII. XIV.);

\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{8)}von der \textls[120]{Inclination} durch die isoklinischen Linien (\textls[120]{Achte Karte} für die berechneten Werthe der Inclination, Taf. XV. XVI.);

\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{9)}von der (ganzen) \textls[120]{Intensität} durch die isodynamischen Linien (\textls[120]{Neunte Karte} für die berechneten Werthe der ganzen Intensität, Taf. XVII. XVIII.).

\bigskip\bigskip
\begin{center}§ 2.\quad\textls[120]{Magnetische Pole der Erde.}\end{center}
Bezeichnet man mit dem Namen der \textls[120]{magnetischen Pole der Erde} diejenigen Puncte der Erdoberfläche, wo die horizontale magnetische Kraft verschwindet, und wo also die ganze magnetische Kraft nur vertical sein kann, so gibt es nur \textls[120]{zwei} Pole, nämlich einen nördlichen und einen südlichen, jenen im Norden von Amerika

\noindent\hspace*{9.5em}\begin{tabular}{@{}r@{\,}l@{}}
\(73^0\) & \(35'\) N. Breite\\
\(264^0\) & \(21'\) Länge (östlich von Greenwich),
\end{tabular}

\noindent diesen im Süden von Van-Diemensland

\noindent\hspace*{9.5em}\begin{tabular}{@{}r@{\,}l@{}}
\(72^0\) & \(35'\) S. Breite,\\
\(152^0\) & \(30'\) Länge.
\end{tabular}

Ein durch beide Pole gehender grösster Kreis schneidet den Äquator unter einem Winkel von \(75^0\,53'\) in \(25^0\,46'\) und \(205^0\,46'\) Länge; die sie verbindende Chorde überspannt \(161^0\,13'\); ein dieser Chorde paralleler Diameter schneidet die Erdoberfläche nördlich in \(75^0\,52'\) N. Breite, \(299^0\,32'\) Länge, südlich in \(75^0\,52'\) S. Breite, \(119^0\,32'\) Länge. Man findet diese Pole sehr leicht in folgenden Karten: Taf. II. XII. XIV. XVI., wo sie durch die Gestalt der magnetischen Curven sehr kenntlich sind; denn theils schneiden sich diese Curven in ihnen, wie Taf. XIV., theils werden sie von den Curven ringsum
\clearpage\SourceLeaf{350}\HistoricalHead{341}{R}{MAGNETISCHE POLE DER ERDE.}
\noindent eingeschlossen, wie Taf. II. XII. XVI. --- Beiläufig mag erinnert werden, dass mit diesen Polen weder die Puncte der grössten Anhäufung des Magnetismus, welche Taf. IV., noch die Puncte der grössten Intensität der magnetischen Kraft, welche Taf. XVIII. besonders hervortreten, verwechselt werden dürfen. ---

Nach Cap[itain \textsc{James Clark}] Ross's Beobachtung[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{J. C. Ross, \textit{On the position of the north magnetic pole,} Philosophical Transactions of the Roy. Soc. 1834, Part. I, S. 47.]}\endgroup] fällt der nördliche magnetische Pol in
\[
70^0\,5'\ \text{N. Breite}\ \ 263^0\,14'\ \text{Länge,}
\]
\noindent also etwa \(3^0\,30'\) südlicher als auf unsrer Karte, auf eine Stelle, wo nach Taf. XVI. die Inclination \(1^0\,12'\) kleiner ist als am Pole. --- In der Nähe des südlichen magnetischen Pols fehlt es an Beobachtungen; jedoch wird durch eine Beobachtung in Hobarttown, als dem am nächsten liegenden Beobachtungsorte, die Vermuthung begründet, dass der südliche magnetische Pol etwa in der Gegend von
\[
66^0\ \text{S. Breite}\ \ 146^0\ \text{Länge}
\]
\noindent zu suchen sei, an einer Stelle, wo nach Taf. XVI. die Inclination \(4^0\,56'\) kleiner als am Pole ist.

»Von einigen Physikern\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{Resultate 1838, S. 14, 15 [Werke V, S. 134, 135].}\endgroup{} ist die Meinung aufgestellt, dass die Erde zwei magnetische Nordpole und zwei Südpole habe: es scheint aber nicht, dass vorher der wesentlichsten Bedingung genügt und eine \textls[120]{präcise} Begriffsbestimmung gegeben sei, was man unter einem magnetischen Pole verstehen wolle. Wir werden mit dieser Benennung jeden Punct der Erdoberfläche bezeichnen, wo die horizontale Intensität \(=0\) ist: allgemein zu reden ist daselbst die Inclination \(=90^0\); es ist aber auch der singuläre Fall (wenn er vorkäme) mit eingeschlossen, wo die ganze Intensität \(=0\) ist. Wollte man diejenigen Stellen magnetische Pole nennen, wo die ganze Intensität einen Maximumwerth hat (d. i. einen grösseren, als ringsum in der nächsten Umgebung), so darf man nicht vergessen, dass diess etwas von jener Begriffsbestimmung ganz verschiedenes ist, dass letztere Puncte mit jenen weder dem Orte noch der Anzahl nach einen nothwendigen Zusammenhang haben, und dass es zur Verwirrung führt, wenn ungleichartige Dinge mit einerlei Namen benannt werden.«
\clearpage\SourceLeaf{351}\HistoricalHead{342}{L}{ATLAS DES ERDMAGNETISMUS.}
»Sehen wir von der wirklichen Beschaffenheit der Erde ab und fassen die Frage allgemein auf, so können allerdings mehr als zwei magnetische Pole existiren; es scheint aber noch nicht bemerkt zu sein, dass, sobald z. B. zwei Nordpole vorhanden sind, es nothwendig zwischen ihnen noch einen dritten Punct geben muss, der gleichfalls ein magnetischer Pol\SourceUncertain{,}{.} aber eigentlich weder ein Nordpol noch ein Südpol oder, wenn man lieber will, beides zugleich ist.«

Von den verschiedenen hiernach möglichen Fällen\ \ über welche die \textit{Allmeine Theorie des Erdmagnetismus} in den Resultaten 1838, S. 15 bis 18 [Werke V, S. 135---137] nachgelesen werde) ist derjenige, wo es nur einen nördlichen und einen südlichen magnetischen Pol giebt, der \textls[120]{einfachste}.

»Wir können behaupten\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Resultate 1838, S. 18 [Werke V, S. 137].}\endgroup, dass etwas ins Grosse gehende Abweichungen von dem Typus des einfachsten Falls auf der Erde nicht Statt finden. Aber locale Abweichungen sind sehr wohl denkbar, wo nahe unter der Erdoberfläche magnetische Massen sich befinden, die zwar in etwas beträchtlicher Entfernung keine merkliche Wirkung mehr ausüben, aber in der unmittelbaren Umgebung doch eine so starke, dass die in regelmässiger Fortschreitung wirkende erdmagnetische Kraft davon ganz überboten und unkenntlich gemacht wird.«

\bigskip\bigskip
\begin{center}§ 3.\quad\textls[120]{Magnetische Axe der Erde}.\end{center}

»Wenngleich man\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{Resultate 1838, S. 44\SourceUncertain{.}{,} 45 [Werke V, S. 163, 164].}\endgroup\ den beiden Puncten auf der Erdoberfläche\SourceUncertain{,}{.} wo die horizontale Kraft verschwindet, und die man die magnetischen Pole nennt, wegen ihrer Beziehung auf die Gestaltung der Erscheinungen der horizontalen Kraft auf der ganzen Erdfläche eine gewisse Bedeutsamkeit wohl beilegen mag, so muss man sich doch hüten, dieser Bedeutsamkeit eine weitere Ausdehnung zu geben; namentlich ist die Chorde, welche jene beiden Puncte verbindet, ohne alle Bedeutung, und es würde ein unpassender Missgriff sein, wenn man \textls[120]{diese} gerade Linie durch die Benennung \textls[120]{magnetische Axe} der Erde auszeichnen wollte. Die einzige Art, wie man dem Begriffe der magnetischen Axe eines Körpers eine allgemein gültige Haltung geben kann, ist die im 5. Artikel der \textit{Intensitas vis magneticae} [Werke V, S. 89, 90] festgesetzte, wonach
\clearpage\SourceLeaf{352}\HistoricalHead{343}{R}{MAGNETISCHE AXE. MAGNETISCHES MOMENT.}
\noindent darunter eine gerade Linie verstanden wird, in Beziehung auf welche das Moment des in dem Körper enthaltenen freien Magnetismus ein Maximum ist.« Zur Bestimmung der magnetischen Axe in diesem Sinn dient, dass ihr magnetischer Nordpol nach Süden gekehrt ist und dass ihre Richtung dem Erddiameter von \(77^0\,50'\) N. Breite \(296^0\,29'\) Länge nach \(77^0\,50'\) S. Breite \(116^0\,29'\) Länge parallel ist. Sie macht hiernach mit der beide Pole verbindenden Chorde oder mit einem damit parallelen Erddiameter (welcher von \(75^0\,52'\) N. Breite \(299^0\,32'\) Länge nach \(75^0\,52'\) S. Breite \(119^0\,32'\) Länge geht) einen Winkel von \(2^0\,5'\).

\bigskip
\begin{center}\S\ 4.\quad\textls[120]{Magnetisches Moment der Erde.}\end{center}
»Nach der\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Resultate 1838, S. 46 [Werke V, S. 164, 165].}\endgroup{} in der \textit{Intensitas vis magneticae} festgesetzten absoluten Einheit des magnetischen Moments wird das magnetische Moment der Erde durch eine Zahl ausgedrückt. deren Logarithme \(=29{,}93136\), oder durch 853800 Quadrillionen. Nach derselben absoluten Einheit wurde das magnetische Moment eines einpfündigen Magnetstabes nach den im Jahre 1832 angestellten Versuchen \(=100877000\) gefunden (\textit{Intensitas}, Art. 21 [Werke V, S. 109, 110]); das magnetische Moment der Erde ist also 8464 Trillionen mal grösser. Es wären daher 8464 Trillionen solcher Magnetstäbe, mit parallelen magnetischen Axen, erforderlich, um die magnetische Wirkung der Erde im äusseren Raume zu ersetzen, was bei einer gleichförmigen Vertheilung durch den ganzen körperlichen Raum der Erde beinahe acht Stäbe (genauer 7,831) auf jedes Cubikmeter beträgt. So ausgesprochen, behält dieses Resultat seine Bedeutung, auch wenn man die Erde nicht als einen wirklichen Magnet betrachten, sondern den Erdmagnetismus blossen beharrlichen galvanischen Strömen in der Erde zuschreiben wollte. Betrachten wir aber die Erde als einen wirklichen Magnet, so sind wir genöthigt, \textls[120]{durchschnittlich} wenigstens\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{›In so fern wir nämlich nicht befugt sind, bei allen magnetisirten Theilen der Erde durchaus parallele magnetische Axen vorauszusetzen. Je mehr an solchem Parallelismus fehlt, desto stärker muss die durchschnittliche Magnetisirung der Theile sein, um dasselbe magnetische Totalmoment hervorzubringen.‹}\endgroup{} jedem Theile derselben, der ein Achtel Cubikmeter gross ist, eine eben so starke Magneti-
\clearpage\SourceLeaf{353}\HistoricalHead{344}{L}{ATLAS DES ERDMAGNETISMUS.}
\noindent sirung beizulegen, als jener Magnetstab enthält, ein Resultat, welches wohl den Physikern unerwartet sein wird.«

\bigskip\Needspace{6\baselineskip}
\begin{center}§ 5.\quad \textls[120]{Maximum- und Minimum-Werthe}\\ \textls[120]{der magnetischen Intensität auf der Erdoberfläche.}\end{center}

Es ist § 2 unterschieden worden zwischen den magnetischen Polen der Erde oder denjenigen Puncten der Erdoberfläche, wo die horizontale Intensität verschwindet, und den Maximum-Werthen der ganzen magnetischen Intensität oder denjenigen Puncten der Erdoberfläche, wo die Wirkung des Erdmagnetismus am grössten ist. Es ist erwähnt worden, dass diese Puncte mit jenen Polen weder dem Orte noch der Anzahl nach einen nothwendigen Zusammenhang haben. Wirklich giebt es nur, wie § 2 angeführt worden ist, \textls[120]{zwei} magnetische Pole der Erde, einen Nordpol und einen Südpol; dagegen \textls[120]{drei} Maximum-Werthe der magnetischen Intensität, deren zwei auf der nördlichen und einer auf der südlichen Hemisphäre liegen, nämlich jene

\noindent\begin{tabular}{@{}p{0.36\textwidth}@{}r@{\ }r@{\ }l@{\ }r@{\ }r@{\ }l@{}}
 & \(54^0\) & \(32'\) & N. Breite & \(261^0\) & \(27'\) & Länge,\\
 & \(71^0\) & \(20'\) & N. Breite & \(119^0\) & \(57'\) & Länge,\\
dieser & \(70^0\) & \(9'\) & S. Breite & \(160^0\) & \(26'\) & Länge.
\end{tabular}

\noindent Hiernach fällt der \textls[120]{erste} \(19^0\,3'\) südlich vom nördlichen magnetischen Pole in Nordamerika, der \textls[120]{zweite} in die Gegend von Sibirien, wo \textsc{Hansteen} einen zweiten Pol vermuthete, der \textls[120]{dritte} \(2^0\,26'\) nördlich und \(7^0\,56'\) östlich vom südlichen magnetischen Pol, südlich von Van-Diemensland, wie Taf. XVII. und XVIII. zeigt.

Die Intensität in diesen drei Puncten beträgt nach der in der \textit{Intensitas vis magneticae} festgesetzten absoluten Einheit
\begin{center}\begin{tabular}{@{}l@{\ }l@{\ }r@{}}
im & \textls[120]{ersten} & 6,1614,\\
im & \textls[120]{zweiten} & 5,9113,\\
im & \textls[120]{dritten} & 7,8982.
\end{tabular}\end{center}
\noindent Hierbei muss bemerkt werden, dass allen Karten und Zahlentafeln nicht die in der \textit{Intensitas vis magneticae} festgesetzte absolute Einheit zum Grunde liegt, sondern die bisher gewöhnlich gebrauchte willkührliche Einheit, wonach in London die ganze Intensität durch die Zahl 1,372 ausgedrückt wird, die zur Vermeidung von Brüchen noch mit der Zahl 1000 multiplicirt worden
\clearpage\SourceLeaf{354}\HistoricalHead{345}{R}{EXTREMWERTHE MAGNETISCHER INTENSITÄT.}\HistoricalFoot{XII.}{44}
\noindent ist. Die danach ausgedrückten Werthe der Intensität können aber leicht auf jene absolute Einheit durch den Reductionsfactor 0,0034941 gebracht werden. Dieser Reductionsfactor ist durch Vergleichung der Intensität in Göttingen nach jener willkührlichen und dieser absoluten Einheit erhalten worden, die sich wie 1,357 : 4,7414 verhielten\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Nach einer in Göttingen 1834 am 19. Julius gemachten absoluten Intensitätsmessung war die horizontale Intensität 1,7748, woraus mit der Inclination \(68^0\,1'\) die ganze Intensität nach der absoluten Einheit \(=\) 4,7414 folgt.}\endgroup. Daher kommt es, dass man statt obiger Werthe nach absoluter Einheit in den Karten und Zahlentafeln nach jener willkührlichen Einheit die Werthe
\begin{center}
1763,4\\
1691,8\\
2260\SourceUncertain{,}{.}5
\end{center}
\noindent als die Intensität in obigen drei Puncten angegeben findet. Die Intensität in den magnetischen Polen beträgt dagegen
\begin{center}
\begin{tabular}{lcc}
 & nach absoluter Einheit & nach der Karte\\
im nördlichen Pole & 5,9433, & 1701,\\
im südlichen Pole & 7,8720, & 2253.
\end{tabular}
\end{center}
\noindent Die Minimum-Werthe der magnetischen Intensität auf der Erdoberfläche liegen in der Nähe des Äquators. Es giebt deren zwei:
\begin{center}
\(5^0\,7'\) N. Breite \(178^0\,28'\) Länge,\\
\(18^0\,9'\) S. Breite \(350^0\,12'\) Länge.
\end{center}
\noindent Die Intensität beträgt daselbst
\begin{center}
\begin{tabular}{cc}
nach absoluter Einheit & nach der Karte\\
3,2481, & 929,6,\\
2,8281, & 809,4,
\end{tabular}
\end{center}
\noindent Man sehe Taf. XVII.

\bigskip\bigskip
\noindent §\,6.\quad\textls[120]{Ideale Anhäufungen von Magnetismus auf der Erdoberfläche.}

Es giebt keinen Punct auf der Erde oder darin, und kann keinen geben, wo aller Magnetismus concentrirt gedacht werden dürfte, in der Art, wie alle Masse der Erde in ihrem Mittelpuncte concentrirt vorgestellt werden kann. Es kann aber Puncte geben, wo man sich besonders viel Magnetismus con-
\clearpage\SourceLeaf{355}\HistoricalHead{346}{L}{ATLAS DES ERDMAGNETISMUS.}
\noindent centrirt vorstellen kann. Diese Puncte darf man aber nicht mit den magnetischen Polen (§ 2) verwechseln, mit denen sie weder der Zahl noch der Lage nach in einem nothwendigen Zusammenhange stehen. Wirklich ergiebt sich, dass, während nur \textls[120]{zwei} magnetische Pole existiren, der Magnetismus an \textls[120]{drei} Orten der Erdoberfläche am meisten aufgehäuft gedacht werden könne, der Südmagnetismus an zweien, der Nordmagnetismus an einem, nämlich in
\begin{center}
\(55^0\,26'\) N. Breite \(262^0\,54'\) Länge,\\
\(70^0\,51'\) N. Breite \(115^0\,38'\) Länge,\\
\(70^0\,28'\) S. Breite \(159^0\,13'\) Länge.
\end{center}
Diese drei Orte liegen sehr nahe an den Stellen, wo die (ganze) Intensität ihre Maximum-Werthe hat. Man findet sie in Taf. III. und IV. angegeben.

Wo der meiste Magnetismus aufgehäuft vorgestellt werden darf, braucht aber nicht wirklich der meiste Magnetismus zu sein, sondern es ist möglich, dass an jenen Orten nur wenig oder gar kein Magnetismus sich befindet, gerade so, wie im Mittelpunct der Erde sich wirklich wenig oder gar keine Masse zu befinden braucht, ungeachtet die Anziehungskraft der Erde nach aussen so beschaffen ist, dass alle Masse der Erde darin concentrirt gedacht werden kann. Wirkliche grosse Anhäufungen magnetischer Massen nahe an der Erdoberfläche werden selbst in geringer Entfernung sehr wenig wirken im Vergleich zum Magnetismus der ganzen Erde, folglich nur in engem Kreise einen \textls[120]{Localeinfluss} üben. Die Elemente der Theorie sind und werden aber lange noch nicht mit solcher Vollständigkeit und Schärfe bestimmt werden, wie nöthig sein würde, wenn solche \textls[120]{Localeinflüsse} mit umfasst werden sollten. Fände man eine solche Gegend, so könnten magnetische \textls[120]{Specialkarten} davon entworfen werden, und die Vergleichung derselben mit den vorliegenden allgemeinen Karten würde zu wahrscheinlichen Muthmassungen über Ort und Grösse der wirklich vorhandenen magnetischen Massen führen.

\bigskip\Needspace{4\baselineskip}
\begin{center}§ 7.\quad \textls[120]{Linien ohne Abweichung.}\end{center}
Es hat nie eine Zeit gegeben, wo die Magnetnadel überall auf der Erdoberfläche genau nach Norden gezeigt hätte; es hat aber immer einzelne Gegenden gegeben, wo dies der Fall war. Diese Gegenden sind mit der Zeit
\clearpage\SourceLeaf{356}\HistoricalHead{347}{R}{HÄUFUNGSPUNKTE. LINIEN OHNE ABWEICHUNG.}\HistoricalFoot{}{44*}
\noindent verschoben worden. Die Declinationskarte Taf. XIII. und XIV. giebt Aufschluss darüber\SourceUncertain{,}{.} wie diese Gegenden gegenwärtig liegen. Man übersieht ihre Lage sehr leicht in obiger Karte, wo die Linien, welche alle Puncte verbinden, in welchen die Declination Null oder \(\SourceUncertain{\pm}{+}\,180^0\) ist, etwas stärker gezeichnet sind. Man findet \textls[120]{zwei} solche Linien, eine grössere und eine kleinere. Die \textls[120]{erstere} sieht man im Norden von Amerika vom magnetischen Südpol der Erde kommen und über Taf. XIII. bis \(70^0\) S. Breite fortgehen. Ihren weiteren Verlauf sieht man Taf. XIV. (3te Abtheilung). Sie geht nämlich durch den Südpol der Erde und darauf durch den magnetischen Nordpol hindurch (Taf. XIII.) nach Neuholland, durch Arabien, Persien und Russland (Taf. XIV. 2te Abtheilung) zum Nordpol der Erde, von wo sie zum magnetischen Südpol und zugleich in sich selbst zurückkehrt. Die \textls[120]{andere} Linie läuft auch in sich selbst zurück, ist aber auf einen viel engeren Raum beschränkt, in Ostsibirien, China und dem angrenzenden Meere. --- Die \textls[120]{erstere} Linie zerfällt in 4 Abtheilungen\SourceUncertain{,}{.} in zwei, wo die Boussole nach Norden zeigt, und zwei, wo sie nach Süden zeigt, d.\,i. wo der Nordpol der Nadel nach Süden gerichtet ist. Vom magnetischen Südpol (\(73^0\,35'\) N. Breite \(264^0\,21'\) Länge) zum Südpol der Erde reicht die erste Abtheilung, wo der Nordpol der Nadel überall nach Norden zeigt; zwischen dem Südpol der Erde und dem magnetischen Nordpol (\(72^0\,35'\) S. Breite \(152^0\,30'\) Länge) fällt der zweite Theil, wo der Nordpol der Nadel nach Süden zeigt; vom magnetischen Südpol bis zum Nordpol der Erde erstreckt sich der dritte Theil, wo die Nadel wiederum mit ihrem Nordpol nördlich zeigt; endlich vom Nordpol der Erde zum magnetischen Südpol läuft der vierte Theil unsrer Linie, wo die Nadel wiederum mit ihrem Südpol nach Süden zeigt. Taf. XIII. und XIV. ist die Declination in der ersten und dritten Abtheilung mit \(0^0\) bezeichnet, in der zweiten und vierten Abtheilung dagegen Taf. XIV. mit \(\pm\,180^0\). --- In der anderen Linie zeigt überall die Nadel mit ihrem Nordpol nördlich, was Taf. XIII. dadurch angedeutet ist, dass die Declination mit \(0^0\) bezeichnet wird.

Dieselben zwei Linien findet man auch auf Taf. VII. und VIII., welche die Linien gleicher westlicher Intensität darstellen; denn es leuchtet von selbst ein, dass da, wo die Boussole genau nach Norden oder Süden zeigt (d.\,i. wo die Declination Null ist), auch die westliche (oder östliche) Intensität Null sein müsse. Sucht man daher in diesen Karten die Linien, wo die westliche
\clearpage\SourceLeaf{357}\HistoricalHead{348}{L}{ATLAS DES ERDMAGNETISMUS.}
\noindent (oder östliche) Intensität mit 0 angegeben ist, so erkennt man, dass sie genau dieselbe Lage und Gestalt haben, wie die Linien verschwindender Declination in Taf. XIII. und XIV. Es sind diese Linien die einzigen\SourceUncertain{,}{.} welche diese Karten mit einander gemein haben, und keine andere Karte enthält diese Linien. Wenn man jedoch Taf. I. und II. bei allen dort dargestellten Curven alle die Puncte betrachtet, wo diese Curven genau von Osten nach Westen laufen, so erkennt man leicht, dass man durch Verbindung aller dieser Puncte dieselben Linien erhalten würde.

\bigskip\Needspace{6\baselineskip}
\begin{center}\S~8.\quad\textls[200]{Stetigkeit der magnetischen Curven.}\end{center}
Alle in diesen Karten dargestellten Linien, die wir kurz magnetische Curven nennen wollen, so verschieden sie sind, haben das gemein, dass sie stetig und ununterbrochen fortlaufen, nirgends plötzlich abbrechen oder endigen, dass sich nie zwei Linien in eine vereinigen oder eine Linie sich in zwei Aeste spaltet, sondern dass, wo zwei Linien in einem Punct zusammenstossen, sie sich durchkreuzen. Hierin zeigt sich die Gesetzmässigkeit in der Wirksamkeit der magnetischen Kräfte, welche nirgends einen Sprung gestattet, und wo selbst die Änderungen nur allmählig, nirgends plötzlich, eintreten. Unter allen 18 Tafeln sind 8, wo auch keine Kreuzung der Linien vorkommt, nämlich Taf. I. II. III. IX. X. XII. XV. XVI.

\bigskip\Needspace{6\baselineskip}
\begin{center}\S~9.\quad\textls[200]{Tafel XIII.}\\
\textls[200]{Karte für die isogonischen Linien nach \textsc{Mercators} Projektion.}\end{center}
Mit der Betrachtung der Declinationskarte wollen wir die Betrachtung der Tafeln im Einzelnen beginnen. Wir unterscheiden bei der Declinationskarte Taf. XIII., welche nach \textsc{Mercators} Projection den ganzen Erdgürtel von \(70^0\) nördlicher bis \(70^0\) südlicher Breite umfasst, und Taf. XIV., welche nach stereographischer Projection die nördliche und südliche Polargegend bis zum 65sten Breitengrade darstellt (\S~1). Wir betrachten Taf. XIII. zuerst. Man findet auf dieser Tafel einige isogonische Linien, so weit sie auf die Karte fallen, vollständig, andere unvollständig abgebildet, so weit sie nöthig waren, um den Übergang einer Linie zur andern deutlich zu machen. Jene
\clearpage\SourceLeaf{358}\HistoricalHead{349}{R}{XIII. MERCATOR-KARTE ISOGONISCHER LINIEN.}
\noindent entsprechen folgenden Declinationen
\begin{center}
\(0^0\)\SourceUncertain{,}{.}\ \(10^0\), \(20^0\), \(22^0\,13'\), \(25^0\), \(30^0\), \(40^0\)\SourceUncertain{,}{.}\ \(50^0\), \(60^0\) westlich,\\
\(0^0\)\SourceUncertain{,}{.}\ \ \ \(5^0\), \(10^0\), \(10^0\,15'\), \(12^0\), \(15^0\), \(20^0\), \(30^0\), \(40^0\)\SourceUncertain{,}{.}\ \(50^0\) östlich.
\end{center}
\noindent Diese entsprechen folgenden Declinationen
\begin{center}
\(2^0\) westlich,\\
\(1^0\,14'\), \(2^0\,30'\), \(6^0\), \(7^0\,30'\), \(8^0\,46'{,}5\) östlich.
\end{center}
\noindent Endlich sieht man zwei einzelne Puncte auf der Tafel mit folgenden Declinationen angegeben
\begin{center}
\(2^0\,30'\) westlich,\\
\(5^0\,15'\) östlich.
\end{center}

\bigskip
\begin{center}\textbf{Gegenden, wo die Declination westlich ist.}\end{center}
Die Gegenden, wo die Declination \textls[120]{westlich} ist, erkennt man in dieser Tafel daran, dass die Declination daselbst als \textls[120]{positiv} bezeichnet ist. Man findet zwei von einander getrennte Flächen, wo die Declination westlich ist, eine \textls[120]{grössere} und eine \textls[120]{kleinere}. Die \textls[120]{grössere} liegt zwischen \(264^0\) und \(152^0\) Länge und erstreckt sich der Breite nach über die ganze Tafel von \(70^0\) nördlicher bis \(70^0\) südlicher Breite. Sie umfasst die östlichen Theile von Nord- und Südamerika, Grönland, den atlantischen Ocean, das westliche Europa, ganz Afrika, Arabien und den westlichen Theil von Australien. Im Westen wird sie von der Linie verschwindender Declination begrenzt, welche vom magnetischen Südpol zum Südpol der Erde geht, im Osten von der Linie verschwindender Declination, welche vom Nordpol der Erde kommt und zum magnetischen Nordpol geht. Die \textls[120]{kleinere} Fläche liegt im östlichen Asien und umfasst einen Theil Sibiriens und des angrenzenden Meers. Sie wird umgrenzt von der in sich selbst zurücklaufenden Linie verschwindender Declination, welche nicht durch die Erdpole geht. Diese Grenze übersieht man leicht, weil die Linien verschwindender Declination stärker gezeichnet sind. In jeder Fläche giebt es eine Gegend, wo die Declination sich wenig ändert. In der ersteren Fläche liegt diese Gegend in Afrika (etwa \(13^0\) nördlicher Breite \(4^0\) Länge), in der zweiten in China (etwa \(45^0\) nördlicher Breite \(130^0\) Länge). Diese beiden Gegenden unterscheiden sich dadurch wesentlich von einander, dass in der ersteren ein Kreuzungspunct zweier Linien gleicher westlicher Declination liegt, nämlich zweier Linien, wo die Declination \(+22^0\,13'\) beträgt, in der letzteren dagegen ein Maximum
\clearpage\SourceLeaf{359}\HistoricalHead{350}{L}{ATLAS DES ERDMAGNETISMUS.}
\noindent westlicher Declination von \(2^0\,30'\). Die Gegend um den Kreuzungspunct zerfällt in 4 Abschnitte. Nach NNW und SSO liegen zwei Abschnitte, wo die Declination etwas grösser als \(22^0\,13'\) ist, nach WWS und NNO zwei Abschnitte, wo sie etwas kleiner ist. In China ist rings um den Punct, wo \(2^0\,30'\) westliche Declination statt findet, die Declination etwas kleiner.

\begin{center}\textbf{Gegenden, wo die Declination östlich ist.}\end{center}
Die Gegenden, wo die Declination \textls[120]{östlich} ist, erkennt man in unserer Tafel daran, dass die Declination daselbst als \textls[120]{negativ} bezeichnet ist. Man findet, dass diese Gegend eine einzige zusammenhängende Fläche bildet, die nur auf unsrer Karte scheinbar in zwei Theile zerfällt, weil die in der That an einander grenzenden Länder diesseits und jenseits des 180sten Längengrades von einander gerissen sind, indem diese auf der linken, jene auf der rechten Seite der Karte liegen. Um jedoch den Zusammenhang der Linien gleicher Declination d.\,i. der isogonischen Linien in diesen Grenzgegenden besser zu übersehen, sind die ersten 20 Längengrade am Ende der Tafel wiederholt. Diese Fläche umfasst die ganze Tafel mit Ausnahme der beiden oben betrachteten Flächen, wo die Declination westlich war; sie umschliesst von diesen die kleinere und wird durch die in sich selbst zurücklaufende Linie verschwindender Declination, die nicht durch die Erdpole geht, davon geschieden. Diese Fläche enthält \textls[120]{vier} Gegenden, wo die Declination sich wenig ändert, nämlich bei
\begin{center}
\begin{tabular}{r@{\ }l@{\quad}r@{\ }l@{\quad}c@{\quad}r@{\ }l@{\quad}l}
\(0^0\) & Breite & \(116^0\) & Länge & \(-\) & \(1^0\) & \(14'\) & Declination,\\
\(0^0\) & Breite & \(177^0\) & Länge & \(-\) & \(10^0\) & \(15'\) & Declination,\\
\(15^0\) & S. Breite & \(220^0\) & Länge & \(-\) & \(5^0\) & \(15'\) & Declination,\\
\(6^0\) & N.\,Breite & \(260^0\) & Länge & \(-\) & \(8^0\) & \(46'{,}5\) & Declination.
\end{tabular}
\end{center}
In der ersten, zweiten und vierten liegen Kreuzungspuncte von zwei Linien gleicher Declination, durch welche jede derselben in vier Abschnitte getheilt wird, wo in zweien die Declination etwas grösser, in den beiden andern etwas kleiner als im Kreuzungspuncte ist. In der dritten Gegend liegt ein Punct, wo die östliche Declination ein Minimum ist, nämlich \(-\ 5^0\,15'\), und ringsum grösser wird.
\clearpage\SourceLeaf{360}\HistoricalHead{351}{R}{XIV. STEREOGRAPHISCHE KARTE ISOGONISCHER LINIEN.}
\begin{center}\textls[120]{§ 10.}\quad\textls[120]{Tafel XIV.}\quad\textls[120]{Karte für die isogonischen Linien}\\ \textls[120]{nach stereographischer Projection.}\end{center}
Die nach stereographischer Projection entworfene Karte der Linien gleicher Declination oder der isogonischen Linien stellt die beiden Polargegenden bis zum 65\,sten Breitengrade dar. Man findet die isogonischen Linien hier vollständig von \(10^0\) zu \(10^0\) dargestellt; unvollständig, zur Erläuterung des Übergangs von einer Linie zur andern, die \(5^0\), \(12^0\) und \(15^0\) östlicher Declination entsprechenden Linien. Da diese Polargegenden grossentheils unzugänglich sind\SourceUncertain{,}{.} so hat diese Karte zwar ein geringeres praktisches Interesse als die vorige, indessen ist diese Karte wegen der eigenthümlichen Gestaltung ihrer Linien beachtungswerth. \textls[120]{Zuerst} fällt in die Augen, dass alle diese Linien, sowohl in der nördlichen als auch in der südlichen Polargegend, sich in zwei Puncten schneiden, alle in den nämlichen zwei Puncten. Diese Puncte sind in der nördlichen Polargegend der Nordpol der Erde und der magnetische Südpol, in der südlichen Polargegend der Südpol der Erde und der magnetische Nordpol. Die Declination ist der Winkel, den zwei Ebenen mit einander bilden, die Ebene des \textls[120]{astronomischen} Meridians mit der Ebene des \textls[120]{magnetischen} Meridians. Zieht man um den magnetischen Pol einen sehr kleinen Kreis, so ist der magnetische Meridian in allen Puncten auf ihn normal, oder der magnetische Meridian hat in den verschiedenen Puncten dieses Kreises alle möglichen Lagen. Für den magnetischen Pol ergiebt sich hieraus die Lage des magnetischen Meridians als unbestimmt, oder \textls[120]{jede} durch den Pol gelegte Verticalebene kann hier als \textls[120]{magnetischer} Meridian betrachtet werden. Mit allen diesen Verticalebenen bildet nun die Ebene des \textls[120]{astronomischen} Meridians alle möglichen Declinationen, und die Linien der verschiedensten Declinationen müssen sich also in den magnetischen Polen schneiden. --- Im astronomischen Pole dagegen kann \textls[120]{jede} durch den Pol gelegte Verticalebene als \textls[120]{astronomischer} Meridian gelten, und die Ebene des magnetischen Meridians bildet hier mit allen diesen Verticalebenen alle möglichen Declinationen; es müssen daher auch hier die Linien aller verschiedenen Declinationen sich schneiden.

Jede der beiden Polargegenden zerfällt in zwei Flächen, in der einen ist die Declination überall \textls[120]{westlich}, in der andern \textls[120]{östlich}. Man erkennt sie in unsrer Tafel daran, dass die Declinationen dort als \textls[120]{positiv}, hier als \textls[120]{negativ}
\clearpage\SourceLeaf{361}\HistoricalHead{352}{L}{ATLAS DES ERDMAGNETISMUS.}
\noindent bezeichnet sind. Diese Flächen werden durch die \textls[120]{einzige} Linie verschwindender Declination geschieden\SourceUncertain{.}{,} welche sich in jeder Polargegend findet, und die auf der Karte zwischen dem magnetischen und wahren Pole mit \(\pm\,180^0\), ausserhalb mit \(0^0\) bezeichnet sind. Diese Grenzlinie ist auch daran kenntlich, dass sie stärker ist als die andern und allein durch den wahren Pol hindurchgezogen ist, was, um Raum für die Bezeichnung des Pols zu gewinnen, bei den anderen unterblieben ist.

Bemerkenswerth ist der Unterschied, welcher sich in der Gestaltung dieses Systems von Linien gleicher Declination in der nördlichen und südlichen Polargegend zeigt. In der letzteren ist diese Gestaltung offenbar weit einfacher und nähert sich einem System von Kreisen, welche zwei Puncte gemein haben. In der nördlichen Polargegend weichen diese Linien von der Kreisform weit mehr ab und bilden besonders im nördlichen Sibirien unregelmässige Figuren, was der Vermuthung einige Wahrscheinlichkeit verleihet, dass der Sitz der magnetischen Kräfte in der nördlichen Polargegend der Oberfläche näher als in der südlichen liegen mag.

Die Betrachtung der isogonischen Linien in den Polargegenden stellt recht deutlich vor Augen, dass durch die \textls[120]{willkürliche} Einmischung des \textls[120]{astronomischen} Meridians in die bildliche Darstellung der Richtung der magnetischen Kräfte die der Natur entsprechende Einfachheit der bildlichen Darstellung verloren gehet; denn es erscheint in diesen Karten der astronomische Pol als ein besonders merkwürdiger Punct, ungeachtet in den rein magnetischen Verhältnissen daselbst gar nichts liegt, was dem entspräche\SourceUncertain{.}{·} Denn die Nadel hat am Nordpol die Richtung desjenigen Meridians, welcher durch \(247^0\,51'\) Länge, am Südpol die Richtung desjenigen Meridians, welcher durch \(337^0\,49'\) Länge bestimmt wird. Weit einfacher und der Natur entsprechender würde die bildliche Darstellung von der Richtung der magnetischen Kräfte sein, wenn man statt eines Systems von Linien gleicher Declination die \textls[120]{Richtungslinien der Magnetnadel} selbst verfolgte, welche von einem magnetischen Pol zum andern durch ein System von Puncten des Äquators gingen, oder Linien, welche überall die Richtung der Nadel senkrecht schnitten und gleich Parallelkreisen um die Erde laufend durch ein System von Puncten irgend eines Meridiankreises gingen. Hiervon wird später bei der Betrachtung der beiden ersten Tafeln mehr die Rede sein.
\clearpage\SourceLeaf{362}\HistoricalHead{353}{R}{XV. MERCATOR-KARTE ISOKLINISCHER LINIEN.}\HistoricalFoot{XII.}{45}
\begin{center}\S\ 11.\quad\textls[120]{Tafel XV}.\end{center}
\begin{center}\textls[120]{Karte für die isoklinischen Linien nach \textsc{Mercators} Projection}.\end{center}
Diese Tafel stellt die isoklinischen Linien, welche den von \(10^0\) zu \(10^0\) fortschreitenden Inclinationen entsprechen, so weit sie auf die Karte fallen, vollständig dar, wie auch die \(85^0\) Inclination entsprechende Linie. Wenn auch die Karte der isoklinischen Linien, d.~i. der Linien gleicher Inclination, seltener praktischen Zwecken dienen kann, als die Karte der isogonischen Linien, d.~i. der Linien gleicher Declination, so gewährt doch ihre Betrachtung an sich dadurch grösseres Interesse, dass sie von der Richtung der magnetischen Kräfte ein reineres, einfacheres und naturgetreueres Bild giebt. Befände sich in der Erde ein einziger kleiner, sehr kräftiger Magnet im Mittelpuncte, so würden die isoklinischen Linien auf der Oberfläche lauter Parallelkreise um die Axe jenes Magnets bilden. Es ist interessant zu sehen, wie in der Wirklichkeit die isoklinischen Linien sich jenem Parallelismus nähern oder davon entfernen. Man bemerkt auf unsrer Tafel, dass die isoklinischen Linien sich wirklich nirgends schneiden, so wenig wie jene Parallelkreise. In jenem besonderen Falle würde die Erdoberfläche in zwei Theile zerfallen, wo in dem einen die Magnetnadel überall mit ihrem Nordpol, in dem andern mit ihrem Südpol abwärts neigte, und beide Theile wären durch einen grössten Kreis geschieden, der auf der magnetischen Axe des kleinen Centralmagnets senkrecht stände. --- In dieser Grenzlinie würde die Nadel sich gar nicht neigen. Wirklich sehen wir auf unsrer Karte die Erdfläche in zwei solche Theile zerfallen, die durch eine Linie verschwindender Inclination geschieden sind; auch kommt diese Grenzlinie einem grössten Kreise darin sehr nahe, dass sie den Äquator in zwei fast diametral gegenüber liegenden Puncten schneidet (nahe bei \(8^0\) und \(188^0\) Länge); sie weicht aber von einem grössten Kreise darin sehr ab, dass die beiden Puncte, wo sie sich am weitesten vom Äquator entfernt, einander nicht diametral gegenüber liegen, sondern ungefähr in
\begin{center}\begin{tabular}{r@{\,}r@{\ }l@{\quad}r@{\ }l}
\(14^0\) & \(43'\) & N. Breite & \(52^0\) & Länge,\\
\(15^0\) & \(4'\) & S. Breite & \(320^0\) & Länge.
\end{tabular}\end{center}
\noindent Nördlich von dieser Grenzlinie sieht man auf der Karte die Inclination überall als \textls[120]{positiv}, südlich davon als \textls[120]{negativ} bezeichnet. Jenes bedeutet, dass sich der Nordpol der Nadel, dieses, dass sich der Südpol der Nadel abwärts neige.
\clearpage\SourceLeaf{363}\HistoricalHead{354}{L}{ATLAS DES ERDMAGNETISMUS.}
\begin{center}§ 12.\quad\textbf{\textls[200]{Tafel XVI.}}\quad\textls[200]{Karte für die isoklinischen Linien}\\ \textls[200]{nach stereographischer Projection.}\end{center}
Diese Tafel stellt die isoklinischen Linien dar, welche den von \(5^0\) zu \(5^0\) fortschreitenden Inclinationen entsprechen, und ausserdem die Linie für \(88^0\) in der nördlichen Polargegend. Es giebt blos \textls[120]{einen} Punct auf der ganzen Erde, wo die Neigungsnadel senkrecht steht und ihren Nordpol abwärts kehrt, so wie auch \textls[120]{einen} Punct, wo sie ihren Südpol abwärts kehrt und senkrecht steht. Jenen Punct findet man in unsrer Tafel in der nördlichen Polargegend mit \(+90^0\), diesen in der südlichen Polargegend mit \(-90^0\) bezeichnet. Diese Puncte sind die beiden magnetischen Pole der Erde, jener, der nördliche, ein magnetischer Südpol, dieser, der südliche, ein magnetischer Nordpol. Beide Puncte sind die nämlichen, welche wir § 2. und Taf. XIV. kennen gelernt haben, wie auch die Vergleichung beider Tafeln XIV. und XVI. zeigt.

Nach der Annahme eines einzigen Centralmagnets würden diese Puncte einander diametral gegenüber liegen und die Linien gleicher Neigung Kreise darum bilden. In der Wirklichkeit dagegen wird ein grösster durch jene Puncte gelegter Kreis durch sie in einen grösseren Bogen von \(198^0\,47'\) und einen kleineren von \(161^0\,13'\) getheilt, und die Linien gleicher Neigung entfernen sich besonders in der nördlichen Polargegend von der Kreisform. Wollte man den Bogen, den sie im nördlichen Sibirien bilden, für Kreisbogen nehmen, so würde man den Mittelpunct dieses Kreises etwas nördlich von Sibirien suchen und vielleicht einen zweiten magnetischen Pol daselbst vermuthen. Wie irrig eine solche Annahme oder Vermuthung wäre, zeigt unsere Karte durch die \textls[120]{elliptische} Gestalt der isoklinischen Linien in der nördlichen Polargegend.

\bigskip
\begin{center}§ 13.\quad\textbf{\textls[200]{Tafel XVII.}}\\ \textls[200]{Karte für die isodynamischen Linien nach \textsc{Mercators} Projection.}\end{center}
In dieser Tafel der isodynamischen Linien, d.\,i. der Linien gleicher Intensität, ist die Grösse der magnetischen Kraft durch eine Zahl nach der bisher üblichen willkührlichen Einheit angegeben, wonach die Intensität in London \(=1{,}372\) sein soll. Nur sind alle Zahlen zur Vermeidung von Brüchen mit 1000 multiplicirt worden. § 5 ist der Reductionsfactor zur Verwandlung aller
\clearpage\SourceLeaf{364}\HistoricalHead{355}{R}{XVI. ISOKLINISCHE LINIEN.\quad XVII. ISODYNAMISCHE LINIEN.}\HistoricalFoot{}{45*}
\noindent dieser Angaben in Angaben nach der absoluten in der \textit{Intensitas vis magneticae} festgesetzten Einheit gegeben worden, nämlich 0,0034941.

Diese Karte stellt die ganze Intensität, d. i. die Intensität nach der Richtung der Neigungsnadel dar, und muss von der nachher zu betrachtenden Tafel XI. wohl unterschieden werden\SourceUncertain{.}{,} welche ein System von Linien gleicher horizontaler Intensität giebt. Man findet die isodynamischen Linien für alle von 100 zu 100 (nach obiger Einheit) fortschreitenden Intensitäten, ausserdem für die Intensitäten 825, 850, 950, 1044,4, 1650, unvollständig auch die für die Intensitäten 1055 und 1675; endlich drei einzelne Puncte mit folgenden Intensitäten: 809,4; 929,6; 1763,1.

Im Allgemeinen findet man in dieser Karte immer zwei ganz getrennte Linien für den nämlichen Werth der Intensität, deren jede in sich selbst zurückläuft, wovon die eine ganz oder grossentheils nördlich vom Äquator liegt, die andere ganz oder grossentheils südlich davon. Z. B. sieht man eine Linie, für welche die Intensität mit 1500 angegeben ist, ganz nördlich vom Äquator liegen, dem sie bei \(280^0\) Länge auf etwa \(24^0\) sich nähert, während sie sich bei \(12^0\) Länge fast \(66^0\) davon entfernt. Die andere Linie, für welche die Intensität ebenfalls mit 1500 angegeben ist, sehen wir ganz südlich vom Äquator fallen, dem sie sich bei \(135^0\) Länge etwa auf \(26^0\) nähert, bei \(350^0\) Länge aber etwa \(68^0\) sich davon entfernend. Dasselbe finden wir bei den Linien bestätigt, für welche die Intensität mit 1400, 1300, 1200 und 1100 angegeben ist. Die beiden Linien für 1100 sieht man an zwei Stellen einander sehr nahe kommen, nämlich bei \(110^0\) und \(250^0\) Länge, und die beiden Linien für 1055 stossen etwa bei \(7^0\) S. Breite und \(252^0\) Länge in einen Punct zusammen und bilden so die Figur einer 8. Von dieser Curve ist nur ein kleiner Theil (die Kreuzungsstelle) in der Karte dargestellt; doch kann man die fehlenden Theile leicht ergänzen, weil sie zwischen den Linien für 1100 und 1044,4 eingeschlossen sind und der letzteren sehr nahe liegen. Die obere Schleife der 8 wird von den beiden nördlichen, die untere von den beiden südlichen Ästen gebildet. Das Ganze gleicht einem Faden, der zweimal um einen Cylinder gewunden und mit den Enden zusammengebunden ist. Bisher wurde die Erdoberfläche durch zwei gleicher Intensität entsprechende Linien in drei Theile zerfällt, in einen nördlichen und südlichen, wo die Intensität grösser war, und in eine mittlere Zone, wo sie kleiner war. Von nun an vereinigen sich jene
\clearpage\SourceLeaf{365}\HistoricalHead{356}{L}{ATLAS DES ERDMAGNETISMUS.}
\noindent beiden Theile, indem der dritte aufhört, eine volle Zone rings um die Erde zu bilden. Jede isodynamische Linie für eine Intensität, welche kleiner als 1055 und grösser als 1044,4 ist, bildet eine einzige geschlossene Linie. Der umschlossene Raum wird aber bei \(110^0\) immer schmaler, bis endlich auch hier (in \(6^0\) N. Breite \(111^0\) Länge) die beiden Grenzen zusammenstossen und die ganze Linie die Form einer liegenden \(\infty\) annimmt. Von nun an bleiben von der mittleren Zone kleinerer Intensitäten blos zwei Inseln übrig, von denen aber bald die eine verschwindet für die Intensität 929,6 (in \(5^0\,9'\) N. Breite \(178^0\,27'\) Länge). Die andere verschwindet in \(18^0\,27'\) S. Breite \(350^0\,12'\) Länge, wenn man zur Intensität 809,4 herabgeht. Diess ist die \textls[120]{kleinste Intensität}, welche auf der ganzen Erde vorkommt. Dieser Punct liegt nahe bei St. Helena. --- Wir haben bisher die isodynamischen Linien für 1500 und kleinere Intensitäten betrachtet. Für grössere Intensitäten fallen diese Linien nicht mehr ganz auf unsere Karte, mit Ausnahme einer Linie für 1750 nördlich vom Äquator, die in engem Umkreise in sich selbst zurückläuft. In der umschlossenen Fläche ist ein Punct, wo die Intensität 1763,1 beträgt, d. i. mehr als in allen Puncten ringsherum. Diess ist also ein Maximum-Werth der Intensität, welcher in \(54^0\,32'\) N. Breite \(261^0\,27'\) Länge liegt.

\bigskip\Needspace{6\baselineskip}
\begin{center}§ 14.\quad \textls[120]{Tafel XVIII.}\quad \textls[120]{Karte für die isodynamischen Linien}\\ \textls[120]{nach stereographischer Projection.}\end{center}
Man sieht in dieser Karte in der nördlichen Polargegend die isodynamischen Linien für die von 50 zu 50 (nach der hier gebrauchten Einheit) fortschreitenden Intensitäten, und ausserdem die Linien für folgende Intensitäten:
\begin{center}1675, 1688,3, 1690, 1720;\end{center}
\noindent in der südlichen Polargegend die isodynamischen Linien für die von 100 zu 100 fortschreitenden Intensitäten und ausserdem die Linie für 2250.

Die letzte von diesen Linien, für die Intensität 2250, liegt ganz auf unserer Karte, in der südlichen Polargegend, und umschliesst einen Punct, wo die Intensität 2260,5 ist, d. i. grösser als in allen Puncten ringsherum und überhaupt auf der ganzen Erde. Dieser Maximum-Werth der Intensität ist auf der Karte bei
\begin{center}\(70^0\,9'\) S. Breite \(160^0\,26'\) Länge\end{center}
\clearpage\SourceLeaf{366}\HistoricalHead{357}{R}{XVIII. ISODYNAMISCHE LINIEN.\quad V. LINIEN GLEICHER N. INTENSITÄT.}
\noindent angegeben. In der nördlichen Polargegend ist die Gestalt der isodynamischen Linien weniger einfach. Die Linien für \SourceUncertain{1500,}{1500.} 1550, 1600, 1650 und 1675 Intensität bilden hier in sich selbst zurücklaufende Linien\SourceUncertain{,}{.} welche grossentheils ausserhalb unsrer Tafel fallen. Der von ihnen umschlossene Raum, in welchem die Intensität grösser als in der Grenzlinie ist, verengert sich für den letzten Werth in \(160^0\) Länge; für den Werth 1688,3 stossen die Grenzlinien von beiden Seiten in einen Punct zusammen, und es bleiben dann von dem früher umschlossenen Raume grösserer Intensitäten zwei getrennte Inseln übrig, deren eine ganz auf unsrer Tafel liegt, die andere aber, grossentheils ausserhalb, bei der vorigen Tafel betrachtet worden ist. Für den Werth 1691,8 verschwindet die erstere in \(71^0\,21'\) N. Breite \(119^0\,57'\) Länge.

\bigskip
\begin{center}\textls[120]{\S\ 15.\quad Tafel V.\quad Karte für die Linien}\\
\textls[120]{gleicher nördlicher Intensität} \(X\) \textls[120]{nach \textsc{Mercators} Projection.}\end{center}

Die bisher betrachteten Karten der isogonischen, isoklinischen und isodynamischen Linien sind nach der von Herrn Hofrath \textsc{Gauss} gegebenen Theorie des Erdmagnetismus (in den Resultaten aus den Beobachtungen des magnetischen Vereins im Jahre 1838[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Werke V, S. 119 ff.]}\endgroup]) entworfen worden. Diese Karten sind die einzigen, die man auch früher, ehe man den Leitfaden den Theorie besass, unmittelbar nach der Erfahrung zu entwerfen versucht hat, wobei freilich wegen Unvollkommenheit und Mangelhaftigkeit der Beobachtungen mannigfaltige Willkührlichkeiten nicht vermieden werden konnten. Man sehe die Vergleichung dieser Karten mit den unsrigen unten \S~42. Hier möge nur darauf aufmerksam gemacht werden, dass man ohne den Leitfaden der Theorie keine andere Karte, als die genannten, zu entwerfen versucht hat, und dass alle übrigen Karten, die hier nach dem Leitfaden der Theorie entworfen sind, hier zum erstenmal erscheinen. Der Grund davon liegt nicht darin, dass jene Karten für praktisch wichtiger gehalten wurden, weil dieser Grund blos von der Declinationskarte gelten würde, sondern darin, dass man nur bei jenen Karten die unmittelbaren Beobachtungen benutzen konnte; denn alle Beobachtungen bestanden in Declinations-, Inclinations- und Intensitäts-Beobachtungen. Wenn nun dennoch bei der Ausführung jener Karten grosse Willkühr nicht zu ver-
\clearpage\SourceLeaf{367}\HistoricalHead{358}{L}{ATLAS DES ERDMAGNETISMUS.}
\noindent meiden war, so leuchtete ein, dass bei andern Karten fast gar kein sicherer Anhalt vorhanden wäre (wodurch sie Vertrauen und Werth verloren); denn es hätten bei allen andern Karten nur solche Orte, wo alle \textls[120]{drei} Elemente beobachtet sind, deren es verhältnissmässig noch wenige gibt, benutzt werden können. Anders verhält es sich aber, wenn man der Leitung der \textls[120]{Theorie} folgt. Die Resultate, welche durch Vermittelung der Theorie aus der Erfahrung gewonnen werden, sind so allgemein, dass sie in alle Formen gegossen werden können und in allen Formen gleichen Werth besitzen und gleiches Vertrauen verdienen. Die Theorie befreiet daher von jenen engen Schranken und gestattet, diejenigen Formen der Darstellung aufzusuchen und in Ausführung zu bringen, welche der Sache und unsern Zwecken am gemässesten sind. Diess ist in den folgenden Karten geschehen. Schon der Analogie nach, wie andere Naturkräfte betrachtet und behandelt zu werden pflegen, liesse sich erwarten, dass sich die erdmagnetischen Kräfte an der Erdoberfläche am einfachsten betrachten lassen, wenn man sie in jedem Puncte nach den drei Dimensionen des Raums zerlegt, nämlich \textls[120]{zuerst} die ganze Kraft in eine verticale und horizontale, \textls[120]{sodann} die horizontale Kraft in eine nördliche (oder südliche) und in eine westliche (oder östliche). Diess wird durch die Theorie vollkommen gerechtfertigt, welche beweist, dass der gewöhnliche Ausdruck der magnetischen Kraft durch die drei Elemente: ganze Intensität, Inclination und Declination unmittelbar für tiefere Forschungen nicht geeignet ist, sondern dazu in die andere Form übersetzt werden muss. Von den durch jene Zerlegung erhaltenen Kräften aber weist die Theorie einen so einfachen Zusammenhang derselben unter sich und eine so einfache Art der Abhängigkeit von einer einzigen Function (des \textls[120]{Potentials}) nach, dass sie darum weit mehr geeignet sind, zur Grundlage der Theorie zu dienen. Von diesen Kräften geben nun die folgenden Karten eine bildliche Darstellung.

Zunächst betrachten wir Tafel V. für die Linien gleicher nördlicher (oder südlicher) Intensität, welche kurz mit \(X\) bezeichnet wird. Sie stellt den Erdgürtel von \(70^0\) nördlicher bis \(70^0\) südlicher Breite nach \textsc{Mercators} Projection dar. In den beiden Tafeln für die ganze Intensität wurde blos die Grösse der Kräfte verglichen, ihre Richtung gar nicht berücksichtigt. In den nun zu betrachtenden Karten von den drei rechtwinkligen Componenten der magnetischen Kräfte müssen ausser der Intensität die beiden entgegengesetzten
\clearpage\SourceLeaf{368}\HistoricalHead{359}{R}{V. MERCATOR-KARTE DER LINIEN GLEICHER N. INTENSITÄT.}
\noindent Richtungen, welche bei jeder Componente vorkommen können, z. B. bei der ersten \(X\) die nördliche und südliche Richtung, unterschieden werden. Für die nördliche Richtung wenn \(X\) den Nordpol der Nadel nach Norden zieht) wird \(X\) als \textls[120]{positiv}, für die südliche Richtung als \textls[120]{negativ} bezeichnet. Hiernach findet sich, dass auf unsrer Taf. V, d. i. zwischen \(70^0\) nördlicher und \(70^0\) südlicher Breite, \(X\) überall positiv ist, wie folgendes Verzeichniss der Linien gleicher Werthe von \(X\) beweist, die auf der Tafel dargestellt sind. Es sind alle Linien vollständig gezeichnet für alle um 100 differirende Werthe, von \(X=+100\) bis \(X=+1000\) und für \(X=+963\)\quad Ausserdem sind unvollständig gezeichnet, zur Verdeutlichung der Übergänge, die Linien für \(X=+495\), \(X=+725\), \(X=+816,9\), \(X=+980\) und \(X=+1030\).

Die grössten Werthe von \(X\) sieht man in der Nähe des Äquators und sie nehmen nach beiden Polen zu ab (bei der ganzen Intensität war es umgekehrt). Man findet daher auch hier meist doppelte Linien für denselben Werth von \(X\), die eine nördlich, die andere südlich vom Äquator. Z. B. findet man für \(X=+700\) eine Linie nördlich vom Äquator, dem sie sich bei \(330^0\) Länge auf \(22^0\,30'\) nähert, während sie sich in \(60^0\) Länge über \(49^0\) davon entfernt; eine zweite südlich vom Äquator, dem sie sich bei \(33^0\) Länge auf \(8^0\) nähert, während sie zwischen \(330^0\) und \(340^0\) Länge über den 70sten Breitengrad hinausgeht. Dasselbe findet man auch für \(X=+800\), nur dass die beiden Linien, welche diesem Werth von \(X\) entsprechen, in \(357^0\) Länge einander sehr nahe kommen. Für \(X=+816,9\) stossen beide Linien bei \(6^0\) N. Breite \(357^0\) Länge in einem Puncte zusammen und bilden die Figur einer 8 (von der in der Karte die Kreuzungsstelle dargestellt ist). Bisher hatten die beiden Linien gleicher Werthe von \(X\) die Karte in drei Theile getheilt, in einen nördlichen und südlichen Theil von geringerer nördlicher Intensität und in eine mittlere Zone von grösserer nördlicher Intensität. Von nun an vereinigen sich die beiden ersten Theile an der oben bezeichneten Kreuzungsstelle. Betrachtet man z. B. die Linie für \(X=+900\) (welche nur einfach vorhanden ist), so sieht man, dass sie einen Raum grösserer Intensitäten nahe am Äquator umschliesst, der nicht mehr die ganze Erde umschliesst, sondern von \(321^0\) durch \(0^0\) bis \(27^0\) Länge eine Lücke lässt. Für wachsende \(X\) verengert sich dieser Raum bei \(160^0\) Länge und für \(X=+963\) stossen entgegengesetzte Theile der Begrenzungslinie bei \(15^0\) S. Breite \(160^0\) Länge in einem
\clearpage\SourceLeaf{369}\HistoricalHead{360}{L}{ATLAS DES ERDMAGNETISMUS.}
\noindent Punct zusammen, so dass die Figur einer liegenden \(\infty\) gebildet wird, die in der Karte vollständig gezeichnet ist. Von nun an bleiben von der mittleren Zone grösserer Intensitäten blos zwei Inseln übrig, deren eine für \(X=+1050{,}6\) bei \(12^0\) N. Breite \(104^0\) Länge, die andere für \(X=+1056{,}2\) bei \(1^0\) N. Breite \(255^0\) Länge verschwindet. In diesem letzten Puncte findet sich also die grösste nördliche Intensität auf der ganzen Erde.

In der bisherigen Beschreibung der vorliegenden Tafel V. fällt eine grosse Ähnlichkeit mit der § 13 gegebenen Beschreibung der Tafel XVII. der isodynamischen Linien auf, nur mit dem Unterschiede, dass in den Gegenden, wo dort Kreuzungspuncte, hier Minimum-Werthe, wo aber hier Kreuzungspuncte, dort Maximum-Werthe gefunden werden; doch steht die Lage jener Puncte mit diesen in keinem nothwendigen Zusammenhange und stimmt keineswegs genau überein.

Merkwürdig ist die Gestalt der Linien gleicher Werthe von \(X\) unter der Südspitze von Afrika, wo \(X\) schon \(33^0\) vom Äquator so abgenommen hat, dass sie blos \(+500\) beträgt, während \(X\) denselben Werth bei derselben Länge (etwa \(40^0\)) auch noch \(70^0\) vom Äquator besitzt. In der von der Linie für \(X=+500\) dort gebildeten Bucht ändert sich der Werth von \(X\) nur sehr wenig.

\bigskip\Needspace{6\baselineskip}
\begin{center}§ 16.\quad \textls[120]{Tafel VI.}\quad \textls[120]{Karte für die Linien gleicher nördlicher}\\ \textls[120]{Intensität} \(X\) \textls[120]{nach stereographischer Projection.}\end{center}

In den beiden Polargegenden, welche diese Karte nach stereographischer Projection bis zum 65\,sten Breitengrade vorstellt, wollen wir unsere Aufmerksamkeit zuerst auf die beiden astronomischen und magnetischen Pole richten. Da in den magnetischen Polen die horizontale Intensität verschwindet (§ 2), so verschwindet auch die nördliche Intensität \(X\), d.~i. die Linie für \(X=0\) geht durch die magnetischen Pole. Unsre Karte bestätigt diess, wenn man diese Pole aufsucht in
\begin{center}\(73^0\,35'\) N. Breite \(264^0\,21'\) Länge,\\ \(72^0\,35'\) S. Breite \(152^0\,30'\) Länge.\end{center}
\noindent Dieselbe Linie muss aber auch durch den astronomischen Pol gehen, weil dieser Punct demjenigen Meridian angehörend betrachtet werden kann, auf welchem die Magnetnadel dort senkrecht steht, wo dann die Intensität \(X\) in
\clearpage\SourceLeaf{370}\HistoricalHead{361}{R}{VI. STEREOGRAPHISCHE KARTE DER LINIEN GLEICHER N. INTENSITÄT.}\HistoricalFoot{XII.}{46}
\noindent der Richtung dieses Meridians Null ist. Wirklich sieht man auf der Karte die Linien für \(X=0\) sowohl in der nördlichen als südlichen Polargegend durch den astronomischen Pol gehen. Dieser Punct kann aber auch demjenigen Meridian angehörend betrachtet werden, welcher mit der Richtung der Magnetnadel zusammenfällt, wo dann die Intensität \(X\) in der Richtung dieses Meridians der ganzen horizontalen Intensität in diesem Puncte gleichkommt, d. i. im Nordpol \(=118{,}7\), im Südpol \(=453{,}0\). Man übersieht hiernach leicht, dass durch jenen Punct alle Linien für \(X<+118{,}7\) und \(X>-118{,}7\), durch diesen Punct alle Linien für \(X<+453\) und \(X>-453\) gehen müssen, wenn man beachtet, dass nördlich und südlich auf entgegengesetzten Seiten des Poles ihre Bedeutung wechselt und daher die Intensität \(X\) in einer durch den Pol gehenden Linie, welche diesseits nördlich oder positiv hiess, jenseits als südlich oder negativ bezeichnet wird, und umgekehrt. Es ergiebt sich hieraus von selbst, dass in beiden Polargegenden Flächen vorkommen, wo die Intensität \(X\) südlich oder negativ ist, was in der vorigen Tafel zwischen \(70^0\) nördlicher und südlicher Breite nicht der Fall war, wo die Intensität überall nördlich oder positiv gefunden wurde. Hiernach sind nun auf unsrer Tafel die Linien für positive und negative Werthe von \(X\) in der nördlichen Polargegend für die von 50 zu 50 fortschreitenden Werthe mit Ausnahme der Werthe \(+250\) und \(+350\), in der südlichen Polargegend für die von 100 zu 100 fortschreitenden Werthe und ausserdem für den Werth \(+650\) gezeichnet worden. Die Linie für \(X=0\) läuft in sich selbst zurück und umschliesst die Fläche der südlichen oder negativen Werthe von \(X\). In dieser Fläche giebt es einen Punct, wo der Werth von \(X\) ein Minimum oder die südliche Intensität ein Maximum ist. Man bemerkt, dass dieser Punct nicht in der Mitte der Fläche, sondern am Rande, nämlich in dem Pole selbst liegt.

\bigskip\bigskip
\begin{center}\textls[120]{§ 17.\quad Tafel VII.\quad Karte für die Linien gleicher westlicher}\\
\textls[120]{Intensität \(Y\) nach \textsc{Mercators} Projection.}\end{center}

Auf dieser Tafel sind die Linien zwischen \(70^0\) nördlicher und südlicher Breite für positive und negative Werthe von \(Y\) und zwar für die von 50 zu 50 fortschreitenden Werthe und ausserdem theilweise, zur bessern Übersicht der Übergänge, für folgende Werthe von \(Y\):
\clearpage\SourceLeaf{371}\HistoricalHead{362}{L}{ATLAS DES ERDMAGNETISMUS.}
\[
+287{,}9;\quad-19{,}0;\quad-75{,}0;\quad-160{,}9;\quad-166{,}4
\]
\noindent dargestellt worden.

Gleich beim ersten Blicke fällt eine grosse Ähnlichkeit in vielen Beziehungen zwischen dieser Tafel und Taf. XIII. für die isogonischen Linien in die Augen, wenn auch bei aufmerksamerer Betrachtung sehr wesentliche Verschiedenheiten sich ergeben. Beide Karten haben \textls[120]{erstens} drei Linien ganz gemein, weil die Linien verschwindender Declination auch Linien verschwindender westlicher Intensität sind (§ 7), wodurch vorliegende Tafel in dieselben Unterabteilungen wie jene zerfällt (§ 9), nämlich in zwei Unterabtheilungen, wo die Intensität \(Y\) westlich oder positiv ist, und in eine, wo sie östlich oder negativ ist. \textls[120]{Ferner} überall, wo die Declination gering ist, weichen die Linien für gleiche Werthe von \(Y\) von den isogonischen Linien sehr wenig ab. Im Allgemeinen gilt dies von den Gegenden nahe am Äquator, wo nur in Africa die Declination auf \(22^0\) steigt und darum dort auch die Gestalt beider Liniensysteme beträchtlich abweicht. Entfernter vom Äquator ist fast in ganz Asien die Declination gering, und man bemerkt daher dort eine sehr grosse Ähnlichkeit zwischen beiden Tafeln, besonders in der Nähe der in sich selbst zurücklaufenden Linie verschwindender Declination im östlichen Asien. Mit Ausnahme dieser Gegend nimmt die Ähnlichkeit beider Tafeln mit der Entfernung vom Äquator ab, und man kann im voraus erwarten, dass in den Polargegenden gar nichts von einer solchen Ähnlichkeit wahrgenommen wird. ---

Wir bemerken noch ein Haupt-Maximum und Haupt-Minimum und ein Neben-Maximum und zwei Neben-Minima, so wie vier Kreuzungspuncte auf dieser Karte, nämlich
\begin{center}
\begin{tabular}{@{}l@{\quad}c@{\,}r@{\quad}c@{\quad}r@{\ }l@{\quad}r@{\ }l@{}}
Haupt-Maximum & \(+\) & 339,7 & in & \(5^0\) & N.\,Breite & \(10^0\) & Länge \\
Haupt-Minimum & \(-\) & 224,5 & » & \(41^0\) & N.\,Breite & \(215^0\) & Länge \\
Neben-Maximum & \(+\) & 33,7 & » & \(41^0\) & N.\,Breite & \(131^0\) & Länge \\
Neben-Minimum 1. & \(-\) & 90,8 & » & \(15^0\) & S.\,Breite & \(220^0\) & Länge \\
Neben-Minimum 2. & \(-\) & 87,5 & » & \(30^0\) & N.\,Breite & \(81^0\) & Länge \\[1.5ex]
Kreuzungspunct 1. & \(+\) & 287,9 & in & \(34^0\) & S.\,Breite & \(26^0\) & Länge \\
Kreuzungspunct 2. & \(-\) & 19,0 & » & \(1^0\) & N.\,Breite & \(118^0\) & Länge \\
Kreuzungspunct 3. & \(-\) & 160,9 & » & \(9^0\) & N.\,Breite & \(256^0\) & Länge \\
Kreuzungspunct 4. & \(-\) & 166,4 & » & \(4^0\) & N.\,Breite & \(182^0\) & Länge.
\end{tabular}
\end{center}
\clearpage\SourceLeaf{372}\HistoricalHead{363}{R}{VII. VIII. LINIEN GLEICHER WESTLICHER INTENSITÄT.}\HistoricalFoot{}{46*}
\begin{center}\textls[120]{\S~18.\quad Tafel VIII.\quad \SourceUncertain{[}{.}Karte] für die Linien gleicher westlicher}\\ \textls[120]{Intensität \(Y\) nach stereographischer Projection.}\end{center}

Auf dieser Tafel sind in beiden Polargegenden die Linien für positive und negative Werthe von \(Y\) für die von 50 zu 50 fortschreitenden Werthe und ausserdem in der nördlichen zur Verdeutlichung der Übergänge die Linien für folgende Werthe von \(Y\) dargestellt worden:
\[
+175;\quad\pm110;\quad\pm106{,}5;\quad\pm60;\quad\pm53{,}3.
\]

Diese Tafel stimmt mit Tafel XIV. für die isogonischen Linien blos darin überein, dass durch jede Polargegend eine Linie verschwindender Declination und verschwindender westlicher Intensität geht, welche gleich sind. Diese Linie begrenzt hier, ähnlich wie dort, die Gegenden westlicher (positiver und östlicher (negativer) Intensitäten. Auch schneiden sich in dieser Tafel im wahren Pole mehrere Linien, aber nicht alle, wie Taf. XIV., sondern nur diejenigen, für welche die Werthe von \(X\) den Werthen von \(Y\) in den auf Taf. VI. sich schneidenden Linien gleich sind. Sehr verschieden ist die nördliche und südliche Polargegend auf dieser Karte: diese wird von einem sehr regelmässigen, jene von einem sehr unregelmässigen Liniensysteme bedeckt. Auffallend ist besonders der Unterschied, dass in der südlichen Polargegend die grössern östlichen und westlichen Intensitäten vom wahren Pole unter rechtem Winkel gegen die 0 Linie sich verbreiten, beide Maxima aber in dem Pol zusammenfallen; in der nördlichen Polargegend fallen diese Maxima nicht im Pole zusammen, sondern in grosser Entfernung vom Pole ausserhalb unsrer Tafel, und wir haben ihre Lage bei der Betrachtung der vorigen Taf. VII. kennen gelernt. --- In der nördlichen Polargegend sind noch zwei Kreuzungspuncte zu erwähnen, nähmlich
\begin{align*}
Y&=-\phantom{1}\phantom{0}53{,}3\ \text{ in }\ 77^0\ \text{N. Breite}\ \ \phantom{1}94^0\ \text{Länge,}\\
Y&=-106{,}5\ \text{ in }\ 84^0\ \text{N. Breite}\ \ 181^0\ \text{Länge.}
\end{align*}

\bigskip
\begin{center}\textls[120]{\S~19.\quad Tafel XI.\quad Karte für die Linien gleicher horizontaler}\\ \textls[120]{Intensität nach \textsc{Mercators} Projection.}\end{center}

Ehe zu der Karte der letzten der drei rechtwinkligen Componenten übergegangen wird, nämlich zu der Karte für die Linien gleicher verticaler Inten-
\clearpage\SourceLeaf{373}\HistoricalHead{364}{L}{ATLAS DES ERDMAGNETISMUS.}
\noindent sität, mögen hier erst einige Betrachtungen über die Karte für die Linien gleicher horizontaler Intensität eingeschaltet werden, wegen ihrer näheren Beziehungen zu den vorhergehenden Karten, welche auch Linien gleicher horizontaler Intensität, aber gesondert nach nördlicher und westlicher Richtung darstellten.

Tafel XI. für die Linien gleicher horizontaler Intensität von \(70^0\) nördlicher bis \(70^0\) südlicher Breite nach \textsc{Mercators} Projection ist der entsprechenden Taf. V. für die Linien gleicher nördlicher Intensität in vielen Beziehungen so ähnlich, dass die Beschreibung dieser (\S~15) grossentheils auch auf jene passt. Daher bedarf es hier nur weniger ergänzender Bemerkungen. \textls[120]{Erstens}, so ähnlich beide Karten sind, so haben sie doch weder eine Linie noch einen Punct mit einander gemein, insbesondere liegen zwar die Maxima und Kreuzungspuncte auf beiden Karten sehr nahe, aber fallen doch nicht zusammen. \textls[120]{Zweitens}, wie in Taf. V. die Lage der Maxima und Kreuzungspuncte der Lage der Kreuzungspuncte und Minima in Taf. XVIII. für die isodynamischen Linien entsprach, so lässt sich nun etwas Ähnliches erwarten, wenn man Taf. XI. und XVIII. vergleicht, was durch folgende Zusammenstellung der Lage dieser Puncte in allen drei Karten bestätigt wird.

\begin{center}
\begin{tabular}{l|r|r|lr}
 & \multicolumn{1}{c|}{\footnotesize Breite} & \multicolumn{1}{c|}{\footnotesize Länge} & & \\
\hline\hline
Ganze Intensität & \(+\;\;5^0\) & \(178^0\) & Minimum 1\ \ .\ .\ . & \(929{,}6\phantom{5}\) \\
Horizont. Intens. & \(-13^0\) & \(155^0\) & Kreuzungspunct\ \ . & \(975{,}25\) \\
Nördl. Intensität & \(-15^0\) & \(160^0\) & Kreuzungspunct & \(+\,963{,}0\phantom{5}\) \\
\hline
Ganze Intensität & \(-18^0\) & \(350^0\) & Minimum 2\ \ .\ .\ . & \(809{,}4\phantom{5}\) \\
Horizont. Intens. & \(+\;\;2^0\) & \(345^0\) & Kreuzungspunct\ \ . & \(869{,}6\phantom{5}\) \\
Nördl. Intensität & \(+\;\;6^0\) & \(357^0\) & Kreuzungspunct & \(+\,816{,}9\phantom{5}\) \\
\hline
Ganze Intensität & \(-\;\;7^0\) & \(252^0\) & Kreuzungspunct & \(1055{,}0\phantom{5}\) \\
Horizont. Intens. & \(+\;\;1^0\) & \(257^0\) & Maximum\ .\ .\ . & \(+\,1068{,}3\phantom{5}\) \\
Nördl. Intensität & \(+\;\;1^0\) & \(255^0\) & Maximum\ .\ .\ . & \(+\,1056{,}2\phantom{5}\) \\
\hline
Ganze Intensität & \(+\;\;6^0\) & \(111^0\) & Kreuzungsp.\ 2\ . & \(1044{,}4\phantom{5}\) \\
Horizont. Intens. & \(+13^0\) & \(103^0\) & Maximum\ .\ .\ .\ . & \(1051{,}25\) \\
Nördl. Intensität & \(+12^0\) & \(104^0\) & Maximum\ .\ .\ . & \(+\,1050{,}6\phantom{5}\) \\
\end{tabular}
\end{center}

Endlich \textls[120]{drittens} ist noch hervorzuheben, dass in Taf. XI. der horizontalen
\clearpage\SourceLeaf{374}\HistoricalHead{365}{R}{XI. XII. LINIEN GLEICHER HORIZONTALER INTENSITÄT.}
\noindent Intensität noch ein Maximum, ein Minimum und zwei Kreuzungspuncte sich finden, welche in den beiden andern Tafeln fehlen, nämlich ein
\begin{center}\begin{tabular}{@{}l@{\quad}l@{\quad}l@{\ }r@{\ }l@{\ }r@{\ }l@{}}
Maximum\ .\ .\ .\ .\ . & 993 & in & \(23^0\) & S. Breite & \(188^0\) & Länge\\
Minimum\ .\ .\ .\ .\ . & 560 & in & \(36^0\) & S. Breite & \(48^0\) & Länge\\
Kreuzungspunct 1. & 987,8 & in & \(17^0\) & S. Breite & \(207^0\) & Länge\\
Kreuzungspunct 2. & 581,5 & in & \(48^0\) & S. Breite & \(69^0\) & Länge.
\end{tabular}\end{center}

\bigskip
\begin{center}\S~20.\quad\textls[120]{Tafel XII.}\quad\textls[120]{Karte für die Linien gleicher horizontaler Intensität nach stereographischer Projection.}\end{center}

Ganz anders als mit dem in voriger Karte dargestellten Erdgürtel von \(70^0\) nördlicher bis \(70^0\) südlicher Breite verhält es sich mit den auf vorliegender Karte bis zum 65sten Breitengrade dargestellten Polargegenden. Hier zeigen die Linien gleicher horizontaler Intensität mit den Linien gleicher nördlicher Intensität gar keine Ähnlichkeit. In letzterer Karte schnitten sich fast alle Linien im astronomischen Pole, in der vorliegenden Karte findet nicht allein keine Schneidung im Pole, sondern überhaupt nirgends statt. Dort gab es eine in sich selbst zurücklaufende Linie, wo die nördliche Intensität Null war, und welche die Fläche der südlichen Intensitäten umschloss, hier giebt es in jeder Polargegend nur einen Punct, wo die horizontale Intensität Null ist, und dieser Punct ist in der nördlichen Polargegend der magnetische Südpol, in der südlichen Polargegend der magnetische Nordpol. Negative Intensitäten kommen hier gar nicht vor, weil blos die Grösse und nicht die Richtung der Kraft hier in Betracht kommt. --- Man findet auf der Karte alle Linien, in denen der Werth der horizontalen Intensität von 100 zu 100 fortschreitet.

\bigskip
\begin{center}\S~21.\quad\textls[120]{Tafel IX.}\quad\textls[120]{Karte für die Linien gleicher verticaler Intensität} \(Z\) \textls[120]{nach} \textsc{Mercators} \textls[120]{Projection.}\end{center}

Diese Tafel enthält die Linien gleicher verticaler Intensität \(Z\) von \(70^0\) nördlicher bis \(70^0\) südlicher Breite nach \textsc{Mercators} Projection. Die Werthe von \(Z\), für welche auf unsrer Karte die Linien gezogen sind, schreiten von \(-2200\) bis \(+1600\) von 200 zu 200 Einheiten fort. Ausserdem sind noch die Linien für \(+1700\) und \(+1730\) angegeben, so wie der Punct, in welchem
\clearpage\SourceLeaf{375}\HistoricalHead{366}{L}{ATLAS DES ERDMAGNETISMUS.}
\noindent die positiven Werthe von \(Z\) ihr Maximum erreichen. Das positive Vorzeichen deutet an, dass der verticale Theil des Erdmagnetismus den Nordpol der Magnetnadel, das negative, dass er den Südpol derselben nach unten zieht. In der Linie, für welche \(Z=0\), ist die Richtung der magnetischen Kraft horizontal. Diese Linie fällt mit derjenigen, wo die Inclination Null ist (auf Taf. XV.), ganz zusammen, und man wird überhaupt eine grosse Ähnlichkeit zwischen dem mittleren Theile unserer Karte, dem ohne Rücksicht auf das Zeichen kleine Werthe von \(Z\) entsprechen, und dem correspondirenden Theile der Inclinationskarte (Taf. XV.) finden. Mit der Entfernung von der Linie, für welche \(Z=0\) ist, wird diese Ähnlichkeit nach und nach geringer und verliert sich zuletzt ganz; dafür tritt eine Ähnlichkeit mit den Linien für gleiche Werthe der ganzen Intensität hervor, die sowohl in der Lage des Puncts, wo ein Maximumwerth Statt findet, als auch in der Gestaltung der Linien, welche diesen Punct zunächst umgeben, sich erkennen lässt. Auf unsrer Karte fällt der Punct, wo die verticale Intensität positiv und ein Maximum ist, in \(58^0\,41'\) nördl. Breite und \(262^0\,4'\) Länge, der grösste Werth selbst findet sich \(+1747{,}92\). Die diesen Punct zunächst umgebenden Curven haben eine elliptische Form, deren grosse Axe von Nord-West nach Süd-Ost geht. In Taf. XVII. finden wir den correspondirenden Punct, wo die ganze Intensität ein Maximum ist, in \(54^0\,26'\) nördl. Breite und \(261^0\,27'\) Länge, und die ihn zunächst umgebenden Curven haben eine ähnliche Lage und Gestalt, wie die für \(Z\).

\bigskip
\begin{center}§ 22.\quad \textls[120]{Tafel X.}\quad [\textls[120]{Karte}] \textls[120]{für die Linien gleicher vertikaler Intensität} \(Z\) \textls[120]{nach stereographischer Projektion.}\end{center}
Tafel X. giebt die Polargegenden in derselben Ausdehnung und Form wie früher. Die zweite Abtheilung enthält die Linien, welchen folgende Werthe von \(Z\) angehören: \(+1500\), \(+1600\), \(+1650\), \(+1675\), \(+1700\), \(+1725\), so weit diese Linien zwischen dem Pole und \(65^0\) nördlicher Breite liegen. Die für die nördlichen Theile der ersten Abtheilung angedeutete Ähnlichkeit mit Taf. XVII. tritt auch hier mit Taf. XVIII. zweite Abth., wenn auch minder in die Augen fallend, hervor. In Taf. XVIII. zeigte sich ein Maximum bei \(71^0\,21'\) nördl. Breite und \(119^0\,57'\) Länge und ein Kreuzungspunct. Beide
\clearpage\SourceLeaf{376}\HistoricalHead{367}{R}{IX. X. LINIEN GLEICHER VERTICALER INTENSITÄT.}
\noindent fehlen auf Taf. X., doch ist eine Tendenz zum Maximum und zu einem Durchschnittspunct nicht zu verkennen.

Die dritte Abtheilung enthält von 200 zu 200 Einheiten fortschreitend die den verticalen Intensitäten von \(-1400\) bis \(-2200\) entsprechenden Linien und ausserdem die Linie für \(-2250\). Der Punct, in welchem die verticale Intensität den grössten negativen Werth erreicht, fällt auf diese Abtheilung und zwar in \(70^0\,50'\) südlicher Breite und \(158^0\,22'\) Länge. Der Werth dieses Maximums selbst ist \(-2258{,}76\). Die ganze Intensität zeigte in der entsprechenden Abtheilung ein Maximum bei \(70^0\,9'\) Breite und \(160^0\,26'\) Länge. Die Gestalt der Linien, welche beide Maximumpuncte umgeben, zeigt wieder einen grossen Grad von Ähnlichkeit.

\bigskip\bigskip
\noindent\hangindent=2em\hangafter=1 § 23[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Von diesem Paragraphen ab sind in der Originalausgabe die Nummern um 1 zu gross; auf dieses Versehen wird in einer »Verbesserung« auf S. 36 der Originalausgabe hingewiesen.]}\endgroup]. \textls[120]{Tafel III. Karte für die ideale Vertheilung der magnetischen Fluida auf der Erdoberfläche nach \textsc{Mercators} Projection.}

In den \textls[120]{bisher} betrachteten Karten ist die Gesammtheit der \textls[120]{Wirkungen} des Erdmagnetismus auf der Erdoberfläche vollständig dargestellt worden, und zwar auf \textls[120]{dreifache} Weise:
\begin{center}
\textls[120]{erstens}, durch Declination, Inclination und Intensität,\\
Tafel XIII. bis XVIII.;\\[.3\baselineskip]
\textls[120]{zweitens}, durch nördliche, westliche und verticale Intensität,\\
Tafel V. bis X.;\\[.3\baselineskip]
\textls[120]{drittens}, durch horizontale und verticale Intensität und Declination,\\
Tafel IX. bis XIV.
\end{center}

Es würde sehr interessant sein, wenn auch die \textls[120]{Ursachen} durch eine bildliche Darstellung auf eine einfache und verständliche Weise vor Augen gestellt werden könnten. Eine solche Darstellung ist nach Anleitung der Theorie wirklich möglich und wird hier in der Karte Taf. III. und IV. gegeben, welche mit den Worten überschrieben sind:
\begin{center}»Ideale Vertheilung des Erdmagnetismus auf der Erdoberfläche«.\end{center}
\clearpage\SourceLeaf{377}\HistoricalHead{368}{L}{ATLAS DES ERDMAGNETISMUS.}
\noindent Der \textls[120]{Erdmagnetismus} ist die Ursache der auf der Erdoberfläche beobachteten magnetischen Erscheinungen, und eine Darstellung dieser Ursachen besteht in der Angabe der \textls[120]{Vertheilung} jenes Magnetismus.

Man erinnere sich hierbei\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Man sehe \textsc{Schumachers} Jahrbuch für 1836 [Werke V, S. 315---344, besonders S. 320.]}\endgroup, dass man sich unter \textls[120]{Magnetismus} überhaupt zwei feine Stoffe, welche magnetische \textls[120]{Fluida} heissen (um ihre leichte Beweglichkeit im weichen Eisen zu bezeichnen), vorzustellen habe, die man durch die Zusätze \textls[120]{nördliches} und \textls[120]{südliches} Fluidum unterscheidet. Von diesen magnetischen Fluidis, die man sich in der Erde wie in allen Magneten verbreitet denkt, nimmt man an, dass sie auf einander wirken, die gleichnamigen abstossend, die ungleichnamigen anziehend, und zwar wissen wir jetzt aus scharfen Versuchen, dass die Stärke dieser Abstossung oder Anziehung zwischen zwei Theilchen solcher Flüssigkeiten im umgekehrten Verhältniss des Quadrats der Entfernung steht. Unter \textls[120]{Erdmagnetismus} versteht man die in der Erde verbreiteten magnetischen Fluida, und die Kenntniss der \textls[120]{Menge}, welche von jedem dieser beiden Fluida in der Erde enthalten ist, und die Kenntniss ihrer \textls[120]{Vertheilung} bilden zusammen die vollständige Kenntniss der \textls[120]{Ursachen aller erdmagnetischen Erscheinungen}.

Nun ist es aber unmöglich, eine solche vollständige Kenntniss dieser Ursachen zu erlangen, auch wenn man alle Wirkungen im ganzen äussern Weltenraume erforscht hätte; denn man kann z.\ B. von dem im Innern der Erde wirklich befindlichen Magnetismus nach Belieben \textls[120]{mehr oder weniger oder allen} so auf der Oberfläche vertheilen, dass die Wirkungen im ganzen Weltenraume gar keine Änderungen dadurch erleiden. Für eine \textls[120]{bildliche} Darstellung der Ursachen ist es daher am zweckmässigsten, allen \textls[120]{Magnetismus hiernach auf der Erdoberfläche} zu vertheilen, weil die Vertheilung auf einer \textls[120]{Fläche} bildlich darstellbar ist, was von der Vertheilung in einem körperlichen Raume nicht gilt. Weil man aber von dieser Vertheilung nicht behaupten kann, dass sie die \textls[120]{wirkliche} sei, sondern nur, dass sie im ganzen Weltenraume die nämlichen Wirkungen hervorbringe, so wird sie als eine \textls[120]{ideale} bezeichnet. Da jene \textls[120]{wirkliche} Vertheilung anzugeben unmöglich ist, so kann man nicht mehr verlangen, als diese \textls[120]{ideale}, wenn man nach den Ursachen der erdmagnetischen Erscheinungen fragt.
\clearpage\SourceLeaf{378}\HistoricalHead{369}{R}{III. MERCATOR-KARTE DER IDEALEN VERTHEILUNG.}\HistoricalFoot{XII.}{47}
Diese \textls[120]{ideale} Vertheilung ist auf Taf. III. und IV. bildlich vorgestellt, indem durch Linien alle Puncte der Erdoberfläche verbunden sind, in welchen der Theorie nach die \textls[120]{Dichtigkeit} des magnetischen Fluidums \textls[120]{gleich} gross angenommen werden muss. Zur Bestimmung der \textls[120]{Grösse} der Dichtigkeit ist jeder Linie eine Zahl beigeschrieben worden, welche sie zwar nach einem willkührlichen Maasse ausdrückt (dem das übliche willkührliche Maass der magnetischen Intensität zum Grunde liegt), die aber durch den § 5 angegebenen Reductionsfactor 0,0034941 leicht auf ein absolutes Maass gebracht werden kann.

Betrachten wir zunächst den Erdgürtel zwischen \(70^0\) nördlicher und \(70^0\) südlicher Breite, wie er nach \textsc{Mercators} Projection Tafel III. dargestellt ist. Es sind hier die Linien, welche den Dichtigkeiten \(-175\) bis \(+250\) entsprechen, von 25 zu 25 Einheiten fortschreitend angegeben, ausserdem noch die Linien für \(-198{,}2\), \(-203\), \(-207\) und für \(+270\). Die Linie, durch welche die Puncte verbunden sind, in denen die Dichtigkeit des magnetischen Fluidums Null ist, schneidet den Äquator in \(6^0\) und \(185^0\) Länge; nördlich entfernt sie sich bis auf \(16^0\), südlich bis \(15\tfrac{1}{2}{}^0\) von demselben. Ausserdem ist noch ein zweites Maximum der Breite von \(7^0\,48'\) bei \(140^0\) Länge und ein Minimum von \(7^0\) bei \(115^0\) Länge vorhanden. Nördlich von dieser Linie ist die Dichtigkeit negativ angegeben, südlich davon ist sie überall positiv, wodurch angezeigt werden soll, dass man sich den nördlichen Theil der Erdoberfläche mit südlichem magnetischen Fluidum, den südlichen Theil mit Nordmagnetismus bedeckt denken muss. In der Gestalt der nördlicheren Linien sehen wir die grössten nördlichen Entfernungen vom Äquator rasch zunehmen, während der kleinste Abstand viel langsamer wächst. In \(55^0\,26'\) nördlicher Breite und \(262^0\,54'\) Länge ist ein Punct, wo die Anhäufung des südlichen magnetischen Fluidums ein Maximum ist. Die Dichtigkeit beträgt hier 209,1 der von uns gewählten Einheiten. Dieser Punct fällt mit demjenigen, wo die Intensität ein Maximum war (\(54^0\,32'\) Breite[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Im § 21, oben S. 366, ist die nördliche Breite des Punktes, wo die ganze Intensität ein Maximum ist, zu \(54^0\,26'\) angegeben.]}\endgroup] und \(261^0\,27'\) Länge), nicht zusammen, liegt indessen in seiner Nähe.

Die Linien, auf denen man sich das nördliche magnetische Fluidum gleich vertheilt denken kann, liegen südlich von der Linie, wo die Dichtigkeit Null
\clearpage\SourceLeaf{379}\HistoricalHead{370}{L}{ATLAS DES ERDMAGNETISMUS.}
\noindent ist; ihre Gestalt wird nach Süden zu regelmässiger, indem die Wellenform, welche bei den nördlichen Curven immer stärker hervortrat, nach und nach sich ganz verliert. --- Endlich möge noch auf die grosse Ähnlichkeit aufmerksam gemacht werden, welche zwischen dem Liniensystem dieser Karte und dem der gleichen Werthe der verticalen Intensität Taf. IX. Statt findet, welche hier blos angedeutet werde, weil wir im folgenden §, nach der Betrachtung der Taf. IV. dargestellten Polargegenden, darauf zurückkommen werden.

\bigskip\bigskip
\begin{center}§ 24. \textls[120]{Tafel IV.}\quad \textls[120]{Karte für die ideale Vertheilung der magnetischen Fluida auf der Erdoberfläche nach stereographischer Projection.}\end{center}
Die zweite Abtheilung Taf. IV. enthält die Linien, denen die Dichtigkeiten \(-175\), \(-180\), \(-185\), \(-190\), \(-194\), \(-196\), \(-198{,}19\), \(-200\) und \(-203\) entsprechen, welche sämmtlich nur \textls[120]{einmal} vorhanden sind. Die beiden Zweige der Linien für geringere Dichtigkeiten als \(-198{,}19\) kommen sich bei \(180^0\) Länge immer näher und für \(-198{,}19\) treffen sich die beiden Zweige und bilden einen Kreuzungspunct in \(78^0\,31'\) nördl. Breite und \(177^0\,9'\) Länge, wodurch zwei isolirte Räume entstehen, in denen die Dichtigkeit grösser als 198,19 ist. In jedem dieser beiden Räume ist ein Maximum der Dichtigkeit des Südmagnetismus. Das eine derselben haben wir bei der Betrachtung der ersten Abtheilung schon kennen gelernt; das zweite fällt auf diese Abtheilung und zwar in \(70^0\,51'\) N.\,Breite und \(115^0\,38'\) Länge. In diesem Puncte beträgt die Dichtigkeit 199,95. Auch dieser Punct fällt mit demjenigen, wo die ganze Intensität in derselben Gegend einen Maximumwerth erreicht, nicht zusammen, sondern liegt \(31'\) südlicher und \(4^0\,19'\) östlicher als dieser. Alle Linien, denen eine Dichtigkeit zwischen \(-198{,}19\) und 199,95 entspricht, sollten sich doppelt in jedem der beiden inselförmigen Räume finden, wir haben sie jedoch nur einfach, nämlich für die Werthe von \(-\;199{,}0\) und \(-\;199{,}5\) auf der kleineren Insel angegeben und haben sie auf der grösseren Insel deswegen weggelassen, weil sie den Linien für die Werthe von \(-198{,}19\) und \(-200\) dort zu nahe gekommen wären. ---

\bigskip
Die dritte Abtheilung Taf. IV. giebt für die südliche Polargegend unserer Karte die Linien für die Dichtigkeitswerthe von \(+140\) bis \(+260\) von 20 zu
\clearpage\SourceLeaf{380}\HistoricalHead{371}{R}{IV. STEREOGRAPHISCHE KARTE DER IDEALEN VERTHEILUNG.}\HistoricalFoot{}{47*}
\noindent 20 Einheiten\SourceUncertain{,}{.} ausserdem noch die Linien\SourceUncertain{,}{.} welche den Werthen \(+272\) und \(+275\) entsprechen. Der Punct\SourceUncertain{,}{.} in welchem die grösste Anhäufung von nordmagnetischem Fluidum auf der Erdoberfläche gedacht werden kann, liegt \(70^0\,28'\) S. Breite und \(159^0\,13'\) Länge. Die Dichtigkeit beträgt dort \(+277{,}66\). Dieser Punct liegt nicht weit von demjenigen, wo die ganze Intensität ein Maximum ist, nämlich \(70^0\,9'\) S. Breite und \(160^0\,26'\) Länge.

Wir haben in den vorhergehenden \S\S\ häufig auf die Ähnlichkeiten aufmerksam gemacht\SourceUncertain{,}{.} welche zwischen den der Reihe nach betrachteten Karten in manchen Gegenden Statt fanden. Diese Ähnlichkeiten unter jenen Karten konnten keine Verwunderung erregen\SourceUncertain{,}{.} weil sie nicht zufällig sind, sondern in einfachen und bekannten Relationen ihren Grund haben. In jenen Karten waren nämlich alle dargestellten Gegenstände \textls[120]{Elemente} der magnetischen Kräfte, von denen aber \textls[120]{viel mehr}, als zur vollständigen Bestimmung der letzteren nöthig sind\SourceUncertain{,}{.} graphisch dargestellt wurden. Zur vollständigen Bestimmung der magnetischen Kräfte sind bekanntlich nur 3 Elemente nöthig; es sind aber 7 Elemente in den Tafeln V.—XVIII. graphisch dargestellt worden. Zwischen diesen 7 Elementen finden daher sehr viele und bekannte Relationen Statt, und es liess sich vermuthen, dass manche von den vielen Verwandtschaften jener 7 Elemente unter einander sich durch Ähnlichkeiten in ihren graphischen Darstellungen zu erkennen geben würden, was auch die nähere Prüfung bestätigt hat. Die Ähnlichkeiten, auf welche bei jenen Karten aufmerksam gemacht worden ist, konnten daher keine Verwunderung erregen\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Die oben erwähnten Ähnlichkeiten und Verwandtschaften in den Karten von jenen 7 Elementen, die sich alle auf die Größe und Richtung der magnetischen Kräfte beziehen, wollen wir zur Übersicht hier nochmals kurz zusammenstellen und dabei jedesmal andeuten, wie der Grund davon in bekannten Relationen einfach und leicht nachzuweisen sei.\par Bezeichnen wir der Kürze halber die Declination, Inclination, horizontale und ganze Intensität durch \(\delta\), \(i\), \(\omega\) und \(\psi\), so ist
\[
\begin{alignedat}{2}
\mathrm{tang}\,\delta&=\frac{Y}{X},&\qquad \omega&=\surd(XX+YY),\\
\mathrm{tang}\,i&=\frac{Z}{\omega},&\qquad \psi&=\surd(ZZ+\omega\omega).
\end{alignedat}
\]
\par Ist \(Y=0\), so ist auch \(\delta=0\); \textls[120]{die Linien ohne Abweichung auf der Declinationskarte werden also mit den Linien, für welche die west-}}\endgroup.
\clearpage\SourceLeaf{381}\HistoricalHead{372}{L}{ATLAS DES ERDMAGNETISMUS.}
\tolerance=9999\emergencystretch=6em
Anders verhält es sich aber mit unserer gegenwärtigen Karte im Vergleich zu allen früheren. Hier haben wir nicht mit verwandten Elementen derselben
% [witness: below this printed line the scan shows only broken dash-like remnants of a line, then a gap; the text resumes with the end of a divided word, »liche«]
\textls[120]{liche} \penalty0 \textls[120]{Intensität} \penalty0 \textls[120]{Null} \penalty0 \textls[120]{ist,} \penalty0 \textls[120]{zusammenfallen}. Kleine Änderungen von \(\delta\) hängen mit den correspondirenden Änderungen \(\triangle X\) und \(\triangle Y\) von \(X\) und \(Y\) so zusammen, dass der Zuwachs von \(\delta\) der Grösse \(X\triangle Y-Y\triangle X\) proportional ist. Die Änderungen von \(Y\) sind in der Nähe der Puncte, wo \(Y=0\) ist, sehr gross, und wenn \(X\) bedeutend ist und die Änderungen von \(X\) nicht sehr gross sind, so wird die Änderung von \(\delta\) derjenigen von \(Y\) nahe proportional sein, und gleichen Werthen von \(\triangle Y\) werden nahe gleiche Werthe von \(\delta\) entsprechen.

\textls[120]{Es} \penalty0 \textls[120]{sind} \penalty0 \textls[120]{daher} \penalty0 \textls[120]{die} \penalty0 \textls[120]{Linien,} \penalty0 \textls[120]{die} \penalty0 \textls[120]{gleichen,} \penalty0 \textls[120]{nicht} \penalty0 \textls[120]{zu} \penalty0 \textls[120]{bedeutenden} \penalty0 \textls[120]{Werthen} \penalty0 \textls[120]{der} \penalty0 \textls[120]{westlichen} \penalty0 \textls[120]{Intensität} \penalty0 \textls[120]{entsprechen,} \penalty0 \textls[120]{im} \penalty0 \textls[120]{Allgemeinen} \penalty0 \textls[120]{den} \penalty0 \textls[120]{Linien} \penalty0 \textls[120]{gleicher} \penalty0 \textls[120]{Declination} \penalty0 \textls[120]{in} \penalty0 \textls[120]{derselben} \penalty0 \textls[120]{Gegend} \penalty0 \textls[120]{sehr} \penalty0 \textls[120]{ähnlich}. In der Nähe der magnetischen Pole zeigt sich indessen diese Ähnlichkeit nur in geringem Maasse, weil hier auch \(X\) sehr kleine Werthe hat. --

Ist \(X=0\), so ist \(\delta=90^0\), \textls[120]{die} \penalty0 \textls[120]{Linien,} \penalty0 \textls[120]{für} \penalty0 \textls[120]{welche} \penalty0 \textls[120]{die} \penalty0 \textls[120]{nördliche} \penalty0 \textls[120]{Intensität} \penalty0 \textls[120]{Null} \penalty0 \textls[120]{ist,} \penalty0 \textls[120]{fallen} \penalty0 \textls[120]{daher} \penalty0 \textls[120]{mit} \penalty0 \textls[120]{denjenigen,} \penalty0 \textls[120]{wo} \penalty0 \textls[120]{die} \penalty0 \textls[120]{Declination} \penalty0 \textls[120]{\(90^0\)} \penalty0 \textls[120]{beträgt,} \penalty0 \textls[120]{zusammen}.

Da \(X\) nur in der Gegend der magnetischen Pole, wo auch \(Y\) sehr klein ist, den Werth Null erhält, so wird hier die Ähnlichkeit zwischen den Linien für \(X\) und für \(\delta\) nur in sehr geringer Ausdehnung Statt finden.

Die Änderungen der horizontalen Intensität sind der Grösse \(X\triangle X+Y\triangle Y\) nahe proportional. Ist \(Y=0\), so ist \(\omega=X\), \(\triangle\omega=\triangle X\). \textls[120]{In} \penalty0 \textls[120]{den} \penalty0 \textls[120]{Gegenden,} \penalty0 \textls[120]{wo} \penalty0 \textls[120]{die} \penalty0 \textls[120]{westliche} \penalty0 \textls[120]{Intensität} \penalty0 \textls[120]{gering,} \penalty0 \textls[120]{die} \penalty0 \textls[120]{nördliche} \penalty0 \textls[120]{dagegen} \penalty0 \textls[120]{bedeutend} \penalty0 \textls[120]{ist,} \penalty0 \textls[120]{werden} \penalty0 \textls[120]{die} \penalty0 \textls[120]{Linien} \penalty0 \textls[120]{gleicher} \penalty0 \textls[120]{Werthe} \penalty0 \textls[120]{der} \penalty0 \textls[120]{horizontalen} \penalty0 \textls[120]{Intensität} \penalty0 \textls[120]{viel} \penalty0 \textls[120]{Ähnlichkeit} \penalty0 \textls[120]{mit} \penalty0 \textls[120]{den} \penalty0 \textls[120]{Linien} \penalty0 \textls[120]{gleicher} \penalty0 \textls[120]{nördlicher} \penalty0 \textls[120]{Intensität} \penalty0 \textls[120]{haben}. Diese Ähnlichkeit findet sich in Taf.~V. und Taf.~XI. in den dem Äquator nahe liegenden Gegenden. In der Lage der Puncte indessen, wo ein Maximum von \(X\) oder ein Kreuzungspunct Statt findet, darf man keine grosse Übereinstimmung zwischen beiden Karten erwarten, weil hier die Änderungen von \(X\) sehr gering sind, während sie für \(Y\) sehr bedeutend sein können.

Da die Werthe von \(Y\) nur in den Polargegenden, in geringer Ausdehnung, grösser sind, als die Werthe von \(X\), und hier im Allgemeinen die Änderungen von \(X\) bedeutender sind, als diejenigen von \(Y\), so \textls[120]{findet} \penalty0 \textls[120]{zwischen} \penalty0 \textls[120]{den} \penalty0 \textls[120]{Karten} \penalty0 \textls[120]{für} \penalty0 \textls[120]{die} \penalty0 \textls[120]{westliche} \penalty0 \textls[120]{Intensität} \penalty0 \textls[120]{und} \penalty0 \textls[120]{für} \penalty0 \textls[120]{die} \penalty0 \textls[120]{horizontale} \penalty0 \textls[120]{Intensität} \penalty0 \textls[120]{nirgends} \penalty0 \textls[120]{Ähnlichkeit} \penalty0 \textls[120]{Statt}.

Ist zu gleicher Zeit \(X=0\) und \(Y=0\), so ist \(\mathrm{tang}\,\delta=\frac{0}{0}\) und \(\omega=0\); die Puncte, wo dieses der Fall ist, sind die magnetischen Pole der Erde. In ihnen ist also die Declination unbestimmt, indem die Declinations-Nadel in jeder horizontalen
\tolerance=1000\emergencystretch=3em
\clearpage\SourceLeaf{382}\HistoricalHead{373}{R}{IV. STEREOGRAPHISCHE KARTE DER IDEALEN VERTHEILUNG.}
\noindent Kräfte, sondern mit Gegenständen zu thun, welche gar keine Ähnlichkeit oder Verwandtschaft mit einander haben. In allen früheren Karten wurden \textls[120]{Kräfte}

\vspace{1ex}\noindent\rule{.25\textwidth}{.4pt}\par
{\small\noindent Richtung im Gleichgewicht ist, die horizontale Intensität ist aber Null. \textls[120]{Die magnetischen Pole zeichnen sich also sowohl auf der Declinationskarte, als auf der Karte für die horizontale Intensität als merkwürdige Puncte aus.} Gemeinschaftliche Linien haben beide Karten nicht.

Gehen wir jetzt zu den Beziehungen zwischen verticaler und horizontaler Intensität einerseits und Inclination und ganzer Intensität andererseits über. Wo \(Z=0\) ist, muß auch \(i=0\) sein; \textls[120]{die Linien verschwindender verticaler Intensität und die Linien ohne Neigung sind daher dieselben.} In der Nähe dieser Linien ist \(\omega\) gross und ändert sich langsam, wogegen \(Z\) sich sehr stark ändert. \textls[120]{Daher findet in der Nähe der Linie verschwindender verticaler Intensität und der Linie ohne Neigung eine grosse Ähnlichkeit zwischen dem Laufe der Linien gleicher Werthe von \(Z\) und gleicher Neigungen Statt.}

Nach den magnetischen Polen zu wächst \(Z\), während \(\omega\) abnimmt. In den Polen selbst ist \(\omega=0\), also die Neigung \(=90^0\), \textls[120]{also zeigen sich die magnetischen Pole auch auf der Neigungskarte als ausgezeichnete Puncte.} In der Nähe dieser Puncte ist \(\omega\) sehr klein im Verhältniss zu \(Z\), und die Änderungen von \(\omega\) werden ebenfalls bald bedeutender als die Änderungen von \(Z\). \textls[120]{Hieraus folgt eine grosse Übereinstimmung zwischen der Gestalt der Linien gleicher horizontaler Intensität und gleicher Neigung in der Nähe der magnetischen Pole.}

Die Karte für die ganze Intensität hat mit derjenigen für die horizontale Intensität keine Ähnlichkeit, weil von den zwei Bedingungen, welche für diese Ähnlichkeit erforderlich sind, nur eine erfüllt ist. Die horizontale Intensität hat in dem Theile von Taf. XI., dem geringe Breiten entsprechen, ihre grössten Werthe, während \(Z\) wenig von Null verschieden ist, dagegen ändert sich \(\omega\) hier sehr wenig, während die Änderungen von \(Z\) sehr bedeutend sind.

In den von dem Äquator entfernteren Gegenden ist \(Z\) sehr gross im Vergleich mit \(\omega\), und das Verhältniss zwischen den gleichzeitigen Änderungen von \(Z\) und \(\omega\) ist im Allgemeinen viel größer als das von \(\omega\) zu \(Z\). \textls[120]{Daher findet sich eine grosse Ähnlichkeit zwischen dem Laufe der Linien für gleiche Werthe von \(Z\) und gleiche Werthe der ganzen Intensität in den den Polen näheren Gegenden, die sich jedoch nicht auf die Räume erstreckt, wo die ganze Intensität einen Maximumwerth hat, oder wo zwei Linien gleicher Intensität sich schneiden}, weil hier die Änderungen von \(Z\) zu gering sind, im Vergleich mit den Änderungen von \(\omega\).\par}
\clearpage\SourceLeaf{383}\HistoricalHead{374}{L}{ATLAS DES ERDMAGNETISMUS.}
\noindent ihrer Richtung und Grösse nach dargestellt, in der vorliegenden Karte dagegen \textls[120]{magnetische Fluida} (nach einer idealen Vertheilungsweise) ihrer Dichtigkeit nach. Je verschiedenartiger diese Dinge erscheinen, desto überraschender ist es, eine wirklich sehr grosse Ähnlichkeit zwischen der letzteren Karte und \textls[120]{einer} von den 7 früheren zu finden, nämlich mit der Karte der verticalen Intensitäten, um so mehr, weil man unmittelbar gar keinen Grund einsieht, warum die verticale Intensität vor den übrigen 6 Elementen einen Vorzug habe, deren graphische Darstellungen eine solche Ähnlichkeit mit unserer Karte durchaus nicht zeigen. Diese Ähnlichkeit bezieht sich nicht blos auf eine oder wenige Gegenden, sondern erstreckt sich über die ganze Erdoberfläche. Bei dem mittleren Erdgürtel haben wir am Schluss des vorigen \S{} schon darauf aufmerksam gemacht. Der Augenschein bestätigt es auch in Beziehung auf die Polargegenden bei Vergleichung von Tafel IV. und X., denn selbst in der nördlichen Polargegend (d.~i. in der zweiten Abtheilung dieser Karte) zeigt sich diese Ähnlichkeit offenbar, wenn man von der Stelle absieht\SourceUncertain{,}{.} wo in der nördlichen Polargegend das zweite Maximum der Dichtigkeit sich befindet, dem kein Maximum der verticalen Intensität entspricht. Doch auch diese Unähnlichkeit erscheint bei näherer Prüfung von geringer Bedeutung deswegen, weil überhaupt in der Nähe von Maximis und Minimis sehr kleine reelle Verschiedenheiten sehr grosse Verrückungen der graphisch dargestellten Linien hervorbringen können.

Es ergiebt sich hieraus im Voraus die Vermuthung, dass, wenn kein \textls[120]{unmittelbarer}, doch ein \textls[120]{mittelbarer} Zusammenhang zwischen den auf beiden Karten dargestellten, ihrer Bedeutung nach so verschiedenartigen Gegenständen Statt finden müsse, und dieser mittelbare Zusammenhang wird wirklich in dem auf der letzten noch zu erklärenden Karte dargestellten Gegenstande gefunden, dem die folgenden \S\S{} gewidmet sind.

\bigskip\Needspace{6\baselineskip}
\begin{center}\S~25.\quad \textls[120]{Tafel I.}\end{center}
\begin{center}\textls[120]{Karte für die Werthe von}[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{In der Originalausgabe heisst es, abweichend von der Überschrift der Tafel I., »Karte der magnetischen Potentiale \(\dfrac{V}{R}\cdots\).« Man vergl. auch für das folgende die Fussnote auf S. 339 oben.]}\endgroup] \(\frac{V}{R}\) \textls[120]{nach \textsc{Mercators} Projection.}\end{center}
Nach diesen mannichfaltigen Darstellungen vom Erdmagnetismus und seinen Wirkungen bleibt zu betrachten übrig, ob noch eine von den bis-
\clearpage\SourceLeaf{384}\HistoricalHead{375}{R}{I. MERCATOR-KARTE DER WERTHE \(V/R\).}
\noindent herigen wesentlich verschiedene möglich oder nützlich sei. Es lässt sich die Frage aufwerfen, ob nicht, statt die Vertheilung der magnetischen Fluida selbst, oder statt deren Wirkungen (d. h. die magnetischen Kräfte) \textls[120]{unmittelbar} darzustellen, etwas \textls[120]{Drittes}, von beiden ganz verschiedenes, aber innig damit verbundenes, dargestellt werden könne, wodurch beide \textls[120]{mittelbar} ausgedrückt und zugleich ihr \textls[120]{gesetzlicher Zusammenhang} veranschaulicht würde.

Ein solches darstellbares \textls[120]{Drittes} giebt es wirklich, wie die Theorie beweist; es führt den Namen des
\begin{center}\textls[120]{magnetischen Potentials}\end{center}
\noindent und wird bezeichnet (wenigstens für die Erdoberfläche, für die es hier allein vorkommen wird) mit
\[
\frac{V}{R},
\]
\noindent wie man es in den Überschriften Taf. I. und II. angegeben findet.

Hätte dieses \textls[120]{magnetische Potential} auch weiter keine \textls[120]{physische Bedeutung} und wäre nur etwas \textls[120]{Ideelles}, auf welches die Theorie führte, was man sich blos zur Erleichterung der Übersicht des physisch Existirenden vorstellte, so würde man sich dieses von der Theorie dargebotenen Hülfsmittels bedienen, weil kein Grund vorhanden ist, irgend ein Mittel zu verschmähen, wodurch man sich die Übersicht der Erscheinungen erleichtern kann. Um so mehr Grund hat man aber, jenes magnetische Potential zu beachten und zu benutzen, wenn es nicht blos etwas Ideelles ist, sondern wirklich eine \textls[120]{physische Bedeutung} hat und zwar eine sehr wichtige. --- Im \textls[120]{ersteren} Falle wäre jenes Potential als eine \textls[120]{Hülfsgrösse} zu betrachten, welche für jeden Punct der Erdoberfläche (im Allgemeinen für jeden Punct des Weltenraums) einen bestimmten Werth besässe, der von dem Abstand dieses Punctes von allen Theilchen der in der Erde enthaltenen magnetischen Fluida abhängt, wofür die Art der Abhängigkeit in der Theorie genau bezeichnet ist, und es würde sich blos darum handeln, \textls[120]{wie} es den Zweck erfülle, die magnetischen \textls[120]{Ursachen} und \textls[120]{Wirkungen} und deren \textls[120]{Verkettung} am besten und leichtesten zu übersehen. --- Im \textls[120]{anderen} Falle aber, wo das magnetische Potential eine physische Bedeutung hat, würde ausser der Erfüllung jenes \textls[120]{Zwecks} auch diese physische Bedeutung an und für sich selbst in Betracht kommen
\clearpage\SourceLeaf{385}\HistoricalHead{376}{L}{ATLAS DES ERDMAGNETISMUS.}
\noindent und eine genaue Erklärung desto mehr verdienen, je mehr daraus erhellet, dass man durch die Betrachtung der Potentiale den \textls[120]{Zusammenhang der Erscheinungen an ihrer Wurzel} fasse, wonach die Dienste, die sie zur Erreichung obigen Zweckes leisten, erklärlich werden. Es soll daher \textls[120]{zuerst} eine solche Erklärung von der
\begin{center}\textls[120]{physischen Bedeutung der Potentiale}\end{center}
\noindent vorausgeschickt und \textls[120]{sodann} der Nutzen gezeigt werden, welchen ihre Betrachtung zur Übersicht der magnetischen Erscheinungen und ihrer Verkettung gewährt.

Auch \textls[120]{unwahrnehmbaren} Dingen kann \textls[120]{physische Bedeutung} d. i. physische Existenz und Wirksamkeit zugeschrieben werden; so wird z. B. nach der Theorie des Lichts dem Lichtäther eine sehr wichtige physische Bedeutung beigelegt. Wendet man diess auf unseren Fall an, so müssen wir den \textls[120]{magnetischen Fluidis} und den darin \textls[120]{wirksamen Kräften} auch eine \textls[120]{physische Bedeutung} zuschreiben. Diess vorausgesetzt denke man sich \raisebox{-1.2em}{\begin{tikzpicture}[x=1cm,y=1cm]\draw (0,0.45)--(1.6,0.45)--(1.6,0)--(0,0);\fill (1.95,-0.12) circle (0.035);\node[font=\scriptsize\itshape] at (1.5,-0.32) {A};\node[font=\scriptsize\itshape] at (1.95,-0.32) {C};\end{tikzpicture}}\quad in \(C\) den Mittelpunct der Erde, und \(A\) sei ein Punct der Erdoberfläche, wo wir das Potential \(\frac{V}{R}\) betrachten; man denke sich in \(A\) das verschlossene Ende einer Röhre, deren Querschnitt der Flächeneinheit (Quadratmillimeter) gleich ist, und denke, dass diese Röhre sich von \(A\) bis in sehr entfernte Räume erstrecke, wo die Wirkung des Erdmagnetismus verschwindet oder ganz unmerklich wird. Diese Röhre denke man sich mit \textls[120]{nördlichem} magnetischen Fluidum so erfüllt, dass jede Volumeneinheit \textls[120]{ein} Maass von dieser Flüssigkeit (nach dem in der \textit{Intensitas vis magneticae} festgesetzten absoluten Maasse) enthält:
{\leftskip=2.5em\noindent\textls[120]{das erdmagnetische Potential} \(\frac{V}{R}\) \textls[120]{im Puncte} \(A\) \textls[120]{bedeutet dann den Druck jener von der Erde angezogenen Flüssigkeit auf den Boden der Röhre.}\par}
\noindent Sollte dieser Druck negativ sein (d. h. die Flüssigkeit in der Röhre von der Erde abgestossen werden), so kann man sich die Röhre mit \textls[120]{südlichem} Fluidum gefüllt denken, wo dann das Potential \(\frac{V}{R}\) im Puncte \(A\) den Druck bedeutet, welcher dem Druck der Flüssigkeit am Boden das Gleichgewicht hält. Nach Festsetzung eines absoluten Druckmaasses (nämlich des absoluten Kraftmaasses auf die Flächeneinheit gleichmässig vertheilt) kann jener Druck durch eine \textls[120]{Zahl} bestimmt werden, und diese Zahl ist der Werth von \(\frac{V}{R}\) im Puncte
\clearpage\SourceLeaf{386}\HistoricalHead{377}{R}{MERCATOR-KARTE DER WERTHE \(V/R\).}\HistoricalFoot{XII.}{48}
\noindent\(A\) \textls[120]{nach absolutem Maasse}. Über die Reduction solcher Werthe auf das unseren Karten und Zahlen zum Grunde gelegte \textls[120]{willkührliche Maass} braucht nichts beigefügt zu werden, als dass derselbe Reductionsfactor, der schon mehrmals angeführt worden ist, dazu dient. --- Obige Bedeutung des Potentials kann endlich, wie man leicht sieht, über alle Puncte auch ausserhalb der Erdoberfläche erweitert werden, wobei wir aber hier nicht länger verweilen wollen. --- Diese Erklärung von der \textls[120]{physischen Bedeutung} des magnetischen Potentials möge hier genügen. Es soll nun von den Potentialen auf der Erdoberfläche mit Hülfe der Tafeln I. und II. eine Übersicht gegeben und diese sodann benutzt werden zur tieferen und gründlicheren Einsicht in die Gesammtheit der erdmagnetischen Erscheinungen und deren Verkettung.

Zu dieser Absicht sollen \textls[120]{zuerst} die Karten Taf. I. und II. betrachtet werden, welche von den Werthen des magnetischen Potentials auf der Erdoberfläche eine bildliche Darstellung geben; \textls[120]{sodann} sollen die hauptsächlichsten Beziehungen entwickelt werden, welche zwischen den Karten dieses Potentials und allen bisher betrachteten Karten Statt finden.

Betrachtet man zuerst Taf. I. für die magnetischen Potentiale, welche nach \textsc{Mercators} Projection den Erdgürtel zwischen \(70^0\) nördlicher und \(70^0\) südlicher Breite vorstellt, so bemerkt man \textls[120]{zuerst}, dass alle in dieser Tafel gezeichneten Linien Linien gleicher Werthe von \(\frac{V}{R}\) sind, welche kurz \textls[120]{Gleichgewichtslinien} heissen, ein Name, der sich aus der physischen Bedeutung des Potentials selbst rechtfertigt; \textls[120]{zweitens}, dass diese Linien sich nirgends schneiden; \textls[120]{drittens}, dass jede in sich selbst zurückläuft; \textls[120]{viertens}, dass die Werthe von \(\frac{V}{R}\) von Süden nach Norden arithmetisch wachsen (diese Werthe sind für jede achte Linie am Rande bemerkt worden); \textls[120]{fünftens}, dass durch alle diese Linien, je nachdem sie sich nähern oder entfernen, eine Vertheilung von Schatten und Licht entsteht, welche mit der Vertheilung von Schatten und Licht vergleichbar ist, wodurch die Unebenheiten der Erdoberfläche dargestellt werden (würden noch Linien für mehrere Werthe von \(\frac{V}{R}\) nach arithmetischer Progression interpolirt, so würde jene Vertheilung von Schatten und Licht noch deutlicher hervortreten); \textls[120]{sechstens}, dass die Richtung der Linien in der Nähe des Äquators fast von Osten nach Westen geht und nur in Afrika beträchtlich abweicht; dass die Gestalt der Linien in Russland und Sibirien ein wenig wellenförmig ist; dass endlich die grössten Krümmungen dieser
\clearpage\SourceLeaf{387}\HistoricalHead{378}{L}{ATLAS DES ERDMAGNETISMUS.}
\noindent Linien im Norden um \(264^0\) Länge, im Süden um \(152^0\) Länge gefunden werden; \textls[120]{siebentens}, dass die schattenreichsten Partieen (die grösste Annäherung der Linien) nahe am Äquator, die lichtesten (die grössten Entfernungen der Linien an den schon bezeichneten Stellen (nördlich in \(264^0\) Länge, südlich in \(152^{\SourceUncertain{0}{\prime\prime}}\) Länge) gefunden werden.

Diese Bemerkungen reichen hin, die Aufmerksamkeit auf das Eigenthümliche dieses Liniensystems in Gestalt und gegenseitiger Lage der Linien zu wenden. Eigentlich sollte dieses Liniensystem auf eine Kugelfläche übertragen werden und alle Linien dort gleiche Stärke erhalten. Um so viel wie möglich dieselbe Vertheilung von Licht und Schatten, die man dort erhalten würde, hier auf ebener Fläche wieder zu geben, sind die Linien nach Norden und Süden zu allmählig verstärkt worden, wie der Maassstab der \textsc{Mercator}schen Projection wächst, wonach die Karte entworfen ist.

\bigskip\Needspace{6\baselineskip}
\begin{center}\S~26.\quad Tafel II.\quad \textls[120]{Karte für die Werthe von}[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Auch hier heisst es in der Originalausgabe abweichend von der Überschrift der Tafel II. »Karte der magnetischen Potentiale \(\frac{V}{R}\)«.]}\endgroup] \(\frac{V}{R}\),\\
\textls[120]{nach stereographischer Projection.}\end{center}
In Beziehung auf Taf. II., welche die Linien für gleiche Werthe von \(\frac{V}{R}\), d.\,i. die \textls[120]{Gleichgewichtslinien} in den Polargegenden nach stereographischer Projection bis zum 65sten Breitengrad darstellt, können meist dieselben Bemerkungen wie im vorigen \S\ zu Taf. I. gemacht werden, dass nämlich auch hier diese Linien sich nirgends schneiden, dass die Werthe von \(\frac{V}{R}\) von Linie zu Linie arithmetisch wachsen, und dass durch diese Linien (wenn nach arithmetisch wachsenden Werthen von \(\frac{V}{R}\) noch mehrere interpolirt würden) eine Vertheilung von Licht und Schatten hervorgebracht wird, woran man die wechselseitige Annäherung und Entfernung der Linien erkennt. Im Vergleich zur vorigen Karte hätten noch zwischen je zwei Linien drei andere interpolirt werden müssen, was aber unterblieben ist, weil auch dadurch noch nicht die beabsichtigte Vertheilung von Licht und Schatten erlangt worden wäre. Daher ist es vorgezogen worden, diese Vertheilung von Licht und Schatten, wie man sie durch weiter fortgesetzte Interpolation von Linien erreichen könnte,
\clearpage\SourceLeaf{388}\HistoricalHead{379}{R}{II. STEREOGRAPHISCHE KARTE DER WERTHE \(V/R\). BEZIEHUNGEN ZU XIII., XIV.}\HistoricalFoot{}{48*}
\noindent lieber durch eine leichter auszuführende Schraffirung zu ersetzen. --- In dieser Schraffirung haben nicht die allmähligen Übergänge, sondern nur eine Reihe von Abstufungen gemacht werden können; doch sind diese Abstufungen so gemacht, dass sie \textls[120]{im Mittel} der Schattirung entsprechen\SourceUncertain{,}{.} welche man durch fortgesetzte Interpolation von Linien nach arithmetisch wachsenden Werthen von \(\frac{V}{R}\) erhalten würde.

Was die Gestalt der Linien in diesen Polargegenden betrifft, so fällt in die Augen, dass sie ellipsenförmig in sich selbst zurücklaufen und einen Punct umschliessen, den man leicht durch Vergleichung mit den früheren Karten als \textls[120]{magnetischen Pol} erkennt. Dabei bemerkt man, dass die Ellipsenform der Linien in der nördlichen Gegend länglicher ist als in der südlichen.

Was endlich die Vertheilung von Licht und Schatten betrifft, so fällt in die Augen\SourceUncertain{,}{.} dass am magnetischen Pole gar kein Schatten ist, und dass der Schatten mit der Entfernung davon zunimmt. Vergleicht man beide Polargegenden mit einander, so findet man in der südlichen viel mehr Schatten als in der nördlichen. Übrigens muss auch hier bemerkt werden, dass man sich das Liniensystem eigentlich auf eine Kugel übertragen vorstellen muss.

\bigskip\begin{center}\S~27.\ \textls[120]{Beziehungen zwischen der Potential- und Declinations-Karte.}\end{center}

Die Tafeln I. und II. für die \textls[120]{Gleichgewichtslinien} sind darum entworfen worden, weil sie viele einfache und übersichtliche Beziehungen auf die Vertheilung des Magnetismus und auf alle Elemente seiner Kraftäusserungen haben.

Wir betrachten zunächst ihre Beziehungen auf die Declinations-Karte, weil diese praktisch die wichtigsten sind. In Beziehung auf die Declination können die Taf. I. und II. dargestellten Gleichgewichtslinien sehr einfach als \textls[120]{Linien} definirt werden, welche die \textls[120]{Richtung der Boussole überall senkrecht schneiden}. Weil nun alle jene Linien in sich selbst zurücklaufen, so folgt daraus der merkwürdige Satz, dass, wenn ein Schiff so die Welt umsegeln könnte, dass es immer senkrecht gegen die Richtung der Boussole führe, es zu derselben Stelle wieder hingelangen müsste, von der es ausgegangen ist, vorausgesetzt, dass in der Zwischenzeit der Erdmagnetismus ganz unverändert geblieben wäre.
\clearpage\SourceLeaf{389}\HistoricalHead{380}{L}{ATLAS DES ERDMAGNETISMUS.}
Ein Erdglobus, auf welchem diese Linien aufgetragen wären, würde ferner dazu dienen, die \textls[120]{Richtung} der Boussole überall auf der Erdoberfläche zu finden; denn man braucht in irgend einem Puncte blos ein Perpendikel auf die durch diesen Punct gehende Linie zu fällen, so hat man die Richtung der Boussole in jenem Puncte. Im Wesentlichen hat die Declinationskarte den nämlichen Zweck; nun vergleiche man aber ihr verwickeltes Liniensystem in Taf. XIII. und XIV. mit dem so einfachen in Taf. I. und II., um den Vorzug des letzteren vor dem ersteren zu erkennen.

Betrachten wir Taf. I. und II. im Einzelnen, so kommen wir in Beziehung auf die Richtung der Boussole überall zu den nämlichen Resultaten, welche die Declinationskarte gab. Suchen wir z. B. die Orte auf der Erdoberfläche auf, wo die Boussole genau nach Norden zeigt (d. h. wo die Declination \(=0\) ist), so brauchen wir nur die Puncte zu suchen, wo die Richtung der Gleichgewichtslinien genau von Osten nach Westen geht. Eine \textls[120]{erste} Reihe von solchen Puncten findet man, wenn man in Karte I. von \(70^0\) nördlicher Breite \(265^0\) Länge herab zu \(70^0\) südlicher Breite \(336^0\) Länge geht; eine \textls[120]{zweite} Reihe, wenn man von \(70^0\) nördlicher Breite \(40^0\) Länge zu \(70^0\) südlicher Breite \(150^0\) Länge herabgeht; endlich eine \textls[120]{dritte} Reihe in Sibirien und China, wenn man die wellenförmige Gestalt der Linien in jener Gegend genau beachtet. Werden diese Puncte durch Linien verbunden, so überzeugt man sich leicht, dass diese Linien ganz dieselben sind, wie Taf. XIII. und XIV. die Linie verschwindender Declination.

Zwischen den beiden ersten Reihen von Puncten sieht man ferner, dass alle Linien von Südwest nach Nordost gehen, folglich ihre Perpendikel vom Meridian westlich abweichen\SourceUncertain{,}{.} dass folglich in der ganzen dazwischen liegenden Fläche die Declination westlich sei, wie es die Declinationskarte durch das positive Vorzeichen der Declinationswerthe bestätigt. Eben so erkennt man, dass ausser diesem Raume überall, mit Ausnahme der kleinen von der dritten Punctreihe umschlossenen Fläche, unsere Linien von Nordwest nach Südost geneigt sind, ihre Perpendikel folglich vom Meridian östlich abweichen, zum Beweis, dass die Declination hier überall östlich sei, was die Declinationskarte durch negative Vorzeichen der Declinationswerthe bestätigt.

Wollte man endlich alle Puncte aufsuchen, wo die Tangenten unserer Linien (auf die Kugel übertragen) mit den Parallelkreisen irgend einen be-
\clearpage\SourceLeaf{390}\HistoricalHead{381}{R}{BEZIEHUNGEN ZWISCHEN I., II. UND XI., XII.}
\noindent liebigen Winkel, z. B. von \(10^0\) oder \(20^0\) oder \(30^0\) u. s. w. machen, so würde man alle Linien der Declinationskarte wiederfinden\SourceUncertain{,}{.} kurz man könnte die Tafeln XIII. und XIV. aus den Tafeln I. und II. vollständig herleiten.

Der Nordpol der Boussole ist immer nach derjenigen Richtung des Perpendikels unserer Linien gekehrt, nach welcher die Werthe von \(\frac{V}{R}\) wachsen.

Wie weit einfacher und übersichtlicher die Richtung der Boussole aus den Karten für die Linien gleicher Werthe von \(\frac{V}{R}\), als aus den Karten für die Linien gleicher Declinationswerthe erkannt werde, zeigt sich besonders augenfällig bei Betrachtung der Polargegenden oder Vergleichung der Tafeln II. und XIV. Unsere Linien in den Polargegenden Taf. II. haben eine ellipsenförmige Gestalt, und es ist leicht, in beliebigen Puncten dieser Linien Perpendikel zu ziehen oder vorzustellen, welche die Richtung der Boussole geben. Man sieht, dass in der nördlichen Polargeg\SourceUncertain{e}{é}nd der Nordpol der Boussole überall nach dem Innern der Ellipse zeigt, weil in dieser Richtung die Werthe von \(\frac{V}{R}\) wachsen, während in der südlichen Polargegend der Südpol der Boussole ins Innere der Ellipse zeigt, weil in dieser Richtung die Werthe von \(\frac{V}{R}\) abnehmen. Man bekommt auf diese Weise eine allgemeine Übersicht und Anschauung von der Richtung der Boussole in beiden Polargegenden, welche aus der Declinations-Tafel XIV. zu entnehmen gewiss viel Mühe machen würde.

\bigskip\Needspace{6\baselineskip}
\begin{center}§ 28.\quad \textls[120]{Beziehungen zwischen der Potential- und horizontalen Intensitäts-Karte.}\end{center}

Bei der Beschreibung der Tafeln I. und II. für die Linien gleicher Werthe von \(\frac{V}{R}\), § 25. 26., ist die Aufmerksamkeit besonders auf die Vertheilung von Licht und Schatten gerichtet worden, welche dadurch hervorgebracht wurde, dass die Linien in manchen Gegenden sich einander sehr nähern, in andern Gegenden von einander entfernen. Es ist diess geschehen, weil diese Vertheilung von Licht und Schatten sehr bedeutend ist in Beziehung auf die horizontale Intensität, was man leicht bemerken wird, wenn man jene Tafeln mit den Tafeln XI. und XII. für die horizontale Intensität vergleicht. Dem meisten Schatten entspricht die stärkste horizontale Intensität, dem meisten Licht die geringste horizontale Intensität. Auf Tafel I., welche den mitt-
\clearpage\SourceLeaf{391}\HistoricalHead{382}{L}{ATLAS DES ERDMAGNETISMUS.}
\noindent leren Erdgürtel von \(70^0\) nördlicher bis \(70^0\) südlicher Breite darstellt, lassen sich Stellen am Äquator wohl erkennen, wo der Schatten am stärksten ist, so klein auch der Unterschied ist und trotz der Unvollkommenheit der aus freier Hand gezogenen Linien. Die eine Stelle liegt westlich von Amerika, die andere in Ostindien, d.~i. in den Gegenden, welche Taf. XI. von den in sich selbst zurücklaufenden Linien für die horizontale Intensität \(=1000\) umschlossen sind. Auch fällt in die Augen, wie langsam das Licht zunimmt, wenn man von Amerika südöstlich bis \(70^0\) südlicher Breite \(340^0\) Länge herabgeht, d.~i. in der Gegend, wo die Linie der horizontalen Intensität 700 eine grosse Ausbeugung nach Süden macht. Dagegen nimmt das Licht weit schneller im südlichen Afrika zu, und die Gegend südöstlich von Afrika ist in grosser Ausdehnung fast gleich hell erleuchtet. Diess ist aber die Gegend, wo die Linie für die horizontale Intensität 600 eine Bucht nach Norden bildet. Endlich nach den beiden magnetischen Polen zu nimmt das Licht sehr schnell zu, weil der Abstand der Linien sehr schnell wächst. Es würde in diesen beiden Gegenden leicht sein, die Stellen herauszufinden, wo der Abstand der Linien gleich ist. Verbände man sie durch eine Linie, so erhielte man die auf der Karte XI. dargestellten Linien gleicher horizontaler Intensität. Überhaupt würde man sich durch einige solche Abmessungen bald überzeugen können (wenigstens wenn man das Liniensystem auf eine Kugel überträgt), dass die horizontale Intensität überall dem Abstande unserer Linien für gleiche Werthe von \(\frac{V}{R}\) umgekehrt proportional ist, was desto richtiger ist, je dichter diese Linien interpolirt werden.

In den beiden Polargegenden Taf. II., wo die Vertheilung von Licht und Schatten, welche durch die Potentiallinien hervorgebracht werden kann, nur gradweise angedeutet ist, ist die Vergleichung mit der Karte der Linien für gleiche horizontale Intensität noch leichter; denn die Grenzen der gradweisen Abstufungen von Licht und Schatten sind selbst Linien gleicher horizontaler Intensität.

\bigskip\Needspace{4\baselineskip}
\begin{center}\S\ 29.\quad\textls[120]{Beziehungen zwischen der Potentialkarte und den Karten der Linien für gleiche nördliche und westliche Intensität.}\end{center}

Die Beziehungen, welche wir zwischen der Karte der Gleichgewichtslinien Taf. I. und II. und der Karte Taf. XIII. und XIV. der isogonischen Linien,
\clearpage\SourceLeaf{392}\HistoricalHead{383}{R}{BEZIEHUNGEN ZWISCHEN I., II. UND V. BIS VII.}
\noindent so wie zwischen jener Karte und der Karte Taf. XI. und XII. der Linien gleicher horizontaler Intensität kennen gelernt haben, führen von selbst noch auf andere Beziehungen, welche zwischen jener Karte und der Karte Taf. V. bis VIII. der Linien gleicher nördlicher und westlicher Intensität Statt finden müssen und durch genauere Vergleichung der Karten leicht bestätigt werden können.

Nach §~27 ist die Richtung der Boussole überall senkrecht gegen die Richtung der Linien für gleiche Werte von \(\frac{V}{R}\); nach §~28 ist die horizontale Intensität nach der Richtung der Boussole dem Abstand jener Linien umgekehrt proportional.\enspace Aus beiden Sätzen zusammen ergiebt sich von selbst:

\noindent\hangindent=4em\hangafter=1\hspace*{2.5em}1) dass die nördliche Intensität dem Abstand der Gleichgewichtslinien nach der Richtung des Meridians umgekehrt proportional sei;

\noindent\hangindent=4em\hangafter=1\hspace*{2.5em}2) dass die westliche Intensität dem Abstand der Gleichgewichtslinien nach der auf den Meridian senkrechten Richtung umgekehrt proportional sei\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{\(n\) bezeichne die nördliche Intensität, \(\frac{h}{a}\) bezeichne die horizontale Intensität, welche dem Abstand \(a\) der Potentiallinien umgekehrt proportional ist, \(\delta\) bezeichne die Declination, \(N\) den Abstand der Potentiallinien nach der Richtung des Meridians, so ist
\[
n=\frac{h}{a}\cos\delta,\quad N=\frac{a}{\cos\delta},
\]
\noindent folglich \(n=\frac{h}{N}\), d.\,i. die nördliche Intensität dem Abstande der Potentiallinien nach der Richtung des Meridians umgekehrt proportional.\par
Was für die nördliche Kraft und den nördlichen Abstand, gilt auch für die westliche Kraft und den westlichen Abstand, wenn \(\sin\delta\) statt \(\cos\delta\) gesetzt wird.}\endgroup.

Auch diese Regeln sind desto richtiger und genauer, je mehr Linien nach dem Gesetze arithmetisch fortschreitender Werthe von \(\frac{V}{R}\) interpolirt werden. Wir wollen daher jene Regeln durch die Betrachtung der den mittleren Erdgürtel darstellenden Tafeln erläutern, weil jene Bedingung hier (in Taf. I.) mehr erfüllt ist, als in Taf. II. von den Polargegenden.

Was die Taf. V. der Linien gleicher nördlicher Intensität betrifft, so haben wir ihre Ähnlichkeit im mittleren Erdgürtel mit der Karte Taf. XI. der Linien gleicher horizontaler Intensität §~19 kennen gelernt, was sich nun erklärt aus der Betrachtung der Karte Taf. I. der Gleichgewichtslinien, weil
\clearpage\SourceLeaf{393}\HistoricalHead{384}{L}{ATLAS DES ERDMAGNETISMUS.}
\noindent wir sehen, dass die Linien dieser Karte in der Nähe des Äquators im Allgemeinen wenig von der Richtung von Osten nach Westen abweichen. Die Abstände dieser Linien nach der Richtung des Meridians sind daher den directen Abständen (nach der Richtung der Boussole) nahe gleich\SourceUncertain{,}{.} woraus sich erklärt, dass die diesen Abständen umgekehrt proportionale nördliche und horizontale Intensität sich hier wenig unterscheiden. Näher bei den magnetischen Polen finden sich aber Gegenden, wo die Linien in Taf. I. grössere Winkel mit der Richtung von Osten nach Westen machen, und daher bemerkt man dort auch eine grössere Verschiedenheit zwischen den Linien gleicher nördlicher und horizontaler Intensität, nämlich dass diese sich mehr krümmen als jene.

Was die Karte Taf. VII. für die Linien gleicher westlicher Intensität betrifft, so wurde §~17 zwischen ihr und der Karte Taf. XIII. für die Linien gleicher Declination eine grosse Ähnlichkeit bemerkt, wovon man nun in Karte Taf. I. den Grund leicht findet. Überall nämlich, wo die Linien der letzteren Karte genau von Osten nach Westen laufen, ist ihr Abstand nach dieser Richtung im Vergleich zum directen Abstand sehr gross (und würde verhältnissmässig noch grösser werden, wenn mehr Linien auf Taf. I. interpolirt würden), woraus nach dem Gesetze der umgekehrten Proportionalität dieser Abstände und der westlichen Intensität (welches desto richtiger ist, je dichter jene Linien in Taf. I. liegen) folgt, dass die westliche Intensität in allen diesen Puncten verschwindet. Nun verschwindet aber in allen diesen Puncten auch die Declination, weil die Boussole gerade nach Norden zeigt. Folglich müssen die Linien, welche alle jene Puncte verbinden, sowohl Linien verschwindender westlicher Intensität, als auch verschwindender Declination sein, wie schon §~7 und 17 gezeigt worden ist.

Wir wollen nur noch eine Gegend betrachten, wo die Karte Taf. VII. für die Linien gleicher westlicher Intensität von den Linien gleicher Declination Taf. XIII. beträchtlich abweicht, um ihre Verschiedenheit aus Karte Taf. I. zu erklären; nämlich in Afrika sehen wir in der einen Karte einen Kreuzungspunct zweier Linien gleicher Declination fast gerade an der nämlichen Stelle, wo in der andern Karte ein Maximum der westlichen Intensität liegt.

Betrachtet man \textls[120]{zuerst} den Raum zwischen \(0^0\) und \(10^0\) Länge von \(70^0\)
\clearpage\SourceLeaf{394}\HistoricalHead{385}{R}{BEZIEHUNGEN ZWISCHEN I., II. UND III., IV.; IX., X.}\HistoricalFoot{XII.}{49}
\noindent nördlicher bis \(70^0\) südlicher Breite, so bemerkt man leicht, dass die Linien in Karte Taf. I. in diesem ganzen Raume fast gleiche Neigung haben und mit den Parallelkreisen Winkel von nahe \(22^0\) bilden, was damit übereinstimmt, dass in der Declinationskarte die Linie von \(22^0\,13'\) Declination durch diesen Raum hindurchgeht. Nahe dieselbe Neigung der Linien in Taf. I. findet man auch in dem Raume, welcher zwischen zwei Linien liegt, die von \(70^0\) nördlicher Breite \(250^0\) und \(260^0\) Länge nach \(70^0\) südlicher Breite \(140^0\) und \(150^0\) Länge gezogen werden, was damit übereinstimmt, dass in der Declinationskarte auch durch diesen Raum eine andere Linie von \(22^0\,13'\) Declination geht, welche die erstere in \(13^0\) nördlicher Breite \(4^0\) Länge schneidet. Gehen wir von dieser Gegend aus nach den vier Richtungen, wo die Linien in Taf. I. fast gleiche Neigung behielten, so bemerken wir leicht, dass der \textls[120]{Abstand} der Linien in Taf. I. desto mehr wächst, je mehr wir uns von jener Gegend entfernen, folglich nimmt die horizontale Intensität und (wegen gleichbleibender Declination) auch die westliche Intensität (welche der horizontalen Intensität und dem Sinus der Declination proportional ist) ab, und es erklärt sich hieraus, dass in jener Gegend ein Maximum der westlichen Intensität lag, eben so wie, dass dort ein Kreuzungspunct zweier Linien gleicher Declination lag, beides blos aus der Betrachtung der Linien in Taf. I.

\vspace{3\baselineskip}\Needspace{6\baselineskip}
\noindent\S\,30.\quad\textls[120]{Beziehungen zwischen der Potentialkarte und den Karten für die Linien gleicher Dichtigkeit und gleicher verticaler Intensität.}

Bei den mannichfaltigen sehr einfachen und sehr merkwürdigen Beziehungen, welche wir so eben zwischen der Karte der Potentiale und den meisten andern Karten kennen gelernt haben, könnte man nun auch noch ähnliche Beziehungen zwischen jener Karte und den beiden letzten damit noch nicht verglichenen erwarten, nämlich der Karte der verticalen Intensität und der idealen Vertheilung, und vielleicht hoffen, dadurch einen Aufschluss über die am Ende \S~24 erwähnte sehr unerwartete Ähnlichkeit dieser beiden letzteren Karten untereinander zu gewinnen. Wenn gleich aber dort schon angekündigt ist, dass die Betrachtung der Potentiale wirklich über jenes merkwürdige Verhältniss Aufschluss gebe, so scheint doch hier dazu noch nicht der rechte Ort,
\clearpage\SourceLeaf{395}\HistoricalHead{386}{L}{ATLAS DES ERDMAGNETISMUS.}
\noindent weil wir uns hier auf die Betrachtung der \textls[120]{graphischen Darstellung} der Potentiale blos beschränken und daraus allein jenes merkwürdige Verhältniss nicht anschaulich erläutert werden kann. Man sehe vielmehr darüber weiter unten §~41, wo von der Zeichnung der Karte der idealen Vertheilung Rechenschaft gegeben wird, woraus der verlangte Aufschluss leicht erhalten werden kann.

\begin{center}\rule{6em}{.4pt}\end{center}

\bigskip\Needspace{6\baselineskip}
\begin{center}§~31.\quad\textls[120]{Einrichtung der Zahlentafeln.}\end{center}
Es sind auf der Oberfläche der Erde 1262 Puncte gewählt und für jeden nach der \textit{Theorie des Erdmagnetismus} von \textsc{Gauss} in den »Resultaten aus den Beobachtungen des magnetischen Vereins im Jahre 1838«[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Werke V, S. 119 ff.]}\endgroup] folgende \textls[120]{acht} Grössen berechnet worden:

\noindent\hspace*{.22\textwidth}1) der Werth des Potentials \(\frac{V}{R}\),\par
\noindent\hspace*{.22\textwidth}2) der Werth der nördlichen Intensität \(X\),\par
\noindent\hspace*{.22\textwidth}3) der Werth der westlichen Intensität \(Y\),\par
\noindent\hspace*{.22\textwidth}4) der Werth der verticalen Intensität \(Z\),\par
\noindent\hspace*{.22\textwidth}5) der Werth der Declination,\par
\noindent\hspace*{.22\textwidth}6) der Werth der Inclination,\par
\noindent\hspace*{.22\textwidth}7) der Werth der ganzen Intensität,\par
\noindent\hspace*{.22\textwidth}8) der Werth der horizontalen Intensität.\par

Diese 10096 nach der Theorie berechneten Werthe sind hierauf in \textls[120]{Tafeln} zusammengestellt, und \textls[120]{unmittelbar} nach diesen Tafeln sind durch Interpolation 8 von obigen 9 Karten entworfen worden. Die Karte Taf. III. und IV. aber, welche nicht unmittelbar nach obigen Tafeln construirt werden konnte, ist mit Hülfe einer weiter unten §~41 anzugebenden Regel \textls[120]{mittelbar} entworfen worden.

Die Lage obiger 1262 Orte auf der Erdoberfläche wird dadurch bestimmt, dass sie 5 Breitengrade und 10 Längengrade abstehen, und dass die Länge von Greenwich aus genommen wird.

Um die Übersicht und den Gebrauch der Tafeln zu erleichtern, ist folgende Ordnung und Einrichtung getroffen worden. Es sind diejenigen Ele-
\clearpage\SourceLeaf{396}\HistoricalHead{387}{R}{EINRICHTUNG DER ZAHLENTAFELN.}\HistoricalFoot{}{49*}
\noindent mente, welche für einen Punct oft zusammen gebraucht werden, für jeden Punct zusammengestellt worden. Diess gilt \textls[120]{erstens} von den Werthen der drei rechtwinkligen Componenten \(X\SourceUncertain{,}{.}\) \(Y\) und \(Z\) der magnetischen Kraft und den Werthen des Potentials \(\frac{V}{R}\), wovon sie abhängen. \textls[120]{Zweitens} gilt es von allen Elementen in derjenigen Form, wo sie unmittelbar mit der Erfahrung verglichen werden können, nämlich Declination, Inclination, horizontale und ganze Intensität. Die Werthe jener vier zu \textls[120]{theoretischen} Betrachtungen besonders geeigneten Elemente findet man in der \textls[120]{ersten Tafel} für jeden Punct zusammengestellt; die Werthe dieser vier zu \textls[120]{empirischen} Betrachtungen besonders geeigneten Elemente findet man eben so in der \textls[120]{zweiten Tafel} beisammen, wonach die Tafeln benannt sind:

\par\hangindent=3.2em\hangafter=1\hspace*{2em}1) Tafel für die berechneten Werthe von \(\frac{V}{R}\), \(X\), \(Y\) und \(Z\),

\par\hangindent=3.2em\hangafter=1\hspace*{2em}2) Tafel für die berechneten Werthe der Declination, Inclination, der ganzen und der horizontalen Intensität.

Jede Tafel zerfällt in zwei \textls[120]{Abtheilungen} für die nördliche und südliche Hemisphäre: die \textls[120]{erste} von \(90^0\) bis \(0^0\) nördlicher Breite, die \textls[120]{zweite} von \(0^0\) bis \(90^0\) südl. Breite.

Übrigens ist die Einrichtung so, dass, wie in den nach \textsc{Mercators} Projection entworfenen Karten, der Eingang in die Tafel für die geographische Länge von oben, für die geographische Breite von der Seite ist. In jedem einer bestimmten Länge und Breite entsprechenden Felde der Tafel stehen vier Zahlen, als die Werthe der in der Überschrift der Tafel genannten vier Elemente, in der nämlichen Ordnung, wie sie in der Überschrift genannt und am Seiteneingange der Tafel angedeutet sind.

Für die Pole, d. i. für \(+90^0\) und \(-90^0\) Breite, war es nicht nöthig, alle Werthe für alle Längen anzugeben, weil die Werthe von
\[
\frac{V}{R}\ \text{und}\ Z
\]
\noindent und für die
\begin{center}Inclination, ganze und horizontale Intensität\end{center}
\noindent in den Polen für alle Längen dieselben sind; die übrigen Werthe aber, von
\[
X\ \text{und}\ Y
\]
\begin{center}und von der Declination\end{center}
\clearpage\SourceLeaf{397}\HistoricalHead{388}{L}{ATLAS DES ERDMAGNETISMUS.}
\noindent in den Polen von der Länge \(\lambda\) so einfach abhängen, dass es in den Polen übersichtlicher schien, diese Abhängigkeit anzugeben, als die Werthe für alle einzelnen Längen selbst aufzuführen.

\bigskip\Needspace{6\baselineskip}
\begin{center}§ 32.\quad\textls[120]{Tafel für die berechneten Werthe von} \(\frac{V}{R}\), \(X\), \(Y\) \textls[120]{und} \(Z\).\end{center}
Diese Tafel nimmt den ersten Platz ein, weil die andere aus ihr abgeleitet ist. --- Die Längengrade sind über und unter den Columnen bemerkt, sie laufen von \(10^0\) zu \(10^0\) fort von \(0^0\) bis \(360^0\). \(0^0\) im Anfang oder \(360^0\) am Ende der Tafel bezeichnet die Länge von Greenwich. Von \(90^0\) zu \(90^0\) sind Hauptabtheilungen gemacht zur leichteren Orientirung in der langen Reihe von Columnen. --- Die Breitengrade sind am Rande links und rechts bemerkt, und zwar (in der ersten Abtheilung) die nördliche Breite als positiv, die südliche Breite (in der zweiten Abtheilung) als negativ. --- Neben der Breitenbestimmung ist die Ordnung angegeben, nach welcher die Elemente in der Tafel aufgeführt sind, zu oberst nämlich steht der Werth von \(\frac{V}{R}\), worauf der Reihe nach die nördliche Componente \(X\), die westliche \(Y\) und zu unterst die verticale \(Z\) folgt. --- Alle diese Werthe sind so ausgedrückt, dass 1000 der üblichen Einheit entspricht, nach welcher die ganze Intensität in London \(=1{,}372\) sein soll; alle sind mit dem Factor 0,0034941 zu multipliciren, wenn man Werthe nach dem in der \textit{Intensitas vis magneticae} festgesetzten absoluten Maasse erhalten will[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vergl. oben § 5, S. 344, 345.]}\endgroup]. --- Das positive Vorzeichen bedeutet vor \(X\) die nördliche, vor \(Y\) die westliche und vor \(Z\) die abwärts gerichtete Kraft, welche auf den Nordpol der Nadel wirkt, das negative Vorzeichen auf ähnliche Weise, dass diese Kraft südlich oder östlich oder aufwärts gerichtet ist.

\bigskip\Needspace{6\baselineskip}
\begin{center}§ 33.\quad\textls[120]{Tafel für die berechneten Werthe der Declination, Inclination,}\\ \textls[120]{der ganzen und der horizontalen Intensität.}\end{center}
In dieser zweiten Tafel sind die Längengrade darüber und darunter, die Breitengrade am Rande links und rechts eben so wie in der ersten Tafel angegeben. Auch hier ist neben der Breitenbestimmung jedesmal die Ordnung bemerkt, nach welcher die Elemente in der Tafel aufgeführt werden, zu oberst
\clearpage\SourceLeaf{398}\HistoricalHead{389}{R}{ZEICHNUNG DER KARTEN MIT HÜLFE DER TAFELN.}
\noindent nämlich steht die Declination, darauf folgt die Inclination, beide in Graden und Minuten. Unter der Inclination steht die ganze Intensität und zuletzt die horizontale Intensität, die beiden letzten Werthe nach der üblichen Einheit, nach welcher die ganze Intensität in London \(=1{,}372\) gesetzt wird, jedoch beide zur Vermeidung zu vieler Brüche mit 1000 multiplicirt. Auch sie sind mit dem Factor 0,0034941 zu multipliciren, wenn man Werthe nach dem in der \textit{Intensitas vis magneticae} festgesetzten absoluten Maasse erhalten will. --- Declination und Inclination sind \textls[120]{positiv} oder \textls[120]{negativ} gesetzt, dort zur Unterscheidung \textls[120]{westlicher} und \textls[120]{östlicher} Declination\SourceUncertain{.}{,} hier zur Unterscheidung der Neigung \textls[120]{abwärts} und \textls[120]{aufwärts} des Nordpols der Nadel.

\bigskip
\begin{center}\S\ 34.\quad \textls[120]{Zeichnung der Karten mit Hülfe der Tafeln.}\end{center}

Es ist leicht, mit Hülfe dieser Tafeln folgende Karten zu zeichnen, nämlich die Karten für die Linien
\begin{center}
\begin{tabular}{@{}c@{\hspace{4em}}c@{\quad}l@{\quad}l@{}}
\multicolumn{3}{@{}l@{\quad}}{gleicher Werthe von \(\frac{V}{R}\)\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .} & I. II.\\
--- & --- & der nördlichen Intensität \(X\) & V. VI.\\
--- & --- & der westlichen Intensität \(Y\) & VII. VIII.\\
--- & --- & der verticalen Intensität \(Z\) & IX. X.\\
--- & --- & der Declination\quad .\ \ .\ \ .\ \ . & XIII. XIV.\\
--- & --- & der Inclination .\ \ .\ \ .\ \ .\ \ .\ \ . & XV. XVI.\\
--- & --- & der ganzen Intensität\quad .\ \ . & XVII. XVIII.\\
--- & --- & der horizontalen Intensität . & XI. XII.\\
\end{tabular}
\end{center}

Blos die Karte der idealen Vertheilung des Magnetismus auf der Erdoberfläche [III., IV.] lässt sich nicht \textls[120]{unmittelbar} danach zeichnen; jedoch wird \S\ 41 eine Regel mitgetheilt werden, wie sie \textls[120]{mittelbar} danach gezeichnet werden kann.

Zur Zeichnung der \textls[120]{nördlichen} Polargegenden braucht man für die Linien gleicher Werthe von \(\frac{V}{R}\) und gleicher nördlicher, westlicher und verticaler Intensität blos die \textls[120]{erste Abtheilung} der ersten Tafel und zwar nur den oberen Theil von \(+90^0\) bis \(+60^0\) Breite. Zur Zeichnung der \textls[120]{südlichen} Polargegenden braucht man für dieselben Linien blos die \textls[120]{zweite Abtheilung} der ersten Tafel und zwar nur den unteren Theil von \(-60^0\) bis \(-90^0\) Breite. Zur Zeichnung des \textls[120]{mittleren Erdgürtels} braucht man für jene Linien zwar
\clearpage\SourceLeaf{399}\HistoricalHead{390}{L}{ATLAS DES ERDMAGNETISMUS.}
\noindent\textls[120]{beide Abtheilungen} der ersten Tafel, jedoch von der ersten nur den unteren Theil von \(+75^0\) bis \(0^0\) Breite, von der zweiten nur den oberen von \(0^0\) bis \(-75^0\) Breite. --- Dasselbe gilt von der Zeichnung der Linien gleicher Declination, Inclination, ganzer und horizontaler Intensität in Bezug auf die beiden Abtheilungen der zweiten Tafel.

Zur Zeichnung einer Linie sucht man zuerst die nächst grösseren und kleineren Werthe in benachbarten Feldern der Tafel auf, zwischen welchen der Werth für die Linien enthalten ist. Z. B. wenn in der nördlichen Polargegend die Linie gezeichnet werden soll, in welcher \(+800\) der Werth von \(\frac{V}{R}\) ist, so findet man in der Tafel den Werth von \(\frac{V}{R}\)

\begin{center}
\begin{tabular}{c|r@{\ }l|r@{\ }l|r@{\ }l}
{\footnotesize No.} & \multicolumn{2}{c|}{\footnotesize für} & \multicolumn{2}{c|}{\footnotesize grösser} & \multicolumn{2}{c}{\footnotesize kleiner}\\
\hline
1. & \(0^0\) & Länge & \(+70^0\) & Br. & \(+65^0\) & Br.\\
2. & \(10^0\) & --- & \(+70^0\) & --- & \(+65^0\) & ---\\
3. & \(20^0\) & --- & \(+70^0\) & --- & \(+65^0\) & ---\\
4. & \(30^0\) & --- & \(+70^0\) & --- & \(+65^0\) & ---\\
5. & \(+70^0\) & Breite & \(30^0\) & L. & \(40^0\) & L.\\
6. & \(40^0\) & Länge & \(+75^0\) & Br. & \(+70^0\) & Br.\\
7. & \(50^0\) & --- & \(+75^0\) & --- & \(+70^0\) & ---\\
8. & \(+70^0\) & Breite & \(60^0\) & L. & \(50^0\) & L.\\
9. & \(60^0\) & Länge & \(+70^0\) & Br. & \(+65^0\) & Br.\\
 & \multicolumn{2}{c|}{u. s. w.} & \multicolumn{2}{c|}{u. s. w.} & \multicolumn{2}{c}{u. s. w.}\\
\end{tabular}
\end{center}

Darauf \textls[120]{interpolirt} man zwischen diesen grösseren und kleineren Werthen und findet zwischen je zweien einen Punct, für welchen der Werth von \(\frac{V}{R}\) \(=+800\) ist und der folglich ein Punct der Linie ist. Diese Puncte kommen nahe genug zu liegen, dass eine durch alle Puncte frei hindurchgezogene Linie von der gesuchten Linie nicht merklich abweichen kann. Bei der Interpolation ist bald die Länge bekannt und blos die Breite wird gesucht (in obigem Beispiel z. B. für den 1. 2. 3. 4. 6. 7. 9ten Punct), bald ist die Breite bekannt und die Länge wird gesucht (in obigem Beispiele für den 5. und 8ten Punct).
\clearpage\SourceLeaf{400}\HistoricalHead{391}{R}{INTERPOLATION ZWISCHEN DEN WERTHEN DER TAFELN.}
\begin{center}§ 35.\quad\textls[120]{Interpolation zwischen den Werthen der Tafeln.}\end{center}
In der Regel kann man nach dem Gesetz der Proportionalität interpoliren, z. B. wenn man aus den Tafeln hat:
\[
\begin{array}{r@{\;}l@{\quad}c@{\quad}l@{\quad}c@{\quad}l}
\frac{V}{R} & =+794{,}1 & \text{in} & 0^0 & \text{Länge} & +65^0\ \ \text{Breite}\\[1ex]
\frac{V}{R} & =+820{,}2 & \text{—} & 0^0 & \text{—} & +70^0\qquad\text{—}
\end{array}
\]
\noindent und man sucht in \(0^0\) Länge die Breite, für welche
\[
\frac{V}{R}=800
\]
\noindent ist, so findet man diese Breite durch Interpolation nach dem Gesetz der Proportionalität
\[
+65^0+\frac{5{,}9}{26{,}1}\cdot5^0=66^0\,8'.
\]
In einzelnen Fällen genügt aber diese Regel nicht, insbesondere nahe bei Maximis, Minimis und Kreuzungspuncten. Dann ist es meist am bequemsten, nach einer sehr einfachen, von Herrn Hofrath \textsc{Gauss} gegebenen Regel, nach welcher noch die zweiten und dritten Differenzen berücksichtigt werden, in der Tafel \textls[120]{zuerst} für die Mitte der gegebenen Längen oder Breiten ein Glied zu interpoliren, \textls[120]{sodann} zwischen diesem neuen und einem der in der Tafel gegebenen Werthe blos nach dem Gesetz der Proportionalität zu interpoliren. Jene Regel möge in folgendem Beispiele dargestellt werden.

Es wird für Karte V. in \(0^0\) Breite die Länge gesucht, für welche der Werth von \(\mathbf{X}=+800\) ist. Die Tafel giebt für
\[
\begin{array}{l@{\quad}c@{\quad}r|l}
20^0 & \text{Länge} & \mathbf{X}=+789{,}9 & \raisebox{-1.6ex}{$+\phantom{1}5{,}1$}\\
30^0 & \text{—} & \mathbf{X}=+795{,}0 & \raisebox{-1.6ex}{$+14{,}5$}\\
40^0 & \text{—} & \mathbf{X}=+809{,}5 & \raisebox{-1.6ex}{$+23{,}9$}\\
50^0 & \text{—} & \mathbf{X}=+833{,}4 &
\end{array}
\]
\noindent wo die Ungleichheit der hinter dem Striche bemerkten Unterschiede beweist, dass die Interpolation nach dem Gesetze der Proportionalität nicht genügt.

\noindent\hspace*{2\parindent}\textls[120]{Zuerst} wird nun ein Glied für \(35^0\) Länge nach folgender Regel interpolirt:
{\leftskip=4\parindent\noindent das Mittel aus den beiden mittleren Werthen vom Mittel aus den beiden äusseren Werthen um den 8ten Theil ihrer Differenz entfernt giebt den gesuchten Interpolationswerth.\par}
\clearpage\SourceLeaf{401}\HistoricalHead{392}{L}{ATLAS DES ERDMAGNETISMUS.}
Im vorliegenden Beispiele ist nun
\begin{quote}
\(+802{,}25\) das Mittel aus den beiden mittleren Werthen,\\
\(+811{,}65\) das Mittel aus den beiden äusseren Werthen.
\end{quote}
Der 8te Theil ihrer Differenz \(\left(\frac{9{,}4}{8}=1{,}175\right)\) muss vom ersteren Mittel \textls[120]{abgezogen} werden, um es von dem anderen zu entfernen; folglich ist
\[
+802{,}25-1{,}175=+801{,}075
\]
\noindent der gesuchte Interpolationswerth für \(35^0\) Länge.

\textls[120]{Sodann} wird nun zwischen diesem neuen und einem der beiden nächsten in der Tafel gegebenen Werthe nach dem Gesetz der Proportionalität interpolirt, also zwischen
\[
\begin{aligned}
X&=+795{,}0\ \text{ für }30^0\text{ Länge und}\\
X&=+801{,}075\ \text{ für }35^0\text{ Länge,}
\end{aligned}
\]
\noindent und es ergiebt sich, dass in \(0^0\) Breite \textls[120]{die gesuchte Länge}, für welche \(X=+800\),
\[
35^0-\frac{1{,}075}{6{,}075}\cdot5^0=34^0\,7'
\]
\noindent ist. Hin und wieder wurde eine nochmalige Halbirung des Intervalls nach obiger Regel vorgenommen. ---

Schliesslich mögen noch einige Bemerkungen darüber Platz finden, wie die Lage einzelner merkwürdiger Puncte (Maxima, Minima und Kreuzungspuncte) aus den Tafeln gefunden worden ist.

Die Gegend, in welcher ein Element einen grössten Werth erreicht, zeichnet sich in der Tafel der berechneten Werthe desselben dadurch aus, dass hier eine Zahl grösser ist, als die sie zunächst umgebenden. Heben wir z. B. aus der Tafel für die berechneten Werthe von \(Z\) folgende Stelle heraus:
\begin{center}
\begin{tabular}{r|c|c|c}
 & {\small\(250^0\)} & {\small\(260^0\)} & {\small\(270^0\)}\\
\hline
\(+70^0\) & \(1722{,}64\) & \(1719{,}87\) & \(1710{,}08\)\\
\(+65^0\) & \(1736{,}29\) & \(1737{,}84\) & \(1729{,}39\)\\
\(+60^0\) & \(1739{,}64\) & \(1747{,}45\) & \(1742{,}18\)\\
\(+55^0\) & \(1727{,}72\) & \(1742{,}99\) & \(1742{,}72\)\\
\(+50^0\) & \(1695{,}60\) & \(1719{,}42\) & \(1725{,}75\)
\end{tabular}
\end{center}
\clearpage\SourceLeaf{402}\HistoricalHead{393}{R}{INTERPOLATION ZWISCHEN DEN WERTHEN DER TAFELN.}\HistoricalFoot{XII.}{50}
\noindent so finden wir, dass in der Nähe von \(60^0\) nördlicher Breite und \(260^0\) Länge ein Maximum Statt finden muss. Um dieses Maximum und seinen Ort zu finden, suchen wir die grössten Werthe von \(Z\) in den drei diesem Maximum zunächst liegenden Meridianen von \(250^0\), \(260^0\), \(270^0\) auf. Wir stellen nämlich auf jedem derselben die Beziehung zwischen den Änderungen von \(Z\) in der Nähe seines grössten Werthes und den correspondirenden Differenzen der Breite von derjenigen, wo sich in unserer Tafel der grösste Werth von \(Z\) findet, durch eine Interpolationsformel dar. Bezeichnen wir die Änderungen von \(Z\) durch \(\triangle Z\), die Änderungen der Breite \(\varphi\) durch \(\triangle\varphi\), wobei wir \(5^0\) als Einheit betrachten, so erhalten wir für
\[
\begin{aligned}
&250^0\ \text{Länge}\quad\triangle Z=+4{,}3\,\triangle\varphi-7{,}6\,\triangle\varphi^2,\\
&260^0\ \text{Länge}\quad\triangle Z=-2{,}6\,\triangle\varphi-7{,}0\,\triangle\varphi^2,\\
&270^0\ \text{Länge}\quad\triangle Z=+8{,}2\,\triangle\varphi-8{,}8\,\triangle\varphi^2.
\end{aligned}
\]
\noindent In den beiden ersten Meridianen liegt der grösste Werth am nächsten bei \(60^0\) Breite, in dem dritten bei \(55^0\). Nun sucht man das Maximum von \(\triangle Z\) für jede dieser drei Formeln und findet für
\[
\begin{aligned}
&250^0\ \text{Länge}\quad\triangle Z=+1{,}54\,\triangle\varphi=+0{,}280=+1^0,\,40,\\
&260^0\ \text{Länge}\quad\triangle Z=+0{,}26\,\triangle\varphi=-0{,}186=-0^0,\,93,\\
&270^0\ \text{Länge}\quad\triangle Z=+1{,}91\,\triangle\varphi=+0{,}466=+2^0,\,33.
\end{aligned}
\]
\noindent Indem wir diese Werthe von \(\triangle Z\) zu den grössten in unseren 3 Meridianen addiren, erhalten wir die Maxima auf denselben für
\[
\begin{aligned}
&250^0\ \text{Länge}\quad Z=1740{,}98\quad\text{in}\quad61^0{,}40\quad\text{Breite,}\\
&260^0\ \text{Länge}\quad Z=1747{,}71\quad\text{in}\quad59{,}07\quad\ \text{Breite,}\\
&270^0\ \text{Länge}\quad Z=1744{,}63\quad\text{in}\quad57{,}33\quad\ \text{Breite.}
\end{aligned}
\]
\noindent Stellt man nun eine Formel auf für diese drei Werthe von \(Z\) und den zugehörigen Unterschieden der Längen von \(260^0\), indem man diese durch \(\triangle\lambda\) bezeichnet und \(10^0\) als Einheit annimmt, so erhält man
\[
Z=1747{,}71+2{,}18\,\triangle\lambda-5{,}35\,\triangle\lambda^2,
\]
\noindent und der hieraus sich ergebende grösste Werth von \(Z\) ist das gesuchte Maximum. Man findet so \(Z=1747{,}93\) und \(\triangle\lambda=+0{,}204=+2^0{,}04\), die Länge selbst also \(262^0{,}04\). Um endlich die correspondirende Breite zu erhalten, sucht
\clearpage\SourceLeaf{403}\HistoricalHead{394}{L}{ATLAS DES ERDMAGNETISMUS.}
\noindent man die Beziehung zwischen den Breiten, denen in unseren drei Meridianen die Maxima von \(Z\) entsprechen, und den Unterschieden der Längen von \(260^0\), bei welchen man wieder \(10^0\) als Einheit betrachtet, also in unserem Falle
\[
\varphi=59^0{,}07-2{,}03\,\triangle\lambda+0{,}3\,\triangle\lambda^2.
\]
\noindent Setzt man hier \(\triangle\lambda=+\,0{,}204\), welchem Werth das absolute Maximum von \(Z\) entspricht, so erhält man \(\varphi=58^0{,}78\) als correspondirende Breite.

Ganz auf dieselbe Art verfährt man bei Bestimmung eines Minimums.

Ein Kreuzungspunct zeichnet sich dadurch aus, dass, wenn man durch ihn zwei auf einander senkrecht stehende Linien zieht und diese nicht etwa mit den sich kreuzenden Linien selbst zusammenfallen, dieser Punct auf der einen Linie einem grössten, auf der andern einem kleinsten Werthe der Function entspricht. Als zwei Linien dieser Art nehmen wir den Meridian und Parallelkreis des Punctes an. Die Betrachtung der Werthe der Function in dieser Gegend zeigt nun, ob dem Meridiane das Maximum und dem Parallelkreise das Minimum entspricht, oder ob das Umgekehrte Statt findet. Im ersten Falle sucht man, wie bei der Bestimmung eines Maximums, auf den drei nächsten Meridianen die Maxima und die ihnen zugehörigen Breiten, stellt dann eine Interpolationsformel zwischen diesen Maximis und den zugehörigen Längen auf und bestimmt aus dieser die Länge, welcher ein Minimum der Function entspricht, und dieses Minimum selbst. Das Minimum giebt dann den Werth der Function, für welchen ein Kreuzungspunct Statt findet, die gefundene Länge ist die ihm entsprechende. Seine Breite wird auf dieselbe Art gefunden, wie die Breite eines absoluten Maximums.

Auf ähnliche Art verfährt man, wenn der Punct im Meridiane ein Minimum, im Parallelkreise ein Maximum ist.

Auf diese Art werden die merkwürdigen Puncte aus den Werthen, welche die Function in neun ihnen nahe liegenden Puncten hat, bestimmt; in mehreren Fällen wurden sie aus 25 Werthen berechnet, indem man die Interpolationsformeln aus fünf Gliedern bestehen liess.
\clearpage\SourceLeaf{404}\HistoricalHead{395}{R}{BEZIEHUNGEN ZWISCHEN DEN WERTHEN IN DEN ZAHLENTAFELN.}\HistoricalFoot{}{50*}
\begin{center}\S~36.\ \textls[120]{Beziehungen der Werthe der Declination, Inclination und der ganzen und horizontalen Intensität in der zweiten Tafel auf die in der ersten Tafel enthaltenen Werthe von} \(X\), \(Y\) \textls[120]{und} \(Z\).\end{center}

Man bezeichne die Declination mit \(\delta\), die horizontale Intensität mit \(\omega\), so hat man bekanntlich folgende Beziehungen:
\[
X=\omega\cos\delta,\quad Y=\omega\sin\delta,
\]
\noindent wonach die in der zweiten Tafel enthaltenen Werthe der Declination \(\delta\) und horizontalen Intensität \(\omega\) aus den in der ersten Tafel enthaltenen Werthen von \(X\) und \(Y\) berechnet werden können und wirklich berechnet worden sind.

Bezeichnet man ferner die Inclination mit \(i\), die ganze Intensität mit \(\psi\), so hat man bekanntlich folgende Beziehungen:
\[
\omega=\psi\cos i,\quad Z=\psi\sin i,
\]
\noindent wonach die in der zweiten Tafel enthaltenen Werthe der Inclination \(i\) und der ganzen Intensität \(\psi\) aus den in der ersten Tafel enthaltenen Werthen von \(Z\) und aus den schon gefundenen Werthen der horizontalen Intensität \(\omega\) berechnet werden können und wirklich berechnet worden sind.

Man sieht hiernach, wie alle in der zweiten Tafel enthaltenen Werthe, nämlich der Declination, Inclination und der ganzen und horizontalen Intensität, aus den in der ersten Tafel enthaltenen Werthen von \(X\), \(Y\) und \(Z\) abgeleitet worden sind.

\bigskip
\begin{center}\S~37.\ \textls[120]{Beziehungen der Werthe von} \(X\) \textls[120]{und} \(Y\)\\ \textls[120]{zu den Werthen von} \(\frac{V}{R}\) \textls[120]{in der ersten Tafel.}\end{center}

Es finden merkwürdige Beziehungen zwischen den Werthen von \(X\) und \(Y\) zu den Werthen von \(\frac{V}{R}\) in der ersten Tafel Statt, welche Aufmerksamkeit verdienen, wenn man die Gesetzmässigkeit, welche in diesen Tafeln herrscht, übersehen will. Diese merkwürdigen Beziehungen entdeckt man leicht, wenn man die Differenzen der Werthe von \(\frac{V}{R}\) für einerlei Länge und verschiedene Breiten oder für einerlei Breite und verschiedene Längen, jene mit den Werthen von \(X\), diese mit den Werthen von \(Y\) vergleicht. Z. B. vergleiche man folgende einem Breitenunterschiede von \(10^0\) entsprechenden \textls[120]{Differenzen} der Werthe von \(\frac{V}{R}\) mit den beigesetzten Werthen von \(X\):
\clearpage\SourceLeaf{405}\HistoricalHead{396}{L}{ATLAS DES ERDMAGNETISMUS.}
\begin{center}
\begin{tabular}{c|c|c|cc}
\textbf{Länge} & \textbf{Breite} & \textbf{Differenzen} & \(\boldsymbol{X}\) & \textbf{Verhältniss}\\
\hline
\(0^0\) & \(+65^0\) & \(+56{,}4\) & \(323{,}4\) & \(1:5{,}73\)\\
\(0^0\) & \(+60^0\) & \(+65{,}0\) & \(371{,}8\) & \(1:5{,}72\)\\
\(0^0\) & \(+55^0\) & \(+73{,}8\) & \(422{,}2\) & \(1:5{,}72\)\\
\(0^0\) & \(+50^0\) & \(+82{,}9\)\,[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup] & \(474{,}9\) & \(1:5{,}73\)
\end{tabular}
\end{center}
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Die Originalausgabe hat in der »Differenzen« überschriebenen Spalte die offenbar unrichtigen Zahlen\par{\centering 32,40; 371,8; 422,3; 474,9.\par}\noindent Die im Text von uns dafür eingetragenen Zahlen sind in der Weise berechnet, dass bei jeder der vier in Betracht kommenden Breiten \(\varphi=65^0,\ 60^0,\ 55^0,\ 50^0\) der Unterschied zwischen den in der ersten Tafel angegebenen Werten von \(\frac{V}{R}\) für \(\varphi+5^0\) und \(\varphi-5^0\) genommen wurde. Dividiert man diese Zahlen jeweils durch den entsprechenden Wert von \(X\), so erhält man in der Tat die in der letzten Spalte angegebenen Verhältniswerte. --- In der Spalte der \(X\) hat die Originalausgabe an erster Stelle (für die Breite \(\varphi=65^0\)) statt des in der ersten Tafel verzeichneten Wertes 323,4 den Wert 322,4.]}\endgroup
\noindent Man sieht, dass das zuletzt angegebene Verhältniss nahe constant ist, es ist das Verhältniss des Breitenunterschieds (\(=10^0\)), für welchen die angegebenen Differenzen gelten, zum Halbmesser (\(=57^0{,}295\ \ldots\)). Hiernach kann man also die Werthe von \(X\) aus den Differenzen der Werthe von \(\frac{V}{R}\) \textls[120]{näherungsweise} berechnen, wenn man letztere durch die in Theilen des Erdhalbmessers angegebenen Breitendifferenzen dividirt; \textls[120]{genau} berechnet man die Werthe von \(X\), wenn man Differentiale statt Differenzen nimmt.

Dieselben Beziehungen, wie zwischen den Werthen von \(X\) und den Differenzen oder Differentialen von \(\frac{V}{R}\) bei veränderlicher Breite, gelten auch zwischen den Werthen von \(Y\) und den Differenzen oder Differentialen von \(\frac{V}{R}\) bei veränderlicher Länge, was man sich durch eine ähnliche Betrachtung der Tafeln veranschaulichen kann.

\bigskip\bigskip
\begin{center}§ 38.\quad\textls[120]{Ausdruck der Abhängigkeit des Potentials} \(\frac{V}{R}\)\\
\textls[120]{von Länge und Breite.}\end{center}

Die in der Tafel enthaltenen Werthe von \(X\) und \(Y\) sind nicht aus den in der Tafel enthaltenen Werthen von \(\frac{V}{R}\) und deren Differenzen nach Breite und Länge abgeleitet worden, weil sie daraus \textls[120]{nicht genau} berechnet werden konnten, sondern sind auf eine ähnliche Weise berechnet worden wie \(\frac{V}{R}\) selbst. Die
\clearpage\SourceLeaf{406}\HistoricalHead{397}{R}{AUSDRUCK VON \(V/R\) DURCH LÄNGE UND BREITE.}
\noindent Theorie bot dazu den \textls[120]{Ausdruck der Abhängigkeit von Länge und Breite} für \(\frac{V}{R}\) dar, welcher ausser Länge und Breite blos constante Zahlencoefficienten enthält.

Hat man einen solchen \textls[120]{Ausdruck}, so kann man \textls[120]{erstens} für jede gegebene Länge und Breite den Werth von \(\frac{V}{R}\) selbst berechnen; \textls[120]{zweitens} kann man jenen Ausdruck in Beziehung auf die \textls[120]{Breite differentiiren} und erhält dadurch einen genauen Ausdruck der Abhängigkeit von Länge und Breite für \(X\), welcher dazu dient, für jede gegebene Länge und Breite den Werth von \(X\) zu berechnen; \textls[120]{drittens} kann man jenen Ausdruck in Beziehung auf die \textls[120]{Länge differentiiren} und leitet daraus einen genauen Ausdruck der Abhängigkeit von Länge und Breite für \(Y\) ab, welcher dazu dient, für jede gegebene Länge und Breite den Werth von \(Y\) zu berechnen; \textls[120]{viertens} kann jener Ausdruck nach einer von der Theorie dargebotenen Regel endlich auch benutzt werden, um ausser den horizontalen Componenten \(X\) und \(Y\) auch die verticale Componente \(Z\) der erdmagnetischen Kraft in ihrer Abhängigkeit von Länge und Breite auszudrücken, und dieser Ausdruck von \(Z\) dient dazu, für jede gegebene Länge und Breite den Werth von \(Z\) zu berechnen. Siehe den folgenden §.

Hiernach können also alle magnetischen Kräfte auf der ganzen Erdoberfläche vollständig aus dem einzigen Ausdruck der Abhängigkeit von Länge und Breite, welchen die Theorie für das Potential \(\frac{V}{R}\) darbietet, abgeleitet werden. Es ist aber bemerkt worden, dass dieser Ausdruck ausser der darin als variable Grössen vorkommenden Länge und Breite nur \textls[120]{constante Zahlencoefficienten} enthalte, wonach man also sagen kann, dass, wenn diese \textls[120]{Zahlen} bekannt sind, \textls[120]{zuerst alle Werthe} von \(\frac{V}{R}\) für die ganze Erdoberfläche, \textls[120]{ferner} alle Werthe von \(X\), \(Y\) und \(Z\), und \textls[120]{endlich} hieraus alle Werthe der Declination, Inclination und der ganzen und horizontalen Intensität für jede beliebige Stelle der Erdoberfläche berechnet werden können, --- kurz, dass man die vollständige Kenntniss aller magnetischen Kräfte auf der Erde durch die Kenntniss jener \textls[120]{Zahlen} erhält. Diese \textls[120]{Zahlen} --- aus denen ursprünglich auch alle in den vorliegenden Tafeln enthaltenen Werthe abgeleitet sind --- werden deshalb
\begin{center}\textls[120]{die Elemente der Theorie des Erdmagnetismus}\end{center}
\noindent genannt.
\clearpage\SourceLeaf{407}\HistoricalHead{398}{L}{ATLAS DES ERDMAGNETISMUS.}
\begin{center}\S~39.\quad\textls[120]{Elemente der Theorie des Erdmagnetismus.}\end{center}

Herr Hofrath \textsc{Gauss} hat nun in seiner \textit{Theorie des Erdmagnetismus} diese \textls[120]{Elemente} der Theorie des Erdmagnetismus aus der Erfahrung abgeleitet und nach der Wahrscheinlichkeitsrechnung folgende Werthe für sie gefunden[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Werke V, S. 150.]}\endgroup]:

\begin{center}
\begin{tabular}{r@{\quad}l@{\,}r@{\hspace{6em}}r@{\quad}l@{\,}r}
1. & $+$ & $925{,}782$ & 13. & $+$ & $0{,}493$\\
2. & $-$ & $22{,}059$ & 14. & $-$ & $73{,}193$\\
3. & $-$ & $18{,}868$ & 15. & $-$ & $45{,}791$\\
4. & $-$ & $108{,}855$ & 16. & $-$ & $39{,}010$\\
5. & $+$ & $89{,}024$\rlap{[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\endgroup]} & 17. & $-$ & $22{,}766$\\
6. & $-$ & $144{,}913$ & 18. & $+$ & $42{,}573$\\
7. & $+$ & $122{,}936$ & 19. & $+$ & \SourceUncertain{$1{,}396$}{$1.396$}\\
8. & $+$ & $152{,}589$ & 20. & $+$ & $19{,}774$\\
9. & $-$ & $178{,}744$ & 21. & $-$ & $18{,}750$\\
10. & $-$ & $6{,}030$ & 22. & $-$ & $0{,}178$\\
11. & $+$ & $47{,}794$ & 23. & $+$ & $4{,}127$\\
12. & $+$ & $64{,}112$ & 24. & $+$ & $3{,}175$
\end{tabular}
\end{center}
\begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Die Originalausgabe hat hier irrtümlich 98,024.]}\endgroup

Dabei hat er zugleich angegeben, wie diese Zahlen mit der als variabele Grössen betrachteten Länge und Breite zu verbinden seien, um den gesuchten allgemeinen Ausdruck von \(\frac{V}{R}\) zu erhalten. Man bezeichne die Länge mit \(\lambda\), die Breite mit \(u\) und bilde daraus mit obigen Zahlen folgende Ausdrücke:

\noindent\hspace*{3em}\textls[120]{erstens}:
\[
\begin{aligned}
&+925{,}782\sin u\\
&+(89{,}024\cos\lambda-178{,}744\sin\lambda)\cos u,
\end{aligned}
\]
\noindent\hspace*{3em}\textls[120]{zweitens}:
\[
\begin{aligned}
&-22{,}059\,(\sin u^2-{}^1\!/\!{}_3)\\
&-(144{,}913\cos\lambda+6{,}030\sin\lambda)\sin u\cos u\\
&+(0{,}493\cos 2\lambda-39{,}010\sin 2\lambda)\cos u^2,
\end{aligned}
\]
\clearpage\SourceLeaf{408}\HistoricalHead{399}{R}{ELEMENTE DER THEORIE DES ERDMAGNETISMUS.}
\indent\textls[120]{drittens:}
\begin{align*}
&-18{,}868\,(\sin u^3-{}^{3}\!/\!{}_{5}\sin u)\\
&+(122{,}936\cos\lambda+47{,}794\sin\lambda)\,(\sin u^2-{}^{1}\!/\!{}_{5})\cos u\\
&-(73{,}193\cos2\lambda+22{,}766\sin2\lambda)\sin u\cos u^2\\
&+(1{,}396\cos3\lambda-18{,}750\sin3\lambda)\cos u^3,
\end{align*}
\indent\textls[120]{viertens:}
\begin{align*}
&-108{,}855\,(\sin u^4-{}^{6}\!/\!{}_{7}\sin u^2+{}^{3}\!/\!{}_{35})\\
&-(152{,}589\cos\lambda-64{,}112\sin\lambda)\,(\sin u^3-{}^{3}\!/\!{}_{7}\sin u)\cos u\\
&-(45{,}791\cos2\lambda-42{,}573\sin2\lambda)\,(\sin u^2-{}^{1}\!/\!{}_{7})\cos u^2\\
&+(19{,}774\cos3\lambda-0{,}178\sin3\lambda)\sin u\cos u^3\\
&+(4{,}127\cos4\lambda+3{,}175\sin4\lambda)\cos u^4.
\end{align*}
\noindent Bezeichnet man diese 4 Ausdrücke der Reihe nach mit
\[
P^{\mathrm{I}},\ P^{\mathrm{II}},\ P^{\mathrm{III}},\ P^{\mathrm{IV}};
\]
\noindent so giebt ihre \textls[120]{Summe} den gesuchten Ausdruck der Abhängigkeit von Länge und Breite für \(\frac{V}{R}\)\,[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vergl. Werke V, S. 151.]}\endgroup]:
\[
\frac{V}{R}=P^{\mathrm{I}}+P^{\mathrm{II}}+P^{\mathrm{III}}+P^{\mathrm{IV}}.
\]
\noindent Ausser den Ausdrücken der Abhängigkeit von Länge und Breite, die man hieraus für die \textls[120]{horizontalen} Componenten \(X\) und \(Y\) ableitet, findet man auch nach Vorschrift der Theorie den Ausdruck der Abhängigkeit von Länge und Breite für die \textls[120]{verticale} Componente \(Z\) auf folgende einfache Weise[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Vergl. Werke V, S. 152.]}\endgroup]:
\[
Z=2P^{\mathrm{I}}+3P^{\mathrm{II}}+4P^{\mathrm{III}}+5P^{\mathrm{IV}}.
\]

\bigskip\Needspace{6\baselineskip}
\begin{center}§ 40.\quad\textls[120]{Berechnung der in der ersten Tafel enthaltenen Werthe}\\ \textls[120]{von} \(\frac{V}{R}\), \(X\), \(Y\) \textls[120]{und} \(Z\).\end{center}

Die wirkliche Ausführung der Rechnung nach den gegebenen Ausdrücken von \(\frac{V}{R}\), \(X\), \(Y\) und \(Z\), indem man darin für Länge und Breite bestimmte Werthe substituirt (z. B. für die Länge die Werthe \(0^0\), \(10^0\), \(20^0\), \(30^0\), \(\ldots\ 350^0\), für die Breite \(+90^0\), \(+85^0\), \(+80^0\), \(+75^0\), \(+\cdots-90^0\)), hat zwar an sich keine
\clearpage\SourceLeaf{409}\HistoricalHead{400}{L}{ATLAS DES ERDMAGNETISMUS.}
\noindent Schwierigkeit, würde aber viele Mühe machen. Daher möge hier nur bemerkt werden, dass Herr Hofrath \textsc{Gauss} diese Rechnung durch \textls[120]{Hülfstafeln} sehr erleichtert hat, die er seiner \textit{Theorie des Erdmagnetismus} (Resultate etc. 1838) beigefügt[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Werke V, S. 181---193.]}\endgroup] und zu deren Gebrauch er daselbst Anweisung gegeben hat, worauf zu verweisen hier genügt.

\bigskip\Needspace{6\baselineskip}
\begin{center}§ 41.\quad \textls[120]{Benutzung der in der ersten Tafel enthaltenen Werthe von} \(\frac{V}{R}\) \textls[120]{und} \(Z\) \textls[120]{für die ideale Vertheilung des Magnetismus auf der Erdoberfläche.}\end{center}
Es ist oben § 23, 24 die Karte Taf. III. und IV. beschrieben worden, welche die ideale Vertheilung des Magnetismus auf der Erdoberfläche darstellt. Auch ist dort der Zweck und die Bedeutung dieser Karte erläutert worden. Es ist aber noch nicht erklärt worden, wie diese Karte entstanden ist. Von allen übrigen Karten wissen wir nach § 31\,ff., dass sie \textls[120]{unmittelbar} nach den für sie berechneten Zahlentafeln entworfen worden sind; für die Karte Taf. III. und IV. wurde aber auf diesen § verwiesen, wo eine Regel gegeben werden sollte, mit deren Hülfe auch diese Karte \textls[120]{mittelbar} nach jenen Tafeln construirt werden könnte. Herr Hofrath \textsc{Gauss} hat diese Regel in der \textit{Allgemeinen Theorie des Erdmagnetismus} § 32[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Die Originalausgabe hat hier irrtümlich § 12; siehe Werke V, S. 165, 166.]}\endgroup] (Resultate etc. 1838. S. 46, 47) angegeben, wo es heisst:

{\leftskip=4em\noindent »Die Art der wirklichen Vertheilung der magnetischen Flüssigkeiten in der Erde bleibt nothwendigerweise unbestimmt. In der That kann nach einem allgemeinen Theorem, welches bereits in der \textit{Intensitas} Art. 2[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{Werke V, S. 87.]}\endgroup] erwähnt ist und bei einer andern Gelegenheit ausführlich behandelt werden soll, anstatt jeder beliebigen Vertheilung der magnetischen Flüssigkeiten innerhalb eines körperlichen Raumes allemal substituirt werden eine Vertheilung auf der Oberfläche dieses Raumes, so dass die Wirkung in jedem Puncte des äussern Raumes genau dieselbe bleibt, woraus man leicht schliesst, dass \textls[120]{einerlei} Wirkung im ganzen äussern Raume aus unendlich vielen \textls[120]{verschiedenen} Vertheilungen der magnetischen Flüssigkeiten im Innern abzuleiten ist.«\par}
\clearpage\SourceLeaf{410}\HistoricalHead{401}{R}{BENUTZUNG DER ERSTEN TAFEL.}\HistoricalFoot{XII.}{51}
\begin{quote}
\hspace*{\parindent}»Dagegen können wir diejenige fingirte Vertheilung auf der Oberfläche der Erde, welche der wirklichen im Innern, in Beziehung auf die daraus nach Aussen entstehenden Kräfte, vollkommen äquivalirt, angeben, und sogar, wegen der Kugelgestalt der Erde, auf eine höchst einfache Art. Es wird nämlich die Dichtigkeit des magnetischen Fluidums in jedem Puncte der Erdoberfläche, d. i. das Quantum des Fluidums. welches der Flächeneinheit entspricht, durch die Formel
\[
\frac{1}{4\pi}\left(\frac{V}{R}-2Z\right)
\]
\noindent ausgedrückt.«
\end{quote}
\noindent Hiernach sieht man nun, dass es leicht ist, für die Dichtigkeit des magnetischen Fluidums die Werthe für eben so viele Puncte der Erdoberfläche zu erhalten, wie die Tafeln enthalten. In jedem Felde der ersten Tafel zieht man das Doppelte der letzten Zahl von der ersten Zahl ab und dividirt den Rest mit der bekannten Zahl \(4\pi\), so hat man für die Länge und Breite, denen dieses Feld entspricht, den Werth der Dichtigkeit des magnetischen Fluidums. Mit Hülfe aller dieser Werthe der Dichtigkeit des magnetischen Fluidums kann aber die Karte Taf. III. und IV. der idealen Vertheilung des Magnetismus auf der Erdoberfläche auf die nämliche Weise gezeichnet werden, wie nach § 34 alle andere Karten mit Hülfe der in den Tafeln unmittelbar enthaltenen Werthe. Beachtet man hierbei in den Tafeln, dass die Werthe von \(Z\) fast durchgehends, ohne Rücksicht auf die Vorzeichen, weit grösser als die Werthe von \(\frac{V}{R}\) sind, so findet man darin den Grund, warum die Karte der idealen Vertheilung (Taf. III. IV.) der Karte der verticalen Intensität (Taf. IX. X.) sehr ähnlich ist, worauf § 24[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{S. 374, vergl. auch § 23, S. 370.]}\endgroup] aufmerksam gemacht wurde. Die \textls[120]{obige Art der Abhängigkeit beider} (der verticalen Intensität und der idealen Dichtigkeit) von den \textls[120]{Potentialen} giebt also den § 24 und 30 verlangten Aufschluss über das merkwürdige ähnliche Verhalten jener beiden Karten unter einander.
\clearpage\SourceLeaf{411}\HistoricalHead{402}{L}{ATLAS DES ERDMAGNETISMUS.}
\noindent\textbf{\S\ 42.}\quad\textbf{\textls[120]{Vergleichung der Resultate der Theorie und der Erfahrung.}}

Die Vergleichung der Resultate der Theorie und der Erfahrung kann auf dreifache Weise ausgeführt werden: \textls[120]{erstens} können die Karten verglichen werden, welche mit Hülfe und ohne Hülfe der Theorie gezeichnet worden sind; \textls[120]{zweitens} können einzelne Beobachtungen in die mit Hülfe der Theorie gezeichneten Karten eingetragen und die Unterschiede \textls[120]{graphisch dargestellt} werden; \textls[120]{drittens} können in einer Tafel die \textls[120]{berechneten} und \textls[120]{beobachteten} Werthe der Declination, Inclination und Intensität für dieselben Puncte der Erdoberfläche zusammengestellt und deren Unterschiede \textls[120]{beigeschrieben} werden.

Was \textls[120]{erstens} die Vergleichung der Theorie und Erfahrung durch die Karten betrifft, welche mit Hülfe beider entworfen worden sind, so lässt sie sich leicht ausführen, und es bedarf dazu blos einer näheren Bezeichnung der dazu geeigneten Karten der letztern Art. Nicht jede der vorhandenen magnetischen Karten darf mit den vorliegenden Karten verglichen werden, sondern nur diejenigen, welche sich, wie diese\SourceUncertain{.}{,} auf den magnetischen Zustand der Erde um das Jahr 1830 beziehen. Als solche können aber folgende drei Karten gelten:

\noindent\hspace*{1.5em}1.\enspace\textsc{Barlows} Karte für die Declination, Philosophical Transactions 1833[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Philosophical Transactions of the Royal Society 1833, Part. I, S. 667 ff. enthält die Abhandlung \textit{On the present Situation of the Magnetic Lines of equal variation etc.} von \textsc{Peter Barlow} und in dieser zwischen S. 668 und 669 \textit{A Chart of Magnetic Curves of equal variation} Plate XVII, XVIII.]}\endgroup].

\noindent\hspace*{1.5em}2.\enspace\textsc{Horners} Karte für die Inclination, \textit{Physikalisches Wörterbuch}, Bd. 6 [\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Die \textsc{Horner}sche Karte findet sich in J. S. T. \textsc{Gehlers} \textit{Physikalischem Wörterbuch}, Bd. 6, 2. Abtheilung, Leipzig 1836, Karte II und IV; vergl. daselbst S. 1117.]}\endgroup].

\noindent\hangindent=5.5em\hangafter=1\hspace*{1.5em}3.\enspace\textsc{Sabines} Karte für die ganze Intensität, Report of the British association for the advancement of science[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{Report of the seventh meeting of the British association for the advancement of science, Vol. VI, 1837, S. 1 ff. enthält die Abhandlung \textit{Report on the Variations of the Magnetic Intensity observed at different Points of the Earth's Surface} von \textsc{Edward Sabine}; zwischen S. 42 und 43 ist Plate 3: \textit{Chart exhibiting the Observations of the Magnetic Intensity between the Latitudes of \(60^0\) N. \& \(60^0\) S.} und am Schluss des Bandes \textit{North Polar Chart exhibiting the Observations of Magnetic Intensity.}]}\endgroup].

Die Vergleichung dieser Karten mit den vorliegenden Tafeln XIII. bis XVIII. kann blos dazu dienen, die Vortheile anschaulich vor Augen zu stellen, welche durch die Theorie gewonnen worden sind, nicht aber dazu\SourceUncertain{.}{,} die Theorie
\clearpage\SourceLeaf{412}\HistoricalHead{403}{R}{VERGLEICHUNG VON THEORIE UND ERFAHRUNG.}\HistoricalFoot{}{51*}
\noindent selbst einer Prüfung durch die Erfahrung zu unterwerfen; denn die genannten Karten sind theilweise wegen mangelhafter Beobachtungen sehr \textls[120]{willkührlich} gezeichnet worden. Auch können die hier vorliegenden Karten als eine auf Naturgesetze gegründete verbesserte Ausgabe jener Karten betrachtet werden, worin unzählige Widersprüche und Unmöglichkeiten beseitigt und eine der Natur entsprechende Harmonie und Stetigkeit in allen Theilen hergestellt und alle dort leer gelassenen Räume nicht willkührlich, sondern nach den Principien der Wahrscheinlichkeit ausgefüllt worden sind. Jene Karten taugen also nicht zur Prüfung der vorliegenden, sondern werden vielmehr von nun an in allen Beziehungen mit grossem Gewinn durch diese ersetzt. Ein Blick in diese und jene Karten lehrt übrigens, dass die neuen Karten im Wesentlichen Alles wiedergeben, was die alten enthielten, und weit vollständiger sind.

\textls[120]{Zweitens}. was die Vergleichung der Theorie und Erfahrung betrifft durch Eintragung einzelner Beobachtungen in unsere Karten und graphische Darstellung der Differenzen, so würde diese zwar nicht ohne Interesse sein, aber doch nur dann Nutzen schaffen, wenn die Beobachtungen zahlreich genug, zuverlässig und nahe gleichzeitig wären, wo dann diese Vergleichung die Grundlage einer Verbesserungsrechnung werden könnte. Dazu ist nicht erforderlich, dass diese Beobachtungen aus der Zeit (1830) herrühren, für welche der magnetische Zustand der Erde in den vorliegenden Karten bestimmt wird, aus welcher Zeit keine solchen Beobachtungen existiren; sondern diese Beobachtungen können erst künftig gemacht werden, und dennoch wird ihre Vergleichung mit der Theorie durch Eintragung in unsere Karten und graphische Darstellung der Differenzen zur. Grundlage einer Verbesserungsrechnung dienen können, durch welche zwar der magnetische Zustand der Erde nicht mehr für die vergangene Epoche besser, sondern für die neue Epoche mit einer Genauigkeit bestimmt werden kann, welche die jetzt erreichbare weit übertrifft. --- Es ist Hoffnung, dass ein solches vollständigeres und zuverlässigeres System gleichzeitiger Beobachtungen wirklich bald ausgeführt und der hier angedeutete Gebrauch davon wirklich bald gemacht werden wird.

\textls[120]{Drittens} aber, um zu prüfen, in wie weit es gelungen ist, mit den vorhandenen unvollständigen und unzuverlässigen Datis der Erfahrung \textls[120]{die Elemente der Theorie des Erdmagnetismus} schon jetzt näherungsweise zu bestimmen; dazu dient am besten eine \textls[120]{Vergleichungstafel} der berechneten und beob-
\clearpage\SourceLeaf{413}\HistoricalHead{404}{L}{ATLAS DES ERDMAGNETISMUS.}
\tolerance=9999\emergencystretch=6em
\noindent achteten Werthe der Declination, Inclination und Intensität für dieselben Puncte der Erdoberfläche mit Bemerkung der Unterschiede. Die \textls[120]{folgende} \textls[120]{Tafel}[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{In der Originalausgabe befinden sich die beiden Tafeln »Vergleichung der Rechnung und Beobachtung« unmittelbar hinter dem Text, vor dem »Inhalt«. Hier wurden sie aus drucktechnischen Gründen hinter den »Inhalt«, vor die »Karten« gestellt.]}\endgroup] giebt eine solche Vergleichung für 103 Puncte aus allen Theilen der Erde. Nur Beobachtungen aus der neuesten Zeit (aus den letzten 20 Jahren) sind in die Vergleichung aufgenommen und vorzugsweise von solchen Orten, wo alle drei Elemente des Magnetismus beobachtet sind. Die Forderung einer genauen Gleichzeitigkeit konnte jetzt noch nicht gemacht werden, ohne die erfahrungsmässigen Data auf eine äusserst kleine Anzahl herabzusetzen. Wenn man bedenkt, dass \textls[120]{einerseits} der erste Versuch, die Elemente der Theorie des Erdmagnetismus zu bestimmen, mit höchst precären Mitteln, wie man sie jetzt besitzt, gewagt werden musste\SourceUncertain{,}{.} wonach man wenig mehr als eine rohe Annäherung erwarten durfte (siehe darüber Resultate etc. 1838, S. 29[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Werke V, S. 148.]}\endgroup]), und dass \textls[120]{andrerseits} die Beobachtungen nicht allein aus etwa 20 Jahren gesammelt worden, sondern auch grossentheils so unzuverlässig sind, dass selbst in kurzen Zwischenzeiten die Resultate verschiedener Beobachter an dem nämlichen Orte oft bis auf 10 bis 15 Procent differiren (siehe darüber Resultate etc. 1838, S. 42. 43, Note[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{Werke V, S. 162.]}\endgroup]), so überzeugt man sich, dass die Übereinstimmung in der folgenden Vergleichungstafel gewiss nicht grösser als sie ist, erwartet werden konnte. Das aus dieser Vergleichung zu ziehende Resultat ist also: \textls[120]{die} \penalty0 \textls[120]{oben} \penalty0 \textls[120]{gegebenen} \penalty0 \textls[120]{Elemente} \penalty0 \textls[120]{der} \penalty0 \textls[120]{Theorie} \penalty0 \textls[120]{des} \penalty0 \textls[120]{Erdmagnetismus} \penalty0 \textls[120]{sind} \penalty0 \textls[120]{näherungsweise} \penalty0 \textls[120]{richtig} \penalty0 \textls[120]{befunden} \penalty0 \textls[120]{worden.} Also ist jetzt der Erdmagnetismus zum ersten Male (wie Planeten- und Cometenbahnen durch ihre Elemente) \textls[120]{durch} \penalty0 \textls[120]{seine} \penalty0 \textls[120]{Elemente} vollständig bestimmt worden, nämlich durch die § 40 angegebenen \textls[120]{24} \penalty0 \textls[120]{Zahlen}.

Ähnliche Bestimmungen werden in der Folge wiederholt werden, wodurch die \textls[120]{Veränderungen}, welche mit der Erde in Beziehung auf ihren magnetischen Zustand \textls[120]{im} \penalty0 \textls[120]{Ganzen} eben so wie im Einzelnen vorgehen, erforscht und die erfahrungsmässigen Data zu einer \textls[120]{Geschichte} des \textls[120]{Erdmagnetismus} gewonnen werden, ein Ziel, was ohne Theorie durch blosse
\tolerance=1000\emergencystretch=3em
\clearpage\SourceLeaf{414}\HistoricalHead{405}{R}{VERGLEICHUNG VON THEORIE UND ERFAHRUNG.}
\noindent Erfahrung zu erreichen unmöglich war, weil blosse Erfahrungen zwar die Veränderungen vieler \textls[120]{einzelner} Wirkungen, nie aber die Veränderungen, welche \textls[120]{das Ganze} erleidet, kennen lehren. Der gegenwärtige \textls[120]{Atlas des Erdmagnetismus} eröffnet also die Reihe von Atlassen, welche in angemessenen Zwischenzeiten erscheinen sollen, um von nun an die Grunddata der Geschichte des Erdmagnetismus vollständig und übersichtlich vor Augen zu legen. Auf die Geschichte der vergangenen Zeit kann nicht zurückgegangen werden.
\clearpage\endgroup

%% ---- begin parts/atlas_inhalt_415_417.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{415}\NoSourceHead
\pdfbookmark[0]{Inhalt.}{orig-div-atlas_inhalt_415_417-0}\hypertarget{orig-div-atlas_inhalt_415_417-0}{}\zlabel{orig-div-atlas_inhalt_415_417-0}\begin{center}{\Large\bfseries\textls[120]{Inhalt.}}\end{center}
\bigskip
\noindent Vorrede\dotfill 337\par
\noindent Erklärung der Karten und Zahlentafeln\dotfill 339\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§\ \ 1.}\textls[120]{Einrichtung der Karten}\dotfill 339\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§\ \ 2.}Magnetische Pole der Erde\dotfill \SourceUncertain{340}{310}\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§\ \ 3.}Magnetische Axe der Erde\dotfill 342\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§\ \ 4.}Magnetisches Moment der Erde\dotfill 343\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§\ \ 5.}Maximum- und Minimum-Werthe der magnetischen Intensität auf der Erdoberfläche\dotfill 344\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§\ \ 6.}Ideale Anhäufungen von Magnetismus auf der Erdoberfläche\dotfill 345\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§\ \ 7.}Linien ohne Abweichung\dotfill 346\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§\ \ 8.}Stetigkeit der magnetischen Curven\dotfill 348\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§\ \ 9.}Taf.\ XIII.\quad Karte für die isogonischen Linien nach \textsc{Mercator}s Projection\dotfill 348\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§ 10.}Taf.\ XIV.\quad Karte für die isogonischen Linien nach stereographischer Projection\dotfill 351\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§ 11.}Taf.\ XV.\quad Karte für die isoklinischen Linien nach \textsc{Mercator}s Projection\dotfill 353\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§ 12.}Taf.\ XVI.\quad Karte für die isoklinischen Linien nach stereographischer Projection\dotfill 354\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§ 13.}Taf.\ XVII.\quad Karte für die isodynamischen Linien nach \textsc{Mercator}s Projection\dotfill \SourceUncertain{354}{351}\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§ 14.}Taf.\ XVIII.\quad Karte für die isodynamischen Linien nach stereographischer Projection\dotfill 356\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§ 15.}Taf.\ V.\quad Karte für die Linien gleicher nördlicher Intensität \(X\) nach \textsc{Mercator}s Projection\hfill 357\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§ 16.}Taf.\ VI.\quad Karte für die Linien gleicher nördlicher Intensität \(X\) nach stereographischer Projection\hfill 360\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§ 17.}Taf.\ VII.\quad Karte für die Linien gleicher westlicher Intensität \(Y\) nach \textsc{Mercator}s Projection\hfill 361\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§ 18.}Taf.\ VIII.\quad Karte für die Linien gleicher westlicher Intensität \(Y\) nach stereographischer Projection\dotfill 363\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§ 19.}Taf.\ XI.\quad Karte für die Linien gleicher horizontaler Intensität nach \textsc{Mercator}s Projection\hfill 363\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§ 20.}Taf.\ XII.\quad Karte für die Linien gleicher horizontaler Intensität nach stereographischer Projection\dotfill 365\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§ 21.}Taf.\ IX.\quad Karte für die Linien gleicher verticaler Intensität \(Z\) nach \textsc{Mercator}s Projection\hfill 365\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§ 22.}Taf.\ X.\quad Karte für die Linien gleicher verticaler Intensität \(Z\) nach stereographischer Projektion\hfill 366\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§ 23.}Taf.\ III.\quad Karte für die ideale Vertheilung der magnetischen Fluida auf der Erdoberfläche nach \textsc{Mercator}s Projection\dotfill 367\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§ 24.}Taf.\ IV.\quad Karte für die ideale Vertheilung der magnetischen Fluida auf der Erdoberfläche nach stereographischer Projection\dotfill 370\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§ 25.}Taf.\ I.\quad Karte für die Werthe von \(\dfrac{V}{R}\) nach \textsc{Mercator}s Projection\dotfill 374\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§ 26.}Taf.\ II.\quad Karte für die Werthe von \(\dfrac{V}{R}\) nach stereographischer Projection\dotfill 378
\clearpage\SourceLeaf{416}\HistoricalHead{407}{R}{INHALT.}
\noindent\hangindent=3em\hangafter=1\makebox[3em][l]{\S\ 27.}Beziehungen zwischen der Potential- und Declinations-Karte\dotfill\ 379\par
\noindent\hangindent=3em\hangafter=1\makebox[3em][l]{\S\ 28.}Beziehungen zwischen der Potential- und horizontalen Intensitäts-Karte\dotfill\ 381\par
\noindent\hangindent=3em\hangafter=1\makebox[3em][l]{\S\ 29.}Beziehungen zwischen der Potentialkarte und den Karten der Linien für gleiche nördliche und westliche Intensität\dotfill\ 382\par
\noindent\hangindent=3em\hangafter=1\makebox[3em][l]{\S\ 30.}Beziehungen zwischen der Potentialkarte und den Karten für die Linien gleicher Dichtigkeit und gleicher verticaler Intensität\dotfill\ 385\par
\medskip
\noindent\hangindent=3em\hangafter=1\makebox[3em][l]{\S\ 31.}\textls[120]{Einrichtung der Zahlentafeln}\dotfill\ 386\par
\noindent\hangindent=3em\hangafter=1\makebox[3em][l]{\S\ 32.}Tafel für die berechneten Werthe von \(\dfrac{V}{R}\), \(X\), \(Y\) und \(Z\)\dotfill\ \SourceUncertain{386}{388}\par
\noindent\hangindent=3em\hangafter=1\makebox[3em][l]{\S\ 33.}Tafel für die berechneten Werthe der Declination, Inclination, der ganzen und der horizontalen Intensität\dotfill\ 388\par
\noindent\hangindent=3em\hangafter=1\makebox[3em][l]{\S\ 34.}Zeichnung der Karten mit Hülfe der Tafeln\dotfill\ 389\par
\noindent\hangindent=3em\hangafter=1\makebox[3em][l]{\S\ 35.}Interpolation zwischen den Werthen der Tafeln\dotfill\ 391\par
\noindent\hangindent=3em\hangafter=1\makebox[3em][l]{\S\ 36.}Beziehungen der Werthe der Declination, Inclination und der ganzen und horizontalen Intensität in der zweiten Tafel auf die in der ersten Tafel enthaltenen Werthe von \(X\), \(Y\) und \(Z\)\hfill\ 395\par
\noindent\hangindent=3em\hangafter=1\makebox[3em][l]{\S\ 37.}Beziehungen der Werthe von \(X\) und \(Y\) zu den Werthen von \(\dfrac{V}{R}\) in der ersten Tafel\dotfill\ \SourceUncertain{395}{3?5}\par
\noindent\hangindent=3em\hangafter=1\makebox[3em][l]{\S\ 38.}Ausdruck der Abhängigkeit für \(\dfrac{V}{R}\) von Länge und Breite\dotfill\ 396\par
\noindent\hangindent=3em\hangafter=1\makebox[3em][l]{\S\ 39.}Elemente der Theorie des Erdmagnetismus\dotfill\ 398\par
\noindent\hangindent=3em\hangafter=1\makebox[3em][l]{\S\ 40.}Berechnung der in der ersten Tafel enthaltenen Werthe von \(\dfrac{V}{R}\), \(X\), \(Y\) und \(Z\)\dotfill\ 399\par
\noindent\hangindent=3em\hangafter=1\makebox[3em][l]{\S\ 41.}Benutzung der in der ersten Tafel enthaltenen Werthe von \(\dfrac{V}{R}\) und \(Z\) für die ideale Vertheilung des Magnetismus auf der Erdoberfläche\dotfill\ 400\par
\noindent\hangindent=3em\hangafter=1\makebox[3em][l]{\S\ 42.}Vergleichung der Resultate der Theorie und der Erfahrung\dotfill\ 402\par

\bigskip
\begin{center}\textbf{[Tafeln.}\end{center}
\noindent\hspace*{3em}Vergleichung der Rechnung und Beobachtung.]\par

\bigskip
\begin{center}\textbf{Karten.}\end{center}
\noindent\makebox[5.5em][l]{Taf. I.}Karte für die Werthe von \(\dfrac{V}{R}\). 1te Abtheilung\dotfill\ \S\ 25\par
\noindent\makebox[5.5em][l]{Taf. II.}Karte für die Werthe von \(\dfrac{V}{R}\). 2te und 3te Abtheilung\dotfill\ \S\ 26\par
\noindent\makebox[5.5em][l]{Taf. III.}Ideale Vertheilung des Magnetismus auf der Erdoberfläche. 1te Abtheilung\dotfill\ \S\ 23\par
\noindent\makebox[5.5em][l]{Taf. IV.}Ideale Vertheilung des Magnetismus auf der Erdoberfläche. 2te und 3te Abtheilung\hfill\ \S\ 24\par
\noindent\makebox[5.5em][l]{Taf. V.}Karte für die berechneten Werthe der nördlichen Intensität \(X\). 1te Abtheilung\dotfill\ \S\ 15\par
\noindent\makebox[5.5em][l]{Taf. VI.}Karte für die berechneten Werthe der nördlichen Intensität \(X\). 2te u. 3te Abtheilung\hfill\ \S\ 16\par
\noindent\makebox[5.5em][l]{Taf. VII.}Karte für die berechneten Werthe der westlichen Intensität \(Y\). 1te Abtheilung\dotfill\ \S\ 17\par
\noindent\makebox[5.5em][l]{Taf. VIII.}Karte für die berechneten Werthe der westlichen Intensität \(Y\). 2te u. 3te Abtheilung\hfill\ \S\ 18\par
\noindent\makebox[5.5em][l]{Taf. IX.}Karte für die berechneten Werthe der verticalen Intensität \(Z\). 1te Abtheilung\dotfill\ \S\ 21\par
\noindent\makebox[5.5em][l]{Taf. X.}Karte für die berechneten Werthe der verticalen Intensität \(Z\). 2te u. 3te Abtheilung\hfill\ \S\ 22\par
\noindent\makebox[5.5em][l]{Taf. XI.}Karte für die berechneten Werthe der horizontalen Intensität. 1te Abtheilung\dotfill\ \S\ 19\par
\noindent\makebox[5.5em][l]{Taf. XII.}Karte für die berechneten Werthe der horizontalen Intensität. 2te u. 3te Abtheilung\hfill\ \S\ 20\par
\noindent\makebox[5.5em][l]{Taf. XIII.}Karte für die berechneten Werthe der Declination. 1te Abtheilung\dotfill\ \S\ \phantom{1}9\par
\noindent\makebox[5.5em][l]{Taf. XIV.}Karte für die berechneten Werthe der Declination. 2te und 3te Abtheilung\dotfill\ \S\ 10\par
\noindent\makebox[5.5em][l]{Taf. XV.}Karte für die berechneten Werthe der Inclination. 1te Abtheilung\dotfill\ \S\ 11\par
\noindent\makebox[5.5em][l]{Taf. XVI.}Karte für die berechneten Werthe der Inclination. 2te und 3te Abtheilung\dotfill\ \S\ 12
\clearpage\SourceLeaf{417}\HistoricalHead{408}{L}{ATLAS DES ERDMAGNETISMUS.}
\noindent Taf. XVII.\quad Karte für die berechneten Werthe der ganzen Intensität.\quad 1te Abtheilung\ .\ .\ .\ .\ .\hfill § 13

\noindent Taf. XVIII.\quad Karte für die berechneten Werthe der ganzen Intensität.\quad 2te und 3te Abtheilung\quad .\hfill § 14

\begin{center}\textbf{Zahlentafeln.}\end{center}
\noindent Tafel für die berechneten Werthe von \(\dfrac{V}{R}\), \(X\), \(Y\) und \(Z\).\quad Erste Abtheilung.

\noindent Tafel für die berechneten Werthe von \(\dfrac{V}{R}\), \(X\), \(Y\) und \(Z\).\quad Zweite Abtheilung.

\noindent\hangindent=6em\hangafter=1 Tafel für die berechneten Werthe der Declination, \SourceUncertain{Inclination}{Inclinatiom}, der ganzen und der horizontalen Intensität. Erste Abtheilung.

\noindent\hangindent=6em\hangafter=1 Tafel für die berechneten Werthe der Declination, Inclination, der ganzen und der horizontalen Intensität. Zweite Abtheilung.

\vspace{6\baselineskip}
\begin{center}BEMERKUNG.\end{center}
Der Wiederabdruck des \textit{Atlas des Erdmagnetismus} von \textsc{Gauss} und \textsc{Weber} in den Werken ist bei der Herstellung des die Arbeiten zur Physik enthaltenden Bandes V der Werke unterblieben, »da«, wie der Herausgeber jenes Bandes, E. \textsc{Schering}, auf S. 177 bemerkt, »von diesem \textit{Atlas} zur Zeit noch Exemplare in genügender Anzahl vorhanden« waren. Da gegenwärtig bei dem Verleger der Originalausgabe kein Exemplar mehr zu haben ist, wurde der Wiederabdruck des \textit{Atlas} in dem vorliegenden Bande beschlossen. Der Text der Erklärungen der Karten und Zahlentafeln wurde nach sorgfältiger Revision neu gedruckt, dagegen sind die Tafeln zur Vergleichung der Rechnung und Beobachtung, sowie die Tafeln für die berechneten Werte von \(\dfrac{V}{R}\), \(X\), \(Y\), \(Z\), sowie der Deklination, Inklination, der ganzen und der horizontalen Intensität nach einem photomechanischen Verfahren unmittelbar aus der Originalausgabe wiedergegeben. Die Karten wurden nach den Tafeln der Originalausgabe neu gezeichnet und vom Stein gedruckt. Dabei haben sich geringe Abweichungen gegen das Original auch in den Punkten, in denen die Kurven das Gradnetz schneiden, nicht vermeiden lassen, weil die Koordinatenkurven in den Originaltafeln, wohl infolge Schrumpfens des feucht bedruckten Papiers, etwas deformiert erscheinen. Die Bedeutung der Karten als eines Veranschaulichungsmittels wird dadurch nicht beeinträchtigt; für quantitative Bestimmungen wird man doch immer auf die Zahlentafeln selbst zurückgreifen.

Alle in dem neugedruckten Text als erforderlich befundenen, irgendwie erheblichen Änderungen gegen die Originalausgabe sind als solche in Fussnoten kenntlich gemacht. Auch wurden alle auf S. 36 der Originalausgabe angegebenen »Verbesserungen« angebracht\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Auch die auf die letzte (vierte) Zahlentafel bezügliche. In der Überschrift dieser Tafel heisst es in der Originalausgabe auch irrtümlich »\(90^0\) bis \(0^0\) nördl. Breite« statt »\(0^0\) bis \(90^0\) südl. Breite«.}\endgroup. Dabei ist zu bemerken, dass entsprechend der Verminderung der Paragraphen-Nummern um Eins von § 24 der Originalausgabe, also § 23 des vorstehenden Abdrucks an (vergl. oben S. 367), wohl auch die in der »Vorrede« (oben S. 338) als von C. W. B. \textsc{Goldschmidt} herrührend bezeichneten Paragraphen nicht 21 bis 25, sondern 21 bis 24 sein dürften.

\begin{flushright}\textsc{Schlesinger}.\end{flushright}
\vfill
\begin{center}\rule{4cm}{0.4pt}\end{center}
\clearpage\endgroup

%% ---- begin parts/atlas_vergleichung_418_419.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{418}\NoSourceHead
\pdfbookmark[0]{Vergleichung der Rechnung und Beobachtung.}{orig-div-atlas_vergleichung_418_419-0}\hypertarget{orig-div-atlas_vergleichung_418_419-0}{}\zlabel{orig-div-atlas_vergleichung_418_419-0}\begin{center}{\Large\bfseries Vergleichung der Rechnung und Beobachtung.}\end{center}
\bigskip
\noindent\resizebox{\textwidth}{!}{{\bfseries\boldmath
\begin{tabular}{|r|l||l@{\,}r|r||l@{\,}r|l@{\,}r|l@{\,}r||l@{\,}r|l@{\,}r|l@{\,}r||r|r|l@{\,}r|}
\hline
 & & \multicolumn{3}{c||}{} & \multicolumn{6}{c||}{\textls[500]{Declination}} & \multicolumn{6}{c||}{\textls[500]{Inclination}} & \multicolumn{4}{c|}{\textls[500]{Intensität}}\\
 & & \multicolumn{2}{c}{\raisebox{1.4ex}[0pt][0pt]{Breite}} & \multicolumn{1}{c||}{\raisebox{1.4ex}[0pt][0pt]{Länge}} & \multicolumn{2}{c}{Berechn.} & \multicolumn{2}{c}{Beobacht.} & \multicolumn{2}{c||}{Untersch.} & \multicolumn{2}{c}{Berechn.} & \multicolumn{2}{c}{Beobacht.} & \multicolumn{2}{c||}{Untersch.} & \multicolumn{1}{c}{Berechn.} & \multicolumn{1}{c}{Beobacht.} & \multicolumn{2}{c|}{Untersch.}\\
\hline
1 & Spitzbergen & $+$ & $79^0 50'$ & $11^0 40'$ & $+$ & $26^0 31'$ & $+$ & $25^0 12'$ & $+$ & $1^0 19'$ & $+$ & $82^0\phantom{0}1'$ & $+$ & $81^0 11'$ & $+$ & $0^0 50'$ & 1599 & 1562 & $+$ & 37\\
2 & Auf dem Eise & $+$ & $70^0 53'$ & $170^0\phantom{0}0'$ & $-$ & $16^0 47'$ & $-$ & $18^0 49'$ & $+$ & $2^0\phantom{0}2'$ & $+$ & $79^0 27'$ & $+$ & $81^0\phantom{0}9'$ & $-$ & $1^0 42'$ & 1675 & & & \\
3 & Hammerfest & $+$ & $70^0 40'$ & $36^0 46'$ & $+$ & $12^0 23'$ & $+$ & $10^0 50'$ & $+$ & $1^0 33'$ & $+$ & $77^0 19'$ & $+$ & $77^0 15'$ & $+$ & $0^0\phantom{0}4'$ & 1545 & 1506 & $+$ & 39\\
4 & Magn.\,Pol.\,n.\,Ross & $+$ & $70^0\phantom{0}5'$ & $263^0 14'$ & $-$ & $22^0 23'$ & & & & & $+$ & $88^0 48'$ & $+$ & $90^0\phantom{0}0'$ & $-$ & $1^0 12'$ & 1717 & & & \\
5 & Reikiavik & $+$ & $64^0\phantom{0}8'$ & $338^0\phantom{0}5'$ & $+$ & $40^0 12'$ & $+$ & $43^0 14'$ & $-$ & $3^0\phantom{0}2'$ & $+$ & $80^0 40'$ & $+$ & $77^0\phantom{0}0'$ & $+$ & $3^0 40'$ & 1527 & & & \\
6 & Jakutsk & $+$ & $62^0\phantom{0}1'$ & $129^0 45'$ & $+$ & $0^0\phantom{0}5'$ & $+$ & $5^0 50'$ & $-$ & $5^0 45'$ & $+$ & $74^0 36'$ & $+$ & $74^0 18'$ & $+$ & $0^0 18'$ & 1661 & 1697 & $-$ & 36\\
\hline
\end{tabular}}}
\clearpage\SourceLeaf{419}\NoSourceHead
\begin{center}{\Large\bfseries Vergleichung der Rechnung und Beobachtung.}\end{center}

\bigskip
\begingroup\bfseries\boldmath
\noindent\resizebox{\textwidth}{!}{%
\begin{tabular}{|r|l||c|c||c|c|c||c|c|c||c|c|c|}
\hline
 & & & & \multicolumn{3}{c||}{\textls[300]{Declination}} & \multicolumn{3}{c||}{\textls[300]{Inclination}} & \multicolumn{3}{c|}{\textls[300]{Intensit\SourceUncertain{ä}{a}t}}\\
 & & Breite & Länge & Berechn. & Beobacht. & Untersch. & Berechn. & Beobacht. & Untersch. & Berechn. & Beobacht. & Untersch.\\
\hline
51 & Abagaitujewskoi & $+\ 49^0\,35'$ & $117^0\,50'$ & $+\ 1^0\ 8'$ & $+\ 2^0\,54'$ & $-\ 1^0\,46'$ & $+\ 65^0\,33'$ & $+\ 64^0\,48'$ & $+\ 0^0\,45'$ & 1577 & 1583 & $-\ 6$\\
52 & Altanskoi & $+\ 49^0\,28'$ & $111^0\,30'$ & $-\ 0^0\,16'$ & $+\ 0^0\,48'$ & $-\ 1^0\ 4'$ & $+\ 65^0\,46'$ & $+\ 65^0\,20'$ & $+\ 0^0\,26'$ & 1585 & 1619 & $-\ 34$\\
53 & Mendschinskoi & $+\ 49^0\,26'$ & $108^0\,55'$ & $-\ 0^0\,56'$ & $+\ 0^0\,12'$ & $-\ 1^0\ 8'$ & $+\ 65^0\,48'$ & $+\ 65^0\,31'$ & $+\ 0^0\,17'$ & 1587 & 1630 & $-\ 43$\\
54 & Paris & $+\ 48^0\,52'$ & $2^0\,21'$ & $+\ 24^0\ 6'$ & $+\ 22^0\ 4'$ & $+\ 2^0\ 2'$ & $+\ 66^0\,45'$ & $+\ 67^0\,24'$ & $-\ 0^0\,39'$ & 1389 & 1348 & $+\ 41$\\
55 & Chunzal & $+\ 48^0\,13'$ & $106^0\,27'$ & $-\ 1^0\,30'$ & $-\ 1^0\ 6'$ & $-\ 0^0\,24'$ & $+\ 64^0\,42'$ & $+\ 64^0\,29'$ & $+\ 0^0\,13'$ & 1574 & 1612 & $-\ 38$\\
56 & Urga & $+\ 47^0\,55'$ & $106^0\,42'$ & $-\ 1^0\ 6'$ & $-\ 1^0\,16'$ & $-\ 0^0\,10'$ & $+\ 64^0\,25'$ & $+\ 64^0\ 4'$ & $+\ 0^0\,21'$ & 1571 & 1583 & $-\ 12$\\
\hline
\end{tabular}}
\endgroup
\clearpage\endgroup

%% ---- begin parts/atlas_tafeln_I_XVIII_421_438.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{421}\NoSourceHead\HistoricalFoot{\textit{Gauss' Werke XII}}{}
% Tafel I of the Atlas des Erdmagnetismus: the left half of the folding plate (the scans hold no right half).
% The lettering of the leaf is set as text: the title in script (it ends with the last word of the left leaf; it runs on across the fold),
% and the imprint at the foot. The point before the script capitals is the hairline start
% of the letter and is not transcribed. The map is the scan's own pixels at full resolution, with the lettering set here
% blanked out of it; its graduation and the values on its curves are part of the picture.
\pdfbookmark[0]{Karten. Tafeln I bis XVIII.}{orig-div-atlas_tafeln_I_XVIII_421_438-0}\hypertarget{orig-div-atlas_tafeln_I_XVIII_421_438-0}{}\zlabel{orig-div-atlas_tafeln_I_XVIII_421_438-0}\begin{flushright}\itshape\large Karte für die\end{flushright}
\begin{center}
\includegraphics[width=\linewidth,height=.76\textheight,keepaspectratio]{orig_XII_s0421_tafel_I.png}
\end{center}
\clearpage\SourceLeaf{422}\NoSourceHead\HistoricalFoot{\textit{Gauss' Werke XII}}{}
% Tafel II of the Atlas des Erdmagnetismus: the left half of the folding plate (the scans hold no right half).
% The lettering of the leaf is set as text: the title in script (it ends with the last word of the left leaf; it runs on across the fold),
% the subtitle and the imprint at the foot. The point before the script capitals is the hairline start
% of the letter and is not transcribed. The map is the scan's own pixels at full resolution, with the lettering set here
% blanked out of it; its graduation and the values on its curves are part of the picture.
\begin{flushright}\itshape\large Karte für die\end{flushright}
\begin{flushright}\itshape 2\textsuperscript{\underline{te}}. Abtheilung\hspace*{6em}\end{flushright}
\begin{center}
\includegraphics[width=\linewidth,height=.76\textheight,keepaspectratio]{orig_XII_s0422_tafel_II.png}
\end{center}
\clearpage\SourceLeaf{423}\NoSourceHead\HistoricalFoot{\textit{Gauss' Werke XII.}}{}
% Tafel III of the Atlas des Erdmagnetismus: the left half of the folding plate (the scans hold no right half).
% The lettering of the leaf is set as text: the title in script (it is cut by the edge of the leaf after the letters given; it runs on across the fold),
% and the imprint at the foot. The point before the script capitals is the hairline start
% of the letter and is not transcribed. The map is the scan's own pixels at full resolution, with the lettering set here
% blanked out of it; its graduation and the values on its curves are part of the picture.
\begin{flushright}\itshape\large Ideale Vertheilung des Mag\end{flushright}
\begin{center}
\includegraphics[width=\linewidth,height=.76\textheight,keepaspectratio]{orig_XII_s0423_tafel_III.png}
\end{center}
\clearpage\SourceLeaf{424}\NoSourceHead\HistoricalFoot{\textit{Gauss' Werke XII}}{}
% Tafel IV of the Atlas des Erdmagnetismus: the left half of the folding plate (the scans hold no right half).
% The lettering of the leaf is set as text: the title in script (it is cut by the edge of the leaf after the letters given; it runs on across the fold),
% the subtitle and the imprint at the foot. The point before the script capitals is the hairline start
% of the letter and is not transcribed. The map is the scan's own pixels at full resolution, with the lettering set here
% blanked out of it; its graduation and the values on its curves are part of the picture.
\begin{flushright}\itshape\large Ideale Vertheilung des Magn\end{flushright}
\begin{flushright}\itshape 2\textsuperscript{\underline{te}}. Abtheilung\hspace*{6em}\end{flushright}
\begin{center}
\includegraphics[width=\linewidth,height=.76\textheight,keepaspectratio]{orig_XII_s0424_tafel_IV.png}
\end{center}
\clearpage\SourceLeaf{425}\NoSourceHead\HistoricalFoot{\textit{Gauss' Werke XII}}{}
% Tafel V of the Atlas des Erdmagnetismus: the left half of the folding plate (the scans hold no right half).
% The lettering of the leaf is set as text: the title in script (it is cut by the edge of the leaf after the letters given; it runs on across the fold),
% and the imprint at the foot. The point before the script capitals is the hairline start
% of the letter and is not transcribed. The map is the scan's own pixels at full resolution, with the lettering set here
% blanked out of it; its graduation and the values on its curves are part of the picture.
\begin{flushright}\itshape\large Karte für die berechneten Werth\end{flushright}
\begin{center}
\includegraphics[width=\linewidth,height=.76\textheight,keepaspectratio]{orig_XII_s0425_tafel_V.png}
\end{center}
\clearpage\SourceLeaf{426}\NoSourceHead\HistoricalFoot{\textit{Gauss' Werke XII.}}{}
% Tafel VI of the Atlas des Erdmagnetismus: the left half of the folding plate (the scans hold no right half).
% The lettering of the leaf is set as text: the title in script (it is cut by the edge of the leaf after the letters given; it runs on across the fold),
% the subtitle and the imprint at the foot. The point before the script capitals is the hairline start
% of the letter and is not transcribed. The map is the scan's own pixels at full resolution, with the lettering set here
% blanked out of it; its graduation and the values on its curves are part of the picture.
\begin{flushright}\itshape\large Karte für die berechneten Werth\end{flushright}
\begin{flushright}\itshape 2\textsuperscript{\underline{te}}. Abtheilung\hspace*{6em}\end{flushright}
\begin{center}
\includegraphics[width=\linewidth,height=.76\textheight,keepaspectratio]{orig_XII_s0426_tafel_VI.png}
\end{center}
\clearpage\SourceLeaf{427}\NoSourceHead\HistoricalFoot{\textit{Gauss' Werke XII.}}{}
% Tafel VII of the Atlas des Erdmagnetismus: the left half of the folding plate (the scans hold no right half).
% The lettering of the leaf is set as text: the title in script (it is cut by the edge of the leaf after the letters given; it runs on across the fold),
% and the imprint at the foot. The point before the script capitals is the hairline start
% of the letter and is not transcribed. The map is the scan's own pixels at full resolution, with the lettering set here
% blanked out of it; its graduation and the values on its curves are part of the picture.
\begin{flushright}\itshape\large Karte für die berechneten Werth\end{flushright}
\begin{center}
\includegraphics[width=\linewidth,height=.76\textheight,keepaspectratio]{orig_XII_s0427_tafel_VII.png}
\end{center}
\clearpage\SourceLeaf{428}\NoSourceHead\HistoricalFoot{\textit{Gauss' Werke XII}}{}
% Tafel VIII of the Atlas des Erdmagnetismus: the left half of the folding plate (the scans hold no right half).
% The lettering of the leaf is set as text: the title in script (it is cut by the edge of the leaf after the letters given; it runs on across the fold),
% the subtitle and the imprint at the foot. The point before the script capitals is the hairline start
% of the letter and is not transcribed. The map is the scan's own pixels at full resolution, with the lettering set here
% blanked out of it; its graduation and the values on its curves are part of the picture.
\begin{flushright}\itshape\large Karte für die berechneten We\end{flushright}
\begin{flushright}\itshape 2\textsuperscript{\underline{te}}. Abtheilung\hspace*{6em}\end{flushright}
\begin{center}
\includegraphics[width=\linewidth,height=.76\textheight,keepaspectratio]{orig_XII_s0428_tafel_VIII.png}
\end{center}
\clearpage\SourceLeaf{429}\NoSourceHead\HistoricalFoot{\textit{Gauss' Werke XII.}}{}
% Tafel IX of the Atlas des Erdmagnetismus: the left half of the folding plate (the scans hold no right half).
% The lettering of the leaf is set as text: the title in script (it is cut by the edge of the leaf after the letters given; it runs on across the fold),
% and the imprint at the foot. The point before the script capitals is the hairline start
% of the letter and is not transcribed. The map is the scan's own pixels at full resolution, with the lettering set here
% blanked out of it; its graduation and the values on its curves are part of the picture.
\begin{flushright}\itshape\large Karte für die berechneten Wert\end{flushright}
\begin{center}
\includegraphics[width=\linewidth,height=.76\textheight,keepaspectratio]{orig_XII_s0429_tafel_IX.png}
\end{center}
\clearpage\SourceLeaf{430}\NoSourceHead\HistoricalFoot{\textit{Gauss' Werke XII}}{}
% Tafel X of the Atlas des Erdmagnetismus: the left half of the folding plate (the scans hold no right half).
% The lettering of the leaf is set as text: the title in script (it is cut by the edge of the leaf after the letters given; it runs on across the fold),
% the subtitle and the imprint at the foot. The point before the script capitals is the hairline start
% of the letter and is not transcribed. The map is the scan's own pixels at full resolution, with the lettering set here
% blanked out of it; its graduation and the values on its curves are part of the picture.
\begin{flushright}\itshape\large Karte für die berechneten We\end{flushright}
\begin{flushright}\itshape 2\textsuperscript{te}. Abtheilung\hspace*{6em}\end{flushright}
\begin{center}
\includegraphics[width=\linewidth,height=.76\textheight,keepaspectratio]{orig_XII_s0430_tafel_X.png}
\end{center}
\clearpage\SourceLeaf{431}\NoSourceHead\HistoricalFoot{\textit{Gauss' Werke XII}}{}
% Tafel XI of the Atlas des Erdmagnetismus: the left half of the folding plate (the scans hold no right half).
% The lettering of the leaf is set as text: the title in script (it is cut by the edge of the leaf after the letters given; it runs on across the fold),
% and the imprint at the foot. The point before the script capitals is the hairline start
% of the letter and is not transcribed. The map is the scan's own pixels at full resolution, with the lettering set here
% blanked out of it; its graduation and the values on its curves are part of the picture.
\begin{flushright}\itshape\large Karte für die berechneten Werthe\end{flushright}
\begin{center}
\includegraphics[width=\linewidth,height=.76\textheight,keepaspectratio]{orig_XII_s0431_tafel_XI.png}
\end{center}
\clearpage\SourceLeaf{432}\NoSourceHead\HistoricalFoot{\textit{Gauss' Werke XII.}}{}
% Tafel XII of the Atlas des Erdmagnetismus: the left half of the folding plate (the scans hold no right half).
% The lettering of the leaf is set as text: the title in script (it is cut by the edge of the leaf after the letters given; it runs on across the fold),
% the subtitle and the imprint at the foot. The point before the script capitals is the hairline start
% of the letter and is not transcribed. The map is the scan's own pixels at full resolution, with the lettering set here
% blanked out of it; its graduation and the values on its curves are part of the picture.
\begin{flushright}\itshape\large Karte für die berechneten We\end{flushright}
\begin{flushright}\itshape 2\textsuperscript{\underline{te}}. Abtheilung\hspace*{6em}\end{flushright}
\begin{center}
\includegraphics[width=\linewidth,height=.76\textheight,keepaspectratio]{orig_XII_s0432_tafel_XII.png}
\end{center}
\clearpage\SourceLeaf{433}\NoSourceHead\HistoricalFoot{\textit{Gauss' Werke XII.}}{}
% Tafel XIII of the Atlas des Erdmagnetismus: the left half of the folding plate (the scans hold no right half).
% The lettering of the leaf is set as text: the title in script (it ends with the last word of the left leaf; it runs on across the fold),
% and the imprint at the foot. The point before the script capitals is the hairline start
% of the letter and is not transcribed. The map is the scan's own pixels at full resolution, with the lettering set here
% blanked out of it; its graduation and the values on its curves are part of the picture.
\begin{flushright}\itshape\large Karte für die berechneten\end{flushright}
\begin{center}
\includegraphics[width=\linewidth,height=.76\textheight,keepaspectratio]{orig_XII_s0433_tafel_XIII.png}
\end{center}
\clearpage\SourceLeaf{434}\NoSourceHead\HistoricalFoot{\textit{Gauss' Werke XII}}{}
% Tafel XIV of the Atlas des Erdmagnetismus: the left half of the folding plate (the scans hold no right half).
% The lettering of the leaf is set as text: the title in script (it ends with the last word of the left leaf; it runs on across the fold),
% the subtitle and the imprint at the foot. The point before the script capitals is the hairline start
% of the letter and is not transcribed. The map is the scan's own pixels at full resolution, with the lettering set here
% blanked out of it; its graduation and the values on its curves are part of the picture.
\begin{flushright}\itshape\large Karte für die berechneten\end{flushright}
\begin{flushright}\itshape 2\textsuperscript{te}. Abtheilung\hspace*{6em}\end{flushright}
\begin{center}
\includegraphics[width=\linewidth,height=.76\textheight,keepaspectratio]{orig_XII_s0434_tafel_XIV.png}
\end{center}
\clearpage\SourceLeaf{435}\NoSourceHead\HistoricalFoot{\textit{Gauss' Werke XII.}}{}
% Tafel XV of the Atlas des Erdmagnetismus: the left half of the folding plate (the scans hold no right half).
% The lettering of the leaf is set as text: the title in script (it ends with the last word of the left leaf; it runs on across the fold),
% and the imprint at the foot. The point before the script capitals is the hairline start
% of the letter and is not transcribed. The map is the scan's own pixels at full resolution, with the lettering set here
% blanked out of it; its graduation and the values on its curves are part of the picture.
\begin{flushright}\itshape\large Karte für die berechneten\end{flushright}
\begin{center}
\includegraphics[width=\linewidth,height=.76\textheight,keepaspectratio]{orig_XII_s0435_tafel_XV.png}
\end{center}
\clearpage\SourceLeaf{436}\NoSourceHead\HistoricalFoot{\textit{Gauss' Werke XII.}}{}
% Tafel XVI of the Atlas des Erdmagnetismus: the left half of the folding plate (the scans hold no right half).
% The lettering of the leaf is set as text: the title in script (it ends with the last word of the left leaf; it runs on across the fold),
% the subtitle and the imprint at the foot. The point before the script capitals is the hairline start
% of the letter and is not transcribed. The map is the scan's own pixels at full resolution, with the lettering set here
% blanked out of it; its graduation and the values on its curves are part of the picture.
\begin{flushright}\itshape\large Karte für die berechneten\end{flushright}
\begin{flushright}\itshape 2\textsuperscript{\underline{te}}. Abtheilung\hspace*{6em}\end{flushright}
\begin{center}
\includegraphics[width=\linewidth,height=.76\textheight,keepaspectratio]{orig_XII_s0436_tafel_XVI.png}
\end{center}
\clearpage\SourceLeaf{437}\NoSourceHead\HistoricalFoot{\textit{Gauss' Werke XII.}}{}
% Tafel XVII of the Atlas des Erdmagnetismus: the left half of the folding plate (the scans hold no right half).
% The lettering of the leaf is set as text: the title in script (it ends with the last word of the left leaf; it runs on across the fold),
% and the imprint at the foot. The point before the script capitals is the hairline start
% of the letter and is not transcribed. The map is the scan's own pixels at full resolution, with the lettering set here
% blanked out of it; its graduation and the values on its curves are part of the picture.
\begin{flushright}\itshape\large Karte für die berechneten\end{flushright}
\begin{center}
\includegraphics[width=\linewidth,height=.76\textheight,keepaspectratio]{orig_XII_s0437_tafel_XVII.png}
\end{center}
\clearpage\SourceLeaf{438}\NoSourceHead\HistoricalFoot{\textit{Gauss' Werke XII.}}{}
% Tafel XVIII of the Atlas des Erdmagnetismus: the left half of the folding plate (the scans hold no right half).
% The lettering of the leaf is set as text: the title in script (it ends with the last word of the left leaf; it runs on across the fold),
% the subtitle and the imprint at the foot. The point before the script capitals is the hairline start
% of the letter and is not transcribed. The map is the scan's own pixels at full resolution, with the lettering set here
% blanked out of it; its graduation and the values on its curves are part of the picture.
\begin{flushright}\itshape\large Karte für die berechneten\end{flushright}
\begin{flushright}\itshape 2\textsuperscript{te}. Abtheilung\hspace*{6em}\end{flushright}
\begin{center}
\includegraphics[width=\linewidth,height=.76\textheight,keepaspectratio]{orig_XII_s0438_tafel_XVIII.png}
\end{center}
\clearpage\endgroup

%% ---- begin parts/atlas_zahlentafeln_439_442.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{439}\NoSourceHead
\pdfbookmark[0]{Tafel für die berechneten Werthe von V/R, X, Y und Z.}{orig-div-atlas_zahlentafeln_439_442-0}\hypertarget{orig-div-atlas_zahlentafeln_439_442-0}{}\zlabel{orig-div-atlas_zahlentafeln_439_442-0}\noindent\hfill{\large\bfseries\textls[200]{Tafel} für die berechneten Werthe von V/R, X, Y und Z.}\hfill{\large\bfseries Erste}\par
\bigskip
{\tiny\setlength{\arraycolsep}{1.5pt}\noindent\resizebox{\textwidth}{!}{$
\begin{array}{|r@{\;\vrule width 1.2pt\;}c@{\;\vrule width 1.2pt\;}r|r|r|r|r|r|r|r|r|r@{\;\vrule width 1.2pt\;}r|r|r|r|r|r|r|r|r@{\;\vrule width 1.2pt\;}r|r|r}
\hline
 & & 0^0 & 10^0 & 20^0 & 30^0 & 40^0 & 50^0 & 60^0 & 70^0 & 80^0 & 90^0 & 100^0 & 110^0 & 120^0 & 130^0 & 140^0 & 150^0 & 160^0 & 170^0 & 180^0 & 190^0 & 200^0 & 210^0 \\
\hline
+90^0 & \multicolumn{23}{r}{\mathbf{V/R}=+878{,}6;\ \mathbf{X}=118{,}7\sin(\lambda+22^0\,9');\ \mathbf{Y}=118{,}7\cos(\lambda+2} \\
\hline
 & \mathbf{V/R} & +871{,}8 & +870{,}1 & +868{,}7 & +867{,}7 & +866{,}9 & +866{,}5 & +866{,}4 & +866{,}5 & +866{,}9 & +867{,}6 & +868{,}4 & +869{,}4 & +870{,}5 & +871{,}8 & +873{,}1 & +874{,}6 & +876{,}1 & +877{,}7 & +879{,}3 & +880{,}9 & +882{,}5 & +883{,} \\
+85^0 & \mathbf{X} & +111{,}6 & +131{,}1 & +146{,}5 & +157{,}4 & +163{,}8 & +165{,}9 & +164{,}3 & +159{,}7 & +152{,}8 & +144{,}3 & +134{,}9 & +124{,}8 & +114{,}3 & +103{,}2 & +91{,}0 & +78{,}2 & +63{,}7 & +47{,}6 & +30{,}0 & +11{,}2 & -8{,}1 & -27{,} \\
 & \mathbf{Y} & +115{,}7 & +99{,}8 & +83{,}8 & +60{,}1 & +38{,}7 & +17{,}8 & -1{,}8 & -19{,}6 & -35{,}2 & -48{,}6 & -60{,}0 & -72{,}7 & -78{,}2 & -85{,}7 & -92{,}5 & -98{,}3 & -103{,}0 & -106{,}1 & -106{,}9 & -104{,}7 & -95{,}9 & -89{,} \\
 & \mathbf{Z} & +1622{,}5 & +1622{,}3 & +1623{,}4 & +1625{,}5 & +1628{,}7 & +1632{,}7 & +1637{,}2 & +1642{,}0 & +1646{,}9 & +1651{,}6 & +1656{,}0 & +1659{,}9 & +1663{,}3 & +1666{,}1 & \SourceUncertain{+1668{,}4}{+1663{,}4} & +1670{,}3 & +1671{,}7 & +1672{,}8 & +1673{,}6 & +1674{,}0 & +1674{,}1 & +1673{,} \\[3pt]
 & \mathbf{V/R} & +859{,}4 & +855{,}9 & +853{,}2 & +851{,}2 & +850{,}0 & +849{,}6 & +849{,}8 & +850{,}6 & +851{,}8 & +853{,}2 & +854{,}9 & +856{,}6 & +858{,}4 & +860{,}4 & +862{,}4 & +864{,}7 & +867{,}3 & +870{,}1 & +873{,}2 & +876{,}5 & +879{,}9 & +883{,} \\
\hline
\end{array}$}}
\clearpage\SourceLeaf{440}\NoSourceHead
\noindent\hfill\textbf{\textls[120]{Tafel} für die berechneten Werthe von V/R, X, Y und Z.\qquad Zweit}

\bigskip
\noindent{\fontsize{4.5}{5.6}\selectfont\setlength{\tabcolsep}{1.2pt}%
\adjustbox{max width=\linewidth}{\begin{tabular}{|l|l!{\vrule width 1pt}r|r|r|r|r|r|r|r|r|r!{\vrule width 1pt}r|r|r|r|r|r|r|r|r!{\vrule width 1pt}r|r|r}
\hline
 & & $0^0$ & $10^0$ & $20^0$ & $30^0$ & $40^0$ & $50^0$ & $60^0$ & $70^0$ & $80^0$ & $90^0$ & $100^0$ & $110^0$ & $120^0$ & $130^0$ & $140^0$ & $150^0$ & $160^0$ & $170^0$ & $180^0$ & $190^0$ & $200^0$ & $210^0$ \\
\hline
 & V/R & $+75{,}0$ & $+17{,}0$ & $-41{,}1$ & $-93{,}9$ & $-136{,}6$ & $-166{,}0$ & $-181{,}6$ & $-185{,}5$ & $-181{,}6$ & $-174{,}4$ & $-167{,}7$ & $-162{,}9$ & $-159{,}7$ & $-155{,}4$ & $-147{,}2$ & $-132{,}9$ & $-111{,}9$ & $-85{,}5$ & $-56{,}6$ & $-28{,}1$ & $-2{,}3$ & $+20{,}$ \\
$0^0$ & X & $+804{,}2$ & $+793{,}4$ & $+789{,}9$ & $+795{,}0$ & $+809{,}5$ & $+833{,}4$ & $+865{,}4$ & $+902{,}8$ & $+941{,}5$ & $+977{,}0$ & $+1004{,}5$ & $+1020{,}7$ & $+1023{,}9$ & $+1014{,}7$ & $+995{,}9$ & $+972{,}2$ & $+948{,}9$ & $+931{,}4$ & $+923{,}7$ & $+927{,}6$ & $+942{,}8$ & $+966{,}$ \\
 & Y & $+322{,}0$ & $+337{,}9$ & $+322{,}9$ & $+277{,}4$ & $+208{,}2$ & $+128{,}2$ & $+52{,}8$ & $-4{,}4$ & $-35{,}9$ & $-42{,}6$ & $-33{,}4$ & $-21{,}3$ & $-18{,}8$ & $-32{,}8$ & $-63{,}0$ & $-101{,}7$ & $-137{,}8$ & $-161{,}3$ & $-167{,}1$ & $-157{,}0$ & $-138{,}5$ & $-121$ \\
 & Z & $+115{,}5$ & $-39{,}7$ & $-196{,}6$ & $-335{,}6$ & $-438{,}9$ & $-494{,}8$ & $-501{,}8$ & $-469{,}5$ & $-415{,}2$ & $-358{,}9$ & $-316{,}0$ & $-293{,}6$ & $-287{,}6$ & $-286{,}3$ & $-275{,}9$ & $-245{,}8$ & $-193{,}7$ & $-125{,}9$ & $-55{,}0$ & $+6{,}1$ & $+48{,}7$ & $+72$ \\[1.5pt]
 & V/R & $+5{,}7$ & $-50{,}8$ & $-108{,}1$ & $-160{,}9$ & $-204{,}5$ & $-235{,}9$ & $-254{,}4$ & $-261{,}7$ & $-261{,}5$ & $-257{,}8$ & $-253{,}8$ & $-250{,}9$ & $-248{,}2$ & $-243{,}4$ & $-233{,}9$ & $-217{,}7$ & $-195{,}0$ & $-167{,}3$ & $-137{,}9$ & $-109{,}8$ & $-85{,}2$ & $-64$ \\
\hline
\end{tabular}}}
\clearpage\SourceLeaf{441}\NoSourceHead
\begin{center}\large\textbf{\textls[120]{Tafel} für die berechneten Werthe der Declination, Inclination, der ganzen und der}\end{center}

\bigskip
\noindent{\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.05}%
\resizebox{\textwidth}{!}{%
\begin{tabular}{r|l||r|r|r|r|r|r|r|r|r|r||r|r|r|r|r|r|r|r|r||r|r}
\hline
 & & $0^0$ & $10^0$ & $20^0$ & $30^0$ & $40^0$ & $50^0$ & $60^0$ & $70^0$ & $80^0$ & $90^0$ & $100^0$ & $110^0$ & $120^0$ & $130^0$ & $140^0$ & $150^0$ & $160^0$ & $170^0$ & $180^0$ & $190^0$ & $200^0$ \\
\hline
$+90^0$ & \multicolumn{22}{r}{\textbf{Declination} $=67^0\,51'-\lambda$; \textbf{Inclination} $=+\,85^0\,53',7$; \textbf{Intensität} $=1657,1$; \textbf{Hor}} \\
\hline
 & \textbf{Declination} & $+46^0\,3'$ & $+37^0\,17'$ & $+29^0\,47'$ & $+20^0\,54'$ & $+13^0\,19'$ & $+6^0\,7'$ & $-0^0\,38'$ & $-7^0\,0'$ & $-12^0\,58'$ & $-18^0\,37'$ & $-23^0\,58'$ & $-30^0\,13'$ & $-34^0\,22'$ & $-39^0\,42'$ & $-45^0\,27'$ & $-51^0\,30'$ & $-58^0\,16'$ & $-65^0\,50'$ & $-74^0\,18'$ & $-83^0\,54'$ & $-94^0\,51'$ \\
$+85^0$ & \textbf{Inclination} & $+84^0\,20'$ & $+84^0\,12'$ & $+84^0\,7'$ & $+84^0\,5'$ & $+84^0\,6'$ & $+84^0\,10'$ & $+84^0\,16'$ & $+84^0\,24'$ & $+84^0\,34'$ & $+84^0\,44'$ & $+84^0\,54'$ & $+85^0\,2'$ & $+85^0\,15'$ & $+85^0\,24'$ & $+85^0\,33'$ & $+85^0\,42'$ & $+85^0\,51'$ & $+86^0\,1'$ & $+86^0\,12'$ & $+86^0\,24'$ & $+86^0\,42'$ \\
 & \textbf{Intensität} & $1630,5$ & $1630,6$ & $1632,1$ & $1632,3$ & $1637,4$ & $1641,2$ & $1645,4$ & $1649,9$ & $1654,4$ & $1658,6$ & $1662,6$ & $1666,2$ & $1669,0$ & $1671,5$ & $1673,4$ & $1675,0$ & $1676,1$ & $1676,9$ & $1677,3$ & $1677,3$ & $1676,9$ \\
 & \textbf{Horiz. Int.} & $160,8$ & $164,8$ & $168,8$ & $168,5$ & $168,3$ & $166,8$ & $164,3$ & $160,9$ & $156,8$ & $152,3$ & $147,6$ & $144,4$ & $138,5$ & $134,1$ & $129,7$ & $125,6$ & $121,1$ & $116,3$ & $111,0$ & $105,3$ & $96,3$ \\[3pt]
 & \textbf{Declination} & $+36^0\,0'$ & $+28^0\,0'$ & $+20^0\,28'$ & $+13^0\,16'$ & $+6^0\,40'$ & $+0^0\,41'$ & $-4^0\,35'$ & $-9^0\,3'$ & $-12^0\,40'$ & $-15^0\,26'$ & $-17^0\,28'$ & $-19^0\,7'$ & $-20^0\,30'$ & $-22^0\,15'$ & $-24^0\,38'$ & $-27^0\,53'$ & $-32^0\,6'$ & $-37^0\,17'$ & $-43^0\,27'$ & $-50^0\,35'$ & $-59^0\,3'$ \\
\hline
\end{tabular}}}
\clearpage\SourceLeaf{442}\NoSourceHead
\begingroup
\GaussNewcommand*{\Fs}{\phantom{0}}%
\GaussNewcommand*{\U}[2]{\text{\SourceUncertain{$#1$}{$#2$}}}%
\begin{center}\Large\bfseries\textls[200]{Tafel} für die berechneten Werthe der Declination, Inclination, der ganzen und der h\end{center}
\bigskip
\noindent{\boldmath\bfseries\scriptsize\resizebox{\textwidth}{!}{$
\GaussNewcommand{\arraystretch}{1.05}
\begin{array}{|r||l||r|r|r|r|r|r|r|r|r|r||r|r|r|r|r|r|r|r|r||r}
\hline
 & & 0^0 & 10^0 & 20^0 & 30^0 & 40^0 & 50^0 & 60^0 & 70^0 & 80^0 & 90^0 & 100^0 & 110^0 & 120^0 & 130^0 & 140^0 & 150^0 & 160^0 & 170^0 & 180^0 & 190^0 \\
\hline\hline
 & \text{Declination} & +21^0\,49' & +23^0\Fs4' & +22^0\,14' & +19^0\,14' & \U{+14^0\,26'}{+14^0\,25'} & +\Fs8^0\,45' & +\Fs3^0\,29' & -\Fs0^0\,17' & -\Fs2^0\,11' & -\Fs2^0\,30' & -\Fs1^0\,54' & -\hfill1^0\,12' & -\hfill1^0\Fs4' & -\hfill1^0\,51' & -\hfill3^0\,37' & -\hfill5^0\,58' & -\hfill8^0\,16' & -\hfill9^0\,49' & \U{-10^0\,15'}{-??^0\,15'} & -\hfill9^0\,36' \\
0^0 & \text{Inclination} & +\Fs7^0\,36' & -\Fs2^0\,38' & -12^0\,58' & -21^0\,44' & -27^0\,42' & -30^0\,24' & -30^0\Fs4' & -27^0\,29' & -23^0\,47' & -20^0\Fs9' & -17^0\,27' & -\hfill16^0\Fs3' & -\hfill15^0\,41' & -\hfill15^0\,45' & -\hfill15^0\,27' & -\hfill14^0\Fs7' & -\hfill11^0\,25' & -\hfill7^0\,35' & \U{-\Fs3^0\,21'}{-\Fs?^0\,21'} & +\hfill0^0\,22' \\
 & \text{Intensität} & 873{,}9 & 863{,}3 & 875{,}7 & 906{,}4 & 944{,}1 & 977{,}6 & 1001{,}8 & 1017{,}6 & 1029{,}7 & 1041{,}6 & 1053{,}6 & 1062{,}3 & 1063{,}7 & 1054{,}8 & 1035{,}4 & 1008{,}1 & 978{,}2 & 953{,}6 & \U{940{,}2}{?40{,}2} & 940{,}8 \\
 & \text{Horiz.\ Int.} & 866{,}2 & 862{,}4 & 853{,}4 & 842{,}0 & 835{,}8 & 843{,}2 & 867{,}0 & 902{,}8 & 942{,}2 & 977{,}9 & 1005{,}0 & 1020{,}9 & 1024{,}1 & 1015{,}2 & 997{,}9 & 977{,}5 & 958{,}9 & 945{,}3 & \U{938{,}6}{?38{,}6} & 940{,}8 \\[3pt]
 & \text{Declination} & +21^0\,50' & +23^0\,37' & +23^0\,20' & +20^0\,47' & +16^0\,13' & +10^0\,31' & +\Fs5^0\Fs6' & +\Fs1^0\Fs8' & -\Fs0^0\,58' & -\Fs1^0\,30' & -\Fs1^0\,12' & -\hfill0^0\,50' & -\hfill1^0\Fs4' & -\hfill2^0\,13' & -\hfill4^0\,13' & -\hfill6^0\,37' & -\hfill8^0\,47' & -\hfill10^0\Fs4' & \U{-10^0\,10'}{-?0^0\,10'} & -\hfill9^0\,12' \\
\hline
\end{array}$}}
\clearpage\endgroup
\clearpage\endgroup

%% ---- begin parts/druckfehler_ergaenzungen_444.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{444}\NoSourceHead\HistoricalFoot{XII.}{52}
\pdfbookmark[0]{DRUCKFEHLER UND ERGÄNZUNGEN ZU BAND XII.}{orig-div-druckfehler_ergaenzungen_444-0}\hypertarget{orig-div-druckfehler_ergaenzungen_444-0}{}\zlabel{orig-div-druckfehler_ergaenzungen_444-0}\begin{center}\textbf{\large DRUCKFEHLER UND ERGÄNZUNGEN ZU BAND XII.}\end{center}

{\small
\indent Seite 289 muss das Datum des Briefes [28] lauten: 29. December 1842.

\indent Seite 294 soll die Nr. des Briefes [34] lauten: 865\,a statt 265\,a.
}

\begin{center}\rule{.25\textwidth}{.4pt}\end{center}

\begin{center}\textbf{\large ERGÄNZUNGEN ZU DEN VARIA.}\end{center}

{\small
\noindent\textbf{Zur Nr. 9.}

Eine weitere Äusserung von \textsc{Gauss} über \textsc{Dase} findet sich in einem am 11. März 1851 an \textsc{Encke} gerichteten Briefe. — Die betreffende Briefstelle soll in der Abhandlung 6 des Bandes X,\,2 (\textit{Gauss als Zahlenrechner} von \textsc{Ph. Maennchen}) wiedergegeben werden.

\noindent\textbf{Zur Nr. 20.}

Ein Brief von \textsc{Gauss} an \textsc{Spehr} vom 7. November 1832 befindet sich im Besitz des Oberdirektors Dr. ing. \textsc{Armin Weiner} in Brünn, der dem \textsc{Gauss}archiv eine photographische Nachbildung desselben überlassen hat. — Es heisst unter Anderem in diesem Briefe:
}

»Die Definitivbestimmung des von mir ebendaselbst [auf dem Hilsstandpunkt] im Jahre 1821 zwischen Brocken und Hohehagen gemessenen Winkels ist \(84^0\,40'\,26\overset{\prime\prime}{,}275\). Es stellet sich hienach der Winkel zwischen Hohehagen und Köterberg zu \(76^0\,58'\,59\overset{\prime\prime}{,}425\) und die Summe aller drei Winkel zu \(180^0\,0'\,6\overset{\prime\prime}{,}035\). Ich habe noch nicht Zeit gehabt, den sphäroidischen Excess für dieses Dreieck zu berechnen; jedenfalls aber erhellet schon, dass das Dreieck auf eine befriedigende Art gemessen ist.«

{\small
\noindent\textbf{Zur Nr. 28.}

Unter dem Titel \textit{Briefwechsel zwischen Gauss und J. G. Repsold} sind mehrere Briefe aus den im \textsc{Gauss}archiv befindlichen Handschriften dieses Briefwechsels in den Mitteilungen der Mathematischen Gesellschaft in Hamburg, Bd. VI, Heft 8, 1928, S. 398—431 veröffentlicht worden.

\noindent\textbf{Zur Nr. 41.}

Im Besitze des Dr. ing. \textsc{Armin Weiner}\SourceUncertain{.}{} in Brünn befindet sich noch ein Brief ohne Datum von \textsc{Gauss} an \textsc{Hellwig}, der sich auch auf die Aufgabe 250 aus \textsc{Uflakkers} \textit{Exempelbuch} bezieht, und offenbar dem oben S. 207—216 abgedruckten vorhergegangen war, da er das Problem in viel unvollständigerer Weise behandelt. Auch von diesem Briefe hat das \textsc{Gauss}archiv eine photographische Reproduktion erhalten.
}

\begin{center}\rule{.25\textwidth}{.4pt}\end{center}
\clearpage\endgroup

%% ---- begin parts/berichtigungen_XI1_445.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{445}\begingroup\HistoricalHead{410}{L}{BERICHTIGUNGEN ZU BAND XI, 1.}
\vspace*{5\baselineskip}
\pdfbookmark[0]{BERICHTIGUNGEN ZU BAND XI, 1.}{orig-div-berichtigungen_XI1_445-0}\hypertarget{orig-div-berichtigungen_XI1_445-0}{}\zlabel{orig-div-berichtigungen_XI1_445-0}\begin{center}{\Large\textbf{BERICHTIGUNGEN ZU BAND XI, 1.}}\end{center}
\medskip
\noindent\makebox[3.2em][l]{Seite}\makebox[2.6em][l]{\SourceUncertain{488}{483},}\makebox[2.8em][l]{Zeile}\makebox[4em][l]{12 v. o.}statt »im nächsten Jahre« lies »in den beiden nächsten Jahren«.\par
\noindent\hangindent=12.6em\hangafter=1\makebox[3.2em]{}\makebox[2.6em][l]{494}\makebox[2.8em]{}\makebox[4em][l]{\hspace*{.2em}20\quad »}statt »S. 438 abgedruckt und bewiesen« lies »S. 438 abgedruckt und S. 503—505 bewiesen«.\par
\noindent\makebox[3.2em]{}\makebox[2.6em][l]{499}\makebox[2.8em]{}\makebox[4em][l]{\hspace*{.2em}12 v. u.}statt »darüber aus, dass er« lies »darüber aus.\ \ Dass er«.\par
\noindent\makebox[3.2em]{}\makebox[2.6em][l]{499}\makebox[2.8em]{}\makebox[4em][l]{\hspace*{.2em}10\quad »}statt »Endresultats gibt«; dies« lies »Endresultats gibt« — das«.\par
\noindent\hangindent=12.6em\hangafter=1\makebox[3.2em]{}503, erste Zeile unter der Formel (45) ist hinter »des Sterns sei« zu ergänzen: »gleich Eins gesetzt und«.\par
\clearpage\endgroup
\clearpage\endgroup

%% ---- begin parts/bemerkungen_band_446.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{446}\NoSourceHead\HistoricalFoot{}{52*}
\pdfbookmark[0]{BEMERKUNGEN ZUM ZWÖLFTEN BANDE.}{orig-div-bemerkungen_band_446-0}\hypertarget{orig-div-bemerkungen_band_446-0}{}\zlabel{orig-div-bemerkungen_band_446-0}\begin{center}\textbf{BEMERKUNGEN ZUM ZWÖLFTEN BANDE.}\end{center}

Der vorliegende Band enthält unter dem Gesamttitel \textit{Varia} eine Anzahl kleinerer Notizen und Aufsätze teils aus dem Nachlass, teils aus dem Briefwechsel, die als Ergänzungen zu dem in den vorhergehenden Bänden veröffentlichten Material zu gelten haben, ferner die von \textsc{Gauss} herrührenden Preisaufgaben der Philosophischen Fakultät und der Gesellschaft der Wissenschaften zu Göttingen sowie Nachträge zu den gedruckten Briefwechseln von \textsc{Gauss} mit \textsc{Bolyai}, \textsc{Bessel}, \textsc{Olbers}, \textsc{Schumacher}, \textsc{Dirichlet}, \textsc{Alexander} und \textsc{Wilhelm von Humboldt}. — Die Bearbeitung dieser Stücke haben die beiden Unterzeichneten teils einzeln, teils gemeinsam besorgt, jedoch rühren die Bemerkungen zur Nr. 2 von \textsc{Ph. Maennchen}, die zu den Nrn. 4 und 5 von \textsc{W. Ahrens} (\textdagger) und die zu den auf den Streit \textsc{Lamont-Wilhelm Weber} bezüglichen Briefstellen des Briefwechsels \textsc{Gauss-Schumacher} von \textsc{Cl. Schaefer} her. — Es folgt eine Wiedergabe des \textit{Atlas des Erdmagnetismus}, die \textsc{Schlesinger} bearbeitet hat und über die das Nötige in der Bemerkung auf S. 408 gesagt ist.

Die Generalredaktion lag in den Händen der Unterzeichneten. Bei der Bearbeitung einzelner Teile der \textit{Varia}, sowie bei der Beschaffung des oft schwer zugänglichen Materials an Briefen und Sonstigem hatten wir uns der Hilfe und des Rats von \textsc{Eduard Berend}, \textsc{Friedrich Engel}, \textsc{Robert Fritzsche}, \textsc{Andreas Galle}, \textsc{Harald Geppert}, \textsc{Leonard Nelson} (\textdagger), \textsc{N. E. Nörlund}, \textsc{Oskar Perron}, \textsc{Rudolf Steinheil}, \textsc{Armin Weiner}, sowie der Auskunftstelle der preussischen Staatsbibliothek und der Firma \textsc{Karl Ernst Henrici} in Berlin zu erfreuen. Besonders ist noch die überaus wertvolle Vorarbeit hervorzuheben, die \textsc{Paul Staeckel} (\textdagger) namentlich für die Ergänzungen zum Briefwechsel \textsc{Gauss-Schumacher} geleistet hatte. Bei einzelnen Fragen in bezug auf den \textit{Atlas des Erdmagnetismus} ist \textsc{Adolf Schmidts} Rat von Bedeutung gewesen.

Mit diesem Bande erscheint die Herausgabe von \textsc{Gauss}' gesammelten Werken im engeren Sinne abgeschlossen. Was noch aussteht rührt nicht mehr von \textsc{Gauss} selbst her, sondern handelt über ihn und sein Werk. Dazu gehören vor allem die Aufsätze über \textsc{Gauss}' wissenschaftliche Tätigkeit auf den verschiedenen Gebieten, die, soweit sie die reine Mathematik betreffen, in der zweiten Abteilung des Bandes X (vergl. Werke X, 1, S. 577), und, soweit sie auf Geodäsie, Physik und Astronomie bezug haben, in der zweiten Abteilung des Bandes XI (vergl. Werke XI, 1, S. 509) erscheinen, sowie der geplante \textls[120]{Supplementband} (vergl. \textit{Über den Stand der Herausgabe von Gauss' Werken}, Nachrichten der K. Gesellschaft der Wissenschaften zu Göttingen, Geschäftliche Mitteilungen 1898, Heft I, Öffentliche Sitzung vom 30. April 1898; Mathematische Annalen, Band 51, S. 129—133, insbesondere S. 132), der ausführliche Register, eine Beschreibung des Nachlasses und wenn möglich noch biographisches Material enthalten soll.

\begin{flushright}\textsc{M. Brendel}.\quad \textsc{L. Schlesinger}.\end{flushright}
\clearpage\endgroup

%% ---- begin parts/inhalt_448_450.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{448}\NoSourceHead
\vspace*{6\baselineskip}
\pdfbookmark[0]{Inhalt.}{orig-div-inhalt_448_450-0}\hypertarget{orig-div-inhalt_448_450-0}{}\zlabel{orig-div-inhalt_448_450-0}\begin{center}{\Large\bfseries\textls[200]{Inhalt.}}\end{center}
\medskip
\begin{center}{\large GAUSS WERKE BAND XII.}\\[2pt]{\large VARIA.\quad ATLAS DES ERDMAGNETISMUS.}\end{center}
\begin{center}\rule{6em}{.4pt}\end{center}
\begin{center}VARIA.\end{center}
{\bfseries
\noindent\hangindent=2.5em\hangafter=1\makebox[2.5em][l]{1.}Aus dem Briefwechsel zwischen \textsc{Gauss} und \textsc{Hansen}\dotfill\makebox[3.5em][c]{Seite}\makebox[2em][r]{3}\par
\noindent\hspace*{2.5em}Bemerkungen\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{9}\par
\noindent\hangindent=2.5em\hangafter=1\makebox[2.5em][l]{2.}Aufgabe\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{10}\par
\noindent\hspace*{2.5em}Bemerkung\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{11}\par
\noindent\hangindent=2.5em\hangafter=1\makebox[2.5em][l]{3.}Beziehungen zwischen den Summen der Zahlen und ihrer Würfel\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{11}\par
\noindent\hangindent=2.5em\hangafter=1\makebox[2.5em][l]{4.}\textsc{Euler}sche (magische) Quadrate\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{13}\par
\noindent\hspace*{2.5em}Bemerkungen\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{16}\par
\noindent\hangindent=2.5em\hangafter=1\makebox[2.5em][l]{5.}Achtköniginnenproblem\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{19}\par
\noindent\hspace*{2.5em}Bemerkungen\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{27}\par
\noindent\hangindent=2.5em\hangafter=1\makebox[2.5em][l]{6.}Interpolationsmethode für halbe Intervalle des Arguments\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{29}\par
\noindent\hangindent=2.5em\hangafter=1\makebox[2.5em][l]{7.}Mechanische Quadratur\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{31}\par
\noindent\hangindent=2.5em\hangafter=1\makebox[2.5em][l]{8.}Zu den \textsc{Weidenbach}schen Tafeln für den Unterschied der Logarithmen von Summe und\newline Differenz zweier Zahlen\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{33}\par
\noindent\hangindent=2.5em\hangafter=1\makebox[2.5em][l]{9.}Praxis des numerischen Rechnens\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{37}\par
\noindent\hspace*{2.5em}Bemerkung\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{48}\par
\noindent\hangindent=2.5em\hangafter=1\makebox[2.5em][l]{10.}Drei Notizen zur Variationsrechnung\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{49}\par
\noindent\hspace*{2.5em}Bemerkung\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{52}\par
\noindent\hangindent=2.5em\hangafter=1\makebox[2.5em][l]{11.}Inhalt eines Vielecks von \(n\) Seiten\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{53}\par
\noindent\hspace*{2.5em}Bemerkungen\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{53}\par
\noindent\hangindent=2.5em\hangafter=1\makebox[2.5em][l]{12.}Geometrische Aufgabe\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{54}\par
\noindent\hspace*{2.5em}Bemerkung\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{56}\par
\noindent\hangindent=2.5em\hangafter=1\makebox[2.5em][l]{13.}Zur Metaphysik der Mathematik\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{57}\par
\noindent\hspace*{2.5em}Bemerkung\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{61}\par
\noindent\hangindent=2.5em\hangafter=1\makebox[2.5em][l]{14.}Über Philosophen.\quad Schwerpunkt eines Körpers\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{62}\par
\noindent\hspace*{2.5em}Bemerkung\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{63}\par
\noindent\hangindent=2.5em\hangafter=1\makebox[2.5em][l]{15.}Mittelpunktsgleichung nach \textsc{Ulughbe} in Zeittertien\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{64}\par
\noindent\hspace*{2.5em}Bemerkungen\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{65}\par
\noindent\hangindent=2.5em\hangafter=1\makebox[2.5em][l]{16.}Ein Brief an \textsc{Encke}\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{69}\par
\noindent\hspace*{2.5em}Bemerkungen\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{70}\par
\noindent\hangindent=2.5em\hangafter=1\makebox[2.5em][l]{17.}Kindersterblichkeit\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{71}\par
}
\clearpage\SourceLeaf{449}\HistoricalHead{414}{L}{INHALT.}
\tolerance=9999\emergencystretch=6em
\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{18.}Schriftstücke zu den trigonometrischen Messungen im Bremischen\dotfill\makebox[3.2em][r]{Seite}\makebox[2.6em][r]{73}\par
\noindent\hangindent=2.2em\hangafter=0 Übersicht der trigonometrischen Messungen von 1824 nebst einem Theile der frühern Hannoverischen, der Holländischen und der Dänischen Dreiecke. Karte zwischen Seite 86 und 87.\par
\noindent\hangindent=2.2em\hangafter=0 Bemerkungen\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{87}\par
\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{19.}Zwei Briefe von \textsc{Gauss} an \textsc{Johann Georg Soldner}\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{88}\par
\noindent\hangindent=2.2em\hangafter=0 Bemerkung\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{95}\par
\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{20.}Sechs Briefe an \textsc{Friedrich Wilhelm Spehr} über die Braunschweigische Landesvermessung 1828 bis 1832\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{96}\par
\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{21.}Flächeninhalt des Grossen Oceans und einiger Länder\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{108}\par
\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{22.}Über ein neues Hilfsmittel für die magnetischen Beobachtungen\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{109}\par
\noindent\hangindent=2.2em\hangafter=0 Bemerkung\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{110}\par
\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{23.}Extrait d'un mémoire, contenant une nouvelle theorie des attractions d'un corps homogene de figure spheroïdique elliptique: lequel paraitra dans le 2. Volume des Nouveaux Memoires de la Societé royale de Göttingen\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{110}\par
\noindent\hangindent=2.2em\hangafter=0 Bemerkung\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{114}\par
\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{24.}Zwei Briefe von \textsc{Gauss} an \textsc{Johann Friedrich Benzenberg}\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{114}\par
\noindent\hangindent=2.2em\hangafter=0 Bemerkung\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{117}\par
\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{25.}Briefwechsel zwischen \textsc{Gauss} und \textsc{Karl August v. Steinheil}\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{117}\par
\noindent\hangindent=2.2em\hangafter=0 Bemerkungen\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{138}\par
\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{26.}Ein Brief von \textsc{Gauss} an \textsc{Christopher Hansteen}\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{138}\par
\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{27.}\textsc{Gauss} an \textsc{Karl Ludwig Harding}, 28. November 1806\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{145}\par
\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{28.}Zwei Briefe von \textsc{Gauss} an \textsc{Johann Georg Repsold} in Hamburg\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{145}\par
\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{29.}Urteil über \textsc{Kellners} orthoskopisches Okular\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{149}\par
\noindent\hangindent=2.2em\hangafter=0 Bemerkung\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{151}\par
\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{30.}Schreiben des Herrn Ministerialraths \textsc{v. Steinheil} an den Herausgeber [der Astronomischen Nachrichten]\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{151}\par
\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{31.}Ein Brief von \textsc{Gauss} an \textsc{Adolf} und \textsc{Georg Repsold} in Hamburg\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{153}\par
\noindent\hangindent=2.2em\hangafter=0 Bemerkung\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{155}\par
\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{32.}Deutscher Entwurf der Einleitung zur Theoria motus corporum coelestium\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{156}\par
\noindent\hangindent=2.2em\hangafter=0 Bemerkungen\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{162}\par
\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{33.}Zusatz zu der Abhandlung »Summarische Übersicht der zur Bestimmung der Bahnen der beiden neuen Hauptplaneten angewandten Methoden«\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{163}\par
\noindent\hangindent=2.2em\hangafter=0 Bemerkungen\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{164}\par
\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{34.}Über einen Brief von \textsc{Gauss} an \textsc{J. Bertrand}, betreffend eine Stelle in der Theoria motus\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{165}\par
\noindent\hangindent=2.2em\hangafter=0 Bemerkung\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{167}\par
\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{35.}Ein Brief von \textsc{Gauss} an \textsc{W. v. Struve}\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{167}\par
\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{36.}Prüfung eines von dem Uhrmacher Herrn I. C. \textsc{Hanneke} in Bremerlehe verfertigten Chronometers\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{170}\par
\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{37.}Über den \textsc{d'Angos}schen Kometen\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{172}\par
\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{38.}Astronomische Antrittsvorlesung\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{177}\par
\noindent\hangindent=2.2em\hangafter=0 Bemerkungen\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{198}\par
\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{39.}\textsc{Gauss} an \textsc{Encke}, 25. Februar 1819\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{200}\par
\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{40.}Zwei Briefe an \textsc{Jakob Friedrich Fries}\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{201}\par
\noindent\hangindent=2.2em\hangafter=0 Bemerkungen\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{206}\par
\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{41.}Ein Brief von \textsc{Gauss} an \textsc{Joh. Chr. Ludwig Hellwig}\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{206}\par
\noindent\hangindent=2.2em\hangafter=0 Bemerkung\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{216}
\tolerance=1000\emergencystretch=3em
\clearpage\SourceLeaf{450}\HistoricalHead{415}{R}{INHALT.}
\noindent 42. Preisaufgaben\dotfill\makebox[3.2em][r]{Seite}\makebox[2.4em][r]{218}\par
\noindent\hspace*{3em}A. Für die Philosophische Fakultät\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{218}\par
\noindent\hspace*{3em}B. Für die Gesellschaft der Wissenschaften\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{222}\par
\noindent\hspace*{1.6em}Bemerkungen\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{226}\par
\noindent 43. Nachträge zu den gedruckten Briefwechseln\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{228}\par
\noindent\hspace*{2.8em}\makebox[2.2em][r]{I.} Zum Briefwechsel \textsc{Gauss}-\textsc{Bessel}\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{228}\par
\noindent\hspace*{5.4em}Bemerkung\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{228}\par
\noindent\hspace*{2.8em}\makebox[2.2em][r]{II.} Zum Briefwechsel \textsc{Gauss}-\textsc{Wolfgang Bolyai}\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{229}\par
\noindent\hspace*{5.4em}Bemerkungen\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{232}\par
\noindent\hspace*{2.8em}\makebox[2.2em][r]{III.} Zum Briefwechsel \textsc{Gauss}-\textsc{Olbers}\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{234}\par
\noindent\hspace*{5.4em}Bemerkung\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{255}\par
\noindent\hspace*{2.8em}\makebox[2.2em][r]{IV.} Zum Briefwechsel \textsc{Gauss}-\textsc{Schumacher}\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{256}\par
\noindent\hspace*{5.4em}Bemerkung zu den Nrn. [22] bis [32]\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{291}\par
\noindent\hspace*{5.4em}Bemerkungen\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{306}\par
\noindent\hspace*{2.8em}\makebox[2.2em][r]{V.} Zum Briefwechsel \textsc{Gauss}-\textsc{Dirichlet}\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{309}\par
\noindent\hspace*{5.4em}Bemerkungen\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{311}\par
\noindent\hspace*{2.8em}\makebox[2.2em][r]{VI.} Zum Briefwechsel \textsc{Gauss}-A. \textsc{v. Humboldt}\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{312}\par
\noindent\hspace*{5.4em}Bemerkungen\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{319}\par
\noindent\hspace*{2.8em}\makebox[2.2em][r]{VII.} Zum Briefwechsel \textsc{Gauss}-W. v. \textsc{Humboldt}\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{320}\par
\noindent\hspace*{5.4em}Bemerkung\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{322}\par
\noindent Nachtrag zu der Nr. 29\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{323}\par
\noindent\hspace*{1.6em}Bemerkung\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{325}\par
\noindent Register zu den Varia\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{326}\par
\begin{center}\rule{2.5em}{.4pt}\end{center}
\begin{center}ATLAS.\end{center}
\noindent\hangindent=5.6em\hangafter=1 Atlas des Erdmagnetismus nach den Elementen der Theorie entworfen. Supplement zu den Resultaten aus den Beobachtungen des Magnetischen Vereins. Unter Mitwirkung von C. W. B. \textsc{Goldschmidt} herausgegeben von C. F. \textsc{Gauss} und W. \textsc{Weber}\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{335}\par
\noindent\hspace*{2em}Vorrede\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{337}\par
\noindent\hspace*{2em}Erklärung der Karten und Zahlentafeln\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{339}\par
\noindent\hspace*{2em}Inhalt\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{406}\par
\noindent\hspace*{2em}Bemerkung\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{408}\par
\noindent\hspace*{2em}Tafeln.\quad Vergleichung der Rechnung und Beobachtung.\par
\noindent\hspace*{2em}Karten.\quad Tafeln I bis XVIII.\par
\noindent\hspace*{2em}Zahlentafeln.\par
\begin{center}\rule{5em}{.4pt}\end{center}
\noindent Druckfehler und Ergänzungen zu Band XII\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{409}\par
\noindent Berichtigungen zu Band XI, 1\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{410}\par
\noindent Bemerkungen zu Band XII\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{411}\par
\vspace{3\baselineskip}
\begin{center}\rule{8em}{.4pt}\end{center}
\vspace{5\baselineskip}
\begin{center}Göttingen, Druck der Dieterichschen Universitäts-Buchdruckerei (W. Fr. \textls[120]{Kaestner}).\end{center}
\clearpage\endgroup

%% ---- begin edition_notice.tex (inlined; the line after its last line continues the line that input it)
\clearpage\NoSourceHead
\pdfbookmark[0]{Zur digitalen Ausgabe}{orig-notice}\hypertarget{orig-notice}{}\zlabel{orig-notice}\begin{center}\large Zur digitalen Ausgabe\end{center}
Diese Ausgabe enthält den zwölften Band von Gauss' Werken (Göttingen 1929) vollständig: die Titelblätter mit dem Bildnis; die Varia, Nr.~1 bis 43, mit dem Register; den Atlas des Erdmagnetismus mit seinem Titel, der Vorrede, der Erklärung der Karten und Zahlentafeln, dem Inhalt, der Vergleichung der Rechnung und Beobachtung, den achtzehn Tafeln und den Zahlentafeln; die Druckfehler und Ergänzungen, die Berichtigungen zur ersten Abteilung des elften Bandes, die Bemerkungen zum Bande und das Inhaltsverzeichnis. Wiedergegeben sind die Digitalisatblätter \SourceScope; die übrigen Blätter sind leer.

Text, Formeln, Tabellen und Figuren wurden von einer KI in bearbeitbares LaTeX transkribiert und gesetzt: von Claude Opus 5.5 (Anthropic) mit der Einstellung effort high, über die Message Batches API, mit einer Anfrage je Digitalisatblatt, am 8. Dezember 2026. Grundlage ist das \href{https://gdz.sub.uni-goettingen.de/id/PPN236060120}{Göttinger Digitalisat PPN236060120}. 325 Blätter wurden zweimal gelesen; wo die beiden Lesungen im Inhalt voneinander abweichen, wurde am Digitalisat entschieden, und wo keine der beiden dem Druck entsprach, wurde nach dem Druck berichtigt (READINGS.tsv). Zusammensetzung, Satz und die Prüfung einzelner Blätter am Digitalisat (CHECKED\_PAGES.tsv) besorgte Claude Opus 5.5 mit der Einstellung effort max am 9. Dezember 2026. Die historische Autorschaft von Gauss, seinen Briefpartnern und W.~Weber sowie die Bemerkungen der Bearbeiter L.~Schlesinger, M.~Brendel, Ph.~Maennchen, W.~Ahrens und Cl.~Schaefer bleiben erhalten. Die moderne Schrift und der neue Seitenumbruch bilden keine historische Typenidentität ab. Die Druckseitenzahlen stehen im Kopf, die fortlaufende Seitenzählung dieser Ausgabe unten in der Mitte.

Historische Schreibweise, Zahlen und Angaben sind beibehalten, auch offensichtliche Druckfehler der Vorlage. Eine mathematische oder sachliche Berichtigung des historischen Textes ist nicht Gegenstand dieser Ausgabe.

Unsichere Lesungen sind im Quelltext mit dem Befehl \texttt{\textbackslash SourceUncertain} ausgezeichnet. Der Satz zeigt die wahrscheinlichere Lesung; jede solche Stelle steht mit den anderen Lesungen, die das Digitalisat zulässt, in DOUBTS.tsv neben dieser Datei. So ist in der Vergleichung der Rechnung und Beobachtung (Digitalisatblatt 419, Nr.~97, Hobarttown) die dritte Ziffer der berechneten Intensität im Digitalisat beschädigt; gesetzt ist 1894, das mit dem gedruckten Unterschied $+77$ gegen den beobachteten Wert 1817 übereinstimmt.

Die achtzehn Tafeln des Atlas liegen im Digitalisat nur mit der linken Hälfte jedes gefalteten Blattes vor; ihr Titel läuft über den Falz und ist hier so weit wiedergegeben, wie ihn die linke Hälfte trägt. Jede Karte ist als Bild aus dem Digitalisat in voller Auflösung wiedergegeben (ILLUSTRATIONS.tsv); ihre Gradzahlen und die Werte an den Kurven sind Teil des Bildes. Titel, Untertitel und Unterschrift (\textit{Gauss' Werke XII}) jeder Tafel sind als Text gesetzt und im Bild ausgespart. Das Bildnis auf dem Titelblatt ist ebenfalls ein Bild aus dem Digitalisat. Die Übersicht der trigonometrischen Messungen von 1824 und die übrigen Figuren sind als bearbeitbare Zeichnungen gesetzt, ihre Beschriftung als Text.

Hinweis zu den Rechten an der Bemerkung von Clemens Schaefer zu den Nrn.~[22] bis [32] der Varia Nr.~43 (Nachträge zum Briefwechsel zwischen Gauss und Schumacher, Druckseiten 291 und 292): Die Rechte am Originalwerk liegen bei seinem Verfasser oder dessen Vertretern oder Erben. Unsere Transkription, Übersetzung, Korrekturen und unser Satz wurden von KI erstellt. Sie haben keinen menschlichen Urheber und sind nach unserem Verständnis nicht urheberrechtlich geschützt; soweit dennoch ein Recht von uns besteht, ist es unter CC0 1.0 der Gemeinfreiheit gewidmet. Diese gesamte Arbeit gibt das Originalwerk wieder oder übersetzt es; nichts hier lizenziert oder gestattet daher eine Vervielfältigung, Übersetzung oder sonstige Nutzung dieses Werkes. Diese Ausgabe wird zu Bildungszwecken und ohne Gewinnabsicht veröffentlicht, und wir beanspruchen keine Rechte, die wir nicht haben. Wenn Sie Rechte an diesem Werk haben und seiner Veröffentlichung hier widersprechen, eröffnen Sie bitte ein Issue auf GitHub; wir nehmen es dann herunter.

\clearpage
\endgroup
\clearpage
\markboth{}{}
\pagenumbering{arabic}
\renewcommand{\EdPrefix}{en-}
\pdfbookmark[-1]{Part II. English translation}{en-edition}
\hypertarget{part-en}{}\zlabel{part-en}
\begingroup
% Part II. English translation, from the edition translations/volume_XII/english/main.tex in the repository gauss-collected-works; only the font set-up, anchors and image paths changed
%% the edition's own definitions, from its preamble, set inside its part
% the edition's language
\selectlanguage{english}
\setlength{\parindent}{1.2em}
\setlength{\parskip}{0pt plus .3pt}
\setlength{\emergencystretch}{1.4em}
\widowpenalty=10000\clubpenalty=10000\displaywidowpenalty=10000
\pagestyle{fancy}\fancyhf{}\fancyfoot[C]{\thepage}
\GaussNewcommand{\headrulewidth}{0pt}\raggedbottom
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{\EdPrefix native-#1}{}\label{\EdPrefix native-#1}}
\GaussNewcommand{\NoSourceHead}{\fancyhead{}\fancyfoot[L]{}\fancyfoot[R]{}}
\GaussNewcommand{\HistoricalHead}[3]{\NoSourceHead\fancyhead[#2]{\small #1}\fancyhead[C]{\fontsize{7.5}{9}\selectfont #3}}
\GaussNewcommand{\HistoricalFoot}[2]{\fancyfoot[L]{\small #1}\fancyfoot[R]{\small #2}}

\providecommand{\SourceUncertain}[2]{#1}
\providecommand{\AstroFont}{}
\providecommand{\GreekFont}{}
\providecommand{\CyrFont}{}
\providecommand{\SignSerif}{}
\GaussNewcommand{\AstroSign}[1]{\ensuremath{\mathord{\text{\GaussSignCode{#1}}}}}
\providecommand{\Sun}{\AstroSign{2609}}\providecommand{\SunSign}{\AstroSign{2609}}\providecommand{\SignSun}{\AstroSign{2609}}
\providecommand{\Sunsign}{\AstroSign{2609}}\providecommand{\AstroSun}{\AstroSign{2609}}
\providecommand{\MoonSign}{\AstroSign{263E}}\providecommand{\Moon}{\AstroSign{263E}}\providecommand{\SignMoon}{\AstroSign{263E}}
\providecommand{\AstroMoon}{\AstroSign{263E}}
\providecommand{\SignEarth}{\AstroSign{2641}}\providecommand{\AstroEarth}{\AstroSign{2641}}
\providecommand{\Mercury}{\AstroSign{263F}}\providecommand{\PlanetMercury}{\AstroSign{263F}}
\providecommand{\Venus}{\AstroSign{2640}}\providecommand{\PlanetVenus}{\AstroSign{2640}}
\providecommand{\Mars}{\AstroSign{2642}}\providecommand{\PlanetMars}{\AstroSign{2642}}\providecommand{\mars}{\AstroSign{2642}}
\providecommand{\Jupiter}{\AstroSign{2643}}\providecommand{\PlanetJupiter}{\AstroSign{2643}}\providecommand{\jupiter}{\AstroSign{2643}}
\providecommand{\Saturn}{\AstroSign{2644}}\providecommand{\PlanetSaturn}{\AstroSign{2644}}\providecommand{\Saturnsign}{\AstroSign{2644}}
\providecommand{\Uranus}{\AstroSign{2645}}
\providecommand{\Ceres}{\AstroSign{26B3}}\providecommand{\Pallas}{\AstroSign{26B4}}\providecommand{\PallasSign}{\AstroSign{26B4}}
\providecommand{\PlanetPallas}{\AstroSign{26B4}}\providecommand{\Juno}{\AstroSign{26B5}}\providecommand{\Vesta}{\AstroSign{26B6}}
\providecommand{\AscNode}{\AstroSign{260A}}\providecommand{\AscendingNode}{\AstroSign{260A}}\providecommand{\Node}{\AstroSign{260A}}
\providecommand{\Knoten}{\AstroSign{260A}}\providecommand{\DescNode}{\AstroSign{260B}}
\providecommand{\Conjunction}{\AstroSign{260C}}\providecommand{\Opposition}{\AstroSign{260D}}
\providecommand{\VernalEquinox}{\AstroSign{2648}}
\providecommand{\PointingHand}{\AstroSign{261B}}
\providecommand{\Thaler}{{\GaussResponse}}
\providecommand{\Reichsthaler}{\raisebox{.3ex}{\scriptsize.}\kern-.05em\textit{\textflorin{}}}
\providecommand{\ThalerSign}{\raisebox{.3ex}{\scriptsize.}\kern-.05em\textit{\textflorin{}}}
\providecommand{\UprightNeq}{\mathrel{\ooalign{$=$\cr\hidewidth$\vert$\hidewidth\cr}}}
\providecommand{\varbeta}{\text{\GaussGlyph{03D0}{GaussBetaSymbol.pdf}}}
\providecommand{\GreekText}[1]{{\GreekFont #1}}
\providecommand{\CyrText}[1]{{\CyrFont #1}}
\providecommand{\cyrillicfont}{\CyrFont}
\providecommand{\TextFraktur}[1]{\textfrak{#1}}
\providecommand{\SourcePlate}[2]{\begin{center}\includegraphics[width=\linewidth]{#1}\end{center}}

\providecommand{\OtherRightsOmittedText}[1]{[\textit{A passage by #1 is left out of this deposit: its rights belong to its author or
  heirs. It is in our edition on GitHub.}]}
\ifcsname OtherRights\endcsname\expandafter\RenewEnviron\else\expandafter\NewEnviron\fi{OtherRights}[1]{%
  \ifOmitOtherRights\par\noindent\OtherRightsOmittedText{#1}\par
  \else\par\BODY\par\fi}
\providecommand{\OtherRightsInput}[2]{\ifOmitOtherRights\clearpage\par\noindent\OtherRightsOmittedText{#1}\par\else\input{#2}\fi}
\GaussNewcommand{\SourceScope}{2, 6, 10--94, 96--342, 344, 346--419, 421--442, 444--446, 448--450}
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{\EdPrefix native-#1}{}}
\OmitOtherRightstrue

%% the text

%% ---- begin parts/opening_titles_002_006.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{2}\NoSourceHead

\noindent\fbox{\begin{minipage}[t][0.9\textheight][t]{\dimexpr\linewidth-2\fboxsep-2\fboxrule\relax}
\centering
\vspace*{0.18\textheight}
{\fontsize{30}{36}\selectfont\bfseries CARL FRIEDRICH GAUSS\par}
\vspace{2.5em}
{\fontsize{34}{40}\selectfont\bfseries\textls[300]{WORKS}\par}
\vspace{4em}
{\Large\bfseries TWELFTH VOLUME\par}
\vspace{3em}
{\scriptsize\bfseries PUBLISHED\par}
\vspace{1.5em}
{\tiny\bfseries BY THE\par}
\vspace{2em}
{\Large\bfseries SOCIETY OF SCIENCES\par}
\vspace{1.8em}
{\tiny\bfseries IN\par}
\vspace{2em}
{\Large\bfseries\textls[400]{GÖTTINGEN}\par}
\vfill
{\large\bfseries ON COMMISSION WITH JULIUS SPRINGER IN BERLIN\par}
\vspace{1.5em}
{\large\bfseries 1929\par}
\vspace*{0.1\textheight}
\end{minipage}}
\clearpage\SourceLeaf{6}\NoSourceHead
\begin{center}
{\fontsize{30}{36}\selectfont CARL\ \ FRIEDRICH\ \ GAUSS}\par
\vspace{2.2\baselineskip}
{\fontsize{44}{52}\selectfont\bfseries WORKS}\par
\vspace{3\baselineskip}
{\large\textls[150]{TWELFTH VOLUME.}}\par
\vspace{3\baselineskip}
\includegraphics[width=.36\textwidth]{orig_XII_s0006_portrait.png}\par
\vspace{3\baselineskip}
{\small\bfseries PUBLISHED}\par
\vspace{.8\baselineskip}
{\footnotesize\bfseries BY\ \ THE}\par
\vspace{.8\baselineskip}
{\Large SOCIETY\ \ OF\ \ SCIENCES}\par
\vspace{.8\baselineskip}
{\footnotesize\bfseries IN}\par
\vspace{.8\baselineskip}
{\LARGE\textls[400]{GÖTTINGEN.}}\par
\vspace{.8\baselineskip}
{\large ON\ \ COMMISSION\ \ WITH\ \ JULIUS\ \ SPRINGER\ \ IN\ \ BERLIN.}\par
\vspace{.8\baselineskip}
{\large\bfseries 1929.}\par
\end{center}
\clearpage\endgroup

%% ---- begin parts/varia_01_hansen_010_016.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{10}\NoSourceHead\HistoricalFoot{}{1\textsuperscript{*}}
\pdfbookmark[0]{1. From the correspondence between Gauss and Hansen.}{en-div-varia_01_hansen_010_016-0}\hypertarget{en-div-varia_01_hansen_010_016-0}{}\zlabel{en-div-varia_01_hansen_010_016-0}\begin{center}\textbf{1. From the correspondence between Gauss and Hansen.}\end{center}

\bigskip
\begin{center}\textsc{Hansen} to \textsc{Gauss}.\end{center}

\medskip
\begin{flushright}Seeberg, 27 November 1825.\end{flushright}
\begin{center}Your Honor\end{center}
\noindent will kindly excuse my taking the liberty of troubling you with these lines.

14 days ago I received from Prof. \textsc{Schumacher} the 3rd number of the Astronomische Abhandlungen, in which your last prize essay[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textit{Allgemeine Auflösung der Aufgabe, die Theile einer gegebnen Fläche auf einer andern gegebnen so abzubilden, dass die Abbildung dem abgebildeten in den kleinsten Theilen ähnlich wird,} Altona 1825. Werke IV, S. 189---216.]}\endgroup] is printed. I had indeed had the manuscript in my hands earlier, but I lacked sufficient time to go through it attentively; hence I have now made this my most earnest task\ \ With the thoroughness and clarity so characteristic of you, I see, you have treated this subject too, and have thereby spread a light in this branch of mathematics that is all the more welcome, since what was known about it had until now lain jumbled together in a motley chaos. For the most part the authors of the previous kinds of projection have arbitrarily sought to fulfill one condition, to the greater or lesser detriment of the others, without showing in doing so to what extent it stood in essential connection with the problem. An essential requirement for the representation of any surface on another seems to me to be that similarity exists in the smallest parts; without this one would be able to count less and less on the similarity of any finite part, and I would be inclined to call only such a representation
\clearpage\SourceLeaf{11}\HistoricalHead{4}{L}{MISCELLANEOUS.}
\noindent of a surface a projection. But, apart from the fact\SourceUncertain{,}{.} that most of the previous map projections would cease to be projections\SourceUncertain{,}{.} I find a seemingly stronger objection in many a perspective representation\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{*)}\footnotetext{E.g. the orthographic (projection).}\endgroup, where similarity in the smallest parts does not exist. It is certain, however, that some condition must be present in order to be able to call the transfer of any surface, according to certain rules, onto another a representation of the former. For without such a condition one would always (in the notation of your treatise)
\[
\begin{aligned}
T&=f\,(t,u)\\
U&=f'(t,u),
\end{aligned}
\]
\noindent where the functions indicated by \(f\) and \(f'\) would be entirely arbitrary, have to call a representation or laying-down or projection of the surface determined by \(t\) and \(u\). I should be very pleased if you would be so kind as to give me some enlightenment on this at some convenient time, in case it could be done with little trouble.

Article 11 of your valuable treatise gives rise, as I see, to interesting results on the stereographic projection; I have also derived others from it, of which the variously arranged stereographic ones are special cases. The projection given by you on pag. 16[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Werke IV, S. 203, 204.]}\endgroup] I have communicated to Legation Councilor \textsc{Stieler}, who will apply it in his maps. Certainly everyone, like me, looks forward eagerly to the appearance of special applications of that problem to higher geodesy, for which it is certainly very fruitful. Are not, among other things, the foundations of a spheroidal trigonometry contained in Art. 13?

A few days ago I received from Mr. v. \textsc{Lindenau}, \textit{Supplement to the fourth}, \textit{fifth}, \textit{and sixth editions of the Encyclopaedia Britannica}, Vol. third.[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{Edinburgh, 1824.]}\endgroup] In the article »Differential calculus«[\begingroup\GaussNewcommand{\thefootnote}{†)}\footnotemark\GaussNewcommand{\thefootnote}{[†)}\footnotetext{loc. cit. S. 568—572.]}\endgroup] I find many strange things, among others many notations which I have never seen anywhere before; further, the author asserts that the differential calculus is still very imperfect,
\clearpage\SourceLeaf{12}\HistoricalHead{5}{R}{HANSEN TO GAUSS.}
\noindent that one cannot differentiate every function. He seems to base the latter assertion especially on the following. He says [S. 569]

Let]
\[
\begin{aligned}
x^1a&=x+a\\
x^2a&=x\times a\\
&=x+\{x+\{\cdots&&\qquad\qquad\text{to }(a)\text{ terms}\\
x^3a&=x^a\\
&=x\times\{x\times\{\cdots&&\qquad\qquad\text{to }(a)\text{ terms}\\
x^4a&=x^{x^{x^{\cdot^{\cdot^{\cdot}}}}}&&\qquad\qquad\text{to }(a)\text{ terms}
\end{aligned}
\]

Then generally
\[
x^{n+1}a=x^n\{x^n\{\cdots\qquad\qquad\text{to }(a)\text{ terms}
\]
\noindent Then on the following leaf [S. 571] he says, among other things: »Let the most expert analyst . . . endeavour to develope \((x+h)^na\) in analogy to Sir \textsc{Isaac Newton}'s expansion of \((x+h)^3a\); or let him search for the differential of
\[
a^4x=a^{a^{a^{\cdot^{\cdot^{\cdot}}}}}\qquad\qquad\text{to }(x)\text{ terms,}
\]
\noindent and he will be forced to admit the great imperfections of the instrument.«

I should be much inclined to call this nonsense, for the above general expression for \(x^{n+1}a\) does not fit the special ones placed beside it. It is not added how many »terms« \(x^n\) is to contain, but by analogy it can surely contain only either 1 or 0 terms; the latter would reduce the function to zero, so it must presumably contain 1 »term«. From this it follows:
\[
x^{\underline{n}}=x^{\underline{n-1}}=x^{n-2}=\text{etc. up to }=x\ \text{ or }\ =x+1
\]
\noindent according as one stops at \(x^{\underline{2}}\) or \(x^{\underline{1}}\). Thus
\[
x^{\underline{n+1}}a=x^a\ \text{ or }\ =(x+1)^a
\]
\noindent and likewise \(x^{\underline{n}}a\); further \((x+h)^na=(x+h)^a\) or \(=(x+h\) . . . . . . . .[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{At this point the letter is damaged.]}\endgroup] with whose expansion one can cope.
\clearpage\SourceLeaf{13}\HistoricalHead{6}{L}{MISCELLANEOUS.}
Apart from some comet observations I have so far been able to observe nothing essent[ial\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{At this point the letter is damaged.]}\endgroup], since the meridian circle has not yet arrived. I would take the liberty of sending you these observations, but I hope they will soon appear in the Astr. Nachr.

\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
Please kindly excuse this long letter.

Asking for your continued goodwill, I remain with the greatest respect
\begin{flushright}Your most devoted\\ C. A. \textsc{Hansen}.\end{flushright}
\indent Seeberg Observatory 1825 Nov. 27.

\bigskip
\begin{center}\textsc{Gauss} to \textsc{Hansen}.\end{center}
\begin{flushright}Göttingen, 11 December 1825.\end{flushright}
\begin{center}Highly esteemed Mr. Director!\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
Your kind letter has given me all the more pleasure, the rarer a warm interest in mathematics now is in Germany. However gratifying the present high flowering of the astronomical sciences is, the practical tendency nevertheless seems almost too exclusively predominant\SourceUncertain{,}{.} and most people regard abstract mathematics at best as the handmaid of astronomy, which is to be tolerated only for that reason.

You are quite right that in all map projections the similarity of the smallest parts is the \textls[120]{most essential} condition, which one may set aside only in quite special cases and for quite special needs. It would probably be expedient to give the representations that satisfy that condition a name of their own. Meanwhile, considered in general, it is after all only One subdivision of the general concept of representation of one surface on the other, which in fact contains \textls[120]{nothing further at all} than that to each point of the one a point of the other shall correspond according to some continuous \textls[120]{law}. It may at first cost some abstraction to raise oneself to this
\clearpage\SourceLeaf{14}\HistoricalHead{7}{R}{GAUSS TO HANSEN.}
\noindent general concept: but then one also really feels oneself to be at a higher standpoint, where everything appears in increased clarity. Thus \(T\) shall denote an arbitrary function of \(t\) and \(u\), and \(U\) another, likewise arbitrary function of \(t\) and \(u\), where \(t\), \(u\) are the determining variable quantities on the One surface, \(T\), \(U\) those on the other; in what manner \(t\), \(u\) determine each pair \SourceUncertain{of its}{its'} points is likewise arbitrary. The only condition is that real values of \(t\), \(u\) correspond to real ones of \(T\), \(U\)\SourceUncertain{,}{.} although even this need not be the case in the whole extent, where then, to be sure, only a \textls[120]{part} of the one surface is capable of a representation on the other. That the case can occur in which the one surface or a part of it receives repeated representations on the other is self-evident, and many current projections, such as e.g. that of \textsc{Mercator}, give examples of this.

One can easily show that, however general this concept may be, every infinitely small part (with the exception of the places at singular points of the lines) is nevertheless always represented truly in perspective, either \textls[120]{with} complete similarity, like a perspective representation on a parallel picture plane, or with half similarity, in that a foreshortening takes place in one direction.

As regards the passage of the \textit{Encyclopaedia Britannica} cited by you, I have indeed not been able to look it up myself, but from what you adduce it nevertheless seems to me that you do the author (perhaps \textsc{Babbage}?[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{At loc. cit. S. 569 the \textit{Essay towards the Calculus of Functions}, Phil. Transact. 1815, 1816, by \textsc{Charles Babbage} is mentioned.]}\endgroup]) an injustice. He wanted to generalize the idea of the dependence of two quantities that lies in \(x+a\), \(xa\), \(x^a\), but did not notice that in proceeding to a new order there is actually an arbitrariness, since \(x^{x^x}\) could in a twofold way, namely
\[
(x^x)^x\quad\text{or}\quad x^{(x^x)}
\]
\noindent be read; presumably you did it in the first way, but the auth[or] without doubt, judging already by the way he writes the parentheses, in the second. His general formula, however, is somewhat confused, expressed to some extent incorrectly; it should read
\clearpage\SourceLeaf{15}\HistoricalHead{8}{L}{MISCELLANEOUS.}
\[
x^{\underline{n+1}}a=x^{\underline{n}}(x^{\underline{n}}(x^{\underline{n}}\ldots \SourceUncertain{x^{n}}{x^{\underline{n}}}(a-1))\ldots),
\]
\noindent so that \(x^{n}\)\ \ is thought of as written \(a\) times.

Clearer would be the expression:
\[
f(x,\ n,\ a)=f(x,\ n-1,\ f(x,\ n,\ a-1)),
\]
\noindent so that, accordingly, from the nature of the function for the quantity (ordinal number) \(n-1\) the nature for the following one \(n\) is to be derived. Evidently, however, this has a \textls[120]{meaning} only if \(n\) is an integer, and it can give a determination of the function for \textls[120]{integral} values of \(a\) only if an initial value is prescribed. But here there is not even a general principle: the author seems \textls[120]{tacitly} to assume that \(f(x,\ n,\ 1)=x\) is to hold (for his \(n=4\)), but this is true only for \(n=2\) and \(n=3\), and not for \(n=1\). To speak frankly, I do not believe that this nebulous speculation leads to anything; otherwise it would probably not be difficult to solve his first problem \((x+h)^{\SourceUncertain{n}{\underline{n}}}a\) in the form that it admits, whereas the other one, where in \(a^{\underline{4}}x\) the values for nonintegral \(x\) are actually not determined by the condition, is not susceptible of any definite solution.

This autumn I have occupied myself very much with the general consideration of curved surfaces, which leads into a boundless field. But as a higher principle it is intimately connected with my theory of higher geodesy, and so it will not proceed all that quickly, especially since my work is much disturbed by other disagreeable business, which in turn has an effect all the more exhausting and fatiguing, the more the jumping off to heterogeneous matters makes it difficult to tie the threads of ideas together again. Those investigations reach deeply into much else, I should even like to say into the metaphysics of the theory of space, and only with effort can I tear myself away from such consequences springing from them as, e.g., the true metaphysics of negative and imaginary quantities. The true sense of the \(\sqrt{-1}\) stands before my mind with great vividness in this connection, but it will be very difficult to put it into words, which can only ever give a vague image floating in the air.

I close with the assurance that every communication about your astronomical work will always be welcome to me; the Astron[omische] Nachrichten do not come at regular times, and therefore I otherwise learn
\clearpage\SourceLeaf{16}\HistoricalHead{9}{R}{GAUSS TO HANSEN.}\HistoricalFoot{XII.}{2}
\noindent many things only much later. The comet, i.e. the last one, I observed in the meridian on 4. 6. Oct.\ .\ .\ .\ .\ .\ .

\begin{flushright}With high esteem\hspace*{9em}\\
and\hspace*{7.5em}\\
most devotedly\hspace*{3em}\end{flushright}
\noindent\hspace*{3em}Göttingen, 11 December 1825.\hfill C. F. \textsc{Gauss}.\par

\bigskip
\begingroup\small
\begin{center}REMARKS.\end{center}
From C. A. \textsc{Hansen} there are in all twenty-six letters to \textsc{Gauss} in the Gauss Archive \SourceUncertain{(}{( or no parenthesis}box 98); the letter of \textsc{Gauss} to \textsc{Hansen} printed above is likewise in the Gauss Archive \SourceUncertain{(}{( or no parenthesis}box 118\SourceUncertain{)}{) or no parenthesis}.

The passage of the \textit{Encyclop. Britannica} touched on by \textsc{Hansen}, on which \textsc{Gauss} also makes some remarks in his reply, concerns the so-called \SourceUncertain{higher}{höheren / hoheren} stages of arithmetic operations, which one also encounters repeatedly elsewhere in the literature. We content ourselves with citing the following relevant papers

\noindent\hangindent=4em\hangafter=1 L. \textsc{Euler}, \textit{De formulis exponentialibus replicatis}, Acta Acad. Sc. Petrop. 1777: I (1778), S. 38---60. No. 489 of Eneström's index.\par

\noindent\hangindent=4em\hangafter=1 G. \textsc{Eisenstein}, \textit{Entwicklung von} \(\alpha^{\SourceUncertain{\alpha}{\alpha / a}^{\alpha^{\cdot^{\cdot^{\cdot}}}}}\). \textsc{Crelle}'s Journal für Mathem. 28 (1844\SourceUncertain{),}{), / , / )} S. 49---52.\par

\noindent\hangindent=4em\hangafter=1 F. \textsc{Woepcke}, \textit{Note sur l'expression} \(\SourceUncertain{((}{(( / (}a^{a}\SourceUncertain{)}{) / /}^{a})^{\cdot^{\cdot^{\cdot^{a}}}}\) \textit{et les fonctions inverses correspondantes.} \textsc{Crelle}'s Journal für Mathem. 42 (1852), S. 83---90.\par

With regard to the »metaphysics of the theory of space« and the »true metaphysics of negative and imaginary quantities«, which \textsc{Gauss} mentions at the end of his letter, cf. Note 13 further below and the associated remarks.

\begin{flushright}\textsc{Schlesinger}.\end{flushright}
\endgroup
\clearpage\endgroup

%% ---- begin parts/varia_02_aufgabe_017_018a.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{17}\NoSourceHead
\pdfbookmark[0]{2. Problem.}{en-div-varia_02_aufgabe_017_018a-0}\hypertarget{en-div-varia_02_aufgabe_017_018a-0}{}\zlabel{en-div-varia_02_aufgabe_017_018a-0}\begin{center}\textbf{2.\ \ Problem.}\end{center}
\begin{center}{\small [Single slip of paper.]}\end{center}

In the Illustrierte Zeitung there is a problem in which three unknown quantities \(x\), \(y\), \(z\) (letter numbers of the word Don\SourceUncertain{)}{,} are to satisfy four equations

\medskip
\noindent\begin{minipage}[t]{.3\textwidth}\vspace{0pt}
\(\begin{array}{@{}l@{\quad}r@{\;=\;}l}
(1) & xy-z & 43\\
(2) & xz-y & 38\\
(3) & yz-x & 178\\
(4) & xyz & 728
\end{array}\)
\end{minipage}\hspace{.5em}\vrule\hspace{1em}\begin{minipage}[t]{.62\textwidth}\vspace{0pt}
\hspace*{\parindent}Each of the three equations (1), (2), (3), combined with (4), gives a quadratic equation for \(z\), \(y\), \(x\), whence \(x=4\), \(y=14\), \(z=13\).
\end{minipage}
\medskip

But evidently it is only necessary\SourceUncertain{,}{.} to use two of the equations (1), (2), (3), e.g. (2), (3), from which \(x\) and \(y\) are determined, \(z\) then following of itself from (4). The solution is more difficult if (4) is to remain unused. One then gets
\[
z=xy-43
\]
\noindent hence
\[
xxy-43x-y=38
\]
\[
xyy-x-43y=178
\]
\[
y=\frac{43x+38}{xx-1}
\]
\[
x\left(\frac{43x+38}{xx-1}\right)^2-\frac{43\,(43x+\SourceUncertain{3}{8}8)}{xx-1}-x-178=0
\]
\noindent or, expanded,
\[
x^5+178x^4-2x^3-1990xx-3292x-1456=0.
\]
\noindent This equation has two rational roots \(x=4\) and \(x=-2\). The three other roots are contained in the equation
\[
x^3+180xx+366x+182=0.
\]
\clearpage\SourceLeaf{18}\HistoricalHead{11}{R}{PROBLEM. GAUSS TO SCHUMACHER.}\HistoricalFoot{}{2*}
\noindent If one writes \(x=p-1\SourceUncertain{,}{.}\) it becomes \(p^3+177pp+9p-5=0\), whose roots
\begin{align*}
p&=+0{,}14451126\\
p&=-0{,}19553345\\
p&=-176{,}94898,
\end{align*}
\noindent hence
\begin{align*}
x&=-0{,}8554887\\
x&=-1{,}1955330\\
x&=-177{,}9489782.
\end{align*}
\noindent As a letter number only the root \(x=4\) is admissible, from which \(y=14\), \(z=13\) follow of themselves.
\begin{flushright}1852 Sept. 22.\end{flushright}

\bigskip
\begin{center}{\small REMARK.}\end{center}
{\small Gauss probably set \(x=p-1\) because then in the new equation one root can be estimated easily and sharply. This root lies, namely, in the vicinity of \(-177\), and indeed the deviation from 177 must be so large that 177 times it exceeds the number 9 by the 177th part of 5. One thus has:
\[
5:177=0{,}028,\quad 9{,}028:177=0{,}051;\quad p=-(177-0{,}051)=-176{,}949.
\]
\noindent By applying the so-called Horner scheme one obtains from this
\[
p=-176{,}9489782\ \text{and}\ x=-177{,}9489782.
\]
\noindent The latter value agrees completely with the one given by \textsc{Gauss} in the third place. The second value for \(p\) is not, as in \textsc{Gauss}, \(-0{,}19553345\), but \(-0{,}19553307\), with which the corresponding value of \(x\) given by \textsc{Gauss} would also agree better.\par}
\begin{flushright}{\small\textsc{Maennchen}.}\end{flushright}

\bigskip\bigskip
\clearpage\endgroup

%% ---- begin parts/varia_03_summen_wuerfel_018b_019.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{en-native-18b}{}\HistoricalHead{11}{R}{PROBLEM. GAUSS TO SCHUMACHER.}
\pdfbookmark[0]{3. Relations between the sums of the numbers and of their cubes.}{en-div-varia_03_summen_wuerfel_018b_019-0}\hypertarget{en-div-varia_03_summen_wuerfel_018b_019-0}{}\zlabel{en-div-varia_03_summen_wuerfel_018b_019-0}\begin{center}{\large\bfseries 3. Relations between the sums of the numbers and of their cubes.}\end{center}
\begin{center}[1.]\end{center}
\begin{center}\rule{.7\linewidth}{.4pt}\\{\small Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} IV, Altona 1862, S. 310.}\end{center}
\begin{center}\textsc{Gauss} to \textsc{Schumacher}.\end{center}
\begin{flushright}Göttingen, 26. September 1844.\end{flushright}
\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ . I do not believe that the relation between the sums of the numbers a[nd] cubes can be proved more simply than in the following way.
\clearpage\SourceLeaf{19}\HistoricalHead{12}{L}{MISCELLANEOUS.}
For brevity I set \(1+2+3+\cdots+x=\Sigma x\).

One has identically
\[
a^3=a\left\{\begin{array}{l}1+2+3+4+\cdots+(a-1)+a\\+(a-1)+(a-2)+(a-3)+(a-4)+\cdots+1\end{array}\right\}
\]
\[
=a\{2\Sigma(a-1)+a\}=[\Sigma(a-1)+a]^2-[\Sigma(a-1)]^2=\SourceUncertain{(\Sigma a)^2}{(\Sigma a^2}-[\Sigma(a-1)]^2
\]
\noindent or, written thus,
\[
(\Sigma a)^2=\SourceUncertain{\Sigma(a-1)^2}{(\Sigma(a-1))^2}+a^3.
\]
\noindent If one now puts in place of \(a\) successively \(a-1\), \(a-2\), \(a-3\) etc. down to 1 and adds, one has immediately, since \(\Sigma 0=0\),
\[
(\Sigma a)^2=a^3+(a-1)^3+(a-2)^3+\cdots+8+1.
\]
\noindent This relation, elegant in itself, stands only in isolation, as you yourself have already remarked. . . . . . . . .

\bigskip
\begin{center}[2.]\end{center}
\begin{center}\rule{0.7\textwidth}{0.4pt}\\[2pt]{\small Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} V, Altona 1863, S. 299.}\\[-2pt]\rule{0.7\textwidth}{0.4pt}\end{center}
\begin{center}\textsc{Schumacher} to \textsc{Gauss}.\end{center}
\begin{flushright}Altona, 12. April 1847.\end{flushright}
\{. . . . \textsc{Jacobi} otherwise remarks in this letter, with regard to the sums of the powers of the natural numbers, that the relation \((\Sigma x^1)^2=\Sigma x^3\) does indeed stand isolated, but that the sums of two and more of these series, multiplied by certain coefficients, can be equal to a power of a single one, e.g.
\[
\tfrac{1}{2}(\Sigma x^7+\Sigma x^5)=(\Sigma x^3)^2=(\Sigma x^1)^4.
\]
\noindent That \((\Sigma x^1)^2=\Sigma x^3\), says \textsc{Jacobi}, is already found in \textsc{Luca di Borgo}'s \textit{Summa Arithmetica}[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{Luca Paciuolo} (also called \textsc{Luca di Borgo Sancti Sepulchri} after his birthplace), \textit{Summa de Arithmetica, Geometria, Proporzioni e Proporzionalità,} Venet. 1494 (new printing ibid. 1523), fol. 44 recto.]}\endgroup] . . . . . .\}
\begin{center}\rule{2.5em}{0.4pt}\end{center}
\clearpage\endgroup

%% ---- begin parts/varia_04_euler_quadrate_020_025.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{20}\NoSourceHead
\pdfbookmark[0]{4. Eulerian (Magic) Squares.}{en-div-varia_04_euler_quadrate_020_025-0}\hypertarget{en-div-varia_04_euler_quadrate_020_025-0}{}\zlabel{en-div-varia_04_euler_quadrate_020_025-0}\begin{center}{\large\textbf{4.\ \ Eulerian (Magic) Squares.}}\end{center}

\begin{center}{\footnotesize [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} IV, Altona 1862, S\SourceUncertain{.}{no point} 61--65, 80\SourceUncertain{--}{no dash} 81.]}\end{center}

\begin{center}[1.]\end{center}
\begin{center}\textsc{Schumacher} to \textsc{Gauss}.\quad 12 March 1842\end{center}

\{I am sending you, my dearest friend, a couple of trifles by \textsc{Clausen}.

1\ \ .\ \ .\ \ .\ \ .

2\ \ .\ \ .\ \ .\ \ .

3\ \ Is a kind of magic square.\ \ One writes on \(n\) slips \(A\) and next to \(A\) the natural numbers from 1 to \(n\), likewise on \(n\) slips \(B\) and the natural numbers from 1 to \(n\), and so on until one has \(n\) letters.\ \ From these \(nn\) slips a square is to be laid out, with the condition that in each horizontal as well as each vertical row \textls[120]{all} letters and all numbers occur.\ \ For \(n=2\) this is impossible\SourceUncertain{.}{,} for \(n=3\) easy, and I believed I had formerly understood from you that it was also impossible for \(n=4\), but I must have been mistaken, since \textsc{Clausen} brought me the enclosed so-

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm]
\draw[line width=1.6pt] (-0.6,-0.6) rectangle (4.6,4.6);
\draw[line width=0.8pt] (0,0) rectangle (4,4);
\foreach \i in {1,2,3}{\draw[line width=0.8pt] (\i,0) -- (\i,4); \draw[line width=0.8pt] (0,\i) -- (4,\i);}
\node at (0.5,3.5) {\sffamily A{\small 4}};
\node at (1.5,3.5) {\sffamily B{\small 1}};
\node at (2.5,3.5) {\sffamily C{\small 2}};
\node at (3.5,3.5) {\sffamily D{\small 3}};
\node at (0.5,2.5) {\sffamily C{\small 1}};
\node at (1.5,2.5) {\sffamily D{\small 4}};
\node at (2.5,2.5) {\sffamily A{\small 3}};
\node at (3.5,2.5) {\sffamily B{\small 2}};
\node at (0.5,1.5) {\sffamily D{\small 2}};
\node at (1.5,1.5) {\sffamily C{\small 3}};
\node at (2.5,1.5) {\sffamily B{\small 4}};
\node at (3.5,1.5) {\sffamily A{\small 1}};
\node at (0.5,0.5) {\sffamily B{\small 3}};
\node at (1.5,0.5) {\sffamily A{\small 2}};
\node at (2.5,0.5) {\sffamily D{\small 1}};
\node at (3.5,0.5) {\sffamily C{\small 4}};
\end{tikzpicture}

{\small\textbf{Figure 1.}}
\end{center}
\clearpage\SourceLeaf{21}\HistoricalHead{14}{L}{MISCELLANEOUS.}
\noindent lution. May I ask, if the investigation otherwise causes you no trouble, for which values of \(n\) (which can only be an integer) it is impossible?

\bigskip\Needspace{13\baselineskip}
\begin{center}[2.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 2 April 1842.\end{center}
Of the various \textsc{Clausen} items that you, my dearest friend, communicated in one of your last letters, I have been able to devote a few minutes only to the third. That I should ever have asserted that the problem in question becomes impossible for \(n=4\), I simply cannot believe, since one recognizes even at first glance that Mr. \textsc{Clausen} has even set the conditions still too narrowly. One must namely add also the condition that in both diagonals as well all \(ABCD\) and all 1234 are to occur, which is not the case in the diagram you communicated, but is very easy to achieve. E.g. (keeping the first row as in \textsc{Clausen})

\begin{center}
\begin{tikzpicture}[x=1.1cm,y=1.1cm]
\draw[line width=1.6pt] (-0.42,-0.43) rectangle (4.42,4.40);
\draw[line width=0.7pt] (0,0) grid[step=1] (4,4);
\node at (0.5,3.5) {\textsf{A4}};
\node at (1.5,3.5) {\textsf{B1}};
\node at (2.5,3.5) {\textsf{C2}};
\node at (3.5,3.5) {\textsf{D3}};
\node at (0.5,2.5) {\textsf{C3}};
\node at (1.5,2.5) {\textsf{D2}};
\node at (2.5,2.5) {\textsf{A1}};
\node at (3.5,2.5) {\textsf{B4}};
\node at (0.5,1.5) {\textsf{D1}};
\node at (1.5,1.5) {\textsf{C4}};
\node at (2.5,1.5) {\textsf{B3}};
\node at (3.5,1.5) {\textsf{A2}};
\node at (0.5,0.5) {\textsf{B2}};
\node at (1.5,0.5) {\textsf{A3}};
\node at (2.5,0.5) {\textsf{D4}};
\node at (3.5,0.5) {\textsf{C1}};
\end{tikzpicture}

\smallskip{\small\textbf{Figure} 2.}
\end{center}

From each given solution one can immediately obtain 575 others, since one can permute the elements \(ABCD\) in any manner, a[nd] besides that again in any manner the elements 1, 2, 3, 4. Then you can also make each side the upper one, and also let each solution give another one in the mirror. The really interesting part of the problem consists in this, that each solution gives a genuine magic square, in that you set
\clearpage\SourceLeaf{22}\HistoricalHead{15}{R}{EULERIAN (MAGIC) SQUARES.}
\noindent \(A=0\), \(B=4\), \(C=8\), \(D=12\)[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{Gauss} first wrote »\(D=4\)« and then corrected the 4 to 16; in the manuscript there stands next to this number, probably in \textsc{Schumacher}'s hand, »(12?)«, which indeed corresponds to the following scheme.]}\endgroup] (for \(n=4\)) and add the two elements standing together, whereby the above diagr[am] thus gives
\begin{center}
\begin{tabular}{@{}r@{\quad}r@{\quad}r@{\quad}r@{}}
4. & 5. & 10. & 15\\
11. & 14. & 1. & 8\\
13. & 12. & 7. & 2\\
6. & 3. & 16. & 9.
\end{tabular}
\end{center}
But whether the converse also holds in general, namely that there are no other magic squares than those which can be derived from this source, will probably be somewhat harder to decide. If I am not mistaken, there is in the volume of \textsc{Klügel}'s mathem. dictionary edited by \textsc{Mollweide}\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{G. S. \textsc{Klügel}, \textit{Mathematisches Worterbuch,} 1st section, 4th part, 1823, S. 13--46, article »Quadrat, magisches«.]}\endgroup{} a long article on magic squares a[nd] also a special dissertation by \textsc{Mollweide}\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{C. B. \textsc{Mollweide}, \textit{De quadratis magicis commentatio,} Lipsiae 1816.]}\endgroup{} on this subject. I lack the time to make inquiries about it now.

\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .

\bigskip\Needspace{13\baselineskip}
\begin{center}[3.]\end{center}
\begin{center}\textsc{Schumacher} to \textsc{Gauss}.\quad Altona, 5 April 1842.\end{center}
\noindent (.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent Many thanks for your instruction on the squares with double elements. A Mrs. v. \textsc{Rosenkranz} in Kopenhagen was occupied with them, and I thought that in 1826, when I passed through Göttingen, you had named to me cases in which the problem was impossible; in particular I thought this for \(n=4\), \textls[120]{but I may very well be mistaken}. Is \(n=2\) then the only impossible case?

\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .)
\clearpage\SourceLeaf{23}\HistoricalHead{16}{L}{MISCELLANEOUS.}
\bigskip\Needspace{13\baselineskip}
\begin{center}[4.]\end{center}
\begin{center}\textsc{Schumacher} to \textsc{Gauss}.\quad Altona, 10 August 1842.\end{center}
\indent\{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\textsc{Clausen} is still here and will not leave for another 14 days. He has meanwhile worked on the magic squares with double characters, which you probably remember from our correspondence of about half a year ago (e.g. to compose, from 9 small squares labeled \(a\)\,1, \(a\)\,2, \(a\)\,3, \(b\)\,1, \(b\)\,2, \(b\)\,3, \(c\)\,1\SourceUncertain{,}{.} \(c\)\,2, \(c\)\,3, a square in which each horizontal and vertical row contains all letters and all numbers, but no character more than once), and he can prove that for 6 (6 letters and 6 numbers) this is \textls[120]{impossible}, just as for 2. For 6 he reduces all possible cases to 17 fundamental forms, the discussion of which yields the impossibility. You formerly also named to me a number for which it was not possible, (although you no longer remember the matter\SourceUncertain{)}{}, this too will have been 6, and not 4, as I mistakenly believed. I think it was in 1817 when I passed through on my way to München. \textsc{Clausen} \textls[120]{conjectures} that it is impossible for every number of the form \(4\,n+2\), but cannot yet prove it, and does not believe either that he will succeed in the proof at all, since in his opinion the solution of this problem is very closely connected with the theory of combinations and its application to the analytic \textls[120]{solution of algebraic equations}. The proof of the conjectured impossibility for 10, carried out as he has carried it out for 6, would, as he says, perhaps be beyond human powers.
\par\noindent.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\}

\bigskip\bigskip
\begin{center}REMARKS.\end{center}
{\small The problem under discussion here had already been examined more closely and treated in detail by \textsc{Leonhard Euler} (»\textit{Recherches sur une nouvelle espèce de quarrés magiques}« [1779]. Verhandelingen uitgegeven door het Genootschap der Wetenschappen te Vlissingen IX, 1782, p. 85--239 \(=\) \textsc{Leonh. Euleri} \textit{Comment. arithm. coll.} Bd. II, 1849, p. 302--361 \(=\) \textsc{Leonhardi Euleri} \textit{Opera omnia}, Series I, Vol. VII, 1923, p. 291--392). It appears there in a formulation according to which it is today mostly called the »problem of the \(n^2\) officers«. In this formulation, and restricted to the case \(n=4\) considered here in particular by \textsc{Gauss}, it would read: »16 officers belong to 4 different regiments and 4 different ranks, and indeed in such a way that each regiment is represented by each of the 4 ranks\par}
\clearpage\SourceLeaf{24}\HistoricalHead{17}{R}{REMARKS.}\HistoricalFoot{XII.}{3}
\noindent once. The 16 officers are now to be arranged in the 4\(\cdot\)4 cells of a square in such a way that each »row« (horizontal row) and likewise each »column« (vertical row) of the square exhibits every regiment and likewise every rank.«

The special case \(n=4\) in particular suggests giving the problem also the following guise: »The aces, kings, queens and jacks of a deck of cards are to be arranged in the 4\(\cdot\)4 cells of a square in such a way that each of the 4 rows and likewise each of the 4 columns of the square exhibits an ace, a king, a queen, a jack and moreover also each of the four »suits« of the deck.«

Now, \textsc{Th. Clausen} studied the problem in the same formulation as \textsc{Euler}, without, however, anything further about his results having become known beyond what \textsc{Schumacher} communicated in these letters to \textsc{Gauss}.

The requirement of the problem, which with \textsc{Euler} and \textsc{Clausen}, as said, is imposed on all »\textls[120]{rows}« and »\textls[120]{columns}« of the square, \textsc{Gauss} here now extends also, in particular for his case \(n=4\), to the \textls[120]{two diagonals}. There was all the less occasion for \textsc{Euler} to impose this further complication, since the case \(n=6\), from which he started, proves \textls[120]{already} under the \textls[120]{easier} conditions of the problem, that is, without the diagonal postulate, to be \textls[120]{unsolvable}. On the other hand, it certainly did not escape \textsc{Euler} that in particular cases solutions are possible in which the diagonals too possess the properties otherwise required only of the rows and columns; for \(n=4\) \textsc{Euler} himself gives the only two essentially different arrangements that exist for this case under \textsc{Gauss}'s conditions, among them therefore also the solution given here by \textsc{Gauss}.

In order to have a simple expression, the squares under discussion here (composed of letters and numbers) -- regardless of whether they satisfy only \textsc{Euler}'s conditions or the further-reaching conditions of \textsc{Gauss} -- may be called »\textsc{Euler} squares«, as they are for the most part also called in the literature.

According to \textsc{Schumacher}'s remarks in the letters reproduced here, it is to be assumed that the impossibility of »\textsc{Euler} squares« in the case \(n=6\) had formerly also been noticed by \textsc{Gauss} and mentioned in conversation. \textsc{Schumacher} believes he heard such a remark from \textsc{Gauss} while passing through Göttingen, namely either in the year 1817 (on \textsc{Schumacher}'s passage through Göttingen at that time see the Briefw., Bd. I, S. \SourceUncertain{131}{13}) or in the year 1826 (cf. Briefw., Bd. II, S. 77--79).

The first who, for this unsolvability of the case \(n=6\), found a \textls[120]{proof} may well have been \textsc{Clausen}. The first who \textls[120]{published} such a proof was \textsc{G. Tarry} (»\textit{Les permutations carrées de base 6}«, Mém. de la Soc. Roy. des Sc. de Liège (3), II, 1900 \SourceUncertain{=}{--} Mathesis (2) X, Juillet 1900, Suppl. p. 23--30, and »\textit{Le problème des 36 officiers}«, Assoc. franç. pour l'avanc. des sc., XXIX, Congrès de Paris 1900, 1\textsuperscript{re} partie, p. 122--123; 2\textsuperscript{e} partie, 1901, p. 170--\SourceUncertain{263}{203}). From \textsc{Schumacher}'s statements one must, incidentally, believe that \textsc{Clausen}'s proof essentially followed the same procedure as \textsc{Tarry}'s, (cf. \textsc{W. Ahrens}, »\textit{Mathematische Unterhaltungen und Spiele}«, 2. Aufl., Bd. II, 1918, S. 62). On further relevant publications by \textsc{J. Petersen} and \textsc{Ed. Barbette} see \textsc{Ahrens}, loc. cit.

If \textsc{Clausen} expected the proof of the unsolvability of the problem that he conjectured in the case of \textls[120]{every oddly even} \(n\) to come from the side of the theory of substitutions and of algebra, this expectation had presumably been aroused in him by his occupation at that time with algebraic investigations (see the Briefw. \textsc{Gauss-Schumacher}, Bd. IV, S. 65). An attempted proof of the unsolvability of the problem for every oddly even \(n\) was published by \textsc{P. Wernicke} (»\textit{Das Problem der 36 Offiziere}«, Jahresbericht d. Deutsch. Mathem.-Vereinig., XIX, 1910, S. 264--266), but it has not been able to withstand the criticism (\textsc{H. F. Mac Neish}, ibid., XXX, 1921, S. 151--153).

It may also be mentioned that the account which \textsc{S. Günther} gives in the paper »\textit{Die magischen Quadrate bei \textsc{Gauss}}« (Zeitschr. f. Math. u. Phys., XXI, 1876, Hist.-litt. Abt., S. 61--64) of the formulation of the problem
\clearpage\SourceLeaf{25}\HistoricalHead{18}{L}{MISCELLANEOUS.}
\noindent in \textsc{Euler} and in \textsc{Gauss} is erroneous (see on this \textsc{Ahrens}, »\textit{Mathematische Unterhaltungen und Spiele}«, \textls[120]{first} Aufl., 1901, S. 401/402).

When, finally, \textsc{Gauss} in the last part of the section of the letter discusses the relation in which the squares he considers here, that is, our »\textsc{Euler} squares«, stand to the actual »magic« number squares, the following is to be remarked on this\SourceUncertain{:}{.} Evidently \textsc{Gauss}, as the closing words \SourceUncertain{(}{}»I lack the time« .\ .\ .) also seem to confirm, did not pay any considerable attention to this whole question of »\textsc{Euler} squares«, which is after all discussed only cursorily in the letter; on closer examination he would very easily have found such »magic« squares as are \textls[120]{not} derivable from that »source« of the »\textsc{Euler} squares«. For \textsc{Gauss}'s special case \(n = 4\) in particular, the numerical relation between the squares of the two categories is the following\SourceUncertain{:}{.} Properly »magic« squares, i.e. squares of the numbers 1 to 16, exist in 880 essentially different forms; of these \SourceUncertain{304}{301} can be derived from that »source« of the »\textsc{Euler} squares«, while this is not possible for all the remaining 576 \SourceUncertain{(}{}see W. \textsc{Ahrens} in the journal »Der Islam«, Bd. \SourceUncertain{14}{11}, 1924, S. 105\,f). If \textsc{Gauss}, as indeed seems to be the case according to \textsc{Schumacher}'s testimony, had already years before expressed himself on the case \(n \SourceUncertain{=}{} 6\) in the stated sense, then it was thereby already implicitly stated that by no means all »magic« squares are derivable from »\textsc{Euler}« ones; for in this case, as \textsc{Gauss} had already noticed at that time, there are no »\textsc{Euler} squares« at all, whereas »magic« ones for \(n = 6\) do exist in great number.

If, incidentally, \textsc{Moritz Cantor}, in a paper presented at the Paris \textit{Congrès d'histoire des Sciences} \SourceUncertain{(}{}1900), »\textit{Beiträge zur Lebensgeschichte von \textsc{Carl Friedrich Gauss}}« (S. 18/19), says with reference to the article, mentioned by \textsc{Gauss} (S. 15), of \textsc{Klügel}'s \textit{Wörterbuch} on magic squares, that \textsc{Gauss} had been envisaged by \textsc{Klügel} for writing this as well as other articles of the \textit{Wörterbuch}, then \textsc{Cantor} relies only on the following sentence, mentioned by him, from \textsc{Gauss}'s letter to \textsc{Olbers} of 24 October 1810:

\begin{quote}\large\noindent »\textsc{Klügel} recently asked me to work out for his \textit{Wörterbuch} what belongs to higher arithmetic. But I shall agree to it only on condition that I am not pressed.«\end{quote}

\noindent In truth \textsc{Gauss} supplied no contributions to \textsc{Klügel}'s \textit{Wörterbuch}, and \textsc{Klügel}, in his request addressed to \textsc{Gauss}, can hardly have thought of an article on magic squares. This article was in fact first inserted by \textsc{Klügel}'s successor, \textsc{Mollweide}, who was particularly interested in this subject, into the program of the \textit{Wörterbuch}, and he also wrote it himself.

\begin{flushright}\textsc{Ahrens}.\end{flushright}

\vspace{6\baselineskip}
\begin{center}\rule[.5ex]{1.5em}{.4pt}\ \rule[.5ex]{10em}{.4pt}\ \rule[.5ex]{1em}{.4pt}\end{center}
\clearpage\endgroup

%% ---- begin parts/varia_05_achtkoeniginnen_026_035.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{26}\NoSourceHead\HistoricalFoot{}{3*}
\pdfbookmark[0]{5. Eight Queens Problem.}{en-div-varia_05_achtkoeniginnen_026_035-0}\hypertarget{en-div-varia_05_achtkoeniginnen_026_035-0}{}\zlabel{en-div-varia_05_achtkoeniginnen_026_035-0}\begin{center}\textbf{5.\quad Eight Queens Problem.}\end{center}

\begin{center}{\small \SourceUncertain{[}{}Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} VI, Altona 1865, S\SourceUncertain{.}{} 106--121.]}\end{center}

\bigskip
\begin{center}[1.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Schumacher}.\end{center}
\begin{flushright}Göttingen, 1 September 1850.\end{flushright}

\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .

\begin{center}
\begin{tikzpicture}[x=0.5cm,y=0.5cm]
\draw[thick] (-0.9,-0.9) rectangle (9,8.9);
\foreach \x in {0,...,8} \draw (\x,0) -- (\x,8);
\foreach \y in {0,...,7} \draw[very thin] (0,\y) -- (8,\y);
\foreach \l [count=\i] in {A,B,C,D,E,F,G,H} \node[font=\sffamily\scriptsize] at ({\i-0.5},8.45) {\l};
\foreach \r in {1,...,8} \node[font=\sffamily\scriptsize] at (-0.45,{\r-0.5}) {\r};
\foreach \c/\r in {5/8,7/7,1/6,4/5,2/4,8/3,6/2,3/1} \draw ({\c-0.5},{\r-0.5}) circle (0.2);
\end{tikzpicture}

{\small Figure 3.}
\end{center}

\noindent You are\SourceUncertain{,}{.} if I am not mistaken, a great friend of the game of chess. So perhaps a problem will interest you which has some similarity to the knight's tour\SourceUncertain{,}{.} and about which you will find further details in No. 361 of the Illustrirte Zeitung \SourceUncertain{(}{}of 1 June 1850). The matter is this: one is to place 8 queens on the chessboard in such a way that none can be taken by the others. The author remarks that there are 60 different arrangements; at first only the one is asked for\SourceUncertain{,}{.} where two queens stand on \(B\)\,1 and \(D\)\,5; it is very easy, he says, to place 7\SourceUncertain{,}{.} but then one does not know where to put the 8\textsuperscript{th}. After a few trials I have easily solved the special case. But altogether I find not 60 but 76 different solutions[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{The continuation of this letter is printed in Werke Bd. X\,1, S. 434.]}\endgroup].
\clearpage\SourceLeaf{27}\HistoricalHead{20}{L}{MISCELLANEOUS.}
\bigskip\Needspace{13\baselineskip}
\begin{center}[2.]\end{center}
\begin{center}\textsc{Schumacher} to \textsc{Gauss}.\quad 4 September 1850.\end{center}
\indent\{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent Your chess problem is very interesting, because it is more difficult than it seems at first sight.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\noindent 76 is, after all, the number of solutions of the general problem, not of the special case when two queens stand on \(B4\), \(D5\)?\quad .\ .\ .\ .\quad\}

\bigskip\Needspace{13\baselineskip}
\begin{center}[3.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Schumacher}.\end{center}
\begin{flushright}Göttingen, 12 September 1850.\hspace*{2em}\end{flushright}
\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\ With regard to the problem mentioned in my last letter I must remark that the number of solutions found by me amounts not to 76 but to 72; I cannot, however, guarantee with certainty that no further ones are possible. For the special problem, where \(B4\) and \(D5\) are prescribed, I have found only the one I communicated to you[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{On this passage, however, see in the last paragraph of \textsc{Gauss}'s letter following further below (S. 27) the correction or supplement with which »the special problem« is now exhausted.]}\endgroup]. The 72 solutions, moreover, reduce to only 9 essentially different ones, since each solution represents 8 variations. Namely, first, from each solution 3 others arise by rotation through \(90^0\), \(180^0\), \(270^0\), or, what is the same, by placing each of the sides of the square at the bottom in turn; and each of these 4 solutions yields a new one in its mirror image, or, what is the same, on the back of the paper. With a more or less symmetric arrangement it would be conceivable that the 8 variations reduce to only 4 or 2 or one. But of the last and the next-to-last case I can say that they are incompatible with the conditions of the problem; on the other hand, I cannot yet unconditionally deny the possibility of a symmetry of the kind where the 8 variations merge into 4; indeed, shortly before sending my last letter I had believed I had found such a solution (hence the 76 instead of 72), immediately
\clearpage\SourceLeaf{28}\HistoricalHead{21}{R}{EIGHT QUEENS PROBLEM.}
\noindent after sending the letter, when I examined the position more closely, I found that it was incorrect. Nevertheless it seems to me highly probable that a symmetric solution of this kind really does not exist[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\footnotetext{Corrected by \textsc{Gauss} in the following letter, S. 23]}\endgroup]. . . . . . . . . . .

\bigskip\Needspace{8\baselineskip}
\begin{center}[4.]\end{center}
\begin{center}\textsc{Schumacher} to \textsc{Gauss}.\end{center}
\begin{flushright}Altona, 24 September 1850.\end{flushright}
[Accept, my dearest friend, my best thanks for the instruction concerning the problem of the 8 queens.

If, as soon as 2 queens have received their place in the \(a\) and \(b\) column, only \textls[120]{one} solution is possible, then the number of possible solutions of the problem could perhaps be decided by the number of positions that may be given to the queens in these two columns.

It seems to me that in the \(a\) column one need only consider the positions \(a\,1\), \(a\,2\), \(a\,3\), \(a\,4\), for by rotation of the board through \(180^0\), and mirror image, there corresponds
\begin{center}\begin{tabular}{lll}
\(a\,1\) & to the position & \(a\,8\),\\
\(a\,2\) & & \(a\,7\),\\
\(a\,3\) & & \(a\,6\),\\
\(a\,4\) & & \(a\,5\).
\end{tabular}\end{center}
Perhaps, however, the queen may not stand in the corners, and then only 3 positions on the \(a\) column would have to be considered.

Each position in the corner immediately excludes 2 positions in the \(b\) column; thus for the position \(a\,1\) 6 cases are to be considered
\begin{center}\(a\,1\) with \(b\,3\), \(b\,4\), \(b\,5\), \(b\,6\), \(b\,7\), \(b\,8\).\end{center}
For every other position on \(a\), 3 squares of the \(b\) column are immediately excluded. Namely
\begin{center}\begin{tabular}{rlll}
for & \(a\,2\) & there are possible & \(b\,4\), \(b\,5\), \(b\,6\), \(b\,7\), \(b\,8\),\\
& \(a\,3\) & & \(b\,1\), \(b\,5\), \(b\,6\), \(b\,7\), \(b\,8\),\\
& \(a\,4\) & & \(b\,1\), \(b\,2\), \(b\,6\), \(b\,7\), \(b\,8\).
\end{tabular}\end{center}
\clearpage\SourceLeaf{29}\HistoricalHead{22}{L}{MISCELLANEOUS.}
This would thus give 21 possible positions of the queens in the first two columns, unless for reasons unknown to me some of them are inadmissible, and, if the corner positions are excluded, 15. There would thus be \(8\times21=168\), or \(8\times15=120\) different solutions of the problem, of which only 21 or 15 are fundamental solutions, from which the others are derived by rotation of the board and mirror image.

If the number 9 which you mention is exclusive, then the positions on the \(a\) and \(b\) column must be subject to restrictions which I do not know but should gladly like to know, provided that the explanation does not cause you trouble.

\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .

As I think over the chess problem again, I become concerned that something is presupposed in my conclusions which perhaps does not hold. You told me that if one places 2 queens on \(a\,6\), \(b\,4\), no solution other than the one given by you is possible[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Not correct, and also not asserted by \textsc{Gauss}: what is meant is: \(b\,4\), \(d\,5\).]}\endgroup]; but you did not say that for any arbitrary position of the queens in the \(a\) and \(b\) column only \textls[120]{one} solution of the problem is possible. Only if the latter proposition were true do my conclusions seem correct to me; for in every solution of the problem one queen must stand in the \(a\) column, the other in the \(b\) column, in some position; since now for this position (the proposition not set up by you being assumed as correct) the given solution is the only possible one, the number of solutions depends on the various possible positions in the two columns mentioned.

\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\}

\bigskip\Needspace{8\baselineskip}
\begin{center}[5.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Schumacher}.\end{center}
\begin{flushright}Göttingen, 27 September 1850.\qquad\end{flushright}
Since you, my dearest friend, seem to take an interest in the problem of placing the queens on the chessboard, I will add a few more things about it.
\clearpage\SourceLeaf{30}\HistoricalHead{23}{R}{EIGHT QUEENS PROBLEM.}
I had remarked in my last letter that of my 76 solutions \SourceUncertain{1}{4} were to be struck out, because I had included an incorrect symmetric one among them. At that time I left it undecided whether a symmetric one is possible: soon afterwards, however, I did succeed in finding a correct symmetric one: it is No.~1 below[\begingroup\GaussNewcommand{\thefootnote}{*}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Among the posthumous papers there is also a small pencil sketch by \textsc{Gauss} (which comes from the possession of J. B. \textsc{Listing}, representing the mirror image of No.~1.]}\endgroup]:

\begin{center}
\begin{tikzpicture}[x=0.45cm,y=0.45cm,font=\scriptsize]
\draw[thick] (0,0) rectangle (30,21.2);
\draw[thick] (10,0)--(10,21.2);
\draw[thick] (20,0)--(20,21.2);
\draw[thick] (0,11)--(30,11);
\node at (5,21.8) {\textbf{No. 3}};
\node at (15,21.8) {\textbf{No. 2}};
\node at (25,21.8) {\textbf{No. 1}};
\node[fill=white] at (5,11) {\textbf{No. 4}};
\node[fill=white] at (15,11) {\textbf{No. 5}};
\node[fill=white] at (25,11) {\textbf{No. 6}};
\foreach \xo/\yo in {0/12,10/12,20/12,0/1.5,10/1.5,20/1.5}{
  \draw (\xo+1,\yo) rectangle (\xo+9,\yo+8);
  \foreach \i in {1,...,7} \draw (\xo+1+\i,\yo)--(\xo+1+\i,\yo+8);
  \foreach \j in {1,...,7} \draw[densely dashed] (\xo+1,\yo+\j)--(\xo+9,\yo+\j);
}
\foreach \xo in {0,10,20}{
  \foreach \c [count=\k] in {A,B,C,D,E,F,G,H} \node at (\xo+\k+0.5,20.6) {\textbf{\c}};
  \foreach \c [count=\k] in {A,B,C,D,E,F,G,H} \node at (\xo+\k+0.5,0.8) {\textbf{\c}};
}
\foreach \r in {1,...,8}{
  \node at (0.5,12+\r-0.5) {\textbf{\r}};
  \node at (29.5,12+\r-0.5) {\textbf{\r}};
  \node at (0.5,1.5+\r-0.5) {\textbf{\r}};
  \node at (29.5,1.5+\r-0.5) {\textbf{\r}};
}
\foreach \r [count=\c] in {2,5,7,1,3,8,6,4} \draw[thick] (\c+0.5,12+\r-0.5) circle (0.3);
\foreach \r [count=\c] in {2,5,7,4,1,8,6,3} \draw[thick] (10+\c+0.5,12+\r-0.5) circle (0.3);
\foreach \r [count=\c] in {3,5,2,8,1,7,4,6} \draw[thick] (20+\c+0.5,12+\r-0.5) circle (0.3);
\draw[thick] (1.5,1.5+0.5) circle (0.3);
\draw[thick] (2.5,1.5+2.5) circle (0.3);
\foreach \r [count=\c] in {1,5,8,6,3,7,2,4} \draw[thick] (10+\c+0.5,1.5+\r-0.5) circle (0.3);
\foreach \r [count=\c] in {1,6,8,3,7,4,2,5} \draw[thick] (20+\c+0.5,1.5+\r-0.5) circle (0.3);
\end{tikzpicture}

\smallskip
{\small Figure 1.}
\end{center}

That which you, about a prior determination of the total number of solutions under the two assumptions\par
\indent 1\SourceUncertain{)}{} that, when two queens are placed in an admissible way in the first a[nd] second vertical rows, there is always one, and\par
\indent 2) \textls[120]{only} One way to place the remaining 6,\par
\noindent say, namely that, since these positions in the first two rows can be made in 42 ways or, if one excludes the mirror image each time, in 21 ways, there must then be \(8\times21=168\) solutions,\par
\noindent I cannot accept; rather, \textls[120]{if} those 2 assumptions were correct, \textls[120]{all} solutions would be exhausted by those 42 ways.
\clearpage\SourceLeaf{31}\HistoricalHead{24}{L}{VARIA.}
Both assumptions, however, fail to hold.

The first does not, since there are initial positions, as in No. 4, whose completion is impossible. (It would, by the way, be wrong to believe that the queen may not stand on any corner square; No. 5 proves the opposite, as does No. 6.)

The second does not. For there are particular occupations of the first two vertical rows which admit \textls[120]{several} completions of the remaining ones. A remarkable example is contained in solutions 2 and 3, where not only the first two vertical rows but also the 3rd, 6th and 7th are occupied in the \textls[120]{same} way. I could add a second, quite similar example[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Perhaps the solutions 3\ 5\ 2\ 8\ 1\ 7\ 4\ 6\newline\hspace*{\fill}and 3\ 5\ 8\ 4\ 1\ 7\ 2\ 6 are meant, which likewise agree in their occupation in no fewer than five vertical rows.]}\endgroup].

But the most remarkable thing I still have to report is that the setter of the problem (a certain Dr. \textsc{Nau[c]k} somewhere in Thüringen) in No. 377 of the Illustrirte Zeitung of 21 September himself retracted the number 60 he had given earlier and set it at 92, all of which he also had printed. There are, namely, 11 nonsymmetric ones (with 8 variations each) and One symmetric one (with 4 var.). I write down the 12 essentially different ones for you here. You will easily notice that the numbers are merely the numbering of the horizontal rows in which the queen is to be placed in the successive vertical rows:
\begin{center}
\begin{tabular}{r@{\qquad}*{8}{c}@{\quad}l}
(1) & 1 & 5 & 8 & 6 & 3 & 7 & 2 & 4 & is No. 5 above\\
(2) & 1 & 6 & 8 & 3 & 7 & 4 & 2 & 5 & is No. 6 above\\
(3) & 2 & 4 & 6 & 8 & 3 & 1 & 7 & 5 & \\
(4) & 2 & 5 & 7 & 1 & 3 & 8 & 6 & 4 & is No. 3 above\\
(5) & 2 & 5 & 7 & 4 & 1 & 8 & 6 & 3 & is No. 2 above\\
(6) & 2 & 6 & 1 & 7 & 4 & 8 & 3 & 5 & \\
(7) & 2 & 6 & 8 & 3 & 1 & 4 & 7 & 5 & \\
(8) & 2 & 7 & 3 & 6 & 8 & 5 & 1 & 4 & \\
(9) & 2 & 7 & 5 & 8 & 1 & 4 & 6 & 3 & \\
(10) & 3 & 5 & 2 & 8 & 1 & 7 & 4 & 6 & is No. 1 above\\
(11) & 3 & 5 & 8 & 4 & 1 & 7 & 2 & 6 & \\
(12) & 3 & 6 & 2 & 5 & 8 & 1 & 7 & 4 & \\
\end{tabular}
\end{center}
\clearpage\SourceLeaf{32}\HistoricalHead{25}{R}{EIGHT QUEENS PROBLEM.}\HistoricalFoot{XII.}{4}
Mr. \textsc{Nauck} now asserts that besides the 92 (of which these 12 are the core) there are no others; but since he does not state \textls[120]{in what way} he obtained certainty of this, one may well, since he earlier erroneously gave 60, still doubt it for the time being. It is, by the way, not difficult to obtain this certainty by \textls[120]{methodical} trial and error, if one is willing to spend 1 or a couple of hours on it. On a prepared square grid (best, perhaps, if one scratches the lines somewhat deeply into a slate and writes in the \(\bigcirc\) signs with a slate pencil, so that they are easily erased) one can easily go through the necessary trials. Without a slate the mere numbers can also serve for this, in addition to which I remark the following.

The problem can be stated thus. One is to bring the 8 numbers 1. 2. 3. 4. 5. 6. 7. 8 into such an order that

1) if, following the ordered sequence, one increases them resp. by 1. 2. 3. 4. 5. 6. 7. 8, only unequal sums result;

2) that also, if one adds 8. 7. 6. 5. 4. 3. 2. 1 in order, only unequal sums appear.

For example, these sums for solution 1 are:

2. 7. 11. 10. 8. 13. 9. 12 or ord[ered] 2. 7. 8. 9. 10. 11. 12. 13, all unequal;

and 9. 12. 14. 11. 7. 10. 4. 5 or ordered 4. 5. 7. 9. 10. 11. 12. 14, all unequal

The trial and error is now very easy. E.g. I attempt the beginning
\begin{center}1.\ 3.\ .\ .\ .\ .\ .\ .\end{center}
\noindent to complete it. By virtue of those two conditions, in the third row there may stand neither 2 nor 4, hence only 5. 6. 7 or 8. Thus the beginnings

\medskip\noindent\(\left.\begin{tabular}{@{}l@{}}1.\ 3.\ 5.\ .\ .\ .\\ 1.\ 3.\ 6.\ .\ .\ .\\ 1.\ 3.\ 7.\ .\ .\ .\\ 1.\ 3.\ 8.\ .\ .\ .\end{tabular}\right\}\)\hspace{.6em}\parbox[c]{.74\textwidth}{must be tested. I begin with 1. 3. 5. By virtue of those conditions, at the 4\,th place there may stand neither 4 nor 6. Thus there remain only 2. 7. 8, or there are to be}

\noindent tested the beginnings:

\medskip\noindent\(\left.\begin{tabular}{@{}l@{}}1.\ 3.\ 5.\ 2\\ 1.\ 3.\ 5.\ 7\\ 1.\ 3.\ 5.\ 8\end{tabular}\right\}\)\hspace{.6em}\parbox[c]{.78\textwidth}{I begin again with 1. 3. 5. 2, where in consequence of those conditions 6 and 7 may not stand at the 5th place.}
\clearpage\SourceLeaf{33}\HistoricalHead{26}{L}{VARIA.}
Thus there remain only the beginnings:

\noindent\hspace*{\parindent}\(\left.\begin{tabular}{@{}l@{}}1. 3. 5. 2. 4[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup]\\\llap{and }1. 3. 5. 2. 8\end{tabular}\right\}\)\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Here \textsc{Gauss} inadvertently has 6 instead of 4.]}\endgroup\ Taking the above conditions into account shows that with the beginning 1. 3. 5. 2. 4[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup] there may not stand at the 6th place 6[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Here \textsc{Gauss} consequently has 4 instead of 6.]}\endgroup] 7. 8. This beginning is therefore dropped. Likewise, for the beginning 1. 3. 5. 2. 8 neither 4 nor 6 nor 7 may stand at the 6th place. So this beginning is dropped as well. The beginning 1. 3. 5. 2 is thus inadmissible altogether. One proceeds in the same way with 1. 3. 5. 7 and 1. 3. 5. 8, which both prove to be inadmissible. Consequently the beginning 1. 3. 5 is altogether inadmissible, and one will likewise test 1. 3. 6; 1. 3. 7; 1. 3. 8.

On a suitably prepared square grid the trials go faster. As soon as One place is occupied, say with a \(\oplus\), many of all the remaining 63 places already drop out, which are regarded as cancelled by a sign \(\bigcirc\). If one occupies a second of the remaining ones, again a great number drop out, and one soon gets to the point. either of finding all places occupied partly with \(\oplus\), partly with \(\bigcirc\), or of arriving at a true solution.

One could easily fill 1 or a couple more sheets on these subjects, but one must know when to stop. It is most elegant to clothe the matter in such a way that it belongs to the \textls[120]{complex numbers}. It then reads: one is to find 8 different complex numbers \(a+bi\), such that

1) both \(a\) and \(b\) denote one of the 8 real positive numbers 1. 2. 3. 4. 5. 6. 7. 8,

2) that each value of \(a\) occurs only Once, and likewise each value of \(b\),

3) that the values which \(a+b\) takes for each of those complex numbers are unequal,

4) that likewise the eight values of \(a-b\) are unequal.

The connection of the 8 solutions belonging together can then be represented neatly as follows:
\clearpage\SourceLeaf{34}\HistoricalHead{27}{R}{EIGHT QUEENS PROBLEM.}\HistoricalFoot{}{4*}
\[
\begin{array}{@{}c@{\;}l@{\qquad\qquad}l@{}}
 & & \hphantom{9-a+{}}\text{Mirror images}\\[2pt]
\begin{array}{c}\text{by setting it}\\ \text{on the 4 sides of}\\ \text{the square}\end{array}
& \left\{\begin{array}{@{}l@{}}
\phantom{9-{}}a+\phantom{(9-{})}bi\\
\phantom{9-{}}b+(9-a\SourceUncertain{)}{})i\\
9-a+(9-b)i\\
9-b+\phantom{(9-{})}ai
\end{array}\right.
& \begin{array}{@{}l@{}}
\phantom{9-{}}a+(9-b)i\\
\phantom{9-{}}b+\phantom{(9-{})}ai\\
9-a+\phantom{(9-{})}bi\\
9-b+(9-a)i
\end{array}
\end{array}
\]
\noindent Even more elegant is it\SourceUncertain{,}{.} if for \(a\) and \(b\) one chooses not the real positive numbers but the odd positive and negative ones \(-7\)\SourceUncertain{,}{.} \(-5\), \(-3\), \(-1\), \(+1\), \(+3\), \(+5\), \(+7\), in this case the 8 variations are
\[
\begin{array}{r|r}
a+bi & a-bi\\
b-ai & b+ai\\
-a-bi & -a+bi\\
-b+ai & -b-ai.
\end{array}
\]
\noindent One can also say: if One of the complex numbers is \(n\), and its adjunct \(n'\), then all 8 variations are

\medskip
\noindent\begin{minipage}[t]{.27\linewidth}
\hfill\(\begin{array}[t]{r@{\qquad}r}
n & n'\\
in & in'\\
-n & -n'\\
-in & -in'
\end{array}\)\hspace*{1em}
\end{minipage}\hfill\begin{minipage}[t]{.69\linewidth}
Cf. \textit{Theoria Residuorum Biquadraticorum}, Comm. secunda art. 31 [\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup], which is perfectly intelligible even if one knows nothing whatever of biquadratic residues.
\end{minipage}
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Werke II, S. 102/103.]}\endgroup

\medskip
I must also mention that the special problem in which \(B4\), \(D5\) are to be occupied admits \textls[120]{two} solutions, which follow from Nro. 5 and 11 (of which one need only take the mirror images); the former was the one I had overlooked.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .

\bigskip\bigskip
\begin{center}REMARKS.\end{center}
\begingroup\small
The »eight queens problem«, the problem of placing eight queens on the chessboard so that none attacks another, was posed for the first time in the year 1848 in the »Schachzeitung« published by the Berlin Chess Society (Bd. III, S. 363) by an unnamed »chess friend« --- i.e. \textsc{Max Bezzel} in Ansbach\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{According to \textsc{Max Lange}, \textit{Handbuch der Schachaufgaben}, Leipzig 1862, S. 30, Anm. 6.}\endgroup{} ---. At that time, however, this question called forth only two particular solutions (ibid., Bd. IV, 1849, S. 40) and thus awakened no greater interest in the problem.

Anew, and presumably without any knowledge of the earlier occurrence, Dr. \textsc{Nauck} in Schleusingen then posed the same problem two years later (1850), namely in the »Illustrierte Zeitung« (14. Bd., Nr. 361, 1 June 1850, S. 352), where the »problem falling within the domain of mathematics« now came before the eyes of a considerably larger circle of readers, among them also \textsc{Gauss}. With lively zeal the readers par-\par
\endgroup
\clearpage\SourceLeaf{35}\HistoricalHead{28}{L}{MISCELLANEOUS.}
\noindent ticipated in the solution of the problem. To be sure, the complete sequence of all 92 solutions was given by only \textls[120]{one} reader, a man born blind (see ibid., Bd. 15, Nr. 378 of 28 Sept. 1850, S. 207). All these 92 solutions had already been given before by \textsc{Nauck} himself in Nr. 377 (Bd. 15, 21 Sept. 1850, S. 182), whereas when posing the problem he had possessed only 60 solutions. — For more on the literature of the problem see W. \textsc{Ahrens}, \textit{Mathematische Unterhaltungen und Spiele}, Bd. I, 3. Aufl. 1921, S. 212.

An extension of the question to other chessboards of \(n^2\) squares (\(n=4\), 5, 6, 7, 9, 10, 11, 12 .\ .\ .) suggests itself, and for the smaller values of \(n\) indicated the solutions have been determined (see \textsc{Ahrens}, loc. cit., S. 225 ff.).

Regarding the eight »variations« of a solution, which pass into one another by rotations and reflections, of which \textsc{Gauss} speaks in the second of his letters and which under special conditions of symmetry could or can »reduce« to 4, 2 or 1, the following may still be remarked: A reduction to 1 can, of course, — by the nature of the »conditions of the problem« — not actually occur. Rather, the \textls[120]{reflection} must always supply for each solution a further \SourceUncertain{solution}{solution} different from it (\textsc{Ahrens}, loc.\,cit., S. 222 and 249). A reduction of the 8 »variations« to only 2 is likewise not possible in the case of the \textls[120]{ordinary} chessboard — and \textsc{Gauss} indeed considers only this case. On the other hand, for other square boards such »doubly symmetric« solutions, as one \SourceUncertain{could}{could} call these \SourceUncertain{solutions}{solutions} with the »variation« number 2, do very well exist, thus for example already for \(n=4\) and \(n=5\) and perhaps in general for every \(n\equiv\genfrac{}{}{0pt}{}{1}{0}\) mod 4, except \(n=8\) and \(n=9\) (cf. \textsc{Ahrens}, loc. cit., S. 250/251); on the existence of »doubly symmetric« solutions see in particular also the paper of G. \textsc{Pólya} in \textsc{Ahrens}, loc.\,cit., Bd. II (2. Aufl.), S. 370 ff.

The explanations of \textsc{Gauss} in the third of his letters serve in part for the refutation and correction of the preceding, little thought-out developments of \textsc{Schumacher}'s. This part of \textsc{Gauss}'s letter requires no additions of any kind; on the other hand, regarding the other, more significant explanations of \textsc{Gauss} in this letter the following may be remarked: As is well known, the move of the queen in chess represents a combination of the »rook« move and the »bishop«\,-\,move. If, therefore, the requirements of our problem are to be satisfied, both the »rook« attack and the »bishop« attack must be excluded. Now into \textsc{Gauss}'s formulation of the problem (S. 25) — into the notation 1.\ 2.\ 3.\ 4.\ 5.\ 6.\ 7.\ 8 — the impossibility of a »rook« attack is already built in, and therefore for \textsc{Gauss} it can only remain a matter of also excluding the »bishop« attack, for which he gives an arithmetical criterion. An inversely corresponding method, in which, that is, the »bishop« attack is excluded by the choice of notation and in which the procedure now serves to eliminate all cases of »rook« attack as well, was given by S. \textsc{Günther} (»\textit{Zur mathem. Theorie des Schachbretts}«, Arch. f. Math. u. Phys. 56, 1874, S. 281—292).

Finally, one more word about the notation for the squares chosen by \textsc{Gauss} for the purposes of this problem: \(a+bi\) etc.! »How gladly he [\textsc{Gauss}] worked with the »\(i\)««, says \textsc{Stäckel}\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{P. \textsc{Stäckel}, \textit{C. F. \textsc{Gauss} als Geometer}, Werke X, 2 Abh. IV, S. 69.}\endgroup, »is shown, incidentally, also by his formulation of the problem of the eight queens, in which the squares of the chessboard are denoted by the numbers \(a+ib\) (\(a\), \(b=1\), 2 .\ .\ ., 8)«. It is, to be sure, basically rather immaterial whether one takes the »\(i\)« of this notation of \textsc{Gauss} to be the imaginary unit or only a symbol for separating »row« and »column« notation. In any case, however, \textsc{Gauss}'s notation is, as he himself says, »elegant« and also suited to render valuable services in many special investigations (see \textsc{Ahrens}, loc. cit., Bd. I, S. 221, and Bd. II, 2. Aufl., S. 349).

The figures 3, 4 above deviate from \textsc{Gauss}'s own sketches insofar as \textsc{Gauss} marks the positions of the queens at the vertices of a square grid, whereas here they have been drawn in the usual way in the squares of a chessboard.\hfill\textsc{Ahrens}.

\begin{center}\rule{.3\textwidth}{.4pt}\end{center}
\clearpage\endgroup

\GaussFitTablestrue%% the edition's file hook (FitTables)
%% ---- begin parts/varia_06_interpolation_036_038a.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{36}\begingroup\NoSourceHead
\pdfbookmark[0]{6. Interpolation method for half intervals of the argument.}{en-div-varia_06_interpolation_036_038a-0}\hypertarget{en-div-varia_06_interpolation_036_038a-0}{}\zlabel{en-div-varia_06_interpolation_036_038a-0}\begin{center}\large\textbf{6. Interpolation method for half intervals of the argument[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Cf. on this the essay \textit{Über Interpolation} by J. F. \textsc{Encke} in the 1830 volume of the Berliner Astronomisches Jahrbuch, Gesammelte mathematische und astronomische Abhandlungen von J. F. \textsc{Encke}, I, Berlin 1888, S. 1---20, of which the author says the following in a footnote (loc. cit., S. 1): »The following essay is taken from the lectures that I had the good fortune to hear in the year 1812 from Court Councilor \textsc{Gauss}. In the whole course of the development I have followed, as far as memory permitted, the presentation of my highly esteemed teacher.\ .\ .\ .«]}\endgroup].}\end{center}
\begin{center}By \textsc{Gauss}.\end{center}
\begin{center}\rule{.6\textwidth}{.4pt}\end{center}
\begin{center}\small[Sammlung von Hülfstafeln, published in the year 1822 by H. C. \textsc{Schumacher},\\
newly edited and enlarged by \SourceUncertain{G. H. L.}{G. H L.} \textsc{Warnstorff}, Altona 1845, page 133.]\end{center}
\begin{center}\rule{.6\textwidth}{.4pt}\end{center}
\indent This method, very convenient in the computation of tables, ephemerides etc.\SourceUncertain{,}{.} in which one needs only the even differences, can easily be surveyed by means of the following scheme

\begin{center}
\begin{tabular}{c|c|c|c|c|c|c|c|c}
\hline
Argument & Function & 1st Diff. & 2nd Diff. & 3rd Diff. & 4th Diff. & 5th Diff. & 6th Diff. & \\
\hline
\(*\) & \(*\) & & & & & & & \\
& & \(*\) & & & & & & \\
\(*\) & \(*\) & & \(*\) & & & & & \\
& & \(*\) & & \(*\) & & & & \\
\(*\) & \(*\) & & \(*\) & & \(*\) & & & \\
& & \(*\) & & \(*\) & & \(*\) & & \\
\(p\) & \(a\) & & \(b\) & & \(c\) & & \(d\) & \\
& & \(*\) & & \(*\) & & \(*\) & & u.s.w. \\
\(p+\delta\) & \(a'\) & & \(b'\) & & \(c'\) & & \(d'\) & \\
& & \(*\) & & \(*\) & & \(*\) & & \\
\(*\) & \(*\) & & \(*\) & & \(*\) & & & \\
& & \(*\) & & \(*\) & & & & \\
\(*\) & \(*\) & & \(*\) & & & & & \\
& & \(*\) & & & & & & \\
\(*\) & \(*\) & & & & & & & \\
\end{tabular}
\end{center}

\noindent To the argument \(p+\tfrac{1}{2}\delta\) there then belongs the value of the function
\[
\tfrac{1}{2}\left((a+a')-\tfrac{1}{8}(b+b')+\tfrac{1}{8}\cdot\tfrac{3}{16}(c+c')-\tfrac{1}{8}\cdot\tfrac{3}{16}\cdot\tfrac{5}{24}(d+d')+\cdots\right)
\]
\clearpage\endgroup
\clearpage\SourceLeaf{37}\HistoricalHead{30}{L}{VARIA.}
The law of progression is self-evident. It is understood that the signs of the quantities concerned must be duly observed. For numerical computation it is more advantageous to put the formula into this form
\[
\tfrac{1}{2}\,(a+a'-\tfrac{1}{8}\,(b+b'-\tfrac{\SourceUncertain{3}{8}}{16}\,(c+c'-\tfrac{5}{24}\,(d+d'+\ \text{u.s.w.}
\]
\noindent and, correcting the next-to-last differences with the last ones, and so on the immediately preceding ones with the following ones, to begin the computation from the end.

An example will show this more clearly. Given the 10-place logarithms of the sines for whole degrees, one seeks log sin \(30^0\,30'\)

\medskip
\noindent{\small\GaussNewcommand{\arraystretch}{1.15}%
\adjustbox{max width=\linewidth}{\begin{tabular}{@{}l|r|r|r|r|r|r|r@{}}
\hline
Argument & log sin & 1st Difference & 2nd Difference & 3rd Diff. & 4th Diff. & 5th Diff. & 6th Diff.\\[4pt]
\(27^0\,0'\) & \(9{,}657\,0467\,649\) & & & & & & \\
& & \(+\,14\,5625\,260\) & & & & & \\
\(28\ \ 0\) & \(9{,}671\,6092\,909\) & & \(-\,6005\,878\) & & & & \\
& & \(+\,13\,9619\,382\) & & \(+\,374\,248\) & & & \\
\(29\ \ 0\) & \(9{,}685\,5712\,291\) & & \(5631\,630\) & & \(-\,37\,052\) & & \\
& & \(+\,13\,3987\,752\) & & \(337\,196\) & & \(-\,4688\) & \\
\(30\ \ 0\) & \(\ast9{,}698\,9700\,043\) & & \(\ast5294\,434\) & & \(\ast32364\) & & \(\ast\,-\,722\)\\
& & \(+\,12\,8693\,318\) & & \(304\,832\) & & \(3966\) & \\
\(31\ \ 0\) & \(\ast9{,}711\,8393\,361\) & & \(\ast4989\,602\) & & \(\ast28378\) & & \(\ast\,-\,594\)\\
& & \(+\,12\,3703\,716\) & & \(276\,454\) & & \(+\,3372\) & \\
\(32\ \ 0\) & \(9{,}724\,2097\,077\) & & \(4713\,148\) & & \(-\,25\,006\) & & \\
& & \(+\,11\,8990\,568\) & & \(+\,251\,448\) & & & \\
\(33\ \ 0\) & \(9{,}736\,1087\,645\) & & \(-\,4461\,700\) & & & & \\
& & \(+\,11\,4528\,868\) & & & & & \\
\(34\ \ 0\) & \(9{,}747\,5616\,513\) & & & & & & \\
\end{tabular}}}
\medskip

\noindent The computation then looks as follows, as is easily understood with pen in hand:
\[
\begin{array}{r@{\qquad}r@{\qquad}r@{\qquad}r}
-\,1316 & -\,60\,742 & -\,1\,0284\,036 & 19{,}410\,8093\,404\\
& +\hspace{2em}274 & +\hspace{2em}11\,338 & +\hspace{3em}1284\,088\\
\cline{2-4}
& -\,60\,468 & -\,1\,0272\,698 & 19{,}410\,9377\,492\\
& & & 9{,}705\,4688\,746\\
\multicolumn{3}{r}{\text{The tables give .\ .\ .}} & 9{,}705\,4688\,745.
\end{array}
\]
\clearpage\SourceLeaf{38}\HistoricalHead{31}{R}{INTERPOLATION. MECHANICAL QUADRATURE.}
The intermediate computation, namely \({}^{5}\!/\!_{24}\cdot1316=274\), \({}^{3}\!/\!_{16}\cdot60468=11338\), \({}^{1}\!/\!_{8}\cdot10272698=1284087\), is done on a separate sheet of paper. Instead of the last, nearest number, 1284088 has been put, because otherwise an odd sum would result, and in halving one would have to choose between \SourceUncertain{9,7054688745}{9.7054688745} and 9,7054688746.

\bigskip\bigskip
\clearpage\endgroup
\GaussFitTablesfalse
%% ---- begin parts/varia_07_mechanische_quadratur_038b_039.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{en-native-38b}{}\HistoricalHead{31}{R}{INTERPOLATION. MECHANICAL QUADRATURE.}
\pdfbookmark[0]{7. Mechanical quadrature.}{en-div-varia_07_mechanische_quadratur_038b_039-0}\hypertarget{en-div-varia_07_mechanische_quadratur_038b_039-0}{}\zlabel{en-div-varia_07_mechanische_quadratur_038b_039-0}\begin{center}\textbf{7. Mechanical quadrature}[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Cf. on this the essays \textit{Über mechanische Quadratur} (1837) and \textit{Über die Cotesischen Integrations-Faktoren} (1863) by J. F. \textsc{Encke} in the Berliner Astronomisches Jahrbuch, Gesammelte Abhandlungen von J. F. \textsc{Encke}, I, S. 21—60, and 100—124 respectively, the first of which is introduced by the author with the following words (loc. cit., S. 21, footnote): »During my stay in Göttingen in the year 1812, Court Councilor \textsc{Gauss} entrusted to me the computation of the special perturbations of Pallas, and for this purpose derived for me his methods and formulas, which he had been using for a long time. At that time he intended to make something known on this subject himself, and reserved this explanation for himself. Now that, unfortunately, the prospect of a separate work by \textsc{Gauss} seems as good as vanished, owing to his many other important investigations, he has permitted me to publish here what I have taken from his lectures for the subsequent frequent application to comets and small planets. . . .«]}\endgroup].\end{center}
\begin{center}\small[Briefwechsel zwischen \textsc{Gauss} und \textsc{Bessel}, Berlin 1885, S. 228, 230.]\end{center}

\begin{center}\textsc{Bessel} to \textsc{Gauss}.\quad Königsberg, 10 January 1816.\end{center}
\noindent\hspace*{\parindent}\{. . . . Allow me a question, dear \textsc{Gauss}! — it is clear that by the \textsc{Cotes}ian formulas one always obtains more accuracy the more ordinates one assumes between \textls[120]{two given ones}; — but this does not always hold if the outer ones move apart through the increase in the number of those lying between them; — or, if the ordinates once have fixed intervals, it will often be more advantageous to combine fewer of them with one another than more. — Can a \textls[120]{definite rule} be given for this? . . .\}

\bigskip
\begin{center}\textsc{Gauss} to \textsc{Bessel}.\quad Göttingen, 27 January 1816.\end{center}
\noindent\hspace*{\parindent}. . . . Integration by approximation at \textls[120]{fixed} intervals I have always carried out, in my first perturbation computations on Pallas, in the following
\clearpage\SourceLeaf{39}\HistoricalHead{32}{L}{VARIA.}
\noindent form
\begin{center}
Sequences of differences\\[4pt]
\begin{tabular}{l|c|c|c|c|c|l}
\hline
\multicolumn{1}{l|}{} & I & II & III & IV & V & \\[10pt]
$\varphi(x-2)$ & & & & & & \\
 & $*$ & & & & & \\
$\varphi(x-1)$ & & $*$ & & & & \\
 & $*$ & & $*$ & & & \\
$\varphi x$ & & $*$ & & $*$ & & \\
 & $A$ & & $B$ & & $C$ & etc. \\
$\varphi(x+1)$ & & $*$ & & $*$ & & \\
 & $*$ & & $*$ & & & \\
$\varphi(x+2)$ & & & & & & \\
\end{tabular}
\end{center}
\begin{align*}
&\int\varphi x\,dx=fx\\
&f(x+\tfrac{1}{2})=\Sigma x+\frac{1}{24}A-\frac{17}{5760}B+\frac{367}{967\,680}C-\frac{27\,859}{464\,486\,400}D+\text{ etc.}
\end{align*}
As a rule this series diverges if it is continued \textls[120]{far}; I believe that one must stop when the divergence begins; but I have always taken my intervals so small, 50 days, that I could close with \(\tfrac{1}{24}A\), indeed could usually even neglect this term. The coefficients of the above series are found if one divides 1 by
\[
1-\frac{1}{6}\left(\frac{x}{2}\right)+\frac{3}{40}\left(\frac{x}{2}\right)^{2}-\frac{5}{112}\left(\frac{x}{2}\right)^{3}+\text{ etc.}
\]
\noindent as divisor; in this divisor the coeff[icients] are the same as in Arc.\ sin., apart from the change of signs.\ .\ .\ .\ .\ .
\clearpage\endgroup

%% ---- begin parts/varia_08_weidenbach_040_043.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{40}\NoSourceHead\HistoricalFoot{XII.}{5}
\pdfbookmark[0]{8. On Weidenbach's Tables for the Difference of the Logarithms of the Sum and the Difference of Two Numbers.}{en-div-varia_08_weidenbach_040_043-0}\hypertarget{en-div-varia_08_weidenbach_040_043-0}{}\zlabel{en-div-varia_08_weidenbach_040_043-0}\begin{center}\textbf{\Large 8. On Weidenbach's Tables for the Difference of the Logarithms of the Sum and the Difference of Two Numbers.}\end{center}

\begin{center}[1.]\end{center}

\begin{center}\rule{.8\textwidth}{.4pt}\\[2pt]
{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} II, Altona 1861, S. 203.]}\\[-2pt]
\rule{.8\textwidth}{.4pt}\end{center}

\begin{center}\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 4 March 1829.\end{center}

Enclosed I send you, through Mr. Capt[ain] \textsc{Olsen}, a small table which one of my students, Mr. v. \textsc{Weidenbach}, has computed with great care at my instigation. It is a companion piece to my small tables for logarithms of sums and differences, and in its kind almost equally useful. For the argument \(A=\log x\) the table gives, alongside it, \(B=\log\frac{x+1}{x-1}\). One thus computes \(\log\frac{a+b}{a-b}\) by means of \textls[120]{one} lookup when \(a\) and \(b\) are given only by their logarithms, where otherwise one needs 4 or 3 or at least (if one uses an auxiliary angle) two lookups. I need not tell you that this operation occurs frequently: in the solution of plane triangles where 2 sides and the angle between them are given, and in general in the determination of \(P\) and \(p\) from two equations such as these:
\[
\begin{gathered}
p\sin(A+P)=a\\
p\sin(B+P)=b
\end{gathered}
\]
\noindent or
\[
\begin{gathered}
p\cos(A+P)=a\\
p\cos(B+P)=b.
\end{gathered}
\]

The purpose of sending it is to ask you whether you are inclined to print this little table, in which case it is at your disposal, and I, should you wish it, can also add a few words of explanation
\clearpage\SourceLeaf{41}\HistoricalHead{34}{L}{MISCELLANEOUS.}
\noindent and would ask merely for a few copies on heavy paper for myself and Mr. v. \textsc{Weidenbach}.

If the printing is done in tall format, so that, e.g., 40 entries always come into one column, you will easily be able to make the compositor understand the change this makes necessary. The table is \textls[120]{absolutely complete}, since the relation of \(A\) and \(B\) is reciprocal, so that whatever does not stand in the first column must be sought in the second.

In the opposite case, that you cannot print the table, I ask for it back, since, until another opportunity is found, I should not like to do without the convenience of its use, and I possess only the one copy.

The 5th digit will everywhere be the nearest. The table was originally computed to 7 digits, and in the few cases where this did not suffice, even 10 digits were consulted. . . . .

The title could be:

Table for the difference of the logarithms of the sum and the difference of two numbers that are given only by their logarithms, computed by H. v. \textsc{Weidenbach}.

\vspace{4\baselineskip}
\begin{center}\rule{.3\textwidth}{.4pt}\end{center}
\clearpage\SourceLeaf{42}\HistoricalHead{35}{R}{ON WEIDENBACH'S TABLES.}\HistoricalFoot{}{5*}
\begin{center}[2.]\end{center}
\noindent{\small[S.~1]}\hfill{\large\textls[200]{TABLE}}\hfill\null
\begin{center}
for finding the logarithm of \(\frac{x+1}{x-1}\)\\
when the logarithm of \(x\) is given,\\
of\\
Mr. v. \textsc{Weidenbach}'s\\
computation.\\
With a preface\\
by\\
Mr. Court Councilor \textsc{Gauss}.\\[-.3\baselineskip]
\rule{6em}{.4pt}\\
For the Astronomische Nachrichten.\\[-.5\baselineskip]
{\tiny\rule[.5ex]{.3em}{.4pt}\hspace{.8em}\rule[.5ex]{.3em}{.4pt}}\\
COPENHAGEN,\\
Printed by the Director J. \textsc{Hostrup Schultz}\\
royal and Univers[ity] Print[ing Office].\\
1829.
\end{center}
\noindent{\small[S.~3]}\quad The present table is the companion piece to the table for the logarithms of sums and differences that was first made known in the year 1812 and has often been reprinted since, and it is of almost equally frequent usefulness. The connection between the two columns is this: if the one represents the logarithm of \(x\), the other gives the logarithm of \(\frac{x+1}{x-1}\). This relation is a mutual one, and therefore the table is absolutely complete, since one meets every positive logarithm either in the one column or in the other. Instead of letting the arguments begin with 0.382, one could also have let them begin from 0 and end with 0.383; but then the table would not have turned out so convenient for use.

The table was originally computed by Mr. v. \textsc{Weidenbach} to seven decimal places, in order to be able to guarantee the fifth to within half a unit; in the cases where even seven digits did not suffice for the decision, still more were brought in.
\clearpage\SourceLeaf{43}\HistoricalHead{36}{L}{MISCELLANEOUS.}
One easily sees that a principal application of the table occurs in the so frequently arising problem in which two unknown quantities \(p\), \(P\) are to be determined by two equations
\[
\begin{aligned}
p\cos\,(P+A)&=a\\
p\cos\,(P+B)&=b
\end{aligned}
\]
\noindent or
\[
\begin{aligned}
p\sin\,(P+A)&=a\\
p\sin\,(P+B)&=b
\end{aligned}
\]
\noindent{\small[S.\,4]}\quad or
\[
a\cos\,(P+A)=b\cos\,(P+B)=p
\]
\noindent or
\[
a\sin\,(P+A)=b\sin\,(P+B)=p
\]
\noindent To this belongs the case of plane trigonometry in which, from two sides \(a\), \(b\) of a triangle and the included angle \(C\), the two other angles \(A\), \(B\) are to be determined, and in which, as is well known,
\[
\frac{a+b}{a-b}\cdot\mathrm{tang}\,{}^{1}\!/\!{}_{2}\,C=\mathrm{tang}\,(B+{}^{1}\!/\!{}_{2}\,C)
\]
\noindent holds; if one here lets \(a\) denote the greater given side, the table, when one enters it with \(\log a-\log b\), gives directly the logarithm of \(\frac{a+b}{a-b}\), for which otherwise, if one wished first to compute \(a\) and \(b\) from the logarithms, four lookups, or, if one computed according to the form
\[
\frac{\dfrac{a}{b}+1}{\dfrac{a}{b}-1}
\]
\noindent three, or, if one introduced the auxiliary angle whose tangent is \(\frac{a}{b}\), still two lookups would be necessary. To add numerical examples here would probably be superfluous.
\begin{flushright}\textsc{Gauss}.\end{flushright}
\begin{center}\rule{.25\textwidth}{.4pt}\end{center}
\clearpage\endgroup

%% ---- begin parts/varia_09_numerisches_rechnen_044_055.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{44}\NoSourceHead
\pdfbookmark[0]{9. Practice of Numerical Calculation.}{en-div-varia_09_numerisches_rechnen_044_055-0}\hypertarget{en-div-varia_09_numerisches_rechnen_044_055-0}{}\zlabel{en-div-varia_09_numerisches_rechnen_044_055-0}\begin{center}{\large\textbf{9.\ Practice of Numerical Calculation.}}\end{center}
\begin{center}\rule{\linewidth}{0.4pt}\\[2pt]{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} IV, Altona 1862, S. 44, 50, 315.]}\\[-4pt]\rule{\linewidth}{0.4pt}\end{center}

\bigskip
\begin{center}[1.]\end{center}
\begin{center}\textsc{Schumacher} to \textsc{Gauss}.\quad Altona, 13 November 1841.\end{center}
\{.\ .\ .\ .\ .\ I must add one more curiosity. Recently I spoke with \textsc{Lübsen} about your admirable skill in numerical calculation. He confessed that this skill would be quite incomprehensible to him unless you had special advantages of your own in it. To my question which advantages he meant, he named — biquadratic residues. This was no joke, of the kind by which persons sometimes believe themselves witty when they pluck some absurd assertion out of the air, but he was in full earnest.\ .\ .\ .\ .\ .\}

\bigskip\bigskip
\begin{center}[2.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 6 January 1842.\end{center}
.\ .\ .\ .\ .\ In an earlier letter you mentioned \textsc{Lübsen}'s opinion of the skill in numerical calculation attributed to me. Biquadratic residues, considered specifically, have of course \textls[120]{nothing at all} to do with it, but my occupations with higher arithmetic in general, which have now lasted almost 50 years, have indeed had a large share in it insofar as through them many kinds of numerical relations have, of their own accord, involuntarily stuck in my memory, and these often come in handy in calculating. E.g. such products as \(13\times29=377\), \(19\times53=1007\) and the l[ike] I see immediately, without having to reflect, and with others that can be derived at once from such, there is so little reflection that I am
\clearpage\SourceLeaf{45}\HistoricalHead{38}{L}{MISCELLANEOUS.}
\noindent hardly conscious of it myself. For the rest, I have never deliberately \textls[120]{cultivated} skill in calculation in any way, otherwise it could no doubt have been carried much further; I set no value at all on it, except insofar as it is a \textls[120]{means}, but not an end. . . . .

\bigskip\Needspace{13\baselineskip}
\begin{center}[3.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 3 October 1844.\end{center}
\indent . . . . for me subtracting is always somewhat more convenient than adding (in calculating, and sometimes also in other things). Although the difference is very slight, it has nevertheless been established for me as a fact for 50 years: but only today, since you say that with you it is the other way round, have I reflected on what the reason for it with me might be: I believe it is the following. When two numbers standing one above the other are to be added or subtracted, I am accustomed \textls[120]{always} to write down the sum or the difference at once from left to right. To all my pupils who wished to acquire skill in calculation I have always recommended from the very beginning that they accustom themselves to this (which happens in a \textls[120]{very} short time), and all without exception were afterwards very grateful to me for it. The advantage of it consists in this, that everyone who is not a Jew writes much more fluently and more calligraphically from left to right than the reverse, and a great deal depends, after all, on writing the digits neatly and on their always standing in good order below and beside one another.

That being granted, the above question is now answered thus: While one writes the sum or difference from left to right, one must always at the same time take into account the following digits, which in adding may make it necessary to write a number greater by 1, in subtracting one smaller by 1. This \textls[120]{taking into account} soon becomes so mechanical, it is true, that one does not think about it at all, but \textls[120]{it} always remains a little simpler in subtracting than in adding: e.g. if one adds

\medskip
\noindent\hspace*{8em}387\ .\ .\ .\\
\hspace*{8em}218\ .\ .\ .\ then the sum can be 605 or 606,
\clearpage\SourceLeaf{46}\HistoricalHead{39}{R}{PRACTICE OF NUMERICAL CALCULATION.}
\noindent if one subtracts, then the difference can be 169 or 168; but in subtracting the decision depends only on the equality or inequality of the following digits standing one above the other, whereas in adding it depends on whether the sum of those standing one above the other exceeds 9, and the former is simpler than the latter. Expressed in words\SourceUncertain{,}{.} the ground of decision would be:

In subtracting: if (considered proceeding from the place concerned toward the right, and always taking the digits standing one above the other as forming a pair) --- \textls[120]{the first unequal} pair has the larger digit \(\left|\begin{array}{@{}c@{}}\text{\scriptsize above}\\[-3pt]\text{\scriptsize below}\end{array}\right|\), there occurs \(\left|\begin{array}{@{}c@{}}\text{\scriptsize no}\\[-3pt]\text{\scriptsize a}\end{array}\right|\) diminution by one unit.

In adding: if [for] the first pair which gives a sum different from 9, this sum is \(\left|\begin{array}{@{}c@{}}\text{\scriptsize greater}\\[-3pt]\text{\scriptsize less}\end{array}\right|\) than 9, there occurs \(\left|\begin{array}{@{}c@{}}\text{\scriptsize an}\\[-3pt]\text{\scriptsize no}\end{array}\right|\) increase by one unit.\ .\ .\ .\ .\ .

\bigskip\bigskip
\begin{center}\rule{.62\textwidth}{.4pt}\\[2pt]{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} III, Altona 1861, S. 382 ff.]}\\[-2pt]\rule{.62\textwidth}{.4pt}\end{center}
\begin{center}[4.]\end{center}
\begin{center}\textsc{Schumacher} to \textsc{Gauss}.\quad June 30, 1840.\end{center}
\SourceUncertain{[}{\{}.\ .\ .\ .\ There was a mental calculator \textsc{Dahse} here, who sometimes gave striking proofs of his talent, but sometimes also miscalculated considerably, which, luckily for him, happened less often than the former. He was especially fond of extracting the fifth (rational) root in his head, because he had noticed that in the fifth power the units are the same as in the root. I saw that in our number system the \((4n+1)\)th power has the same units as the root, a theorem of which his is only a single case (for \(n=1\)). Can this be proved simply?

For the rest, he understands nothing of mathematics, and \textsc{Petersen} tried in vain to teach him even the first elements. Now he has fallen into the hands of an oboist or noncommissioned officer of the Hamburg military, who travels around with him and lives off his feats, although I do not quite understand why people spend money \textls[120]{to see} him calculate in his head. If one knows from credible testimony that he can do it, one learns nothing new from the exhibition. One sees a
\clearpage\SourceLeaf{47}\HistoricalHead{40}{L}{MISCELLANEOUS.}
\noindent young man with a simple-minded face who, after some time, utters the numbers asked for.\ .\ .\ .\ .\}

\bigskip\Needspace{13\baselineskip}
\begin{center}[5.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 6 July 1840.\end{center}
.\ .\ .\ .\ To your second question I can give you a more satisfactory answer: 1) If \(a\) is an integer not divisible by 5, then \(a^4\equiv1\) (mod. 5); this, as is well known, is read \(a^4\) is congruent to 1 modulo 5, and it means (see \S\ 1 of the \textit{Disq. Ar.}) that \(a^4-1\) is divisible by 5. Congruence has a very great analogy with equality, and countless theorems that hold for being equal also hold for being congruent. Thus e.g., if \(a\equiv b\), \(c\equiv d\), then also \(ac\equiv bd\), all with respect to \textls[120]{one and the same} arbitrary modulus. So you may accept the above theorem \(a^4\equiv1\) (mod. 5) as a \textls[120]{fact}, which it suffices to have recognized merely for \(a\equiv1,\ 2,\ 3,\ 4\). More generally it is a concrete case of the so-called \textsc{Fermat}'s theorem (now a trivial ABC theorem), that in general \(a^{p-1}\equiv1\) (mod.\,\(p\)), if \(p\) is an arbitrary \textls[120]{prime number} and \(a\) is not divisible by \(p\).

2) Hence also \(a^{4n}\equiv1\) (mod. 5), if \(n\) is an arbitrary nonnegative integer.

3) Therefore also \(a^{4n+1}\equiv a\) (mod. 5).

All of this holds for every \(a\) that is not divisible by 5; but evidently (3) holds also in the case where \(a\) is divisible by 5, hence in general for \textls[120]{all} integers \(a\).

4) Evidently also \(a^k\equiv a\) (mod. 2), if \(a\) is an arbitrary integer and \(k\) a positive integer. For evidently every power of an even number is even, of an odd number odd.

5) We thus have \(a^{4n+1}\equiv a\) \textls[120]{both} for mod. 5 \textls[120]{and} for mod. 2, whence, by another ABC theorem,

6) \(a^{4n+1}\equiv a\) (also mod. 10).

Namely, \(a^{4n+1}-a\) is in every case divisible \textls[120]{both} by 5 \textls[120]{and} by 2, hence \textls[120]{also} by 10.

Excuse this detailedness. I conclude from your question that you are \textls[120]{entirely} unacquainted with higher arithmetic, and I should like to
\clearpage\SourceLeaf{48}\HistoricalHead{41}{R}{PRACTICE OF NUMERICAL CALCULATION.}\HistoricalFoot{XII.}{6}
\tolerance=9999\emergencystretch=6em
\noindent show you that in its first parts there is not only \textls[120]{nothing} \penalty0 \textls[120]{at all} \textls[120]{deterrent}, but that without any effort the \textls[120]{source} \penalty0 \textls[120]{of manifold} \penalty0 \textls[120]{enjoyment} is to be found in them, to which I would gladly invite you. . . . .

\bigskip\bigskip
\begin{center}\rule{.8\textwidth}{.4pt}\\[1pt]{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} V, Altona 1863, S. 296 ff., S. 302.]}\\[-6pt]\rule{.8\textwidth}{.4pt}\end{center}

\begin{center}[6.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 10 April 1847.\end{center}
\noindent\hspace*{\parindent}. . . . . What has come to my knowledge through letters or public papers [about \textsc{Dase}] actually contains no evidence at all \textls[120]{of} \penalty0 \textls[120]{a} \penalty0 \textls[120]{quite} \penalty0 \textls[120]{extraordinary} \penalty0 \textls[120]{skill in calculation}. One must distinguish two things here: a remarkable memory for numbers and skill in calculation proper. These are really two qualities quite independent of each other, which can be combined, but are not always so. A person can have a very strong memory for numbers without being able to calculate well, as for example \textsc{Hirsch Dänemark}, and also another wandering Jew whose name I have forgotten. Conversely, someone can have a superior skill in calculation without an unusually strong memory for numbers. The latter Mr. \textsc{Dase} without doubt possesses to an eminent degree; but I confess that I can attach very little value to it. Skill in calculation can only be assessed by whether someone accomplishes \textls[120]{on} \penalty0 \textls[120]{the} \penalty0 \textls[120]{paper} as much as or more than others. Whether this is the case with Mr. \textsc{Dase} I do not know; but if, in order to multiply two numbers of 100 digits each by one another in his head, he needs \(8\,{}^{3}\!/\!_{4}\) hours, then this is after all a foolish waste of time, since a reasonably practised calculator would be able to accomplish the same on paper in \textls[120]{much} shorter time, in less than half the time. As proof of a stupendous memory for numbers --- but has anyone actually checked the \textls[120]{correctness} of his calculation? --- that performance is admittedly something extraordinary; but it could only become really interesting psychologically if one could form a fully adequate picture of what goes on in his mind in doing it. Mr. \textsc{Dase} will hardly be able to give us [the] explanation necessary for this, though I would be far
\tolerance=1000\emergencystretch=3em
\clearpage\SourceLeaf{49}\HistoricalHead{42}{L}{MISCELLANEOUS.}
\noindent from reproaching him for that. For in fact I have had many experiences with myself that remain puzzling even to me. One of them is the following. Sometimes, while I am walking a certain way on foot, I begin to count my steps in my head (incidentally, always walking in time, thus:
\begin{center}\begin{tabular}{@{}l@{\qquad\quad}l@{}}
one one one one one & one one one one one\\
two two two two two & \hspace*{6em}\&c.)
\end{tabular}\end{center}
\noindent So I count on up to a hundred and then begin again from 1. But all this I do, once it has been started, \textls[120]{unconsciously} of its own accord; I think of quite other things, attend carefully to all sorts of things that strike me --- only I must not \textls[120]{speak} in between --- and only after some time do I become aware again that I am still counting on in time, e.g.
\begin{center}nine\textbar and\textbar sev\textbar en\textbar ty\textbar\quad nine\textbar and\textbar sev\textbar en\textbar ty\end{center}
\noindent and always correctly, but naturally without knowing whether or how often I have passed through a hundred.

Something similar holds for counting seconds (only that here ten---ten are not combined, but one simply counts up to sixty); here too I can think of quite other things, observe, write, walk up and down --- only not \textls[120]{speak}! Moreover, if I am not mistaken, \textsc{Lalande} demanded this skill of every practical astronomer, even without excluding \textls[120]{speaking}. \textbf{Thus}, as I have said, I can \textls[120]{not} do it. Nor do I know anyone who can. I mention the matter here only because with me the counting can be entirely \textls[120]{unconscious}.

\bigskip\Needspace{13\baselineskip}
\begin{center}[7.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 16 April 1847.\end{center}
In Nro. 589 of the A[stronomische] N[achrichten] you cite the computation of \(\pi\), my dearest friend, as communicated to you by \textsc{Dase}. You therefore seem not to have known (what I myself also noticed only today, or, having perhaps forgotten it earlier, noticed \textls[120]{again}) that the result of \textsc{Dase}'s computation was already printed several years ago; just look it up,
\clearpage\SourceLeaf{50}\HistoricalHead{43}{R}{PRACTICE OF NUMERICAL CALCULATION.}\HistoricalFoot{}{6*}
\noindent if you please, in \textsc{Crelle}'s Journal 27, S. 198. Since, as is remarked there, he did not even cover his costs with his performances in Vienna either, my apprehension that it would go just the same way in Göttingen[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{Dase} intended to visit Göttingen in order to pay his respects to \textsc{Gauss} and to give a performance there, see the letter from \textsc{Schumacher} of 7 April 1847.]}\endgroup] seems thereby to receive confirmation. If here it is at least \textls[120]{very probable} that his expectation will not be fulfilled, a similar outcome with respect to his other aims[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{\textsc{Gauss} was to give his advice as to how \textsc{Dase} could »make large and really useful calculations«; letter from \textsc{Schumacher} of 13 April 1847.]}\endgroup] is, on the other hand, \textls[120]{certain}. I have turned it over this way and that, but I cannot point him to any work suited to his powers to which the qualifications mentioned in your letter could be attributed. Still much less one that could yield him any tangible result. For my own part I should indeed wish that the table of factors, which \textsc{Burckhardt}, as is well known, has supplied up to 3 million, were continued further. But

1) a particularly great skill in calculation is by no means required for this, and someone who possesses only very moderate skill will be able to do the work just as well, indeed almost just as quickly.

2) There actually already exists a M[anu]s[cri]pt, such a continuation up to 6 million, which Mspt. is at the Academy in Berlin; but it does not appear that the latter is inclined to spend the printing costs on it. Indeed one can count little on any appreciable number of buyers, still less on a fee for the one who carries out such a work.

I myself have carried out in my life very many and in part very large calculations, and have also at times made use of some outside help in them; but I could scarcely recall a single case in which the help of someone who had possessed \textls[120]{merely} mechanical skill in calculation --- however great this might have been --- could have been of any use to me.

\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent I myself shall hardly ever again take upon myself works in which I could give employment to mechanical calculators. . . . . . .
\clearpage\SourceLeaf{51}\HistoricalHead{44}{L}{MISCELLANEOUS.}
\begin{center}[7.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Zacharias Dase}.\end{center}
{\small\begin{center}\rule{.8\textwidth}{.4pt}\\[2pt]
From the \textls[120]{preface} to the \textit{Factoren-Tafeln \SourceUncertain{fur}{für} alle Zahlen der Siebenten Million von Zacharias Dase}, Hamburg 1862, \textsc{Perthes-Besser} \& \textsc{Mauke}.\\[-2pt]
\rule{.8\textwidth}{.4pt}\end{center}}
\noindent\hspace*{10em}My dear Mr. \textsc{Dase}\SourceUncertain{!}{'}\par
I have no hesitation, in accordance with your wish, in repeating here in writing what I explained to you orally about tables of factors.

The need to decompose given numbers into their factors, or to recognize the impossibility of decomposition, arises very frequently for anyone who has much to do with numerical calculations. With small numbers anyone who has some skill in calculating sees the answer to such a question at once, immediately; with larger ones with more or less trouble; but this trouble grows, as the numbers become larger, in an increasing ratio, so that even a very practised calculator may come to need hours, indeed whole days, for a single number, and with still larger numbers determination by special calculation must finally be regarded as quite impracticable. But if tables have been computed once and for all, they give the answer immediately, as far as they extend, whether the number be small or large. Recognizing this, people began long ago to publish such tables and to extend them more and more. The following dates must be regarded as the real epochs:

\par\noindent\hangindent=6.2em\hangafter=1\hspace*{3em}1658 Factor table in \textsc{Rahn}'s \textit{deutscher Algebra} up to 24000[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{Johann Heinrich Rahn}, \textit{Teutsche Algebra oder algebraische Rechenkunst usw.}, Zürich 1659.]}\endgroup].\par
\noindent\hangindent=6.2em\hangafter=1\hspace*{3em}1668 \textsc{Pell}'s table, extended up to 100000, in the English translation of this work[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{\textit{An Introduction to Algebra}, translated out of the High-Dutch into English by \textsc{Thomas Brancker}, augmented by D. P. [= Dr. \textsc{Pell}], London 1668.]}\endgroup].\par
\noindent\hangindent=6.2em\hangafter=1\hspace*{3em}1776 \textsc{Felkel}'s table up to 336\,000[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{\textsc{Anton Felkel}, \textit{Tafel aller einfachen Factoren der durch 2, 3, 5 nicht theilbaren Zahlen von 1 bis 10000\,000}. Part I. Containing the factors from 1 to 144\,000. Wien 1776 (also with a Latin title). The second part (reaching up to 336\,000) and the third part (reaching up to 408\,000) of \textsc{Felkel}'s table were indeed published, but in the year 1788 they were destroyed and made into cartridge paper; only very few copies exist; cf. further below in the text.]}\endgroup].
\clearpage\SourceLeaf{52}\HistoricalHead{45}{R}{PRACTICE OF NUMERICAL CALCULATION.}
1811 \textsc{Chernac's} table for the complete first million[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{L. \textsc{Chernac}, \textit{Cribum arithmeticum}, Daventriae 1811 (cf. \textsc{Gauss}'s Werke II, S. 181, 182).]}\endgroup].

1814 and 1816 \textsc{Burckhardt's} table for the second and third million[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{J. K. \textsc{Burckhardt}, \textit{Tables des Diviseurs pour tous les nombres du 1., 2. et 3. million.} Paris 1814—1817. Cf. \textsc{Gauss}'s Werke II, S. 183—186].}\endgroup].

These are, complete, the \textls[120]{original works} to date which, insofar as they have been \textls[120]{printed}, have become the common property of the public.

To list here those publications falling between these dates which are \textls[120]{not} original works would be superfluous\SourceUncertain{,}{.} especially since they are almost innumerable. They differ for the most part only in their various forms. Thus, e.g., \textsc{Pell's} table (which, in Germany at least, is exceedingly rare) has been reprinted many times, e.g., in \textsc{Lambert's} Supplements[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{J. H. \textsc{Lambert}, \textit{Zusätze zu den logarithmischen und trigonometrischen Tabellen u.\,s.\,w.}, Berlin 1770. A Latin translation of this by A. \textsc{Felkel} appeared under the title: J. H. \textsc{Lambert}, \textit{Supplementa tabularum logarithmicarum et trigonometricarum}, curante A. \textsc{Felkel}, Olisipone 1798.]}\endgroup], where in each case only the smallest factor is given, and in \textsc{Vega's} tables[\begingroup\GaussNewcommand{\thefootnote}{\textdagger)}\footnotemark\GaussNewcommand{\thefootnote}{[\textdagger)}\footnotetext{G. \textsc{Vega}, \textit{Tabulae logarithmico-trigonom.}, Leipzig 1797. For the rest, cf. the statements concerning factor tables in L. E. \textsc{Dickson}, \textit{History of the theory of numbers}, vol. I, Washington 1919, S. 347\,ff. and in the preface by F. \textsc{Rudio} to L. \textsc{Euler}, Opera omnia ser. \textit{I}, vol. 3, \textit{Comm. arithm. II}, Leipzig 1917, S.\,X\,ff.}\endgroup], where all the factors are given. On the latter circumstance an expert places absolutely no value at all, and regards the concentration into a much smaller space, which is possible when only the smallest factor is given, as a far more important advantage. \textsc{Chernac's} table gives all the factors; \textsc{Burckhardt} gives only the smallest in the two tables cited, and in 1817 he also supplied the first million afterwards in the same compact form.

Quite a number of original works that have not been published fall between those dates. They furnish proof of how many persons have felt the need for such tables, and that it is indeed difficult to bring computed tables, which always have only a moderate circle of buyers, to publication. Thus, e.g., \textsc{Obereit} had computed the table up to 500000 and placed it in \textsc{Lambert's} hands; \textsc{Rosenthal} one up to 750\,000, which was in \textsc{Kästner's} hands[\begingroup\GaussNewcommand{\thefootnote}{\textdagger\textdagger)}\footnotemark\GaussNewcommand{\thefootnote}{[\textdagger\textdagger)}\footnotetext{Cf. on this, in J. H. \textsc{Lambert}, \textit{Deutscher gelehrter Briefwechsel}, edited by \textsc{Joh. Bernoulli}, \textbf{5}, Berlin and Leipzig 1787, the letters of \textsc{Stamford}, \textsc{Rosenthal}, \textsc{Felkel} and \textsc{Hindenburg}.]}\endgroup]; \textsc{Felkel} had the table finished in manuscript up to 2 millions, and the
\clearpage\SourceLeaf{53}\HistoricalHead{46}{L}{VARIA.}
\noindent printing had advanced up to 408\,000, but was then halted, and the whole edition was destroyed except for a few copies of the part reaching up to 336\,000, of which the library here possesses one. What has become of those manuscripts (the \textsc{Felkel} manuscript was still in \textsc{Felkel}'s possession in 1798, when he was living in Lissabon) is unknown. \textsc{Burckhardt} himself declares that little time would be required to complete his own manuscript up to 6 millions, which, however, has not happened, since \textsc{Burckhardt} died in the 20s [1825]. \textsc{Felkel} had from the very beginning extended his plan to 10 millions, which even stands on the title of the work mentioned above (of 1776); in a later report from Lissabon there is even talk of 24\,600\,000, although one cannot recognize with certainty whether perhaps a zero too many has been set here through a misprint.

The most important work of this kind, however, is the manuscript which contains the 4th, 5th and 6th million (thus before 3000000 to 6000000) and which was handed over by Mr. \textsc{Crelle} several years ago to the Berlin Academy for safekeeping. It is thus protected against loss, and I do not doubt that sooner or later it will also be published[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Cf. on this also the following passage from the letter of \textsc{Gauss} to \textsc{Schumacher} of 25 January 1842 (Briefwechsel, Bd. IV, S. 54): »on the other hand I should very much wish that the factor table from 3\,000\,000 to 6\,000\,000, whose computation \textsc{Crelle} initiated and whose manuscript he has handed over to the Berlin Academy, be printed«. In fact this manuscript has not been printed.]}\endgroup].

In this confidence, then, what is next to be desired in my eyes is that the four millions from 6000000 to 10\,000\,000 also be worked out, naturally without prejudice to a still further continuation in the future, insofar as the strength for carrying it out is available. You yourself possess several of the qualities required for this in a special degree, an excellent skill and sureness in handling the arithmetical operations, and, as you have already proved in several cases, an indestructible perseverance and endurance\ \ Should you therefore, through the support of the wealthy citizens of your native city who are favorably disposed toward scientific endeavors, or in some other way, be enabled to undertake such a work, this could only be welcome to the friends of arithmetic.

In order, however, to reduce everything to its proper measure and not to arouse exaggerated expectations, I must not conceal the reverse side either.
\clearpage\SourceLeaf{54}\HistoricalHead{47}{R}{PRACTICE OF NUMERICAL CALCULATION.}
As regards the utility, it must not go unremarked that the need\SourceUncertain{,}{.} to determine the factors arises far less often with large numbers than with smaller ones. One thus needs the tables up to 100\,000 much more frequently than the following hundred thousands; likewise the first million much more frequently than the following 9, once they are all available. Against this, however, it must also be taken into consideration that if such a need does arise with a very large number, it becomes (as has already been remarked above) as good as impossible to satisfy it without tables\SourceUncertain{,}{.} whereas with smaller numbers one could, with some expenditure of time, still manage\SourceUncertain{,}{.} to get done without tables.

Secondly, I must declare most definitely that the sale of the tables will never suffice to cover the costs. A bookseller\SourceUncertain{,}{.} who takes them on for publication can certainly pay no fee; indeed, he will perhaps not even see the printing costs covered, and so some support will be needed on this side as well. One must hope that, insofar as private means do not suffice, one academy or another will lend a helping hand.

I also consider it important that, if you undertake the work, you arrange the manuscript from the outset exactly as it is afterwards to be printed without any alteration. Here I unreservedly consider the arrangement of \textsc{Burckhardt}'s table the best.

Finally, I also draw your attention to the fact that \textsc{Burckhardt}, in carrying out his work, applied several \textls[120]{very} important means of facilitation, without which the task would be \textls[120]{much} more laborious and time-consuming. You will find them mentioned in the preface of \textsc{Burckhardt}'s tables and perhaps somewhat more clearly in my notice of these tables, Göttingische Gelehrte Anzeigen 1814, S. 1758 [Werke II, S. 183, 184]. You will also find all sorts of remarks that may perhaps interest you in the Göttingische Gelehrte Anzeigen 1812, S. 477 [Werke II, S. 180, 181] and 1816 S. 1776 [Werke II, S. 184, 185], where notices of \textsc{Chernac}'s tables and of \textsc{Burckhardt}'s third million are given.

Göttingen, 7 December 1850.

\begin{flushright}Yours most devotedly\\
C. F. \textsc{Gauss}.\end{flushright}
\clearpage\SourceLeaf{55}\HistoricalHead{48}{L}{VARIA.}
\begin{center}REMARK.\end{center}

On \textsc{Gauss}'s statement (above, p. 45) that \textsc{Pell}'s table had been reprinted in \textsc{Lambert}'s \textit{Zusätze}, one should compare \textsc{Lambert}'s introduction, S. 3—7. \SourceUncertain{Incidentally}{Incidentally}, \textsc{Gauss} owned \textsc{Lambert}'s tables very early on; the copy of the \textit{Zusätze} in the \textsc{Gauss} Archive shows the name entered in his own hand

\begin{center}\rule{0.2\textwidth}{0.4pt}\\[2pt]{\Large\TextFraktur{K. Gau\ss.} 1793.}\\[-2pt]\rule{0.2\textwidth}{0.4pt}\end{center}

\noindent and still contains numerous handwritten notes by \textsc{Gauss}.

The following tables by \textsc{Dase} were published:

\begin{center}\adjustbox{max width=\linewidth}{\begin{tabular}{@{}r@{\ }l@{\ }l@{}}
I. & Factor table for all numbers of the & seventh million, 1862,\\
II. & \hspace*{6em}ditto & eighth million, 1863,\\
III. & \hspace*{6em}ditto & ninth million, completed by H. \textsc{Rosenberg}, 1865
\end{tabular}}\end{center}

\noindent all published by W. \textsc{Mauke}, Hamburg. A notice of these tables appears in the Astronomische Nachrichten, Bd. 57, 1862, Nr. 1345, Sp. 11, where it says: »These tables, computed on the advice and at the wish of \textsc{Gauss}, have the same arrangement as those of \textsc{Burckhardt} and follow on as a continuation of these and of the factor tables computed by \textsc{Crelle}, the latter of which, however, have not yet been published.«

\hfill\textsc{Schlesinger}.
\clearpage\endgroup

%% ---- begin parts/varia_10_variationsrechnung_056_059.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{56}\NoSourceHead\HistoricalFoot{XII.}{7}
\pdfbookmark[0]{10. Three Notes on the Calculus of Variations.}{en-div-varia_10_variationsrechnung_056_059-0}\hypertarget{en-div-varia_10_variationsrechnung_056_059-0}{}\zlabel{en-div-varia_10_variationsrechnung_056_059-0}\begin{center}{\large\textbf{10. Three Notes on the Calculus of Variations.}}\end{center}
\begin{center}[1.]\end{center}
\noindent\rule{\textwidth}{.4pt}
\begin{center}\small [From Handbuch 16, Bb, Dedicated to the Astronomical Sciences, November 1801, S. 107.]\end{center}
\noindent\rule{\textwidth}{.4pt}

\begin{center}\textls[120]{The homogeneous body of greatest attraction.}\end{center}
One easily \SourceUncertain{sees}{übersicht} that every particle on its surface must contribute an equally strong attraction. Hence the body arises by rotation of a curve whose equation
\[
\frac{\cos u}{rr}=\frac{1}{A^2}\,\mbox{[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup]}.
\]
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{In the manuscript the constant appearing to the right of the equals sign is denoted by \(A\); but if one wishes to remain in agreement with the following formulas for the mass and the attraction, one must make the change of notation introduced in the text.]}\endgroup
\begin{center}
\begin{tabular}{@{}r@{}l|c@{}l@{}}
\multicolumn{2}{@{}l|}{Hence, the dens[ity] being set \(=1\),} & \multicolumn{2}{l@{}}{\ for the sphere of radius \(r\)}\\
the mass of this body \(=\) & \(\dfrac{4\pi A^3}{15}\) & \(\dfrac{4\pi r^3}{3}\) & \\[1ex]
the attraction \(=\) & \(\dfrac{4\pi A}{5}\) & \(\dfrac{4\pi r}{3}\) & \ at the surface.
\end{tabular}
\end{center}
\noindent If, therefore, the masses are equal, then \(r=A\sqrt[3]{\tfrac{1}{5}}\), and the attractions are in the ratio \(3\sqrt[3]{5}:5\) or \(3:\sqrt[3]{25}=\sqrt[3]{\tfrac{27}{25}}:1=1{,}025985\)[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Cf. the statement in the \textit{Principia generalia theor. fig. fluid. etc.} 1829, Werke V, S. 31 footnote.]}\endgroup].

If one calls \(a\) the semi-major axis of a spheroid and \(a\cos\varphi\) the semi-minor one, then
\begin{align*}
\text{Attraction of the spheroid at the pole}&=\frac{4\pi a\cos\varphi^2}{\sin\varphi^3}(\mathrm{tg}\,\varphi-\varphi)\\
\text{Mass}&=\frac{4\pi}{3}a^3\cos\varphi.
\end{align*}
\noindent The radius \(r\) of the sphere which has the same mass thus becomes \(=a\sqrt[3]{\cos\varphi}\), and the attraction of the sphere \(=\tfrac{4}{3}a\pi\sqrt[3]{\cos\varphi}\). Hence, the latter attraction being \(=1\)
\clearpage\SourceLeaf{57}\HistoricalHead{50}{L}{MISCELLANEOUS.}
\noindent set, that of the spheroid becomes
\[
=\frac{3\cos\varphi^{\frac{5}{3}}}{\sin\varphi^3}\,(\mathrm{tg}\,\varphi-\varphi).
\]
\noindent This expression becomes a maximum when
\[
\varphi=\frac{9\,\mathrm{tg}\,\varphi+2\,\mathrm{tg}\,\varphi^3}{9+5\,\mathrm{tg}\,\varphi^2},\quad\text{hence for }\varphi=43^0\,59'\,2'',
\]
\noindent and that value itself
\[
=\frac{\mathrm{secans}\,\varphi^{\frac{4}{3}}}{1+\frac{5}{9}\,\mathrm{tg}\,\varphi^2}=1{,}02204.
\]
A similar investigation is said to have been carried out by Mr. \textsc{Playfair} in Vol. VI of the Transactions of the Royal Society of Edinburgh (1812) [S. 187 to 243], see the Göttinger Gel. Anz. for 1818, p. 860[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{The last paragraph appears to be a later addition, since the handwriting is different and the ink darker. The title of the paper presented by J. \textsc{Playfair} on 5 Jan. 1807 reads: \textit{Of the solids of greatest attraction, or those wich, among all the solids that have certain properties, attract with the greatest force in a given direction.}]}\endgroup].

\bigskip\Needspace{12\baselineskip}
\begin{center}[2.]\end{center}
\begin{center}\rule{12em}{0.4pt}\\[2pt]{\small [From Handbuch 21, Bf, S. 48.]}\\[-2pt]\rule{12em}{0.4pt}\end{center}
\begin{center}\textls[200]{On the calculus of variations.}\end{center}
It is required that
\[
\int n\,ds=\int n\surd(1+pp)\,dx
\]
\noindent become a minimum, where
\[
p=\frac{\partial y}{\partial x},\qquad ds=\surd(\partial x^2+\partial y^2).
\]
\noindent The variation of it is
\[
\begin{aligned}
&\int\Big\{\partial x\Big(\frac{\partial n}{\partial y}\Big)\surd(1+pp)\,\delta y+\frac{np}{\surd(1+pp)}\,\partial\delta y\Big\}=\int\Big\{\partial x\Big(\frac{\partial n}{\partial y}\Big)\frac{\delta y}{\cos\varphi}+n\sin\varphi\,\partial\delta y\Big\}\\
&\quad=n\sin\varphi\,.\,\delta y+\int\Big(\partial x\Big(\frac{\partial n}{\partial y}\Big)\frac{\delta y}{\cos\varphi}-n\cos\varphi\,.\,\partial\varphi\,.\,\delta y-\sin\varphi\,.\,\delta y\Big(\frac{\partial n}{\partial x}\Big)\partial x\\
&\hspace{14em}-\sin\varphi\,.\,\delta y\Big(\frac{\partial n}{\partial y}\Big)\partial y\Big)\\
&\quad=n\sin\varphi\,.\,\delta y+\int\partial x\,.\,\delta y\Big\{\Big(\frac{\partial n}{\partial y}\Big)\frac{1}{\cos\varphi}-n\cos\varphi\cdot\frac{\partial\varphi}{\partial x}-\sin\varphi\cdot\Big(\frac{\partial n}{\partial x}\Big)-\Big(\frac{\partial n}{\partial y}\Big)\frac{\sin\varphi^2}{\cos\varphi}\Big\}\\
&\quad=n\sin\varphi\,.\,\delta y+\int\partial x\,.\,\delta y\Big\{\Big(\frac{\partial n}{\partial y}\Big)\cos\varphi-\Big(\frac{\partial n}{\partial x}\Big)\sin\varphi-n\cos\varphi\cdot\frac{\partial\varphi}{\partial x}\Big\}
\end{aligned}
\]
\clearpage\SourceLeaf{58}\HistoricalHead{51}{R}{ON THE CALCULUS OF VARIATIONS.}\HistoricalFoot{}{7*}
\noindent The condition of the minimum therefore requires that
\[
\left(\frac{\partial n}{\partial y}\right)\cos\varphi-\left(\frac{\partial n}{\partial x}\right)\sin\varphi=n\cos\varphi\cdot\frac{\partial\varphi}{\partial x}=\frac{n\,\partial\varphi}{\partial s}
\]
\noindent hold.

\bigskip\Needspace{8\baselineskip}
\begin{center}[3.]\end{center}
\begin{center}\rule{8em}{.4pt}\\[.3ex]{\small [Single slip of paper].}\\[-.6ex]\rule{8em}{.4pt}\end{center}

\indent\textbf{Problem.}

\indent Between two given points a curved line is to be drawn\\
\hspace*{2\parindent}1) of given length \(=S\),\\
\hspace*{2\parindent}2) with given directions of the tangents at the initial and end points,\\
\hspace*{2\parindent}3) of such a nature that the integral
\[
\int_0^S\frac{ds}{\rho\rho}
\]
\noindent become a minimum.

\noindent\hspace*{4\parindent}\begin{tabular}{@{}r@{\ }l@{}}
\(\rho\) & here denotes the radius of curvature,\\
\(ds\) & an element of length.
\end{tabular}

\medskip
\indent\textbf{Solution.}

\indent We call

\noindent\hspace*{4\parindent}\begin{tabular}{@{}r@{\ }l@{}}
\(x,\ y\) & the coordinates of an arbitrary point of the curve\\
\(s\) & the length of the curve up to this point,\\
\(\varphi\) & the angle which the element \(ds\) makes with the axis of the \(x\).
\end{tabular}

\indent We thus have
\[
\rho=\frac{ds}{d\varphi},
\]
\[
\delta\int\frac{ds}{\rho\rho}=\delta\int\left(\frac{d\varphi}{ds}\right)^2ds=2\int\frac{d\varphi}{ds}\,d\delta\varphi=2\,\delta\varphi\,\frac{d\varphi}{ds}-2\int\delta\varphi\,\frac{dd\varphi}{ds^2}\,ds.
\]
\noindent Further,
\[
\begin{array}{r@{\;=\;}l@{\qquad}r@{\;=\;}l}
x & \int\cos\varphi\,.\,ds & \delta x & -\int\delta\varphi\sin\varphi\,.\,ds\\[1ex]
y & \int\sin\varphi\,.\,ds & \delta y & \phantom{-}\int\delta\varphi\cos\varphi\,.\,ds.
\end{array}
\]
\clearpage\SourceLeaf{59}\HistoricalHead{52}{L}{MISCELLANEOUS.}
From the prescribed conditions it thus follows easily that
\[
\frac{dd\varphi}{ds^2}+A\cos\varphi+B\sin\varphi=0
\]
\noindent must hold, where \(A\), \(B\) denote constants. By integration there also follows from this
\[
\frac{1}{\rho}=\frac{d\varphi}{ds}=-Ax-By-C.
\]
Here one can choose the arbitrary position of the abscissas so that \(A=0\), \(C=0\) and \(B\) positive. Hence
\[
\frac{1}{\rho}=\frac{d\varphi}{ds}=[-]\,By=\frac{\sin\varphi\,.\,d\varphi}{\sin\varphi\,.\,ds}=\frac{\sin\varphi\,.\,d\varphi}{dy}
\]
\noindent or
\[
\cos\varphi=\tfrac12Byy+\cos2\theta,
\]
\noindent where \(\cos2\theta\) is a constant. This equation shows that \(y\) may not exceed the limits
\[
\pm\sqrt{\frac{2-2\cos2\theta}{B}}=\pm\frac{2\sin\SourceUncertain{\theta}{0}}{\surd B}
\]
\noindent just as \(\varphi\) may not exceed the limits \(\pm2\theta\). We may therefore introduce a new variable \(u\) such that

\noindent\hspace*{2em}1)\hfill\(\sin\tfrac12\varphi=\cos u\,.\,\sin\theta.\)\hfill\null

\noindent This gives

\noindent\hspace*{2em}2)\hfill\(\displaystyle y=\frac{2}{\sqrt{B}}\sin\SourceUncertain{\theta}{0}\,.\,\sin u\)\hfill\null
\[
ds=[-]\,\frac{d\varphi}{2\surd B\sin\SourceUncertain{\theta}{0}\,.\,\sin u}=\frac{du}{\surd B\cos\frac12\varphi}=\frac{du}{\sqrt{B}\,\surd(1-\sin\theta^2\cos u^2)}
\]
\[
dx=\cos\varphi\,.\,ds=\frac{(1-2\cos u^2\sin\theta^2)\,du}{\sqrt{B}\,\surd(1-\sin\theta^2\cos u^2)}.
\]

\bigskip
\begin{center}REMARK.\end{center}
{\small
The three notes printed above probably date from the time around 1825. \textsc{Gauss} probably made the addition to [1.] relating to \textsc{Playfair} when he wrote the \textit{Principia generalia}; for the footnote Werke V, S. 31 cited above on S. 49 begins with the word »Constat«, which can only refer to \textsc{Playfair}'s work.

A detailed analysis of the three notes printed above is given by O. \textsc{Bolza} in the essay \textit{Gauss und die Variationsrechnung}, Werke X, 2, Essay 5, Part IV, S. 84 ff.

\hfill\textsc{Schlesinger}.\par}

\begin{center}\rule{.3\textwidth}{.4pt}\end{center}
\clearpage\endgroup

%% ---- begin parts/varia_11_vieleck_060_061a.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{60}\NoSourceHead
\pdfbookmark[0]{11. Area of a polygon of n sides.}{en-div-varia_11_vieleck_060_061a-0}\hypertarget{en-div-varia_11_vieleck_060_061a-0}{}\zlabel{en-div-varia_11_vieleck_060_061a-0}\begin{center}\textbf{11.\quad Area of a polygon of \textit{n} sides}\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup.\end{center}
\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotetext{Supplement to the \textit{Additions} to \textsc{Schumacher}'s translation of the \textit{Geometrie der Stellung} by \textsc{Carnot}, Altona 1810, printed in Volume IV of the Werke, S. 393 ff.}\endgroup

\noindent[Part II, S. 362.]

\{\textls[120]{Editor's note}.

According to a beautiful theorem of Professor \textsc{Gauss}, the area of a polygon of \(n\) sides, the coordinates of the vertices, counted in order in one direction, being:
\[
x,\ y;\ \ x',\ y';\ \ \ldots;\ \ x^{(n-1)},\ y^{(n-1)}
\]
\noindent is
\[
=\ {}^{1}\!/\!_{2}\,[x(y'-y^{(n-1)})+x'(y''-y)+x''(y'''-y')+\cdots+x^{(n-1)}(y-y^{(n-2)})],
\]
\noindent on which He himself will perhaps, on another occasion, present us with a more complete treatise.\}

\bigskip
\begin{center}REMARKS.\end{center}

Compare with this the remark which \textsc{Gauss} makes in the letter to \textsc{Olbers} of 30 October 1825, printed in Werke VIII, S. 398, and which begins with the words: »I could also have named the theory of the area of figures in general, which I have likewise considered for 30 and more years from a point of view that I had until now held to be new. This last, however, is in part an error: in fact I only recently became acquainted with a treatise by \textsc{Meister} (in my opinion a mind of great genius) in the first volume of the \textit{Novi Commentarii Gotting}., in which the matter is considered in almost exactly the same way and very beautifully developed«. The treatise referred to here bears the title: \textit{Generalia de genesi figurarum planarum et inde pendentibus earum affectionibus}, Novi Commentarii Soc. Reg. Scient. Gotting., t. I. ad a. 1769 et 1770, 1771, S. 144—180, its author, A. L. F. \textsc{Meister} (1724—1788), was full professor of philosophy at Göttingen. Figure 27, VIII of \textsc{Meister}'s treatise shows a striking agreement with the one reproduced in Werke Volume X, 1, S. 142 in Nr. [8] of the \textit{Exercitationes Mathematicae}\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{Star-shaped pentagon, so-called pentagram.}\endgroup; moreover, \textsc{Meister} says in the text S. 164 that the number of distinct polygons of \textit{N} sides is equal to the number of representations of \textit{N} as a sum of two coprime numbers, and this gives exactly the number given by \textsc{Gauss} loc. cit. in the
\clearpage\SourceLeaf{61}\HistoricalHead{54}{L}{VARIA.}
\noindent\textit{Answer} to the question: How many different forms can a polygon have?\SourceUncertain{.}{(} \({}^{1}\!/_{2}\,\varphi(N)\)). Since the \textit{Exercitationes} date from the year 1796, the indication of time given by \textsc{Gauss} in the letter to \textsc{Olbers} (for 30 and more years) is thereby very well confirmed, a new proof of how extraordinarily reliable such indications of time made by \textsc{Gauss} are, since he was accustomed to make such statements not from memory alone but, as here too, on the basis of written notes. --- That \textsc{Gauss} calls \textsc{Meister} a »mind of genius« recalls the remark about \textsc{Johann Bolyai} (see Werke Volume VIII, S. 220), »I consider this young geometer v. \textsc{Bolyai} a genius of the first magnitude«.

The formula given by \textsc{Gauss} for the area of a polygon agrees with the one established by \textsc{Jacobi} (\textsc{Jacobi}'s Werke, Bd. VII, S. 40). It holds generally, also for nonconvex polygons. Cf. P. \textsc{Stäckel}, \textit{Gauss als Geometer}, Nr. 24, Werke X 2, Abh. 4, S. 75.

\begin{flushright}\textsc{Schlesinger}.\end{flushright}

\bigskip\bigskip
\clearpage\endgroup

%% ---- begin parts/varia_12_geometrische_aufgabe_061b_063.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{en-native-61b}{}\HistoricalHead{54}{L}{MISCELLANEOUS.}
\pdfbookmark[0]{12. Geometrical Problem.}{en-div-varia_12_geometrische_aufgabe_061b_063-0}\hypertarget{en-div-varia_12_geometrische_aufgabe_061b_063-0}{}\zlabel{en-div-varia_12_geometrische_aufgabe_061b_063-0}\begin{center}{\Large\bfseries 12.\quad Geometrical Problem.}\end{center}
\begin{center}\rule{.8\textwidth}{.4pt}\\[2pt]
{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} V, Altona 1863, S. 375---376.]}\\[-2pt]
\rule{.8\textwidth}{.4pt}\end{center}

\begin{center}[1.]\end{center}
\begin{center}\textsc{Schumacher} to \textsc{Gauss}.\quad Altona, 1847. October 17.\end{center}

\indent\{.\ .\ .\ .\ .\ .\ Yesterday evening I happened to be reading in \textsc{Kästner}'s reports on mathematical books, which he calls \textit{Geschichte der Mathematik}, and found in Th. 3, p. 294 a problem cited of 3 marksmen who stand respectively 50, 66 and 104 feet from one another, and all equally far from the bird pole, namely 65 feet[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{A. G. \textsc{Kaestner}, \textit{Geschichte der Mathematik}, volume 3, Göttingen 1799; on S. 293 ff. there is a discussion of the \textit{Tractatus geometricus etc.} by Mr. \textsc{Sybrand Hanss}\,.\,.\,. transferred into High German by \textsc{Sebastianum Curtium}, Amsterdam 1617, from which the marksmen problem is reproduced.]}\endgroup]. Out of curiosity I recalculated it, and the radius of the circle circumscribed about a rectilinear triangle whose sides are 50, 66 and 104 feet is indeed 65 feet. \textsc{Kästner} thinks it is a not entirely easy problem to determine the sides of a rectilinear triangle in integers in such a way that the radius of the circumscribed triangle is also expressed in integers.\ .\ .\ .\}
\clearpage\SourceLeaf{62}\HistoricalHead{55}{R}{GEOMETRICAL PROBLEM.}
\begin{center}[2.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 21 October 1847.\end{center}
\textsc{Diophant} would certainly have been able to solve the arithmetical problem quite well, since it requires no deeper insights at all, but only a certain dexterity. My judgment of \textsc{Diophant}'s merits you can read in the preface of the \textit{Disquisitiones Arithmeticae} [Werke I, S. 5, 6] (somewhat between the lines). I would not be surprised if the problem already occurred in \textsc{Diophant}'s work, but I have neither the time --- nor the inclination --- to go through it for that purpose. I would rather send you a \textls[120]{general} solution. This can be given in various forms, including some which, looked at more closely, are to be preferred even to the following one in elegance; but I would nevertheless rather set down this one, partly becau[se] the difference is altogether quite insignificant, partly because the advantage of a somewhat different form could only be brought to light by some explanatory developments.

Let \(a\), \(b\), \(f\), \(g\) be any four positive integers; if one then makes a triangle whose sides
\begin{center}
\begin{tabular}{@{}r@{\qquad}c@{}}
1) & \(4abfg(aa+bb)\)\\[4pt]
2) & \(4ab(f+g)(aaf-bbg)\)\quad or\quad \(4ab(f+g)(bbg-aaf)\),
\end{tabular}
\end{center}
\noindent according as\hfill\(aaf\gtrless bbg,\)\hfill\null
\begin{center}
\begin{tabular}{@{}r@{\qquad}c@{}}
3) & \(4ab(aaff+bbgg)\)
\end{tabular}
\end{center}
\noindent are, then the radius of the circle described about the triangle is
\begin{center}
\begin{tabular}{@{}r@{\qquad}c@{}}
4) & \((aa+bb)(aaff+bbgg).\)
\end{tabular}
\end{center}
\noindent The numbers 1), 2), 3), 4) are evidently integers; if they have a common divisor, it is permitted to divide all four by it.

There is no solution that would not be contained in this rule. \textsc{Curtius}' numbers [50, 66, 104; 65] you obtain [by] setting \(a=1\), \(b=2\), \(f=10\), \(g=1\), and dividing by the comm[on] divisor 8. Another solution for the same radius 65 results if you set \(a=2\), \(b=1\), \(f=1\), \(g=3\), from which the sides of the triangle 120, 32[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{Gauss} has 112, cf. the \textit{Remark} following below.]}\endgroup], 104.
\clearpage\SourceLeaf{63}\HistoricalHead{56}{L}{MISCELLANEOUS.}
\noindent It is probably superfluous to remark that one always chooses \(a\), \(b\), \(f\), \(g\) such that \(a\) has no divisor in common with \(b\), and \(f\) none with \(g\), because otherwise the square of such a comm[on] divisor would appear of itself as a common divisor of all 4 numbers. Moreover, the problem is something \textls[120]{quite elementary}.

One may also add that \(a\), \(b\), \(f\), \(g\) must not be chosen such that \(aaf=bbg\). The formulas then give two sides equal to each other and the third \(=0\). In other words, a triangle of whose three vertices two coincide. About such a triangle infinitely many circles can be described, or in other words, the radius is indeterminate. Out of all these infinitely many the formula gives one definite one. It is the one which is approached infinitely closely if one takes one of the four quantities \(a\), \(b\), \(f\), \(g\) as variable and (if, e.g., \(g\) is chosen as such) assumes it to approach infinitely closely the value \(\frac{aaf}{bb}\).

\bigskip\bigskip
\begin{center}REMARK.\end{center}
{\small
On \textsc{Schumacher}'s letter of 17 Oct. 1847 \textsc{Gauss} recorded not only the formulas 1) to 4) given in the letter printed above, with the corresponding values which, after suppression of the common divisor 8, give the numbers of \textsc{Curtius}, but also a second system of formulas with corresponding values yielding the numbers of \textsc{Curtius}, namely:
\[
[\mathrm{II}]\qquad\left\{\begin{array}{l}
4fg(aa+bb)\\
4(bf+ag)(af-bg)\\
4ab(ff+gg)\\
(aa+bb)(ff+gg)
\end{array}\right.\qquad
\begin{array}{l}
a=1,\ b=2\\
f=5,\ g=1
\end{array}\qquad\text{Divisor 2.}
\]
\noindent The second solution mentioned in the letter, which belongs to the radius 65, was also noted there by \textsc{Gauss}, with the incorrect side numbers 104, 112 [instead of 32], 120. This oversight of \textsc{Gauss}'s was already pointed out by W. \textsc{Schrader} in the 45th part of \textsc{Grunert}'s Archiv der Math. und Phys. (1866), S. 226. In the same place \textsc{Schrader} (S. 224 ff.) gives a derivation of \textsc{Gauss}'s formulas 1) to 4) and adds on his own account still other systems of solutions, one of which (S. 228) agrees with \textsc{Gauss}'s system of formulas [II] reproduced above from the manuscript. This very system is also found loc. cit., S. 222, in a note by H. \textsc{Gretschel}. For \textsc{Grunert} had reprinted in the 44th part of his Archiv (1865), S. 504 ff., the letters reproduced above, which had appeared shortly before in the \textsc{Gauss-Schumacher} correspondence, and had attached to them the request to verify \textsc{Gauss}'s formulas. Part 45 of the Archiv contains on pages 220—231 the solutions of five different authors, among them the two named above. For further literature on the problem cf. L. E. \textsc{Dickson}, \textit{History of the Theory of Numbers}, vol. II, 1920, S. 191, 195, 200, 211.

\hfill\textsc{Schlesinger}.\par
}
\begin{center}\rule{4cm}{0.4pt}\end{center}
\clearpage\endgroup

%% ---- begin parts/varia_13_metaphysik_064_068.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{64}\NoSourceHead\HistoricalFoot{XII.}{8}
\pdfbookmark[0]{13. On the Metaphysics of Mathematics.}{en-div-varia_13_metaphysik_064_068-0}\hypertarget{en-div-varia_13_metaphysik_064_068-0}{}\zlabel{en-div-varia_13_metaphysik_064_068-0}\begin{center}{\large\bfseries 13.\ On the Metaphysics of Mathematics.}\end{center}
\begin{center}\rule{.33\textwidth}{.4pt}\\[2pt]{\small\bfseries [From Varia (M), capsule 46, b.]}\\[-4pt]\rule{.33\textwidth}{.4pt}\end{center}

1. The object of mathematics is all extensive quantities (those in which parts can be conceived); intensive quantities (all quantities that are not extensive) only insofar as they depend on extensive ones. To the former kind of quantities belong: space, or the geometric quantities, which comprise lines, surfaces, solids and angles; time; number: to the latter: velocity, density, hardness, height and depth of tones, strength of tones and of light, probability etc.

2. \textls[120]{One} quantity by itself cannot yet become the object of a scientific investigation: mathematics considers quantities only in relation to one another. The relation of quantities to one another which they have only insofar as they are quantities one may call arithmetic relation: with geometric quantities there also takes place a relation with respect to position, and this one may call geometric relation. It is clear that geometric quantities can also have arithmetic relations to one another.

3. Now mathematics properly teaches general truths which concern the relations of quantities, and the purpose of this is that quantities \textls[120]{which bear to known quantities} or \textls[120]{to which known quantities bear} known relations be \textls[120]{represented}, i.e. that a conception of them be made possible. But now we can have a conception of a quantity in a twofold way, either through immediate intuition (an immediate conception), or through comparison with other quantities given through immediate intuition (mediate conception). The duty of the mathematician is accordingly either actually to represent the sought quantity (geometric representation or construction), or to state the manner
\clearpage\SourceLeaf{65}\HistoricalHead{58}{L}{VARIA.}
\noindent in which one arrives from the conception of an immediately given quantity at the conception of the sought quantity \SourceUncertain{(}{[}arithmetic representation\SourceUncertain{)}{]}. This latter takes place, namely, by means of \textls[120]{numbers}, which indicate how many times one must conceive the immediately given quantity as repeated\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Sometimes also how many times one must conceive a part of it as repeated, which then gives the concept of the fractional number.}\endgroup, in order to obtain a conception of the sought quantity. That quantity is here called the \textls[120]{unit} and the procedure itself \textls[120]{measuring}.

4. These different relations of quantities and the different modes of representation of quantities are the foundation of the two principal disciplines of mathematics. Arithmetic considers quantities in arithmetic relations and represents them arithmetically; geometry considers quantities in geometric relations and represents them geometrically. To represent geometrically quantities that have arithmetic relations, which was so customary among the ancients, is no longer so at present; otherwise one would have to regard this as a part of geometry. On the contrary, one applies the arithmetic mode of representation extremely often to quantities in geometric relations, f[or] e[xample] in trigonometry, also in the theory of curved lines, which are regarded as geometric disciplines. That the moderns give the arithmetic mode of representation such great preference over the geometric does not happen without reason, especially since our method of \textls[120]{counting} (by the decimal system) is so infinitely easier than that of the ancients.

5. Since among the arithmetic relations of quantities to one another a great diversity can occur, the parts of the arithmetic sciences are also of very different nature. Most important is the circumstance whether in this relation the concept of the infinite must be presupposed or not; the first case belongs to the calculus of the infinite or higher mathematics, the latter to common or lower mathematics. The further subdivisions which can be derived from the preceding concepts I pass over.

6. In arithmetic one accordingly determines all quantities by stating how many times one must repeat or put together a known quantity (the unit) or an aliquot part of it in order to obtain a
\clearpage\SourceLeaf{66}\HistoricalHead{59}{R}{ON THE METAPHYSICS OF MATHEMATICS.}\HistoricalFoot{}{8\,*}
\noindent quantity equal to it, i.e. one expresses them by a number, and thereby the proper object of arithmetic becomes \textls[120]{number}. In order, however, that it become possible here to abstract from the meaning of the unit, there must be means of reducing quantities that are determined by different units to a single One: this problem will be solved in what follows.

7. Since the proper object of mathematics is the relations of quantities\SourceUncertain{,}{.} we have to make ourselves acquainted with the most important of these relations, and especially with those which on account of their simplicity are regarded as the elements of the others\SourceUncertain{,}{.} although properly even here the former (addition and subtraction) underlie the remaining ones (multiplic[ation] and division)\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Although, moreover, the following truths hold no less for fractions than for integers, they will nevertheless be able to be proved here only for integers, just as the definitions too will in part require a small modification in what follows in order to fit fractions as well.}\endgroup.

8. The simplest relation among quantities is indisputably that between the \textls[120]{whole} and its \textls[120]{parts}, which is already an immediate consequence of the concept of extensive quantity. The principal theorem of this relation, which one can regard as a \textls[120]{principle}, is that »\textls[120]{the parts united in any order, provided only that none is passed over, are equal to the whole}«. How to find the whole from the parts is taught by the first kind of calculation (species), \textls[120]{addition}; how one finds the other part from the whole and one part is shown in the second k. of c., subtraction. In relation to addition the parts are called the \textls[120]{summing quantities}, the whole the \textls[120]{sum} or the \textls[120]{aggregate}; in relation to \textls[120]{subtraction} the whole is called the \textls[120]{major} or \textls[120]{minuend}, the known part the \textls[120]{minor}, the sought one the \textls[120]{difference} or the \textls[120]{remainder}. It is clear that minor and difference must be interchangeable with each other.

9. Next to the relation between the whole and its parts, one has to note the relation of the simple and the multiple, which likewise gives two kinds of calculation. In this relation we have to attend to three quantities: the simple, the multiple and the number which indicates
\clearpage\SourceLeaf{67}\HistoricalHead{60}{L}{VARIA.}
\noindent what kind of multiple it is. To find the second from the first and the last is taught by multiplication, the last from the first two by division: in relation to multiplication the simple is called the \textls[120]{multiplicand}, the number which determines the kind of the multiple the \textls[120]{multiplier}, both the \textls[120]{factors}, the multiple the \textls[120]{product}. In relation to division the simple is called the divisor, the number which determines the kind of the multiple the \textls[120]{quotient}, and the multiple the dividend.

\textbf{10.} The principal truths which concern multiplication are the following:

1) The multiplier multiplied by the multiplicand gives exactly the same product as the multiplication of the latter by the former gives, or the factors can be interchanged; \(a\,.\,b=b\,.\,a\).

2) If the \SourceUncertain{multiplier}{Mulciplikator} is a product, then instead of m-plying the M-cand by the M-ier one can multiply the M-cand by the one factor of the M-ier and the product arising from this by the second factor; \((a\,.\,b)\,.\,c=a\,.\,(b\,.\,c)\).

3) A product of several factors remains unchanged, in whatever order one takes these factors;
\[
a\,.\,b\,.\,c\,.\,d=a\,.\,d\,.\,c\,.\,b=c\,.\,b\,.\,a\,.\,d\quad\text{\&cc.}
\]

4) It is immaterial whether one m-plies the M-cand all at once or its parts individually by the M-ier and adds the products arising from this: \((a+b)\,.\,c=ac+bc\).

5) It is immaterial whether one m-plies the M-cand by the M-ier all at once or by its parts individually, and unites the products;
\[
a(b+c)=ab+ac.
\]

\textbf{11.} Division teaches how to find, from the multiple and the simple, the quantity which determines the kind of the multiple. Here, therefore, three quantities stand in entirely the same relation to one another as in multiplication, and what is proved of them there must also hold here, except that one here uses the names customary in this kind of calculation instead of those usual in multiplication. When it is proved there that multipl-ier and M-cand can be interchanged (i.e. that the simple can be regarded as a determining quantity of the multiple and the det[ermining] quantity of the multiple
\clearpage\SourceLeaf{68}\HistoricalHead{61}{R}{ON THE METAPHYSICS OF MATHEMATICS.}
\noindent can be regarded as the simple) then this means here as much as: quotient and divisor can be interchanged; and consequently, if the quotient and dividend are given, one finds the divisor by entirely the same operation as if the divisor and the dividend were given. Hence one sees that, although three combinations are possible, nevertheless only two kinds of calculation arise.

\bigskip\bigskip
\begin{center}REMARK.\end{center}

{\small \textsc{Sartorius von Waltershausen} remarks in his work \textit{Gauss zum Gedächtniss} (1856, S. 80, cf. also Werke VIII, page 267) that \textsc{Gauss}, at an earlier time, when he still had to think of appearing somewhere as a teacher of mathematics, had worked out for himself a paper in which he developed the beginnings of mathematics philosophically. This paper contains (cf. also the remark of P.~\textsc{Stäckel}, Werke VIII, S. 268) the note printed above, which one would therefore have to date to a quite early time, perhaps the first years of the XIXth century\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\footnotetext{On S. 98 of the cited work \textsc{Sartorius von Waltershausen} reproduces an oral statement of \textsc{Gauss} in which express reference is made to the first sentence of our note (»The object of mathematics is all extensive quantities etc.«, see above S. 50).}\endgroup. In the record printed in Werke X 1, S. 396, which dates from the years 1825—26, we find in a certain sense a continuation of the thoughts that are developed in the preceding older note, and this shows the admissibility of the chosen heading. — For metaphysics, with \textsc{Gauss} and in \textsc{Gauss}'s time generally, does not mean, say, the doctrine of the supersensible, but the inner essence, the core of a subject, in the sense in which \textsc{Goethe} means it when he has Faust say »that I may know what holds the world together in its inmost core«. Thus the mathematicians of the XVIIIth century understand by the metaphysics of a proof the fundamental idea from which the proof is drawn, and similarly \textsc{Gauss} too speaks, e.g. in the letter to \textsc{Bessel} of 28. Febr. 1839 \SourceUncertain{(}{}\textit{Briefwechsel} Nr. 176, S. 523), of the metaphysics applied in the \textit{Theoria Motus} for the method of least squares, in the letter to \textsc{Hansen} printed above (Nr. 1) of the metaphysics of the doctrine of space and that of negative and complex quantities, in the letter to \textsc{Drobisch} (Werke X 1, S. 101) of the metaphysics of mathematics, in that to \textsc{Grassmann} (ibid. S. 436), as also in the \textit{notice} (Werke II, S. 175\SourceUncertain{)}{}, of the metaphysics of complex or imaginary quantities, etc. One will therefore come closest to what \textsc{Gauss} has in view when he treats of the »metaphysics« of mathematics or of individual mathematical disciplines if one places beside it the modern word »research on foundations«, even if not always in the sense of axiomatics.\par}

\begin{flushright}\small\textsc{Schlesinger}.\end{flushright}
\clearpage\endgroup

%% ---- begin parts/varia_14_philosophen_069_070.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{69}\HistoricalHead{62}{L}{MISCELLANEOUS.}
\vspace*{3\baselineskip}
\pdfbookmark[0]{14. On Philosophers. Center of Gravity of a Body.}{en-div-varia_14_philosophen_069_070-0}\hypertarget{en-div-varia_14_philosophen_069_070-0}{}\zlabel{en-div-varia_14_philosophen_069_070-0}\begin{center}\large\textbf{14. On Philosophers.\quad Center of Gravity of a Body.}\end{center}
\begin{center}\rule{.7\textwidth}{.3pt}\\[2pt]\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} IV, Altona 1862, S. 332 ff.]\\[-2pt]\rule{.7\textwidth}{.3pt}\end{center}

\begin{center}[1.]\end{center}
\begin{center}\textsc{Schumacher} to \textsc{Gauss}.\quad Altona, 29 October 1844.\end{center}
\{I recently looked into \textsc{Wolf}'s \textit{Anfangsgründe der Mathem. Wiss.}[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{Christian Freiherr v. Wolf}, \textit{Anfangsgründe aller Mathematischen Wissenschaften}, 4 volumes, Halle 1710 and numerous later editions.]}\endgroup] . . . .; and found to my astonishment a carelessness and confusion of concepts in many definitions which one should hardly expect of a philosopher by profession. E.g. Anfangsgründe der Mechanik, 17th definition:
\begin{quote}\noindent 34. The center of gravity (centrum gravitatis) is that \textls[120]{point} through which \textls[120]{the body} is divided into two equally heavy[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{\textsc{Wolf} has »equally weighty«.]}\endgroup] parts.\end{quote}
\noindent A body can therefore be divided into two parts by a point. It is no misprint, for there follows immediately:
\begin{quote}\noindent 35. The c[enter] of magnitude (centrum magnitudinis) is that through which \textls[120]{the body} is divided into two equally large parts.\}\end{quote}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .

\bigskip\Needspace{13\baselineskip}
\begin{center}[2.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 1 November 1844.\end{center}
\noindent\hspace*{\parindent}. . . . That you should not expect confusions in concepts and definitions of a philosopher by profession almost surprises me. Nowhere are such things more at home than with philosophers who are not mathematicians, and \textsc{Wolf} was no mathematician, even if he did produce cheap compendia. Just look around among the present-day philosophers, at
\clearpage\SourceLeaf{70}\HistoricalHead{63}{R}{ON PHILOSOPHERS. CENTER OF GRAVITY.}
\noindent\textsc{Schelling}, \textsc{Hegel}, \textsc{Nees von Esenbeck} and consorts: does your hair not stand on end at their definitions? Read in the history of ancient philosophy what definitions the men of the day of that time, \textsc{Plato} and others (\textsc{Aristoteles} I will except), gave. But even with \textsc{Kant} things are often not much better; his distinction between analytic and synthetic propositions is in my opinion one that either amounts merely to a triviality or is false. What, incidentally, \textsc{Wolf} \textls[120]{meant} to say seems to me to be: »In every body there is\SourceUncertain{,}{.} as can be shown, one and only One point which has the property that every plane laid through it separates the body into two pieces (or, if the expression be pardoned, halves) which« — not, as \textsc{Wolf} says, are equally heavy, but — »have equal moments with respect to this plane: this point is called the center of gravity«. — A point which, understood in a similar way, would divide a body into two equally large halves does not exist in general, but only in special cases, unless one were to understand, instead of equally large halves, spaces of equal moment, in which case [the] center of magnitude would be the center of gravity of a body filling the space homogeneously. . . . . . .

\bigskip\bigskip
\begin{center}REMARK.\end{center}
{\small Statements of \textsc{Gauss} about philosophers are found only sparsely. Apart from a passage in the letter to \textsc{Drobisch} of 14 Aug. 1834 (Werke X 1, S. 106), most of them refer to \textsc{Kant}'s doctrine of space (thus \textit{Notice}, 1816, Werke VIII, S. 172; \textit{Notice}, 1831, Werke II, S. 177 footnote; letter to W. \textsc{Bolyai} of 6 March 1832, Werke VIII, S. 224; letter to \textsc{Schumacher} of 8 Feb. 1846, Werke VIII, S. 247), whereas the passage of a letter reproduced above takes a position on \textsc{Kant}'s doctrine of analytic and synthetic judgments. According to an orally transmitted remark of the Jena botanist \textsc{Schleiden} (see A. \textsc{Galle}, \textit{Das Weltall}, 24, 1925, S. 230), \textsc{Gauss} is said to have occupied himself thoroughly with writings of \textsc{Kant}.\par
\begin{flushright}\textsc{Schlesinger}.\end{flushright}}
\clearpage\endgroup

\GaussFitTablestrue%% the edition's file hook (FitTables)
%% ---- begin parts/varia_15_ulughbe_071_075.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{71}\HistoricalHead{64}{L}{VARIA.}

\vspace*{2\baselineskip}
\pdfbookmark[0]{15. Equation of the center according to Ulughbe in thirds of time.}{en-div-varia_15_ulughbe_071_075-0}\hypertarget{en-div-varia_15_ulughbe_071_075-0}{}\zlabel{en-div-varia_15_ulughbe_071_075-0}\begin{center}{\large\textbf{15.\quad Equation of the center according to Ulughbe in thirds of time.}}\end{center}

\begin{center}\([=]\ 4\cdot\frac{36525}{36625}\,\mathrm{Arc}\sin e\sin\mathrm{Anom}[\mathrm{alie}]\)\end{center}

\noindent\(e=0{,}0237037\)\hfill\(\log e\,[=]\,8{,}5276776\)\hfill Aphelion \([=]\ 93^0\,0'\,18''\)

\medskip
\begin{center}
\begin{tabular}{r|r|l@{\;}r|r|r|l@{\;}r}
\hline\hline
\multicolumn{1}{c|}{\([A]\)} & \multicolumn{1}{c|}{[\(Z\) according to} & \multicolumn{2}{c|}{[\(\mu\)} & \multicolumn{1}{c|}{[\(A-\alpha\)} & \multicolumn{1}{c|}{[\(Z\)} & \multicolumn{2}{c}{\(\Delta Z\)} \\
 & \multicolumn{1}{c|}{\textsc{Ulugh Beigh}]} & \multicolumn{2}{c|}{according to \textsc{Gauss}]} & \multicolumn{1}{c|}{according to \textsc{Gauss}]} & \multicolumn{1}{c|}{according to \textsc{Gauss}]} & \multicolumn{2}{c}{G. minus U. B.} \\
\multicolumn{1}{c|}{[1]} & \multicolumn{1}{c|}{[2]} & \multicolumn{2}{c|}{[3]} & \multicolumn{1}{c|}{[4]} & \multicolumn{1}{c|}{[5]} & \multicolumn{2}{c}{[6]} \\
\hline\hline
\(0^0\) & \(27414'''\) & \(+\) & 27698\(\overset{\prime\prime\prime}{,}\)78\rlap{[*)]} & \textit{0} & 27415\(\overset{\prime\prime\prime}{,}\)22 & \(+\) & 1\(\overset{\prime\prime\prime}{,}\)22 \\
10 & 39286 & & 27530,34 & \(+\)\,\textit{11703,44} & 39287,10 & \(+\) & 1,10 \\
20 & 50740 & & 26525,18 & \textit{22151,39} & 50740,21 & \(+\) & 0,21 \\
30 & 60575 & & 2\SourceUncertain{4}{1}713,87 & \textit{30174,66} & 60574,79 & \(-\) & 0,21 \\
40 & 67752 & & 22151,59 & \textit{34789,38} & 67751,79 & \(-\) & 0,21 \\
\end{tabular}
\end{center}

\begin{center}[Constant added to \(Z\) according to \textsc{Gauss} \(=\) 55114\('''\).]\end{center}

\noindent\rule{.3\textwidth}{.4pt}

[*) The number contains a small computational error; it should be: 27698,72.]

\noindent[**)\quad »\quad »\quad »\quad »\quad »\quad »\quad »\quad »\quad »\ : 89622,10.]
\clearpage\SourceLeaf{72}\HistoricalHead{65}{R}{EQUATION OF THE CENTER ACCORDING TO ULUGH BEIGH.}\HistoricalFoot{XII.}{9}
The computed values still contain errors
\[
+0\overset{\prime\prime\prime}{,}278\sin 2A+0\overset{\prime\prime\prime}{,}108-0\overset{\prime\prime\prime}{,}217\sin A-0\overset{\prime\prime\prime}{,}443\cos A.
\]
If one were to assume in addition an error of \(+0\overset{\prime\prime\prime}{,}732\cos 2A\), the agreement would be increased very much further: but such an error is inadmissible.

\noindent\begin{tabular}{@{}l l}
\hspace*{\parindent}Corrected constant & \(55113\overset{\prime\prime\prime}{,}722\)\,[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup].\\
Correction of \(e\) & \(-0{,}00000055148\)\\
\end{tabular}
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{On computational errors that presumably crept in, see S. 67, at the bottom.]}\endgroup
\[
e=0{,}0337031485\qquad\log e=8{,}5276705
\]
\noindent\begin{tabular}{@{}l l}
Correct[ion] of aphelion & \(-1\overset{\prime\prime}{,}4430\)\\
Hence aphelion & \(93^0\,0'\,16\overset{\prime\prime}{,}557\)\\
Correction of the obliquity & \(-0\overset{\prime\prime}{,}16054\)\,[\textsuperscript{*)}]\\
Hence obliquity & \(23^0\,30'\,16\overset{\prime\prime}{,}83946\).\\
\end{tabular}

\bigskip\bigskip
\begin{center}REMARKS.\end{center}
\small
In the »Allgemeinen Geographischen Ephemeriden«, edited by v. \textsc{Zach}, third volume, February 1799, page 179, some communications from a letter of \textsc{Burckhardt} to \textsc{Zach} on the astronomical tables of \textsc{Ulugh Beigh}, the prince of Samarkand and well-known astronomer of the XVth century, are printed. There is also found there a reprint of »\textit{Ulugh Beigh's table of the equation of time in extract, for the conversion of mean time into apparent}«. According to \textsc{Burckhardt}, this table has the values:
\begin{center}\begin{tabular}{@{}l l}
Obliquity of the ecliptic & \(=23^0\,30'\,17''\)\\
Longitude of the aphelion & \(=92^0\,36'\,37''\)\\
Greatest equation of the center & \(=\phantom{0}1^0\,55'\,53\overset{\prime\prime}{,}2\)\\
\end{tabular}\end{center}
\noindent as its basis, and the equation of time has been increased by the constant \(15'\,17''\) in order to obtain values that are positive throughout.

In 1799 \textsc{Gauss} subjected this table of the equation of time to a recomputation and tried to derive sharper values of the constants used in it, in doing which he already applied the method of least squares to its full extent. He wrote about it to \textsc{Zach} in a letter that is no longer extant, and later often expressed himself on it, especially in a letter to \textsc{Schumacher} of 3 December 1831; the passages of letters relating to this computation and to the »discovery« of the method of least squares are printed in the Werke VIII, S. 136—141 and X 1, S. 373 and 380.

The papers with the computations, which were to furnish the proof of this early application of the method, made in the spring of 1799, had, according to the letter to \textsc{Olbers} of 24 January 1812 (Werke VIII, S 140), »been lost«. It appears, however (cf. the remark, Werke X 1, S. 445, footnote *)), that \textsc{Gauss} found again at least a part of those papers in the year 1850, together with notes on the degree of convergence of the expansion of the equation of the center. On
\clearpage\SourceLeaf{73}\HistoricalHead{66}{L}{VARIA.}
\noindent these notes, namely, \textsc{Gauss} reports in letters to \textsc{Schumacher} of 6 December 1849 and 5 February 1850 (Werke X 1, S. 432, 433), and indeed in the first letter he dates them from memory to one of the first years of the XIXth century, whereas in the letter of 5 Febr. 1850 he says that he had found those notes and that the leaf was »probably 50 \(\pm\) years old«. That he now moves the dating back into the last years of the XVIIIth century may have its reason in the fact that among these leaves relating to the expansion of the equation of the center (printed Werke X 1, S. 420—428) there also lay the slip printed above, which certainly dates from the year 1799 and belongs to the papers missed in 1812. Indeed both sets of notes were also found in the posthumous papers in a common envelope. The one printed above, relating to \textsc{Ulugh Beigh}, now bears the designation Astr. d. 7; it contains a part of the computation and its essential result, from which the path taken by \textsc{Gauss} can be established without any gap.

The equation of time is composed, as is well known, of the equation of the center and the reduction to the ecliptic. The first of these two parts results in the \textsc{Ptolemä}ic theory, whether one uses the eccentric circle or the epicycle, from the formula

\medskip\noindent\hspace*{2em}1)\hfill\(\sin\mu=e\sin v=e\sin(A-\pi),\)\hfill\null\medskip

\noindent where \(\mu\) denotes the equation of the center, \(v\) the true anomaly, \(A\) the true longitude, \(\pi\) the longitude of the perihelion and \(e\) the eccentricity; the latter is twice as large as in the \textsc{Kepler}ian motion. To convert the equation of the center found in seconds of arc into thirds of solar time, the factor \(4\cdot\frac{36525}{36625}\) is to be added. \textsc{Gauss}'s computation according to this formula is present on the slip in full detail. The argument used is the true longitude \(A\) and not the mean longitude, as one might wrongly conclude from the heading given to the table by \textsc{Burckhardt}.

\textsc{Gauss}'s computation of the reduction to the ecliptic is no longer extant; the values deviate in part by a few units of the last decimal from the strict values. Perhaps \textsc{Gauss} made use of one of the existing approximate formulas.

The equation of time together with the constant to be added is then\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{\(\alpha=\) true right ascension, \(c=\) constant, \(A-\alpha=\) reduction to the ecliptic.}\endgroup

\medskip\noindent\hspace*{2em}2)\hfill\(Z=(A-\alpha)-\mu+c\)\hfill\null\medskip

In printing the slip, the detailed calculation of the equation of the center has been suppressed; on the other hand, two columns have been added in the table to the data of the original. Apart from the argument, the original contains only columns 2, 5 and 6. The numbers of column 3 have been taken from the original calculation of the equation of the center; column 4 has been derived from \textsc{Gauss}'s values and added for the sake of clarity.

\textsc{Ulugh Beigh}'s data are expressed in thirds of mean solar time; \textsc{Gauss} bases his calculation on the partly rounded approximate values, which are to be improved by the adjustment,

\begin{center}
\begin{tabular}{@{}l@{\ }c@{\ }l@{}}
Eccentricity & \(=\) & \(0,0337037\)\\
Aphelion & \(=\) & \(93^0\,0'\,18''\)\\
Obliquity & \(=\) & \(23^0\,30'\,17''\)\\
Constant to be added & \(=\) & \(55114\) thirds of time
\end{tabular}
\end{center}

\noindent and calculates to hundredths of thirds. He formed (column 6) the difference, \textsc{Gauss} minus \textsc{Ulugh Beigh} \(=\Delta Z\). This difference showed a distinct trend and therefore had to lend itself to an adjustment by the method of least squares. Here it must be striking that this trend is not more strongly blurred by the rounding of \textsc{Ulugh Beigh}'s numbers to whole thirds. In his calculation
\clearpage\SourceLeaf{74}\HistoricalHead{67}{R}{REMARKS.}\HistoricalFoot{}{9\,*}
\noindent \textsc{Gauss} took the opportunity to correct the values of column 2 for \(A=0^0,\ 100^0,\ 160^0\), since \textsc{Burckhardt}'s printing evidently contains misprints here. There the data read \(7'\,16''\,54'''=26214'''\), \(12'\,53''\,16'''=46396'''\), \(16'\,14''\,27'''=58467'''\).

For the adjustment of the quantities \(e\), \(\pi\), \(\varepsilon\) and \(c\), according to equations 1) and 2), the equations of condition hold
\[
\Delta Z=-\sin A\,.\,\Delta(e\cos\pi)+\cos A\,.\,\Delta(e\sin\pi)+\sin 2A\,.\,\Delta(\mathrm{tg}\,\tfrac{1}{2}\varepsilon^2)+\Delta c,
\]
\noindent if one regards \(\mu\), \(A-\alpha\) and \(\mathrm{tg}\,\tfrac{1}{2}\varepsilon^2\) as small quantities\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\footnotetext{\(\varepsilon=\) obliquity of the ecliptic. --- Neglecting \(\mathrm{tg}\,\tfrac{1}{2}\varepsilon^4\), one has \(A-\alpha=\mathrm{tg}\,\tfrac{1}{2}\varepsilon^2\,.\,\sin 2A\).}\endgroup.

Since the argument \(A\) advances in equal intervals, the normal equations for the determination of the unknowns become particularly simple, namely
\[
\begin{array}{@{}l@{\;}l@{}}
18\,\Delta(e\cos\pi) & =-0\overset{\prime\prime\prime}{,}041\\
18\,\Delta(e\sin\pi) & =-7\overset{\phantom{\prime\prime\prime}}{,}276\\
18\,\Delta(\mathrm{tg}\,\tfrac{1}{2}\varepsilon^2) & =+3\overset{\phantom{\prime\prime\prime}}{,}002\\
36\,\Delta c & =-0\overset{\phantom{\prime\prime\prime}}{,}11
\end{array}
\]
\noindent with which one obtains, differing from \textsc{Gauss}:
\[
\Delta Z=+0\overset{\prime\prime\prime}{,}002\sin A-0\overset{\prime\prime\prime}{,}404\cos A+0\overset{\prime\prime\prime}{,}167\sin 2A-0\overset{\prime\prime\prime}{,}003.
\]

\textsc{Gauss}, however, evidently omitted the value for \(A=260^0\), because it deviates so strongly that it too, besides the three mentioned above, must be assumed to be erroneous; with this the normal equations change as follows:
\[
\begin{array}{@{}r@{\;}l@{\;}l@{\quad}r@{\;}l@{\;}l@{\quad}r@{\;}l@{\;}l@{\quad}r@{\;}l@{\;}l@{\;}r@{\;}l@{\;}l@{}}
{+} & 17{,}035 & \Delta(e\cos\pi) & {-} & 0{,}171 & \Delta(e\sin\pi) & {+} & 0{,}337 & \Delta(\mathrm{tg}\,\tfrac{1}{2}\varepsilon^2) & {+} & 0{,}985 & \Delta c & {+} & 3\overset{\prime\prime\prime}{,}544 & =0\\
{-} & 0{,}171 & \text{»} & {+} & 17{,}975 & \text{»} & {+} & 0{,}060 & \text{»} & {+} & 0{,}174 & \text{»} & {+} & 7\overset{\phantom{\prime\prime\prime}}{,}910 & =0\\
{+} & 0{,}337 & \text{»} & {+} & 0{,}060 & \text{»} & {+} & 17{,}888 & \text{»} & {-} & 0{,}342 & \text{»} & {-} & 4\overset{\phantom{\prime\prime\prime}}{,}247 & =0\\
{+} & 0{,}985 & \text{»} & {+} & 0{,}174 & \text{»} & {-} & 0{,}342 & \text{»} & {+} & 35{,}000 & \text{»} & {-} & 3\overset{\phantom{\prime\prime\prime}}{,}530 & =0.
\end{array}
\]
\noindent Their solution leads to the values
\[
\text{3)}\hspace{6em}
\begin{array}{@{}l@{\;}l@{\qquad\qquad}l@{\;}l@{}}
\Delta(e\cos\pi) & =+0\overset{\prime\prime\prime}{,}224 & \Delta(\mathrm{tg}\,\tfrac{1}{2}\varepsilon^2) & =+0\overset{\prime\prime\prime}{,}245\\
\Delta(e\sin\pi) & =-0\overset{\phantom{\prime\prime\prime}}{,}444 & \Delta c & =+0\overset{\phantom{\prime\prime\prime}}{,}112.
\end{array}
\]

These numbers agree so closely with \textsc{Gauss}'s that there can be no doubt about the path he took; perhaps minor computational errors also crept into this calculation, which no longer exists.

From \textsc{Gauss}'s values for the errors
\[
\begin{array}{@{}l@{\;}l@{\qquad\qquad}l@{\;}l@{}}
\Delta(e\cos\pi) & =+0\overset{\prime\prime\prime}{,}217 & \Delta(\mathrm{tg}\,\tfrac{1}{2}\varepsilon^2) & =+0\overset{\prime\prime\prime}{,}278\\
\Delta(e\sin\pi) & =-0\overset{\phantom{\prime\prime\prime}}{,}443 & \Delta c & =+0\overset{\phantom{\prime\prime\prime}}{,}108
\end{array}
\]
\noindent one obtains the corrections
\[
\begin{array}{@{}l@{\;}l@{}}
\text{of the eccentricity} & =-0{,}000\,000\,55148\\
\text{of the longitude of the aphelion} & =-1\overset{\prime\prime}{,}4391\\
\text{of the obliquity of the ecliptic} & =-0\overset{\prime\prime}{,}32100\\
\text{of the constant} & =-0{,}108\ \text{thirds of time.}
\end{array}
\]

The first of these values agrees exactly with \textsc{Gauss}'s, the second very closely. In the correction of the obliquity \textsc{Gauss} evidently inadvertently\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\footnotetext{See S. 65.}\endgroup{} took half the value, since indeed the quantity \(\tfrac{1}{2}\varepsilon\) occurs in the formulas. Likewise\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\endgroup{} \textsc{Gauss} may well have taken, in computing the »Corrected Constant«, the factor of the argument \(\sin 2A\), namely \(0{,}278\) instead of \(0{,}108\).
\clearpage\SourceLeaf{75}\HistoricalHead{68}{L}{MISCELLANEOUS.}
\textsc{Gauss}'s remark about the error with the argument \(\cos 2A\) is explained if in the adjustment one also takes into account the term with this argument. One then obtains, again excluding the value for \(A=260^0\):
\[
-0\overset{\prime\prime\prime}{,}183\sin A-0\overset{\prime\prime\prime}{,}437\cos A+0\overset{\prime\prime\prime}{,}231\sin 2A+0\overset{\prime\prime\prime}{,}722\cos 2A+0\overset{\prime\prime\prime}{,}091.
\]
The term in \(\cos 2A\) is here by far the largest, and yet such a term is not justified by the form of the function. It is to be expected that the agreement, as \textsc{Gauss} says, is »still very much increased« when this term is included. After the adjustment, with suppression of the value for \(A=260^0\), one finds the sum of the squares of the errors
\begin{center}
\begin{tabular}{@{}l@{\qquad}c@{\quad}l@{}}
taking into account the term in \(\cos 2A\) & to be & \(6,17\)\\
without this consideration & » & \(15,34\).
\end{tabular}
\end{center}
\textsc{Gauss} says in the letter to \textsc{Schumacher} of 3 December 1831 (Werke VIII, S. 138) that his calculation had »led to some quite curious results«, which is understandable from the foregoing.

According to the result of the calculation, the trend of the differences \textsc{Gauss} minus \textsc{Ulugh Beigh} has as its principal term one of period \(\pi\), as mere inspection already shows, which reveals four zeros. Since these zeros do not lie at \(A=0^0\), \(90^0\), \(180^0\), \(270^0\), but rather maxima appear there, a considerable term in \(\cos 2A\) must, given the smallness of the other terms, appear besides the one in \(\sin 2A\). The determination of the constant thereby becomes pointless, and what remains remarkable is the pronounced trend of the differences according to the said term.

\begin{flushright}\textsc{Brendel}.\end{flushright}
\clearpage\endgroup
\GaussFitTablesfalse
%% ---- begin parts/varia_16_encke_076_078a.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{76}\NoSourceHead
\pdfbookmark[0]{16. A Letter to Encke.}{en-div-varia_16_encke_076_078a-0}\hypertarget{en-div-varia_16_encke_076_078a-0}{}\zlabel{en-div-varia_16_encke_076_078a-0}\begin{center}\textbf{16.\quad A Letter to Encke.}\end{center}

\begin{center}\textsc{Gauss} to \textsc{Encke}.\quad 9 July 1826.\end{center}

\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent The use that you make in your lectures of such things as might perhaps be peculiar to my own lectures I can leave entirely to your judgment.

I have now begun to draw up a 3\textsuperscript{rd} part or a \textit{Supplementum} of my \textit{Theoria Combinationis Observationum}[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textit{Supplementum theoriae combinationis observationum etc.}\quad Werke IV, S. 55.]}\endgroup] for the case\SourceUncertain{.}{,} where the data of the problem are not given in \textls[120]{the} form that is presupposed in the 1\textsuperscript{st} part. Although one \textls[120]{can} always bring them into this form, it is nevertheless often more advantageous not to do so, but to treat the problem in an entirely particular way. What gives me especially much trouble in this elaboration is the choice of notations. You are not unaware that in all my works I have always devoted great care to this, usually \textls[120]{much} greater care than one afterwards sees in the work. If the Greek alphabet corresponded throughout to the Latin one, and the capital Greek letters were then also throughout different from the Latin ones, one would much more easily attain the goal of the greatest and most elegant perspicuity. The German alphabet has always been to me only a makeshift, to which I resort unwillingly, and just as little do I like notations accented above and below at the same time. In the present case the difficulty is increased by a secondary circumstance. Namely, almost all relations in the 2\textsuperscript{nd} treatment have an admirable analogy with those of the former, so that, considered analytically, almost exactly the same equations result, although here the quantities occurring in them mean something entirely different.
\clearpage\SourceLeaf{77}\HistoricalHead{70}{L}{MISCELLANEOUS.}
But now and then the alphabets do not suffice to obtain a symmetric notation every time. In this treatise I also intend to give some numerical examples, borrowed from my measurements and \textsc{Krayenhoff}'s; through the former the unintelligent judgment on my triangles in the Lüneburg region, which \textsc{Zach} was not ashamed a few years ago to print in his Corr.[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{See Correspondance astronomique etc. du Baron \textsc{de Zach}, vol. X (Genève 1824), S. 164.]}\endgroup], will then be \textls[120]{implicitly} set aside, a judgment of which I naturally cannot take any explicit notice.

At the same time understanding will be made easier thereby. My first two treatises on this subject[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{\textit{Theoria combinationis observationum etc.} Pars prior, Werke IV, S. 1, Pars posterior, ibid. S. 27.]}\endgroup] have, as it seems to me, as yet been converted into sap and blood by few.

A young German from Aachen, \textsc{Dirichlet}, who is staying in Paris, has recently sent me a small treatise on higher arithmetic[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{P. G. \textsc{Lejeune Dirichlet}, \textit{Mémoire sur l'impossibilité de quelques équations indéterminées du cinquième degré,} Paris 1825, Imprimerie de \textsc{Huzard-Courcier}, \textsc{Dirichlet}'s Werke I, S. 1 ff.]}\endgroup], which betrays an outstanding talent. The rarer the examples are of someone making himself familiar with these subjects --- in Germany I know of none at all --- and the more I am convinced that this is one of the best means of sharpening mathematical talent also for other, quite different branches of mathematics, the more gratifying to me is the phenomenon, and the more distressing it would be if his fatherland, Prussia, allowed itself to be forestalled and France appropriated this outstanding talent as well. Perhaps you will at some time have an opportunity to direct the attention of influential persons to it. So far as one can infer the character of the young man from his letter[\begingroup\GaussNewcommand{\thefootnote}{\textdagger)}\footnotemark\GaussNewcommand{\thefootnote}{[\textdagger)}\footnotetext{This letter, dated Paris, 28 May 1826, is printed in \textsc{Dirichlet}'s Werke II, S. 373, 374; \textsc{Gauss}'s reply of 13 September 1826 is found in \textsc{Gauss}'s Werke II, S. 514, 515.]}\endgroup], it would, I believe, have to be agreeable to you in this respect too if he could be settled in Berlin. . . . . . . . . .

\bigskip\bigskip
\begin{center}REMARKS.\end{center}
{\small \textsc{Gauss}'s attention was drawn to the judgment on the Lüneburg triangles contained in \textsc{Zach}'s Correspondance astronomique by \textsc{Olbers} in the letter of 8 June 1824 (W. \textsc{Olbers},}
\clearpage\SourceLeaf{78}\HistoricalHead{71}{R}{LETTER TO ENCKE.\quad CHILD MORTALITY.}
{\small\noindent\textit{Sein Leben und seine Werke}, II, 2, S. 310) and by \textsc{Bessel} in the letter of 23 October 1824 (\textit{Briefwechsel}, S. 440). A remark by \textsc{Gauss} on this attack in the letter to \textsc{Bessel} of 15 January 1825 \SourceUncertain{(}{}\textit{Briefwechsel}, S. 444\SourceUncertain{)}{} and the wording of the attack itself are reproduced in the essay by A. \textsc{Galle}, \textit{Über die geodätischen Arbeiten von Gauss}, Werke XI\,2, Abhandl. 1, S. 93, 94 footnote. --- The first part, omitted here, of the letter to \textsc{Encke} printed above contains among other things the table of \textsc{Gauss}'s Pallas observations, which is reproduced from a letter to \textsc{Bode} of 10 July 1826 in the Astronomisches Jahrbuch für 1829 (Berlin 1826), S. 144, 145 (Werke VI, S. 454, 455).

\begin{flushright}\textsc{Schlesinger}.\end{flushright}}

\bigskip
\begin{center}\rule{.3\textwidth}{.4pt}\end{center}
\bigskip
\clearpage\endgroup

%% ---- begin parts/varia_17_kindersterblichkeit_078b_079.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{en-native-78b}{}\HistoricalHead{71}{R}{LETTER TO ENCKE.\quad CHILD MORTALITY.}
\pdfbookmark[0]{17. Child Mortality.}{en-div-varia_17_kindersterblichkeit_078b_079-0}\hypertarget{en-div-varia_17_kindersterblichkeit_078b_079-0}{}\zlabel{en-div-varia_17_kindersterblichkeit_078b_079-0}\begin{center}{\Large\textbf{17.\quad Child Mortality.}}\end{center}
\begin{center}\rule{.7\textwidth}{.4pt}\\[2pt]
[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} V, Altona 1863, S. 325.]\\[-2pt]
\rule{.7\textwidth}{.4pt}\end{center}

\begin{center}\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 12 July 1847.\end{center}
Enclosed I send you, my dearest friend, in accordance with your permission, my letter to M[iste]r Priv[y] Conference Councilor \textsc{Collin}[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Chairman of the Danish Table Commission for the collection of statistical data. In this letter \textsc{Gauss} gives thanks for the sending of a statistical work, which took place through the mediation of \textsc{Schumacher}.]}\endgroup]. I hope that the address will be correct. It is your responsibility that I have taken the liberty of indicating some wishes in the letter, in particular above all the one that the dying of children at the earliest age might be given in narrower steps of progression. I was prompted to such a wish by the observation, which I made some time ago, that the table given in \textsc{Quetelet} (namely in the Annuaire stereotyp.[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{What is meant is presumably the »Annuaire de l'Observatoire Royal de Bruxelles« edited by \textsc{Quetelet} ; this does in fact contain, at the places indicated further on in the text by \textsc{Gauss}, a \textit{Table de Mortalité}.]}\endgroup], e.g. for 1844, p. 193, for 1846, p. 185) can be represented for the first six months by One formula with an almost wonderful agreement. To be sure, I have in addition added in the letter a remark which I could modify somewhat, namely that I did not know exactly on what facts \textsc{Quetelet}'s data are based. For after I had already finished and sealed that letter, I found in \textsc{Quetelet} \textit{sur l'homme} p. 144 of the
\clearpage\SourceLeaf{79}\HistoricalHead{72}{L}{VARIA.}
\noindent\textsc{Rie}[c]\textsc{ke} translation[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{A. \textsc{Quetelet}, \textit{Sur l'homme et le développement de ses facultés, ou essai de physique sociale,} 2 voll., Paris 1835; German edition prepared by Dr. V. A. \textsc{Riecke} under the title: \textit{Über den Menschen und die Entwicklung seiner Fähigkeiten oder Versuch einer Physik der Gesellschaft,} Stuttgart 1838.]}\endgroup] counts from West Flanders which, as it seems, have been the basis of the numbers in the Annuaire. I did not, however, want to open the letter once more and alter it on that account.

Perhaps it will interest you if I add that formula here. The last column[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{The number of living children of age \(n\)]}\endgroup] is namely represented for the first six months by the formula
\[
10000-A\sqrt[3]{n}\,,
\]
\noindent where \(\log A=3{,}98273\) and \(n\) is the number of months, with a degree of agreement that one otherwise never finds in mortality tables. Further on, from 1 year---4 year the formula gives more than the table, but from 5 year to the end less. The great agreement in the first six months I would explain, if it were likewise found by other counts in other countries (possibly, of course, with other constants), by the fact that in the first 6 months a comparatively slight complication of causes of death takes place; the subsequent exceeding of the deaths of the formula by the deaths of reality, by the onset of new causes of death, children's diseases, which only make their appearance in the second half-year; finally, the deviation in the opposite sense from 5 year on I regard merely as a proof that that formula does not have the true natural form\begingroup\GaussNewcommand{\thefootnote}{***)}\footnote{It is, moreover, a curious circumstance that the formula gives the end of life at 100 years 7 months; which circumstance, however, in consequence of the above remark really has no significance at all.}\endgroup{}, but is nearly equivalent to a more natural one for small values of \(n\). Moreover I note that \textsc{Moser}[\begingroup\GaussNewcommand{\thefootnote}{†)}\footnotemark\GaussNewcommand{\thefootnote}{[†)}\footnotetext{\textsc{Ludwig F. Moser}, \textit{Die Gesetze der Lebensdauer u.\,s.\,w.}, Berlin 1839. There, S. 281---283, the formula \(y=1-0{,}2\sqrt[4]{x}\) is given for the number of those, out of each single newborn, still living at age \(x\), for the first 30 years of life.]}\endgroup] has given a formula similar to the one above, but that he has the biquadratic root instead of my cube roots. Then, to be sure, a makeshift agreement can be forced for a longer run of years, but the beautiful agreement in the first half-year is lost. I could add much else on this, which, however, would require more time than I can now devote to these hints.\ .\ .\ .\ .
\clearpage\endgroup

%% ---- begin parts/varia_18_bremen_080_096.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{80}\NoSourceHead\HistoricalFoot{XII.}{10}
\pdfbookmark[0]{18. Documents concerning the trigonometric measurements in the Bremen territory.}{en-div-varia_18_bremen_080_096-0}\hypertarget{en-div-varia_18_bremen_080_096-0}{}\zlabel{en-div-varia_18_bremen_080_096-0}\begin{center}\textbf{18. Documents concerning the trigonometric measurements in the Bremen territory.}\end{center}
\begin{center}{\footnotesize From the State Archives of the Free Hanseatic City of Bremen.}\\[2pt]\rule{2em}{.4pt}\end{center}

\begin{center}[1.]\end{center}
\begin{center}Letter from W. \textsc{Olbers} to the Senate of the City of Bremen\begingroup\GaussNewcommand{\thefootnote}{*}\footnotemark\GaussNewcommand{\thefootnote}{*)}\footnotetext{\{Read in the session of the Senate on the 15\textsuperscript{th} of January 1823. Resolved: to the Commission for Foreign Affairs, in order to deliberate on this matter with the participation of Senator J. \textsc{Gildemeister} and to report on it.\}}\endgroup.\end{center}

\noindent\hspace*{12em}\{Your Magnificence\par
\noindent most graciously permitted and commanded me to submit to you in writing what I had the honor of presenting to you orally concerning a desirable connection of the Danish-Hanoverian arc measurement with the English-French one. I have attempted this in the enclosed essay, and must only most humbly beg for indulgence and pardon if the formalities have not been observed at all.

With the greatest veneration

\noindent\hfill Your Magnificence's\hspace*{1.5em}\par
\noindent V. G. the 10\textsuperscript{th} of January 1823.\hfill most obedient servant\par
\noindent\hfill W. \textsc{Olbers}.\}\hspace*{2.5em}\par

\vspace{4\baselineskip}

\{The measurements for the exact determination of the figure of our Earth, ordered by the governments of several states and carried out in part at considerable expense, have multiplied greatly, especially in the last 30 years, and have been carried out with a rigor and care
\clearpage\SourceLeaf{81}\HistoricalHead{74}{L}{VARIA.}
\noindent that far surpasses everything that was formerly undertaken and accomplished under \textsc{Ludewig} the 14\textsuperscript{th} and 15\textsuperscript{th} in France, England and Peru, and later in the Papal States, Austria, Piedmont, Pennsylvania etc. The impulse for this was given by the great arc measurement decreed by the French National Assembly for the determination of the meter and extended from Dunkirk to the Balearic island of Iviça. England arranged a similar measurement from the Isle of Wight to the Scottish islands. The connection by triangles between the observatories of Paris and Greenwich, made jointly by French and English commissioners as early as 1788, did not yet seem to have been made with all the care and precision that the instruments, now ever more perfected, can afford, and so this summer the relative position of these two observatories has been determined with the utmost precision jointly by \textsc{Arago} and \textsc{Mudge}. Thus a great continuous arc of a meridian, from Iviça in the Mediterranean Sea to Unst in the Scottish islands, amounting to more than \(22^0\), has now been measured.

But precisely these great and exact measurements have taught that a single meridian arc, however great its extent may be, is still not sufficient for coming to know the figure of the Earth completely. The meridians are not entirely equal to one another and show many irregularities, perhaps in part also occasioned by local differences in the density of the upper strata of the Earth. It is therefore necessary that several meridian arcs be measured if one wishes to determine the not entirely regular shape of the terrestrial spheroid exactly enough. This has moved the praiseworthy King of Denmark to order a measurement of the meridian arc in his states from Lauenburg to Skagen in Jutland, to be carried out with the utmost rigor with the best instruments and aids, which has now been pursued unremittingly for several years by Professor \textsc{Schumacher}. In order to lengthen the arc still further, the Danish monarch proposed to the then Prince Regent, now King of Great Britain and Hanover, that this Danish arc measurement be continued on the Hanoverian side as far as Thuringia. His Majesty has consented to this and given the necessary orders to Hanover, and for two years
\clearpage\SourceLeaf{82}\HistoricalHead{75}{R}{TRIGONOMETRIC MEASUREMENTS IN THE BREMEN TERRITORY.}\HistoricalFoot{}{10*}
\noindent court councilor \textsc{Gauss} has been occupied with measuring the arc from the Inselsberg in Thuringia to Lauenburg.

The Emperor of Russia, too, has followed this example and has ordered an arc measurement from Livonia across the Gulf of Finland through Finland to the borders of Lapland. The instruments for it have already been procured, the preliminary reconnaissances carried out, and next year the operation itself will begin.

Thus we shall soon be able to compare with one another the curvature of several meridian arcs of our terrestrial spheroid. But this is not yet all. To the triangles measured for the determination of the meridian arc others can easily be joined, and in this way a large country can be covered entirely with exactly determined triangles. These triangles not only give the geographical position of all the triangle points with respect to the meridian to which they refer: they serve not only as the indispensable check and support for all special measurements to be undertaken for the purpose of other ends\SourceUncertain{,}{.} e.g. a cadaster: but since through them the length of an arc of the parallel circle also becomes known, they are just as important for the determination of the shape of the Earth as the meridian arc measurement itself. All of France and all of Great Britain are already covered with such triangles. To the French triangles are joined those which Lieutenant General \textsc{von Krayenhof}[\textsc{f}] has carried with exemplary precision across the Netherlands, Holland and East Frisia up to the border of the Duchy of Oldenburg. The Prussians have joined the French triangles further south and, under the direction of Lieutenant General \textsc{von Müffling}, have carried their triangles from the Rhine to Berlin; they will probably continue them as far as the borders of Livonia and Courland. Electoral Hesse will join the Hanoverian arc measurement, and Professor \textsc{Gerling} of Marburg will cover all of Hesse with a triangulation network. In Upper Italy, too, \textsc{Carlini} on the Austrian side and \textsc{Plana} on the Sardinian side are occupied with drawing a chain of triangles from the French border to the Adriatic Gulf. In a few years we may therefore hope to see the greater part of Europe, from the Pyrenees and Brest to Petersburg, triangulated.

Among the arc measurements undertaken so far, the Danish-
\clearpage\SourceLeaf{83}\HistoricalHead{76}{L}{VARIA.}
\noindent Hanoverian one seems to surpass in rigor and precision even everything\SourceUncertain{,}{.} that had so far been accomplished in similar measurements. The greater and richer supply of quite excellent instruments, in part newly invented, and the admirable genius\SourceUncertain{,}{.} the acumen, the skill and care of court councilor \textsc{Gauss} and of Professor \textsc{Schumacher} seem to guarantee this. All the more would it be desirable\SourceUncertain{,}{.} that this arc measurement be put into direct connection with the French-English one. This can best be done if the Holstein and Lüneburg triangles measured by \textsc{Schumacher} and \textsc{Gauss} are carried by other triangles up to the \textsc{Krayenhof}[\textsc{f}]ian ones. \textsc{Krayenhof}[\textsc{f}]'s easternmost side is Stollham-Varel, already on this side of the Jahde. \textsc{Gauss}'s westernmost sides are Hamburg-Wilsede and Wilsede-Falckenberg, so that the intervening space is no longer large, and this connection could be considered very easy, were it not that an entirely flat country intersected by forests, such as the Duchy of Bremen is, sometimes presents peculiar, but nevertheless always surmountable, difficulties.

The connection of the \textsc{Gauss}ian and \textsc{Krayenhof}[\textsc{f}]ian triangles could perhaps most conveniently take place via Sandstädt and Neuenkirchen: but it must and will be made via Bremen, so as to include Bremen and Oldenburg as well.

Whether there is any thought in Hanover\SourceUncertain{,}{.} of having the connection with the \textsc{Krayenhof}[\textsc{f}]ian triangles undertaken already now is not known to me. It seems that the ministry arranged the arc measurement only at the express command of the King, and would otherwise perhaps not have engaged in it, since, given the state of the finances, it gladly avoids every expenditure that is not urgent. It could be that, precisely from this principle of an otherwise praiseworthy economy, one would wish to be content with strictly following the royal command and with carrying out nothing further than what it expressly prescribes. However, in Hanover one would soon regret postponing the operations necessary for this connection. Made it must be some day, sooner or later: the state of science demands it too imperiously. Hanover, too, will soon feel the necessity of covering the whole kingdom with a triangulation network for the purpose of a cadaster, of which the triangles required for that connection form a large and necessary part. Now everything for these mea-
\clearpage\SourceLeaf{84}\HistoricalHead{77}{R}{TRIGONOMETRIC MEASUREMENTS IN THE BREMEN TERRITORY.}
\noindent surements has once been organized, all the required instruments procured and in the most serviceable order: now, therefore, everything can be carried out with half of the costs, the trouble and the time\SourceUncertain{,}{.} that one will have to employ\SourceUncertain{,}{.} if one postpones the operation for a few more years.

For the city of Bremen, the only benefit arising directly from the connection of \textsc{Gauss}'s and \textsc{Krayenhof[f]}'s triangles would be that the geographical position of the city\SourceUncertain{,}{.} as well as its height above the level of the North Sea would be determined with the greatest precision. I must most obediently leave it to your judgment whether this particular benefit for the city\SourceUncertain{,}{.} combined with the inclination, so often most laudably shown, of a high Senate to promote the progress of the sciences in general as well\SourceUncertain{,}{.} might perhaps induce that same body to bring about this joining of \textsc{Gauss}'s survey to the French one even at some sacrifice of expense. Should the high Senate be so inclined, then, in my humble opinion, Privy Cabinet Councilor \textsc{Hoppenstedt}, who reports on the survey matter to the Royal Ministry, should be informed privately that one follows the degree measurement arranged by the Hanoverian government with all the interest that an undertaking so important for the sciences can inspire, and that, since the high Senate is convinced that a connection of this degree measurement with the French-English one, by joining it to \textsc{Krayenhof[f]}'s triangles, will be of the greatest benefit both for the determination of the figure of the earth and for the geography of northern Germany, indeed of northern Europe in general, the Bremen side would gladly be ready, if the Hanoverian government wishes to have this connection carried out, to promote, facilitate and accelerate it by providing and paying a capable assistant during the operations required for it. With instruments, however, one is not provided at all and must expect these\SourceUncertain{,}{.} as well as the instruction of the assistant, from the kindness of M[r.] Court Councilor \textsc{Gauss}, to whom the assistant would of course remain entirely subordinate.

Most probably such a communication from the Bremen side will induce the Hanoverian government to have this so desirable joining carried out already now in the course of the present surveying operations. Perhaps it will decline the offer of an assistant to be provided by the Bremen side: but if it accepts it, the
\clearpage\SourceLeaf{85}\HistoricalHead{78}{L}{MISCELLANEOUS.}
\noindent costs cannot be very considerable. They cannot be estimated exactly\SourceUncertain{,}{.} because one cannot know what difficulties the terrain between the Elbe and Weser may perhaps put in the way of the measurements; presumably, however, they will amount to still less than 600 \Reichsthaler{} and quite certainly not more than 1000 \Reichsthaler{}.

\begin{flushright}\textsc{Wilh. Olbers}.]\end{flushright}

\bigskip\Needspace{13\baselineskip}
\begin{center}[2.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Hoppenstedt}.\quad Göttingen\SourceUncertain{,}{.} 5 February 1823.\end{center}
\noindent\hspace*{4em}Most Honorable Sir\\
\hspace*{4em}Most Highly Esteemed Privy Cabinet Councilor.

In consequence of your kind request I have the honor to reply as follows on the matter that the letter of Doctor \textsc{Olbers}, returned herewith, has raised.

Doctor \textsc{Olbers} is entirely right when he attaches great importance to the connection of the Hanoverian degree measurement with the triangulation of General \textsc{von Krayenhoff}. The latter measurements connect directly at Dunkirk with the French degree measurement, which, as is well known, extends to the Balearic Islands, and which in its turn has been brought into connection, across the Channel, with the important measurements carried out in England by the late General \textsc{Mudge}. My triangulation, on the other hand, connects in the north with the Danish measurements, which are soon to be extended to Skagen on the north coast of Jutland and to Copenhagen\SourceUncertain{,}{.} and in the south with the Prussian and Hessian ones, whereby a connection from the Rhine to Silesia will be effected. --- It is obvious that a connection of these two great systems of measurement must be of very great importance, not merely for the geography of Hanover and North Germany, but, as one may well say, for that of Europe\SourceUncertain{,}{.} as well as with regard to the figure of the earth. \textsc{Krayenhoff}'s measurements, moreover, have been made known in print, and I have convinced myself through manifold checks that they have been carried out with quite exceptional care.
\clearpage\SourceLeaf{86}\HistoricalHead{79}{R}{TRIGONOMETRIC MEASUREMENTS IN THE BREMEN TERRITORY.}
The connection of my triangles with \textsc{Krayenhoff}'s could, moreover, be made in more than one way. --- If a chain of triangles is carried via Bremen, the junction would take place in East Frisia; one could, however, also carry a triangulation network farther south through the Osnabruck territory and complete the junction at Bentheim. --- In themselves, with regard to the difficulties of execution, both routes might be about equal, as far as I can judge so far. --- However, if a choice must be made between the two, the one via Bremen might well deserve preference. --- For, not to mention that the liberal offer of the Senate of the city of Bremen deserves consideration, it is also in itself desirable for mathematical geography that Bremen and Lilienthal, where so many astronomical observations have been made, be included in the triangulation network, and secondly, by this route the connection with the North Sea will also be achieved, and thereby the possibility of converting all my relative height measurements into absolute ones above the sea surface, an advantage that would be lost with the more southerly route. ---

In view of this manifold benefit I gladly declare myself ready to take upon myself the work that such an extension of the immediate degree-measurement operations would require, if I am authorized to do so by higher authority. ---

The experience of the past year has sufficiently proven how greatly the work was advanced by the increase in the number of assistants. I would therefore, upon extension of the plan, request that one more assistant be assigned to me, if the offer of the Bremen Senate had not already anticipated me in this, provided that the high Royal Hanoverian government does not perhaps find itself moved to decline it. For my part, moreover, I would have no hesitation in gladly accepting an assistant \textls[120]{whom Doctor} \textsc{Olbers} \textls[120]{recommended}, since I could then be convinced of his usefulness in advance. ---

With regard to the benefit that my measurements can have for the geography of the Kingdom of Hanover in more than one respect, I consider it my duty to mention here one further circumstance in particular. ---

Almost all my previous triangle points are at ground level in open field or on mountain tops and are actually formed by built-up
\clearpage\SourceLeaf{87}\HistoricalHead{80}{L}{MISCELLANEOUS}
\noindent stone pedestals, on which the instruments are set up. Only in the year 1821, right at the beginning, did I build two large signal towers, but afterwards, when the great usefulness of the heliotropes proved itself even beyond my expectation, never again, to the greatest gain for the precision and speed of the operations.

Meanwhile this arrangement is nevertheless connected with a great inconvenience. Despite the threats issued by the respective officials, and the rewards offered for information, crude mischief has laid hands on almost all these pedestals and damaged them more or less, indeed one on the Hohenhagen has been stolen entirely. I have, it is true, made arrangements as far as possible so as to be able to restore the exact identity of the spot at the points where observations must still be made in the coming summer, and it may well be hoped that this will still be possible this year at \textls[120]{all} points. But that \textls[120]{after some years} this or that principal triangle point might not be so completely destroyed that the joining of new measurements in triangles of the first order would become impossible, could hardly be guaranteed. For this reason it might therefore be very advisable to undertake those extensions of the triangulation\SourceUncertain{,}{.} that are desired \textls[120]{as soon as possible}. ---

\indent With the greatest veneration I have the honor to remain\par
\noindent\hspace*{.45\textwidth}Your Honor's\par
\noindent\hspace*{\parindent}Göttingen, 5 February 1823.\hfill most obedient servant\hspace*{1em}\par
\noindent\hfill C. F. \textsc{Gauss}.\hspace*{3.5em}\par

\bigskip\bigskip\Needspace{8\baselineskip}
\begin{center}[3.]\end{center}
\begin{center}To the High Senate of the Free City of Bremen.\end{center}
\begin{center}Report of Court Councilor \textsc{Gauss}\\
on the trigonometric measurements carried out in the year 1824.\end{center}
The High Senate of the Free City of Bremen has promoted the measurements undertaken by me in the year 1824 in so liberal and so manifold a way
\clearpage\SourceLeaf{88}\HistoricalHead{81}{R}{TRIGONOMETRIC MEASUREMENTS IN THE BREMEN TERRITORY.}\HistoricalFoot{XII.}{11}
\noindent that I can discharge the duty of rendering a report on them. only with the feeling of the liveliest gratitude.

The triangulation carried out by me in the years 1821---1823 from the southern border of the Kingdom of Hanover along the Göttingen meridian to Hamburg, intended in the first place as a continuation of the Danish degree measurement, had been brought into connection at its southernmost points with the Prussian and Hessian survey\SourceUncertain{,}{.} and through the latter indirectly with the Darmstadt, Bavarian, Würtemberg and Austrian ones. When all these measurements have once been completed, a single chain of triangles will run from the northern tip of Jutland to Italy, to the Turkish border and into Russia.

A no less colossal chain is formed by the English and French triangles running from Scotland to the Balearic Islands, and connected with them at Dunkirk are the Dutch ones, which extend beyond East Frisia.

At the beginning of the year 1824 I received from His Royal Majesty the honorable commission to connect, by means of a chain of triangles to be carried through the Bremen territory, the Hanoverian triangles with \textsc{Krayenhof}[\textsc{f}]'s, and thereby those two great triangle systems with each other.

The connection could without doubt have been carried out more easily than along the prescribed route farther to the south, through the Osnabrück territory and Bentheim, where the terrain would have been far more favorable to such operations. But the northern route, on the other hand, offered other very important advantages: the connection with the sea, and thereby the conversion of the relative height measurements into absolute ones, and the linking of Bremen, a point that has become so important in the annals of astronomy. Since then Helgoland has also become an astronomically remarkable place, and its trigonometric linking has become desirable.

The great difficulties on the northern route arise partly from the nature of the terrain, partly from the usual state of the atmosphere.

The country, flat and cut through in all directions by woods, offers only few places usable as triangle points, insofar as the triangles are to be of considerable size, and their suitability is all the more
\clearpage\SourceLeaf{89}\HistoricalHead{82}{L}{MISCELLANEOUS.}
\noindent difficult to recognize, since it depends not on the nature of the places in themselves, but on their relations to one another. The higher places are often unusable, because they cannot be connected with one another; on the other hand, quite inconspicuous places sometimes permit combinations whose possibility one has the good fortune to recognize only after laborious study of the country and long fruitless searching. Most connections are not found open; they must first be forced by clearings of the woods, and the most sparing possible, precise and rapid execution of such cuttings depends in turn on an already exact acquaintance with the country.

The finding of suitable combinations is made especially difficult by the usually hazy state of the atmosphere, a consequence of the widespread moor burning. One can stay at a place for months without noticing even a single time the distant objects which in quite clear air one recognizes without much trouble.

This circumstance likewise disturbs the execution of the measurements themselves, although, with the use of heliotropic sighting points, not quite to the same degree as the finding of suitable combinations. If, to be sure, as is not seldom the case, the moor smoke is so dense that objects become invisible which are scarcely an hour's walk away, then of course all measuring must cease; on the other hand, with weaker degrees of moor vapor the light of the heliotropes still penetrates, when not by any means the slightest trace can be discerned of the hills or towers where they are set up.

The liberal offer of the High Senate to assign me a special assistant was therefore bound to be doubly welcome to me, since because of the circumstance mentioned I was restricted almost exclusively to heliotropic sighting points, and the work is evidently advanced the more, the more of the places between which I had to measure angles at my respective station could be occupied simultaneously by heliotropes. The directing of the heliotrope light requires a careful assistant sufficiently practiced in the handling of the instrument; but it is only one of the functions incumbent on the assistant, and no less important are the services in the first reconnaissances, in the search for suitable places, in the investigation of the obstacles that stand in the way of the connections,
\clearpage\SourceLeaf{90}\HistoricalHead{83}{R}{TRIGONOMETRIC MEASUREMENTS IN THE BREMEN TERRITORY.}\HistoricalFoot{}{11*}
\noindent in the execution of the cuttings etc.\ \ Just as for this various qualities are required, activity, ease in orienting oneself, sharp senses, bodily agility\SourceUncertain{,}{.} e.g. in climbing tall trees and the like, so I must give the assistant assigned to me, \textsc{Klüver}, the testimony that he possesses these qualities in an excellent degree\SourceUncertain{,}{.} and has made himself very useful in the tasks entrusted to him.

The reconnaissances undertaken in the year 1823, first by me, afterwards to a greater extent by one of my assistants, and finally in September by Senator \textsc{Gildemeister} and the aforementioned stud. \textsc{Klüver}, in the region from Bremen to the triangles of the arc measurement, had furnished a great many useful notes, but still remained far from establishing a definite, practicable plan for the new triangles.\ \ This much was certain, that these had to be attached either to the side Falkenberg-Wilsede, or to that of Wilsede-Hamburg, or to both, and for the one and the other a first triangle had been determined by the places Elmhorst and Litberg; but to what extent the other places that had become known through the reconnaissances could be combined with those into new triangles still remained for the most part undecided.

This was the state of affairs when on 20 May I opened the work on the Falkenberg.\ \ The measurements at the triangle points already set up\SourceUncertain{,}{.} the investigations for determining new ones, and the preparing of these were carried on with equal activity, interlocking with one another by calculation, and notwithstanding the hindrance caused by the almost perpetual moor smoke, the plan for a very fine triangulation network as far as Bremen had already been found toward the end of June and the places set up.\ \ The Elmhorst, namely, as has already been said, joined on to the Falkenberg and Wilsede, the Litberg to Hamburg, Wilsede and the Elmhorst, the Bullerberg to Wilsede and the Elmhorst, the Brüttendorfer Höhe to the Litberg, Wilsede and the Bullerberg, the Bottel to Wilsede, Brüttendorf and the Bullerberg, finally Bremen to Brüttendorf and the Bottel.\ \ While this plan was gradually taking shape, the measurements themselves had at the same time already been completed in succession at the four places Falkenberg, Elmhorst, Bullerberg and Bottel.
\clearpage\SourceLeaf{91}\HistoricalHead{84}{L}{MISCELLANEOUS.}
While I was then occupied with the measurements on the Brüttendorfer Höhe, I had two of my assistants examine the region of Bremervörde, Basdahl, Gnarrenburg, Hambergen as far as the Weiherberg, but all efforts to find a place that could be combined with the Litberg and Brüttendorf, or with Brüttendorf and Bremen, into a new triangle remained completely fruitless. Since I had now, toward the middle of July, completed the measurements on the Brüttendorfer Höhe with respect to the points taken into the triangle system, I considered it best not to linger here any longer for the present, but at once to begin the measurements in Bremen first. At the same time I had a reconnaissance undertaken in the Hoya territory, in the hope of finding there the possibility of advancing on the south side around Bremen. But these attempts too remained entirely without success, since the quite flat country cut through by forest nowhere offered a dominating point.

The further continuation would thus now have been in a very precarious state, if I had not by good fortune made an unexpected observation on the Ansgarius tower, namely that from there the spire of the tower of Zeven is just visible. This tower had been visited repeatedly in 1823 and 1824 by my assistants and declared unusable for the measurements, since nothing distant had been visible in any direction. But now it was settled that from the tower of Zeven the Ansgarius tower could be seen, and an examination of that tower, repeated at once, gave in addition the no less important and unexpected result that the Wilseder Berg was also visible there. One would do wrong to ascribe the earlier failure to notice these important circumstances to a negligence of the assistants in the reconnaissances; the habitually hazy state of the atmosphere explains it sufficiently.

There now arose the possibility of a new plan\SourceUncertain{,}{.} which is drawn with heavier lines on the accompanying map. Zeven could not be connected with the Bottel (because of too high intervening terrain), but it could well be connected, by means of a considerable cutting, with the Steinberg, which in its turn, likewise by means of a large cutting, was to be linked with Wilsede. The direction from the Steinberg to Bremen was open, and that from Zeven to the Litberg could be opened with little effort. The measurements which
\clearpage\SourceLeaf{92}\HistoricalHead{85}{R}{TRIGONOMETRIC MEASUREMENTS IN THE BREMEN TERRITORY.}
\noindent refer to the places Bullerberg, Bottel and Brüttendorf could now be regarded in a certain sense as unnecessary; at least I would not have made them, had the possibility of the new plan been able to be ascertained right at the beginning\begingroup\GaussNewcommand{\thefootnote}{*}\footnotemark\GaussNewcommand{\thefootnote}{*)}\footnotetext{However, even in this case I would not have \textls[120]{been able to carry out} the two large and costly cuttings without first having already determined the mutual position of the places with great accuracy by other measurements costing almost as much time, and I would not have been \textls[120]{permitted to carry them out} or \textls[120]{willing} to, without first having exhausted the other possibilities.}\endgroup. Once made, however, they must not be suppressed in the present mathematical state of higher geodesy, but must, according to definite principles, contribute to increasing the accuracy of the final results.

After everything had been set in motion with respect to the two new places, renewed reconnaissances were organized for further building onward on the side Bremen-Zeven. A suitable point was found in Brillit, and later a second one on the high ridge of the Garlster Haide, which on this side bounds the horizon of Bremen and makes the immediate linking of a more distant place impossible.

While all these points were now being intersected from Bremen, the season had advanced so far that I could at most still hope to complete the measurements at the six stations not yet visited, Garlsterhaide, Brillit, Zeven, Steinberg, Litberg and Wilsede, in this year. I therefore could not wait in Bremen for the results of new reconnaissances, during which the measurements themselves would have had to rest; instead, while I assigned one of my assistants a preliminary tour of the Oldenburg territory from Wildeshausen to Langwarden, I myself began on 22 August to carry out the measurements at the said six places in turn. At the first five I was still tolerably favored by the weather, but on the Wilseder Berg so little that during a three-week stay there I could not complete the necessary measurements entirely to my satisfaction, and because of the ever more wintry weather I had to close the measurements for this year. In a more favorable season a further stay of a few days on this hill would suffice to supply what is still missing.
\clearpage\SourceLeaf{93}\HistoricalHead{86}{L}{VARIA.}
In the tract of land which still separates my outermost triangle points from \textsc{Krayenhof}[\textsc{f}]'s and from the sea, obstacles on the part of the terrain and the atmosphere just as great, if not greater, are indeed to be expected as in that which was the scene of the measurements of 1824; yet the approximate knowledge of the position of many points, which can be drawn from the older Oldenburg surveys, though these are of little accuracy, will considerably facilitate the finding of suitable triangle points where such exist. My own measurements have already supplied me with some important information for this, namely the visibility of the towers of Bremerlehe and Varel on the Garlster Haide. Should it prove possible, which admittedly is still uncertain, to connect those two places also with each other, and Bremerlehe (by means of a clearing, probably a considerable one) with Brillit, then two fine new triangles would already have been found, and with them a great step toward completion would have been taken. Whether the hope of connecting Bremerlehe directly with Neuwerk is not too bold is still undecided, but the feasibility of the triangle Neuwerk-Wangeroog-Helgoland is certain\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{As is also that of the triangle Helgoland-Neuwerk-Eiderstedt, the measurement of which, however, would not belong to my province, but would have to be left to the Danish astronomer.}\endgroup. In any case I may flatter myself that the greatest difficulties have now already been overcome, and that everything promises a happy outcome for this important undertaking.

\begin{center}\rule{6em}{0.4pt}\end{center}

To illustrate this report I further enclose a map drawn at the ratio of \(\frac{1}{100000}\) of natural size[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{The original of the map measures \SourceUncertain{85,5}{8?,5} \(\times\) 57 cm; it was reduced photographically for the purpose of reproduction. The lines drawn in color in the original are rendered in the reproduction as follows: the red lines by \textemdash\,·\,\textemdash\,·\,\textemdash\,·\,\textemdash, the green solid lines by \(+\,+\,+\,+\,+\,+\), the green dotted lines by \(\triangleright\triangleright\triangleright\triangleright\triangleright\triangleright\). The black lines of the original have remained unchanged. The baseline near Lüneburg is marked in the original by a red double line. The place names were copied with orthographic fidelity from the original.]}\endgroup], which shows the measurements of the year 1824 entirely, and further a part of my earlier ones and a part of \textsc{Krayenhof}[\textsc{f}]'s and \textsc{Schumacher}'s triangles. The Dutch and Danish triangles are drawn in red, the Hanoverian in black, namely those of the year 1824 with solid, the earlier ones with dotted lines; the
\clearpage\SourceLeaf{94}\NoSourceHead
\begin{center}
\adjustbox{max width=\linewidth}{
}
\end{center}
\clearpage\SourceLeaf{96}\HistoricalHead{87}{R}{TRIGONOMETRIC MEASUREMENTS IN THE BREMEN TERRITORY.}
\noindent simplest transitions are expressed by heavy lines, the others by light ones. Further, the projected combinations are shown in green, where the solid lines indicate open connections\SourceUncertain{,}{.} the dotted ones those whose feasibility is still uncertain. The other places entered on the map can serve\SourceUncertain{,}{.} to give an idea of the position of the triangle points, whose names would otherwise probably be for the most part unknown, and of the richness of the yield of the measurements for the geography of the Kingdom, since the position of all these places is determined by secondary triangles, and for most of them by myself.

\begin{flushright}C. F. \textsc{Gauss}.\qquad\end{flushright}

\indent Göttingen, 17 February 1825.

\bigskip\bigskip
\begin{center}REMARKS.\end{center}
{\small
On the foregoing one may compare, besides the essay by A. \textsc{Galle}, \textit{Über die geodätischen Arbeiten von Gauss} (Werke XI 2, Abh. I), also the correspondence between \textsc{Gauss} and \textsc{Olbers} (W. \textsc{Olbers}, \textit{Sein Leben und seine Werke II, 1, 2}, in particular the letters from \textsc{Olbers} to \textsc{Gauss} of 9 June 1822, 6 February and 5 April 1823, from \textsc{Gauss} to \textsc{Olbers} of 24 July, 24 October, 29 December 1822, 6 February and 10 April 1823, as well as many later letters.

In the letter of 9 June 1822 \textsc{Olbers} first suggests the connection of the Hanoverian triangles with \textsc{Krayenhoff}'s, saying: »But .\ .\ .\ . even though your degree measurement is already connected in the south with the French one through \textsc{Müffling}'s triangles, it would nevertheless be most interesting for geography and in so many respects if the northern end of it, too, could be joined to \textsc{Krayenhoff}'s triangles. For the present, then, I only wished to ask that, if \textls[120]{time} and \textls[120]{opportunity} in any way permit, the most distant western points still visible also be observed from the stations Winsen, Falkenberg, Wilsede and Hamburg or Steinbeck. It would then depend on how near these western points might come to our Bremen, and whether it is possible to fill the gap from here by a few triangles.«

The negotiations were initiated, besides by the report of \textsc{Olbers} to the Bremen Senate printed under 1., by the communication from \textsc{Olbers} to \textsc{Hoppenstedt} mentioned in the letter printed under 2. \textsc{Hoppenstedt} thereupon requested \textsc{Gauss}'s opinion, which the latter gave in the letter printed under 2., and thereupon wrote again to \textsc{Olbers} (cf. the letters of \textsc{Gauss} of 6 February 1823 and of \textsc{Olbers} of 5 April 1823).

The documents printed under 1. and 3. are preserved in the original in the State Archives of the Free Hanseatic City of Bremen, the one printed under 2. likewise there in a copy. A first publication was made by Dr. C. H. W. \textsc{Finke} in the \textit{Bremer Nachrichten} of 23 August 1924. Thanks to the courtesy of the State Archives, the manuscripts could be taken as the basis of the above printing.

\begin{flushright}\textsc{Brendel}.\qquad\end{flushright}
}
\clearpage\endgroup

\GaussFitTablestrue%% the edition's file hook (FitTables)
%% ---- begin parts/varia_19_soldner_097_104.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{97}\NoSourceHead
\pdfbookmark[0]{19. Two Letters from Gauss to Joh. Georg Soldner.}{en-div-varia_19_soldner_097_104-0}\hypertarget{en-div-varia_19_soldner_097_104-0}{}\zlabel{en-div-varia_19_soldner_097_104-0}\begin{center}\textbf{\large 19. Two Letters from Gauss to Joh. Georg Soldner.}\end{center}
\begin{center}\small [\textsc{Franz Johann \SourceUncertain{Müller}{Muller}}, \textit{Johann Georg Soldner der Geodät,} München 1914,\\ S. 149--155. Manuscripts in the State Survey Office at München.]\end{center}

\bigskip
\begin{center}[1.]\end{center}
\begin{center}\large Well-born Sir, Tax Councilor.\end{center}
Through my measurements last summer the connection of my triangles with those of \textsc{Schumacher}\SourceUncertain{,}{.} so far as these belong to my department, has been entirely completed, and only at one or a couple of Danish points will the measurements of some third angles have to be repeated once more. This, however, can no longer have any noticeable influence on the connection of Altona to my triangles. It so happens that the small observatory of Mr. Prof[essor] \textsc{Schumacher} in Altona, which is furnished with excellent instruments, lies only 15 meters from the meridian of the Göttingen observatory, namely from the meridian opening in which \textsc{Reichenbach}'s instruments are set up. \textsc{Schumacher} has now already begun to use his \textsc{Reichenbach} meridian circle, and his observations so far give a polar altitude which is \(5''\) smaller than the one derived through my triangles from the polar altitude of Göttingen.

Although \textsc{Schumacher}'s measurements cannot yet give a definitive result, their number is nevertheless already too considerable\SourceUncertain{,}{.} for one to be entitled to assume that the later observations would for the most part remove this difference.

In my calculations the dimensions of the earth derived by \textsc{Wahlbeck}[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{H. Joh. Walbeck}, \textit{De forma et magnitudine telluris, ex dimensis arcubus meridiani definiendis,} Aboae 1819, reprinted with an introduction in the Zeitschrift f. Vermessungswesen 1893, Bd. 22. S. 426--434].}\endgroup] from the ensemble of all usable arc measurements
\clearpage\SourceLeaf{98}\HistoricalHead{89}{R}{GAUSS TO SOLDNER.}\HistoricalFoot{XII.}{12}
\noindent have been taken by me as the basis\SourceUncertain{,}{.} and Your Honor will surely believe me if, without many words, I merely assure you that in the geodetic and computational part of the business there is nothing that could produce an effect standing in any proportion to that difference.

So we should then have, with the use of \textsc{Reichenbach}'s meridian circles in Germany, a phenomenon similar to those which have so often been discussed in recent times.

Altona lies in an entirely flat region, still rather far away from the sea; \textls[120]{very} considerable mountain masses are not found in the vicinity of Göttingen either.

I ask you for the time being to make \textls[120]{absolutely no} further use of the result cited above, since I do not know whether this might not be inconvenient to Mr. Prof. \textsc{Schumacher}. I would also not have mentioned anything of a still unripe communication even to you, had not this circumstance once again forced upon me with great vividness the wish\SourceUncertain{,}{.} that \textls[120]{our} two observatories, Bogenhausen and Göttingen, might also be connected by triangles, and that these might then also be computed according to the same principles as the other triangles.

Perhaps the first wish is in fact already fulfilled to a certain extent.

For in September and October, on a repeated visit to several of my triangle points and with the cooperation of \textsc{Gerling}, I connected the Hanoverian triangles with those of Electoral Hesse.

In order to give you a clear idea, I enclose here a drawing of the Hessian triangle network and its connection with mine[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{The scale 1\,:\,1000\,000 is that of \textsc{Gauss}'s original drawing; the reproduction on S. 90 corresponds to the one in \textsc{Müller}'s publication and may have approximately the scale 1\,:\,1500\,000.}\endgroup]. Of my triangle system I have drawn only the southernmost part, since you already know the rest as far as Hamburg (with the exception of some points and connections added only this year) from \textsc{Schumacher}'s Astronomische Nachrichten Nr. 24 I[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Astron. Nachr. Bd. I, Nr. 24, 1822, S. 441---444, Werke IX, S. 397---400.]}\endgroup].

The Hessian triangles, it is true, have so far actually been executed only in part, but they already furnish sufficient materials to connect the Taufstein and the Feld-
\clearpage\SourceLeaf{99}\HistoricalHead{90}{L}{MISCELLANEOUS.}

\noindent berg provisionally to my triangles, reserving further refinement for when the triangles have been completely measured.

Taufstein and Feldberg, however, are two Bavarian points in the drawing which you sent me three years ago[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Cf. \textsc{Soldner}'s letter to \textsc{Gauss} of 13 May 1821, printed in F. J. \textsc{Müller}'s publication named above, S. 131—134.]}\endgroup] with the remark that you did not know whether at that moment the triangles had already actually been measured or not.

\begin{center}

\end{center}

Since 3 summers have passed since then, this has probably, after all, been done at least by now.

I therefore have no more urgent wish than to have all the Bav-
\clearpage\SourceLeaf{100}\HistoricalHead{91}{R}{GAUSS TO SOLDNER.}\HistoricalFoot{}{12*}
\noindent arian triangles that run from the N.-W. border of the country to Bogenhausen communicated to me as soon as possible, reduced, to be sure, to the respective centers, but otherwise unaltered and without adjustment. I do not doubt that the liberal Bavarian government will gladly approve such a communication, especially since I know that Mr. Prof[essor] \textsc{Bohnenberger} has been put in possession of those triangles that connect München and Tübingen. I therefore hope that a similar favor will not be refused to me either. I offer, moreover, to reciprocate.

Should Your Honor not be in possession of the triangles yourself, and also be unable to procure them for me without too much trouble for yourself, I ask you at least for a hint as to the way by which I can obtain them. Most desirable of all, of course, would be for the Bavarian government \textls[120]{soon} to order a publication of \textls[120]{all} the triangles of the first order, and thereby also to encourage the other states, where similar measurements have been carried out with good means, to follow its example. The more all these measurements gradually come to be linked with one another, the more they belong to the whole of educated Europe, to the present generation and to posterity, and they should therefore also be brought into its actual possession by being printed.

Our government is not disinclined to have the Hanoverian triangles continued westward, whereby they will join up with \textsc{Krayenhoff}'s (which, as is well known, have been \textls[120]{printed}) and thereby with the French and English ones. The Prussian measurements are, it is true, already connected through \textsc{Tranchot}'s triangles with those of the Fr[ench] arc measurement, but \textsc{Tranchot}'s triangles have not been made public and are therefore as good as nonexistent for the public, and Gen[eral] \textsc{von Müffling} himself possesses them only in an incomplete form (reduced, as it seems, by \textsc{Delambre}'s repugnant method to the chord angles, and these already adjusted to the sum \(180^0\); in a similar form I possess some triangles measured by \textsc{Epailly} in Ostfriesland), whereby they lose all higher scientific value. --- In the Hessian measurements a 12-in[ch] theodolite by \textsc{Ertel}, quite similar to mine, is used. For our large connecting triangles only heliotrope light was employed.

On various other matters I reserve it for another time to converse with
\clearpage\SourceLeaf{101}\HistoricalHead{92}{L}{MISCELLANEOUS.}
\noindent you, and add only the assurance of the great esteem with which I am your obedient servant

\indent Göttingen, 12 November 1823.\hfill C. F. \textsc{Gauss}.

\bigskip\bigskip
\begin{center}[2.]\end{center}
\begin{flushright}Göttingen, 21 January 1824.\end{flushright}
Your Honor's kind preliminary communications[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{See \textsc{Soldner}'s letter to \textsc{Gauss} of 26 December 1823, printed in F. J. \textsc{Müller} loc. cit., S. 136---137.]}\endgroup], concerning the Bavarian measurements, have been very welcome to me, and have already afforded several comparisons, which have turned out very satisfactorily. I find, e.g., the log[arithm] of the side Taufstein-Orb, derived from the Danish baseline through the whole series of my triangles a[nd] through \textsc{Gerling}'s triangles, in toises 4,2892383\SourceUncertain{,}{.} according to you 4,2892335. Difference 0,0000048. Further, the azimuth of the Feldberg at the Taufstein\SourceUncertain{,}{.} derived from the orientation of my triangles obtained by the t[ransit] i[nstrument] of the Gött. observatory, \(60^0\,35'\,7\overset{\prime\prime}{,}976\)\SourceUncertain{,}{.} according to you \(60^0\,35'\,1\overset{\prime\prime}{,}5\). Difference \(6\overset{\prime\prime}{,}476\). Further, the geogr[aphical] position from my measurements, taking Göttingen \(=\) \(51^0\,31'\,48\overset{\prime\prime}{,}7\)

\begin{center}\small
\begin{tabular}{@{}l@{\quad}r@{\,}r@{\,}r@{\quad}c@{\quad}r@{\,}r@{\,}r@{\quad}r@{}}
 & \multicolumn{3}{c}{\footnotesize Latitude} & {\footnotesize From the Bav. meas.} & \multicolumn{3}{c}{\footnotesize Longitude fr. Göttingen} & {\footnotesize hence München from Göttingen}\\
Orberreisig & \(50^0\) & \(11'\) & \(25\overset{\prime\prime}{,}466\) & \(-1\overset{\prime\prime}{,}966\) & \(-0^0\) & \(33'\) & \(30\overset{\prime\prime}{,}979\) & \(+1^0\,37'\,51\overset{\prime\prime}{,}221\)\\
Taufstein & \(50\) & \(31\) & \(6{,}385\) & \(-\SourceUncertain{1{,}785}{1.785}\) & \(-0\) & \(42\) & \(16{,}788\) & \(51{,}212\)\\
Feldberg & \(50\) & \(13\) & \(59{,}997\) & \(-1{,}797\) & \(-1\) & \(29\) & \(9{,}241\) & \(51{,}459\)\\
Kreuzberg & \(50\) & \(22\) & \(17{,}071\) & --- & \(+0\) & \(2\) & \(14{,}943\) & ---\\
Mannheim & \(49\) & \(29\) & \(15{,}530\) & \(-2{,}090\) & \(-1\) & \(29\) & \(0{,}298\) & \(51{,}402.\)\\
\end{tabular}
\end{center}

I have derived the numbers relating to Mannheim from the Darmstadt triangles communicated to me in full since my last letter through the kindness of Mr. \textsc{Eckhardt}\SourceUncertain{,}{.} which I have attached to the position of the Feldberg and the Dünsberg inferred solely from the Hessian measurements, thus without any intervention of the Prussian measurements. This calculation at the same time gave the logar[ithm] of the Darmstadt baseline Darmstadt-Griesheim in toises, inferred from the Danish baseline, as 3,5994562,
\clearpage\SourceLeaf{102}\HistoricalHead{93}{R}{GAUSS TO SOLDNER.}
\noindent while the direct measurement gave 3,5994560, diff[erence] \(=\) 0,0000002. \textsc{Gerling} has intersected the Kreuzberg (observatory) from the Inselsberg and from the Milseburg, though only a few times, and on this my calculation is based\SourceUncertain{,}{.} the result of which I have added for any comparison you like with the Bavarian one.

I must also remark:

\noindent\hangindent=1.5em\hangafter=0\llap{1.\ }that the length of the Danish baseline is given only provisionally, since the mea\SourceUncertain{ss}{s}uring rods are still to be compared with the toise standard recently received from Paris; moreover, it has not yet been reduced to sea level; this latter reduction, however, will be only small and will presumably diminish still further the above difference for the line Taufstein-Orberreisig.

\noindent\hangindent=1.5em\hangafter=0\llap{2.\ }Also the connection of my triangle system is not yet perfect, and it will become still more so once some further angles have been measured on the Danish side.

\noindent\hangindent=1.5em\hangafter=0\llap{3.\ }In the Hessian triangles used, too, in some cases only 2 angles have been measured so far; in particular the stations Meisner a[nd] Knill have not yet been visited.

You see that\SourceUncertain{,}{.} once all the measurements have been completed, the Bavarian measurements will come into a fine connection with the northern ones. The actual connecting side is Orb-Taufstein; the Feldberg is properly not an Electoral Hessian station, but has so far only been intersected from the Bergerwarte a[nd] the Taufstein (not, as incorrectly indicated in my drawing, from Johannisberg), and will shortly also be intersected from the Dünsberg. It would be desirable that the Feldberg itself should also still be made a station and the directions to the Dünsberg and the Taufstein be observed from it. Perhaps, however, the Bavarian trigonometrical surveyors have already done this, although the Dünsberg does not belong to their system, since the latter point is made visible by a signal.

The connection of my measurements with the Bavarian ones now makes my desire to come soon into possession of the latter[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Among \textsc{Gauss}'s posthumous papers there is an autographically printed booklet \textit{Resultate des Hauptdreiecksnet\SourceUncertain{s}{z}es über das Königreich Bayern} with the results of the measurements, and with it a sheet bearing a drawing in \textsc{Gauss}'s hand, headed \textit{Würtembergsche Dreiecke und deren Verbindung mit den Bayrischen und Badischen.}}\endgroup] all the more ar-
\clearpage\SourceLeaf{103}\HistoricalHead{94}{L}{MISCELLANEOUS.}
\noindent dent, since I would like to compute all the measurements by one and the same method and with the same fundamental quantities. You give me hope of this, and I would consider myself greatly obliged thereby. My last letter, which sets out the reasons for my wish in still greater detail\SourceUncertain{,}{.} you may produce for this purpose as you see fit, since Prof[essor] \textsc{Schumacher} only wishes that there should be no talk \textls[120]{publicly} of the difference between the calculated and the measured latitudes until he himself takes occasion to speak of it.

I do not know the extent of the Bavarian measurements well enough to be able to judge whether it would not be too immodest on my part to ask for a copy of the angles of all the principal triangles. In that case I now restrict my wish to the western half only, through which partly the astron[omical] points Bogenhausen, Darmstadt a[nd] Tübingen, partly all the Würtemberg measurements come into connection with my measurements. I ask \textls[120]{only} for the angles of the \textls[120]{principal} triangles, as they were actually measured, i.\ e. reduced to centers, to be sure, but \textls[120]{not} adjusted. Nor do I ask for \textls[120]{any calculations at all}. Finally, I repeat my offer to communicate to you with pleasure everything you may wish to have of my own measurements, which, incidentally, are to be published in detail in due course. My calculations are based on the dimensions of the terrestrial spheroid computed by \textsc{Walbeck}.

With \textsc{Schumacher} I have arranged the corresponding observations of about a dozen zenith stars. However, the weather has so far been very unfavorable, and since these stars will soon culminate in the daytime, I doubt\SourceUncertain{,}{.} that we shall obtain a sufficient number of observations. \textsc{Bessel} has also been advised of it. In that case we shall afterwards undertake a new series, and if you are inclined to take part in these observations as well, I shall send you the list shortly. Zenith stars almost entirely remove the doubts that can otherwise still arise on account of refraction and flexure, and the simultaneity of the observations makes us independent of the uncertainties in the aberration, the wavering of the earth's axis\SourceUncertain{,}{.} the precession a[nd] proper motion, as well as of the fear that small unknown anomalies might still be present.
\clearpage\SourceLeaf{104}\HistoricalHead{95}{R}{GAUSS TO SOLDNER.}
\noindent I am therefore curious about the results. The observations with the zenith sector in Göttingen and Altona are still to be made in the future.

I believe I already remarked in my previous letter that the Hanoverian, Danish a[nd] Electoral Hessian triangles were measured with entirely identical instruments, i.e. 12\,inch \textsc{Ertel} theodolites; the Prussian measurements were made with an 8\,inch so-called astronomical theodolite. In my angle measurements I find on average the \textls[120]{mean} error with \(n\) repetitions \(=\frac{3.''3}{\surd n}\), or the so-called probable error \(=\frac{2.''2}{\surd n}\). In the Electoral Hessian one it is somewhat larger. Regarding the Danish ones I have not yet made any tests in this respect.

The weather here has been exceedingly unfavorable for some weeks, and I have seen the comet only a couple of times (last only for moments on the evening of the 16th) but have so far not yet been able to observe it. With more favorable weather it could otherwise now be observed quite well in the meridian at the lower culmination, and soon for some days at both culminations.

To your friendly remembrance I commend myself most obediently
\begin{flushright}C. F. \textsc{Gauss}.\end{flushright}

\bigskip\bigskip
\begin{center}REMARK.\end{center}
{\small In the \textsc{Gauss} archive there are 10 letters from \textsc{Soldner} to \textsc{Gauss} from the years 1814---1823, which are printed in the work of F. J. \textsc{Müller} named above, S. 88, on S. 112---137. It follows from them (see loc. cit. S. 115, 122, 131, 135) that \textsc{Gauss} addressed letters to \textsc{Soldner} on 22 December 1814, further before 21 January 1820, before 13 May 1821 and before 26 December 1823. Of these four letters only the last (dated 12 November 1823) is extant; it was found, together with one later letter, around the year 1914 among the files of the Cadastral Bureau in München. O. \textsc{Perron} has collated the above printing of these two letters of \textsc{Gauss} to \textsc{Soldner} with the manuscripts now located in the State Survey Office at München.\par
\begin{flushright}\textsc{Schlesinger}.\end{flushright}}

\begin{center}\rule{8em}{0.4pt}\end{center}
\clearpage\endgroup
\GaussFitTablesfalse
%% ---- begin parts/varia_20_spehr_105_116.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{105}\NoSourceHead
\pdfbookmark[0]{20. Six Letters to Friedrich Wilhelm Spehr on the Braunschweig Land Survey 1828—1832.}{en-div-varia_20_spehr_105_116-0}\hypertarget{en-div-varia_20_spehr_105_116-0}{}\zlabel{en-div-varia_20_spehr_105_116-0}\begin{center}\textbf{\Large 20.\ Six Letters to Friedrich Wilhelm Spehr\\ on the Braunschweig Land Survey 1828---1832.}\end{center}

\begin{center}\footnotesize\textbf{[Manuscripts in the State Library in Wolfenbüttel]}\\[-2pt]\rule{0.45\textwidth}{0.4pt}\end{center}

\begin{center}[1.]\end{center}

\noindent\hspace*{8em}Well-born Sir\\
\hspace*{8em}Highly honored Professor.

To Your Honor's esteemed letter I reply with pleasure that, for your triangulation of the Duchy of Braunschweig, I will very gladly communicate to you very gladly from the results of my arc-measurement triangulations whatever will be necessary for that purpose.

In the meantime, in accordance with your wish, I send the figures relating to Lichtenberg.

\begin{list}{}{\leftmargin=2.4em\rightmargin=2.4em\itemsep=0pt\parsep=0pt\topsep=2pt}
\item[]\hspace*{2.4em}I find: azimuth of Lichtenberg at the center of the Andreas Tower in Braunschweig (counted from the true meridian of the Andreas Tower\ \dotfill\ \makebox[8em][l]{\(44^0\,35'\,54''\,51\),}
\item[]Distance\ \dotfill\ \makebox[8em][l]{11737,39 toises.}
\end{list}

These figures refer to the triangulation point Lichtenberg. For the center of the tower ruin lying at some distance (about 300 paces) east of it, one has

\begin{list}{}{\leftmargin=2.4em\rightmargin=2.4em\itemsep=0pt\parsep=0pt\topsep=2pt}
\item[]Azimuth at the Andreas Tower\ \dotfill\ \makebox[8em][l]{\(44^0\,16'\,37''\,8\),}
\item[]Distance\ \dotfill\ \makebox[8em][l]{11656,8 toises.}
\end{list}

All my results are in an entirely different form, from which the above figures first had to be derived by some calculations, for which I had not found time earlier; hence some delay in this reply.

For the present I add the following remarks. I have had two principal triangulation points on Braunschweig territory; the one is the Lichtenberg given above; it is marked by a stone pedestal,
\clearpage\SourceLeaf{106}\HistoricalHead{97}{R}{BRAUNSCHWEIG LAND SURVEY.}\HistoricalFoot{XII.}{13}
\noindent and stands on a hill\SourceUncertain{,}{.} which bears the name Cruxberg and may have about the same height as the part of the range where the ruin lies (the two places were not mutually visible in 1822 because of the woods between them\SourceUncertain{,}{.} and it was not important enough\SourceUncertain{,}{.} to make an opening through the woods for that reason). --- The second triangulation p[oin]t was near Ammensen on the easternmost part of the Hils ridge, called \textls[120]{Amtmannshay} there.

Here a signal tower some 30 feet high had been erected, and the actual triangulation point was likewise marked by a stone pedestal. That signal tower was destroyed a couple of years ago (presumably in order to steal the wood a[nd] iron), and likewise the stone pedestal too. But in September of this year I had the stone pedestal set up anew by one of the officers assigned to me as assistants, and the identity of the place has been established to within 1---2 inches. The pedestal near Lichtenberg was still standing undamaged at least last summer, according to a letter from the mounted forester there.

\begin{center}
\begin{tikzpicture}[line width=0.6pt,scale=0.9]
% cap with point
\draw (-0.35,2.0) -- (0,2.35) -- (0.35,2.0);
\draw (0,2.35) -- (0,2.45);
\draw (-0.12,2.2) -- (0.12,2.28);
% shaft
\draw (-0.35,2.0) rectangle (0.35,1.0);
\draw (-0.35,1.0) -- (0.35,1.0);
% hatching
\foreach \y in {1.15,1.3,1.45,1.6,1.75,1.9}
  \draw (-0.28,\y) -- (0.28,\y+0.1);
% struts
\draw (-0.35,1.0) -- (-1.0,-0.05);
\draw (-0.25,1.0) -- (-0.8,0.0);
\draw (0.35,1.0) -- (1.0,-0.05);
\draw (0.25,1.0) -- (0.8,0.0);
% ground with small arch
\draw (-1.4,-0.15) .. controls (-1.1,-0.05) and (-0.9,0.0) .. (-0.7,-0.1)
      .. controls (-0.5,-0.2) and (-0.3,0.0) .. (-0.08,0.0)
      -- (-0.08,0.12) arc (180:0:0.08) -- (0.08,0.0)
      .. controls (0.3,0.0) and (0.5,-0.2) .. (0.7,-0.05)
      .. controls (0.9,0.05) and (1.2,0.0) .. (1.45,0.05);
\end{tikzpicture}
\end{center}

These two points are laid down with the utmost precision; they form the side of two triangles, inasmuch as on the one side the Brocken house tower, on the other a p[oin]t on the Deister is connected with it.

In addition, a number of other points in the Braunschweig territory are partly determined, partly determinable from the existing measurements, although, since these were determined only incidentally, as it were, with unequal precision. The Andreas Tower in Braunschweig, although not a principal triangulation point, nor a station for the finest measurements, is nevertheless determined by my intersections from the Brocken, Lichtenberg a[nd] Deister with almost the same precision as the principal triangulation points\SourceUncertain{,}{.} and therefore probably certain to within \textls[120]{a fract[ion] of a foot}. A precision of 1---2 feet could probably be attributed to several more points, and the Lichtenberg ruin, too, might not be much less precise. Quite a large number of points can be set down as accurate to within about 5 feet, and if the limits are set somewhat wider still, then \textls[120]{almost all} towers in the western part of the northern half of the duchy, i.e. what lies west of the roads from Braunschweig to Lutter am Bar[enberge] a[nd] Celle, would probably be determined or determinable. (In the southern part the new tower of Naensen is determined with much precision.)
\clearpage\SourceLeaf{107}\HistoricalHead{98}{L}{VARIA.}
I would accordingly leave it to you\SourceUncertain{,}{.} whether you might perhaps be able to arrange that the district offices concerned be charged as a duty with quite special care for the conservation of the two principal places near Lichtenberg a[nd] Ammensen, since in them you find the most secure reference points of all. For my own measurements they are henceforth only of subordinate interest, but for you yourself they are of great importance.

Further communications can wait for the present, and for them it will also be necessary that I first be informed in what spirit and with what means you intend to carry out the triangulation. \textls[120]{Astronomical} observations you can dispense with entirely, since I will gladly communicate to you everything necessary in this respect, even with much greater precision than could be attained elsewhere than at a fixed observatory. But in the actual principal angle measurements, in my judgment, nothing ought to be spared in order to obtain so great a precision\SourceUncertain{,}{.} that the measurement acquires \textls[120]{a lasting value}. In fact the costs are, comparatively, not so greatly increased thereby, and it would be an everlasting pity if through untimely economy the measurements received a subordinate character. The theodolite with which I measured all my principal angles, by \textsc{Reichenbach}, 12 inches in diameter, gives the angles to fractions of a second with due care, cost only 800 gulden (light money), and some alterations, which would bring no essential disadvantage\SourceUncertain{,}{.} but rather essential advantage, would reduce even this price further. In return, with a good instrument one accomplishes the same and more in much shorter time\SourceUncertain{,}{.} than with a bad one in much longer time or never.

Repeating once more the offer of my readiness to contribute gladly to the perfection of your work\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Since, for the detailed survey of several parts of the Hanoverian territory, several more measurements are still to be made near the borders, perhaps even the measurements on both sides could mutually lend each other a hand, namely if both are carried out with equal precision.}\endgroup{}, I remain with perfect esteem

\smallskip
\noindent\hfill Your Honor's\hspace*{8em}\par
\noindent\hspace*{\parindent}Göttingen, 18 November 1828.\hfill most obedient servant\hspace*{1.5em}\par
\noindent\hfill C. F. \textsc{Gauss}.\hspace*{3em}
\clearpage\SourceLeaf{108}\HistoricalHead{99}{R}{BRAUNSCHWEIG LAND SURVEY.}\HistoricalFoot{}{13*}
\begin{center}[2.]\end{center}
\noindent\hspace*{9em}Well-born Sir\\
\hspace*{9em}Most highly honored Professor.

In consequence of the request of the Survey Commission and of the wishes you made known to me, immediately after your visit here I ordered a 12-inch repeating theodolite, quite similar to the one with which I myself measured the principal angles in my triangulation, from the mechanical institute of Mr. \textsc{Ertel} in München. Since I see from a reply recently received from there that you can already expect that instrument in July of this year (just as I can a similar one ordered by me at the same time), I believed that it would be agreeable to you to receive this news. Mr. \textsc{Ertel} thinks he can dispatch the instrument already toward the end of June; meanwhile such estimates seldom turn out exactly right.

On this occasion I repeat once more that I am gladly ready to contribute whatever depends on me to the facilitation and perfection of your survey. Also, in my own measurements several more principal stations will occur near the Braunschweig border, which can be connected with yours.

With great respect I remain

\noindent\hspace*{18em}Your Honor's

Göttingen, 4 April 1829.\hfill most obedient servant\hspace*{1em}

\noindent\hfill C. F. \textsc{Gauss}.\hspace*{3em}

\bigskip\bigskip
\begin{center}[3.]\end{center}
\noindent\hspace*{9em}Well-born Sir\\
\hspace*{9em}Most highly honored Professor.

Since Your Honor expresses in your esteemed letter the wish to receive \textsc{Krayenhoff}'s work[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{C. R. \textsc{Th. von Krayenhoff}, \textit{Précis historique des opérations géodesiques et astronomiques faites en Hollande}, La Haye \SourceUncertain{1815}{1816}.]}\endgroup] for inspection, and I do not know whether the library here has it, my own copy is
\clearpage\SourceLeaf{109}\HistoricalHead{100}{L}{VARIA.}
\noindent gladly at your service for a few weeks, and I send it herewith. Perhaps you would be glad, as regards a remarkable passage p. 17, as well as the changes written in here and there, which K. applied for the adjustment a[nd] which are gathered from comparison with the \textit{Tableau définitiv}\SourceUncertain{,}{;} to have your attention drawn to them. Some alterations are very large, e.g. at the station Onstwedde\SourceUncertain{,}{-} p. 83.

A few days ago I received from Munich the 8-inch theodolite ordered as early as last year, which has turned out very handsomely. The 12-inch one, ordered later at the same time as yours, \textsc{Ertel} promises to complete, like yours, at the end of July, provided he \textls[120]{is not held up too much with the optics}, i.e. provided he receives the glasses from the \textsc{Utzschneider} institute in good time.

One of the officers working under my direction is at present occupied in the Hildesheim district, where he also needs one or a couple of stations on Braunschweig territory for angle measurements. One is on the Schildberg near Seesen, where, with the owner's permission, he has driven in a moderate-sized post to mark the station a[nd] for back-sighting. He wrote to me recently that he had learned that the burgomaster there, \textsc{Dieterichs}, had taken great offense at this a[n]d had wanted to have the post, erected on foreign territory, pulled out, but had been held back from doing so by the persuasion of friends of the officer. As far as I know, this post has for its part already been intersected again from the other stations; but since it can in any case be useful to you that this station, which is very sharply determined, be preserved, you or the Survey Commission could probably arrange for this post to be especially commended to the protection of the magistrate there. A second station will perhaps still have to be occupied in the neighborhood of Gandersheim.

I hope that you have not, after all, given up your earlier idea of choosing a principal station on the Elm. It would form a good triangle with Lichtenberg a[nd] the Brocken (where my station is close to the center of the tower and its position relative to the periphery is determined), a[nd] it would probably again form a fine triangle with the Brocken a[nd] a station on the Schlossberg of Blankenburg, whose angles could easily be measured by heliotrope light. At Huyseburg, I fear, you will
\clearpage\SourceLeaf{110}\HistoricalHead{101}{R}{BRAUNSCHWEIG STATE SURVEY.}
\noindent find still much greater difficulty for setting up than on the Andreas tower in Braunschweig.

The station near Broizen is well known to me; I measured the angles there with a sextant as early as the y[ea]rs 1803---1805, a[nd] can presently, once you have gathered a richer a[nd] more accurate harvest with the theodolite, name for you all the visible points, with the possible exception of the more distant ones on the east side.

I myself shall be present in Göttingen for the greater part of the summer, perhaps making only one excursion to Westphalia for 10---14 days, at the end of this month or in the next, and a somewhat longer one in September.

\noindent\hspace*{\parindent}Remaining with the highest respect\par
\noindent\hspace*{0.55\linewidth}Your Honor's\par
\noindent\hspace*{\parindent}Göttingen, 18 June 1829.\hfill most obedient servant\hspace*{1em}\par
\noindent\hfill C. F. \textsc{Gauss}.\hspace*{3em}\par

\bigskip
\begin{center}[4.]\end{center}
\noindent\hspace*{0.24\linewidth}Honored Sir\par
\noindent\hspace*{0.24\linewidth}Most highly esteemed Professor.\par

The news in your esteemed letter of the impending actual commencement of the trigonometric survey of the Duchy of Braunschweig I received with all the livelier pleasure, the more the prevailing circumstances seemed to make its execution doubtful at present; I therefore heartily congratulate you on it.

My triangle point on the Brocken was the middle of the tower on the inn, or more correctly the middle of the marble slab that covers the newel of the spiral staircase at the top. At that time I measured the radii from this center to several points of the outer periphery; unfortunately the sheet presenting the results is mislaid at this moment --- the search for it has somewhat delayed my reply --- I am, however, certain that it must still exist; in any case it can be reconstructed from the original measurements, and I shall communicate it to you in due course. Moreover, this deviation of the center of the instrument from the center of the tower amounts to only a little over an inch.
\clearpage\SourceLeaf{111}\HistoricalHead{102}{L}{MISCELLANEOUS.}
It will be most welcome to me to receive further news of the progress of your measurement and communication of the measured angles. This year I am having the measurements begun \textls[120]{east} of my arc-measurement triangles. In this region there will doubtless be found several points that could advantageously be connected with your Elm station, so that early knowledge of the angles that determine this station would presently be welcome to me. Has a signal been erected there, and of what form?

The measurements of G[ene]ral v. \textsc{Müffling} begin in the region of Coblenz, where they connect with \textsc{Tranchot}'s triangles; how far they extend at this moment I do not know; I possess the triangles as far as Berlin. The Brocken a[nd] the northern cathedral tower of Magdeburg are the only points of this chain that lie within the range of your measurements.

I enclose here the azimuths of some points as seen from the Brocken; they are actually not the true azimuths, but the angles with a parallel to the Göttingen meridian:

\noindent\hspace*{\parindent}\begin{tabular}{@{}r@{}c@{\ }l@{}}
\(5^0\,10'\) & & Inselsberg house\\
18\phantom{.1}7 & & Struth (church t[ower] n[ear] Mühlhausen\SourceUncertain{)}{faint mark}\\
57.35 & & Hercules\\
63.15 & & Plesse\\
\begin{tabular}{@{}r@{}}97.\phantom{1}8\\97.11\end{tabular} & \(\left.\vphantom{\begin{tabular}{c}A\\A\end{tabular}}\right\}\) & \begin{tabular}{@{}l@{}}Double tower; at that time taken for Gandersheim, but is not\\Gandersheim (recommended to your attention). Perhaps Gittelde?\end{tabular}\\
141.12 & & Sutmer tower n[ear] Goslar\\
145.58 & & Otfresen\\
147.15 & & Lichtenberg triangle point\\
171.45 & & Heiningen\\
171.53 & & Wolfenbüttel church t[ower]\\
172.19 & & Braunschweig Andreas\\
172.26 & \(\left.\vphantom{\begin{tabular}{c}A\\A\end{tabular}}\right\}\) & \begin{tabular}{@{}l@{}}Very brightly shining object (recommended to your attention)\\perhaps windows of a greenhouse\end{tabular}\\
176.53 & & Pointed tower\\
\begin{tabular}{@{}r@{}}235.13\\\(*\)235.14\end{tabular} & \(\left.\vphantom{\begin{tabular}{c}A\\A\end{tabular}}\right\}\) & Huyseburg\\
\begin{tabular}{@{}r@{}}241.42\\241.43\end{tabular} & \(\left.\vphantom{\begin{tabular}{c}A\\A\end{tabular}}\right\}\) & Magdeburg
\end{tabular}
\clearpage\SourceLeaf{112}\HistoricalHead{103}{R}{BRAUNSCHWEIG STATE SURVEY.}
\noindent\hspace*{2.5em}\begin{tabular}{@{}r@{\qquad}l@{}}
249.39 & Halberstadt\\
270.54 & Quedlinburg\\
\llap{\(\ast\)}278.53 & Hüttenrode\\
282.39 & Petersberg n[ear] Halle.
\end{tabular}

I further remark that I have connected the two directions marked with \(\ast\) very accurately with the principal directions, or, as I call it, have taken them into my system of measurement; I would therefore suggest that you do the same, in order to make our measurements all the more comparable. My principal directions were Inselsberg, Hohehagen, Hils a[nd] Lichtenberg, all four of which had to be made visible by heliotrope light. If, therefore, you do not perhaps also intersect the t[riangle] p[oin]t Lichtenberg by heliotrope light, a connecting point of our measurements would be lacking without bringing in Huyseburg or Hüttenrode, since I intersected Braunschweig with only a small number of repetitions. To avoid all error, I further remark that at Huyseburg the middlemost of the towers, or the right-hand part of the double tower, is meant.

\begin{center}
\begin{tikzpicture}[x=0.015cm,y=0.015cm,line width=0.7pt,line cap=round,line join=round]
% base of the building, top edge slightly wavy
\draw (22,60) -- (22,0) .. controls (100,3) and (180,-2) .. (250,2) -- (250,60);
\draw (22,60) .. controls (90,58) and (160,63) .. (250,60);
% short strokes left and right of the roof line
\draw (0,52) -- (22,60);
\draw (255,62) -- (270,45);
% the two pointed towers with the low block between them
\draw (32,60) -- (32,90) -- (40,125) -- (48,90) -- (48,60);
\draw (32,90) -- (48,90);
\draw (48,75) -- (67,75);
\draw (67,60) -- (67,90) -- (77,130) -- (87,90) -- (87,60);
\draw (67,90) -- (87,90);
% the cross above
\draw (77,180) -- (77,205);
\draw (72,199) -- (82,201);
% the domed tower
\draw (202,60) -- (202,95);
\draw (230,60) -- (230,95);
\draw (197,98) -- (237,98);
\draw (197,98) .. controls (198,118) and (236,118) .. (237,98);
\draw (217,116) -- (217,130);
\fill (217,130) circle (2);
% legend
\node[anchor=west,font=\footnotesize] at (320,95) {(drawn from memory.)};
\end{tikzpicture}
\end{center}

I too carried with me in the years 1822---1825 a very large mirror, to which I gave the required direction with the greatest precision by a most simple procedure, and which often rendered me good service, especially at very great distances or in regions filled with moor smoke. You will only have to take careful heed not only that the auxiliary mirror has first been accurately adjusted in accordance with the two mathematical conditions that its position must satisfy, but also that this adjustment is not disturbed again in transport. Perhaps in this respect it would be more advantageous if the large mirror were entirely separate from its setting apparatus, or at least were separated from it when packed.

\medskip
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\medskip

I must come back once more to the Brocken measurements. Here are also the azimuths (understood as above) of some stations of
\clearpage\SourceLeaf{113}\HistoricalHead{104}{L}{MISCELLANEOUS.}
\noindent Lieutenant \textsc{Hartmann} from last year, at which posts have been erected that you (insofar as they are still standing, which can at least be presumed of some) will probably be able to intersect under favorable circumstances with the powerful telescope of the \textsc{Ertel} theodolite. On the Festberg your own signal stands in any case.

\smallskip
\noindent\hspace*{\parindent}\begin{tabular}{@{}l@{\,}l@{}}
\(150^0\,36'\) & \(\left\{\begin{tabular}{@{}l@{}}Hamberg bei Kniestedt (Platz nahe an der Braunschweigschen\\Grenze, der eine sehr reiche Aussicht beherrscht)\end{tabular}\right.\)
\end{tabular}

\smallskip
\noindent\hspace*{\parindent}\begin{tabular}{@{}l@{\quad}l@{}}
\begin{tabular}{@{}l@{}}181.\ \(9\tfrac{1}{2}\)\\181.43\end{tabular} & \(\left.\begin{tabular}{@{}l@{}}Festberg\\Vorberg\end{tabular}\right\}\) in the Braunschweig territory\\[2pt]
167.26 & Harlysberg\\[2pt]
168.\ \ 9 & Spot on the Hohe Weg near Schladen\\[2pt]
148.\ \ 0 & Bärenkopf near Liebenburg (extremely rich view).
\end{tabular}

A great hindrance to the measurements on the Brocken is the rarity of windless days. I have almost always had to have one or a couple of screens held spread out on the windward side.

With distinguished respect I have the honor to remain\par
\noindent\hspace*{.52\textwidth}Your Honor's\par
\noindent\hspace*{\parindent}Göttingen, the 9th of June 1830.\hfill most obedient servant\hspace*{1em}\par
\noindent\hfill C. F. \textsc{Gauss}.\hspace*{3em}\par

\bigskip\bigskip
\begin{center}[5.]\end{center}
\noindent\hspace*{.3\textwidth}Well-born Sir\par
\noindent\hspace*{.3\textwidth}Highly honored Professor.\par

\smallskip
An almost immeasurable quantity of work has set me back extraordinarily in my entire correspondence, and I am still in arrears with the reply to a large number of letters. Please excuse me, therefore, for answering your kind letter so late.

For the communication of the angles measured by you at Lichtenberg and on the Festberg I thank you most kindly. I find that they agree very well with ours, with the exception of the sight to Barwede on the Festberg, which is wrong by more than a degree. But this is naturally due only to a confusion of the object, and indeed, according to the investigations which my son made in Barwede, although only during a short stay and under
\clearpage\SourceLeaf{114}\HistoricalHead{105}{R}{BRAUNSCHWEIG LAND SURVEY.}\HistoricalFoot{XII.}{14}
\noindent very unfavorable weather conditions, it has become very probable that Barwede and Festberg are not mutually visible at all, but that a wood near Möhrse (not far from Fallersleben) lies between them. Next year more exact investigations will be made on this point: provisionally, however, the position of Bawerde is already very well determined.

Then I must also remark that for the sights on the Festberg which my son measured at your request, incorrect names have in part been used. I can now make the correction with confidence, since the points concerned were already determined by me a year ago in consequence of the measurements of M[r.] Lieutenant \textsc{Hartmann}. Namely,

\noindent\hspace*{\parindent}
\begin{tabular}{@{}r@{\ }r@{\ }r@{\ }p{0.68\textwidth}@{}}
\(14^0\) & \(28'\) & \(27\overset{\prime\prime}{,}813\) & is the angle between Brocken and \textls[120]{Lengde} (not Achim)\\
\(19\) & \(10\) & \(27,863\) & .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad Bornum\\
\(15\) & \(\underline{36}\) & \(9,688\) & (not \(13\ 26\ 9,688\) as stood in the manuscript through a slip of the pen) a[ngle] betw[een] Brocken and \textls[120]{Borsheim} (not Hornburg).
\end{tabular}

As regards the determining elements of the side Lichtenberg-Brocken, I am uncertain in which form you wish them. I therefore give them in two forms, just as in general I have carried out the computation of the triangles of the arc measurement in two entirely independent ways.

1) The logarithm of the distance Lichtenberg-Brocken, reckoning the earth's meridian at 40\,000\,000 meters and taking \textsc{Walbeck}'s dimensions of the earth as the basis (cf. my latitude determ[ination] of Göttingen and Altona), is
\[
4,6015606.
\]
\noindent\begin{tabular}{@{}l@{\quad}r@{\ }r@{\ }r@{}}
The azimuth of the Brocken at Lichtenberg & \(327^0\) & \(30'\) & \(59\overset{\prime\prime}{,}257.\)\\
The azimuth of Lichtenberg on the Brocken & \(147\) & \(46\) & \(36,286.\)
\end{tabular}

\noindent Furthermore, for

\noindent\hspace*{\parindent}\begin{tabular}{@{}l@{\quad}l@{\ }r@{\ }r@{\ }r@{\quad}l@{\ }r@{\ }r@{\ }r@{}}
Brocken & Latitude & \(51^0\) & \(48'\) & \(1\overset{\prime\prime}{,}999\) & Longitude east of Göttingen & \(0^0\) & \(40'\) & \(23\overset{\prime\prime}{,}071\)\\
Lichtenberg & & \(52\) & \(7\) & \(22,171\) & & \(0\) & \(20\) & \(33,348.\)
\end{tabular}

\noindent On the other hand,

2) in my procedure of giving the positions of the points by coordinates relative to Göttingen, whose complete theory admittedly requires a treatise of its own, the coordinates are
\[
\begin{array}{l@{\quad}l@{\qquad}l}
\text{of the Brocken} & x=-30310\overset{\mathrm{m}}{,}087, & y=-46418\overset{\mathrm{m}}{,}626\\
\text{of Lichtenberg} & x=-66001,353, & y=-23458,424.
\end{array}
\]
\clearpage\SourceLeaf{115}\HistoricalHead{106}{L}{VARIA.}
The logarithm of the rectilinear distances between the two points in \textls[120]{this projection}, however, is 4,6015611;

furthermore the direction angles of \textls[120]{this straight line} in the projection with respect to the Göttingen meridian are resp.\quad\begin{tabular}[t]{@{}l@{}}\(327^0\,14'\,48\overset{\prime\prime}{,}546\)\\\(147\;\;14\;\;48{,}546.\)\end{tabular}

Finally the observed directions, which therefore refer not to this straight line itself but to the first elements of the projection of the geodesic line (or to the tangents to these in the drawing), are resp.\qquad\qquad\qquad\begin{tabular}[t]{@{}l@{}}\(327^0\,14'\,45\overset{\prime\prime}{,}733\)\\\(147\;\;14\;\;52{,}050,\)\end{tabular}

\noindent since my mode of projection is one in which the similarity in the infinitely small parts is preserved with absolute exactness. The formulas by which the reductions from the latter to the former are computed,
\begin{center}this time\ \begin{tabular}[t]{@{}r@{}}\(+\,2\overset{\prime\prime}{,}812\)\\\(-\,3{,}504,\)\end{tabular}\end{center}
\noindent are gladly at your service on request, as is everything that you may wish to have of the results of my measurements.

\begin{tabular}{@{}l@{\qquad}r@{\qquad}r@{}}
The coordinates of Festberg are & \(-\;\;\;69406{,}765\) & \(-\,47208{,}411\)\\
Braunschweig (Andr[eas] T[ower]) & \(-\;\;\;82417{,}632\) & \(-\,39390{,}457\)\\
Wolenberg signal & \(-\,102753{,}813\) & \(-\,31556{,}860\)\\
Barwede signal & \(-\,111021{,}4\phantom{00}\) & \(-\,56285{,}3.\phantom{00}\)
\end{tabular}

\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .

For today I must close. My son is still here at this moment, since for 6 weeks he has been helping me with the working up of the Lüneburg and Westphalian measurements (which form an enormous mass), but he will shortly travel back to Hannover, and perhaps will also have to go off with the mobilized troops. He sends you his best regards.

With true respect I remain

\noindent\hspace*{.5\textwidth}Your Honor's

\noindent\hspace*{\parindent}Göttingen, the 6th of December 1830.\hfill most obedient servant\hspace*{2em}

\noindent\hfill C. F. \textsc{Gauss}.\hspace*{4em}

P.\,S. I hardly need remark that I acknowledge the communication of your sights (from Huyseburg, Regenstein, Olleberg etc.) with the greatest thanks a[nd] will reciprocate with everything you may wish.
\clearpage\SourceLeaf{116}\HistoricalHead{107}{R}{BRAUNSCHWEIG LAND SURVEY.}\HistoricalFoot{}{14*}
\begin{center}[6.]\end{center}

\noindent\hspace*{8em}Well-born Sir\\
\hspace*{8em}Most highly honored Professor.

With pleasure I fulfill your request by returning to you the sheet sent to me, with the coordinates filled in that are derived from my measurements or those of my assistants. The differences are mostly small, and I have no objection, in most cases, to taking even the greater part of their amount upon my own account. At two places, Wolfelbüttel castle tower and Dungelbeck, the differences are however larger; I have not yet had time to look up on which measurements my determinations are based, and whether the sights are perhaps of such a kind that such an uncertainty would remain. Abbenrode belonged in such a category, since only two sights making a \textls[120]{very} acute angle with each other were available; nevertheless here too the difference is small. I have something to note about two further points: namely, Duttenstedt originally stood in my list with \(-90575{,}2\) \(-24625{,}7\), but has subsequently been corrected to \(-90854{,}3\) \(-24139{,}6\); further, for Königslutter I have \(-80083{,}2\) \(-59506{,}0\). For these two points too I cannot at this moment investigate the cause of this discrepancy, and I have not entered the coordinates on the sheet. In Königslutter there are, I believe, several towers.

I look forward eagerly to the kindly promised communication of your complete coordinates[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Among \textsc{Gauss}'s posthumous papers there is a copy of the extensive result »\textit{Des weiland Professor Dr. Spehrs geodätische Messungen im Herzogthume Braunschweig}«.]}\endgroup], whereby without doubt many of our sights, about which nothing could be conjectured with probability, will also receive their names. Very often it is then found in this way that some points really have been intersected twice, which, however, one previously had no definite reason to assume.

With particular respect I ever remain

\noindent\hspace*{18em}Your Honor's

Göttingen, the 17th of February 1832.\hfill most obedient servant\hspace*{1em}

\noindent\hfill C. F. \textsc{Gauss}.\hspace*{2em}
\clearpage\endgroup

%% ---- begin parts/varia_21_ocean_117.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{117}\NoSourceHead
\pdfbookmark[0]{21. Area of the Great Ocean and of Some Countries.}{en-div-varia_21_ocean_117-0}\hypertarget{en-div-varia_21_ocean_117-0}{}\zlabel{en-div-varia_21_ocean_117-0}\begin{center}{\large\textbf{21. Area of the Great Ocean and of Some Countries.}}\end{center}

\begin{center}[1.]\end{center}

\begin{center}{\small [From a review of the work of E. A. W. v. \textsc{Zimmermann}, \textit{Australien und der Grosse Ocean}, Hamburg 1810, in \textsc{Bertuch}'s Allgemeine geographische Ephemeriden, Bd. 35, S. 48\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Where the surface area of the Great Ocean is stated in the text of v. \textsc{Zimmermann}'s book, S. 11, it is remarked in a footnote that the calculation was carried out by \textsc{Gauss}. v. \textsc{Zimmermann} also had \textsc{Gauss} look over the manuscript of his work \textit{Frankreich und die Freistaaten von Nordamerika, Vergleichung beider Länder, ein Versuch}, Berlin 1795; for in an original letter from \textsc{Gauss} to v. \textsc{Zimmermann} of 19 October 1795, kept in the Braunschweig Landes-Hauptarchiv, \textsc{Gauss} draws attention to a number of errors in the statistical figures given.]}\endgroup].}\end{center}

\{The auth[or] now seeks to delimit the Great Ocean . . . . . , . . . . This great water basin accordingly extends from . . . . to . . . . . ., and amounts, according to the best maps, by the calculation of Prof. \textsc{Gauss}, to 2834000 geogr[aphical] \(\square\)miles, consequently to more than \SourceUncertain{\(\frac{1}{4}\)}{\(\frac{1}{3}\)} of the entire surface of the earth, if, following \textsc{Klügel}'s calculation, one takes the latter \(=\) 8400165.\}

\bigskip
\begin{center}[2.]\end{center}

\begin{center}{\small [E. A. W. v. \textsc{Zimmermann}, \textit{Australien und der Grosse Ocean}, Hamburg 1810.\\(From the Preface.)]}\end{center}

\{In order not to deliver a work that would be wholly unworthy of such an undertaking, I sought out some excellent men to lend me a hand in it. Professor \textsc{Gaus}[s], whose name makes any further commendation superfluous, undertook, out of a friendship of many years, the calculation of the size of several of the most important countries of Australia from some of the newest maps. For this he created methods of his own, about which he will on occasion make something definite known.\}

\begin{center}\rule{4cm}{0.4pt}\end{center}
\clearpage\endgroup

%% ---- begin parts/varia_22_hilfsmittel_118_119a.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{118}\NoSourceHead
\pdfbookmark[0]{22. On a New Aid for Magnetic Observations.}{en-div-varia_22_hilfsmittel_118_119a-0}\hypertarget{en-div-varia_22_hilfsmittel_118_119a-0}{}\zlabel{en-div-varia_22_hilfsmittel_118_119a-0}\begin{center}{\large\textbf{22. On a New Aid for Magnetic Observations.}}\end{center}
\begin{center}\rule{.55\textwidth}{.4pt}\end{center}
\begin{center}{\small Read at the session of the Royal Society on 19 Sept. 1837 [\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Cf. Werke V, S. 352---356.]}\endgroup].}\end{center}
\bigskip

To the celebration of the Georgia Augusta our Society comes, as the daughter appears at the golden festival of the mother, not to express its feelings in elegant speech, but to share the joy of the house and to present a modest gift. According to native custom the daughter indeed brings a simple work of her hands, made in the hours of the night, or a fruit ripened by herself in her own garden. But the feelings of the daughter on the day of honor of the beloved mother, to whom she owes existence, care and prosperity, the feelings of grateful and joyful emotion, are too much one with her being to need words. The mother's day of honor is indeed also the daughter's day of honor.

Since the honor falls to me, at this festive moment and before so brilliant an assembly, of opening in this spirit, with a lecture, the first session of our Society in the new rooms, I am well aware how much I must count on a benevolent indulgence in more than one respect. A lecture from the domain of the exact sciences, in itself already ill suited to such an occasion, and in any case, in my hands, unclothed with the ornament of speech, can at best arouse a particular interest only among those who are themselves more closely familiar with similar endeavors. All the more gratefully will it have to be acknowledged if those, too, who stand farther from these sciences do not deny their honoring attention to a lecture from which I cannot well separate several developments that will perhaps seem dry to them, without becoming superficial, or even unintelligible.
\clearpage\SourceLeaf{119}\HistoricalHead{110}{L}{MISCELLANEOUS.}
The subject of my lecture is a new aid for magnetic observations.

[From here on the wording is identical with that of the paper printed in Werke V, S. 357 ff.: \textit{Über ein neues, zunächst zur unmittelbaren Beobachtung der Veränderungen in der Intensität des horizontalen Theils des Erdmagnetismus bestimmtes Instrument.}]

\bigskip\bigskip
\begin{center}REMARK.\end{center}
{\small The public session of the Society of Sciences on 19 September 1837 took place in celebration of the centenary of the University of Göttingen. E. \textsc{Schering} reports (Abhandlungen der Ges. d. Wiss. Bd. 34, 1887, Mathem. Classe, S. 1 ff., reprinted in \textsc{Schering}'s Werke II, S. 234) that \textsc{Gauss} undertook the lecture in the public session at the express wish of \textsc{Alexander v. Humboldt}, who was also present at that session. The introductory sentences, printed above, of the lecture given by \textsc{Gauss} are taken from the original manuscript kept in the \textsc{Gauss} archive (Section D, manuscripts of printed papers).\par
\hfill\textsc{Schlesinger}.\hspace*{2em}\par}

\bigskip\bigskip
\begin{center}\rule[.5ex]{1em}{.4pt}\hspace{8em}\rule[.5ex]{.4em}{.4pt}\end{center}
\bigskip\bigskip
\clearpage\endgroup

%% ---- begin parts/varia_23_extrait_119b_123a.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{en-native-119b}{}\HistoricalHead{110}{L}{VARIA.}
\pdfbookmark[0]{23. Extract of a memoir containing a new theory of the attractions of a homogeneous body of elliptic spheroidal figure: which will appear in the 2nd Volume of the New Memoirs of the Royal Society of Göttingen.}{en-div-varia_23_extrait_119b_123a-0}\hypertarget{en-div-varia_23_extrait_119b_123a-0}{}\zlabel{en-div-varia_23_extrait_119b_123a-0}\noindent\textbf{23. Extract of a memoir containing a new theory of the attractions of a homogeneous body of elliptic spheroidal figure: which will appear in the 2nd Volume of the New Memoirs of the Royal Society of Göttingen.}

I begin by establishing three general theorems. Let \(\partial s\) be an element of the surface of a body of arbitrary figure; \(PQ\), \(PM\), \(PX\), \(PY\), \(PZ\) straight lines drawn from this element, the first perpendicular to the surface and in the outward direction, the second to the attracted point \(M\). the third, fourth and fifth parallel to the axes of coordinates. Let \(r\) be the distance of the point \(M\) from the element \(\partial s\), further \(MQ\) the angle between the lines \(PM\) and \(PQ\), \(QX\) the angle between the lines \(PQ\) and \(PX\) and so on, \(\pi\) the ratio of the circumference to the diameter, \(X\) the attraction that the whole body exerts on the point \(M\) parallel to the axis of the coordinates \(x\). One will have

\medskip
\noindent\hspace*{\parindent}I.\hfill\(\displaystyle\int\frac{\partial s.\cos MQ}{rr}=-4\pi\quad\text{ou}=0\)\hfill\hbox{}
\clearpage\SourceLeaf{120}\HistoricalHead{111}{R}{ATTRACTION OF A SPHEROIDAL BODY.}
\noindent according as the point \(M\) is interior or exterior to the body.

\medskip
\noindent\hspace*{1.5em}II.\hfill\(\displaystyle\int\frac{\partial s\,.\cos QX}{r}=X.\)\hfill\null

\smallskip
\noindent\hspace*{1.5em}III.\hfill\(\displaystyle\int\frac{\partial s\,.\cos MQ\,.\cos MX}{r}=-X.\)\hfill\null

\medskip
\noindent The integrals must extend over the entire surface of the body. I suppress the proof of these theorems, which is easy to find.

For an elliptic spheroid whose three principal axes are \(A\), \(B\)\SourceUncertain{.}{,} \(C\), the coordinates \(x\), \(y\), \(z\) of any point of the surface are connected by the equation
\[
\frac{xx}{AA}+\frac{yy}{BB}+\frac{zz}{CC}=1.
\]
\noindent Denoting the radical \(\surd\Bigl(\frac{xx}{A^4}+\frac{yy}{B^4}+\frac{zz}{C^4}\Bigr)\) by \(\rho\), one easily finds
\[
\cos QX=\frac{x}{AA\rho},\quad\cos QY=\frac{y}{BB\rho},\quad\cos QZ=\frac{z}{CC\rho}.
\]
\noindent Moreover, \(a\), \(b\), \(c\) being the coordinates of the point \(M\), one has
\[
r=\sqrt{(a-x)^2+(b-y)^2+(c-z)^2},
\]
\noindent and
\[
\cos MX=\frac{a-x}{r},\quad\cos MY=\frac{b-y}{r},\quad\cos MZ=\frac{c-z}{r}.
\]
\noindent Finally
\[
\cos MQ=\frac{1}{\rho r}\left(\frac{(a-x)x}{AA}+\frac{(b-y)y}{BB}+\frac{(c-z)z}{CC}\right).
\]

To express \(\partial s\), we introduce two indeterminates \(p\), \(q\) such that one has
\[
\begin{aligned}
x&=A\cos p\\
y&=B\sin p\cos q\\
z&=C\sin p\sin q
\end{aligned}
\]
\noindent where, to embrace the entire surface, \(p\) must extend from 0 to \(180^0\) and \(q\) from 0 to \(360^0\). One will find, by known procedures, that one must put
\[
\partial s=\partial p\,.\,\partial q\,.\,ABC\,.\,\rho\,.\sin p.
\]
\noindent Thus our three theorems furnish us

\medskip
\noindent\hspace*{1.5em}(1.)\hfill\(\displaystyle\int\!\!\int\frac{\partial p\,.\,\partial q\,.\sin p}{r^3}\left(\frac{(a-x)x}{AA}+\frac{(b-y)y}{BB}+\frac{(c-z)z}{CC}\right)=-\frac{4\pi}{ABC}\quad\text{ou}=0,\)\hfill\null
\clearpage\SourceLeaf{121}\HistoricalHead{112}{L}{VARIA.}
\noindent according as \(M\) is inside the ellipsoid or outside.
\[
\text{(2.)}\qquad\int\!\!\int\frac{\partial p\,.\,\partial q}{r}\cdot BC\,.\cos p\sin p=X
\]
\[
\text{(3.)}\qquad-\int\!\!\int\frac{\partial p\,.\,\partial q\,.\,ABC\,.\sin p}{r^{\SourceUncertain{3}{8}}}(a-x)\left(\frac{(a-x)x}{AA}+\frac{(b-y)y}{BB}+\frac{(c-z)z}{CC}\right)=X.
\]

Since the integrals (2) and (3) cannot be obtained by the \SourceUncertain{known}{connúes, connues} methods, I arrive at them in the following manner. Putting \(X=ABC\xi\), we have
\[
\text{(4.)}\qquad\xi=\quad\int\!\!\int\frac{\partial p\,.\,\partial q\,.\cos p\,.\sin p}{Ar}
\]
\[
\text{(5.)}\qquad\xi=-\int\!\!\int\frac{\partial p\,.\,\partial q\,.\sin p}{r^3}(a-x)\left(\frac{(a-x)x}{AA}+\frac{(b-y)y}{BB}+\frac{(c-z)z}{CC}\right).
\]

Now I consider \(A\), \(B\), \(C\) as particular values of three variables \(\alpha\), \(\beta\), \(\gamma\), connected with one another by the condition that \(\alpha\alpha-\beta\beta\), \(\alpha\alpha-\gamma\gamma\) be constant quantities. One easily concludes from equation (4) that, as \(\alpha\) increases to infinity, \(\xi\) will diminish continually: one therefore has, for \(\alpha\) infinite, \(\xi=0\). I differentiate equation (4) with respect to the variables \(\alpha\), \(\beta\), \(\gamma\), from which it follows, employing the characteristic \(\delta\),
\begin{align*}
\alpha\delta\xi+\xi\delta\alpha&=-\int\!\!\int\frac{\partial p\,.\,\partial q\,.\cos p\,.\sin p\,.\,\delta r}{rr}\\
&=\delta\alpha\int\!\!\int\frac{\partial p\,.\,\partial q\,.\,x\sin p}{r^3}\left(\frac{(a-x)x}{\alpha\alpha}+\frac{(b-y)y}{\beta\beta}+\frac{(c-z)z}{\gamma\gamma}\right)
\end{align*}
\noindent or, putting for \(\xi\) its value drawn from equation (5),
\[
\alpha\delta\xi=\delta\alpha\,.\int\!\!\int\frac{\partial p\,.\,\partial q\,.\,a\,.\sin p}{r^3}\left(\frac{(a-x)x}{\alpha\alpha}+\frac{(b-y)y}{\beta\beta}+\frac{(c-z)z}{\gamma\gamma}\right).
\]
\noindent This equation, compared with equation (1), gives us
\[
\text{(6.)}\qquad\qquad\qquad\qquad\delta\xi=-\frac{4a\pi\delta\alpha}{\alpha\alpha\beta\gamma},
\]
\noindent while \(M\) is inside the body, and
\[
\text{(7.)}\qquad\qquad\qquad\qquad\delta\xi=0,
\]
\noindent while \(M\) is outside the body. Equation (7) teaches us that \(\xi\) remains constant, or the attraction proportional to the mass, for all spheroids whose principal ellipses have the same foci, provided that the point
\clearpage\SourceLeaf{122}\HistoricalHead{113}{R}{ATTRACTION OF A SPHEROIDAL BODY.}\HistoricalFoot{XII.}{15}
\noindent \(M\) does not become interior. The problem of the attraction of a spheroid on any external point therefore reduces to the evaluation of the attraction of another spheroid, described with the same foci and passing through the attracted point. To determine it, let us pass to the other case, where the attracted point is interior. Since one has \(\beta\beta=\alpha\alpha+BB-AA.\) \(\gamma\gamma=\alpha\alpha+CC-AA,\) we shall substitute these values in equation (6), putting at the same time \(\tfrac{A}{\alpha}=t\). From this we draw
\[
\delta\xi=\frac{4a\pi tt\delta t}{A^3\surd\Bigl\{\Bigl(1-\Bigl(1-\tfrac{BB}{AA}\Bigr)tt\Bigr)\Bigl(1-\Bigl(1-\tfrac{CC}{AA}\Bigr)tt\Bigr)\Bigr\}},
\]
\noindent or, restoring the characteristic \(\partial\)
\[
\xi=\tfrac{4a\pi}{A^3}\int\frac{tt\partial t}{\surd\Bigl\{\Bigl(1-\Bigl(1-\tfrac{BB}{AA}\Bigr)tt\Bigr)\Bigl(1-\Bigl(1-\tfrac{CC}{BB}\Bigr)tt\Bigr)\Bigr\}},
\]
\noindent the integral being determined in such a way that it vanishes for \(t=0\), and extended up to \(t=1\), for the given spheroid. One therefore has
\[
\text{(8.)}\qquad\qquad \mathrm{X}=\tfrac{4a\pi BC}{AA}\int\frac{tt\partial t}{\surd\Bigl\{\Bigl(1-\Bigl(1-\tfrac{BB}{AA}\Bigr)tt\Bigr)\Bigl(1-\Bigl(1-\tfrac{CC}{AA}\Bigr)tt\Bigr)\Bigr\}}.
\]

This equation therefore gives the attraction for all points that are not exterior, and since it must be correct up to the surface itself, and since the attraction on an exterior point is already reduced to the attraction on a point of the surface, \textbf{the problem is completely solved}\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{It is superfluous to remark that the attraction parallel to the two other axes is found immediately by exchanging \(a\), \(A\) for \(b\), \(B\) or for \(c\), \(C\).}\endgroup.

Equation (8) shows moreover that, for an interior point, the attraction of all \textbf{similar} and similarly placed spheroids is identical. Supposing therefore such a spheroid divided into layers whose exterior and interior surfaces are similar, it is evident that all the layers exterior to the attracted point produce an attraction equal to zero, so that there remains only the attraction of the core whose surface passes through the attracted point.

\medskip
\noindent\hspace*{\parindent}Göttingen, 5 November 1812.\hfill\textsc{Ch. F. Gauss}.\hspace*{2em}
\clearpage\SourceLeaf{123}\HistoricalHead{114}{L}{VARIA.}
\begin{center}REMARK.\end{center}
Information on the origin of the note printed above is given by the letter from \textsc{Gauss} to \textsc{Laplace} of 5 November 1812, reproduced in Werke X, 1, S. \SourceUncertain{378}{376}, 379, where it is said with reference to the treatise on the attraction of an elliptic spheroid to be presented to the Society of Sciences (Werke V, S. 1 ff.): »I have the honor of offering you here an Extract of what is essential to the problem cited . . .« \textsc{Laplace}, in accordance with the wish of \textsc{Gauss}, communicated this extract to the members of the French Institute who were interested in it (see the letter of reply from \textsc{Laplace} of 20 November 1812, Werke X, 1, S. 380, 381); the manuscript later passed into the possession of M. \textsc{Chasles}, who then gave it to J. \textsc{Bertrand}. The latter namely reports the following in his \textit{Éloge historique de Michel Chasles}, Paris 1892: . . . \textsc{Chasles} brought me in exchange a precious autograph of \textsc{Gauss}. It was the unpublished summary, written for \textsc{Laplace}, of the beautiful memoir on the attraction of ellipsoids. The proof is reduced to the smallest number of lines possible; it seems that \textsc{Gauss} wished, in advance, to surpass in simplicity the much admired memoir of \textsc{Chasles} on the same subject [\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{M. \textsc{Chasles}, \textit{Solution synthétique du problème de l'attraction des ellipsoides etc.}, Comptes rendus \textbf{6}, 1838, S. 902---915 also \textsc{Liouville}'s Journal de Mathém. \textbf{5}, 1840, S. 465---488.]}\endgroup]. This little masterpiece, penned in a fine hand by its illustrious author with a kind of coquetry, is found today in Stockholm among the papers left by Mme. \textsc{de Kowalewski}, who had admired it, and to whom I had made a gift of it«. According to a communication from G. \textsc{Mittag-Leffler} to the undersigned of 8 Oct. 1917, \textsc{Sophie Kowalewski} passed the manuscript in question on during her lifetime to \textsc{Mittag-Leffler}, who keeps it in his library at Djursholm and had \SourceUncertain{the}{dle} kindness to have a photographic reproduction of it made for the \textsc{Gauss} Archive. This reproduction has been taken as the basis of the preceding letter-for-letter printing.

\hfill\textsc{Schlesinger}.

\bigskip
\begin{center}\rule{5em}{.4pt}\end{center}
\bigskip\bigskip
\clearpage\endgroup

%% ---- begin parts/varia_24_benzenberg_123b_126a.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{en-native-123b}{}\HistoricalHead{114}{L}{VARIA.}
\pdfbookmark[0]{24. Two Letters from Gauss to Joh. Friedr. Benzenberg.}{en-div-varia_24_benzenberg_123b_126a-0}\hypertarget{en-div-varia_24_benzenberg_123b_126a-0}{}\zlabel{en-div-varia_24_benzenberg_123b_126a-0}\begin{center}{\Large\textbf{24. Two Letters from Gauss to Joh. Friedr. Benzenberg}}\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Cf. on this the notice of \textsc{Benzenberg}'s work »\textit{Über die Daltonsche Theorie}«, Göttingische Gelehrte Anzeigen, December 1830, Werke V, S. 583---591.]}\endgroup{\Large\textbf{.}}\end{center}
\begin{center}\rule{16em}{.4pt}\\[2pt]
[Manuscripts in the City Library at Bremen.]\\[-4pt]
\rule{16em}{.4pt}\end{center}
\begin{center}[1.]\end{center}
\begin{center}{\textsc{Gauss} to \textsc{Benzenberg}.\quad Göttingen, 25 August 1830.}\end{center}
\begin{center}{Highly esteemed Professor.}\end{center}
{I have received the work you kindly sent me, and offer you my most obedient thanks for it. I have read the}
\clearpage\SourceLeaf{124}\HistoricalHead{115}{R}{GAUSS TO BENZENBERG.}\HistoricalFoot{}{15*}
\noindent compilations contained in it with pleasure, though so far only very cursorily, even though I cannot warm to \textsc{Dalton}'s hypothesis. In my view barometric measurements of mountain heights can hardly decide anything on this question, because the computational constants which should be taken as the basis in computing such measurements must themselves first be derived from just such measurements (at least I do not consider the other methods, by weighing air a[nd] mercury, capable of the same accuracy). I should think that the experience that at considerable distances we do \textls[120]{not} hear cannon shots as 4 reports entirely separate from one another is a complete refutation of \textsc{Dalton}'s hypothesis.

\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par

In accordance with your request I have borrowed for you, for 14 days, from the university library here the volume of the Journal de physique in which \textsc{d'Aubuisson}'s measurements[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{J. F. \textsc{d'Aubuisson},. \textit{Mémoire sur la mésure des hauteurs à l'aide du baromètre}. Journal de physique, t. 70, January 1810, S. 434---475, t. 71, June 1810, S. 1---42 ter.}\endgroup] are found, and send it herewith; when returning it you need make use of the address
\begin{center}\textls[120]{To the Royal Observatory at Göttingen}\end{center}
\noindent alone.

I lament your accident with heartfelt sympathy. You too would probably find me considerably changed in the 9 years since I saw you here with Mr. Prof. \textsc{Brandes}. Happy is he in whom only the laws of the material world hasten aging.

Farewell\hfill\textsc{Gauss}.\hspace*{2em}

Göttingen, 25 August 1830.

I request you to return the package without prepaying the postage, as it travels more safely that way.
\clearpage\SourceLeaf{125}\HistoricalHead{116}{L}{VARIA.}

\bigskip\Needspace{13\baselineskip}
\begin{center}[2.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Benzenberg}.\quad Göttingen, 27 October 1830.\end{center}
\begin{center}Highly honored Doctor.\end{center}
I was just about to remind you of the return of the Journal de physique, for which, since I had borrowed it for only a few weeks, I had already been reminded, when I received the package.\quad .\ .\ .\ .\ .\ .\ .\ .

I had not sent along the second volume of the J[ournal] d[e] ph[ysique], so as not to enlarge the package needlessly, since I supposed that only the first part, containing the facts, could be of particular interest to you. Since, however, you seem to attach such great value to it, I did not wish to refuse to forward this part to you now as well, but must urgently request you to return it again as soon as possible.

Moreover, I must not conceal from you that on closer examination of your work I have found your computation of the barometric heights in \textsc{Dalton}'s hypothesis incorrect, and that this hypothesis, of which you wrongly take M[r.] Dr. \textsc{Olbers} to be an adherent, far from bringing the barometric height of Monte Gregorio closer to the trigonometric one measured by \textsc{d'Aubuisson}, actually removes it somewhat further from it. At moderate heights the difference of \textsc{Dalton}'s hypothesis from the ordinary computation is entirely imperceptible, and at a height of 400 feet would amount not to \(-\,0{,}9\) feet but to \(+\,0{,}01\) feet. In this respect, therefore, you need not regret having given up your project with the Michaelis tower.

I am so overburdened with work that I must now confine myself to this notification, especially since I do not know whether the more detailed exposition would be agreeable to you. Should you, however, desire such, and make your wish known to me when returning the Journal de physique, I am ready to provide it as soon as I can find the time, and I have no doubt of making the error perfectly evident to you.

\medskip
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\clearpage\SourceLeaf{126}\HistoricalHead{117}{R}{GAUSS TO BENZENBERG.\quad STEINHEIL TO GAUSS.}
\begin{center}REMARK.\end{center}
{\small On the occasion of the negotiations conducted in the year 1924, through the mediation of the chief librarian H. \textsc{Schneider} (then at the State Library at Wolfenbüttel), with the Bremen State Archives concerning the manuscripts printed above on S. 73 ff., we were informed by the State Archives that some \textsc{Gauss} manuscripts are also in the possession of the Bremen City Library. Besides the two two letters to \textsc{Benzenberg} printed above, these are a letter to Dr. \textsc{Christian Focke} \SourceUncertain{(}{}the son-in-law of \textsc{Olbers}) of 2 June 1831 and the original manuscript of the treatise \textit{Summarische Übersicht der zur Bestimmung der Bahnen der beiden neuen Hauptplaneten angewandten Methoden} (Werke VI, S. 148 ff.); we shall have occasion to return to the last-named manuscript further below. The City Library has granted permission for photographic reproductions of these manuscripts to be made for the \textsc{Gauss} archive; these have been taken as the basis for the printing of the two letters.\par}
\begin{flushright}{\small\textsc{Schlesinger}.}\end{flushright}

\bigskip\bigskip
\clearpage\endgroup

%% ---- begin parts/varia_25_steinheil_126b_147a.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{en-native-126b}{}\HistoricalHead{117}{R}{GAUSS TO BENZENBERG.\quad STEINHEIL TO GAUSS.}
\pdfbookmark[0]{25. Correspondence between Gauss and Karl August v. Steinheil.}{en-div-varia_25_steinheil_126b_147a-0}\hypertarget{en-div-varia_25_steinheil_126b_147a-0}{}\zlabel{en-div-varia_25_steinheil_126b_147a-0}\begin{center}\textbf{25. Correspondence between Gauss and Karl August v. Steinheil.}\end{center}
\begin{center}[1.]\end{center}
\begin{center}\textsc{Steinheil} to \textsc{Gauss}.\end{center}
\begin{flushright}\(\{\)München, 3rd December 1835.\end{flushright}
\noindent\hspace*{12em}To Your Honor\par
\noindent I have the honor of sending herewith, in the original, the variation observations of the last principal term, as we were in a position to make them here.

The observation room was in the hall of the phys[ical] state cabinet, of nearly 50 feet length and \(40'\) w[idth], situated in the building of the Royal Academy. The vibrations which passing carriages produce in the walls are very considerable; yet with the suspension of the needle chosen by Your Honor they have no visible influence on it, because they act in a vertical direction. The theodolite was set up in such a way that it is separated from the floor. With it, too, the vibrations act vertically and, as was found from the observations, do not change the azimuth. The 4-pound magnetic bar was suspended from a steel
\clearpage\SourceLeaf{127}\HistoricalHead{118}{L}{VARIA.}
\noindent wire of 15 feet length and \(0\overset{\prime\prime\prime}{,}0937\) Par[is] duod[ecimal] lines thickness by means of the screw suspension, and laid with its mechanical axis horizontal to within a few minutes, then surrounded with the box that protects against drafts. The scale, fastened to the stand table of the theodolite, is \(7\overset{\mathrm{m}}{,}3745\) (scale meters) distant from the plane of the mirror. By means of the theodolite the value of one scale division, i.e. of one scale millimeter, was found \(=13\overset{\prime\prime}{,}985\) of arc. Under these circumstances the optical power of the theodolite telescope was too small for one still to be able to estimate \({}^{1}\!/\!{}_{10}\) of a scale division with convenience. Therefore a \textsc{Fraunhofer} telescope of \(29'''\) aperture and 60-fold magnification was provided with a theodolite axis and used. The plane mirror of the needle is so perfect that the image of the scale still appears completely sharp at this strong magnification and considerable distance. The period of oscillation of the needle without added weight, i.e. carrying merely the carrier and mirror, was \(27\overset{\prime\prime}{,}49\). For the sake of greater convenience in noting the time, I brought the time of oscillation, by putting on the transverse rod and small weights, to \(29\overset{\prime\prime}{,}715\) m[ean] seconds of time. Then the position of the scale was noted from \(30''\) to \(30''\). For calming the needle I have made a device of my own, which proved very expedient. Namely, I fastened a 4-pound magnetic bar with a wooden clamp at its middle on an axis which lies parallel to the magnetic axis of the needle, in such a way that the magnetic bar can be turned about this axis and in doing so describes a plane which is parallel to the mirror plane of the needle. If this magnetic bar is placed vertically, then, as is known, it exerts no influence on the needle; but it gains an influence all the greater the more it is inclined to either side, until in the horizontal position it reaches its maximum. One therefore has it completely in one's power to counteract large oscillations rapidly by horizontal positions of the bar, but, in the measure in which the oscillations become smaller, to employ also only small magnetic counterforces by small inclinations of the bar. The axis of rotation of this calming bar lies in the collimation plane and is fastened to the stand table of the theodolite, so that the observer, without taking his eye from the telescope, can calm at any moment. --- That this, however, may not be done during the observations, and also was not
\clearpage\SourceLeaf{128}\HistoricalHead{119}{R}{STEINHEIL TO GAUSS.}
\noindent done, goes without saying. I have still to remark that the theodolite is set up \textls[120]{south} of the needle, while the mire stands to the north and somewhat higher. For illuminating the scale by day I used a concave mirror of glass, which has a diameter of 2 feet\SourceUncertain{.}{,} and brings the image of the nearby window onto the scale. Yet at night the illumination by 2 large \textsc{Argand} lamps is still more agreeable. Quite close on the right side of the observer a \textsc{Liebherr} half-second clock is set up, whose beat is very audible. Thus it seemed to me that convenience and certainty were duly provided for.

I now invited several of my friends and men of the profession to take part in the term observations, and they all complied with great readiness. But only a few days were available for preliminary practice, and some were still altogether inexperienced in observing. In any case it will go better in future. \textsc{Siber} is my special colleague as professor of physics, and moreover now prorector of the university; he therefore could not well be passed over. \textsc{Pauli} is director of the Polytechnic School here. \textsc{Lamont}, as Your Honor knows, is conservator of the observatory in Bogenhausen; \textsc{Schröder}, \textsc{Hierl}, \textsc{Zuccarini} are professors at the university here. \textsc{Lippolt} is my mechanic, \textsc{Schleicher} my cabinet attendant, the last two of whom had to be present during the whole time of observation in case of need or on account of unforeseen events.

We are all quite curious to see the simultaneous observations at other places. Might I ask Your Honor to let me have, through our friend \textsc{Weber}, a print of the curves, or at least of the Göttingen curve?

I hope shortly to have set up a 2nd magnetic apparatus at the observatory on the high Peissenberg, where participation in the term observations is likewise to take place. I shall probably come to absolute determinations only after some time, as also to the experiment with the autographic construction of the magn[etic] deviations.

Soon I shall also be able to send Your Honor a small optical work, in which I show that the spherical aberration and the color dispersion of telescopes can be removed empirically with full exactness by 3 lenses with 2 \textls[120]{variable separations}, provided only that the lenses have approximately
\clearpage\SourceLeaf{129}\HistoricalHead{120}{L}{VARIA.}
\noindent the radii of curvature demanded by the analytical computation. For practice — especially in the construction of large refractors — this subject seems to be of some importance. In a few weeks the first telescope of this kind will be completed. — May Your Honor excuse the haste in these communications.

With the assurance of the most boundless veneration\par
\noindent\hspace*{16em}Your Honor's\par
\noindent\hspace*{22em}most devotedly obedient\par
\noindent\hspace*{25em}\textsc{Steinheil}.\,\}

\bigskip\Needspace{13\baselineskip}
\begin{center}[2.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Steinheil}.\end{center}
\noindent\hspace*{7em}Honorable Sir\par
\noindent\hspace*{7em}Most Highly Esteemed Professor.

For the kind communication of the magnetic observations made there I express to you my most obliged thanks. I cannot deny that it has surprised me just as much as it has pleased me that this very first attempt has already turned out so excellently, although your cooperators had enjoyed only so short an instruction. Do convey to all the participants my grateful and sincere compliment on this.

I will mention only one trifling detail. You count the scale divisions \SourceUncertain{as}{as'} centimeters, whereas we here, and likewise the observers at all other places, have adopted the habit of counting the millimeters. I suppose that you will just as easily accustom yourself to this second manner of counting or \SourceUncertain{writing,}{writing.} and for us, who often have the obss. from many places before us side by side, the trouble, admittedly only very insignificant and somewhat perceptible only through its hundredfold recurrence, of jumping from one register into another (as \textsc{Lichtenberg} once called something of this sort) would thereby be spared.

Mr. \textsc{Meierstein} will have sent you the copy of the extract from the observations here, and from it you will have seen with pleasure the extraordinary agreement. Only the absolute magnitudes are
\clearpage\SourceLeaf{130}\HistoricalHead{121}{R}{GAUSS TO STEINHEIL.}\HistoricalFoot{XII.}{16}
\noindent in München mostly considerably smaller, as has also always been shown before in similar cases. It therefore seems that the mysterious causes of such phenomena may for the most part have their seat in the far north. How interesting it will be when in future the observations in Upsala are added. This time our friend \textsc{Svanberg} had not yet been able to set up his apparatus, since some building arrangements first had to be carried out. Hopefully these will henceforth suffer no delay. There is also hope that later on two other northern places will be added, Helsingfors and Lund. — For Mr. \textsc{Airy}, hitherto in Cambridge\SourceUncertain{.}{,} in future in Greenwich, I recently had to order an apparatus from Mr. \textsc{Meierstein}, as he himself will perhaps have reported to you.

Of the last term, apart from the München observations, only those from Marburg and from the Haag (Obs. Dr. \textsc{Wenkbach}) have come in so far. The former are excellent, and those from the Haag, it is true, still leave much to be desired,, but are nevertheless, as a first attempt, and in consideration of several unfavorable circumstances, already very valuable. Mr. \textsc{Wenkbach} had only a one-pound needle, a weak telescope with a human hair in the focus, and, as it seems, no check mark. On account of the second circumstance only whole scale divisions (millimeters) without fraction are always entered, and the third circumstance seems to be to blame\SourceUncertain{.}{,} that, compared with the other places, the curve for Haag gradually sinks lower and lower, once even unmistakably suddenly. Nevertheless the agreement in detail among all four places is surprisingly great. I am not disinclined to have this term lithographed, especially if interesting observations from other places still come in, namely Copenhagen, Leipzig, Freiberg, Mailand and Sicilien. That will therefore first have to be waited for a while yet.

Since your visit here several more interesting electromagnetic experiments have taken place. The induction impulses, when the human body, say with moistened hands, had been brought into the circuit, also passed through it, as the magnetometer showed, but without any noticeable sensation. At the same time, however, it turned out that the main resistance (which weakens the current) was at the epidermis; for the strength of the current, according to the evidence of the magnetometer, was almost just as great when it had to go from one hand to the
\clearpage\SourceLeaf{131}\HistoricalHead{122}{L}{MISCELLANEOUS.}
\noindent other through the body as when it entered at one point of a hand and left again at another point of the same hand. From this it was concluded that the current would turn out much stronger if entry and exit took place at such parts of the body where the skin is much thinner. This the magnetometer again confirmed completely, but at the same time the sensation was now also very noticeable. Applied to the gums, tongue or palate, one at the same time saw strong flashes; applied to places on the arms that had been rubbed sore, the sensation was extremely painful. But the most important remark of all seems to me to be this, that, applied to both lips, one distinguishes in the most definite way the \textls[120]{direction} of the current, which has never failed in many hundreds of experiments. One always feels the current at \textls[120]{that} lip where the negative current enters, and indeed at this lip \textls[120]{alone}, (somewhat like a sharp wind), insofar as the current is of moderate strength; or at least quite overwhelmingly predominant, if the current becomes very strong\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup. It is moreover most remarkable that, while the effect on the magnetic needle keeps almost exactly the same magnitude, whether one moves the coil quickly or slowly, (as is in accordance with the theory and has already been stated publ[icly] by me repeatedly before), the physiological effect depends essentially on the speed of the manipulation, so that one can rise at will from complete imperceptibility to unbearable strength. This now also sheds more light on the behavior of ordinary (frictional) electricity. We have also experimented a great deal on the electromagnetic effect of the latter (as is well known, \textsc{Colladon}[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\endgroup] first saw [this] effect, which, however, was at first doubted by many, but has later also been confirmed by \textsc{Faraday}[\begingroup\GaussNewcommand{\thefootnote}{\dag)}\footnotemark\endgroup]). Our experiments succeeded excellently,\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotetext{One could use this circumstance for magnetic telegraphy, so that a dispatch, instead of being \textls[120]{seen} in positive a[nd] negative twitches, could be \textls[120]{tasted}[**)]. With suitable mechanical arrangements a new remark, mentioned on the following page, could also be used for this same telegraphic purpose.}\endgroup\begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Cf. on this also the letters of \textsc{Gauss} to \textsc{Olbers} of 11. Nov. 1835, \textit{Briefwechsel usw.}, II. Abt. S. 627, and to \textsc{Schumacher} of 13. Sept. \SourceUncertain{1835}{1836}, \textit{Briefwechsel usw.}, Bd. II, S. 417.]}\endgroup\begingroup\GaussNewcommand{\thefootnote}{[***)}\footnotetext{\textsc{Jean Daniel Colladon}, \textit{Déviation de l'aiguille aimantée par le courant d'une machine électrique ordinaire, et par l'électricité des nuages}, Annales de chimie et de physique t. XXXIII, 1826, S. 62---75.]}\endgroup\begingroup\GaussNewcommand{\thefootnote}{[\dag)}\footnotetext{M. \textsc{Faraday}, \textit{Experimental researches in electricity}, Series III, 1833, artt. 288---308; in German in \textit{Ostwalds Klassikern} Nr. 86, S. 11 ff.]}\endgroup
\clearpage\SourceLeaf{132}\HistoricalHead{123}{R}{GAUSS TO STEINHEIL.}\HistoricalFoot{}{16*}
\tolerance=9999\emergencystretch=6em
\noindent and frictional electricity passes (with \textls[120]{proper} \penalty0 \textls[120]{precaution}) just as reliably through our entire circuit from the phys[ical] cab[inet] to the observatory, and likewise without noticeable or considerable loss, as a hydrogalvanic or an induction current.

A few weeks ago I had my inductor strengthened once again (from 3537 windings to about 6800)\SourceUncertain{,}{.} whereby everything now appears in an even clearer light. The physiological effect through the body (from hand to hand\SourceUncertain{,}{.} without making the skin sore, merely with some moistening\SourceUncertain{,}{.} indeed in the case of Dr. \textsc{Goldschmidt} without any moistening at all) is not only very noticeable, but with very rapid motion almost unbearable. But most interesting to me has been that for some days now I have succeeded in producing \textls[120]{sparks}\SourceUncertain{,}{.} with a very fine needle point standing opposite a metal plate, at a \textls[120]{fixed} distance, which I prefer to the use of mercury insofar as the sparks are to appear in the same hall where the induction motions are made, because then the mercury is always set into some motion by these. Hence with my arrangement the experiments, once the needle has been set\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup), afterwards succeed again every time without fail (which is not the case when mercury is used) until perhaps the point of the needle has melted off, which has already happened several times. But the most remarkable circumstance in these experiments is that the sparks have a color that differs according to the direction of the current, namely when the positive current goes through the needle to the plate, the spark is yellow or yellow-green; if on the other hand the negative current goes from the needle to the plate, the spark is violet. In hundreds of experiments this has not failed a single time, provided only that the sparks did not turn out all too weak.
\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotetext{The distance of the point from the plate must be \textls[120]{very} small, presumably at least below \(\tfrac{1}{1000}\) inch. I produce it with a fine screw which directly indicates \(\tfrac{1}{8000}\) inch, and I hope to be able to determine its limits more sharply in the future. I have already remarked above that these experiments date only from the last few days[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\endgroup].}\endgroup
\begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{This note is written in pencil in the original.]}\endgroup

Finally, one more small matter concerning the magnetic obs[ervations]. Namely, in the secondary terms observations are made here and elsewhere from 3 to 3 minutes, since it is precisely the main purpose of these secondary terms to follow the
\tolerance=1000\emergencystretch=3em
\clearpage\SourceLeaf{133}\HistoricalHead{124}{L}{MISCELLANEOUS.}
\noindent motions carefully in their smallest details. I therefore ask that it be done the same way there in the future, and that the most practiced observers always be chosen precisely for the secondary terms.

I sign myself with respectful and friendly devotion

\noindent\hspace*{\parindent}Göttingen, 20. December 1835.\hfill\textsc{Gauss}.\hspace*{\parindent}

\medskip
P. S. Should you think it appropriate to communicate anything of the contents of this letter to the R. Academy, of which I have the honor to be a member, this is entirely up to you.

\bigskip\Needspace{13\baselineskip}
\begin{center}[3.]\end{center}
\begin{center}\textsc{Steinheil} to \textsc{Gauss}.\end{center}
\noindent\hfill\{München, the 10th February 1836.\hspace*{\parindent}\par
\noindent\hspace*{8\parindent}Most Honorable Sir!\par
\noindent\hspace*{8\parindent}Most Highly Revered Court Councilor!\par
The president of our Academy, Privy Councilor \textsc{von Schelling}, has charged me to express to Your Honor in the name of the Academy the most obliging thanks for the kind communication of your so extremely interesting and important discoveries. The math[ematical-]phys[ical] Class has felt itself just as much flattered by your kindness as gripped by scientific interest, and awaits with true longing the last apparatus from Göttingen, which will make it possible to repeat your instructive and attractive experiments here too.

May Your Honor also receive my most devoted thanks for the kindness of your communication and for the indulgence with which our first variation obs[ervations] were received, but finally and quite especially for kindly letting us have the two large magnetic bars, which have arrived here safely and, through the force which they possess, have aroused astonishment on many sides.

Your Honor will most kindly excuse the delay of the enclosed latest term observations. A delay in making the
\clearpage\SourceLeaf{134}\HistoricalHead{125}{R}{STEINHEIL TO GAUSS.}
\noindent copy, which we always keep here, is the cause of it. I must also apologize greatly for some oversights which have occurred. It seems that some of the gentlemen participants relied too much on the practice acquired earlier and this time took the matter more lightly than it should be taken. Hopefully this can be avoided in the future.

Among the newly added observers I have to name to Your Honor the students \textsc{Mielach} and \textsc{Recht}, who will probably train themselves still better by the next term, then Mr. \textsc{Pohrt}, the latter of whom was assistant at the observatory under \textsc{Struve} in Dorpat and is now here in order to train himself in prac[tical] mechanics with \textsc{Ertel}. This young man seems to me very capable and endowed with the necessary qualities for an observer. For this reason I have also entrusted him with the observation of the two secondary terms, and the agreement of the obs[ervations] among themselves seems to justify my choice. For the main term I set the clock approximately to Göttingen time, in order to facilitate a possible attempt at determining the difference of longitude from the two series of observations. Striking to me is the deviation of the curve here from the Göttingen one between \(0^{\mathrm{h}}\) and 2 o'clock. If the remaining series of observations give no explanation of this, then perhaps the cause is to be sought on our side, since very near the Academy there is a large iron merchant's business which conducts its shipping operations particularly on Saturdays.

I have now completed a galvanic telegraph here on a small scale, and it serves at least to illustrate the matter, in which exalted personages have already taken an interest, so that I hope to carry out my plan, at least provisionally, between here and Augsburg with the building of the new railway. On this occasion I have found that one can bring the magnetic bar to rest \textls[120]{exceedingly quickly} by proper use of the commutator, and almost as well as with the 2\,nd magnetic bar. In 5 to 6 seconds I bring the bar to a standstill, or at least to oscillations that amount to only a few millimeters. I am at present having a new inductor constructed in the workshop of the physical cabinet (which I owe to the most exalted grace), which, as I expect, will produce by \textls[120]{rotation} between magnetic bars considerable galvanic
\clearpage\SourceLeaf{135}\HistoricalHead{126}{L}{VARIA.}
\noindent currents. The multiplier is wound around a ring-shaped hollow body, whose outer and inner cylindrical surfaces pass by the fixed magnetic bars and so excite the current, roughly as the figure shows:

\begin{center}

\end{center}

The axis of the multiplier is pierced through and intended to receive the \textls[120]{ends}, which are led as a rotating axis into mercury vessels. In place of the 2 magnetic bars \textit{aa} a whole crown of bars can be mounted; likewise in place of the bars \textit{bb}; also a 2nd multiplier coil can be fastened on the axis, which is wound in the opposite sense and therefore, by rotation at the south poles of the bars, produces a current \textls[120]{of the same direction in the wire}. Each coil can easily receive 50\,000 turns and then still make about 20 revolutions per second. If, therefore, the magnetic magazine is large, the effect must become exorbitant. ---

The telescope with variable distances between the objective lenses, of which I spoke to Your Honor last time, has now been completed. With a length of 28 inches it bears an aperture of 37 lines --- even at 150[-fold] magnif[ication] --- perfectly well. The image, especially near the axis, is so perfectly sharp and achromatic that it creditably withstands comparison with an excellent \textsc{Fraunhofer} of 42 inches focal length. Yet the field of view is smaller than with \textsc{Fraunhofer}. The color dispersion off the axis is removed by the eyepiece.

Forgive me, Your Honor, for having taken up your precious time for so
\clearpage\SourceLeaf{136}\HistoricalHead{127}{R}{GAUSS TO STEINHEIL.}
\noindent long. With the assurance of the most boundless esteem

\hspace*{\fill}Your Honor's\hspace*{8em}\par
\hfill most devoted, most obedient\hspace*{1em}\par
\hfill\textsc{Steinheil}.\SourceUncertain{]}{\}}\hspace*{4em}\par

\bigskip
\begin{center}[4.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Steinheil}.\end{center}
I cannot let our \textsc{Weber} travel to München without giving him a few lines to you, my highly esteemed friend. First of all my most obliged thanks for your last kind letter and for the communication of the München observations of the January term, whose yield surpasses everything that has occurred before. How splendidly the observations of seven places, Haag, Göttingen, Marburg, Leipzig, München, Mailand and Catania agree, \textsc{Weber} will tell you in more detail. Once (30 Jan. afternoon \(1^{\mathrm{h}}\)) there is in München a sinking, not indeed very considerable, but still sufficiently pronounced, which is not found at the other places, and one would really be inclined, in accordance with your conjecture, to recognize in it the influence of the removal of a considerable mass of iron from the neighborhood of the observation room.

With much interest I have read of the ingenious arrangement you have described for making the induction come out powerfully by means of a rapid rotational motion, and I await the result of the experiments with all the greater eagerness because it can serve to test the correctness of my theory. For if my theory is correct, then (insofar as you do not yet introduce an essential modification) the galvanic currents produced in the wires nearest to the magnetic poles must be \textls[120]{completely} compensated or destroyed by the opposite currents produced in the wires lying at the same time on the other side, so that absolutely \textls[120]{no effects whatever result}[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{In the margin stands the remark:] Pardon for the clumsy nested construction, in haste.}\endgroup]. In any case the idea has something very specious about it. But should it prove to be even more than specious, i.e. should a considerable effect actually result, then this would be
\clearpage\SourceLeaf{137}\HistoricalHead{128}{L}{VARIA.}
\noindent of the highest importance to me, and I then ask you to inform me as soon as possible of such a success, especially, where possible, explained with all the quantitative relations. My theory is indeed dear to me, but infinitely more so: the \textls[120]{truth}.

But I am quite especially eager for the results of your highly interesting experiments with a modified arrangement of achromatic telescopes, and I hope that our \textsc{Weber} on his return will report a great deal about them to me.

Since, as I understand from Mr. Doctor \textsc{Goldschmidt}, you are kind enough to set some value also on my insignificant printed pieces, I ask you kindly to accept the program printed in 1808 and never put on sale in the book trade[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textit{Methodum peculiarem elevationem poli determinandi explicat simulque praelectiones suas proximo semestri habendas indicat} D. \textsc{Carolus Fridericus Gauss}. Gottingae, MDCCCVIII, Werke VI, S. 37—49.]}\endgroup], whose content is indeed highly insignificant, in the copy that I have still sought out on that occasion.

\noindent\hspace*{\parindent}Commending myself to your friendly remembrance\par
\noindent\hspace*{\parindent}Göttingen, 16 March 1836.\hfill most warmly\hspace*{1.5em}\par
\noindent\hfill\textsc{Gauss}.\hspace*{5em}\par

\bigskip
\begin{center}[5.]\end{center}
\begin{center}\textsc{Steinheil} to \textsc{Gauss}.\end{center}
\begin{flushright}\SourceUncertain{\{}{[}München, 5th April 1836.\hspace*{1.5em}\end{flushright}
\noindent\hspace*{8em}Most Honorable Sir!\par
\noindent\hspace*{8em}Most Highly Esteemed Court Councilor!\par
Receive, Your Honor, above all my most heartfelt thanks for your kind letter, which friend \textsc{Weber} brought me on his arrival, as well as for the beautiful and rare gift with which Your Honor gave me pleasure. That the induction would \textls[120]{not} work without commutation, the theory predicted perfectly correctly. I obtained \textls[120]{no trace} of galvanic current even when, at 50 revolutions in one second, the inductor acted on the galvanometer in opposite directions for several minutes. So if Your Honor's theory had still needed further confirmation, it would have emerged from this experiment in brilliant fashion. In any case, however,
\clearpage\SourceLeaf{138}\HistoricalHead{129}{R}{STEINHEIL TO GAUSS.}\HistoricalFoot{XII.}{17}
\noindent I must beg Your Honor's pardon for having put before Your Honor so immature and wrongly conceived a subject. The March term days, which I have the honor of sending Your Honor enclosed in copy, have turned out less interesting than the preceding ones. Indeed, the sight of the 7 simultaneously observed curves, which possess great similarity and analogy down to the smallest details, offers a most attractive and surprising result. Certainly this example makes still clearer the need to bring this whole wealth of results to publicity in \textls[120]{one} publication, and I have therefore discussed with friend \textsc{Weber}, and taken into consideration, with quite particular interest the fine proposal to found a separate publication for measuring physics. It hardly needs mentioning how very honorable it would be for us South Germans if such a literary bond were to be tied with the learned North. We have also not only heard from the head of the Academy here an expression of the greatest interest, but have also received the assurance of material support, should it become necessary. Would Your Honor think that the title »Beiträge zur messenden Physik, herausgegeben von Mitgliedern der Kgl. Hannöverschen und Kgl. Bayerschen Akademie der Wissenschaften« would be suitable? May we ask Your Honor for your kind view on this?

The dispatch of the term-day observations has been delayed by a few days, because \textsc{Weber} still wanted to add an absolute measurement of intensity and a provisional determination of declination for München. Both were made in the room where the variation observations are made. We hope later to obtain more reliable results with the larger appar[at]us.

The change in the form of the term-day observations --- namely that only the means are given --- and then, that for the secondary term days they were determined from minute to minute, was brought about by friend \textsc{Weber}, and therefore toute has also taken on the responsibility.

\indent With the assurance of the most boundless esteem\par
\noindent\hspace*{.45\textwidth}Your Honor's\par
\begin{flushright}most devotedly obedient\\[2pt]
\textsc{Steinheil}.\}\end{flushright}
\clearpage\SourceLeaf{139}\HistoricalHead{130}{L}{VARIA.}

\bigskip
\begin{center}[6.]\end{center}
\begin{center}\textsc{Steinheil} to \textsc{Gauss}.\end{center}
\noindent\hspace*{11em}\{Most Honorable Sir!\\
\hspace*{12em}Most Highly Esteemed Court Councilor!

Yesterday we began laying the wires of the galvanic telegraph to Bogenhausen. Through the whole city, i.e. for a length of about 6000 feet, we can use underground water channels, and from there on we shall lay the wires under the earth throughout. I have chosen iron wire and had it annealed and burnt off with linseed oil, whereby it acquires a coating that will protect it from oxidation for at least a few years. Since the whole experiment is meant merely to precede a larger undertaking of this kind as an instructive example, the reduction of expense thereby achieved seems expedient.

On this occasion a phenomenon has appeared which was so surprising to me that I believe I must communicate it to Your Honor right at its very beginning, and which is properly the occasion of this letter.

Before they went away I had the workers close the circuit, in order to recognize by induction impulses whether all connections had been properly made and how great the loss of force was. Then I noticed that the scale of the galvanometer stood on average 10 scale divisions differently when the circuit was in connection than when it was out of connection. On interchanging the multiplier wires this deviation also received the opposite sign. When I inquired into the cause of this galvanic current, which necessarily had to come from the newly laid part of the circuit, the proximity of a lightning-conductor wire to the wires of the circuit became noticeable to me.

For the one wire the distance was only about 4 inches. To investigate whether the observed deflection derived from this proximity, I connected the two wires metallically. At the same instant the galvanometer received so rapid a deflection that the numbers could no longer be recognized and the scale no longer returned into the field of view. I examined the lightning conductor (of much-twisted brass wire) with respect to
\clearpage\SourceLeaf{140}\HistoricalHead{131}{R}{STEINHEIL TO GAUSS.}\HistoricalFoot{}{17*}
\noindent electricity by means of the very sensitive \textsc{Bohnenberger} electroscope. But even with the use of the condenser there appeared scarcely the faintest trace of electricity. Such would have been expected, since thunderclouds were appearing in the east. On reversing the circuit the scale disappeared in the opposite sense. I suspected thermomagnetic effects; but these too have not been confirmed up to \textls[120]{now}.

The same phenomena appeared also this morning, after the circuit had been \textls[120]{opened} by the workers for continuing the line. To make the deflection measurable, I found myself compelled to bring a magnet so near to the galvanometer that the period of oscillation of the galvanometer needle, which earlier was \(32''\), now came down to \(14''\). The deflection for the reversal of the poles of the multiplier then amounted to about 800 scale divisions. The wire which comes out of the earth corresponds to that of the zinc plate, the wire from the lightning conductor to that of the copper plate of a galvanic battery. The lightning-conductor wire with which the communication was established is one of six which lead from the lightning conductor itself to the earth; as soon as the wire which leads to the earth is detached and likewise connected with the lightning conductor, the deflection ceases.

Throughout the whole day I have observed the phenomena and perceived momentary disturbances quite similar to those in the term-day observations. Only the deflections were far greater (notwithstanding the magnet placed before it), indeed some almost momentary impulses of 30 scale divisions and more.

Whence comes this, as it seems, constant source of such strong galvanic currents with the circuit not closed? No observation of this kind is known to me, and I should very much wish to receive, quite soon, instruction from Your Honor about this phenomenon, which particularly excites the attention. It might also be mentioned, as something that marks this current as galvanic, that it was almost entirely interrupted by a layer of water of less than \({}^{1}\!/_{100}\) line in thickness.

I shall naturally modif[y] this phenomenon further and try to determine everything numerically. I am in the utmost suspense to hear Your Honor's judgment on this.

May Your Honor excuse that, in order to gain time for these obser-
\clearpage\SourceLeaf{141}\HistoricalHead{132}{L}{VARIA.}
\noindent vations, I am today using for this communication the same hand as for the brightness measurements.

With the assurance of the most boundless esteem I remain

\noindent\hspace*{.45\linewidth}Your Honor's

\noindent\hfill most obediently devoted

\noindent\hspace*{\parindent}München, 18th June 1836.\hfill\textsc{Steinheil}.\}

\bigskip\Needspace{13\baselineskip}
\begin{center}[7.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Steinheil}.\end{center}
For the kind communication of your interesting observation concerning the effect of the lightning conductor brought into connection with your multiplier, I still have to render you, my highly esteemed friend, my most obliged thanks. It would have happened earlier\SourceUncertain{.}{,} but for the hope of being able to communicate to you the success of similar, long-intended experiments on atmospheric electricity, whose execution, however, has so far still been hindered by various other business. Perhaps, however, something of the kind can be undertaken shortly. In the meantime it would be very interesting to me to learn more particulars, partly about the further success of your experiments, partly about various circumstances connected with them, e.g. from how many points the atmospheric electricity is led into the conductor, how high above the earth, whether the roof itself is covered with metal, whether \textls[120]{several} conductors are led into the earth at different places, and the like.[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Cf. the \textbf{\textit{Appendix}} [a.] following further below, S. 136.]}\endgroup].

Our main term has been fully observed. On Saturday the course was almost entirely regular, but after midnight stronger anomalies set in a[nd] on Sunday morning quite abrupt ones were observed, especially a rapid rise from \(21^{\mathrm{h}}\,20'\) to \(21^{\mathrm{h}}\,35'\) and an even stronger fall from there to \(21^{\mathrm{h}}\,45'\), which will perhaps even qualify for approximate longitude determinations. This time I very much long for the Upsala obs[ervations], where presumably the main term will have been observed for the first time. \textsc{Svanberg} (as \textsc{Schumacher} wrote to me) had already observed the subsidiary terms for May, but presumably, because nothing special at all had occur-
\clearpage\SourceLeaf{142}\HistoricalHead{133}{R}{GAUSS TO STEINHEIL.}
\noindent red in them, did not consider sending them worth the trouble. Perhaps you have read the notice and appeal of M[r.] v. \textsc{Humboldt} in the Preussische Staatszeitung No. 209, namely that a Frenchman (whose name I have forgotten) at Reikiavik in Iceland wishes to observe the magnetic variation for 8 days from 15 min[utes] to 15 minutes with a \textsc{Gambey} instrument from 10~August---18~August a[nd] that M[r.] v. \textsc{H[umboldt]} calls on the owners of magnetic apparatus at other places to take part in it for a couple of days. Hardly anyone will decide to observe during this whole time in the same manner as that Frenchman. And if, on the other hand, some members of our Union wished to make records only at times and without further arrangement, this, it seems to me, would be pretty much without any use. By an agreed cooperation of several members of our Union, on the other hand, something useful could certainly be achieved, namely to make the necessity of close observation times (which, to be sure, has long been proven \textls[120]{for us}) still more evident even to the uninformed.

We have therefore decided here to hold one extra main term, and indeed otherwise exactly in the same manner as we usually do (from \(5'\) to \(5'\)) and for 24 hours. Since here only members of the university observe, who are harder to bring together on the other weekdays, we keep in this respect too to our customary arrangement of beginning at noon on Saturday, especially since also in Leipzig (where precisely that arrangement was first desired) a[nd] Munich, probably also at other places, these days will permit the easiest execution. Given these premises, then, there would remain no further choice at all. The day would have to fall exactly two weeks after our just-finished main term, namely from \Saturn{} 13~August to \Sun{} 14~August.

I now invite you, my most esteemed friend, to set up the obs[ervations] in Munich as well, and only ask, in the unlikely case that it is \textls[120]{not possible} to take part there, that you send us word soon. We shall convey the same invitation and request to Leipzig, and in case we are certain of good corresponding obs[ervations] from even a single place, we shall make the observations without fail. Hopefully, however, it will happen at both, indeed presumably even at several; at least \textsc{Weber} will also convey the invitation to Haag
\clearpage\SourceLeaf{143}\HistoricalHead{134}{L}{VARIA.}
\noindent a[nd] Upsala. In Marburg it will probably not be possible to observe, since Prof. \textsc{Gerling} is away from there this summer. Whether subsidiary terms on \PlanetMars{} a[nd] \PlanetMercury{}, the 16th and 17th of August in the evening, are also to be added to this extra main term, I forgot to discuss with \textsc{Weber}, and I do not wish to hold up this letter by one post day. I suppose that \textsc{Goldschmidt} will gladly do it, and so you may handle it as you please. On the one hand, I think, 24 hours are sufficient to put what is intended in its proper light; on the other hand, in the end two or 4 hours of work is not so great an object that one could not, if need be, risk it even on an uncertain chance. Perhaps it is most expedient still to take up the subsidiary terms afterwards in the case where unfortunately no considerable anomalies at all should have occurred on 13.—\SourceUncertain{14}{11}. Aug., but in the opposite case to let the matter rest there[\begingroup\GaussNewcommand{\thefootnote}{\SourceUncertain{*)}{*}}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Cf. the Appendix [d.] and [e.], S. 137, 138.]}\endgroup].

For the copy of your fine photometric prize essay[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{C. A. \textsc{Steinheil}, \textit{Elemente der Helligkeitsmessungen am Sternenhimmel}, Abhandlungen der mathem.-physikal. Classe der kön. bayr. Academie der Wissenschaften, Bd. 2, 1837, S. 1—140; cf. also \textsc{Gauss} Werke XI, 1, S. 168—170.]}\endgroup], handed to me by friend \textsc{Weber}, I still have to make up my most obliging thanks.

That in \textsc{Humboldt}'s letter to the Duke of \textsc{Sussex} our terms are stated quite incorrectly, an error which has also passed into \textsc{Brewster}'s translation of that letter, I need not tell you. For \textsc{Schumacher}'s Astronomische Nachrichten I have, although superfluous for all participants)\SourceUncertain{,}{.} given a few words of correction[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{Cf. the Appendix [b.] and [c.], S. 136, 137.]}\endgroup].

Ever with the well-known friendly sentiments

\noindent\hspace*{\parindent}Göttingen, 1 August 1836.\hfill\begin{tabular}[b]{c}Your most devoted\\ C. F. \textsc{Gauss}.\end{tabular}\hspace*{1.5em}

\medskip
You will shortly receive the extract of the term obs[ervations] made here.

May I ask you kindly to deliver the enclosure?
\clearpage\SourceLeaf{144}\HistoricalHead{135}{R}{GAUSS TO STEINHEIL.}
\begin{center}[8.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Steinheil}.\end{center}
For the kind communication of the Munich observations of the last magnetic term I render you, my most highly esteemed friend, my most obliging thanks. Once again the fine agreement of the intensity movements, too, between Göttingen\SourceUncertain{,}{.} Munich and Leipzig is confirmed, and strong movements did not occur anywhere in this term. --- On the other hand, the intensity observations arranged by \textsc{Weber} in London (but carried out without his participation --- \textls[120]{after} his departure ---) seem to have failed completely.

Of your fine discovery concerning the strong galvanic conductivity of the earth I had already learned something through the newspapers, and accordingly made an experiment on a small scale myself --- as far as my supply of wire reached at the moment --- i.~e. at a distance of about 500 feet, with the same result as you. The matter is in complete harmony with the theory, and one need only ascribe to the soil a smaller conductivity than water has in order to explain the phenomenon, although the latter is already several hundred thousand times smaller than the conductivity of metals. Likewise it is in conformity with the theory that, when something is intercepted from the current passing in the earth between \(A\) and \(B\) by two others \(ab\), namely in such a way

\medskip
\noindent\begin{minipage}[c]{.40\textwidth}
\begin{tikzpicture}[x=1cm,y=1cm]
\draw[thick] (0,0.6) -- (0,2) -- (4.6,2) -- (4.6,0.5);
\draw[thick] (0.55,1.0) -- (0.55,1.75);
\draw[thick] (0.85,1.0) -- (0.85,1.75);
\draw[thick,dashed] (0,2.05) .. controls (0.3,2.9) and (0.8,3.0) .. (1.4,3.0) -- (3.6,3.0) .. controls (4.1,3.0) and (4.5,2.6) .. (4.6,2.05);
\draw[densely dotted] (0.55,2.05) .. controls (0.6,2.35) and (0.8,2.35) .. (0.85,2.05);
\node[font=\sffamily] at (0.55,0.75) {a};
\node[font=\sffamily] at (0.85,0.75) {b};
\node[font=\sffamily] at (0,0.3) {A};
\node[font=\sffamily] at (4.6,0.2) {B};
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[c]{.58\textwidth}
\begin{tabular}{@{}r@{\ }l@{\ }p{.66\linewidth}@{}}
that & 1) & \(AB\) is a very great distance\\
 & 2) & \(ab\) a given small one\\
 & 3) & \(ab\) is inserted much nearer to \(A\) than to \(B\)\\
 & 4) & and such that \(AabB\) lie nearly in one direction (or at least \(Aab\))
\end{tabular}
\end{minipage}
\medskip

\noindent the partial current, other things being equal, must be inversely proportional to the square of the distance of \(ab\) from \(A\). Yet it seems to me that in these experiments one cannot expect much agreement, if only because of the inequality of the terrain with respect to moisture, and the agreement would no doubt become much greater if \(Aab\) were inserted, say, in a lake, not \textls[120]{all} too close to the shore.
\clearpage\SourceLeaf{145}\HistoricalHead{136}{L}{VARIA.}
For the rest, my small experiments have taught something else which seems very interesting to me, namely that when plates of \textls[120]{unlike} metal are inserted at the two ends, a powerful hydrogalvanic current arises. It is surely surprising that in place of a cloth rag \textonehalf\ line thick, soaked with acidulated water, a layer of earth 500 feet thick can step in, with a result, if not equally great, yet quite similar. I do not doubt that you will find the same with your much greater distances. Since friend \textsc{Weber} has just now returned, I hope that we too will soon be able to make the experiments here on a somewhat larger scale and with instructive modifications.

\noindent\hfill Ever with sincere high esteem\hspace*{1em}\par
\noindent\hspace*{4em}Göttingen, 28 August 1838.\hfill and friendship\hspace*{5em}\par
\noindent\hfill C. F. \textsc{Gauss}.\hspace*{7em}\par

\bigskip\bigskip
\begin{center}\textls[200]{Appendix to} [7.]\end{center}
\begin{center}\rule{.75\linewidth}{.4pt}\\[-1pt]
{\footnotesize Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher}, III, Altona 1861, S. 73, 106.}\\[-4pt]
\rule{.6\linewidth}{.4pt}\end{center}
\begin{center}[a.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Schumacher}\SourceUncertain{,}{.} Göttingen, 24 June 1836.\end{center}
\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\ .\ .\ . \textsc{Steinheil} is now laying (as a trial experiment for magnetic telegraphy to be extended further in future) a wire line from Munich to Bogenhausen, on which occasion he has already made an interesting remark --- grounded, in my supposition, in atmospheric electricity, which can thus be made extraordinarily strongly visible on magnetom\SourceUncertain{ê}{e}ters.\ .\ .\ .\ .\ .\ .\ .

\bigskip
\begin{center}[b.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Schumacher}, Göttingen, 31 July 1836.\end{center}
\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ . In this connection another of the inaccuracies of \textsc{Humboldt}'s essay occurs to me, which I indeed noticed already at the time but did not think worth the trouble of correcting, since I believed that every one of the
\clearpage\SourceLeaf{146}\HistoricalHead{137}{R}{GAUSS TO SCHUMACHER.}\HistoricalFoot{XII.}{18}
\noindent participants would recognize it at once by himself. Since, however, the error is now being spread further, I leave it to you whether you wish, no matter whether in your name or in mine, to have the correction on the other side printed, in this or in any other wording, which I leave entirely to you. . . . . . .

P.\,S. Since I do not have \textsc{Brewster}'s Journal in the house and cannot look it up before sending off the letter, I remark that I am not entirely certain whether the actual title is \textit{Philosophical Journal} or \textit{Philosophical magazine}. You will easily be able to correct this if need be. It is one of the very latest numbers, I believe about Nr. 50 or 51 or 52.

\bigskip\Needspace{8\baselineskip}
\begin{center}[c.]\end{center}
\begin{center}\large\textls[120]{Correction.}\end{center}
\begin{center}\small\rule{.7\textwidth}{.2pt}\\[2pt]Astronomische Nachrichten, Volume XIV, Altona 1837, Nr. 316, columns 53, 54.\\[-2pt]\rule{.7\textwidth}{.2pt}\end{center}
In consequence of the agreement made since November 1834, the term days for the joint observations of the magnetic variation always fall on the last Saturday (from noon Göttingen M. T. to the following noon) in each \textls[120]{odd month} of the year, as has also been announced in the A[stronomische] N[achrichten] Nr. 276. By odd months, however, are understood the first, third, fifth, seventh, ninth and eleventh, and \textls[120]{not}, as in the essay of Mr. \textsc{von Humboldt} (A.\,N. Nr. 306), the months that contain an odd number of days. This correction is perhaps not superfluous, since Mr. \textsc{von Humboldt}'s misunderstanding has also passed into the English translation of that essay which has been given in the Philosophical Magazine, July 1836.

\hfill\textsc{Gauss}.\hspace*{2em}

\bigskip
\begin{center}\small\rule{.75\textwidth}{.4pt}\\[2pt][Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher}, III, Altona 1861, S. 407, 112.]\\[-2pt]\rule{.75\textwidth}{.4pt}\end{center}
\Needspace{6\baselineskip}
\begin{center}[d.]\end{center}
\begin{center}\textsc{Schumacher} to \textsc{Gauss}. Altona, 5 August 1836.\end{center}
\{. . . . . . Our King has rightly not taken it well that Mr. v. \textsc{Humboldt} and the French, without asking first, have established a magnetic
\clearpage\SourceLeaf{147}\HistoricalHead{138}{L}{VARIA.}
\noindent observatory on Iceland. As much as he does for the sciences, this would surely have required a prior request, and properly one ought to have asked him to do it himself. . . . . .\SourceUncertain{\}}{]}

\bigskip\Needspace{13\baselineskip}
\begin{center}[e.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Schumacher}, Göttingen, 17 August 1836.\end{center}
\noindent\hspace*{\parindent}. . . . . . At \textsc{Humboldt}'s request for participation in the Icelandic obs[ervations], I have arranged an extra term day, which is being held from noon today until noon tomorrow; people from elsewhere also take part in it (presumably 5). I have just observed for \(10'\) in the observatory, but found only small movements. Hopefully there will be more in the evening a[nd] at night. . . . .

\bigskip\bigskip
\begin{center}\small REMARKS.\end{center}
{\small Of the correspondence between \textsc{Gauss} and \textsc{Carl August v. Steinheil} (1832—1849 full professor of physics and mathematics at the University of Munich, later ministerial councilor in the Bavarian Ministry of Commerce, founder of the optical-astronomical workshop \textsc{C. A. Steinheil Söhne}) reproduced above, \textsc{Steinheil}'s letters 1., \SourceUncertain{3.,}{3..} 5., 6. to \textsc{Gauss} have been printed from the manuscripts kept in the \textsc{Gauss} archive, the letters 2., 4., 7., 8. of \textsc{Gauss} to \textsc{Steinheil} from copies (certified by \textsc{Schering}); however, the present owner of the firm \textsc{Steinheil}, Professor Dr. \textsc{Rudolf Steinheil} in Munich, was so kind as to collate the printed text of the four letters of \textsc{Gauss} with the original manuscripts in the possession of the firm.

The Frenchman whose name \textsc{Gauss} had forgotten (above S. 133) was V. \textsc{Ch. Lottin}, astronomer of the corvette »la Recherche«, of whom it is expressly stated in Nr. 209 of the »Allgemeine Preussische Staatszeitung« that he had made the experiments mentioned by \textsc{Gauss} in Reikiavik.

\hfill\textsc{Schlesinger}.\par}

\bigskip\bigskip\bigskip\Needspace{8\baselineskip}
\clearpage\endgroup

%% ---- begin parts/varia_26_hansteen_147b_153.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{en-native-147b}{}\HistoricalHead{138}{L}{MISCELLANEA.}
\pdfbookmark[0]{26. A Letter from Gauss to Christopher Hansteen.}{en-div-varia_26_hansteen_147b_153-0}\hypertarget{en-div-varia_26_hansteen_147b_153-0}{}\zlabel{en-div-varia_26_hansteen_147b_153-0}\begin{center}\large\textbf{26.\quad A Letter from Gauss to Christopher Hansteen.}\end{center}
\begin{flushright}Göttingen, 29 May 1832.\end{flushright}
\begin{center}Most highly esteemed Professor.\end{center}
Your kind letter of 14 April has given me much joy. For many years now I have taken in the phenomena of terrestrial magnetism
\clearpage\SourceLeaf{148}\HistoricalHead{139}{R}{GAUSS TO CHRISTOPHER HANSTEEN.}\HistoricalFoot{}{18*}
\noindent a lively interest, but since last winter this interest has again been particularly stimulated and increased by various chance circumstances, among which I count especially the friendly readiness with which my excellent colleague \textsc{Weber} has made it easier for me to carry out experiments of my own. All the more valuable to me, then, is it to enter into contact with you, to whom this branch of natural science owes so uncommonly much, and who is more familiar with all the facts than anyone else.

It does not seem to me that \textsc{Oerstedt}'s discovery and its further developments entitle us, still less compel us, to depart from the assumption that the phenomena of terrestrial magnetism have as their principal cause attractions and repulsions which proceed from (very irregularly distributed) magnetically polarized molecules of the solid body of the earth, and whose intensities, with respect to each molecule, are inversely proportional to the square of the distance. In my opinion this law is confirmed everywhere in the most beautiful way\SourceUncertain{,}{.} and in its kind just as well as the law of gravitation in the astronomical phenomena.

However irregularly those molecules may now be distributed, analysis nevertheless demonstrates certain conditions or relations which must hold between the magnetic phenomena on the surface of the earth, merely as a consequence of the assumption that those phenomena are only the total effect of elementary attractions a[nd] repulsions according to the above law. Further on I shall cite one of the most beautiful of these relations, which it would be of uncommonly great interest to demonstrate in the facts.

My intention now is to conceive the magnetic phenomena on the surface of the earth solely from that point of view a[nd], so to speak, to combine them in One formula, which, to be sure, in order to fit all such anomalies as are not merely local, i.e. restricted to a small area, will have to contain many terms, roughly as the lunar tables consist of a great number of equations. A hypothesis of two or four poles, which according to the above I cannot consider appropriate\SourceUncertain{,}{.} is therefore excluded; but the whole business will be carried out in a strictly regulated manner as soon as the facts are available in a form convenient for it. But for \textls[120]{this purpose} this must be the form of the three partial
\clearpage\SourceLeaf{149}\HistoricalHead{140}{L}{MISCELLANEA.}
\noindent forces (toward the nadir, the north a[nd] west point of each place\SourceUncertain{)}{,}, as I have already stated in my letter to \textsc{Schumacher}[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Of 3 May 1832, reproduced in extract Werke XI, 1. S. 73 ff., where also (up to S. 115) other passages from letters on terrestrial magnetism, dating from the same and from later time, are collected; one may \SourceUncertain{compare}{vergleiohe} also the references to the literature given there.]}\endgroup]. A graphical representation is, to be sure, not necessary in itself, but without one it will hardly be possible to obtain \textls[120]{that} which is needed to make the computation feasible. Namely, in order to carry out this computation I need those three elements for a considerable number of points \textls[120]{regularly} distributed over the earth, namely so that they are arranged in several systems, e.g. 1) all points on the equator at equal intervals, e.g. from \(30^0\) to \(30^0\) of difference of longitude, 2) similar points for a number of other parallel circles at least from \(30^0\) to \(30^0\), thus \(30^0\), \(60^0\) North[ern] a[nd] Southern. Insofar as \(60^0\) south will probably still turn out too meager up to now, it is to be wished that those parallel circles for which one determines the required numbers lie somewhat closer than \(30^0\). --- To be sure, much will still be lacking for giving the required data with reliability for all such points. But nevertheless, \textls[120]{for the time being}, some things may be supplied according to the otherwise recognizable course of the lines. Moreover I remark that the possession of the data for points distributed regularly in this way is not in itself indispensably necessary\SourceUncertain{,}{.} but that, \textls[120]{theoretically} considered, it is possible to carry out the eliminations from a large number of arbitrarily situated points; but the labor would then be 100 times greater, and I would refrain from it. For the time being one has only to make, as it were, the first approximation in that way; the later refinement will have to rest solely on the individual points known directly through obs[ervations].

It would of course be very much to be wished that you yourself undertook such a representation, if not of all 3 forces, then at least of One. But if this cannot be done for now, I could perhaps have an attempt at it made in another way, if only the reliable basic data were available. Then you could spare yourself the computation of the 3 partial forces, and I would then only have to ask for the communication of the basic data. Here I hardly need remark that for \textls[120]{this} purpose it is of little value to have, from some comparatively small part of the
\clearpage\SourceLeaf{150}\HistoricalHead{141}{R}{GAUSS TO CHRISTOPHER HANSTEEN.}
\noindent surface of the earth, \textls[120]{very} many data; for all of Europe, e.g., three or four quite reliable ones will suffice.

Perhaps a fourth representation, resting on a different principle, will appeal to you even more than those three graphical representations; I have long wished for it, and it is connected with a relation indicated above, namely a representation of a number of lines on the surface of the earth which at each point intersect the magnetic meridian perpendicularly (thus a special case of loxodromic lines referred to the magnetic meridian). For it can be proved a priori (under the assumption stated above, that terrestrial magnetism is the aggregate of infinitely many partial effects which go from point to point and whose intensity depends on the distance according to one and the same law, even if this were not the inverse of the squares):

1) that each such line must return \textls[120]{exactly} into itself,

2) that in a (strictly speaking infinitely narrow) zone between two such lines the intensity of the horizontal magnetism is inversely proportional to the width of the zone, e.g. the intensity between \(A\) a[nd] \(B\) (most exactly, if the width of the zone \(AB\) is not inconsiderable, in the middle) is to that between \(C\) and \(D\) as \(\frac{1}{AB}:\frac{1}{CD}\).

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm]
\draw[line width=1pt] (0,0.52) -- (0.8,0.5);
\draw[line width=1pt] (1.0,0.5) .. controls (3,0.55) and (5,1.0) .. (6.6,1.25);
\draw[line width=1pt] (0,0.25) .. controls (2,0.18) and (4,0.25) .. (6.9,0.3);
\draw[line width=0.8pt] (1.5,0.5) -- (1.5,0.21);
\draw[line width=0.6pt] (1.44,0.4) -- (1.56,0.3) (1.44,0.3) -- (1.56,0.4);
\draw[line width=0.8pt] (5.95,1.16) -- (5.95,0.28);
\draw[line width=0.6pt] (5.89,0.78) -- (6.01,0.66) (5.89,0.66) -- (6.01,0.78);
\node at (1.5,0.82) {\textsf{A}};
\node at (1.5,-0.08) {\textsf{B}};
\node at (5.95,1.5) {\textsf{C}};
\node at (5.95,0.0) {\textsf{D}};
\end{tikzpicture}
\end{center}

It would be highly interesting to demonstrate this in the facts, and I should think that one ought to be able to gather many sufficient data at least for drawing large pieces of such lines. I need not point out that if the drawing is made according to Mercator's (or also another, in the smallest parts similar) representation, these lines everywhere make with the terrestrial parallels such angles as are equal to the declination.

So much for today on the theoretical views. About my own practical experiments I could write a very long letter, or rather a small book; but since I am not yet quite finished with my arrangements, I regard all my experiments so far only as provisional. Meanwhile I expect \textls[120]{soon} to have those arrangements suffi-
\clearpage\SourceLeaf{151}\HistoricalHead{142}{L}{MISCELLANEA.}
\noindent ciently perfect, and shall then make detailed communications to you. For the time being, today only a couple of words more on the absolute intensity.

I have tried it in all different ways, and find the use of the state of equilibrium more advantageous than that of the oscillations, although the latter are not useless either. \textls[120]{One} way of using the state of equilibrium\vadjust{\smallskip\centerline{\begin{tikzpicture}[x=1cm,y=1cm]\draw[thick] (0,0) rectangle (7,2.6);\draw[thick,rounded corners=0.5cm] (0.3,0.25) rectangle (1.6,2.35);\foreach \a in {60,75,90,105,120} \draw (0.95,1.0)++(\a:1.0) -- ++(\a:0.2);\foreach \a in {240,255,270,285,300} \draw (0.95,1.6)++(\a:1.0) -- ++(\a:0.2);\draw[thick,-latex] (0.95,0.55) -- (0.95,2.2);\fill (0.95,1.52) -- (1.03,1.4) -- (0.95,1.28) -- (0.87,1.4) -- cycle;\draw[thick] (4.5,1.35) rectangle (6.1,1.5);\node at (4.5,1.0) {\sffamily\bfseries N};\node at (6.1,1.0) {\sffamily\bfseries S};\end{tikzpicture}}\smallskip} was to have a movable needle (playing over a graduated arc) together with the acting bar on one board, to lay the latter so that it lies at right angles to that radius of the graduated arc with which the direction of the needle coincided \textls[120]{before} the bar was laid down, and then to turn the whole until the needle again comes to the same point. The rotation of the board must be measured, and one easily finds means of doing this to within \(1'\). Evidently, too, there need be no graduated arc, but only an index. One doubles the accuracy if one lays the bar down in two opposite positions (\(N\) a[nd] \(S\) interchanged), in which case one need not concern oneself at all about the position of the board at which the needle coincides with the index without the bar being brought in; one quadruples the accuracy if instead of one bar one uses two:
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm]
\node at (0,1.3) {\small 1.};
\node at (-1.9,0) {\(N\)};\node at (-0.5,0) {\(S\)};\node at (0.5,0) {\(N\)};\node at (1.9,0) {\(S\)};
\draw[dashed] (-1.7,0.2) -- (-0.7,0.2);\draw[dashed] (0.7,0.2) -- (1.7,0.2);
\draw[dashed] (0,-0.15) -- (0,0.55);\draw[-latex] (0,0.55) -- (0,0.9);
\draw (2.57,-0.35) -- (2.57,1.5);\draw (2.63,-0.35) -- (2.63,1.5);
\begin{scope}[xshift=5.2cm]
\node at (0,1.3) {\small 2.};
\node at (-1.9,0) {\(S\)};\node at (-0.5,0) {\(N\)};\node at (0.5,0) {\(S\)};\node at (1.9,0) {\(N\)};
\draw[dashed] (-1.7,0.2) -- (-0.7,0.2);\draw[dashed] (0.7,0.2) -- (1.7,0.2);
\draw[dashed] (0,-0.05) -- (0,0.55);\draw[-latex] (0,0.55) -- (0,0.9);
\end{scope}
\end{tikzpicture}
\end{center}
\noindent and one \textls[120]{sextuples} it if one uses four bars:
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm]
\node at (0,2.4) {\small 1.};
\node at (-0.9,1.6) {\(S\)};\node at (0.9,1.6) {\(N\)};\draw[dashed] (-0.7,1.6) -- (0.7,1.6);
\node at (-2.1,0) {\(N\)};\node at (-0.6,0) {\(S\)};\node at (0.6,0) {\(N\)};\node at (2.1,0) {\(S\)};
\draw[dashed] (-1.9,0.2) -- (-0.8,0.2);\draw[dashed] (0.8,0.2) -- (1.9,0.2);
\draw (0,-0.3) -- (0,0.4);\draw[-latex] (0,0.4) -- (0,0.85);
\node at (-0.9,-1.2) {\(S\)};\node at (0.9,-1.2) {\(N\)};\draw (-0.7,-1.2) -- (0.7,-1.2);
\draw (2.77,-1.5) -- (2.77,2.6);\draw (2.83,-1.5) -- (2.83,2.6);
\begin{scope}[xshift=5.6cm]
\node at (0,2.4) {\small 2.};
\node at (-0.9,1.6) {\(N\)};\node at (0.9,1.6) {\(S\)};\draw[dashed] (-0.7,1.6) -- (0.7,1.6);
\node at (-2.1,0) {\(S\)};\node at (-0.6,0) {\(N\)};\node at (0.6,0) {\(S\)};\node at (2.1,0) {\(N\)};
\draw[dashed] (-1.9,0.2) -- (-0.8,0.2);\draw[dashed] (0.8,0.2) -- (1.9,0.2);
\draw[dashed] (0,-0.3) -- (0,0.15);\draw[-latex] (0,0.45) -- (0,0.85);
\node at (-0.9,-1.2) {\(N\)};\node at (0.9,-1.2) {\(S\)};\draw (-0.7,-1.2) -- (0.7,-1.2);
\end{scope}
\end{tikzpicture}
\end{center}
\noindent for at equal distances a bar lying to the south or north acts only half as much as one lying in the east or west.

The experiments have been made at various distances, which, however, must always
\clearpage\SourceLeaf{152}\HistoricalHead{143}{R}{GAUSS TO CHRISTOPHER HANSTEEN.}
\noindent be a considerable multiple of the lengths of the needle a[nd] of the bars, and at which the effect\SourceUncertain{,}{.} quite as it should\SourceUncertain{,}{.} becomes inversely proportional to the cube of the distance.

Meanwhile I have now arranged the matter somewhat differently. But since my experiments so far are only preliminary, I reserve a more detailed notice for a later letter. Still, even these preliminary experiments give a result\SourceUncertain{,}{.} which I already regard as very close\SourceUncertain{,}{.} namely the intensity of horizontal terrestrial magnetism in Göttingen \(=\frac{1}{55}\), if one takes 1 milligram, 1 millimeter and gravity in Göttingen as unit. I have reason to believe that the denominator 55 is hardly uncertain by more than one unit two experiments with quite different needles gave, the one 54, the other 56\begingroup\GaussNewcommand{\thefootnote}{*}\footnotemark\GaussNewcommand{\thefootnote}{*)}\footnotetext{A great number of other preliminary experiments with less perfect arrangements and needles of the most unequal dimensions always gave only a few units different.}\endgroup, moreover not all the small corrections, e.g. for the torsion of the thread, have yet been taken into account, although I have the elements for them; for, as I said, these experiments, which were made with a not very solid setup only to satisfy my first curiosity, will in future be entirely discarded, and I hope with confidence then to obtain a \textls[120]{much} greater accuracy. From M[r.] \textsc{Riesser}'s[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Presumably \textsc{Peter Riess} is meant, see \textsc{L. Moser} and \textsc{P. Riess}, \textit{Über die Messung der Intensität des tellurischen Magnetismus}, \textsc{Poggendorffs} Annalen 18, 1830, S. 226.]}\endgroup] numbers in Berlin this differs utterly, and M[r.] \textsc{Ermann}'s[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{\textsc{Paul Erman}, \textit{Über die magnetischen Verhältnisse der Gegend von Berlin}, Abhandlungen der k. Akademie d. Wiss. zu Berlin für 1828, 1831, S. 97 ff.]}\endgroup] number, reduced to my units, gives a denominator which is larger by almost a half.

The criticism made in the Göttingische Anzeigen against the admissibility of your approximation I find inappropriate (the auth[or] of that re[view] is easy to recognize). On the other hand, however, I should like to dispute the admissibility of your assumption about the distribution of magnetism in the needle (\(\varphi x=xx\)). \textsc{Coulomb}'s experiments give a kind of logarithmic lines. But I do not believe that one may assume the same distribution in all needles, even if they have been stroked in the same way, and
\clearpage\SourceLeaf{153}\HistoricalHead{144}{L}{MISCELLANEOUS.}
\noindent consider it indispensably necessary to make every procedure as independent as possible of the knowledge of the distribution. With this, incidentally, the correctness of your remark about \textsc{Biot}'s procedure of deducing the law \(\frac{1}{rr}\) from \textsc{Coulomb}'s experiments is also acknowledged as a matter of course.

I should very much like to know where the original statement of your determination of the thermometric correction, which is used in various places, e.g. by \textsc{Quetelet}, and which I have not been able to find, is to be found[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{See \textsc{Chr. Hansteen}, \textit{Über Beobachtungen der magnetischen Intensität bei Berücksichtigung der Temperatur, sowie über den Einfluss des Nordlichtes auf die Magnetnadel,} \textsc{Poggendorffs} Annalen 9, 1827, S. 161.]}\endgroup]. I have resolved to make experiments on this too in future, which I am saving precisely for the winter, when one can more easily procure great differences of temperature. I shall then always let at least two needles oscillate simultaneously, the one in a warm, the other in a cold room, and afterwards exchange them. Only thus, it seems to me, can one separate the hourly variations (which in my experiments stand out most distinctly, quite independently of changes of temperature) from the influence of temperature.

I should be very glad to receive from you the communications announced at the beginning of this letter. But at the same time I should like to leave it to your consideration whether it would not be good to issue from time to time, perhaps every 5 or 10 years, new editions, as it were, of the tables which, as in your work, set out the state of our knowledge of the most reliable determinations of the 3 magnetic elements, roughly in the way that every year a list of geographical positions is given in the Conn[aissance] des T[ems].

I close with the expression of my most sincere esteem and devotion
\begin{flushright}C. F. \textsc{Gauss}.\qquad\end{flushright}
\clearpage\endgroup

%% ---- begin parts/varia_27_harding_154a.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{154}\HistoricalHead{145}{R}{GAUSS TO HARDING AND TO J. G. REPSOLD.}\HistoricalFoot{XII.}{19}
\pdfbookmark[0]{27. Gauss to Carl Ludwig Harding.}{en-div-varia_27_harding_154a-0}\hypertarget{en-div-varia_27_harding_154a-0}{}\zlabel{en-div-varia_27_harding_154a-0}\begin{center}\textbf{27. Gauss to Carl Ludwig Harding.}\end{center}
\begin{flushright}Braunschweig, 28 November 1806.\end{flushright}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent How large do you take the \textls[120]{declination} of the magnetic needle at Göttingen to be? Can you not point out to me the declinations for those places for which M[r.] \textsc{von Humboldt} gives the inclinations in the Nov[ember issue] of the M[onatlichen] C[orrespondenz]? Or also for some of those for which \textsc{Humboldt} gave the inclination in Vol. IV of the A[llgemeinen] G[eographischen] E[phemeriden]? Declination and inclination \textls[120]{together} for a considerable number of places at very different points of the Earth, e.g. the Cape, Batavia, in South America, the South Sea\SourceUncertain{,}{.} North America a[nd] Egypt would be of uncommonly great value to me. I wish that someone would collect observations of this kind from the many voyages made in most recent times in a work of its own. I believe that in this field highly interesting results can still be drawn, which so far still lie entirely in the dark. As soon as the Göttingen library receives the small work announced b[y] \textsc{Humboldt}, you will greatly oblige me by communicating the numerical results contained in it.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .

\begin{center}\rule{2em}{0.4pt}\end{center}
\bigskip
\clearpage\endgroup

%% ---- begin parts/varia_28_repsold_154b_157.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{en-native-154b}{}\HistoricalHead{145}{R}{GAUSS TO HARDING AND TO J. G. REPSOLD.}
\pdfbookmark[0]{28. Two letters from Gauss to Johann Georg Repsold in Hamburg.}{en-div-varia_28_repsold_154b_157-0}\hypertarget{en-div-varia_28_repsold_154b_157-0}{}\zlabel{en-div-varia_28_repsold_154b_157-0}\begin{center}\textbf{28. Two letters from Gauss to Johann Georg Repsold in Hamburg}\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Cf. the passages from the letters \textsc{Gauss} to \textsc{Schumacher} Werke XI, 1, S. 145—149.]}\endgroup.\end{center}
\begin{center}[1.]\end{center}
\begin{flushright}Braunschweig, 30 Sept. 1807.\end{flushright}
\indent At the instigation of a letter from your uncle[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Cand. theol. G. C. \textsc{Böhmer}, a brother of \textsc{Repsold}'s mother, who was acquainted with \textsc{Gauss}. Cf. \textsc{Joh. A. Repsold}, \textit{Vermehrte Nachrichten über die Familie Repsold u.\,s.\,w.} 2nd edition, Hamburg, 1915.]}\endgroup] I have looked through \textsc{Klügel}'s essay on the dimensions of a double objective in \textsc{Hindenburg}'s Archiv[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{G. S. \textsc{Klügel}, \textit{Angabe eines Doppelobjectivs, das von aller Zerstreuung der Strahlen frey ist,} Archiv der r. u. a. Mathematik, 6th issue, 1797, S. 141—161.}\endgroup]: this branch of mathematics I have
\clearpage\SourceLeaf{155}\HistoricalHead{146}{L}{VARIA.}
\noindent admittedly not yet made a principal occupation so far, and various labors that now restrict my time forbid me to go deeply into this subject at this moment; nevertheless I believe I can answer your questions, my dearest Mr. \textsc{Repsold}, quite satisfactorily.

\textls[120]{First}, if the thickness of the glass at hand does not suffice for the dimensions prescribed by \textsc{Klügel}, one can if need be grind the lenses that much thinner\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Of which, to be sure, the natural consequence is that the convex lens receives a proportionally smaller aperture.}\endgroup{} and otherwise retain the dimensions of the curvatures. \textsc{Klügel} himself declares on S. 154 that no very significant error can arise from this. But in order to leave nothing to be desired, I have computed for thinner lenses the dimensions of an objective of which I can assure you that it is fully as good as the one given by \textsc{Klügel} and, \textls[120]{on the assumption that the dispersive powers of the two kinds of glass correspond to the data given on S. 151}, completely cancels both the aberration due to the colors and that due to the shape.

\medskip
\noindent\hspace*{1.5em}\begin{tabular}{@{}p{24em}@{\quad}r@{\ }l@{}}
Focal length of the double objective, reckoned from the rear & & \\
\hspace*{6em}surface \hfill .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ . & 31938 & parts\\
Focal length of the convex glass \hfill .\ .\ .\ .\ .\ .\ .\ .\ .\ . & 9962 & \\
Focal length of the concave glass \hfill .\ .\ .\ .\ .\ .\ .\ .\ .\ . & & \\
Radius of the front surface of the convex glass \hfill .\ .\ .\ . & 6943 & \\
\hspace*{11em}rear surface \hfill .\ .\ .\ .\ .\ .\ .\ .\ .\ . & 22712 & \\
Radius of the front surface of the concave glass \hfill .\ .\ .\ . & 14938 & \\
\hspace*{11em}rear surface \hfill .\ .\ .\ .\ .\ .\ .\ .\ .\ . & 18709 & \\
Thickness of the convex glass \hfill .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ . & 100 & \\
Full aperture of the convex glass \hfill .\ .\ .\ .\ .\ .\ .\ .\ . & 2055 & \\
Thickness of the concave glass (on the axis) \hfill .\ .\ .\ .\ .\ .\ . & 35 & \\
Distance between the inner surfaces of the two glasses \hfill .\ .\ .\ . & 80 & \\
\end{tabular}
\medskip

According to theory this glass, for 8 feet focal length, must perfectly bear an actual aperture of 5½ inches. The only bad thing is that one can hardly count on the dispersive powers of the two kinds of glass agreeing perfectly with the assumed numbers, and that
\clearpage\SourceLeaf{156}\HistoricalHead{147}{R}{GAUSS TO J. G. REPSOLD.}\HistoricalFoot{}{19*}
\noindent on the other hand one will never be able in practice to execute the prescribed curvatures with the \textls[120]{very utmost} precision. But precisely this circumstance gives the answer

\indent to your \textls[120]{second} question. In itself it is by no means necessary that the two glasses be separated by an interval. But the purpose for which one has been left in the calculation is to gain some latitude, so that by decreasing or increasing the distance one could help out, by trial, whatever may still be lacking in the quality of the kinds of glass and in the execution of the required curvatures. The English accomplish this helping out not by shifting the glasses, but by selecting from a very large number of lenses the one that produces the best effect. If you could, on the one hand, give me the refractive and dispersive ratios of your kinds of glass to a hair's breadth and, secondly, be certain of executing the prescribed curvatures just as precisely, it would be an easy matter to give the dimensions for the best objective, in which the lenses touch. But given the small yet always unavoidable imperfections, it is necessary for one who cannot select among hundreds of lenses to keep, as it were, his back free, in order at least to try to recover what has gone wrong by a small shift of the two lenses. Whether, by the way, a glass has already been made according to Mr. \textsc{Klügel}'s prescriptions, I do not know: but I certainly believe that by appropriate use of the theory one ought to be able to gain a sure advantage over \textls[120]{mere} empiricism.

\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent With distinguish[ed] respect and with many compliments to your uncle I remain
\begin{flushright}Your most devoted\\ C. F. \textsc{Gauss}.\end{flushright}

\bigskip
\begin{center}[2.]\end{center}
\begin{flushright}Göttingen, 2 September 1809.\end{flushright}
With much pleasure I hear today from Dr. \textsc{Schumacher} that you, most esteemed friend, wish soon to communicate to me, on the refractive and dispersive ra-
\clearpage\SourceLeaf{157}\HistoricalHead{148}{L}{VARIA.}
\noindent tios of the two kinds of glass, the results of your own experiments. Even the dimensions of the two telescopes already communicated are valuable to me, although they are not yet sufficient, or not throughout accurate enough, to derive the ratios backward from them. I have just now derived, from the communicated focal length of the crown glass in the larger telescope (21 inches), which no doubt holds for the \textls[120]{mean} rays? the corresponding refractive ratio, and I find it as 1 : 1,4918, which is surely somewhat too little. But a small change in the focal length already changes a great deal here, and the ratio would turn out noticeably larger if, as I suspect, that focal length were about half an inch smaller. It would therefore already be of value if you would determine the focal length both of the convex glass by itself (the 21 inches) and of the whole objective (61 inches) not in round inches but in fractions of inches, and if you would at the same time examine for both cases, after \textsc{Jeaurat}'s[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{E. S. \textsc{Jeaurat}, \textit{Détermination de la réfraction et de la dispersion des rayons dans le crown-glass et le verre de Venise et dans le flint-glass ou cristal blanc d'Angleterre etc.,} Histoire de l'Académie royal des sciences, Paris 1770, S. 461 ff.]}\endgroup] manner, what would result if, near the place of the image, you separated out the other rays by holding up a red and a violet shade glass. Then I will with pleasure examine to what extent, given the resulting properties of the glasses, the objective glass could perhaps be arranged still more perfectly and, secondly, how it should be computed so that the concave glass receives the smallest possible thickness. It would of course be safer to make experiments first on your own stock of glass, because a small difference might perhaps exist. I ask you always to give the focal lengths as they are measured from the \textls[120]{nearest} glass surface.

\medskip
\noindent .\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\par
\medskip
\noindent\hspace*{4em}With the greatest respect and devotion\par
\noindent\hspace*{.62\textwidth}Your\par
\noindent\hfill most obedient servant\hspace*{2em}\par
\noindent\hfill C. F. \textsc{Gauss}.\hspace*{5em}\par

\bigskip
\begin{center}\rule{.3\textwidth}{.4pt}\end{center}
\clearpage\endgroup

%% ---- begin parts/varia_29_kellner_158_160a.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{158}\HistoricalHead{149}{R}{ON KELLNER'S EYEPIECE.}
\pdfbookmark[0]{29. Judgment on Kellner's orthoscopic eyepiece.}{en-div-varia_29_kellner_158_160a-0}\hypertarget{en-div-varia_29_kellner_158_160a-0}{}\zlabel{en-div-varia_29_kellner_158_160a-0}\begin{center}\textbf{\large 29. Judgment on Kellner's orthoscopic eyepiece.}\end{center}

\begin{center}[1.]\end{center}
\begin{center}\rule{.75\textwidth}{.4pt}\\[2pt]
{\small [Manuscript note by \textsc{Gauss} on the letter from \textsc{Carl Kellner},\\ Wetzlar, 14 January 1850.]}\\[-2pt]
\rule{.75\textwidth}{.4pt}\end{center}
\begin{center}On the \textsc{Merz} telescope this eyepiece is to be fitted at position 79.\\ Field of view \(27'\,30''\).\end{center}

\bigskip
\begin{center}[2.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 22 February 1850.\end{center}
\begin{center}{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher}, VI, Altona 1865, S. 67. 68.]}\\[-2pt]
\rule{.75\textwidth}{.4pt}\end{center}
\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ You have not answered me regarding \textsc{Kellner}'s eyepiece[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{See the letter from \textsc{Gauss} to \textsc{Schumacher} of 5 February 1850, \textit{Briefwechsel} VI, S. 59; cf. also ibid. SS. 73, 80---83.]}\endgroup]. I have one which renders very good service; on the \textsc{Merz} telescope it magnifies 96 times. The field of view has a diameter of 27\textonehalf{} min[utes] and is fairly equally distinct over its whole extent. The \textsc{Merz} eyepiece of this magnification has a diameter of only 18 min. 25 sec. Probably the latter, with a 1\textonehalf-fold wider field of view, would become noticeably less distinct toward the edge.

\bigskip
\begin{center}[3.]\end{center}
\begin{center}\textsc{Carl Kellner} to \textsc{Gauss}.\quad Wetzlar, 12 March 1850.\end{center}
\noindent\hspace*{\parindent}\{.\ .\ .\ .\ .\ As you will know, there appears in Giessen a \textit{Jahresbericht über die Fortschritte der Chemie}, \textit{Physik usw.} The Professer of mathematics there, Dr. [\textsc{Friedrich Georg Carl}] \textsc{Zamminer}, who also lectures on optics, takes a great interest in my work and, as a contributor to the above annual report, intends to mention my eyepiece in it. But since in this matter only the judgment of great astronomers carries weight, I would
\clearpage\SourceLeaf{159}\HistoricalHead{150}{L}{VARIA.}
\noindent be most deeply obliged to you if you would kindly communicate to me your judgment, insofar as you have formed it up to now. . . . . .\}

\bigskip\Needspace{8\baselineskip}
\begin{center}[4.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Kellner}.\quad Göttingen, between 14 and 17 March 1850.\end{center}
\begin{center}\small [Jahresbericht über die Fortschritte der .\,.\,. Chemie, Physik, Mineralogie und Geologie .\,.\,.\\ edited by \textsc{Justus Liebig} and \textsc{Hermann Kopp}. For 1849. Giessen 1850. S. 134.]\end{center}
\noindent\hspace*{\parindent}. \ . . . The eyepiece, fitted to the \textsc{Merz} telescope, magnifies 96\,times and is therefore in this respect entirely equal to one of the existing \textsc{Merz} eyepieces. In the distinctness and freedom from color of the image I have not been able to notice any decided inequality. But your eyepiece has a field of view of \(27'\,36''\) diameter, the \textsc{Merz} one only \(18'\,25''\). Hence the area of the field of view with your eyepiece is more than twice as large as with the \textsc{Merz} one at equal magnification. The distinctness of vision with your eyepiece is, up to the edge of the field of view, if not entirely, then certainly almost equally good. . . . . .

\bigskip\Needspace{8\baselineskip}
\begin{center}[5.]\end{center}
\begin{center}\textsc{Carl Kellner} to \textsc{Gauss}.\quad Wetzlar 19 March 1850.\end{center}
\noindent\hspace*{\parindent}\{. . . . . From your very valued letter, with which I was honored in recent days, I have seen with pleasure that you are well satisfied with the performance of the orthosc[opic] eyepiece. . . . Following your weighty advice, I would have done better if I had openly presented the calculation of my eyepieces. . . . .

The requested receipt is enclosed.\}

\bigskip\Needspace{8\baselineskip}
\begin{center}[6.]\end{center}
\begin{center}\textsc{Carl Kellner} to \textsc{Gauss}.\quad Wetzlar, 13 May 1850.\end{center}
\noindent\hspace*{\parindent}\{. . . . . Most respectfully acknowledging the proper receipt of the eight thalers, I do not fail . . . to offer once more my most heartfelt thanks. . . . and
\clearpage\SourceLeaf{160}\HistoricalHead{151}{R}{THE GAUSSIAN OBJECTIVE.}
\noindent I gladly fulfill your wish to give you information about the cementing together of the lens.\ .\ .\ .\ .\}

\bigskip\bigskip
\begin{center}REMARK.\end{center}
{\small On the eyepiece in question cf. \textit{Das orthoscopische Ocular usw., eine verbesserte Construction der Objectivgläser, nebst Anleitung zu richtiger Beurtheilung und Behandlung optischer Instrumente} by C. \textsc{Kellner}, optician in Wetzlar; with an appendix by M. \textsc{Hensoldt} .\ .\ ., Braunschweig 1849. --- The \textsc{Gauss} archive holds the four letters from \textsc{Kellner} to \textsc{Gauss} mentioned above. --- The manuscripts of the letters from \textsc{Gauss} to \textsc{Kellner} could not be found, despite the commendable efforts of the head of the firm E. \textsc{Leitz} in Wetzlar --- the successor of C. \textsc{Kellner} --- either at the firm or among \textsc{Kellner}'s descendants; we therefore had to content ourselves with reproducing the extract [4.] already published and some passages of \textsc{Kellner}'s letters in which the content of \textsc{Gauss}'s letters is discussed.\hfill\textsc{Schlesinger}.\par}

\bigskip
\begin{center}\rule{.15\textwidth}{.4pt}\end{center}
\bigskip\bigskip
\clearpage\endgroup

%% ---- begin parts/varia_30_steinheil_objektiv_160b_161.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{en-native-160b}{}\HistoricalHead{151}{R}{THE GAUSSIAN OBJECTIVE.}
\pdfbookmark[0]{30. Letter of Mr. Ministerial Councilor v. Steinheil to the Editor [of the Astronomische Nachrichten].}{en-div-varia_30_steinheil_objektiv_160b_161-0}\hypertarget{en-div-varia_30_steinheil_objektiv_160b_161-0}{}\zlabel{en-div-varia_30_steinheil_objektiv_160b_161-0}\begin{center}\textbf{\large 30. Letter of Mr. Ministerial Councilor v. Steinheil\\ to the Editor [of the Astronomische Nachrichten].}\end{center}
\begin{center}\rule{.42\textwidth}{.4pt}\\[2pt]
{\small Astronomische Nachrichten, Bd. 53, 1860, column 305.}\\[-2pt]
\rule{.42\textwidth}{.4pt}\end{center}

\begingroup\GaussNewcommand{\thefootnote}{*)}%
\{The new (nearly \textsc{Gauss}ian\footnotemark) objective \(\genfrac{}{}{0pt}{}{36'''}{46''}\) is finished and compared. It is decidedly more achromatic and sharper than any \textsc{Fraunhofer}. The field of view, too, is at least as good as with \textsc{Fraunhofer}'s construction. The secondary colors seem to me thinner, more transparent. An artificial star (reflection of the sun on a steel ball of \(9'''\) diam[eter] at \(60'\) distance) appears on a blacker ground surrounded by quite fine little rings of light. It bears a magnification of 300 well. I have decomposed the solar image by a prism and reflected the image successively in all colors on the steel ball. For the most distinct vision no adjustment of the eyepiece is required (an adjustment of \(0\overset{\prime\prime\prime}{,}02\) is noticeable). Likewise the eyepiece keeps its setting when one stops down to an aperture of 1 inch and works on eccentrically with the free aperture up to the edge of the objective. Hence
\footnotetext{S. \textsc{Bohnenberger}'s Zeitschr. f. Astron. 4. Bd. XXX, p. 345---351 [cf. Werke V, S. 504.]}\endgroup
\clearpage\SourceLeaf{161}\HistoricalHead{152}{L}{VARIA.}
\noindent the colors of the first order and the spherical form are strictly corrected. A ring-shaped objective aperture it tolerates just as little as the \textsc{Fraunhofer}. Evidently diffraction of the decomposed light is the cause. The phenomenon, however, deserves to be studied specially.

I could not refrain from giving you this notice provisionally, since it gives me exceedingly great joy to bring to full recognition a work of \textsc{Gauss} that had hitherto not been understood and had been misjudged, which, after the present success, I can no longer doubt.

This first trial shows that one can produce the \textsc{Gauss}ian objective without aberration for the intermediate rays (\SourceUncertain{\(\frac{3}{4}\)}{\(\frac{3}{4}\) or \(\frac{3}{8}\) or \(\frac{7}{8}\)} of the aperture. Since here the middle and the colored ray lie together over the entire aperture\SourceUncertain{,}{.} while the intermediate aberration could still be corrected even if it were much greater, I am firmly of the opinion that it will be possible to produce the new objective with a far greater aperture than the \textsc{Fraunhofer} one, and I therefore have a second one in progress, which will receive an aperture of 54 lines and a focal length of only 48 inches. If this one too succeeds, then much is gained for dioptrics. Then we shall have to construct all large objectives in this way, if only on account of the flexure in different positions, which here, owing to the strong curvature (\(g'={}^{1}\!/_{10}\) focal length), becomes almost entirely harmless.

Supplementing my last communication on reflections, I have still to add that a glass sphere forms an eyepiece that is \textls[120]{entirely free} of reflections. Naturally, however, the other conditions are not fulfilled thereby. Nevertheless the sphere as an eyepiece shows very sharply in the middle of the field of view, so that it can certainly be employed with advantage, especially with strong magnifications and for the filar micrometer.

\noindent\hspace*{\parindent}München, 1860 May 20.\hfill C. A. \textsc{Steinheil}.\}
\clearpage\endgroup

%% ---- begin parts/varia_31_repsold_normalpfunde_162_164.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{162}\HistoricalHead{153}{R}{GAUSS TO A. AND G. REPSOLD.}\HistoricalFoot{XII.}{20}
\vspace*{3\baselineskip}
\pdfbookmark[0]{31. A letter from Gauss to Adolf and Georg Repsold in Hamburg.}{en-div-varia_31_repsold_normalpfunde_162_164-0}\hypertarget{en-div-varia_31_repsold_normalpfunde_162_164-0}{}\zlabel{en-div-varia_31_repsold_normalpfunde_162_164-0}\begin{center}\textbf{31. A letter from Gauss to Adolf and Georg Repsold in Hamburg.}\end{center}
\begin{flushright}Göttingen, 23 September 1836.\end{flushright}
\noindent\hspace*{8em}Your Honor,\par
I hasten to inform you that the Hanoverian pound of State Councilor \textsc{Schumacher}, which you sent here on his behalf, has arrived safe and sound. Since among all my forks, of which I have a fair number, none was wide enough for the neck of this weight, and Mr. \textsc{Meierstein} will return only in a couple of days from a journey on which he is engaged, I have for the time being made only One weighing trial, in which I put the weight on wearing gloves. According to this preliminary trial this weight was about 3 milligrams lighter than the Prussian pound which I received from Berlin. Since, however, according to State Councilor \textsc{Schumacher}'s statement the specific gravity of that pound is considerably lower than, according to my own weighing in water, that of the latter, and by a rough estimate the former must lose about \(2\frac{1}{2}\) milligrams more in air than the latter, the true weight (thought of as in vacuo) of the pound made by you would (as far as one may conclude from a single weighing not made under favorable circumstances\SourceUncertain{,}{)} hardly differ by \(\frac{1}{2}\) milligram from the true weight of the one received from Berlin. I am indeed curious to learn from what kind of standard you produced that pound and how you were able to adjust it without a trace of this being discernible on the so exceedingly elegant piece of craftsmanship.

As for the balance which you sent some months ago, I did indeed recognize most gratefully that your exceedingly great kindness left it to me whether I wished to accept it by purchase or on loan, and I certainly ought to have expressed my thanks to you for it myself at once. That I first of all charged State Councilor \textsc{Schumacher} with this, you will kindly excuse by the embarrassment which arose from the fact that I was at that time unable to give, regarding that alternative, a definite
\clearpage\SourceLeaf{163}\HistoricalHead{154}{L}{MISCELLANEOUS.}
\noindent declaration. The business for which I need the balance (in no connection whatever with my position as professor or director of the observatory) and the funds from which the costs must be met, fall under an entirely different ministry, with which I do not even communicate directly, but only through the mediation of a commission. Since, however, on the one hand I did not wish to abuse your great kindness, and on the other hand I entertain \textls[120]{some} (though I do not yet know whether well-founded?) hope that after completion of the business the balance could be presented to the observatory, which possesses only one (incomparably worse) by \textsc{Rumpf}, I have obtained the authorization\SourceUncertain{,}{.} to keep your balance by purchase, and in this respect I ask that you report to me the price, adding the costs for the two half-kilograms which you are kind enough to make for me through the mediation of State Councilor \textsc{Schumacher}, or have it notified to me shortly through St[ate] C[ouncilor] \textsc{Sch[umacher]}.

Moreover, State Councilor \textsc{Schumacher} will have informed you that according to my experiments so far this balance gives a precision with which I can also be entirely satisfied, although naturally I shall gladly accept it if you should later wish to exchange the balance for another. Only, on the small agate plate, on the rear part under the knife-edge, a faint line shows itself, presumably caused by the rear part of the knife-edge having rested on it during transport. Whether the harmony of the weighings, with which, as I said, I can be entirely satisfied even now, would be still greater without this line, I do not venture to decide.

\parshape 9 0pt \linewidth 0pt \linewidth 2.1cm \dimexpr\linewidth-2.1cm\relax 2.1cm \dimexpr\linewidth-2.1cm\relax 2.1cm \dimexpr\linewidth-2.1cm\relax 2.1cm \dimexpr\linewidth-2.1cm\relax 2.1cm \dimexpr\linewidth-2.1cm\relax 2.1cm \dimexpr\linewidth-2.1cm\relax 0pt \linewidth
\indent\begin{tikzpicture}[overlay,line width=0.9pt]\begin{scope}[shift={(0.49cm-\parindent,-2*\baselineskip-0.15cm)}]\draw (0.305,-2.03) -- (0,-1.29) -- (0,0) -- (0.85,0) -- (0.85,-0.44) -- (0.19,-0.44) -- (0.19,-1.26) -- (0.70,-2.07) arc[start angle=40,end angle=-226,radius=0.26] -- cycle;\draw (0.50,-2.24) circle (0.10);\node at (1.12,-2.28) {\large A};\end{scope}\end{tikzpicture}%
In a new balance I would wish for an alteration in only One trifle, namely that the eye \(A\) in the hook-shaped part in which each scale pan hangs by means of an \(S\), had a \textls[120]{sharp edge}, whereas these edges are now rounded. Earlier I did also have the wish that the arms of the balance beam had a fine graduation, so as to be able to attach a small rider weight whose moment could thereby be evaluated sharply; but at present I no longer attach any particular value to this, since I have convinced myself by experience that by means of gold wire, of which 37
\clearpage\SourceLeaf{164}\HistoricalHead{155}{R}{GAUSS TO A. AND G. REPSOLD.}\HistoricalFoot{}{20*}
\noindent Engl[ish] feet weigh one gram, I can procure \textls[120]{small} weights for myself with the greatest ease and reliability.

With great respect I have the honor to remain

\begin{flushright}Your Honor's\\most obedient servant\\C. F. \textsc{Gauss}.\end{flushright}

\bigskip
\begin{center}{\small REMARK.}\end{center}
{\small To the selection printed above (Nos. 24---31) of as yet unpublished parts of \textsc{Gauss}'s correspondence that are of interest for physics, there are further to be added: the letters of \textsc{Gauss} to \textsc{Örsted} of 10 November 1834, 21 January 1835 and 6 July 1837, reproduced in Volume II of the \textit{Correspondance de H. C. Örsted avec divers savants} publiée par M. C. \textsc{Harding}, Copenhague 1920, on S. 347---353, whose manuscripts are kept in the University Library at Kopenhagen, as well as the letters of \textsc{Örsted} to \textsc{Gauss} of 3 November and 23 December 1834, 31 January, 17 April and 14 July 1835 and of 2 February 1837, printed in the same place on S. 623---631, whose manuscripts are in the \textsc{Gauss} archive.\par}
\begin{flushright}{\small\textsc{Schlesinger}.}\end{flushright}

\vspace{6\baselineskip}
\begin{center}\rule{.35\textwidth}{.4pt}\end{center}
\clearpage\endgroup

%% ---- begin parts/varia_32_theoria_motus_165_172a.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{165}\NoSourceHead
\pdfbookmark[0]{32. German draft of the introduction to the Theoria motus corporum coelestium.}{en-div-varia_32_theoria_motus_165_172a-0}\hypertarget{en-div-varia_32_theoria_motus_165_172a-0}{}\zlabel{en-div-varia_32_theoria_motus_165_172a-0}\begin{center}\textbf{32. German draft of the introduction to the Theoria motus corporum coelestium.}\end{center}
\begin{center}\textls[120]{Introduction.}\end{center}
After \textsc{Kepler} had discovered the laws according to which the planets move about the sun, his fertile genius also knew how to create for itself the means of determining the elements of the orbits of the individual planets. \textsc{Tycho Brahe} had brought the art of observation to a perfection unknown until then; he had observed all the planets carefully and continuously through a long series of years, and from this rich treasure of experience \textsc{Kepler} had only to select what his acuity found most suitable for his purpose on each occasion, in which, moreover, the very exact knowledge of the mean motions of the planets that one already possessed by means of the observations of the ancients was of extraordinary help to him.

As in the following times the observations became ever more numerous and ever more perfect, the planetary orbits could also be determined ever more sharply. Those astronomers who occupied themselves with this after \textsc{Kepler} had the same or even greater advantages at their disposal. They did not need to ascertain entirely unknown elements from the beginning, but only to determine more sharply elements already known fairly accurately, and indeed with the help of observations which they could select as was most convenient to them.

\textsc{Newton} discovered the principle of universal gravitation, from which it followed a priori that the motions of \textls[120]{all} heavenly bodies, insofar as they are only under the influence of the sun, must be subject to \textsc{Kepler}'s laws, with slight modifications. \textsc{Kepler} had found that the orbits of the planets are ellipses, that the sun stands in one focus
\clearpage\SourceLeaf{166}\HistoricalHead{157}{R}{INTRODUCTION TO THE THEORIA MOTUS.}
\noindent of them, that the areas described by a planet about the sun are in the ratio of the times, finally that the squares of the periods of revolution in different ellipses are to each other as the cubes of the semi-major axes of the orbits. According to the principle of universal gravitation, all celestial bodies, guided by the influence of the sun, must in general describe conic sections, which become ellipses only under the circumstances in which the planets find themselves, but under other circumstances can just as well become parabolas or hyperbolas; that the sun is always located in one focus of the conic section; that the areas which one and the same celestial body describes about the sun in different times are proportional to these times; finally that the areas which different celestial bodies describe about the sun in equal times are to each other as the square roots of the semi-parameters of their orbits: this last law, which can also be applied to parabolas and hyperbolas, where there can be no question of a period of revolution, is, for ellipses, identical with the last-named law of \textsc{Kepler}. Now the guiding thread had been found to which one had to hold in investigating the motions of the \textls[120]{comets}, which until then had been inexplicable. For all comets of which one had sufficient observations, one found upon examination that one need only assume that their orbits are \textls[120]{parabolas} in order to find their observed, often very bizarre motions in perfect agreement with \textsc{Kepler}'s laws. This set the crown upon \textsc{Newton}'s great discoveries; the doctrines derived from the principle of universal gravitation received the most beautiful confirmation. One saw the planets in their ellipses and the comets in their parabolas run about the sun according to the same eternal laws, and the phenomena of the latter, hitherto so refractory, submissively yielded to the calculus.

The determination of the parabolic orbits of the comets from their observed appearances was now far more difficult than the computation of the planetary orbits chiefly because the former are visible only for a short time, and one cannot select the observations at one's convenience as with the planets, but must take them just as the position of that part of their orbits in which they were visible, relative to the simultaneous places of the earth, and other accidental circumstances
\clearpage\SourceLeaf{167}\HistoricalHead{158}{L}{VARIA.}
\noindent entail. \textsc{Newton} himself, the first geometer of his century, recognized the difficulty of this problem, and knew how to overcome it. Many geometers have, since \textsc{Newton}, occupied themselves with this same problem with more or less success, and at present its solution has been brought to a comparative degree of ease that leaves little to be desired.

Meanwhile, in this problem one circumstance must not be overlooked which contributes much to making it simpler and easier; namely, that one element (the semi-major axis, which is infinitely great) is already regarded as known. All possible parabolas, apart from their position, differ merely by the differ[ent] distance of the focus from the vertex: among conic sections in general, on the other hand, an infinitely greater variety obtains. One was indeed not entitled to assert that the orbits of the comets are actually parabolas in the strictest sense: on the contrary, one had every reason to consider this highly improbable. But one knew that the appearances of a celestial body moving in an ellipse or hyperbola with a major axis very long in proportion to the parameter differ little, in the vicinity of perihelion, from the appearances presented by motion in a parabola with the same distance of the focus from the vertex, and agree with them the more closely, the longer that major axis is. If therefore one found, as was indeed the case for almost all comets, that between the appearances as one had computed them on the assumption of a parabolic orbit and the observed ones no greater differences manifested themselves than could be explained by the unavoidable errors of the observations, which with comets are in any case usually rather considerable, one rightly concluded that the available means were by no means sufficient to decide whether and to what extent the orbit differed from a parabola, and accordingly contented oneself with the parabola found. \textsc{Halley}'s comet is an exception to this. Through its return to the sun's vicinity, observed on often repeated occasions, one had arrived at knowledge of its period of revolution; but the computation of the elliptic elements now had, since the semi-major axis was already known, fundamentally little more difficulty than the computation of parabolic elements.
\clearpage\SourceLeaf{168}\HistoricalHead{159}{R}{INTRODUCTION TO THE THEORIA MOTUS.}
\noindent It is true that for some other comets too, whose visibility had been of somewhat longer duration than usual, one has attempted to determine from the observations to what extent the orbit deviated from a parabola. But the methods devised and applied for this purpose were nevertheless always based on the assumption that this deviation was not very considerable, so that in these attempts one could use the parabola already computed beforehand and the already fairly accurate knowledge of the remaining determining elements of the orbit thereby obtained. Moreover one must add that, properly speaking, all these attempts have not yet taught anything decisive for a single comet (unless one were to except that of 1770).

As soon as Uranus, discovered in 1781, had been recognized as a planet, its orbit was first computed on the assumption that it was a circle. This leads to very easy and simple computations. Fortunately the orbit of this planet is indeed not very eccentric; one could therefore always use the results deduced from this hypothesis as a serviceable approximation for the elliptic orbit computed later. In addition, the very slow motion of the planet and the very small inclination of its orbit to the ecliptic were here favorable circumstances in more than one respect. They not only greatly facilitated the computation and permitted the application of methods which one could not have applied in other cases; together with the rather bright light of this planet, they also protected against the fear of losing its track through its invisibility from one year to the next, so that one could suitably wait with the computation of the elliptic elements until a store of observations was at hand, from which one could select for this computation those that offered the greatest convenience.

One sees that in all cases where the orbits of heavenly bodies were computed, circumstances prevailed that favored the application of special methods: chiefly the circumstance that by hypothetical assumptions one had always already been able to arrive at an approximate knowledge of some elements before one undertook the computation of an elliptic orbit. Hence it seems to have come about that to the general problem
\clearpage\SourceLeaf{169}\HistoricalHead{160}{L}{VARIA.}
\begin{list}{}{\setlength{\leftmargin}{2.5em}\setlength{\rightmargin}{0pt}\setlength{\topsep}{.3\baselineskip}}\item[]\itshape\hspace*{2.5em}To determine the true orbit of a celestial body, without further hypothetical assumptions than that it moves about the sun according to Kepler's laws, directly from observations which embrace too short a period of time for one to be able to select from them such as offer \textls[120]{special} advantages (e.g. oppositions only)\end{list}
\noindent no serious treatment whatever has been devoted up to the end of the last century, however much attraction it already has from the analytical side. Indeed until then one held that this was impossible to achieve by a short series of observations\SourceUncertain{,}{.} an opinion, to be sure, entirely false, since one now knows that, with the perfection of our present-day practical astronomy, the observations of a heavenly body during a period of a few weeks, in which it has described a heliocentric arc of a few degrees, can be sufficient\SourceUncertain{,}{.} to give an approximate knowledge of all the determining elements of its orbit without any hypothetical assumption.

It was in the summer of 1801\SourceUncertain{,}{.} that I hit upon the first fundamental ideas of the solution of the said problem set forth in the present work, and indeed on the occasion of a quite different occupation. Not seldom in such a case one lets connections of ideas which, more closely considered, might be fruitful in important consequences pass by unused, so as not to be drawn too far away from an interesting investigation. Those fundamental ideas too would perhaps have met such a fate, had they not quite by chance fallen at a moment\SourceUncertain{,}{.} which could not have been more favorable for their preservation. For it was just at this time that the first more exact news of the new planet discovered by \textsc{Piazzi} on 1 January 1801 reached the public. Never before had a case arisen in astronomy where the need for a method, independent of all hypotheses, of determining the orbit of a planet with the greatest possible accuracy from a short series of observations had been so palpable and so urgent as then, when, after a considerable interval, the rediscovery and further preservation of an extremely small planetary atom, visible only through good telescopes, depended solely on an already very approximate knowledge of its orbit. Consequently I could find no more decisive touchstone for the importance and practical usefulness of my ideas than if I
\clearpage\SourceLeaf{170}\HistoricalHead{161}{R}{INTRODUCTION TO THE THEORIA MOTUS.}\HistoricalFoot{XII.}{21}
\noindent made an application of them to the determination of the orbit of Ceres, which in the few weeks of its first visibility had shown a geocentric motion amounting to only three degrees, and now, one year later, had to be searched for in a quite different region of the sky. This first application of the method was made in October 1801, and Ceres was found again in the first clear night in which it was searched for with the help of the results derived from it\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{On 7 December 1801 by M[r]. \textsc{von Zach}.}\endgroup. A second, a third and a fourth new planet have not long afterwards given occasion to prove anew the general usefulness of the method.

Soon after the rediscovery of Ceres I was urged by several esteemed astronomers to make public the methods I had used; but partly many other hindrances, partly the wish to treat this subject in detail, partly finally the hope that continued occupation with these labors would give occasion to bring the various parts of the method to a higher degree of perfection, generality and ease, are the reasons why I satisfy the wish of these friends only now. I flatter myself that there will be no cause to be dissatisfied with this delay. In this interval I have gradually altered so much in the methods I first used, added so many things, and struck out on entirely new paths for many parts, that only slight similarity would still be found between the manner in which I at first actually computed the planetary orbits and that set forth in the present work. Now although it was certainly not part of my plan to give a complete account of all these investigations of mine, I nevertheless believed that I ought not to suppress entirely many of my earlier methods, later exchanged for others, especially when they concerned the solution of particularly interesting problems. Rather, besides the properly easiest and most useful methods of solving the said principal problem, I have, from all that I have found remarkable and practically proven in my by now rather long occupation with the computations concerning the motion of the heavenly bodies, here brought
\clearpage\SourceLeaf{171}\HistoricalHead{162}{L}{VARIA.}
\noindent together. However, in doing so I have always treated what is my own in greater detail and touched on what is already known only insofar as it was necessary for the completeness of the whole.

In this way the work divides of itself into two parts. The \textls[120]{first} is intended to investigate all the most interesting and useful relations between the various quantities that bear on the motion of the heavenly bodies about the sun according to [the] laws of \textsc{Kepler}. These investigations also give occasion, among other things, to several peculiar procedures for deriving the geocentric phenomena from the elements. These phenomena are the result of an artfully intricate combination of the elements, and one must therefore first acquire an intimate acquaintance with all the individual interweavings in this fabric before one may hope to disentangle the individual threads again and successfully to resolve the whole into its original constituents. In the \textls[120]{second} part it then becomes all the easier to solve this inverse problem, namely to derive the elements from the phenomena, since the greater part of the individual operations required for this is already known from the first part, and the main thing is only to collect them, to arrange them and to join them into a whole.

I have accompanied most of the problems with examples, and indeed, where this could be done, with such as are taken from actual cases. This will, I hope, serve to prove the practical usefulness of the solutions and to make it more evident, and, through the increased ease with which even the less practiced will be able to familiarize themselves with the whole, to increase the number of friends of these computations, which make up one of the foremost and most beautiful parts of theoretical astronomy.

\bigskip\bigskip
\begin{center}REMARKS.\end{center}
{\small In the autumn of 1806 \textsc{Gauss} began the elaboration of his »\textit{Theorie der Bewegung der Himmelskörper nach den Keplerschen Gesetzen}«, and about April 1807 the work was completed in the German language (cf. the letters to \textsc{Olbers} of 29 September 1806 and of 28 April 1807); he did not yet have a publisher for the work. \textsc{Olbers} turned in this matter to the bookseller \textsc{Perthes} in Hamburg, who at first declined, but then declared himself ready to publish the work in the \textls[120]{Latin} language (cf. the letters of \textsc{Olbers} to \textsc{Gauss} of 21/22 April and of 6/7 May 1807). \textsc{Gauss} came}
\clearpage\SourceLeaf{172}\HistoricalHead{163}{R}{ADDITION TO THE »SUMMARISCHE ÜBERSICHT«.}\HistoricalFoot{}{21*}
\noindent to an agreement with \textsc{Perthes} and began \SourceUncertain{immediately}{sogle[ink blot]h} with the translation (cf. the letter to \textsc{Olbers} of 26 May 1807). In November 1807 the printing began (cf. the letter to \textsc{Olbers} of 29 October 1807), which however proceeded only slowly and was not completed until June 1809 (cf. the letter to \textsc{Olbers} of 27 June 1809).

Of the original manuscript in the German language only the \textit{Introduction} is still extant, which is printed above.

\begin{flushright}\textsc{Brendel}.\end{flushright}

\begin{center}\rule{12em}{0.4pt}\end{center}

\bigskip
\clearpage\endgroup

%% ---- begin parts/varia_33_zusatz_summarische_uebersicht_172b_174a.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{en-native-172b}{}\HistoricalHead{163}{R}{ADDITION TO THE »SUMMARISCHE ÜBERSICHT«.}
\pdfbookmark[0]{33. Addition to the paper „Summarische Übersicht der zur Bestimmung der Bahnen der beiden neuen Hauptplaneten angewandten Methoden“.}{en-div-varia_33_zusatz_summarische_uebersicht_172b_174a-0}\hypertarget{en-div-varia_33_zusatz_summarische_uebersicht_172b_174a-0}{}\zlabel{en-div-varia_33_zusatz_summarische_uebersicht_172b_174a-0}\begin{center}{\large\bfseries 33. Addition to the paper „Summarische Übersicht der zur Bestimmung der Bahnen der beiden neuen Hauptplaneten angewandten Methoden“\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{See Werke VI, S. 148 ff.}\endgroup.}\end{center}

\begin{center}Supplements.\end{center}

Various formulas belonging to theoretical astronomy which appear not to have been known hitherto.

\begin{center}\rule{5em}{0.4pt}\end{center}

Reduction of the longitude in the orbit \(=v\) to the longitude in the ecliptic \(=\lambda\). Inclination of the orbit \(=i\), node \(=\AscNode\), latitude \(=\beta\).
\[
\begin{aligned}
\sin(v-\lambda) &= \mathrm{tg}\,\tfrac{1}{2}i\,.\,\mathrm{tg}\,\beta\,.\,\cos(v-\AscNode)\\
&= \mathrm{tg}\,\tfrac{1}{2}i\,.\,\sin\beta\,.\,\cos(\lambda-\AscNode).
\end{aligned}
\]
Mr. \textsc{Schubert} in his \textit{Astronomie}[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{\textsc{Fr. Th. Schubert}, \textit{Theoretische Astronomie}, St. Petersburg and Riga 1798, Part II, § 80.]}\endgroup] seeks the \textls[120]{tangent} of the reduction, which he must express by a series.

\begin{center}\rule{5em}{0.4pt}\end{center}

For the greatest equation of the center the following is a very convenient approximation, as long as the eccentr[icity] is not all too large.

\noindent\hspace*{6em}Eccentricity \(=\sin\varphi\)\par
\noindent\hspace*{6em}Max[imum] Eq[uation] of the Cent[er] \(=\varphi+e+\tfrac{3}{8}(\varphi-e)\)[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{***)}\footnotetext{The manuscript has, probably owing to a slip of the pen: \(\varphi+e+\tfrac{3}{8}(\varphi+e)\), cf. Werke VII, S. 291.]}\endgroup]\par
\noindent\(e\) is expressed in seconds, i.e. multiplied by 206\,265.

\begin{center}\rule{8em}{0.4pt}\end{center}

In order to find the true anomaly \(=A\) from the mean one, I always make use of the indirect method, which I find incomparably more convenient
\clearpage\SourceLeaf{173}\HistoricalHead{164}{L}{VARIA.}
\noindent than any other. Especially when one computes many places, one can always know in advance the difference of the eccentric anomaly \(=E\) from the m[ean] one to within 1 or a couple of seconds. The usu[al] formulas here would be[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{The anomalies are counted from the aphelion.]}\endgroup]
\[
\begin{aligned}
E&=m-e\sin E\\
\mathrm{tg}\,\text{½}\,A&=\mathrm{tg}\,\text{½}\,E\,.\sqrt{\frac{1-e}{1+e}}=\mathrm{tg}\,\text{½}\,E\,.\,\mathrm{tg}\,(45-\text{½}\,\varphi)\\
r&=\frac{k}{1-e\cos A}\,.
\end{aligned}
\]
\noindent I have preferred the following, partly because, with the computation carried out equally precisely, they are sharper, or, to obtain equal sharpness, require less precision in the computation, partly because they seem more convenient and, owing to the easy check, guard better against errors of computation:
\[
\begin{gathered}
E=m-e\sin E,\qquad\frac{r}{a}=1+e\cos E\\
\sin\text{½}\,(E-A)=\frac{\sin E\,.\,\sin\text{½}\,\varphi}{\sqrt{\dfrac{r}{a}}}.
\end{gathered}
\]
As a check there serves
\[
\frac{\sin E}{\dfrac{a}{r}}=\frac{\sin A}{\cos\varphi}.
\]
Above, the inverse problem occurs, where however \(r\) is already known; there the formulas stand thus
\[
\sin\text{½}\,(E-A)=\sin A\,.\,\sin\text{½}\,\varphi\,.\sqrt{\frac{r}{k}}\,.
\]
\noindent\hspace*{\parindent}As a check:\qquad\(\begin{aligned}[t]\sin A\cdot\frac{r}{k}&=\frac{\sin E}{\cos\varphi},\\ m&=E+e\sin E.\end{aligned}\)

\bigskip
\begin{center}REMARKS.\end{center}
{\small As has already been remarked on S. 117, the Municipal Library of Bremen possesses a manuscript of the paper »\textit{Summarische Übersicht der zur Bestimmung der beiden neuen Hauptplaneten angewandten Methoden}«, which is printed in the »Monatlichen Correspondenz zur Beförderung der Erd- und Himmelskunde«, September 1809 (Werke VI, S. 148).\par}
\clearpage\SourceLeaf{174}\HistoricalHead{165}{R}{ADDITION TO THE »SUMMARISCHE ÜBERSICHT«.}
\SourceUncertain{Concerning}{Uber} the origin and the fate of this manuscript, the following passages from letters give information: \textsc{Gauss} to \textsc{Olbers} on 6 August 1802: »I have therefore spent a few hours to put a wholly summary sketch of them on paper. You will nevertheless find in it everything essential; what is lacking in the development of the computation you will easily supply, and whatever else I have that is peculiar in my computations is of lesser importance. In order to reach you while you are still in Rehburg, I have hurried so much that I have not taken the time to write it out fair once more. You will forgive, on account of the cause of the haste, that I am thus sending you a mere rough draft, which I shall ask you to return to me some time in the future, when I can think of an elaborate working-out.« \textsc{Olbers} to \textsc{Gauss} on 2 November 1805: Herewith you receive back the excellent little paper on the determination of the planetary orbits, for which I thank you once more most heartily. Mr. \textsc{Bessel} has indeed copied it for me, but as a memento from your hand I should still like to have it back, if you no longer need it at all.« The printing in the Monatliche Correspondenz is accompanied by the editor, v. \textsc{Lindenau}, with the words: »When some time ago I had the good fortune to make the personal acquaintance of Prof. \textsc{Gauss}, I saw among his papers the following paper, drafted several years ago and not yet published anywhere, which contains the author's earlier method for the determination of planetary orbits.«

The Bremen manuscript, which was most kindly placed at our disposal by the director of the Bremen Municipal Library, Dr. \textsc{Knittermeyer}, bears the note: »presented to the library on 21 February 1840 by Dr. med. \textsc{Wilhelm Olbers}. According to his declaration, a manuscript prepared in his own hand by the author, Professor \textsc{Gauss}, and a gift of the same to Dr. \textsc{Olbers}. E. \textsc{Meyer}, librarian.« A comparison of the handwritings in connection with the passages from letters cited, however, leaves no doubt that this is not the original manuscript of \textsc{Gauss} but \textsc{Bessel}'s copy, all the more as the document is written very carefully and neatly and can by no means be described as a »mere rough draft«. The latter is rather likely to have remained in the hands of v. \textsc{Lindenau}. Compare also the essay on \textsc{Gauss}'s astronomical works, Volume XI, 2. The »supplements« printed above are found at the end of the Bremen manuscript and are published here for the first time.

\hfill\textsc{Brendel}.

\bigskip
\begin{center}\rule{.25\textwidth}{.4pt}\end{center}
\vspace{3\baselineskip}
\clearpage\endgroup

%% ---- begin parts/varia_34_bertrand_174b_176a.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{en-native-174b}{}\HistoricalHead{165}{R}{SUPPLEMENT TO THE »SUMMARISCHEN ÜBERSICHT«.}
\pdfbookmark[0]{34. On a letter from Gauss to J. Bertrand, concerning a passage in the Theoria Motus.}{en-div-varia_34_bertrand_174b_176a-0}\hypertarget{en-div-varia_34_bertrand_174b_176a-0}{}\zlabel{en-div-varia_34_bertrand_174b_176a-0}\begin{center}{\Large\bfseries 34.\enspace On a letter from Gauss to J. Bertrand, concerning a passage\\ in the Theoria Motus.}\end{center}

\begin{center}\rule{.7\textwidth}{.4pt}\\[2pt]
[Comptes rendus de l'Académie des Sciences, volume 40, p. 1082, Paris 1855.\\
Letter from M. J. \textsc{Bertrand}.]\\[-2pt]
\rule{.7\textwidth}{.4pt}\end{center}

{\large \{M. \textsc{Valson}, professor at the lycée of Marseille, has just submitted to the judgment of the Academy an interesting memoir on an exceptional case presented by the method by means of which M. \textsc{Gauss} determines the orbit of a}
\clearpage\SourceLeaf{175}\HistoricalHead{166}{L}{VARIA.}
\noindent planet[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{An extract of the treatise of \textsc{Valson}: \textit{Examen de la méthode de M. Gauss pour la détermination des orbites planétaires} .\ .\ .\ .\ .\ . is found in the same volume of the Comptes rendus, p. 1023.]}\endgroup]. I had pointed out this exceptional case in a lecture at the Collège de France, indicating to my listeners the passage of the \textit{Theoria motus} to which M. \textsc{Valson} alludes as a regrettable blemish in so perfect a work.

Having had, shortly afterwards, occasion to write to M. \textsc{Gauss}, I believed I could submit to him the doubts I had conceived about the correctness of paragraph 160 of his book. The illustrious geometer kindly answered my objection by a letter dated 22 January 1855. I believe I ought to transmit to the Academy a passage of this letter, which is perhaps the last that \textsc{Gauss} wrote.\}

».\ .\ .\ .\ . You mention scruples concerning an exceptional case in the \textit{Theoria motus corporum coelestium}, in which the methods set out in that work cease to be applicable. I speak[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Werke VII, S. 217].}\endgroup] of the case where an orbit is to be determined from three geocentric places of which the third coincides with the first. How could you attribute to me the absurd idea that, in this case, the orbit would become indeterminate \textls[120]{in itself}? In the place cited the only question is the solution of the problem: \textls[120]{to find a first approximation}, and it is clear as day that, in this case, the general method gives nothing: but it is no less true that the \textls[120]{data} would not leave the orbit indeterminate, and the problem of determining it would be of much interest for theory, though perhaps rather little for practice; at least, I presume that, in general, there exist two solutions differing little from each other and enormously affected by the unavoidable errors of the observations.

I received your letter at a time when the state of my health was very poor, which disposed me to put off the answer from week to week; but my hopes of a prompt recovery have not been fulfilled; on the contrary, as my health deteriorates more and more, I have thought I ought no longer to delay clearing myself of an entirely unjust accusation.«

\{One sees from these last lines what importance M. \textsc{Gauss} attached to not being suspected of an error, even a slight one and bearing on a
\clearpage\SourceLeaf{176}\HistoricalHead{167}{R}{GAUSS TO BERTRAND.\quad GAUSS TO STRUVE.}
\noindent secondary point of his work. This concern in so eminent a man has nothing in it that should surprise. M. \textsc{Gauss} was distinguished, in fact, among the geometers of the first rank, by the care he always took to deliver to the public only works long meditated. Thus, while knowing that inadvertences of detail would have taken nothing away from the admiration that his rare genius inspired, one understands that he nevertheless showed himself jealous to join to the merit of having produced so many immortal works the much lesser, though very rare, merit of never having been mistaken.\}

\bigskip\bigskip
\begin{center}REMARK.\end{center}
\begingroup\small
In a letter dated »Paris 2 mai 1877« J. \textsc{Bertrand} writes to E. \textsc{Schering}: »I myself received three letters from C. F. \textsc{Gauss}, but two of them were burned in the fire of the Commune in 1871, together with a letter addressed to \textsc{Arago} which was in my hands. One of the three letters addressed to me is in the hands of M. \textsc{Chasles}, to whom I gave it, but he has not yet found it again, and at the age of 84 his memory often fails him. As soon as he has found it again I will hasten to send you a copy of it. One of the letters that \textsc{Gauss} did me the honor of writing to me preceded his death by only a few weeks, and it concerned an inadvertence that I had believed I noticed in the \textit{theoria motus corporum coelestium} and against which he protests energetically. I inserted it in the comptes rendus de l'académie des sciences volume 40, 1855, suppressing only what did not relate to science.«

From this it follows with fair certainty that the manuscript of the letter which \textsc{Gauss} had addressed to \textsc{Bertrand} on 22 January 1855 is among those that were destroyed in the fire of the year 1871. This is also described as very probable in a communication from the son of J. \textsc{Bertrand}, Colonel J. \textsc{Bertrand}, to N. E. \textsc{Nörlund} of 12 July 1927.

\begin{flushright}\textsc{Brendel}.\quad \textsc{Schlesinger}.\hspace*{2em}\end{flushright}
\par\endgroup

\bigskip
\begin{center}\rule{6em}{0.3pt}\end{center}
\bigskip\bigskip
\clearpage\endgroup

%% ---- begin parts/varia_35_struve_176b_178.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{en-native-176b}{}\HistoricalHead{167}{R}{GAUSS TO BERTRAND.\quad GAUSS TO STRUVE.}
\pdfbookmark[0]{35. A letter from Gauss to W. v. Struve.}{en-div-varia_35_struve_176b_178-0}\hypertarget{en-div-varia_35_struve_176b_178-0}{}\zlabel{en-div-varia_35_struve_176b_178-0}\begin{center}\textbf{\large 35.\quad A letter from Gauss to W. v. Struve.}\end{center}
\begin{flushright}Göttingen, 2 March 1820.\hspace*{2em}\end{flushright}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent The immediate purpose of my letter today is to invite you to take part in certain observations of the moon which I have arranged with Messrs. \textsc{En[c]ke}, \textsc{Nicolai} and \textsc{Soldner}, and which have also already been in progress for some time. We compare the right ascension of the moon with pre-
\clearpage\SourceLeaf{177}\HistoricalHead{168}{L}{VARIA.}
\noindent arranged nearby stars, in order thereby to determine the differences of longitude of our observatories. Although the determination from a single day does not quite equal in accuracy that which is obtained from a well-observed occultation of a star, that procedure nevertheless has, on the other hand, several important advantages over the other: independence from elements of calculation that have not been entirely settled and from the inequalities of the moon's limb, which are indeed very considerable in many places, and the ease with which one can, in possession of a good transit telescope, obtain a great number of determinations by that procedure in a short time. Until now we have restricted ourselves almost entirely to the first limb of the moon, but in the summer months we shall also add some nights after the full moon. In order to win your confidence in this method, I set down for you, of the differences computed so far, those between Göttingen and Mannheim and those between Göttingen and Bogenhausen:
\begin{center}
Difference of longitude\\[2pt]
\begin{tabular}{rlrcr@{\hspace{4em}}lrcr}
\multicolumn{5}{c}{Göttingen-Mannheim} & \multicolumn{4}{c}{Bogenhausen-Göttingen}\\
1819 & Sept. & 28 & . . . . & \(353\overset{\prime\prime}{,}5\) & Sept. & 28 & . . . . & \(399\overset{\prime\prime}{,}2\)\\
 & Oct. & 1 & . . . . & 357,1 & Oct. & 1 & . . . . & 403,7\\
 & & 2 & . . . . & 354,0 & & 2 & . . . . & 406,7\\
1820 & Jan. & 22 & . . . . & 355,4 & Jan. & 21 & . . . . & 404,9\\
 & & 23 & . . . . & 347,9 & & 23 & . . . . & 406,1\\
 & & 24 & . . . . & 354,0 & & 24 & . . . . & 401,7\\
 & & 25 & . . . . & 351,2 & & 25 & . . . . & 406,7\\
 & Feb. & 22 & . . . . & 357,2 & & 26 & . . . . & 400,8\\\cline{6-9}
 & & 23 & . . . . & 354,1 & \multicolumn{2}{r}{Mean} & . . . . & 403,7\\\cline{2-5}
 & \multicolumn{2}{r}{Mean} & . . . . & 353,5 & & & & \\
\end{tabular}
\end{center}
\noindent You see that for Mannheim the greatest difference from the mean is only \(5\overset{\prime\prime}{,}6\) and for Bogenhausen only \(4\overset{\prime\prime}{,}5\); the former presupposes a difference of \(3''\) of arc between the differences of ascension observed in Göttingen and in Mannheim, if they were reduced to one instant, so that each observer need only have erred by \(0\overset{\prime\prime}{,}75\) in arc, for moon and stars in opposite senses, to explain this.

I send you herewith the list of the stars selected by Mr. \textsc{Nicolai} for the months of March and April and hope that it will arrive early
\clearpage\SourceLeaf{178}\HistoricalHead{169}{R}{GAUSS TO STRUVE.}\HistoricalFoot{XII.}{22}
\noindent enough in Dorp[a]t that you, if you are otherwise so inclined, will also be able to observe the former, at least in part. I am also sending this list to \textsc{Bessel}. For May and June M[iste]r \textsc{En}[c]\textsc{ke} will also shortly select the stars. M[iste]r \textsc{Nicolai} has so far taken upon himself the work of computing the observations made, and in future you can send yours to him or to me or to M[iste]r \textsc{En}[c]\textsc{ke}. The list, moreover, is self-explanatory; the numbers of the first column contain the approximate AR. of the first limb of the moon for Göttingen; for you it will be a couple of minutes of time smaller. Perhaps we shall put a similar list for all the months of the year 1821 into the next astronomical yearbook, in order to save the trouble of frequent copying, and perhaps to induce some other astronomers to take part. When sending in your observations you can make the reductions that depend on the position of the instrument a[nd] the rate of the clock yourself, so that only the \textls[120]{differences} of the true culmination times in true sidereal time are given; you are asked, however, to state for each star a[nd] for the moon the number of wires; with the moon itself you will try, insofar as it is at all possible, not to miss any wire, because otherwise the reduction of the individual wires easily retains some uncertainty, since the elements necessary for it cannot be obtained with the accuracy required for this purpose without some prolixity.

\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .

\begin{flushright}
Respectfully\hspace*{9em}\\
Your most devoted\hspace*{1em}\\
C. F. \textsc{Gauss}.\hspace*{3em}
\end{flushright}

\begin{center}\rule{8em}{.4pt}\end{center}
\clearpage\endgroup

%% ---- begin parts/varia_36_chronometer_179_181a.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{179}\HistoricalHead{170}{L}{VARIA.}
\pdfbookmark[0]{36. Testing of a Chronometer Made by the Clockmaker Mr. I. C. Hanneke at Bremerlehe.}{en-div-varia_36_chronometer_179_181a-0}\hypertarget{en-div-varia_36_chronometer_179_181a-0}{}\zlabel{en-div-varia_36_chronometer_179_181a-0}\begin{center}\textbf{\large 36. Testing of a Chronometer Made by the Clockmaker Mr. I. C. Hanneke at Bremerlehe.}\end{center}
\begin{center}\rule{.6\textwidth}{.4pt}\\[2pt]
{\small [Mittheilungen des Gewerbe-Vereins für das Königreich Hannover,\\ volume 1844—1845, Hannover 1845, S. 63.]}\\[-2pt]
\rule{.6\textwidth}{.4pt}\end{center}

\{This chronometer, which was mentioned above under the heading »Affairs of the Association«, was examined for its rate by M[iste]r Court Councilor \textsc{Gauss} in Göttingen, who made the following report on it:\}

I have the honor of sending herewith the register, accompanied by the necessary explanations, of the rate of the chronometer made by \textsc{Hanneke} in Bremerlehe. Since the comparisons cover a period of almost two and a half months, it does not seem necessary to continue them any longer.

It follows from this that the rate of the chronometer immediately after its arrival kept almost exactly to mean time, but, as long as it was kept in a \textls[120]{heated} room, continually accelerated, so that the clock finally gained 8 to 9 seconds daily. In an \textls[120]{unheated} room the rate at once proved a couple of seconds slower, and then became slower daily, so that at the end it had returned approximately to the original rate, conforming to mean time.

It is therefore indeed not to be denied that during this time the chronometer has not achieved what chronometers of the \textls[120]{first} quality by the first artists such as \textsc{Kessels}, \textsc{Dent} and others achieve, which, however, as is well known, also cost about three times the price that \textsc{Hanneke} has set for his chronometer; but the \textls[120]{gradualness} of the changes of rate suggests on the one hand that not so much the movement as an external cause, and probably chiefly the oil, is to blame for them; on the other hand, however, a chronometer that shows such changes of rate, which are after all always small and set in quite gradually without jumps, is almost as usable for most applications as an even more perfect one, even for nautical applications, if only the properly chronometric determinations of longitude, after larger intervals of time, are excepted.

It would therefore indeed be desirable that the worthy artist be given some encouragement.
\clearpage\SourceLeaf{180}\HistoricalHead{171}{R}{TESTING OF A CHRONOMETER.}\HistoricalFoot{}{22\textsuperscript{*}}
\providecommand{\TableBetween}[1]{\raisebox{-.5\normalbaselineskip}[0pt][0pt]{#1}}
\begin{center}{\large Register of the error and daily rate of a chronometer by \textsc{Hanneke}.}\end{center}
\begin{center}\small
\begin{tabular}{lr|r@{\ }r|r@{\hspace{\tabcolsep}\vrule width 1.2pt\hspace{\tabcolsep}}lr|r@{\ }r|r}
\hline\hline
\multicolumn{2}{c|}{\begin{tabular}{@{}c@{}}{\scriptsize 1844}\\[6pt] Noon\end{tabular}} & \multicolumn{2}{c|}{\begin{tabular}{@{}c@{}}Error relative to\\ Göttingen\\ mean\\ time\end{tabular}} & \begin{tabular}{@{}c@{}}Daily\\[6pt] rate\end{tabular} & \multicolumn{2}{c|}{\begin{tabular}{@{}c@{}}{\scriptsize 1844}\\[6pt] Noon\end{tabular}} & \multicolumn{2}{c|}{\begin{tabular}{@{}c@{}}Error relative to\\ Göttingen\\ mean\\ time\end{tabular}} & \begin{tabular}{@{}c@{}}Daily\\[6pt] rate\end{tabular}\\
\hline\hline
January & 12 & $-9'$ & $11\overset{\prime\prime}{.}2$ & \TableBetween{$+0''5$} & February & 17 & $-6'$ & $52\overset{\prime\prime}{.}9$ & \TableBetween{$+6''5$}\\
 & 13 & 9 & 10.7 & \TableBetween{0.0} & & 18 & 6 & 46.4 & \TableBetween{6.0}\\
 & 14 & 9 & 10.7 & \TableBetween{0.8} & & 19 & 6 & 40.4 & \TableBetween{6.2}\\
 & 15 & 9 & 9.9 & \TableBetween{0.7} & & 20 & 6 & 34.2 & \TableBetween{6.4}\\
 & 16 & 9 & 9.2 & \TableBetween{0.9} & & 21 & 6 & 27.8 & \TableBetween{7.7}\\
 & 17 & 9 & 8.3 & \TableBetween{2.3} & & 22 & 6 & 20.1 & \TableBetween{6.6}\\
 & 18 & 9 & 6.0 & \TableBetween{3.3} & & 23 & 6 & 13.5 & \TableBetween{7.0}\\
 & 19 & 9 & 2.7 & \TableBetween{3.0} & & 24 & 6 & 6.5 & \TableBetween{8.3}\\
 & 20 & 8 & 59.7 & \TableBetween{3.1} & & 25 & 5 & 58.2 & \TableBetween{7.2}\\
 & 21 & 8 & 56.6 & \TableBetween{3.6} & & 26 & 5 & 51.0 & \TableBetween{7.3}\\
 & 22 & 8 & 53.0 & \TableBetween{3.7} & & 27 & 5 & 43.7 & \TableBetween{5.9}\\
 & 23 & 8 & 49.3 & \TableBetween{3.8} & & 28 & 5 & 37.8 & \TableBetween{6.4}\\
 & 24 & 8 & 45.5 & \TableBetween{3.8} & & 29 & 5 & 31.4 & \TableBetween{7.4}\\
 & 25 & 8 & 41.7 & \TableBetween{3.9} & March & 1 & 5 & 24.0 & \TableBetween{6.3}\\
 & 26 & 8 & 37.8 & \TableBetween{4.1} & & 2 & 5 & 17.7 & \TableBetween{7.4}\\
 & 27 & 8 & 33.7 & \TableBetween{4.1} & & 3 & 5 & 10.3 & \TableBetween{7.5}\\
 & 28 & 8 & 29.6 & \TableBetween{4.2} & & 4 & 5 & 2.8 & \TableBetween{7.7}\\
 & 29 & 8 & 25.4 & \TableBetween{4.4} & & 5 & 4 & 55.1 & \TableBetween{7.6}\\
 & 30 & 8 & 21.0 & \TableBetween{4.4} & & 6 & 4 & 47.5 & \TableBetween{7.5}\\
 & 31 & 8 & 16.6 & \TableBetween{4.4} & & 7 & 4 & 40.0 & \TableBetween{7.7}\\
February & 1 & 8 & 12.2 & \TableBetween{4.6} & & 8 & 4 & 32.3 & \TableBetween{8.2}\\
 & 2 & 8 & 7.6 & \TableBetween{4.9} & & 9 & 4 & 24.1 & \TableBetween{8.9}\\
 & 3 & 8 & 2.7 & \TableBetween{4.9} & & 10 & 4 & 15.2 & \TableBetween{8.4}\\
 & 4 & 7 & 57.8 & \TableBetween{4.7} & & 11 & 4 & 6.8 & \TableBetween{8.0}\\
 & 5 & 7 & 53.1 & \TableBetween{4.9} & & 12 & 3 & 58.8 & \TableBetween{8.2}\\
 & 6 & 7 & 48.2 & \TableBetween{4.3} & & 13 & 3 & 50.6 & \TableBetween{5.5}\\
 & 7 & 7 & 43.9 & \TableBetween{4.9} & & 14 & 3 & 45.1 & \TableBetween{4.7}\\
 & 8 & 7 & 39.0 & \TableBetween{5.1} & & 15 & 3 & 40.4 & \TableBetween{4.5}\\
 & 9 & 7 & 33.9 & \TableBetween{5.3} & & 16 & 3 & 35.9 & \TableBetween{3.8}\\
 & 10 & 7 & 28.6 & \TableBetween{4.8} & & 17 & 3 & 32.1 & \TableBetween{3.6}\\
 & 11 & 7 & 23.8 & \TableBetween{4.9} & & 18 & 3 & 28.5 & \TableBetween{3.3}\\
 & 12 & 7 & 18.9 & \TableBetween{5.2} & & 19 & 3 & 25.2 & \TableBetween{2.6}\\
 & 13 & 7 & 13.7 & \TableBetween{4.8} & & 20 & 3 & 22.6 & \TableBetween{2.3}\\
 & 14 & 7 & 8.9 & \TableBetween{5.5} & & 21 & 3 & 20.3 & \TableBetween{1.3}\\
 & 15 & 7 & 3.4 & \TableBetween{4.9} & & 22 & 3 & 19.0 & \TableBetween{0.0}\\
 & 16 & 6 & 58.5 & \TableBetween{5.6} & & 23 & 3 & 19.0 & \TableBetween{0.5}\\
 & 17 & 6 & 52.9 & & & 24 & 3 & 18.5 & \\
\end{tabular}
\end{center}
\clearpage\SourceLeaf{181}\HistoricalHead{172}{L}{VARIA.}
Remarks.\quad The chronometer was compared twice every day, namely at 9 o'clock in the morning and at 3 o'clock in the afternoon: the mean of the two comparisons is entered in the above table as the error at noon. The minus sign (\(-\)) with the error means that the chronometer was \textls[120]{behind} the mean time of the observatory during the whole period; the plus sign (\(+\)) with the rate, on the other hand, means that it went \textls[120]{faster} than according to mean time.

During the first two months, or more precisely until noon of 13 March, the chronometer was kept in a heated room, and the temperature at the place where it stood may always be estimated at nearly \(15^0\) Reaumur, with the exception of the later hours of the night, when it may have gone down a few degrees lower. The chronometer came into a lower temperature only during the few minutes when it was brought into the latter for comparison with the main clock of the observatory.

From 13 March on, however, the chronometer remained uninterruptedly in the observatory, where the temperature during the period in question (until 24 March) always stayed very nearly at \(3^0\).

The chronometer was wound every day at the same hour.

\bigskip
\begin{center}\rule{.22\textwidth}{.4pt}\end{center}
\bigskip\bigskip\Needspace{13\baselineskip}
\clearpage\endgroup

%% ---- begin parts/varia_37_dangos_181b_185.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{en-native-181b}{}\HistoricalHead{172}{L}{VARIA.}
\pdfbookmark[0]{37. On the Comet of d'Angos.}{en-div-varia_37_dangos_181b_185-0}\hypertarget{en-div-varia_37_dangos_181b_185-0}{}\zlabel{en-div-varia_37_dangos_181b_185-0}\begin{center}{\large\textbf{37.\quad On the Comet of d'Angos.}}\end{center}
\begin{center}[1.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Schumacher}, Göttingen, 30 May 1846.\end{center}
\begin{center}\rule{.75\textwidth}{.4pt}\\[1pt]
{\footnotesize Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher}, V, Altona 1863, S. 163, 159.}\\[-4pt]
\rule{.75\textwidth}{.4pt}\end{center}
\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\ .\ For a long time I have learned in the most manifold ways that epistolary discussions about controversial questions seldom yield anything but the annoyance of having wasted time and effort.\ .\ .\ .\ .\ .\ An exception I shall never forget was our \textsc{Olbers}, with whom I very often had such little skirmishes, which every time (leaving aside the case of \textsc{Dangos}'s fraud, which
\clearpage\SourceLeaf{182}\HistoricalHead{173}{R}{ON THE COMET OF D'ANGOS.}
\noindent\textsc{Olbers} regarded as \textls[120]{proven} by \textsc{Encke}, whereas I regarded it only as brought to a certain degree of probability, \textls[120]{far} removed from certainty\ .\ .\ .\ .\ .) reached their goal in a satisfactory way.\ .\ .\ .\ .\ .

\bigskip\Needspace{13\baselineskip}
\begin{center}[2.]\end{center}
\begin{center}\rule{.6\textwidth}{.3pt}\\[2pt]{\small Astronomische Nachrichten, Bd. 66, 1866, Nr. 1574, columns 219---222.}\\[-4pt]\rule{.6\textwidth}{.3pt}\end{center}
\begin{center}\textls[120]{Letter from Mr. C.} \textsc{Behrmann} \textls[120]{to the Editor.}\end{center}
\{In N. 1555 of the Astron. Nachrichten[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Astronomische Nachrichten, Bd. 65, edited by C. A. F. \textsc{Peters}, 1865, columns 288---296.]}\endgroup] there is an essay on the second comet of 1784 by Prof. \textsc{d'Arrest}. In a note[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{loc. cit. columns 295, 296.]}\endgroup] you make mention of \textsc{Gauss}'s view, as he expressed himself on this matter in a letter to \textsc{Schumacher}[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{See the passage of the letter printed above under 1.]}\endgroup]. It will perhaps be agreeable to you and to the readers of the Astronomische Nachrichten to learn something more precise about \textsc{Gauss}'s view in the following short essay. This piece dates from the last decade of his life and seems to be entirely ready for printing or for some other communication; some unknown circumstance must have kept him from publishing it. I communicate the manuscript to you here verbatim:\}

\begin{center}\textbf{On the Comet of Dangos.}\end{center}
In von \textsc{Zach}'s Correspondance Astronomique T. 4 p. 456\,ff. \textsc{Encke} has shown[\begingroup\GaussNewcommand{\thefootnote}{\textdagger)}\footnotemark\GaussNewcommand{\thefootnote}{[\textdagger)}\footnotetext{\textit{Imposture astronomique grossière du Chevalier D'Angos.} Dévoilée par J. F. \textsc{Encke} à Gotha. Correspondance astronomique, géographique, hydrographique et statistique du \textsc{Baron de Zach}, vol. IV, 1820, S. 456---469, Notes S. 470---474. The part of \textsc{Encke}'s essay that reproduces a letter of \textsc{Olbers} is printed in \textsc{Olbers}'s \textit{Werken} Bd. I, 1894, S. 185---189. Cf. also ibid., S. 189, 190.]}\endgroup] that, in order to bring \textsc{Dangos}'s alleged observations into agreement with his parabolic elements, a general computational error would have to be assumed, which had increased all the distances of the comet from the Sun tenfold.

\textsc{Encke} at the same time reports his vain attempts to explain the observations by a parabolic, elliptic or hyperbolic orbit, and draws from them the conclusion that the observations were not made at all, but that
\clearpage\SourceLeaf{183}\HistoricalHead{174}{L}{VARIA.}
\noindent the positions were only computed from arbitrarily assumed elements, and, to the misfortune of the forger, computed incorrectly.

In consequence of this discussion \textsc{Olbers}, in his catalogue of comets printed in 18..[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textit{Astronomische Abhandlungen} edited by \textsc{Schumacher} I, 1823, S. 50.]}\endgroup], designated the comet in question as a shameful fabrication of the Chevalier \textsc{d'Angos}, an expression that has also been taken over literally into \textsc{Galle}'s table of comets of 1847.

I confess that such a crushing branding of a long-deceased astronomer has never seemed to me sufficiently justified by what \textls[120]{is available} of \textsc{Encke}'s investigation. That investigation, especially in connection with other circumstances drawn from \textsc{d'Angos}'s personality, may indeed have brought such a judgment to an exceedingly high degree of probability. But in order to be able to pronounce it with such cutting decisiveness, the absolute impossibility of explaining the published observations by a real orbit with correct computation would first have had to be placed in a \textls[120]{much} clearer light than has been done by \textsc{Encke}'s essay.

That \textsc{d'Angos}'s elements do not accomplish this may be regarded as certain, and \textsc{Encke}'s demonstration of a computational error cannot be doubted at all. But \textls[120]{that} is no proof at all of a fabrication, only an indication. For indeed, how often have true facts been explained by false hypotheses. If one demonstrates an essential fallacy in such an explanation, then what follows from it at first is only the inadmissibility of the hypothesis\SourceUncertain{,}{.} and not yet that of the facts themselves. In order to be able to declare these fabricated, their incompatibility with established truths must first be demonstrated.

All that \textsc{Encke} communicates of the computations he carried out with this aim consists merely in the indication of 5 different orbits computed by him, in which he successively assumes for the distance from the Earth on 15 April the values 0,42, \SourceUncertain{0,25}{0.25}, 0,15, 0,051, 0,0013, and determines for them such corresponding distances for 29 April that the conic section joining the positions of these two days represents the longitude of 22 April; the deviations in latitude in these 5 orbits come to 16, 14, 13, 12, \(2\tfrac{1}{2}\) minutes. The first two orbits are hyperbolas, the last three
\clearpage\SourceLeaf{184}\HistoricalHead{175}{R}{ON THE COMET OF D'ANGOS.}
\noindent ellipses. That an orbit with so close an approach to the Earth as the last one is inadmissible may appear sufficiently proven by what \textsc{Encke} adduces on this point. But when he says »that from that survey it is evident that with an increase of the distance the error in latitude also increases«, it is surely clear that this conclusion is valid only as far as the trials reach, and one remains entirely uncertain whether, with a further increase of the distance, that error in latitude might not decrease again and perhaps come to 0 at some distance.

In order to obtain better insight into this, I have induced Mr. \textsc{Gould} to attempt an independent orbit determination by the general method. His computation, based on the observations of 10, 16, 22 April, led to the principal equation:
\[
(9.9616862)\sin z^4=\sin(z+19^0\,37'\,39''12)
\]
\noindent which admits only the two real solutions:
\[
\begin{aligned}
z&=159^0\,35'\,51''646\\
z&=340\quad 57\quad 57{,}288
\end{aligned}
\]
\noindent both unusable, since \(\delta'=100^0\,35'\,16''21\).

The quantity \(\frac{\sin z^4}{\sin(z+19^0\,37'\,39''1)}\) has a maximum value at \(z=97^0\,12'\,31''\), whose logarithm is \(=0{,}03\).

Accordingly, not much is lacking for one or two further real roots to occur here, which would correspond precisely to the close approach to the Earth.

As regards the hypothesis of \textls[120]{large} distances, the following serves to bring it to light. With such distances the geocentric path would have to be concave toward the hel[iocentric] place of the Earth; according to the observations, however, it is convex. The great circle through the places of 10 and 22 April meets the ecliptic in \(270^0\,33'\,58''\) with inclination \(42^0\,56'\,23''\). The latitude in this great circle at longitude \(296^0\,48'\,41''\) becomes \(30^0\,36'\,56''\), hence error \(-5'\,5''\).

A great circle through the places of 10 April and 1 May meets the ecliptic in \(270^0\,57'\,24''21\) with inclination \(43^0\,4'\,32''57\), log tang \(\ldots\) 9,9708064. For the longitudes of the remaining days the corresponding latitudes in this great circle become:
\clearpage\SourceLeaf{185}\HistoricalHead{176}{L}{VARIA.}
\begin{center}
$
\begin{array}{@{}l@{\ \ }r@{\qquad}r@{\ }r@{\ }r@{\qquad}r@{\ }r@{\ }r@{\qquad}l@{\,}r@{\ }r@{}}
\text{April} & 14 & 315^0 & 3' & 12'' & 33^0 & 2' & 52''65 & - & 8' & 47''35\\
 & 15 & 312 & 31 & 1 & 31 & 48 & 37{,}51 & - & 10 & 32{,}59\\
 & 16 & 310 & 3 & 24 & 30 & 31 & 36{,}31 & - & 10 & 24{,}69\\
 & 17 & 307 & 39 & 49 & 29 & 11 & 57{,}14 & - & 11 & 10{,}86\\
 & 18 & 305 & 23 & 48 & 27 & 52 & 7{,}63 & - & 11 & 52{,}37\\
 & 22 & 296 & 48 & 41 & 22 & 10 & 57{,}52 & - & 11 & 3{,}48\\
 & 23 & 294 & 41 & 2 & 20 & 37 & 2{,}67 & - & 11 & 47{,}33\\
 & 25 & 290 & 59 & 59 & 17 & 46 & 3{,}93 & - & 8 & 54{,}07\\
 & 26 & 289 & 12 & 21 & 16 & 19 & 10{,}37 & - & 7 & 39{,}63\\
 & 28 & 285 & 47 & 48 & 13 & 28 & 1{,}07 & - & 4 & 57{,}93\\
 & 29 & 284 & 11 & 31 & 12 & 4 & 57{,}60 & - & 3 & 27{,}40\\
 & 30 & 282 & 37 & 17 & 10 & 42 & 17{,}36 & - & 13 & 23{,}64
\end{array}$
\end{center}
The place of the Earth was (according to Mr. \textsc{Gould}):
\begin{center}
$\begin{array}{@{}l@{\ \ }r@{\qquad}r@{\ }r@{\ }r@{}}
\text{April} & 10 & 201^0 & 49' & 20''5\\
 & 16 & 207 & 43 & 4{,}4\\
 & 22 & 213 & 33 & 2{,}8
\end{array}$
\end{center}
\noindent from which it is therefore evident that the convexity of the geocentric path was turned toward the heliocentric place of the Earth.

If one assumes the orbit to be rectilinear at infinite distance, one that represents the longitudes of the 10th, 22nd, 31st, then the perihelion is:
\begin{center}April 18,65700, in arg. of latitude \(43^0\,24'\,44''\).\end{center}
\noindent For another time: \(\mathrm{tang}\,v=[8{,}64187]\,(t-18{,}65700)\).
\begin{center}
$\begin{array}{@{}r@{\qquad}r@{\ }r@{\ }r@{\qquad}r@{\ }r@{\ }r@{\qquad}r@{\,}r@{\ }r@{}}
f & \multicolumn{3}{c}{\text{Comp. arg. of latitude}} & \multicolumn{3}{c}{\text{Longitude}} & \multicolumn{3}{c}{\text{Error}}\\[-3pt]
\multicolumn{1}{c}{$\downbracefill$} & \multicolumn{3}{c}{$\downbracefill$} & \multicolumn{3}{c}{$\downbracefill$} & \multicolumn{3}{c}{$\downbracefill$}\\
10{,}60619 & 19^0 & 26' & 24'' & 325^0 & 53' & 15'' & \multicolumn{3}{c}{0}\\
16{,}63819 & 5 & 33 & 28 & 310 & 28 & 15 & + & 24' & 51\\
22{,}62407 & 350 & 8 & 3 & 296 & 47 & 56 & \multicolumn{3}{c}{0}\\
26{,}66678 & 340 & 39 & 4 & 289 & 1 & 20 & - & 11 & 1\\
31{,}61826 & 330 & 23 & 38 & 281 & 7 & 58 & \multicolumn{3}{c}{0}
\end{array}$
\end{center}
Göttingen, 1866 Febr. 10.
\begin{flushright}C. \textsc{Behrmann}.\end{flushright}
\begin{center}\rule{12em}{0.4pt}\end{center}
\clearpage\endgroup

%% ---- begin parts/varia_38_antrittsvorlesung_186_208.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{186}\HistoricalHead{177}{R}{ASTRONOMICAL INAUGURAL LECTURE.}\HistoricalFoot{XII.}{23}
\pdfbookmark[0]{38. Astronomical Inaugural Lecture.}{en-div-varia_38_antrittsvorlesung_186_208-0}\hypertarget{en-div-varia_38_antrittsvorlesung_186_208-0}{}\zlabel{en-div-varia_38_antrittsvorlesung_186_208-0}\begin{center}\textbf{38. Astronomical Inaugural Lecture.}\end{center}
It will not be inexpedient, --- if at the very opening of these lectures I explain the point of view from which I regard them\SourceUncertain{.}{,} so that you know in advance what you have to expect from them. The knowledge whose sum constitutes astronomy is the yield of labors of more than 2000 years on one of the very richest subjects of human knowledge, in which the first minds of all ages have summoned all the resources of genius and diligence: seldom or never have \textls[120]{steps backward} been taken in this great undertaking; even the dark centuries of the Middle Ages, when the sciences did after all find a refuge among the Arabs, were not entirely lost for the progress of astronomy, and especially in the last two centuries, when so much combined to accelerate the giant strides of science, it has risen to such a height that it is hardly possible any longer for One person to be master of it in its whole extent. It is therefore self-evident that in the few hours we devote to astronomy in these lectures we cannot \textls[120]{exhaust} that for which a human life hardly suffices; that we cannot set out to become acquainted with the \textls[120]{whole} great domain of astronomy in all its details most completely and most exactly; that you cannot expect, after hearing these lectures, even if you missed not a word of them, to be now thoroughly conversant with \textls[120]{everything} that the human mind has brought to light. Moreover, the finer investigations in particular rest on so many and such deep preliminary attainments in pure mathematics, which I may well not yet presuppose in all of you throughout, and finally it is also not your aim to train yourselves into actual astronomers by profession, which, understandably, can be accomplished by lectures here just as little as, or rather even less than, in other sciences. --- Let us therefore consider somewhat more closely the \textls[120]{aims} that one may have in attending astronomical lectures. I imagine that in this respect \textls[120]{three} classes of listeners may chiefly
\clearpage\SourceLeaf{187}\HistoricalHead{178}{L}{MISCELLANEOUS.}
\noindent be distinguished. Some wish to obtain a clear insight into the truths of astronomy of most general interest, because it is unworthy of an educated person to be a complete stranger to them, because these truths hold so great a charm for a very natural desire for knowledge; but they lack the deeper mathematical preliminary knowledge too much to be able to penetrate into the interior of the investigations, and they are therefore content to know only the principal results of such inquiries, whose detail is inaccessible to them, and to obtain an idea of the manner \textls[120]{in which} they could have been found. The demands and wishes of this class, which one could call the class of th[eoretical] dilett[antes], will be directed chiefly toward a really clear and detailed treatment of the elementary subjects and toward the selection of such truths and doctrines as are interesting without being difficult, as well as toward the omission of everything that would be unintelligible and therefore useless to them. To a second class I count those who do not restrict themselves merely to theoretical knowledge of what is of most general interest, but at the same time wish to prepare themselves for a certain practical activity, without, however, wishing either to become actual practical astronomers or to fathom the deepest secrets of the theory. These would be the practical dilettantes. By practical activity I do not here understand the mere indolent viewing of the most striking objects of the sky, such as the moon and its spots, the planets, the sun, the nebulous stars and the like, through telescopes, for this would rather be the business of the \textls[120]{merely} theoretical dilettante, since no particular knowledge or skills are further required for it; rather I understand by it occupation with such observations as lead to a certain purpose and can have their value, and sometimes a great value, even for the astronomer, for which it is therefore required at least that one be in a position to make exact time determinations, to determine the polar altitude, to draw exact meridian lines, and perhaps also to observe places of planets and comets and the like, further that one have advanced so far in astronomical calculation as to be able oneself to compute the observations made and to draw results from them. Whoever counts himself in this class will now also wish to penetrate deeper and to be thoroughly instructed on many more subjects: most
\clearpage\SourceLeaf{188}\HistoricalHead{179}{R}{ASTRONOMICAL INAUGURAL LECTURE.}\HistoricalFoot{}{23*}
\noindent parts of spherical astronomy will be indispensable to him if in his occupations he does not wish to proceed merely mechanically but also to understand properly the grounds of his operations. He will at the same time wish to become acquainted with the most useful astronomical instruments, their construction and manner of handling, not merely theoretically but also practically: he must therefore be given the opportunity to set his own hand to the work, to observe himself, and to draw results from the observation by calculation. But to acquire also \textls[120]{skill} in such practical occupations, the time of a course of lectures that is to comprise all the main parts of astronomy is of course far too short, and understandably that skill can be attained only gradually through continued practice. To the third class, finally, are to be counted those who set themselves no limits in their study of astronomy, and therefore do not shrink from acquiring all the necessary auxiliary knowledge in order to obtain as thorough and complete a knowledge as possible of all parts of astronomy. According to what I explained at the very beginning, this can be done only through persistently continued study of one's own, and not through mere lectures. Oral instruction is to serve merely as a guide at the first steps, is to prevent erroneous views from becoming fixed at the outset and one from taking wrong and unsuitable paths, is to give opportunity to exercise the mathematical faculty of conception and one's \textls[120]{own} reflection; in a word, oral instruction is to lead up to the point from which one can go further by one's own study. Beyond a \textls[120]{certain} point, in the mathematical sciences, oral instruction is not merely superfluous but even harmful: one must not need a tutor from the beginning to the end of one's course, but must in time come of age oneself; surely it is worth a hundred times more when one resolves a difficulty by one's own exertion than when one needs the guidance of others ever and again, just as the successful results of one's own reflection are always worth a hundred times more than all borrowed wisdom of others. Of course, on the other hand, one must also not believe oneself relieved too early of the necessity of oral instruction: as long as, in studying writings that are not notoriously faulty, obscure and unclearly written, one still
\clearpage\SourceLeaf{189}\HistoricalHead{180}{L}{MISCELLANEOUS.}
\noindent often stumbles and finds difficulties that one cannot remove oneself, oral instruction is still indispensable.

The teacher of astronomy who has only listeners from \textls[120]{one} of these classes, with entirely equal preliminary knowledge and equal aims, will now easily be able to make the selection of subjects in accordance with their wishes and needs and to arrange the presentation accordingly. Meanwhile, many sorts of gradations between those classes can still be imagined, and in a mixed audience, even if not a numerous one, a complete equality in preliminary knowledge and practice is not to be presupposed in all. The teacher, who in any case cannot be exactly informed about this, will therefore have to try to satisfy everyone as far as possible; but for that very reason each individual listener must also be fair enough not to demand that the presentation be arranged merely according to \textls[120]{his} individual wishes. The more practiced listener must put up with subjects often being developed in detail which he perhaps grasps after a few hints or already knows; the less practiced may not demand that all investigations lying beyond his purposes be excluded absolutely, or that those for which he lacks the preliminary knowledge be treated only superficially[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{The paragraph ending here, which begins with the words »The teacher of astronomy«, is marked in the manuscript with the note »is dropped«.]}\endgroup].

These, m[y] g[entlemen], are my views on the teaching of astronomy in general, and I shall try to arrange mine in the way that seems most expedient to me according to what I know of your aims and preliminary knowledge. You have all already laid a good foundation in the mathematical preliminary knowledge, and I shall therefore not need to be either all too detailed with the easier subjects or all too timid with the more difficult ones, and to stop short there at superficial half-knowledge. With our limited time, of course, many investigations can be taken up only summarily; in such cases I shall always acquaint you with the best writings, and shall myself lay before you those that I have in my own collection, so that, if you have time and inclination, you can instruct yourselves further in the future. Should I here and there have to presuppose propositions that would not be
\clearpage\SourceLeaf{190}\HistoricalHead{181}{R}{ASTRONOMICAL INAUGURAL LECTURE.}
\noindent known or familiar to all of you, or should anything in my lecture otherwise have been obscure and unintelligible to you, I count on your pointing it out to me, and I shall always take pleasure in giving you the necessary explanations.

To begin with, this course of lectures is, to be sure, properly devoted only to \textls[120]{theoretical} astronomy; meanwhile you should nevertheless come to know the phenomena of the heavens not merely from hearsay but through your own observation; moreover, even theoretical insight would remain deficient without some acquaintance with the construction a[nd] theory of those measuring instruments which, in the present state of astronomy, are the most serviceable, and since your number is so small, it will be quite feasible. that you make yourselves still better acquainted with the use of the instruments by putting your own hands to them. But to train yourselves for actual practice, the time in this course is, as you understand, much too short, and for that a longer continued exercise is necessarily required.

I have so far spoken of the purposes which one can expect to attain through astronomical lectures in general and through the present ones in particular; to this there now very naturally attaches the question: which is the most suitable order in which the various principal parts of astronomy can be presented? To decide this, we shall therefore have to begin with the questions: what \textls[120]{is} astronomy in general, and which are the various principal parts of astronomy?

\begin{center}--\end{center}

The object of \textls[120]{astronomy} or the \textls[120]{science of the stars} is the totality of the cosmic bodies, insofar as \textls[120]{we} have a scientific knowledge of them. The definition would be too presumptuous if we wished to say unconditionally that \textls[120]{all} cosmic bodies are the object of astronomy, for it is not merely possible but highly probable that there may be some cosmic bodies of an entirely peculiar kind whose existence remains wholly unknown to us. Thus, according to the present state of the science, it concerns itself with the sun, with the 10 principal planets, to which our earth itself, insofar as it is entirely similar to the other principal planets, is added as the 11th, with the moon, the moons or satellites of the other planets, the rings of Saturn, the comets, the fixed stars and nebulae. Of all these
\clearpage\SourceLeaf{191}\HistoricalHead{182}{L}{MISCELLANEOUS.}
\noindent cosmic bodies, however, only that properly belongs to astronomy which we really \textls[120]{know}, which is founded on reliable observation, deduced from it by maturely considered reasoning and rigorous calculation, and irrefutably confirmed by perfect, never disturbed agreement. But not poorly founded conjectures, idle dreams and hypotheses plucked out of the air. About the physical constitution of the cosmic bodies, however, we fundamentally know only very little, and astronomy as an exact science can therefore admit only few of the conjectures about it, and only such as are formed with great caution in accordance with the rules of analogy. \textls[120]{Opining} in astronomy ceases, and actual knowledge begins, only with those objects that are capable of a mathematical treatment: and these are the size and shape of the h[eavenly] b[odies], their distances, their mutual positions and quite \textls[120]{especially} the changes in their mutual positions or, in other words, the \textls[120]{motions}. Indeed, the investigation of the motion of the h[eavenly] b[odies], compared with what we otherwise know of them, is of such preponderant extent that some writers have thereby been induced to define astronomy simply as the science of the motion of the h[eavenly] b[odies], according to the principle that the name is taken from the predominant part. This definition is, to be sure, too narrow for our present-day astronomy; in the ancient astronomy, however, this was less the case, since we owe our knowledge of the size and shape of the c[osmic] b[odies] solely to the invention of telescopes, which were unknown to the ancients. The ancients therefore had to confine themselves merely to the motion of the c[osmic] b[odies] and the investigation of their laws, which is why the name astronomy was also very fittingly chosen. The name science of the stars is also very well chosen, insofar as the word stars is taken in a wider meaning and all h[eavenly] b[odies] are understood by it. German usage is somewhat indefinite here; in the narrower sense one otherwise uses Stern only for fixed star, and then one is accustomed to use the word Gestirn for the more general concept; yet usage is wavering in this too, and some understand by Gestirn the aggregate of fixed stars standing suitably close together, or what is otherwise called a constellation\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{French: astre, étoile; Latin: sidus, stella.}\endgroup.
\clearpage\SourceLeaf{192}\HistoricalHead{183}{R}{ASTRONOMICAL INAUGURAL LECTURE.}
Insofar now as the motions of the h[eavenly] b[odies] are the chief object of astronomy, it is clear that this science must give us the answer to the following 3 questions:
\begin{list}{}{\setlength{\leftmargin}{3.2em}\setlength{\labelwidth}{1.4em}\setlength{\labelsep}{.5em}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}\setlength{\topsep}{0pt}}
\item[1.] What are the motions of the heavenly bodies, and according to what laws do they take place,
\item[2.] What are the causes of these motions, and how are they such;
\item[3.] What phenomena do these motions have as their consequence.
\end{list}
If the purpose were merely to \textls[120]{know} the doctrines of astronomy, or the answer that it gives to these 3 questions, it would be most expedient to take up these three questions either in the same order in which I have set them out, or else, instead of with the first, to begin with the 2\textsuperscript{nd} part, namely to start from the principle of universal gravitation (which is precisely the answer to the second question), to show what motions must necessarily result from it, and finally to investigate what phenomena these motions must present to \textls[120]{us}, insofar as we view them from a standpoint that is itself in motion. This order, which one could call the synthetic one, has indeed been chosen by various writers: yet for two reasons it is not advisable to follow it in first instruction. \textls[120]{First}, because then, precisely at the very first steps, very refined mathematical knowledge is already necessary, but still more \textls[120]{secondly} for the reason that on this path one does not see in what way one has arrived at the knowledge, and therefore also does not obtain a really complete and living conviction of its truth. For the attainment of \textls[120]{this} purpose it will be more advantageous to follow an exactly reverse, hence analytic, procedure: One will thus 1) start from the phenomena of the apparent motions, and indeed from those which are the result of the simplest observation, without distracting oneself by an overly scrupulous and detailed exhaustion of all possible small anomalies or modifications; next 2) by a careful dissection of these apparent motions, develop the true motions and their laws, through exact knowledge of which one will then be in a position to determine more completely and more sharply the apparent motions previously known only in imperfect outlines, and thus, by constantly continued comparison of the theory and the observed phenomenon, to test the former (the theory),
\clearpage\SourceLeaf{193}\HistoricalHead{184}{L}{MISCELLANEOUS.}
\noindent to confirm it ever anew and so to bring it to the summit of certainty: finally 3) through the consideration of the laws which underlie all motions of the h[eavenly] b[odies], one will be led onto the track of the great principle from which they all descend as from One source; one will rise to the universal principle of gravitation, and recognize in it the origin not only of all laws of motion but also of the smaller anomalies and perturbations which observation had indeed previously allowed one to suspect, but which had to remain a riddle so long as one was unacquainted with their source.

This is a condensed account of the course to be followed, which will be as far as possible the same as that by which the doctrines of astronomy either were actually found, or by which they could have been found if one had always taken the shortest and most direct path: such a procedure is naturally the most instructive and at the same time the most agreeable, since one will thereby always have at least something similar to the feeling of the first discoverers, whereas the synthetic procedure, in which one entirely loses the thread of discovery and is, as it were, crushed by the multitude and magnitude of the truths, must have something humiliating about it. Through the account which I have just given, the boundaries of the 3 principal parts of astronomy will now also become visible. The phenomena of the apparent motions of the heavenly bodies, or of the changes in the relative position of the heavenly bodies with respect to the earth, arise from the combination of the absolute motions of the h[eavenly] b[odies] with the motions of the earth. These latter, however, are, as we shall see in what follows, or rather, as you already know, twofold, namely a daily revolution about its axis (rotation) and a progressive annual one about the sun. Those phenomena now\SourceUncertain{,}{.} which have their cause merely in the daily revolution of the earth about its axis, and which, because of the rapidity of their arising and passing away, are the first to strike the senses even of the crudest observer, are the object of \textls[120]{spherical} astronomy. Here, therefore, are considered the rising and setting of the stars, their various apparent motions with respect to the horizon and meridian, and the circumstances on which these motions depend or by which they are modified. Among these circumstances, therefore, belong the polar altitude
\clearpage\SourceLeaf{194}\HistoricalHead{185}{R}{ASTRONOMICAL INAUGURAL LECTURE.}\HistoricalFoot{XII.}{24}
\noindent of the place, the general facts concerning the figure of the earth, the parallax, the refraction, the position of the heavenly bodies relative to one another and relative to certain planes, such as the equator, consequently their right ascension and declination, longitude and latitude, finally the application of those apparent motions to the measurement of time.

Of those phenomena of the h[eavenly] b[odies] which have their ground in the annual motion of the earth around the \(\odot\) and in the proper motion of the c[elestial] b[odies] themselves, spherical astronomy takes up only a few, quite in general, without which the doctrines peculiar to it would not well be intelligible, as e.g. the general facts of the annual apparent motion of the sun. The closer discussion of these phenomena, on the other hand, it leaves to the 2\textsuperscript{nd} part of astronomy, \textls[120]{theoretical} astronomy, because the proper business of the latter, namely the determination of the true m[otions] of the h[eavenly] b[odies] themselves, is all too closely interwoven with the consideration of the phenomena on which that determination must be founded. The third part finally, physical astronomy, shows how the laws of the motions derived a posteriori from the phenomena are all merely the consequences of One great natural force, universally diffused and acting everywhere in the same way. Since it does not undertake[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{The manuscript has \textls[120]{einzulassen}.]}\endgroup] to try to explain the cause of this force further, but merely assumes its existence as irrefutably proven by the phenomenon, its business is to develop the \textls[120]{effects} of this force with the help of the finest analysis: first to show the motion of the h[eavenly] b[odies] in conic sections according to the \textsc{Kepler}ian laws found in theoretical astronomy as the necessary effect of the mutual attraction of 2\textsuperscript{} celestial bodies, then to determine the perturbations in those motions which are a consequence of the mutual attraction of \textls[120]{several} c[elestial] b[odies], thus the perturbations of the principal planets among one another, the gradual advance of their orbits, the inequalities in the motion of the moon, finally also to develop the figure of the celestial bodies, whose parts have placed themselves in a state of equilibrium according to the laws of mutual attraction, [as well as] the perturbations of the rotation through change of the position of the axis of ro-
\clearpage\SourceLeaf{195}\HistoricalHead{186}{L}{MISCELLANEOUS.}
\noindent tation. These investigations are the triumph of the human understanding, but they belong to the most difficult in astronomy, require the application of the finest artifices of analysis, and are of such extent that we will hardly have time left in our course of lectures to penetrate into their interior.

Allow me now to add a few remarks on the explanations given. First I must say a couple of words about the expression \textit{apparent}. According to ordinary German usage this word carries the connotation of \textls[120]{error}: with apparent one always thinks of mere appearance, of deception; thus the apparent is always conceived as in \textls[120]{contradiction} with the true. Whoever connects this concept with the word must rightly wonder when astronomers define spherical astr[onomy] as the doctrine of the apparent motions and theoretical astronomy as the doctrine of the true motions; he will naturally ask whether it is then absolutely necessary to make one's way to truth through error, and still more, whether it is necessary to devote even an entire \textls[120]{main division} merely to teaching error. But this riddle is at once solved by the remark that astronomers do \textls[120]{not} connect the connotation of error with the word apparent; for \textls[120]{them} the apparent in a phenomenon is that which is immediately perceived by the senses, \textls[120]{without} admixture of a judgment, whereas in common usage one understands by it that which the senses perceive \textls[120]{with} admixture of a judgment, and indeed of an erroneous judgment: the astronomer uses the word in \textls[120]{his} sense because the language has no better one. The foreign languages, Latin, French, English, Italian, are more fortunate in this, since the connotation of the false does not cling to the words \textls[120]{apparens} etc. If therefore, e.g., apparent motion is spoken of, it is not thereby said, at least it does not lie in the words, that the motion is only appearance, only imagined, but that the senses perceive a motion, i.e. \textls[120]{here merely} a change of position relative to our earth; only this simple fact is designated, without deciding here whether this phenomenon arises from actual absolute motion of the object or from motion of the earth or from motion of both; insofar, then, there is here no question of
\clearpage\SourceLeaf{196}\HistoricalHead{187}{R}{ASTRONOMICAL INAUGURAL LECTURE.}\HistoricalFoot{}{24*}
\noindent error or false appearance, for the \textls[120]{senses} never judge falsely, but do not judge at all. To summarize briefly the result of this remark, then: in astr[onomy] one understands by apparent that which \textls[120]{appears}, and how it appears, in common life on the other hand that which merely \SourceUncertain{\textls[120]{seems}}{seems} to be.

A second remark concerns the boundary line between spherical and theoretical astronomy in general. It is indeed not to be denied that quite \textls[120]{sharp} boundaries between the different divisions of a science are not always possible, and even if it were possible really to draw quite sharp boundaries and to determine exactly where this truth is to be placed in the one division and that one in another, it would nevertheless, at least in a rational science, where one proposition must always be founded on another, not always be practicable to respect such boundary lines most strictly and to touch on absolutely nothing in a preceding division that properly belongs only to a later one. For this reason it would therefore be a kind of micrology if one wished to take these divisions all too precisely: if, however, many writers do not remain consistent even in principal points and do not remain true to their own definition, this surely deserves that one direct one's attention to it for a few moments, especially since by such considerations the concepts themselves are still further clarified and ordered. Such an inconsistency I now find in almost all writers in the explanations of spherical and theoretical astronomy. The former, namely, they define as the doctrine of the apparent motions, the latter as the doctrine of the true motions. Now since the true, i.\ e. absolute, motions are by no means an object of obs[ervations], but must be derived merely by \textls[120]{inferences} from the apparent motions, which experience \textls[120]{alone} furnishes, one must naturally conclude according to that definition that spherical astronomy is the scientifically ordered sum total of \textls[120]{all} that the observations offer about the apparent motions, that they, so to speak, supply the material which theoretical astronomy afterwards works up as a merely rational science in order to derive from it the knowledge of the true motions. But if you now afterwards look at \textls[120]{what} all writers present in sphe-
\clearpage\SourceLeaf{197}\HistoricalHead{188}{L}{MISCELLANEOUS.}
\noindent rical astronomy, you will find that that presupposition does not hold at all. Certainly sph[erical] a[stronomy] deals with apparent motions and \textls[120]{only} with app[arent] mot[ions], but by no means does it completely comprise the \textls[120]{whole} domain of app[arent] mot[ions]; those \textls[120]{which} it considers are indeed the most conspicuous (namely those that are connected with the apparent daily motion), but yet at bottom only the very simplest; on the other hand, with the far more intricate and for that very reason far more remarkable app[arent] mot[ions] which depend on the proper motion of the h[eavenly] b[odies] and on the annual motion of the \SignEarth{}, as e.g. the apparent forward and backward motion and standing still of the planets, the bizarre apparent motions of the comets, the finer phenomena in the app[arent] m[otions] of the \SignMoon{} and of the \SignSun, it either does not concern itself at all, or borrows only some general results from them, without which the doctrines peculiar to it would be incomplete. All those apparent motions occur only in theoretical astronomy, but not, say, as a separate first division of it (for otherwise nothing would prevent taking them, in accordance with the definition, into spherical astronomy as well) but in close connection with the true motions derived from them, so that theoretical astr[onomy] is thus half empirical science, half rational science.

By this remark the explanation that \textls[120]{I} gave earlier of the three main sections of astr[onomy] is placed in a clearer light[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{The manuscript has »setzen«.]}\endgroup]; I now add a third remark, on the expression \textls[120]{physical astronomy}. According to the account I gave earlier we understand by it the development of the true motions as consequences of the principle of universal gravity, and all the better writers connect this concept with that expression: however, one finds that some writers --- to be sure only such to whom \textls[120]{that} phys[ical] astron[omy] is a terra incognita --- use the word phys[ical] astron[omy] in an entirely different sense and understand by it the little that we know about the physical constitution of the celestial bodies themselves, their surface, atmosphere, about the sun-
\clearpage\SourceLeaf{198}\HistoricalHead{189}{R}{ASTRONOMICAL INAUGURAL LECTURE.}
\noindent spots etc., the little, I say, that we know about these objects, and the much that has been conjectured and dreamed, invented and drivelled about them. It is always good to know this solecism\SourceUncertain{,}{.} because otherwise ridiculous misunderstandings can easily arise.

I conclude this discussion of the 3 main parts of astr[onomy] with a not badly chosen simile of \textsc{Schubert} (Pop[uläre] Ast[ronomie, Theil I], p. 152)[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{In \textsc{Friedrich Theodor Schubert}, \textit{Populäre Astronomie}, first part, Hamburg, at \textsc{Perthes} \& \textsc{Besser} 1804 (new inexpensive edition 1834) S. 152 it reads: »The celestial sphere, with the countless motions that are performed in its interior and show themselves to us only on its surface, is the great clock of the universe, a machine composed of countless wheels, which in fact offers the only perfectly uniform motion by which we can measure time exactly: it is the great regulator by which all clocks made by human hands must be tested and corrected. The surface of the sphere is the dial, the apparent or spherical motions are the hands, which by their revolution indicate seconds, minutes, hours, and millennia: the true motions that go on in the interior of this machine are the wheelwork, whose simplest and most purposeful arrangement leads to the knowledge of the true system of the world: the physical force, finally, that drives all these wheels, and thereby sets the hand in motion, is the weight, the pendulum, or the spring force of the clock. Spherical astronomy considers merely the dial and the going of the hands, and teaches how every true time is indicated by it: theoretical astronomy takes the clock apart in order to examine the composition of its wheelwork; physical astronomy finally finds the first force of gravity, which sets everything in motion. This comparison seems to show most clearly in what order the mechanism of the edifice of the world must be studied. Whoever wishes to examine the construction of a clock begins with the dial and the motion of the hands, then considers the wheels that are nearest to the hands, or stand in immediate connection with them, and proceeds gradually to the more distant wheels, until by this analytic method he finally comes to the last wheel, which is set in motion directly by the pendulum.«]}\endgroup]. This simile is indeed quite happily chosen; however, one must certainly not go too far into particulars with the similarity between the great c[elestial] clock and our instruments, otherwise here too it becomes apparent that every simile limps. We can\textls[120]{not}, if I may express myself in \textsc{Schubert}'s metaphor, take apart the great world clock and its individual wheels like our pocket watches; rather, if the dial is once to represent the apparent motion, this is the only thing we may look at, and from which alone we can \textls[120]{infer} the nature of the wheels through acute combinations. If I am now to continue the simile further, then, after what I explained earlier, spherical astronomy is not so much the knowledge of the whole dial as rather the knowledge of \textls[120]{one}
\clearpage\SourceLeaf{199}\HistoricalHead{190}{L}{VARIA.}
\noindent of the hands, the one that revolves most quickly and most regularly and is the first to strike the senses; the consideration of the smaller and more hidden hands, whose motion is far more intricate, belongs to theoretical astronomy, where it must, as it were, provide the key to unriddling the interior.

You will remember that I declared that order to be the most suitable for the presentation of the parts of astr[onomy] in which the truths either were found, or at least could have been found, the preceding always having to serve as the foundation of what follows. Such an order we too shall follow as far as possible. Departures from it we shall, to be sure, often have to permit ourselves, especially in practical matters; for since I wish to acquaint you with the most important and most remarkable celestial phenomena through your own viewing, and these cannot be summoned at will at the point where one needs them in the lectures, we must seize the opportunity where we find it; if, e.\,g., there is something to observe in the satellites of Jupiter, we shall not wait with it until we have reached that point in astr[onomy] itself, because by that time \jupiter{} might perhaps no longer be visible at all. Such departures, however, will be of no significance, since in any case the main doctrines of astr[onomy] will not be entirely unfamiliar to you.

Various authors of astronomical systems and textbooks have prefixed to their writings a short extract of that auxiliary mathematical knowledge which they presuppose in the presentation of astr[onomy] itself, naturally mere disconnected propositions without system, connection and proof. I doubt that such a procedure can be of any particular use; for to one who is already familiar with these auxiliary means, such a meager presentation is superfluous, and to one who is still entirely unacquainted with the auxiliary sciences, it is nevertheless insufficient. I shall therefore not imitate such a procedure. Only of this or that formula which is perhaps frequently used and which perhaps is not yet familiar to the memory may it perhaps be good to make a compact compilation, so that one may always have them at hand wherever one needs them; but it will always be presupposed that one has already grasped the theory on which they rest: I shall therefore perhaps in due course, in sph[erical] astr[onomy], where such cases occur most often,
\clearpage\SourceLeaf{200}\HistoricalHead{191}{R}{ASTRONOMICAL INAUGURAL LECTURE.}
\noindent communicate to you such a facilitating survey of the fundamental formulas of sph[erical] astr[onomy]. With regard to other auxiliary knowledge such a procedure would, to be sure, lead us too far from our main subject; but I shall present everything less known that I may have to borrow in the way in which I believe it connects most easily and most naturally with the preliminary knowledge familiar to you. Here at the entrance it may suffice to enumerate the necessary auxiliary knowledge only summarily. That in a science\SourceUncertain{,}{.} where one calculates or measures every hour, one cannot at all do without elementary arithmetic and geometry and skill in numerical calculation, is self-evident. The inscription that an ancient philosopher set over the entrance of his lecture hall, \GreekText{Μητις αγεωμετρητος εισιτω} can be applied with far greater right still to astronomy. But also without plane and spherical trigonometry, especially the latter, considerable skill in trigonometric and analytic calculation, and various kinds of knowledge of higher geometry, one cannot get far in this science. The \textls[120]{deeper} and \textls[120]{finer} investigations, especially of phys[ical] ast[ronomy], of course presuppose far more still, and are therefore accessible only to those who have penetrated into the sanctuary of analysis. To go deeply into detail in such investigations, however, will naturally not in any case be the place in \textls[120]{our} course of lectures. Equally necessary is knowledge of the optical sciences, if one wishes to gain insight into the methods of observation, and still more if one wishes to acquire practical skills in them. With dynamics one must be thoroughly familiar in order to be able to make progress in physical astronomy.

In the prolegomena of every science it is customary that one has also occupied oneself with the question: what is the use of the science? It is no good sign of the spirit of the age when one hears such a question raised often and again and again. In it there is expressed partly an unhappy disproportion between the necessary needs of life, or those held to be necessary, and the resources for satisfying them: it is a tacit admission of a truly not honorable degree of dependence on those needs when one believes one must relate \textls[120]{everything} to our physical needs, when one demands for the
\clearpage\SourceLeaf{201}\HistoricalHead{192}{L}{VARIA.}
\noindent occupation with a science a justification, as it were, and cannot comprehend that there are people who study \textls[120]{merely} because studying itself is also a need for them. But such a way of judging documents not merely our poverty, but at the same time a petty, narrow-minded and sluggish way of thinking, a disposition always to calculate anxiously the reward of every exertion of strength, a coldness and an insensibility toward what is great and does honor to man. One cannot, unfortunately, conceal from oneself that one finds such a way of thinking very widespread in our age, and it is surely quite certain that precisely this way of thinking stands in a very close connection with the misfortune that has befallen so many states in recent times; understand me rightly, I am not speaking [of] the so frequent lack of sense for the sciences in themselves, but of the source from which it flows, of the tendency to ask everywhere first about the advantage and to relate everything to physical well-being, of the indifference toward great ideas, of the aversion to exertion of strength merely out of pure enthusiasm for a thing in itself: I mean that such traits of character, when they are very predominant, may have given a strong turn to the catastrophes that we have experienced. There are sciences which cannot thrive at all with such a way of thinking, to whose study one is not encouraged by the consideration of usefulness in the ordinary sense, by the prospect of advantages for physical existence, to which one must be drawn merely by a pure, disinterested joy in the study itself. Astronomy, it is true, does not properly belong among these sciences; one perhaps forgets it at times, but upon the least reflection it is immediately obvious that human society would be in a pitiable state if there were no astronomy at all and never had been: but I maintain that the true, genuine warmth for science is not brought forth by \textls[120]{such} considerations. The fortunate great minds who created and extended astronomy, just as the other finer parts of mathematics, were certainly not spurred on by the prospect of future usefulness: they sought the truth for its own sake and found their reward and their happiness in the success of their \SourceUncertain{efforts}{Anctrengungen} alone. I cannot refrain
\clearpage\SourceLeaf{202}\HistoricalHead{193}{R}{ASTRONOMICAL INAUGURAL LECTURE.}\HistoricalFoot{XII.}{25}
\noindent from reminding you here of \textsc{Archimedes}, whom his contemporaries admired most only for his ingenious machines, for their seemingly magical effects, but who placed so little value on all this in comparison with his splendid discoveries in the field of pure mathematics, which in and of themselves, according to ordinary usage, at least \textls[120]{at that time} mostly had no visible use at all, that he recorded nothing for us about the former, while he developed the latter with love in his immortal works. You all certainly know the beautiful poem by \textsc{Schiller} [\textit{Archimedes und der Schüler}]. Let us also view sublime astronomy preferably from this finer point of view. What nobler soul has not, already early, at the sight of the starry sky, felt the lively wish to become more closely acquainted with this splendid spectacle, to fathom its wonderful phenomena and, if possible, even its hidden secrets, at least as far as his individual calling and his circumstances permit: who has not, on reading the beautiful verses of \textsc{Ovid} [P. \textsc{Ovidii Nasonis} \textit{Fastorum} lib. I, 297 squ.]
\begin{list}{}{\setlength{\leftmargin}{8em}\setlength{\topsep}{.3\baselineskip}}\item[]\begin{otherlanguage}{latin}Happy the souls whose first care it was to know these things,\\
And to climb into the dwellings on high!\\
It is credible that they, alike above the vices and the places\\
Of men, raised their heads higher.\\
Venus and wine did not break their lofty hearts,\\
{[}Nor the duty of the forum, nor the toil of military service.\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{This pentameter is missing in \textsc{Gauss}'s manuscript.]}\endgroup]\\
Nor did fickle ambition, and glory steeped in false color,\\
Or the hunger for great riches tempt them.\\
They brought the distant stars near to our eyes,\\
And subjected the ether to their genius.\end{otherlanguage}\end{list}
\noindent joined in with all his heart?

This sublime enjoyment which this study of astr[onomy] affords, the peculiar satisfaction which occupation with the serious sciences gives, and which cannot be described but only felt, provided one has the sense for it, the beneficial withdrawal from the
\clearpage\SourceLeaf{203}\HistoricalHead{194}{L}{VARIA.}
\noindent sometimes unpleasant outer world through quiet contemplation that stirs up no passions, finally the greatness and sublimity of the objects themselves, which widens our view of the world and lets so much that seems great and important to us in the hostile bustle on our restless planet. appear small, and, why should we not confess it, the reassurance of always finding again in the wonderful arrangement of the structure of the universe the traces of an eternal wisdom, which our shortsightedness, precisely amid that hostile bustle, sometimes believes it has lost from sight: these are, to my feeling, the worthy answers to the question, what is the use of the study of astronomy? The suns, to use a beautiful saying of our incomparable \textsc{Jean Paul}, are there for something higher than merely to serve as pedometers and signposts for returning pepper fleets, and the destiny of the Muses is a higher one than that. merely to be handmaids of our needs.

Even if this side of the value of astronomy, from which I have just presented it to you, is the finer one, even if this alone already makes astronomy a worthy object of our study, we shall nevertheless not pass over its other sides, where it also shows itself in a very brilliant way with respect to its influence on the welfare of physical man. Some of these beneficial influences, to be sure, we have entirely \textls[120]{forgotten how} to value, precisely because we have enjoyed them too long already and always, because we seldom have occasion to put ourselves into the position of those who must do without them. Among these I count especially the liberation from the disgraceful and frightening superstition which ignorance so easily engenders. What foolish prejudices have not some ancient nations had, and do not uncultivated modern ones still have now, about solar and lunar eclipses?

How often have cunning people used such prejudices to deceive those caught up in them? How often have comets, whose appearance is so welcome to astronomers, not put the uninformed in fear and terror. Indeed, even in our times such unusual phenomena still often give the attentive observer occasion to remark how very much is still lacking in the general spread of the light of the sciences, what absurd notions the great
\clearpage\SourceLeaf{204}\HistoricalHead{195}{R}{ASTRONOMICAL INAUGURAL LECTURE.}\HistoricalFoot{}{25*}
\noindent mass, and even such as count themselves among the learned, have of them, and how easy it would be even today to spread such a panic terror as \textsc{Lalande} innocently excited in Paris in the year 1773. ---

Let us therefore always remember with gratitude that it is only the enlightenments of the astronomer\SourceUncertain{,}{.} that can deliver us from such disgraceful and unworthy apprehensions.

A \textls[120]{second} benefit which astr[onomy] renders us daily, and which for that very reason we accept without particularly valuing it, is the determination of time. \textls[120]{We} need only refer to our calendar, known to everyone, in order to designate in the most unambiguous way a day of the long-elapsed past or of the remotest future. \textls[120]{We} can, if it matters to us, easily learn or determine whether on such a day there was or will be full moon or new moon etc.: we simply know it no other way, but it can do no \textls[120]{harm} if for once we recall that the peoples of antiquity\SourceUncertain{,}{.} before astronomical knowledge had been developed so far, were not as well off as we are. Most nations of antiquity, which perhaps attached special importance to determining in advance the appearance of the \MoonSign-phases precisely because it was harder for them than for us, had adopted \MoonSign-months and therefore, since 12 \MoonSign-months are too short for a solar year\SourceUncertain{,}{.} and 13 too long, had to use now years of 12, now years of 13 months; as a result their reckoning of time became very confused and arbitrary, and in Greece, where \textsc{Meton} finally fixed the fluctuating year by the invention of his 19-year period, [he] was praised as a man who had rendered the highest services to all of Greece. Things were still far more confused among the Romans. This nation, whose greatness consisted in conquering and ruining the states existing alongside them, but which did little or nothing for the sciences, was for many centuries in the crassest ignorance with regard to astronomical knowledge. \textsc{Romulus} gave his citizens a year of 10 months or of 300 days: such ignorance is scarcely comprehensible even in a mass of people composed for the most part of robbers; \textsc{Numa} was revered as a sage for adding 2 months and giving the year a length of 354 or 355 days, whereby it became a perfect \MoonSign-year: that the year was still far too short even so
\clearpage\SourceLeaf{205}\HistoricalHead{196}{L}{MISCELLANEA.}
\noindent was of course bound soon to become visible through the advance of the seasons, and in order to remedy this inconvenience one had to intercalate [months] from time to time; but it is quite characteristic of this people, great only in war and as citizens, but despising all finer culture, that for over 700 years they contented themselves with this most confused reckoning of the year and left the intercalation of the months to the discretion of their priests. We know from history that these often had their intercalary months for sale for money; magistrates who wished to remain in office somewhat longer had them intercalate a month for them, unless perhaps the new candidates brought about the opposite through greater credit or more money. Only \textsc{Julius Cäsar} put an end to this abuse, but with foreign help: an Egyptian, \textsc{Sosigenes}, had to devise for him an improved calendar, which we still know under \textls[120]{his} name as the Julian one.

But not merely the large division of time into years, but also the smaller division of the day into hours we owe solely to astronomy. The ancients had no clocks as we do; they had merely highly imperfect water clocks. In Rome there was such a water clock in the market place, to which one sent a slave when one wanted to know what hour it was. Only when sundials became known could one bring somewhat greater accuracy into the divisions of time that are so necessary and important for civil life.

In Rome these became known about 300 B.C. through \textsc{Papirius Cursor}; in Greece one had them 250 years earlier. Even in the time of \textsc{Plautus} the general spread of sundials must still have been fairly new, as one sees from the fragment of one of his comedies, where a parasite complains about it in a very droll manner ([J. F.] \textsc{Montucla}, [\textit{Histoire des Mathématiques}, nouvelle édition. an VII] I, p. 718)[\begingroup\GaussNewcommand{\thefootnote}{*}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{Montucla} quotes, loc. cit., the fragment \textit{Boeotia} of \textsc{Plautus}, where it says:\par\hspace*{11em}\begin{tabular}[t]{@{}l@{}}May the gods destroy him who first discovered the hours,\\ And who moreover first set up a sundial here,\\ Who chopped up the day into little pieces for wretched me!\\ For when I was a boy, my belly was my sundial,\\ By far the best and truest of all of these.\\ Whenever it admonished you, you ate, except when there was nothing;\\ Now even what there is is not eaten, unless the Sun pleases.\end{tabular}}\endgroup]. That the
\clearpage\SourceLeaf{206}\HistoricalHead{197}{R}{ASTRONOMICAL INAUGURAL LECTURE.}
\noindent theory of sundials, or gnomonics, is a purely astronomical science lies in the nature of the matter. Now, through the invention of pendulum clocks, we are indeed in possession of the means of a far more exact time determination; but understandably the setting and correction of these can always only be done, again and again, by sundials or by other astronomical observations.

Astronomy is also of great importance for historical chronology. The ancient historians are so careless in their reckoning of time, and moreover the number of different reckonings of time among the different peoples is so great, that it would not be possible\SourceUncertain{,}{.} to bring light into it if at the same time many celestial events, especially eclipses, were not mentioned, back to which we can still calculate today, and so obtain fixed points to which events attach themselves. We would be entirely deprived of this help if there had not already been astronomers in antiquity who recorded such phenomena, and if our present-day astronomy were not so perfect\SourceUncertain{,}{.} that we can calculate back several millennia with it.

There still remain 2 of the most important applications of all, namely the application to geography and to navigation. The knowledge of the figure and size of the earth we owe solely to astronomy. That we now possess such exact maps of so many countries we owe merely to the perfecting of astronomy and of the methods of observation, to the ease with which we now make determinations of longitude and latitude. One need only cast a glance at the older maps, made at a time when the methods of observation were not yet so perfect, in order to notice at once the distortion and disfigurement of whole countries, their entirely incorrectly represented proportions of size. Not even a small detailed map, whose drawing is based, say, on a geometric or trigonometric survey, can one orient correctly without astronomical knowledge, without drawing an exact meridian line. Of large empires, as for example the Russian one, whose trigonometric survey would cost exorbitant sums, one obtains\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{\begin{center}And so the town is now quite filled with sundials:\\ The greater part of the people crawl about, parched with hunger.\end{center}\noindent The preceding text according to T. \textsc{Macci Plauti} \textit{Comoediae,} rec. \textsc{Lindsay}, t. II, Oxonii, s. d. a.]}\endgroup
\clearpage\SourceLeaf{207}\HistoricalHead{198}{L}{MISCELLANEA.}
\noindent through numerous astronomical-geographical determinations, at little cost and in a short time, usable maps which without those one would have had to forgo entirely.

And now finally, what would navigation be without astronomy? The compass and the log line are valuable aids, but very insufficient ones on long sea voyages. It is the stars that guide the mariner across the sea from one part of the world to another, and always guide him safely. How much navigation is in need of the help of astronomy, and indeed of the most refined astronomy, one can already infer from the high prizes which the foremost seafaring nation of the world, the British, have set on the improvement of the method for finding the longitude at sea. And now these methods have indeed been brought to such a degree of perfection that little remains to be wished for and almost nothing to be hoped for. The lunar tables, the star catalogues, the measuring instruments have reached a level of accuracy that seems to be the non plus ultra, unless entirely new means are discovered in the future of which we now have no idea at all, no inkling at all. The well-instructed mariner, relying on his sextant, on his sea clock, on his ephemerides, travels the straight course across the sea almost as surely as the carter travels his high road; we have examples of ships that have sailed around the whole earth, conducted their business according to plan on more than one coast along the way, and returned to the European port in less than a year. Compare with this the uncertain groping about on older sea voyages, the delays, dangers and the misfortune to which they were so often exposed merely through ignorance of their actual course, the tragicomic adventures which one still often hears of today from poorly instructed mariners, and you will feel vividly that all states which are not entirely cut off from maritime trade and navigation have the greatest reason [to] have to find the progress of astronomy, from this point of view as well, highly worthy of their attention and their support.

\bigskip\bigskip
\begin{center}REMARKS.\end{center}
{\small The manuscript of the essay printed above consists of 36 closely written small-octavo pages and belongs to the family papers in the possession of the descendants of \textsc{Gauss}'s eldest son, \textsc{Joseph},}
\clearpage\SourceLeaf{208}\HistoricalHead{199}{R}{ASTRONOMICAL INAUGURAL LECTURE.}
\noindent which (like, e.g., the \textit{diary} as well, cf. Werke X, 1, S. \SourceUncertain{485}{465}), in accordance with the disposition of \textsc{Carl Gauss} (the son of \textsc{Joseph} G., who died in Hameln on 22 January 1927), are permanently kept in the \textsc{Gauss} Archive. In the manuscript the text reproduced above is followed by bibliographic references and some key words on spherical astronomy, the printing of which was omitted.

In No. 35 of the Vierteljahrsschrift der Naturforschenden Gesellschaft in Zürich for the year 1890 (S. 236 ff.) \textsc{Rudolf Wolf} reports on a lecture notebook that \textsc{Peter Merian} of Basel took down in the summer of 1815 from a lecture course by \textsc{Gauss} on the \textit{Elements of Astronomy}. The geologist \textsc{Bernhard Studer}, he says, became acquainted with \textsc{Merian} in Göttingen in the year 1816 and, with \textsc{Merian}'s permission, made himself a copy of the lecture notebook, which, according to a testamentary disposition of \textsc{Studer}'s, is kept in the historical collection of the Zürich observatory. The passages from the notebook printed by \textsc{Wolf} loc.\,cit. coincide \textls[120]{in content} in part with the manuscript printed above. One may well assume that \textsc{Gauss} prepared the latter for his first astronomical lecture course and also used it later in his lectures on general astronomy, which should justify designating the essay as »Inaugural Lecture«.

According to the announcements of lectures in the Gött. Gelehrten Anzeigen, \textsc{Gauss} announced for the summer semester of 1808, in which he probably lectured for the first time, simply \textit{Astronomy} as his only lecture course, and in the summer of 1815 mentioned above, \textit{Theoretical Astronomy}, further \textit{The manner of computing the motions of comets} and \textit{Practical Astronomy, privately}. The title of none of these lecture courses coincides exactly with that of \textsc{Merian}'s lecture notebook; yet it may be assumed that the latter refers to the \textit{Theoretical Astronomy}.

With regard to the quotation from \textsc{Jean Paul} (above S. 194\,\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{In \textsc{Jean Paul}'s \textit{Hesperus}, at the beginning of the 13th \textit{Dog-Post-Day} (Sämmtl. Werke VII, Berlin 1926, S. 237), it says: ».\ .\ .\ These people .\ .\ .\ honor .\ .\ .\ in sublime astronomy only the transformation of suns into pedometers and signposts for pepper fleets .\ .\ .«.}\endgroup) it is of interest that \textsc{Charles de Villers} (who was professor in Göttingen from 1811 to 1814) writes in a letter to \textsc{Jean Paul} of 2 January 1813, whose manuscript is in the Prussian State Library: »Among your warmest worshipers here must also be counted the heaven- and number- and sidereal-man, Prof. \textsc{Gauss}. The quiet, gentle, ingenious \textsc{Gauss} reads and loves you almost as passionately as I do; --- this shared inclination has established a mutual affection between us, and I have you to thank for the friend with whom I might otherwise have had few points of contact.« --- We owe this passage of the letter to a kind communication from \textsc{Eduard Berend} in Berlin.

\begin{flushright}\textsc{Brendel}.\quad \textsc{Schlesinger}.\qquad\end{flushright}

\begin{center}\rule{8em}{0.4pt}\end{center}
\clearpage\endgroup

%% ---- begin parts/varia_39_encke_209_210a.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{209}\NoSourceHead
\pdfbookmark[0]{39. Gauss to Encke.}{en-div-varia_39_encke_209_210a-0}\hypertarget{en-div-varia_39_encke_209_210a-0}{}\zlabel{en-div-varia_39_encke_209_210a-0}\begin{center}\textbf{39.\quad Gauss to Encke.}\end{center}
\begin{flushright}Göttingen, 25 February 1819.\end{flushright}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
I am now occupied with investigations in the calculus of probability, by which the so-called method of least squares is founded in a new way\SourceUncertain{.}{,} independently of the law of errors and of the assumption of a large number of observations. On the former rested my justification in the \textit{Th}[\textit{eoria}] \textit{M}[\textit{otus}] \textit{C}[\textit{orporum}] \textit{C}[\textit{oelestium}], on the latter that of \textsc{Laplace}. Besides this I shall carry some investigations further or treat them more specially, since I have noticed that the method of l[east] squares is often applied in a way that is not entirely in keeping with its true spirit. I wish to mention here in particular the correction of an error that has been quite general up to now. In the Z[eitschrift] f[ür] A[stronomie\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Zeitschrift für Astronomie ed. by B. \textsc{von Lindenau} and J. G. F. \textsc{Bohnenberger}, Bd. I, 1816, S. 185; Werke IV, S. 109 ff.]}\endgroup] I have shown how, from \(n\) actually committed errors of observation \(\varepsilon\), \(\varepsilon'\), \(\varepsilon''\), \(\varepsilon'''\) \dots\ one can derive the probable error of observation (\textsc{Littrow} unsuitably calls it the most probable), which becomes \(=0{,}67\sqrt{\frac{\varepsilon\varepsilon+\varepsilon'\varepsilon'+\varepsilon''\varepsilon''+\text{etc.}}{n}}\). This is correct if \(\varepsilon\), \(\varepsilon'\) etc. are the actual errors of observation. In my example I took as such the differences of the individual obs[ervations] from \textls[120]{the mean}, and with so large a number of obs[ervations] this is of no further consequence. But it is not rigorous. According to the rigorous theory, if \(\varepsilon\), \(\varepsilon'\), \(\varepsilon''\) etc. denote not the errors of observation but the differences between the observed quantities and those that are calculated from the values of the unknown quantities determined by the m[ethod] of l[east] s[quares], one must, not by \(n\) but by \(n-m\), di-
\clearpage\SourceLeaf{210}\HistoricalHead{201}{R}{GAUSS TO ENCKE.}\HistoricalFoot{XII.}{26}
\noindent vide, if \(n\) denotes the number of observations, \(m\) the number of unknown quantities. This result is just as important in practice as it is elegant. One sees that if \(m\) is considerable in comparison with \(n\), the incorrect procedure gives \textls[120]{very} incorrect results. Thus the probable errors of the results for your comet of 1812 must now be increased in the ratio of \(\surd 2:\surd 5\). Moreover, this result of my investigation, provided only a small modification is made in the expression, is also independent of the law of errors. But the determination of the precision to be attributed to the probable error itself is not; this is also a not entirely easy problem. It is very remarkable, however\SourceUncertain{.}{,} that if the formula \(e^{-hhxx}\) is assumed, that determination of the probable error of observation is exactly as reliable\SourceUncertain{.}{,} as if it were founded on \(n-m\) actually known errors of observation. You see from this at the same time that for your comet this reliability, from the 5 normal places, becomes only very small. --- Thus, among others, the probable errors of \textsc{Bessel}'s observations with respect to the individual wire transits, which \textsc{Littrow} has determined, are also to be increased in the ratio of \(\surd 2:\surd 3\).

\vspace{5\baselineskip}\Needspace{12\baselineskip}
\clearpage\endgroup

%% ---- begin parts/varia_40_fries_210b_215a.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{en-native-210b}{}\HistoricalHead{201}{R}{GAUSS TO ENCKE.}
\pdfbookmark[0]{40. Two Letters to Jakob Friedrich Fries.}{en-div-varia_40_fries_210b_215a-0}\hypertarget{en-div-varia_40_fries_210b_215a-0}{}\zlabel{en-div-varia_40_fries_210b_215a-0}\begin{center}{\large\textbf{40. Two Letters to Jakob Friedrich Fries.}}\end{center}
\begin{center}[1.]\end{center}
\begin{center}\textsc{Wilhelm Weber} to \textsc{Fries}.\quad Göttingen, 12 February 1841.\end{center}
\noindent\hspace*{12em}\{Esteemed friend,

Your kind letter of the 28\textsuperscript{th} of last month I communicated at once to Court Councilor \textsc{Gauss}, who had the kindness to express himself orally and in detail on the questions you raise in it concerning the calculus of probabilities. I shall try to render his opinion as well as I can.

From the very beginning he agreed with you that in the applications of the calculus of probabilities one could go very wrong if one builds only on the numbers that repeated observations give, and does not
\clearpage\SourceLeaf{211}\HistoricalHead{202}{L}{VARIA.}
\noindent give its due to every other knowledge that one can obtain of the nature of the matter and its circumstances, however difficult this often may be. In this respect not enough caution could be recommended. The French mathematicians had perhaps not always observed this caution sufficiently; \textsc{Gauss} has never lost sight of this caution in any of the applications\SourceUncertain{,}{.} he has made, and in his lectures has always stated at the outset: the calculus of probabilities has the purpose of giving a definite answer only in such cases where, apart from the observation numbers, one \textls[120]{knows} nothing further about the matter or \textls[120]{wishes} to take nothing further into account.

\textsc{Gauss} mentioned a case where \textsc{Laplace}, through lack of that caution, committed an error which seems to have been noticed by no one. \textsc{Laplace} namely seeks to determine the probability of a cause which has brought the planes of the orbits of the comets closer to the planes of the orbits of the planets. He counts the comets whose orbits make an angle with the orbit of the earth between \(0^0\) and \(45^0\) and between \(45^0\) and \(90^0\), finds their numbers nearly equal, and concludes from this that probably no such cause has taken place. \textsc{Laplace} has here left out of account that\SourceUncertain{,}{.} if every position of the orbit possessed equal probability, the probability that an orbit makes an angle of \(0^0\) to \(45^0\) with the orbit of the earth is much smaller than that of an angle of \(45^0\) to \(90^0\). For if one draws from the center of a sphere a straight line perpendicular to the plane of the comet's orbit towards the one side or the other, according as the orbit is traversed forwards or backwards, and calls the point of intersection with the surface of the sphere the pole of the orbit, then, if one divides this surface into equal parts, the pole would be supposed with equal probability to lie in each part. Now, however, the part from the pole of the orbit of the earth up to \(45^0\) distance is not equal to the part from \(45^0\) to \(90^0\) distance, but \(60^0\) must be put instead of \(45^0\) in order to make the two parts equal. If one takes this geometric law into account, one must conclude the opposite of \textsc{Laplace}.

\medskip
In all the cases which you cite as ones where the calculus of probabilities finds no application, \textsc{Gauss} agrees with you in essentials and always traces the reason back to the fact that knowledge is present which, in the observation numbers to be taken as the basis of the calculation,
\clearpage\SourceLeaf{212}\HistoricalHead{203}{R}{WILHELM WEBER TO FRIES.}\HistoricalFoot{}{26*}
\noindent is not contained: e.g. when, in the case of life annuities, it is a matter of a particular person of whose constitution and manner of life we have a certain idea in comparison with the majority of people.

The high value of the calculus of probabilities, however, consists in this, that precisely in those cases where no other knowledge at all is available that could guide us, it provides some guideline: e.g. in the establishment of a life-annuity institution.

Likewise the calculus of probabilities can give the legislator a guideline for determining the number of witnesses and of judges, even if it teaches nothing for the individual case. It gives a guideline for wagers as to the ratio in which the true and untrue reports in a newspaper will stand to one another, when counts over a longer period are available. As soon, however, as it is a question of a particular case, the same holds of witnesses as of a newspaper report that we have before our eyes, of which we know much more than what those counts contain.

A statement can, by increasing the observations to which equal confidence is given for subjective reasons, be brought ever closer to the truth, i.e. to that value which would be obtained by the method of observation employed without errors of observation. If, however, the method of observation is erroneous, which is to be judged on objective grounds, e.g. according to the laws of nature that come into consideration, then a constant error runs through all the observations, which cannot be removed by repetition of the observation.

In the return of the sunrise not merely the repeated experience comes into consideration, but far more still the knowledge of the laws, which causes this and similar cases in nature to be judged quite differently from the recurring phenomena in organic nature, where one knows nothing of such laws. In the former case it follows from the failure of an expected phenomenon to appear that one has overlooked an element acting in nature: we would thus have to estimate beforehand the probability of such an oversight. Quite different is the case, e.g., with the union of animals, from which young animals proceed, one knows not how. Here one keeps merely to the repeated observation of the fact, and the probability grows with the repetition.
\clearpage\SourceLeaf{213}\HistoricalHead{204}{L}{VARIA.}
\noindent The experienced man here distinguishes probabilities where the inexperienced man makes no distinction. In the former case, however, it is merely the uneducated man, who knows nothing of laws, who holds the future return of the sun to be probable merely on account of past experience.

\textsc{Gauss} would himself probably have enclosed a few lines, if he had had something to say whose expression, so as to lose nothing in precision, would have been more difficult. He sends you his many regards. A notice has made him acquainted with your \textit{Geschichte der Philosophie}[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{J. \textsc{Fr. Fries}, \textit{Geschichte der Philosophie}, 2 volumes, Heidelberg 1837—40.]}\endgroup], whereby he has become very eager to get to know it more closely, especially as regards the aberrations of the human mind which have occurred recently.

With the request that you kindly commend me to your wife, I remain\par\noindent\hspace*{.55\textwidth}Your\par
\noindent\hspace*{.58\textwidth}most devoted\par
\begin{flushright}\textsc{Wilhelm Weber}.\}\end{flushright}

\bigskip\Needspace{13\baselineskip}
\begin{center}[2.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Fries}.\quad Göttingen, 11 May 1841.\end{center}
\noindent\hspace*{.24\textwidth}Most esteemed Court Councilor\par
\indent For the kind dispatch of your \textit{Geschichte der Philosophie} and the kind letter with which you accompanied it, I still owe you my most heartfelt thanks. I have always had a great fondness for philosophical speculation, and am now all the more glad to have in you a reliable guide in the study of the fortunes of science from the most ancient to the most recent times, since in my own reading of the writings of many philosophers I have not always found the desired satisfaction. In particular, the writings of several \textls[120]{much}-mentioned (perhaps better, \textls[120]{so}-called) philosophers. who have appeared since \textsc{Kant}, have at times reminded me of the sieve of the goat-milker[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Cf. the passage of the letter \textsc{Gauss} to \textsc{Schumacher} of 21 April 1836, Werke X\,1, S. 467, where \textsc{Gauss} speaks of »what the Romans called hircum mulcere«, and the associated \textit{remark}, ibid. S. 468. — On the whole passage of letter 2. cf. \textsc{Gauss} to \textsc{Schumacher} of 1 December 1844, S. 62, 63 of this volume.]}\endgroup], or, to use a modern image instead of the ancient one, of \textsc{Münchhausen}'s
\clearpage\SourceLeaf{214}\HistoricalHead{205}{R}{GAUSS TO FRIES.}
\noindent pigtail, by which he pulled himself out of the water. The dilettante would not venture to make such a confession before the master, had it not seemed to him as if the latter judged those merits not very differently. I have often regretted not living with you in one place, so as to be able to draw from oral conversation with you on philosophical subjects just as much pleasure as instruction.

Since you do not exclude astronomy from your occupations either, the following notice will be of some interest to you. More than 50 years ago \textsc{Herschel} believed he had seen a burning volcano in the moon on repeated occasions; in Germany, however, people were not really willing to believe it. The most interesting observation of this kind is the one which \textsc{Olbers} made on 5 February 1821; from a report on it in a letter to me I gave an extract at the time in the Göttingischen Gelehrten Anzeigen (1821, S. 449)[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Werke VI, S. 436.]}\endgroup]; \textsc{Olbers} takes the phenomenon to be reflected earthlight from a very smooth rock face, perhaps in or near the Aristarch. \textsc{Kater} had observed the same phenomenon (Philosophical Transactions F. 1821, part I), and still calls it outright a lunar volcano. If \textsc{Olbers}' explanation is the right one (as can hardly be doubted), there is reason to expect the recurrence of a similar appearance under similar libration conditions. Now, according to a hastily made rough estimate, I find that the libration conditions on the evening of 24 May of this year, and somewhat more those of 20 June, come fairly close to those of 5 February 1821. It goes without saying that one may well keep watch a day earlier already, especially since \textsc{Kater} had already observed on 4 February 1821; his description, by the way, differs somewhat from that of Dr. O[\textsc{lbers}], and on the 5th, when he himself was prevented and had left his telescope to some friends, the phenomenon also seems not to have been quite so marked in London as in Bremen. Perhaps this notice will tempt you, if the weather in Jena is favorable, to look out with a telescope for this always rare appearance.

\noindent\hspace*{\parindent}Commending myself to your kind remembrance\par
\noindent\hspace*{.3\linewidth}in most respectful devotion\par
\noindent\hspace*{\parindent}Göttingen, 11 May 1841.\hfill C. F. \textsc{Gauss}.
\clearpage\SourceLeaf{215}\HistoricalHead{206}{L}{VARIA.}
\begin{center}REMARKS.\end{center}
Letter [1.] is the answer to an inquiry which J. \textsc{Fr. Fries} addressed to \textsc{Gauss} through the mediation of W. \textsc{Weber} when he was occupied with the preparatory work for his \textit{Versuch einer Kritik der Wahrscheinlichkeitsrechnung,} Braunschweig 1842. Letters [1.] and [2.] have already been published in the \textit{Abhandlungen der Fries'schen Schule,} New Series, Part III, \SourceUncertain{Gottingen}{Göttingen} 1906, S. 434—439 by \textsc{Leonard Nelson}. In the same place there is also printed an earlier letter from \textsc{Gauss} to \textsc{Fries}, in which \textsc{Gauss} expresses his thanks for the sending of \textsc{Fries}' work \textit{\SourceUncertain{Mathematisehe}{Mathematische} Naturphilosophie,} published in Heidelberg in 1822. To \textsc{Gauss}' judgment of this work refers a remark of M. J. \textsc{Schleiden} in the essay \textit{Über den Materialismus in der neueren deutschen Naturwissenschaft,} Leipzig 1863, where one reads on S. 43 the following: »When I (1830—1834) was studying in Göttingen, one of the more solid students came to \textsc{Gauss}, saw the work named on his table and said .\ .\ .\ .\ But, Professor, do you really occupy yourself with that muddled philosophical stuff? Whereupon \textsc{Gauss} turned very earnestly to the questioner with the words: Young man, if in your triennium you get so far that you \SourceUncertain{can}{can} appreciate and understand this book, then you will have used your time far better than most of your fellow students.« Cf. also L. \textsc{Koenigsberger}, \textit{Zur Erinnerung an Jacob Friedrich Fries,} Sitzungsberichte der Heidelberger Akademie der Wissenschaften, Mathem.-naturw. Klasse, year 1911, \SourceUncertain{9}{0}th treatise, S. 11 and 27.

The manuscripts of letters [1.] and [2.] are among the posthumous papers of \textsc{Fries}; they were inaccessible to us.

\begin{flushright}\textsc{Schlesinger}.\end{flushright}

\vspace{3\baselineskip}
\clearpage\endgroup

%% ---- begin parts/varia_41_hellwig_215b_226.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{en-native-215b}{}\HistoricalHead{206}{L}{VARIA.}
\pdfbookmark[0]{41. A letter from Gauss to Joh. Chr. Ludwig Hellwig.}{en-div-varia_41_hellwig_215b_226-0}\hypertarget{en-div-varia_41_hellwig_215b_226-0}{}\zlabel{en-div-varia_41_hellwig_215b_226-0}\begin{center}{\large\bfseries 41. A letter from Gauss to Joh. Chr. Ludwig Hellwig.}\end{center}
\begin{center}[1.]\end{center}
{\large
\noindent\hspace*{2em}\{From\par
\noindent\hspace*{2.5em}J. \SourceUncertain{H.}{II.} \textsc{Uflakkers} \textit{Exempelbuch für Anfänger und Liebhaber der Algebra}\par}
{\small
\noindent\hspace*{.28\textwidth}first edition 1793; second edition 1799;\par
\noindent\hangindent=.31\textwidth\hspace*{.28\textwidth}third edition, after the death of the author, Pastor \textsc{Uflakker} at Ohrum in the Hildesheim territory, edited by \textsc{Joh. Chr. Ludwig Hellwig}, Prof. of Mathematics and Natural History at the Collegium Carolinum and at the Catharinen-Gymnasium in Braunschweig, 1804.\par
\noindent\hspace*{.28\textwidth}At the Schulbuchhandlung.\par}
{\large
\noindent Problem 250 [page 88 of the third edition].

A butcher has bought [100] sheep of three kinds for 100 thalers. One head of the middle kind costs 24 Gr. 7 Pf. more than one of the small kind, and the larger ones all together cost 2 Thlr. 21 Gr. less than the middle ones. How many head has he bought of each kind, and at what price each head?\par}
\clearpage\SourceLeaf{216}\HistoricalHead{207}{R}{GAUSS TO HELLWIG.}
Answer: Among other possibilities, he may have bought:

\begingroup\GaussNewcommand{\thefootnote}{*)}
\begin{center}\begin{tabular}{@{}r@{\ \ }l@{\ \ }l@{\ \ }r@{\ }l@{\ \ }r@{\ }l@{\ \ }l@{\ \ }r@{\ }l@{\ \ }r@{\ }l@{}}
33 & large & at & 1 & Thlr. & 12 & Gr., & make & 44 & Thlr. & & \\
43 & middle & at & 1 & Thlr. & 3 & Gr., & make & 46 & Thlr. & 21 & Gr. \\
24 & smaller & at & 14 & Gr. & 1 & Pf., & make & 9 & Thlr. & 15 & Gr.\,[\footnotemark] \\ \hline
100 & sheep & \multicolumn{6}{c}{.\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .} & 100 & Thlr.\SourceUncertain{]}{\}} & & \\
\end{tabular}\end{center}
\GaussNewcommand{\thefootnote}{[*)}\footnotetext{1 Thlr. \(=\) 36 Gr.; 1 Gr. \(=\) 8 Pf.]}\endgroup

\bigskip\Needspace{13\baselineskip}
\begin{center}[2.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Hellwig}.\quad Braunschweig, 28 July 1800.\end{center}
To the following remarks on \textsc{Uflacker}'s problem I must at once prefix the apology that I am writing them down in great haste, partly in order to comply at once with your wish, most venerable Professor, partly because I myself am very pressed these days, since next Tuesday a proof of my \textit{Disquisitiones} is coming, to which, on sending it back, I must add new m[anu]s[cri]pt for one sheet, on a subject that was added only afterwards and is therefore not yet contained in my first draft of the work. --- This by way of excuse, if in what follows you here and there miss something of that order and clarity which one demands of finished essays, which however will be of no consequence here, since you yourself have worked on it.\ \ The following remarks are meant to contain everything that I thought about the problem when M[r]. \textsc{Hildesheimer} showed it to me (unless perhaps some less important device used at that time escapes my memory), and in a certain respect still more, and it would please me very much if you find among them something that you do not consider quite unworthy of your attention.

\bigskip\bigskip
I believe, and you too seem to be of this opinion, that an indeterminate problem \textls[120]{which admits only a finite number of solutions} can be regarded as solved if one has derived, either from one of the prescribed \textls[120]{conditions} or from the skillful combi-
\clearpage\SourceLeaf{217}\HistoricalHead{208}{L}{VARIA.}
\noindent nation of several, limits for each of the unknown quantities, between which they must necessarily be contained, or has by some means reduced the number of trials to be made to a \textls[120]{finite} number. Everything that one can do besides this serves not so much for solving the problem but only for solving it better or for shortening the solution, and one of the most expedient aids in such cases is when one can at once exclude a part of the trials to be made as unsuitable.

The simplest representation of the problem, once one has stripped it of what is not mathematical, seems to me to be this: »One seeks \textls[120]{two} positive integers \(x\) and \(y\) that satisfy the following three conditions:

I. \(x+y<100\) or \(100-x-y\) a positive number \(=z\) (\(z\) becomes an \textls[120]{integer} of itself when \(x\) a[nd] \(y\) are).

II. The value of \(\frac{29544-398y}{x+2y}\) shall likewise become a positive integer \(=m\) (price of one head of \(x\)).

III. The value of \(\frac{y(m+199)-744}{z}\) likewise integral a[nd] positive \(=A\)\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{It seems to me as though the way in which, as you say, you have taken this condition into account were nevertheless not yet sufficient; for even if \(z\), just like \(x\), \(y\), \(m\), receives integral values, \(A\) can quite well become a fraction; according to the custom of the reckoning masters, however, it seems to be tacitly presupposed in the problem that the prices of each single head also contain no fraction; if one wished to dispense oneself from making \(A\) an integer, one would have the same right with \(m\), a[nd] then the whole solution could be disposed of in a couple of words.}\endgroup{} price of \textls[120]{one} head of \(z\)).

I deliberately retain for all quantities the letters used by you. These three conditions exhaust the problem completely and also contain nothing superfluous; every solution of the problem must satisfy the conditions, and conversely, all values of \(x\) a[nd] \(y\) agreeing with these conditions give a usable solution of the problem.

\bigskip
In a certain sense the first condition already contains the solution;
\clearpage\SourceLeaf{218}\HistoricalHead{209}{R}{GAUSS TO HELLWIG.}\HistoricalFoot{XII.}{27}
\noindent for since the sum of the positive integral quantities \(x\) a[nd] \(y\) is to be less than 100, the number of all values of \(x\) and \(y\) is already thereby restricted to a finite number; one could therefore assign to \(x\) in turn all values from 1 to 98 inclus[ive], and for each of them give \(y\) successively the values \(1,\ 2\ldots\) up to \(99-x\) incl[usive], compare each of these combinations (whose number is \(=4851\)) with the two remaining conditions, exc[l]ude those that do not agree with one of them or with both, and then those remaining would give the complete solution.

This mode of solution is already shortened considerably by the remark following from II. that \(y<\frac{\SourceUncertain{29541}{29544}}{398}<74\,\frac{46}{199}\)\SourceUncertain{,}{.} hence at most \(=74\); if one therefore assigned to \(y\) in turn the values \(1\ldots 74\), but to \(x\), for each value of \(y\), these \(1,\ 2,\ 3\ldots 99-y\), the number of trials to be made would be brought down to 4551. --- But one easily sees that it is not necessary, for a given value of \(y\), to assign to \(x\) all values between those limits and to compare them with conditions II., III.; by II. \(x+2y\) must become a factor of \(29544-398y\); further \(x+2y\) must be \(>2y\) and \(<x+2y+z\), i.~e. \(<100+y\), from which one then concludes that if one sets in turn all factors of \(29544-398y\) that lie between the limits \(2y\) and \(100+y\) (exclus[ive]) \(=x+2y\) and from this determines \(x\), one will obtain completely all values of \(x\) and \(y\) that satisfy the first two conditions. This is the procedure that I indicated to you as the shortest, if merely conditions I., II. are to be fulfilled. All solutions of the problem can then be derived from this if one retains only those values of \(x\) a[nd] \(y\) that also satisfy the third condition. --- Moreover, those values of \(x\) a[nd] \(y\) that merely fulfill I., II. can also be found by the following methods, and I believe I can assert that no method can be devised (always disregarding the third condition) that would not agree \textls[120]{essentially} with one of them.

\bigskip
\begin{center}\textls[120]{Second Method.}\end{center}

Let \(x\) be set in turn \(=1,\ 2,\ 3\ldots 98\); for each given \(\left\{\begin{array}{@{}l@{}}\text{\small even}\\\text{\small odd}\end{array}\right\}\) value of \(x\) one collects all those \(\left\{\begin{array}{@{}l@{}}\text{\small even}\\\text{\small odd}\end{array}\right\}\) respectively fac-
\clearpage\SourceLeaf{219}\HistoricalHead{210}{L}{VARIA.}
\noindent tors of the number \(29544+199x\) that lie between the limits \(x+1\) and \(x+149\) exclus[ive], and sets them \(=x+2y\) and determines \(y\) from this.

\begin{center}\textls[120]{Third Method.}\end{center}
Let \(z\) be set in turn \(=1,\ 2,\ 3\ldots98\); for each given value of \(z\) one collects all factors of the number \(69344-398z\) that lie between \(100-z\) and \(75-z\) excl[usive] if \(z<25\); or between \(100-z\) and \(100-2z\) if \(z>25\) (for \(z=25\) those limits are equivalent to these); one sets the[m] \(=t\) and determines from this \(x\) and \(y\) by means of the equations \(x=200-t-2z\), \(y=t+z-100\). All these three methods agree in ess[entials]; different from them is the

\begin{center}\textls[120]{Fourth Method.}\end{center}
One assigns to the quantity \(t\) successively the values \(3,\ 4,\ 5\ldots173\); for each \(\left\{\begin{smallmatrix}\text{even}\\\text{odd}\end{smallmatrix}\right\}\) value of \(t\) one determines, if it is possible, an \(\left\{\begin{smallmatrix}\text{even}\\\text{odd}\end{smallmatrix}\right\}\) one of \(x\) such that \(29544+199x\) becomes divisible by \(t\)\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{This problem belongs to \textls[120]{Higher Arithmetic}, and is one of the \textls[120]{easiest} problems of it; moreover, that on which the solution rests was already known in the previous century. It also occurs, although in other terms, in my \textit{Disquis}[\textit{itione}]\textit{s}. Here it would be too lengthy to say more about it.}\endgroup{} and \(x\) lies between the limits
\[
\left\{\begin{array}{c@{\quad}c@{\quad}r}
0 & \text{and} & t-1\\
0 & \text{and} & 199-t\\
t-149 & \text{and} & 199-t
\end{array}\right\}
\]
\noindent exclusively, according as the one or the other limits are the \textls[120]{narrowest}, i.e. according as \(t\) lies
\[
\left\{\begin{array}{l@{\quad}r@{\quad}c@{\quad}r}
\text{between} & 3 & \text{and} & 100\\
\text{between} & 100 & \text{and} & 149\\
\text{between} & 149 & \text{and} & 174
\end{array}\right\}.
\]
\noindent From \(x\) and \(t\) one then obtains \(y\) by means of the equation \(y={}^{1}\!/\!{}_{2}(t-x)\). Those values of \(t\) for which such a determination of \(x\) is not possible are discarded.

\begin{center}\textls[120]{Fifth Method.}\end{center}
As before, one puts successively \(t=3,\ 4,\ 5\ldots173\); one determines, if it is possible, for each \(t\), \(y\) such that \(29544-398y\) becomes divisible by \(t\)
\clearpage\SourceLeaf{220}\HistoricalHead{211}{R}{GAUSS TO HELLWIG.}\HistoricalFoot{}{27*}
\noindent and \(y\) lies between the limits
\[
\left\{\begin{array}{ccl}
0 & \text{and} & \tfrac{1}{2}t\\
t-100 & \text{and} & \tfrac{1}{2}t\\
t-100 & \text{and} & 75
\end{array}\right\}
\]
\noindent according as the first, second or third are the narrowest, or according as \(t\) lies between
\[
\left\{\begin{array}{rcl}
3 & \text{and} & 100\\
100 & \text{and} & 150\\
150 & \text{and} & 173
\end{array}\right\};
\]
\noindent \(x\) is then determined by the equation \(x=t-2y\).

\begin{center}\textls[120]{Sixth Method.}\end{center}
As before, one makes \(t\) successively \(=3,\ 4\ \ldots\ 173\); for each particular value of \(t\) one determines \(z\), where possible, such that \(69344-398z\) becomes divisible by \(t\) and \(z\) lies between the limits
\[
\left\{\begin{array}{ccl}
100-t & \text{and} & 100-\tfrac{1}{2}t\\
0 & \text{and} & 100-\tfrac{1}{2}t\\
0 & \text{and} & 175-t
\end{array}\right\}\ \text{according as $t$ lies between}\ \left\{\begin{array}{rcl}
3 & \text{and} & 100\\
100 & \text{and} & 150\\
150 & \text{and} & 173
\end{array}\right\};
\]
\noindent \(x\) a[nd] \(y\) follow from \(t\) a[nd] \(z\) by the equations given in the third method.

\bigskip
These last three methods again agree entirely with one another; it is clear a priori that all six must necessarily give entirely the same results; the last three might be considered \textls[120]{more direct} than the first ones, because no search for factors is needed in them; they also afford the advantage that one can conclude from them with certainty that the number of all solutions (which satisfy the condition I., II.) certainly cannot be greater than 171, because it follows from principles of Higher Arithmetic that for a particular \(t\) either only one \(x\) or none at all can be found which has the properties in the 4\textsuperscript{th} solu[tio]n. Since there are many \(t\) for which no such \(x\) can be found, the number is considerably smaller. Here are all the solutions (their number is 100)
\clearpage\SourceLeaf{221}\HistoricalHead{212}{L}{VARIA.}
\noindent{\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|r|r|r||r|r|r|r||rrrr||rrrr|rrrr}
\hline\hline
$t$ & $x$ & $y$ & $z$ & $t$ & $x$ & $y$ & $z$ & $t$ & $x$ & $y$ & $z$ & $t$ & $x$ & $y$ & $z$ & $t$ & $x$ & $y$ & $z$\\
\hline
7 & 1 & 3 & 96 & 32 & 8 & 12 & 80 & 60 & 24 & 18 & 58 & 86 & 62 & 12 & 26 & 113 & 27 & 43 & 30\\
9 & 3 & 3 & 94 & 34 & 20 & 7 & 73 & 62 & 50 & 6 & 44 & 88 & 24 & 32 & 44 & 114 & 36 & 39 & 25\\
10 & 4 & 3 & 93 & 35 & 29 & 3 & 68 & 63 & 57 & 3 & 40 & 90 & 84 & 3 & 13 & 115 & 59 & 28 & 13\\
13 & 11 & 1 & 88 & 36 & 12 & 12 & 76 & 64 & 40 & 12 & 48 & 92 & 36 & 28 & 36 & 116 & 20 & 48 & 32\\
14 & 8 & 3 & 89 & 38 & 36 & 1 & 63 & 66 & 24 & 21 & 55 & 93 & 81 & 6 & 13 & 119 & 71 & 24 & 5\\
15 & 9 & 3 & 88 & 40 & 24 & 8 & 68 & 68 & 20 & 24 & 56 & 94 & 6 & 44 & 50 & 120 & 24 & 48 & 28\\
16 & 8 & 4 & 88 & 42 & 36 & 3 & 61 & 70 & 64 & 3 & 33 & 96 & 72 & 12 & 16 & 122 & 14 & 54 & 32\\
\end{tabular}}

\bigskip
It seems striking that the number is exactly one hundred; but this is \textls[120]{certainly} a mere coincidence.

This, then, would be the complete solution of the two equations you put before me. Of all these 100[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{The manuscript here has by mistake 98 instead of 100.]}\endgroup] solutions, however, only those are to be regarded as solutions of \textsc{Uflakker}'s problem which at the same time conform to the third condition. These, therefore, I shall consider somewhat more closely.

\bigskip
If in the value of \(A\) one substitutes that of \(m\), one gets
\[
A=\frac{199xy-744x+28056y}{z(x+2y)};
\]
\noindent if I set \(x+2y=t\), then \(x=200-t-2z\), \(y=t+z-100\); from this, after
\clearpage\SourceLeaf{222}\HistoricalHead{213}{R}{GAUSS TO HELLWIG.}
\noindent the appropriate substitutions,
\[
\mathrm{A}=\frac{-199tt-597tz-398zz+88500t+109144z-6934400}{tz}.
\]
\noindent The value of this fraction must therefore be an integer. This is precisely that side of the problem where it is connected with more important investigations. It follows at once that the numerator of the fraction must be divisible both by \(t\) and by \(z\): thus the numerator must also, if one omits the parts that contain \(z\), still be divisible by \(z\), hence
\[
199tt-88500t+6934400=N
\]
\noindent divisible by \(z\). Now
\[
199N=(199t-44250)^2-578116900;
\]
\noindent this must therefore be divisible by \(z\), and hence also by every divisor of \(z\). From this, by principles of Higher Arithmetic\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{A closer development of this derivation would not well be possible here without the greatest lengthiness, since this section of Higher Arithmetic has its own peculiar foundations. I have devoted to it in my \textit{Disquis}[\textit{itione}]\textit{s} a chapter of its own [fourth section], which concerns the quadratic residues of numbers, or the divisors of such expressions \(xx-a\). It is one of the most interesting parts of this science.}\endgroup{}, the following important consequences can be derived, which chiefly served me in finding the solutions communicated to the young \textsc{Hildesheimer}:

1) If \(z\) is even, then \(t\) must also be even.

2) If \(z\) is divisible by 3, then \(t\) must not be divisible by 3.

3) If \(z\) were divisible by 5, then \(t\) would also have to be; but since now (see 6\textsuperscript{th} solution) \(69344-398z\) is divisible by \(t\), it would also be divisible by 5, which, as one easily sees, is not possible. \textls[120]{From this it therefore follows that} \(z\) \textls[120]{must not be divisible by 5.}

4) If \(z\) is divisible by 7, then either \(t+2\) or \(t+3\) must be divisible by 7.

5) If \(z\) is divisible by 9, then either \(t+2\) or \(t+4\) must also be.

6) If \(z\) is divisible by 4, then \(t\) must also be.

7) If \(z\) is divisible by 11, then either \(t\) or \(t+6\) must also be.

8) If \(z\) is divisible by 13, then either \(t+2\) or \(t+12\) must also be.
\clearpage\SourceLeaf{223}\HistoricalHead{214}{L}{VARIA.}
In this way one can find for every divisor of $z$ (H[igher] A[rithmetic] teaches that one need only consider those divisors which are prime numbers or powers of prime numbers) the condition under which
\[
(199t-44250)^2-578116900
\]
\noindent can be divisible by $z$, and thus pass over at once those values[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{The manuscript has »those values« (in the dative form).]}\endgroup] of $t$ a[nd] $z$ which do not conform to these conditions. --- Thus, for example, of the above 100 solutions only the following 39[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{The manuscript has 40 instead of 39.]}\endgroup] remain if one omits those that do not conform to one of the preceding 8 conditions:

\begin{center}
\begin{tabular}{r|rr|r||rrrr||rrrr||rrrr}
\hline\hline
$t$ & $x$ & $y$ & $z$ & $t$ & $x$ & $y$ & $z$ & $t$ & $x$ & $y$ & $z$ & $t$ & $x$ & $y$ & $z$\\
\hline\hline
10 & 4 & 3 & 93 & 44 & 24 & 10 & 66 & 64 & 40 & 12 & 48 & 110 & 24 & 43 & 33\\
14 & 8 & 3 & 89 & 46 & 36 & 5 & 59 & 68 & 20 & 24 & 56 & 115 & 59 & 28 & 13\\
16 & 8 & 4 & 88 & 48 & 24 & 12 & 64 & 74 & 4 & 35 & 41 & 116 & 20 & 48 & 32\\
28 & 8 & 10 & 82 & 50 & 44 & 3 & 53 & 77 & 57 & 10 & 33 & 128 & 40 & 44 & 16\\
30 & 24 & 3 & 73 & 51 & 3 & 24 & 73 & 80 & 24 & 28 & 48 & 130 & 24 & 53 & 23\\
34 & 20 & 7 & 73 & 52 & 24 & 14 & 62 & 82 & 4 & 39 & 57 & 131 & 51 & 40 & 9\\
36 & 12 & 12 & 76 & 54 & 48 & 3 & 49 & 88 & 24 & 32 & 44 & 132 & 24 & 54 & 22\\
40 & 24 & 8 & 68 & 56 & 8 & 24 & 68 & 96 & 72 & 12 & 16 & 134 & 32 & 51 & 17\\
42 & 36 & 3 & 61 & 58 & 20 & 19 & 61 & 98 & 50 & 19 & 31 & 145 & 49 & 48 & 3\\
43 & 19 & 12 & 69 & 60 & 24 & 18 & 58 & 104 & 24 & 40 & 36 & & & & \\
\end{tabular}
\end{center}

\noindent I develop a few more conditions for such divisors of $z$ as occur several times here:

\begin{center}
\begin{tabular}{c@{\qquad\qquad}l}
If $z$ is divisible by & then so is also\\
\hline
17 & $t+\phantom{1}9$ or $t+11$\\
19 & $t+16$ or $t+18$\\
23 & $t+\phantom{1}3$ or $t+\phantom{1}8$\\
31 & $t+\phantom{1}5$ or $t+25$\\
\end{tabular}
\end{center}

\noindent Further, h[igher] arithmetic shows that $z$ cannot be divisible by 73; if one leaves out the solutions that drop out on this account, there remain
\clearpage\SourceLeaf{224}\HistoricalHead{215}{R}{GAUSS TO HELLWIG.}
\noindent the following 29:
\begin{center}
\begin{tabular}{rrrr||rrrr||rrrr||rrrr}
\hline
\multicolumn{1}{c}{$t$} & \multicolumn{1}{c}{$x$} & \multicolumn{1}{c}{$y$} & \multicolumn{1}{c||}{$z$} & \multicolumn{1}{c}{$t$} & \multicolumn{1}{c}{$x$} & \multicolumn{1}{c}{$y$} & \multicolumn{1}{c||}{$z$} & \multicolumn{1}{c}{$t$} & \multicolumn{1}{c}{$x$} & \multicolumn{1}{c}{$y$} & \multicolumn{1}{c||}{$z$} & \multicolumn{1}{c}{$t$} & \multicolumn{1}{c}{$x$} & \multicolumn{1}{c}{$y$} & \multicolumn{1}{c}{$z$}\\
\hline
14 & 8 & 3 & 89 & 48 & 24 & 12 & 64 & 77 & 57 & 10 & 33 & 128 & 40 & 44 & 16\\
16 & 8 & 4 & 88 & 50 & 44 & 3 & 53 & 80 & 24 & 28 & 48 & 130 & 24 & 53 & 23\\
28 & 8 & 10 & 82 & 54 & 48 & 3 & 49 & 88 & 24 & 32 & 44 & 131 & 51 & 40 & 9\\
40 & 24 & 8 & 68 & 58 & 20 & 19 & 61 & 96 & 72 & 12 & 16 & 132 & 24 & 54 & 22\\
42 & 36 & 3 & 61 & 60 & 24 & 18 & 58 & 104 & 24 & 40 & 36 & 145 & 49 & 48 & 3\\
43 & 19 & 12 & 69 & 64 & 40 & 12 & 48 & 110 & 24 & 43 & 33 & & & & \\
44 & 24 & 10 & 66 & 68 & 20 & 24 & 56 & 115 & 59 & 28 & 13 & & & & \\
46 & 36 & 5 & 59 & 74 & 4 & 35 & 41 & 116 & 20 & 48 & 32 & & & & \\
\end{tabular}
\end{center}

It is not worth the trouble to seek out still other conditions, as before; rather it is most convenient to test these 29 solutions in turn as to whether they give an integral \(A\). If one then leaves out those where \(A\) becomes a fraction, there remain the following 11 solutions, whose meaning is represented by the first scheme:
\begin{center}
\begin{tabular}{|c|l|}\hline $z$ & $A$\\ $y$ & $m+199$\\ $x$ & $m$\\\hline\end{tabular}\qquad
\begin{tabular}{|r|r|}\hline 88 & 8\\ 4 & 1946\\ 8 & 1747\\\hline\end{tabular}\quad
\begin{tabular}{|r|r|}\hline 68 & 90\\ 8 & 858\\ 24 & 659\\\hline\end{tabular}\quad
\begin{tabular}{|r|r|}\hline 69 & 124\\ 12 & 775\\ 19 & 576\\\hline\end{tabular}\quad
\begin{tabular}{|r|r|}\hline 48 & 131\\ 12 & 586\\ 40 & 387\\\hline\end{tabular}\quad
\begin{tabular}{|r|r|}\hline 56 & 198\\ 24 & 493\\ 20 & 294\\\hline\end{tabular}

\medskip
\begin{tabular}{|r|r|}\hline 36 & 346\\ 40 & 330\\ 24 & 131\\\hline\end{tabular}\quad
\begin{tabular}{|r|r|}\hline 33 & 384\\ 43 & 312\\ 24 & 113\\\hline\end{tabular}\quad
\begin{tabular}{|r|r|}\hline 13 & 716\\ 28 & 359\\ 59 & 160\\\hline\end{tabular}\quad
\begin{tabular}{|r|r|}\hline 23 & 576\\ 53 & 264\\ 24 & 65\\\hline\end{tabular}\quad
\begin{tabular}{|r|r|}\hline 9 & 1264\\ 40 & 303\\ 51 & 104\\\hline\end{tabular}\quad
\begin{tabular}{|r|r|}\hline 3 & 4088\\ 48 & 271\\ 49 & 72\\\hline\end{tabular}
\end{center}

Which of these eleven solutions, which exhaust the whole problem, is missing among the ten that I gave to M[r.] \textsc{Hildesheimer}, I do not know, since I kept no copy.

Incidentally, when I solved the problem for the first time, I had gone a somewhat different way. I had begun by developing a far greater number of such conditions as I have given some of above; then I gave \(z\) one after another all values from 1---98, excluding those that did not conform to one of the conditions (e.g. the numbers divisible by 5, the number 73 and a few others]; for each of these \(z\) I examined on the spot (by the third
\clearpage\SourceLeaf{225}\HistoricalHead{216}{L}{VARIA.}
\noindent method above) whether there was a \(t\) conforming both to the conditions given in that method and to the special conditions that followed from the prime divisors of \(z\)\SourceUncertain{,}{.}; for those where this was the case I computed \(A\), which then in most cases already became an integer of itself. That I found only 10 solutions at that time must have arisen from an oversight.

A closer mention of my procedure will therefore hardly fit into your plan. Perhaps it would be most expedient to explain one of the first three methods; either to list the 100 solutions arising from it yourself (to be sure in a different order, as the chosen method would give them), or merely to indicate their number in a word and then to add that from comparing them with the third condition it follows that of those 100 only the 11, which it would perhaps not be unsuitable to add yourself, are complete solutions of the problem.

Kindly forgive that these sheets are written so badly and with many alterations; because of the great haste I had to write everything down at once, without being able to make a rough draft beforehand. I remain with the most perfect veneration

\noindent\hspace*{.46\textwidth}Your

\noindent\hspace*{.43\textwidth}most obedient fr[iend] a[nd] servant

\noindent\hspace*{.6\textwidth}C. F. \textsc{Gauss}.

\medskip
\noindent\hspace*{\parindent}Br[aunschweig] 28 Jul. 1800.

\bigskip\bigskip
\begin{center}REMARK.\end{center}
{\small
The manuscript of the letter printed above is in the possession of the Treptow Observatory at Berlin and consists of 9 closely written quarto pages. On the envelope the address reads: »To His Honor Mr. Professor \textsc{Hellwig}, most obediently«. A photographic reproduction of the manuscript, made with the kind permission of the directorate of the Treptow Observatory, is in the \textsc{Gauss} Archive; it is the basis of the above printing. In the work written by \textsc{Hellwig} but published anonymously

\smallskip
{\leftskip=3em\noindent\textit{Allgemeine und besondere Auflösungen der in Uflakkers algebraischem Exempelbuche vorkommenden Aufgaben, denen noch andere beygefügt worden.} Braunschweig, published by \textsc{Carl Reichard}, 1801.\par}

\smallskip
\noindent one reads on S. 183, with reference to the problem from \textsc{Uflakker} treated here, the following:\par}
\clearpage\SourceLeaf{226}\HistoricalHead{217}{R}{GAUSS TO HELLWIG.}\HistoricalFoot{XII.}{28}
\noindent\hspace*{\parindent}»[Problem] 280.\par
\noindent\hspace*{\parindent}Let the number of the smaller kind be \(=x\); let one piece cost \(m\) pfennigs, hence all of them \(mx\).\par
\noindent\hspace*{4em}the number of the middle[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Here the book has »smaller« once more.]}\endgroup] kind \(=y\); let one piece cost \(m+199\) Pf., hence all \((m+199)y\).\par
\noindent\hspace*{4em}the number of the larger kind \(=z\); all of them cost \((m+199)y-744\) Pf.\par
\begin{flushright}Hence one piece \(\dfrac{(m+199)y-744}{z}\).\hspace*{8em}\end{flushright}
\noindent\hspace*{\parindent}By the problem, further, \(x+y+z=100\)\hfill I.\hspace*{6em}\par
\noindent\hspace*{4em}and \(mx+(my+199y)+(my+199y-744)=28\,800\)\hfill II.\hspace*{6em}\par
\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\noindent With all the aids of which one can make use in applying this method to the present problem, the path that he would have to follow accordingly nevertheless seemed too burdensome to the editor of these solutions. He therefore laid it before Mr. D[octor] \textsc{Gauss}, who has the finest artifices of analysis so greatly at his command, of which he will lay the most beautiful proofs before the world in a work soon to appear. He had the kindness to communicate six methods to me. The one already given was not essentially different from the second and third methods; the fourth, fifth and sixth methods in turn agree in essentials. But since they presuppose the foundations of higher arithmetic, one will see of oneself that this is not the place to present them.\ .\ .\ .\ .\ [There follow the 11 solutions given above, S. 215, by \textsc{Gauss}], of which only the results from [the] VII. are given in \textsc{Uflakker}'s \textit{Algebraischem Exempelbuche}.«

\begin{flushright}\textsc{Schlesinger}.\end{flushright}
\clearpage\endgroup

%% ---- begin parts/varia_42_preisaufgaben_227_236.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{227}\NoSourceHead
\pdfbookmark[0]{42. Prize Problems.}{en-div-varia_42_preisaufgaben_227_236-0}\hypertarget{en-div-varia_42_preisaufgaben_227_236-0}{}\zlabel{en-div-varia_42_preisaufgaben_227_236-0}\begin{center}{\large\textbf{42. Prize Problems.}}\end{center}
\begin{center}\textls[120]{A. For the Philosophical Faculty.}\end{center}
\noindent\hrulefill\par
\begin{center}\small[Correspondence between \textsc{Gauss} and \textsc{Schumacher}, Bd. IV, S. 53, 67; Bd. VI, S. 17.]\end{center}
\noindent\hrulefill\par
\begin{center}[1.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen 25 January 1842.\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent The occasion that led me to the problem concerning the geom[etric] locus[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{See the letters \textsc{Gauss} to \textsc{Schumacher} of 29 December 1841, \textsc{Schumacher} to \textsc{Gauss} of 3 January 1842, \textsc{Gauss} to \textsc{Schumacher} of 6 January 1842, Werke VIII, S. 292—294.]}\endgroup] was the circumstance that it will soon be my turn to propose prize questions for our students on behalf of the philos. Faculty; now for the 3\textsuperscript{rd} time. I do not like to set historical problems, but prefer to engage the students' own activity. It was from this point of view that my problems of 1829 a[nd] 1834[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Cf. further below. That \textsc{Gauss}, who had been appointed professor of astronomy on \SourceUncertain{9}{9 or 0} July 1807, could take no part in the business of the Faculty in the first 20 years of his activity, and thus could also set no prize problems (cf. in the letter to \textsc{Bessel} of 10 February 1811, \textit{Briefwechsel}, S. 136 »I myself am not in the Faculty, and thus have no vote . .«) was due to the fact that he was appointed a full member of the Faculty only on 3 November 1828.]}\endgroup] were set, which were won respectively by \textsc{Goldschmidt} a[nd] \textsc{Deahna}. I thought of the problem in question without knowing whether it had already been treated elsewhere; but since I found afterwards that it is \textls[120]{possible} to dispose of it exhaustively on one or a couple of pages, it does not qualify for that purpose. If you can suggest some suitable questions to me, you will oblige me; it will not exactly be objectionable if they have already once been set in Copenhagen, since such writings do not come before the public anyway.\quad .\ .\ .\ .
\clearpage\SourceLeaf{228}\HistoricalHead{219}{R}{PRIZE PROBLEMS, FACULTY.}\HistoricalFoot{}{28*}
\begin{center}[2.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 8 April 1842.\end{center}
\noindent\hspace*{\parindent}. . . . In the prize questions for our students it is almost exclusively the custom to set historical problems; I believe that the two set by me in 1829 a[nd] 1834, where conversely the only point was to show some independent activity, have perhaps been the only exceptions. The latter kind admittedly has the inconvenience that one is not always sure whether the problem has not already been solved in print somewhere, or will be solved publicly in the meantime. A quite pretty problem has also occurred to me; but should you perhaps communicate it to Mr. \textsc{Clausen}, I ask you at the same time, for the above reason, to request him not to treat it \textls[120]{publicly} in case it should be set here as a prize problem. One is to give a spherical right-angled non-isosceles \SourceUncertain{[}{}triangle] whose remaining 5 parts all have rational sines and cosines, by a method which is also capable of supplying infinitely many such \(\Delta\Delta\). A \SourceUncertain{\textls[120]{quite}}{quite} general method, directly supplying \textls[120]{all} possible answers, will hardly be attainable[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Cf. further below 1842, May 23, 1).]}\endgroup].

Moreover, the proposer must always propose \textls[120]{several} problems, as a rule at least 3, from which the other members of the Faculty choose one. . . .

\bigskip
\begin{center}[3.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 17 April 1849.\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent P.\,S. Can you not suggest to me one or several subjects suitable for prize questions for students? It is again my turn to put forward such shortly, and those which have occurred to me so far leave little prospect that they would find a satisfactory answer. The last question set by me was the one concerning the pentagon, for the answer to which \textsc{Wichmann} received the prize[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Cf. further below 1842, May 23, 2).]}\endgroup].
\clearpage\SourceLeaf{229}\HistoricalHead{220}{L}{MISCELLANEOUS.}
\begin{center}[4.]\end{center}
\begin{center}{\large\textls[120]{Prize Problems Proposed by \textsc{Gauss}.}}\end{center}
\begin{center}\rule{.4\textwidth}{.4pt}\\[2pt]{\small [A slip of paper in R Personalia.]}\\[-2pt]\rule{.4\textwidth}{.4pt}\end{center}

\noindent\hspace*{6\parindent}\underline{\textls[120]{1830,} May 6.}

\indent 1. Let a general criterion be found for the resolvability of the differential trinomial
\[
p\,dx^2+2q\,dx\,dy+r\,dy^2
\]
\noindent into two factors each of which is a complete differential.

\indent 2. Chosen.

\hspace*{2\parindent}[Among the lines joining two given points, let that one be determined which, revolved about a given axis, generates a minimal surface\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{According to Vol. 113, 1830, of the records of the Philosophical Faculty at Göttingen, cf. Göttingische Gelehrte Anzeigen 1830, issue 106, 8 July, S. 1051. The prize was received by C. W. B. \textsc{Goldschmidt}; the prize essay \textit{Determinatio superficiei minimae} etc. was printed in Göttingen in 1831.]}\endgroup.]

\indent 3. Let the nature of the curve be set forth in which the radius of curvature is everywhere inversely proportional to the length of the curve.

\indent 4. Let the progress and present state of our knowledge concerning the periodically variable stars be described, with the addition of one's own observations of those which have perhaps been neglected in recent times, insofar as these can be made with the naked eye.

\indent 5. Let there be proved by rigorous and elegant methods the equality which holds between the infinite series
\[
1+\left(\frac{1}{2}\right)^3x+\left(\frac{1\,.\,3}{2\,.\,4}\right)^3xx+\left(\frac{1\,.\,3\,.\,5}{2\,.\,4\,.\,6}\right)^3x^3+\left(\frac{1\,.\,3\,.\,5\,.\,7}{2\,.\,4\,.\,6\,.\,8}\right)^3x^4+\text{etc.}
\]
\noindent and the square of the infinite series
\[
1+\left(\frac{1}{4}\right)^2x+\left(\frac{1\,.\,5}{4\,.\,8}\right)^2xx+\left(\frac{1\,.\,5\,.\,9}{4\,.\,8\,.\,12}\right)^2x^3+\left(\frac{1\,.\,5\,.\,9\,.\,13}{4\,.\,8\,.\,12\,.\,16}\right)^2x^4+\text{etc.\,[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\endgroup].}
\]
\begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Cf. Werke X, 1, S. 273, footnote; in art. 9. of a treatise printed from the Scheda Ac (1799), Werke X, 1, S. 191---193, \textsc{Gauss} gives two different proofs of the series identity in question.]}\endgroup

\noindent\hspace*{6\parindent}\underline{\textls[120]{1834,} May 21.}

\indent 1. Chosen.

\hspace*{2\parindent}[Let the moments of inertia of each of the five regular solids be found with respect to an arbitrary axis passing through the center\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{According to Vol. 117, 1833/34 of the Faculty records, cf. Gött. Gel. Anz. 1834, 106. St., 3 July, S. 1054. The prize was received by H. W. F. \textsc{Deahna}; the prize paper \textit{Momenta inertiae} etc. was printed in Göttingen in 1835.]}\endgroup.]
\clearpage\SourceLeaf{230}\HistoricalHead{221}{R}{PRIZE PROBLEMS\SourceUncertain{,}{.} FACULTY.}
2. Let the various methods of solving the problem of \textsc{Kepler} be set out, especially by infinite series, and let the degree of convergence which these offer be reduced to an exact measure[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Cf. Werke X\,1, S. 445 footnote \(\dagger\)).]}\endgroup].

3. The same as above [1830,] 3.

\medskip
\noindent\hspace*{3\parindent}\underline{1842, May 23.}
\medskip

1. Let methods be taught for finding as many as one pleases of spherical right-angled triangles such that their sides and angles have rational sines and cosines.

2 Let the most remarkable properties be developed which are presented both by the spherical pentagon each of whose five diagonals is equal to a quadrant, and by its central projection onto a plane[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Was chosen, Vol. 125 for 1841/42 of the Faculty records, cf. Gött. Gel. Anz. 1843, 113. St., 17 July, S. 1123; in the printed text it reads: That the most remarkable properties be developed of the spherical pentagon each of whose diagonals is equal to a quadrant, and of its projections onto a plane, both the central and the stereographic. The prize was received by M. L. G. \textsc{Wichmann}; the prize paper \textit{Proprietates maxime insignes} etc. was printed in Göttingen in 1843. On the subject cf. Werke III, S. 481---490 and VIII, S. 106.]}\endgroup].

3. (Same as 1830, 4, now worded thus:)

\hspace*{\parindent}Let the progress and present state of our knowledge concerning the periodically variable stars be delineated from the sources.

\medskip
\noindent\hspace*{3\parindent}\underline{1849, May 6.}
\medskip

1. Let the roots of algebraic equations consisting of three terms, namely of those which are of the form
\[
x^{m+n}+ax^{m}+b=0,
\]
\noindent be expanded into infinite series, in such a way indeed that the method is open to finding \textls[120]{all} roots of such equations, that the series are always convergent, and that they proceed according to a clear law[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{Chosen, Vol. 132, 1848/49 of the Faculty records, cf. Nachrichten von der Georg-August-Universität etc. 1849, Nr. 5, May 28, S. 67. The prize was received by J. G. \textsc{Westphal}; the prize paper \textit{Evolutio radicum} etc. was printed in Göttingen in 1850.]}\endgroup].

2. as 1, 1830.

3. Let the nature of the principal methods proposed hitherto for determining the orbits of double stars about their common center of gravity be set forth, with a concise review added of the elements that have resulted from them so far.
\clearpage\SourceLeaf{231}\HistoricalHead{222}{L}{MISCELLANEOUS.}
\bigskip
\begin{center}\large\textbf{B.\ \textls[150]{For the Society of Sciences.}}\end{center}
\begin{center}\rule{.36\textwidth}{.4pt}\\[2pt]{\small\textbf{[Several slips of paper in R Personalia.]}}\\[-4pt]\rule{.36\textwidth}{.4pt}\end{center}
\begin{center}[1.]\end{center}
\begin{center}\large Proposals of 1819 Oct[ober 7.\end{center}
1) Our knowledge of the position of the solar equator and of the rotation period of the sun has received no new correction for a considerable time. Although the circumstance that many sunspots change their actual place on the surface of the sun and their shape sets certain limits to the accuracy of such determinations, it nevertheless appears that now, with the perfecting of the instruments and of the methods of calculation, more reliable results, or at least more definite elucidations of those changes, can be attained. The Royal Society therefore sets as prize question:
\par\begingroup\leftskip=5.5em\noindent A determination of the position of the equator and of the rotation time of the sun, founded on new, sufficiently accurate and numerous observations of sunspots and suited to the present state of the mathematical calculus.\par\endgroup
\medskip
2) The mathematical theory of the deviation of the plumb line from the vertical position when the weight is only partly immersed in a liquid enclosed in a vessel.
\medskip

3) A principal condition in drawing up maps is that the image be similar to the depicted surface \textls[120]{in the smallest parts}. In the representation of parts of the spherical surface on a plane, as is well known, the stereographic and the Mercator projection satisfy this condition, and \textls[120]{for this case} the general solution, which comprises these two kinds of projection among others, has also long been known. The Royal Society wishes to see this problem brought to the highest generality, in that it demands:
\par\begingroup\leftskip=5.5em\noindent the general solution of the problem of mapping a given surface onto another given surface in such a way that the image is similar to what is mapped in the smallest parts, so that\par\endgroup
\clearpage\SourceLeaf{232}\HistoricalHead{223}{R}{PRIZE PROBLEMS, SOC. OF SCIENCES.}
\noindent\hangindent=2.4em\hangafter=0 every way of satisfying this condition\SourceUncertain{,}{.} is comprised in the solution[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Cf. the letter of \textsc{Gauss} to \textsc{Schumacher} of 5 July 1816, Werke VIII, S. 370 (also IX, S. 345). The remark of \textsc{Gauss}] »At the [Society] here the turn of setting [prize questions] comes to me only every 12 years« [is confirmed; he set problems in 1819, 1831, 1843 and 1854. A solution of problem 3) is contained in the Copenhagen prize essay of \textsc{Gauss}, Werke IV, S. 189—216.]}\endgroup].

\noindent\hspace*{1.2em}4) Chosen.\quad [See Werke XI\,1, S. 405.]

\bigskip\Needspace{13\baselineskip}
\begin{center}[2.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Olbers}.\quad Göttingen, 31 January 1829.\end{center}
\begin{center}\rule{.65\textwidth}{.4pt}\\[2pt]{\small [W. \textsc{Olbers}, \textit{Sein Leben und seine Werke}, Bd. II, 2, S. 516—520.]}\\[-2pt]\rule{.65\textwidth}{.4pt}\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{The parts of this letter immediately preceding the passage reproduced below are printed in Werke XI, 1, S. 20—22.]}\endgroup]\,The prize question set in November of l[ast] y[ear] by the Society here[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{See Göttingische Gelehrte Anzeigen, 189th issue of 24 November 1828, S. 1886—7; the text found there of the »Prize question for November 1829 from the mathematical class« agrees word for word with the wording, printed in Werke XI, 1, S. 168, of the problem set for November 1831.]}\endgroup] is by \textsc{Harding}. It was indeed his turn; but just as he has never conducted himself as a member since his admission to the Society, so too, whenever it would otherwise have been his turn to propose prize questions, he had been spared the imposition. This time, however, \textsc{Blumenbach} insisted on it, and since H[\textsc{arding}] found himself put in great embarrassment by this, a[nd] urgently asked me to suggest questions to him, I could offer him only such as seemed not to lie too far from his own occupations. The merit of the wording is also entirely his alone. I am now glad that it turned out so; had it been shifted to me again, I would, among others, have proposed precisely the questions concerning capillary action, for my own treatment of which I have now kept a free hand. The turn of setting will now come to me only in 1831, if I am not called away earlier to where higher questions are solved.

\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\clearpage\SourceLeaf{233}\HistoricalHead{224}{L}{MISCELLANEOUS.}
\begin{center}[3.]\end{center}
[The text of the problem for whose answer the »main prize« had been set for November 1831, and the judgment on the two competition essays received, are printed in Werke XI,\,1, S. 168—170.]

\bigskip\Needspace{13\baselineskip}
\begin{center}[4.]\end{center}
\begin{center}\textsc{Gauss} to W. v. \textsc{Struve} (Pulkowa).\quad Göttingen, 14 August 1843.\end{center}
\noindent\hspace*{9em}Highly esteemed friend,\par
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
The circumstance that you are surrounded by a number of young, vigorous, well-instructed and skillful astronomers prompts me to touch confidentially on one more subject with you. The prize questions which the learned societies set, especially from the exact sciences, do not often find a satisfactory answer, frequently none at all. With our Society too this has often been the case[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{The manuscript has »gegeben«.]}\endgroup]. The prizes are in fact not considerable enough for \textls[120]{them} to give any particular incentive to undertaking an investigation costing much labor, to which one did not already feel drawn \textls[120]{beforehand}, before it was set as a prize question. But where such a special inclination toward a particular investigation is already present beforehand, a prize problem may well tip the balance.

I should be very pleased if in this way the prize question shortly to be set by the mathem[atical] class of the Society here could promote some work important to astronomy. Should you therefore be able to propose to me one or several suitable subjects of which you had reason to assume that one of your younger astronomers would be inclined to work on them with affection, I would gladly take them into account in the proposals to be made to the Society shortly. It goes without saying that you name to me merely the subjects, but not the astronomers of whom you presume that they would engage in it. I should, however, like to receive your possible hints \textls[120]{soon}.\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .
\clearpage\SourceLeaf{234}\HistoricalHead{225}{R}{PRIZE PROBLEMS, SOC. OF SCIENCES.}\HistoricalFoot{XII.}{29}
Accept the expression of the unalterable friendly devotion

\indent Göttingen, 14 August 1843.\hfill of your C. F. \textsc{Gauss}.\hspace*{2em}

\bigskip\bigskip
\begin{center}[5.]\end{center}

\indent\hspace*{4em}November 1843.

1) The theory of the equilibrium and of the oscillatory motions of floating bodies has indeed been developed by geometers of the first rank to such a degree that little remains to be desired in the mathematical respect: but the finer theoretical investigations have hitherto been of little fruit for practice. To bring about a closer connection between theory and practice, methods would first of all be desirable by which, for the simple oscillations of floating bodies of small and large dimensions, the duration and the amplitude of the oscillations could be determined by experiments with a precision similar to that attainable for other kinds of oscillations. The Royal Society therefore sets as the subject of a prize question the specification of methods serving this purpose, the proof of their usefulness by suitably careful and numerous experiments, in particular also on ships in still water, combined with the development of the way in which such experiments can be used for the more exact determination of those circumstances on which the stability of floating bodies depends.

2) Among the methods of determining the approximate value of a simple integral between given limiting values of the variable, or, what is the same, of squaring a curvilinear figure, two are especially distinguished by convenience and precision: the one by means of the so-called \textsc{Cotes}ian quadrature coefficients, and the one related to it, developed in the third volume of the Commentationes recentiores of the Royal Society[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textit{Methodus nova integralium valores per approximationem inveniendi,} Werke IV, S. 163---196.]}\endgroup]. It is demanded that methods analogous to those be given for the approximate determination of \textls[120]{double} integrals, or for cubature[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Apparently neither of these two problems was chosen.]}\endgroup].
\clearpage\SourceLeaf{235}\HistoricalHead{226}{L}{MISCELLANEOUS.}
\begin{center}[6.]\end{center}
\noindent\hspace*{4\parindent}[For November 1855.]

[1)] Although we possess some experiments, based on acoustic vibrations, on the influence of temperature on the elasticity of solid bodies, a wide field nevertheless remains here for research. The Royal Society therefore desires that this subject be carefully worked out by other routes as well, in particular for solid bodies in the state of bending and of torsion, by methods which allow the changes of the coefficients of elasticity under changed temperatures to be recognized with great precision. The experiments should not go beyond the st\(\llcorner\)ate\(\lrcorner\) of perf\(\llcorner\)ect\(\lrcorner\) elastic\(\llcorner\)ity\(\lrcorner\), but they must be numerous and varied enough that judgment can be passed with certainty on the uniform progression of the values of the coefficient of elasticity with the temperature, and on the degree of reliability of the results. Finally it is desired that, besides the metals capable of perfect elasticity, glass also be subjected to the appropriate experiments.

[2)] The Royal Soc[iety] desires new experiments on the quantity of light reflected from plane, well-polished surfaces of solid bodies and from the surface of liquid ones, and likewise on the quantity of light passing through transparent bodies. The experiments are to be restricted to unpolarized light; it is expected, however, that they be carried out with that care, and in so great a variety (with regard to the various bodies to be used) and with such numerous repetition, as are at present demanded of all experiments on quantitative relations that are to be brought to a conclusion.

\bigskip\bigskip
\begin{center}REMARKS.\end{center}
{\small
Of the two preceding questions, which \textsc{Gauss} had proposed for 1855, the first was chosen; see Nachrichten von der Georg-August-Universität und der königl. Gesellschaft der Wissenschaften zu Göttingen, 1854, Nr. 14, S. 207, where the German text of the question, differing somewhat from the above, reads as follows:

For the coming years the following prize questions have been set by the Royal Society of Sciences:

\begin{center}For November 1855, from the mathematical class:\end{center}
\begin{list}{}{\leftmargin=2.5em\rightmargin=0pt\itemindent=2.5em\topsep=0pt}\item[]
Although we possess some experiments, based on acoustic vibrations, on the influence of temperature on the elasticity of solid bodies, a wide field is nevertheless still left here for
\end{list}
}
\clearpage\SourceLeaf{236}\HistoricalHead{227}{R}{PRIZE QUESTIONS, SOC. OF SCIENCES.}\HistoricalFoot{}{29*}
\begin{quote}
\noindent research. The Royal Society therefore desires that this subject be carefully worked out by other routes as well, in particular for solid bodies in the state of bending and of torsion, through the application of methods which allow the changes of the elasticity under changed temperatures to be recognized with great precision. The experiments must not go beyond the limits of elasticity, but must be numerous and varied enough to establish a definite judgment on the uniform progression of the values of the coefficient of elasticity with the temperature, and on the degree of reliability attained in the results. It is desired that, besides the metals capable of perfect elasticity, glass also be subjected to the appropriate experiments.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\end{quote}

The prize question was solved by A. \textsc{Th. Kupffer}, whose prize-crowned work appeared under the title: \textit{Über den Einfluss der Wärme auf die elastische Kraft der festen Körper und insbesondere der Metalle} (read 3 Dec. 1852) in the Mémoires de l'Académie de St. Pétersbourg, Sciences math. et phys. 6. Sér. t. VI, 1857, S. 399---494. \textsc{Kupffer} had already worked on this subject earlier. Thus a note \textit{Recherches expérimentales relatives à l'élasticité des métaux} par A. T. \textsc{Kupffer} (read 1 Dec. 1848) from t. VII, No. 19 of the Bulletin de la Classe physico-mathém. of the Petersburg Academy is found among the posthumous papers of \textsc{Gauss}, and enclosed with this note are 13 small-octavo pages written in \textsc{Gauss}'s hand, »Notes on the prize essay«; on the 14th page it reads:
\begin{quote}
\large\noindent »\textsc{Kupf[f]er}'s final result: The aftereffect always increases with the rise of temperature; after temporary heating the aftereffect is usually found diminished if red heat has not been reached; otherwise, in a few metals, increased«.
\end{quote}
\noindent Cf. also the letter from \textsc{Gauss} to \textsc{Olbers} printed in Werke XI, 1, S. 48.

\begin{flushright}\textsc{Schlesinger}.\end{flushright}
\clearpage\endgroup

%% ---- begin parts/varia_43_I_bessel_237.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{237}\NoSourceHead
\pdfbookmark[0]{43. Supplements to the printed correspondences.}{en-div-varia_43_I_bessel_237-0}\hypertarget{en-div-varia_43_I_bessel_237-0}{}\zlabel{en-div-varia_43_I_bessel_237-0}\begin{center}\textbf{\large 43.\ \ Supplements to the printed correspondences.}\end{center}
\pdfbookmark[0]{I. On the correspondence Gauss-Bessel.}{en-div-varia_43_I_bessel_237-1}\hypertarget{en-div-varia_43_I_bessel_237-1}{}\zlabel{en-div-varia_43_I_bessel_237-1}\begin{center}\textbf{I.\ \ On the correspondence Gauss-Bessel.}\end{center}
\begin{center}\textsc{Gauss} to \textsc{Bessel}.\quad Göttingen, 28 October 1843.\end{center}
\indent\hspace*{2em}\textbf{No. 188a.}

. . . . . \textsc{Goldschmidt} has observed a considerable number of right ascensions of Uranus before a[nd] after the last \Opposition{}, which deviate from those communicated to me by \textsc{Rümcker}, all in the same sense, on average by \(0^{\prime\prime}20\) in time. Since \textsc{Rümcker}, as far as I know, has several assistants, it would be possible that in Hamburg \Uranus{} and \({}^{*}{}_{*}{}^{*}\)[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{The signs mean: Uranus and the comparison stars.]}\endgroup] were observed by \textls[120]{different} observers, from which the matter could most easily be explained. I shall indeed make inquiries on that account, but would nevertheless be grateful to you if you would kindly also communicate to me the observations of Uranus perhaps made in Königsberg. . . . . . .

On inspecting \textsc{Goldschmidt}'s observations I find that among the time-determination stars there are two that always deviate from the others in the same sense, namely Sirius and Castor, where the observation always gives \textls[120]{greater} right ascensions than \textsc{Encke}'s \textit{Jahrbuch}. Will you not also soon present us with a new edition of the right ascensions of the fundamental stars?\hfill Yours\hspace*{2em}

\hspace*{\parindent}Göttingen, 28 October 1843.\hfill C. F. \textsc{Gauss}.

\bigskip
\begin{center}\small REMARK.\end{center}
{\small The passage of the letter reproduced above comes from a manuscript that at the end of May 1927 was advertised as a »letter excerpt« by a Berlin auction firm and was acquired by a private collector. The latter, H. v. \textsc{Socher} in Berlin, had the kindness to give the \textsc{Gauss} archive a photographic reproduction of the manuscript. --- The letter from which this fragment derives is missing from the edition of the \textit{Briefwechsel zwischen Gauss und Bessel} (Berlin 1880) prepared by the Prussian Academy of Sciences, on S. 559, where it should have its place between the numbers 188 and 189.\par}
\hfill{\small\textsc{Schlesinger}.}

\begin{center}\rule{8em}{0.4pt}\end{center}
\clearpage\endgroup

%% ---- begin parts/varia_43_II_bolyai_238_242.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{238}\NoSourceHead
\pdfbookmark[0]{II. On the Correspondence Gauss-Wolfgang Bolyai.}{en-div-varia_43_II_bolyai_238_242-0}\hypertarget{en-div-varia_43_II_bolyai_238_242-0}{}\zlabel{en-div-varia_43_II_bolyai_238_242-0}\begin{center}\textbf{II. On the Correspondence Gauss-Wolfgang Bolyai.}\end{center}

\begin{center}[1.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Bolyai}.\quad Göttingen, 18 July 1798.\end{center}

\hspace*{3.5em}No. II\,a.

Judging by your remarks, you seem to take the physical society for something like an order, for a thing with which you bound yourself at your matriculation to have nothing to do. Although I know neither good nor bad of this society, I am nevertheless convinced that this is not the case, and that you may attend it without hesitation. I know that \textsc{Fulda} (of whom I spoke a few times at your place with \textsc{Eichhorn}), who was not merely a person of a good head a[nd] much knowledge but also of a good heart, was a member of it; I also believe that \textsc{Persoon} is in it. The only reason why you might have misgivings would therefore be that it might cost you more in time a[nd] money than the matter would be worth, for I must indeed confess that I believe that of all the sciences physics is precisely the one that could gain least from such an association of young people. However, expenses of money, if there are any at all, which I doubt, since no special hall has been rented for the meeting, can at most be very insignificant, and the expenditure of time likewise, since as an \textls[120]{extraordinary} member you will not be obliged to take part in \textls[120]{every} meeting or to contribute essays at fixed times. I should think that you could at least learn some literary news there, a[nd] I therefore advise you to attend today's meeting right away.

If you can, be at home at 2 o'clock. I have just received a letter from \textsc{Zimmermann} a[nd] at the same time a proof sheet, on account of which I
\clearpage\SourceLeaf{239}\HistoricalHead{230}{L}{VARIA.}
\noindent also still have to go to the library, a[nd] a letter that I am to deliver to \textsc{Kaestner}. I therefore have at most half an hour of this afternoon at my disposal. I do not have the \textit{Telemac}.

\noindent\hfill\textsc{Gauss}.\hspace*{2em}

\bigskip\Needspace{13\baselineskip}
\begin{center}[2.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Bolyai}.\quad Göttingen, undated.\end{center}
\noindent\hspace*{4em}No. IIb.
\begin{center}Dear \textsc{Bolyai}\end{center}
I played the stupid trick of breaking open the envelope before I knew what I was to do with it. I therefore enclose another envelope with the requested address, in which you can put the letter.

\noindent\hfill\textsc{Gauss}.\hspace*{2em}

P. S. The envelope that I wanted to make. has turned out too small; I am sending you another one right away, because I do not want to hold up your answer too long.

\bigskip\Needspace{13\baselineskip}
\begin{center}[3.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Bolyai}.\quad Braunschweig, 11 March 1799.\end{center}
\noindent\hspace*{4em}No. VIIIa.

What \textsc{Stoikowitsch} told you about \textsc{Negenborn} is only half true, namely:

1) \textsc{Negenborn} sends no Mumme[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{A kind of beer that is brewed in Braunschweig.]}\endgroup] away without having first received payment.

2) He cannot always promise to deliver it to G[öttingen] within 8 days; rather, it can sometimes take longer than 14 days.

That is precisely the present case. Only \textls[120]{one} carrier travels regularly to Göttingen, and he had left here precisely on the day when I handed \textsc{Negenborn} your letter.

As they say in the house where the carrier puts up, he is to come back next
\clearpage\SourceLeaf{240}\HistoricalHead{231}{R}{GAUSS TO BOLYAI.}
\noindent Sunday, t[he] 17th, a[nd] leave again on the 19th: but I know from my own experi[en]ce that one can never rely on such arrangements. Since it might therefore be that you could get the Mumme only after Easter, I do not know whether it would not then already be too late.

You will therefore do best (if you still want some by then) to inquire yourself about the carrier there (his name is \textsc{Salge}, from Steinlage, a[nd] he lodges in \textsc{Michaelis}'s house opposite the Jacobi Church, not far from the post office, or if he should not lodge there\SourceUncertain{.}{,} you will surely be able to learn his lodging easily in this house\SourceUncertain{)}{]}, when he comes back again from Cassel, and to speak with him yourself (but you must do that right away when you receive this letter, namely this Tuesday). If he then promises you to come back from Braunsch[weig] to Gött[ingen] early enough for you, a[nd you] want to hav[e] the Mumme, there are three ways:

1) You give the money to the carrier \textsc{Salge} in advance.

2) You arrange with \textsc{Salge} that he pays here a[nd] you give him the money back on deliver[y], or

3) You write to me that \textls[120]{I} am to pay it here.

Moreover, the money for Mumme a[nd] cask amounts to 2 thalers 2 gg (two thalers, two Gutegroschen); besides that you must also pay the freight, which might well amount to half a thaler or a guld[en]. --- (To send it by post is not feasible for several reasons; the postage would perhaps come to over 2 T. a[nd] you would run an incomparably greater risk of the cask meeting with an accident).

Greet my acquaintances.\hfill G.\hspace*{2em}

In great haste.

\bigskip\Needspace{8\baselineskip}
\begin{center}[4.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Bolyai}.\quad Braunschweig, 5 April 1799.\end{center}
\indent\hspace*{4em}No. IX\,a.\hfill Braunschweig, t[he] 5th of April 1799.\hspace*{2em}

I ask you, immediately on receipt of this, to go to the merchant \textsc{Knieriem} in Göttingen, to pay him \textls[120]{twenty Gute Groschen} and to
\clearpage\SourceLeaf{241}\HistoricalHead{232}{L}{VARIA.}
\noindent tell him that for it he is to send \textls[120]{by the next mail coach} (thus on Sunday) to M[r]. Court Councilor v. \textsc{Zimmermann} here the \textls[120]{dye for cleaning leather together with the brush belonging to it}. I need only tell you that by this you do Court Councilor Z[\textsc{immermann}] and eo ipso me a very great favor; he would send the money himself right away if the mounted posts accepted money, and if he waited until the next mail coach, he would get the dye 8 days later.

The 20 gg. will be brought back to you by \textsc{Ide}, who is already traveling back next week. I would write you more now if the post were not leaving right away a[nd] if I did not hope, according to your promise, to see you very soon.\hfill\textsc{Gauss}.\hspace*{2em}

Remember me to \textsc{Seyffer} a[nd] thank him in my name for the acquaintance of M[r]. \textsc{Lieb}.

\bigskip\bigskip
\begin{small}
\begin{center}REMARKS.\end{center}
\textsc{Wolfgang Bolyai} writes in a letter addressed to W. \textsc{Sartorius von Waltershausen} on 13 July 1855 (see \textit{Briefwechsel zwischen C. F. Gauss und Wolfgang Bolyai}, edited by \textsc{Franz Schmidt} and \textsc{Paul Stäckel}, Leipzig 1899, S. 147—155), with regard to the letters that he (\textsc{Bolyai}) had received from \textsc{Gauss} (loc. cit., S. 153), the following:
\begin{list}{}{\leftmargin=2.5em\rightmargin=0pt\listparindent=4em\itemindent=4em\parsep=0pt}
\item[] »What is sent herewith is:

\noindent.\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .

5. His letters; excepting those which are merely commissional and contain nothing of interest, and one interesting one [of 6 March 1832], which I at that time gave to my son [\textsc{Johann Bolyai}], who is now away taking a mineral-spring cure. . . . I gave the letter at that time to my son . . . . because it also contained the review of his work, which I had printed as an \textit{Appendix} of the first volume of my \textit{Tentamen}\,[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\footnotetext{The \textit{Tentamen juventutem studiosam in elementa matheseos . . . . introducendi} appeared anonymously, first in 1832, then in a second edition 1897—1904; a selection in German translation is given by P. \textsc{Stäckel} in Part II of his work on the two \textsc{Bolyai} (Leipzig 1913); there one also finds a German version, for the greater part due to \textsc{Johann Bolyai} himself, of his \textit{Appendix scientiam spatii absolute veram exhibens} mentioned in the text.}\endgroup].«
\end{list}
\noindent And in the letter to the same recipient of 26 August 1855 W. \textsc{Bolyai} writes (loc. cit. S. 158):
\begin{list}{}{\leftmargin=2.5em\rightmargin=0pt\listparindent=0pt\itemindent=-1em\parsep=0pt}
\item[] »My son (having come back from the baths) has copied the letter [of 6 March 1832], and I send the copy herewith — the letter of about 1802 or 1803 could give information in the above respect\,[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\footnotetext{It concerns the history of the discovery of the method of least squares (cf. Werke VIII, S. 136—141 and X, 1, S. 373—374 and 380).}\endgroup], but it was burned, together with much else, in the barbarous destruction [1848]; I was scarcely able to save the rest.«
\end{list}
\end{small}
\clearpage\SourceLeaf{242}\HistoricalHead{233}{R}{GAUSS TO BOLYAI.}\HistoricalFoot{XII.}{30}
The »commissional« letters retained by \textsc{Bolyai}, and also the original of the letter of 6 March 1832, have been found among the posthumous papers of \textsc{Samuel Szabó}, professor at the Reformed College at Klausenburg (Transylvania), who died in 1905 and who had probably taken them into his keeping after the death of \textsc{Johann Bolyai} (1860). They were published by \textsc{Peter Szabó} (\textsc{Samuel}'s son), first in the 25th volume of the »Mathematikai es Természettudományi Értesitö« (Budapest 1907, S. 326---338) and then in the 25th volume of the »Mathematischen und Naturwissenschaftlichen Berichte aus Ungarn« \SourceUncertain{1909}{1908}, S. 226---240; a photographic facsimile of the letter of 6 March 1832 accompanies these publications. In Volume VIII of the Werke, S. 220---224, the part of the last-mentioned letter relating to the \textit{Appendix} is reproduced from the copy made by \textsc{Johann Bolyai} in 1855 (which also underlay the printing in the \textit{Briefwechsel}); the comparison with the original yields as the only noteworthy deviation that on S. 223 of Bd. VIII, in the »VII. Theorem«, it must read »The area of a triangle \textit{Z}«. In \textsc{Stackel}'s \textit{Remarks}, loc. cit. S. 225, the penultimate paragraph would therefore have to be corrected; also, in the third paragraph there (line 10 of the text), instead of »Maros-Vásárhely« it must read »Hermannstadt«.

The places where the rediscovered letters would have to be inserted into the \textit{Briefwechsel} are the following: 1. and probably also 2. after S. 4, between letters II. and III.; 3. after S. 17, between letters VIII. and IX.; 4. after S. 18, between letters IX. and X. --- The dating of letter [1.] follows from the invitation of the Physical Society to W. \textsc{Bolyai} (printed in \textsc{Peter Szabó} loc. cit., S. 232), in which it says: »The next meeting is this coming Wednesday the 18th Jul.«.

P. \textsc{Szabó} made a gift of the manuscripts to the \textsc{Gauss} archive in 1909, so that the archive now possesses the entire correspondence between \textsc{Gauss} and W. \textsc{Bolyai} --- with the exception of the letter of \textsc{Gauss} destroyed in 1848 (see above).

\begin{flushright}\textsc{Schlesinger}.\end{flushright}

\vspace{6\baselineskip}
\begin{center}\rule{8em}{0.4pt}\end{center}
\clearpage\endgroup

%% ---- begin parts/varia_43_III_olbers_243_264.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{243}\NoSourceHead
\pdfbookmark[0]{III. On the Gauss-Olbers Correspondence.}{en-div-varia_43_III_olbers_243_264-0}\hypertarget{en-div-varia_43_III_olbers_243_264-0}{}\zlabel{en-div-varia_43_III_olbers_243_264-0}\begin{center}\textbf{III. On the Gauss-Olbers Correspondence.}\end{center}
\begin{center}[1.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Olbers}.\quad Göttingen\SourceUncertain{,}{.} 12 March 1811.\end{center}
\begin{center}{\cyrillicfont\bfseries [ЖУРНАЛ ЧИСТОГО И ПРИКЛАДНОГО ЗНАНИЯ, ОТДЕЛ ФИЗИКО-МАТЕМАТИЧЕСКИХ И ТЕХНИЧЕСКИХ НАУК, ТОМ \GaussLatin{I}-ВЫПУСК \GaussLatin{I},}\\{\small\bfseries Odessa 1921, S. 3, 4.]}\end{center}
\bigskip
\noindent\hspace*{4\parindent}Nr. 239a.\hfill Göttingen, 12 March 1811.

I still owe you, my dearest and most esteemed friend, my most obliging thanks for your two last kind letters and for your memoir on the comets, and I cannot let the occasion of the departure of your son pass\SourceUncertain{,}{.} without recalling myself to your friendly remembrance. I need not tell you what lively part I have taken in the event that has decided the fate of Br[emen]: I have myself seen how happy you felt under your former constitution, and I can vividly imagine with what feelings you experience this catastrophe. May the wondrous course of world events be able in future to offer compensation for it from other sides.

Of my investigations on the perturbations of Pallas you will have read in our gel[ehrten] Anz[eigen\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textbf{See Werke VI, S. 61---64, 322---324.]}}\endgroup] and in the January issue of the M[onatlichen] C[orrespondenz\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{\textbf{See Werke VI, S. 325, \textsc{Gauss} to \textsc{von Lindenau}.]}}\endgroup]. I have made a small beginning with the general theory; but it is daunting how little this still is compared with the whole. To be sure, I have not yet been very diligent at it; but if I were to continue \textls[120]{only in just this way} and then extend myself according to the plan I have begun, then
\clearpage\SourceLeaf{244}\HistoricalHead{235}{R}{GAUSS TO \SourceUncertain{OLBERS}{ÒLBERS}.}\HistoricalFoot{}{30*}
\noindent two years might easily be required for its completion. Perhaps, however, much could later be struck out, once the results can be better surveyed. In any case I intend to carry my work far enough that I can set up the general theory of the perturbations of the mean motion, and precisely thereby then state the actual mean motion with great precision, and thus perhaps decide whether it is greater or smaller than that of Ceres. My method has, as I have already told you, the peculiarity that one cannot well give individual results (on secular variations, e.g.) without having developed the whole theory, or at least a large part of it: I can regard about one third of it as completed before I get to the point of being able to state the mean motion. But I am \textls[120]{certain} of obtaining, by the path I have chosen, all the equations that are in any way perceptible and depend on the first power of the perturbing mass: I fear, however, that the squares of it too, at least in the case of \Jupiter, would still give considerable equations which will be hard to find. 4\,000\,000 digits may well have to be written before the work is completed.

Did you observe the occultation of \(\alpha\) Tauri on 1 March? I observed only the emersion, but the occultation of o Leonis on 7 March completely[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Werke XI, 1, S. 272.]}\endgroup].
\begin{center}
\begin{tabular}{@{}l l r r r r c l@{}}
1811 & March & 1 & \(9^{\mathrm{h}}\) & \(47'\) & \(16\overset{\prime\prime}{,}4\) & M.\,T. & Emersion \(\alpha\) Tauri\\
 & & 7 & 11 & 42 & 43,8 & .\ \ . & Immersion o Leonis\\
 & & » & 12 & 52 & 58,2 & .\ \ . & Emersion .\ .\ .\ .\ .
\end{tabular}
\end{center}

The Connaissance des tems 1812 has not yet come before my eyes. Do you have it already? As I hear, Mr. \textsc{Delambre} is said to have attacked my \textit{Theoria} in it.

This winter I have had a couple of able and diligent young people among my auditors, especially a native of Hamburg named \textsc{Gerling}, whom I should like to see preserved for astronomy. A \textsc{Bessel} he certainly is not, those are rare, but he can become an able and useful man.

The necessity of often taking corresponding altitudes of the sun for time determination led me some time ago to compute a special auxiliary table, since the usual tables with double
\clearpage\SourceLeaf{245}\HistoricalHead{236}{L}{VARIA.}
\noindent entries are very troublesome. Mr. \textsc{von Zach}'s tables do not please me; his two auxiliary angles, which have no meaning at all, are brought in without any need. With my table one computes very conveniently if one has an ephemeris for the year\ \ I have now had it computed anew in more detail by Mr. \textsc{Gerling} and have sent it to Mr. \textsc{von Lindenau}. The latter I expect here shortly on a visit. He will bring me a stand for the sextant, which I have had made during the winter.

Of Pal[l]as and Ceres I have quite good obs[ervations]. For the \Opposition{} [of] Vesta Mr. \textsc{von Lindenau} has also already observed, as he writes, but has not been able to find Juno.

With \textsc{Bessel}'s doctorate things may perhaps still go as wished.

Farewell, dear \textsc{Olbers}, and soon gladden again with a letter
\begin{flushright}your C. F. G.\hspace*{2em}\end{flushright}

\bigskip\Needspace{13\baselineskip}
\begin{center}[2.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Olbers}.\quad Göttingen, 20 March 1812.\end{center}
\noindent\hspace*{3em}Nr. 256a.\hfill Göttingen March 20, 1812.\par
\indent I cannot let your son, \SourceUncertain{dearest}{dearest} friend, depart without expressing to you my share in your \SourceUncertain{joy,}{joy.} which his return and his many-sided education must give you: the departure of this amiable young man will be universally regretted here. At the same time I thank you for your last kind letter, by which you have given me great pleasure. Since you still do not receive our gel[ehrten] Anz[eigen], I send you here a couple of sheets \SourceUncertain{of them,}{of them.} together with an offprint of the treatise on Pallas[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textit{Disquisitio de elementis ellipticis Palladis} etc., Werke VI, S. 1---24.]}\endgroup], which I must simply have forgotten to hand to you during your all too fleeting stay here: I had indeed believed that I had given it to you then, and see only from the citation of the abstract in the M[onatlichen] C[orrespondenz] that this was not the case. The treatise on the transc[endental] functions[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{\textit{Disquisitiones generales circa seriem} etc., Werke III, S. 123---162.]}\endgroup] is not yet prin-
\clearpage\SourceLeaf{246}\HistoricalHead{237}{R}{GAUSS TO OLBERS.}
\noindent ted: the table for \(\log\Pi z\) and for \(\Psi z\) has been computed with the greatest care, the former to 20 decimal places by me\SourceUncertain{,}{.} the latter to 18 decimal places by Mr. \textsc{Nicolai} under my direction, and both run, not, as stands in the gel[ehrten] Anz[eigen\,\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Werke III, S. 197—202; there, on S. 202, the misprint criticized in the further text of the letter is corrected.]}\endgroup] through a misprint, from \(z=1\) to \(z=2\)\SourceUncertain{,}{.} but from \(z=0\) to \(z=1\). The computations were already for the most part completed when I learned through a letter from our \textsc{Bessel} that he too had computed a similar table for \(\log\frac{\Pi z}{\sqrt{\pi}}\), though only to 10 decimal places; the greater extent of mine and the wish to have Mr. \textsc{Nicolai}'s table printed at the same time determined me not to suppress our tables. As soon as the printing is completed, I shall have the pleasure, at the first opportunity, of sending you a copy.

Since the completion of this work I have again set about the perturbations of Pallas and have already made great progress in it. I have already informed you that half a year ago I had finished two elements, namely inclination and longitude of the node, and had found for them together some 80 equations[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Cf. Werke VII, S. 518—524.]}\endgroup]: since then I have again completed two elements, the mean distance and the eccentricity\SourceUncertain{,}{.} and am satisfied with the result; for the former I have 60, for the latter 70 equations[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\endgroup]\SourceUncertain{,}{.} without the secular equation of the latter, which is very considerable, and consists in an annual decrease of the angle \(\varphi\) of \(11\overset{\prime\prime}{,}13\). In particular the investigations on the mean distance have already yielded me some very remarkable results. I find the mean value, \(\log\cdot\cdot=0{,}4426282\). I therefore consider it 1) decided that the mean motion of Pallas is slower than that of Ceres. Secondly there will be a great equation of about \(50'\), which depends on \(5\Jupiter-2\Pallas\), and whose period is about 82 years[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\endgroup]. Thirdly, 7 times the mean motion of Pallas is almost exactly equal to 18 times that of Jupiter. Hence \textls[120]{either} an enormous equation, depending on \(7\Pallas-18\Jupiter\), must arise, \textls[120]{or} both will be perfectly equal[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{Cf. Werke VII, S. 421 and 557.]}\endgroup]. I consider the latter \textls[120]{much} more probable (roughly as one has similar phenomena in the rotation of the Moon and in the satellites of Jupiter
\clearpage\SourceLeaf{247}\HistoricalHead{238}{L}{VARIA.}
\noindent ); but I shall be able to decide on this only when my work has been carried out once more with improved elements in double extent. This latter is moreover absolutely indispensable, and I shall therefore not send my present work, which will be completed in 2 months if I can keep at it, (in order to add also the longitude of the perihelion and the epoch, which elements make still far more work than the 4 elements treated so far) to the Institut: but whether I shall be able to resolve on that repetition in double extent I do not yet know; such a work[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{Gauss} actually carried out this second computation of the perturbations of Pallas; it has been published from the posthumous papers, Werke VII, S. 529—561.]}\endgroup] is in fact a great sacrifice, for which the prize offered is no compensation[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{On the Paris prize cf. Werke VII, S. 413, 415, 416, 419—420, 426, 427 (!), 433.]}\endgroup], and to which one can be encouraged only by interest in the matter itself. The help that I can have in these computations from Messrs. \textsc{Nicolai}, \textsc{Gerling} and \textsc{Harding} makes up, relatively, only a \textls[120]{very} small part of the whole: I have used these gentlemen\SourceUncertain{,}{.} to compute the numerical values of the perturbations of the 2 named elements for the 7 oppositions observed so far, and kept them busy with it for almost 14 days; had I wished to distribute among them the computations I made myself, they would each have needed some months merely for the elements repeatedly mentioned. The most skillful, Mr. \textsc{Nicolai}\SourceUncertain{,}{.} I am now entirely without, since he has gone traveling for 6 weeks, as is also Mr. \textsc{Wachter}, who could otherwise also help somewhat; there thus remains to me, since \textsc{Harding} computes so unreliably that I must after all recompute everything myself and correct 10 p[er] c[ent], and thus cannot use him at all for computations whose parts are not entirely independent of one another, only Mr. \textsc{Gerling}, who indeed computes well and is willing, but on whom I can nevertheless impose only from time to time such mechanical computations, not instructive in themselves. If I had a bureau of a dozen such young people as \textsc{Gerling} and \textsc{Nicolai}, whose time I could dispose of entirely, I would undertake to deliver all the equations of perturbation of Pallas by Jupiter, whose number will come close to 400, within a quarter of a year.

The small difference between the mean motion of \Pallas{} and \Ceres{}
\clearpage\SourceLeaf{248}\HistoricalHead{239}{R}{GAUSS TO OLBERS.}
\noindent will produce in the motions of both planets a perturbation whose period will amount to about 2000 years; considered theoretically, if its values can be ascertained by observations after 2000 years, one will be able to determine from them the masses of Pallas and Ceres; but whether this will be practically possible I leave undecided for now, for if the masses of these planets were only about \(\frac{1}{1000000}\) as large as that of \Jupiter, the equations would \textls[120]{perhaps} hardly be able to amount to 1\(''\)\SourceUncertain{,}{.} but, as I said, I should first have to make somewhat more exact estimates in order to be able to speak about this with more certainty.

At our observatory building is now going on again; the walls are nearly standing and the openings are finished; the architect is by now thinking of the dome. Here he is now in a quandary, about which I ask you, dearest friend, for your kind advice. He does not yet know, namely, in which way the closure of the slit in the rotating roof can most expediently be effected. I have thought of a slide which\vadjust{\medskip\noindent\begin{tikzpicture}[x=0.75cm,y=0.75cm,line width=0.5pt]
\draw (0.45,0) -- (0.45,2.45);
\draw (0.68,0) -- (0.68,2.35) -- (0.45,2.35);
\draw (4.55,0) -- (4.55,2.45);
\draw (4.32,0) -- (4.32,2.35) -- (4.55,2.35);
\draw (0.45,2.45) arc[start angle=180,end angle=0,x radius=2.05,y radius=1.27];
\draw (0.68,2.45) arc[start angle=180,end angle=0,x radius=1.82,y radius=1.10];
\draw[line width=2.2pt] (0.40,2.35) -- (0.45,2.45) arc[start angle=180,end angle=97,x radius=2.05,y radius=1.27];
\draw[->,>=stealth] (2.75,3.82) to[bend left=3] (3.45,3.78);
\end{tikzpicture}\medskip} would move along its length. You have probably looked at the arrangements that exist in this respect at the Paris observatories, as well as the whole manner\SourceUncertain{,}{.} of turning the dome, and you would therefore oblige us greatly if you communicated your advice on this to us. The dome is not to be hemispherical, in order, on account of the size of the diameter, (which I should gladly have wished smaller by a third, if the whole original arrangement of the foundation had not already been calculated for so large a dome) to reduce the weight at least somewhat. Should my idea regarding the flap therefore be feasible, the arc of the dome could not be elliptical, but would have to be a circular segment.

To come back once more to Pallas: I am extremely eager to see how the ephemeris will agree this year; so far, however, the unbearably bad weather has not yet permitted the search. Should you soon be better favored by the weather and wish to spend a quarter of an hour on it, you would greatly oblige me by an early communication of the observation. I \textls[120]{hope} that the ephemeris cannot deviate much more than a minute.
\clearpage\SourceLeaf{249}\HistoricalHead{240}{L}{VARIA.}
I have the pleasure of sending you another copy of \textsc{Wachter}'s table for the solar coordinates, since you receive the January issue of the M[onatlichen] C[orrespondenz] only later. I hope\SourceUncertain{.}{,} that the use of it will give you pleasure.

You once had the kindness to give me your treatise \textit{de Mutationibus Oculi Internis}, but unfortunately I lost it through Professor \textsc{Heyer} in Braunschweig, who has since died. Should you still have a copy of it left that you could send me sometime when an opportunity arises, I would be much obliged to you.

Farewell, my dearest friend, and soon gladden again with a letter\hfill your most faithfully devoted\hspace*{1.5em}\par
\noindent\hfill C. F. \textsc{Gauss}.\hspace*{4.5em}\par

\medskip
P. S. Just now I have made a start on the perturbations of the longitude of the perihelion, and first of all computed the secular motion. I find it very small, namely (sidereal) annually \(=-2\overset{\prime\prime}{,}096\) in the orbit, or \(-8\overset{\prime\prime}{,}22\) represented in the usual manner. So one can already now compute with fair accuracy how much the least distance of the orbit of Ceres from the orbit of Pallas changes annually, whether it increases or decreases. I see just now with astonishment\SourceUncertain{.}{,} how enormously \textsc{Carlini}'s secular variations\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{M[onatliche] C[orrespondenz], XVI, [1812, S.] 549.}\endgroup{}, probably computed according to \textsc{Laplace}'s methods, deviate from mine. Whether he has computed wrongly, or whether the fault lies in the method --- which could very well be --- I cannot decide: but for my results, at least with regard to node, inclination and eccentricity, I can vouch.

\begin{center}
\begin{tabular}{l@{\quad}l@{\qquad\qquad}l}
 & \hspace*{1em}\textsc{Gauss} & \textsc{Carlini}\\
Inclination & \(+\phantom{0}4\overset{\prime\prime}{,}98\) & \(+\phantom{0}0{,}81\)\\
Node & \(-35{,}23\) & \(-57{,}2\)\\
\(\varphi\) & \(-11\overset{\prime\prime}{,}13\) & \(-\phantom{0}1\overset{\prime\prime}{,}4\)\\
Perihelion\ \raisebox{-.5\baselineskip}[0pt][0pt]{\(\left\{\vphantom{\begin{array}{l}0\\0\end{array}}\right.\)} & \(-\phantom{0}2{,}10\) & \(+56{,}1\)\\
 & \(-\phantom{0}8{,}22.\) & \\
\end{tabular}
\end{center}
\clearpage\SourceLeaf{250}\HistoricalHead{241}{R}{GAUSS TO OLBERS.}\HistoricalFoot{XII.}{31}
\begin{center}[3.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Olbers}.\quad Göttingen, 31 March 1812.\end{center}

No. 258a.

Many thanks indeed, dearest \textsc{Olbers}, for your kind letter of the 28th. I \SourceUncertain{rejoice}{fieue} at the attention you have given to my \textit{Disqu}[\textit{isitio}] \textit{de el}[\textit{ementis}] \textit{P}[\textit{alladis}], and I thank you for communicating your method of solving the equations. It is very clear to me that in applying it you reach the goal more quickly, but, my dearest friend, it is not so clear to me that this procedure satisfies the condition of the least sum of the squares. If I take only two equations and one unknown quantity
\[
n+ap=0,\quad n'+a'p=0,
\]
\noindent\makebox[.4\textwidth][l]{then my procedure gives}\(p=-\frac{an+a'n'}{aa+a'a'}\),\par
\noindent\makebox[.4\textwidth][l]{yours}\(p=-\frac{a'n+an'}{2aa'}\)\,.\par
\noindent Hence the latter, when the quantities \(a\), \(a'\) are very unequal and the two equations cannot both be satisfied exactly, gives a result very different from the former. I confess to you that, since you yourself say »\textls[120]{it is clear that your procedure satisfies that condition}«, I fear I have not properly understood the latter, and I therefore ask most earnestly for instruction on this point, since I too have occasion to apply that method almost daily, and it would therefore be very welcome to me to be able to put a still shorter one in place of my procedure.

As regards the secular motion of the perihelion of Pallas, the matter stands thus:

\begingroup\GaussNewcommand{\thefootnote}{*)}%
\par\medskip\noindent
\begin{tikzpicture}[x=0.9cm,y=0.9cm,font=\sffamily\bfseries\small]
\path (0.2,0.3) (15.5,-1.9);
\draw (0.95,-0.10) -- (3.95,-1.68);
\node at (0.95,-0.10) {$\ast$};
\node[anchor=west] at (1.05,0.05) {Fixed\ pt.};
\node[rotate=-28] at (1.80,-0.92) {Ecliptic};
\draw (2.40,-0.85) -- (10.65,-0.85);
\node at (2.45,-0.60) {\AscNode};
\draw[dashed] (3.20,-1.28) -- (9.35,-1.28);
\node at (3.05,-1.55) {\AscNode$'$};
\draw[densely dotted] (5.90,-0.85) -- (5.90,-1.28);
\node at (5.90,-0.62) {Q};
\node at (6.60,-0.62) {P};
\fill (6.60,-0.85) circle (0.03);
\node at (5.95,-1.58) {P$'$};
\draw[-latex,line width=1.5pt] (9.90,-0.88) -- (11.60,-0.88);
\node[align=center,font=\normalfont] at (13.9,-0.65) {Direction of motion\\acc. to the order\\of the signs\footnotemark.};
\end{tikzpicture}%
\footnotetext{For the actual Pallas the figure should properly be drawn thus:\par\noindent
\begin{tikzpicture}[x=0.9cm,y=0.9cm,font=\sffamily\bfseries\small]
\path (0.2,0.3) (15.5,-1.4);
\draw (2.90,0.15) -- (4.70,-1.40);
\draw[dashed] (2.55,-0.35) -- (11.30,-0.35);
\draw (2.40,-0.90) -- (11.50,-0.90);
\fill (11.50,-0.90) circle (0.04);
\draw (3.42,-0.38) .. controls (3.48,-0.55) and (3.60,-0.58) .. (3.68,-0.66) .. controls (3.80,-0.76) and (3.92,-0.80) .. (4.02,-0.90);
\draw[-latex] (9.57,-0.90) -- (9.57,-0.37);
\node at (3.62,-0.05) {\AscNode$'$};
\node at (9.57,-0.05) {A$'$};
\node[anchor=east] at (2.42,-0.85) {35$''$};
\node at (3.95,-1.20) {\AscNode};
\node at (9.57,-1.20) {Q};
\node at (10.50,-1.18) {4$''$8};
\node at (11.50,-1.18) {A};
\node[anchor=west,font=\normalfont] at (11.95,-1.18) {(Aphelion).};
\end{tikzpicture}}%
\endgroup
\clearpage\SourceLeaf{251}\HistoricalHead{242}{L}{MISCELLANEOUS.}
\noindent One first considers the plane of the orbit of Pallas by itself and represents it by a great circle \(\AscNode P\) . . . If the perihelion is now at \(P\), the plane comes after one year into the position of the dotted line, the perihelion is then at \(P'\), and \(P'Q\) is perpendicular to \(\AscNode P\), then I call \(PQ\) the absolute retrogression of the perihelion, which is \(=-4\overset{\prime\prime}{,}787\). But the usual way of stating the position of the perihelion is by reference to the ecliptic, thus by the expression \(\ast\AscNode+\AscNode P\), and after one year by \(\ast\AscNode'+\AscNode'P'\). Now, putting \(\AscNode\AscNode'=\partial\AscNode\), one has \(\AscNode'P'=\AscNode Q-\cos i\,.\,\partial\AscNode\), hence the change of the longitude of the perihelion in one year
\[
=-4\overset{\prime\prime}{,}787+(1-\cos i)\,\partial\AscNode,
\]
\noindent hence, since
\[
\begin{aligned}
\partial\AscNode&=-35\overset{\prime\prime}{,}227\\
1-\cos i&=\phantom{-3}0,1768,
\end{aligned}
\]
\noindent\begin{tabular}{@{}l@{\ \ }l@{}}
annual \textls[120]{sider.} motion of perih. & \(=-4\overset{\prime\prime}{,}787-6\overset{\prime\prime}{,}228=-11\overset{\prime\prime}{,}015\)\\
and the tropical motion & \(=+39\overset{\prime\prime}{,}1.\)
\end{tabular}

Since my last letter I have continued the calculations with great exertion and have entirely finished the perihelion; I have 85 equations that exceed \(1''\), the largest is \(785''\)[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Cf. Werke VII, S. 520.]}\endgroup]. Besides this I have also already completed about half of the perturbations of the epoch, for which I shall obtain some 120---130 equations, which, however, can be merged into about 66,
\begin{center}
\begin{tabular}{@{}l@{\ \ }l@{\ \ }r@{}}
thus then & inclination & 41\\
 & node & 41\\
 & major axis & 60\\
 & eccentricit[y] & 71\\
 & perihelion & 85\\
 & epoch & 66\\\cline{3-3}
 & & 364
\end{tabular}
\end{center}
\noindent But in the preparations (which, by the way, were the greater part of the work a[nd] occupied me for about ½ a year) I made my arrangement only in such a way that I cannot compute with accuracy those equations
\clearpage\SourceLeaf{252}\HistoricalHead{243}{R}{GAUSS TO OLBERS.}\HistoricalFoot{}{31\textsuperscript{*}}
\noindent which depend on more than 11 times the \Jupiter{} longitude, and yet of such equations, depending on 11 times the \Jupiter{} longitude\SourceUncertain{.}{,} there were still 5 for the perihelion, a[nd] for \AscNode{} and inclination I had advanced only to 8 times the \Jupiter{} longitude. I am therefore certain that in a more complete calculation the number of all the equations will exceed 400, even if for the perihelion one suppresses those that are below \(2''\) --- (between \(1''\) and \(3''\) I had 27). Within 8 days I now hope to have got so far that I could, if need be, compute for 100 years forward or back\SourceUncertain{,}{.} a place of Pallas accurate to a couple of minutes. The individual equations will, to be sure, still change considerably in part in a second calculation with improved elements, and the perturbations by \Saturn{} and \Mars{} may also not be entirely insignificant. The large equation depending on \(5\Jupiter-2\Pallas\), whose period is 83 years, rises to \(56'\), and I am now almost as good as certain that \(18\Jupiter\) and \(7\Pallas\) are \textls[120]{exactly} equal. This seems to me to be one of the most remarkable\SourceUncertain{,}{.} discoveries made in our solar system for some time, \textls[120]{which, however, I ask you to keep} \textbf{entirely} \textls[120]{to yourself for now}. My calculations give me[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Cf. Werke VII, S. 604.]}\endgroup]
\begin{center}\begin{tabular}{l@{\qquad}l}
mean\ daily\ sid.\ mot.\ \Pallas & \SourceUncertain{\(769''20208\)}{\(769\overset{\prime\prime}{,}20208\)}\\
\ 7 times\ .\ .\ .\ .\ .\ . & 5384,41455\\
18\,\Jupiter\ \ .\ .\ .\ .\ .\ . & 5384,39227.
\end{tabular}\end{center}
\noindent they could come out 100 times more different, and yet through the action [of] \Jupiter{} the \textls[120]{perfect} \textbf{mean} equality would have to establish itself of its own accord, if my rough estimate is correct. I therefore await with impatience the reappearance of \Pallas{} this year, in order to determine the mean motion still more sharply from the observations.

In what, then, does \textsc{Bessel}'s discovery consist? I know not a word of it. I see from \textsc{Piazzi}'s catalogue[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{G. \textsc{Piazzi}, \textit{Praecipuarum stellarum inerrantium positiones mediae, ineunte seculo} XIX; \textit{ex observationibus habitis in specula panorm. ab} 1791 \textit{ad} 1802. Panormi 1803.]}\endgroup] that 61 Cygni is placed by \textsc{Flamsteed} \(10'\) differently than by P[\textsc{iazzi}]: have \textsc{Bradley}'s observations, then, perhaps shown that this is not an error but the consequence of a large proper motion? But the discovery can hardly consist in this, at least not in this alone, since other stars of large proper motion are indeed already
\clearpage\SourceLeaf{253}\HistoricalHead{244}{L}{MISCELLANEOUS.}
\noindent known, just as \textsc{Bessel}, as far as I know, has inferred this for more than one star in Cassiopea from \textsc{Bradley}'s observations. I therefore ask you most earnestly, dearest friend, to tell me something more about it very soon.

To come back once more to Pallas: my remark will in future be able to serve to shorten very much the construction of the tables, for all the equations arising from \Jupiter{} will have periods that are submultiples of 83 years, and one can therefore represent, for each element, all the equations by one single table, to which a secul[ar] variation must still be added. Once this table exists (for which, however, a labor of many years will be necessary if one person is to produce it), one can compute the places of Pallas for several 1000 years (apart from the \Saturn{} and \Mars{} perturbations) almost as quickly as from purely elliptic elements. But what a more than Herculean labor, first to get that far![\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Cf. Werke VII, S. 565 ff.]}\endgroup]

I have not seen the comet again since 2 Febr[uary]. In March it was clear once, but I was not able to perceive a trace of the comet at the place assigned to it by the ephemeris, or in its vicinity.

In my treatise \textit{de elem}[\textit{entis}] \textit{ell}[\textit{ipticis}] \textit{P}[\textit{alladis}] I had noticed about half a dozen further misprints, which I communicated to M[iste]r v. \textsc{Lindenau}: but he omitted to announce them separately in the M[onatlichen] C[orrespondenz], and made use of them only in his extract. So unless new misprints have crept into this extract, a comparison of it with the treatise, as regards the formulas, may serve to correct the latter.

Farewell, dearest \textsc{Olbers}, and do gladden again very soon with a few lines\hfill your wholly devoted\hspace*{4em}
\begin{flushright}C. F. G.\hspace*{1em}\end{flushright}

\medskip
P.\,S. Just now I also see in \textsc{Piazzi}'s catalog that 61 Cygni is a double star. Did \textsc{Bradley} perhaps also observe the companion star\SourceUncertain{,}{.} and has it moved along with it? and is \textsc{Herschel}'s hypothesis, that several fixed stars can belong together, thus confirmed? Have I guessed right? Then I would be very curious about the relative motion of the comes with respect to 61. I am waiting
\clearpage\SourceLeaf{254}\HistoricalHead{245}{R}{GAUSS TO OLBERS.}
\noindent eagerly for more detailed news, and, since in 19 years the proper motion of 61 must be very noticeable, I shall check as soon as it clears up whether the stars now stand relative to each other just as in \textit{Hist. Cel.}\,[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{Jos. Jérôme de Lalande}, \textit{Histoire céleste française, contenant les observations faites par plusieurs astronomes français,} Paris 1801.]}\endgroup] p. 14. A pity that \textsc{Piazzi}, who does not seem to agree with \textit{Hist. Cel.}, did not note the year of his observations. In haste.

Has \textsc{Bessel} perhaps also found an annual parallax of 61?

My poor \textsc{Gerling} is now in great difficulty, since he is to be drafted into the National Guard along with the others. If only he could be helped out of it!

\bigskip\Needspace{13\baselineskip}
\begin{center}[4.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Olbers}, Göttingen 20 April 1812.\end{center}
\noindent\hspace*{4em}No. 259\,a.

It was with the liveliest sympathy that I received from Mr. \textsc{von Lindenau} the news that you, my most beloved friend, have been appointed a member of the French Legislative Corps; accept my heartfelt congratulations on it. From a letter of your son to \textsc{Harding} I conclude that this will already occasion a journey to Paris for you this summer: then do please arrange it so that you make your return journey by way of Göttingen and stay with us for some time. Do please fulfill this ardent wish of mine, dear \textsc{Olbers}! If my official duties then permit it, I shall accompany you as far as Bremen.

Many thanks for communicating your observation of Pallas. I too had found it on 4 April, but observed it only on the 9th, and even then only incompletely. If you are still in Bremen around the time of the opposition, you will greatly oblige me if you make some observations when occasion arises: with fixed instruments, as I fear because of its faint light, it will hardly be observed this year, and for our location it comes too high in the short summer nights.

It does not really seem probable to me that, besides Pallas, the other new planets also have, as regards their mean motion, a rational
\clearpage\SourceLeaf{255}\HistoricalHead{246}{L}{VARIA.}
\noindent ratio to the motion of Jupiter. For Ceres the equation depending on \(7\Ceres-18\Jupiter\) will hardly amount to \textls[120]{one} second; \textls[120]{perhaps} there is something similar for Juno, that \(7\Juno=19\Jupiter\), but it is not probable, and a year's work would first have to be carried out in order to decide anything about it. Perhaps young \textsc{Nicolai} will undertake the perturbations of Juno by Jupiter under my supervision.

I have made \textls[120]{a small} beginning, i.e. a work of 15 days, about 8 hours daily, on the second perturbation computation[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Cf. Werke VII, S. 529 ff.]}\endgroup], but now, when I must again give lecture courses, I shall have to leave it lying. I would have to leave all other work lying if it were to be completed within one year; so perhaps 2 or 3 years will pass over it, or it will remain lying altogether and I shall only make the method known. My lecture on the series [\(F(\alpha,\beta,\gamma,x)\)] is now being printed.

To your remarks on the method of least squares I must still reply as follows. You assume three determinations, by equally good observations, of one and the same quantity:
\[
\begin{aligned}
x&=n\\
2x&=n'\\
3x&=n''.
\end{aligned}
\]
\noindent The question now is, should one
\[
x=\frac{n+n'+n''}{6}\quad\text{or}\quad x=\frac{n+2n'+3n''}{15}
\]
\noindent set? It is clear that the precision of the three values \(n\), \(\tfrac{1}{2}n'\), \(\tfrac{1}{3}n''\) stands in the ratio of the numbers 1, 2, 3, but, my dearest friend, I do not see on what you base the conclusion that one really obtains the \textls[120]{most} probable value if one multiplies those values by these numbers and divides the sum of the products by their sum. You assume this tacitly, \textls[120]{as an axiom, so to speak}, but as such it is not evident to me; rather it seems to me that, in order to decide which value really is the most probable, one must penetrate more deeply into the theory of the probability of causes from effects, and then also necessarily know the law of the probability of the larger and smaller
\clearpage\SourceLeaf{256}\HistoricalHead{247}{R}{GAUSS TO OLBERS.}
\noindent errors. But in the concrete case we shall never know such a mathematically exactly correct law; and if my theory in Section III of Book II of the \textit{Th}[\textit{eoria}] \textit{M}[\textit{otus}\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Cf. Werke VII, S. 238, where the correct formula that follows further below in the text is given.]}\endgroup] is correct, then the rule

»If several values of one quantity, \(N\), \(N'\), \(N''\) etc. have the relative precision \(\alpha\), \(\alpha'\), \(\alpha''\) etc., then the most probable value is
\[
\frac{\alpha N+\alpha'N'+\alpha''N''+\text{etc.}}{\alpha+\alpha'+\alpha''+\text{etc.}}\text{«}
\]
\noindent cannot stand, but is in contradiction with itself. For if one lets it hold, as I have done, for \(\alpha=\alpha'=\alpha''\) etc., one thereby posits precisely such a law of the probability of errors from which in general, as the most probable value in the above case,
\[
\frac{\alpha\alpha N+\alpha'\alpha'N'+\alpha''\alpha''N''+\text{etc.}}{\alpha\alpha+\alpha'\alpha'+\alpha''\alpha''\ [+\text{etc.}]}\quad\text{\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\endgroup}
\]
\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotetext{If one assumes another law for the probability of errors, then other results also come out, but the formula
\[
\frac{\alpha N+\alpha'N'+\alpha''N''\,[+\text{etc.}]}{\alpha+\alpha'+\alpha''\,[+\text{etc.}]}
\]
\noindent can be given by no law.}\endgroup
\noindent follows.

If we do not wish to consider the question so strictly from the side of probability, but ask only about expediency, then perhaps the following consideration shows that it is also not so expedient to give in general the rule \(\frac{\alpha N+\alpha'N'+\cdots}{\alpha+\alpha'+\cdots}\) as the rule \(\frac{\alpha\alpha N+\alpha'\alpha'N'+\cdots}{\alpha\alpha+\alpha'\alpha'+\cdots}\). Let us suppose one has three determinations of the period of Algol \(N\), \(N'\), \(N''\), the first from 10 intervals, the second and third each from one interval. (I further presuppose that they are observed separately and independently of one another, e.g. made at 3 different places whose difference of longitude is entirely unknown, for otherwise they would have to be taken into account in a different way.) Should one now
\[
\frac{10N+N'+N''}{12}\quad\text{or}\quad\frac{100N+N'+N''}{102}
\]
\noindent take? It seems clear to me that with the first formula one exposes oneself to a striking degree to the danger of spoiling the value \(N\) instead of im-
\clearpage\SourceLeaf{257}\HistoricalHead{248}{L}{VARIA.}
\noindent proving it. If, e.g., for \(N'\) and \(N''\) an error of \(15'\) is still possible, and perhaps even somewhat more, then for \(N\) an error of \(1\text{½}'\) is just as easily possible, and one must then fear that
\[
\frac{10N+N'+N''}{12}
\]
\noindent might perhaps after all be wrong by \(3\text{¾}'\). Thus it seems that, even without penetrating more deeply into the calculus of probabilities, multiplication by coefficients in a greater ratio than that of the relative precision can be justified, although, as it seems to me, one does not get far without that calculus. \textsc{Laplace} has recently made the fine addition to this theory\SourceUncertain{,}{.} that, \textls[120]{if the number of observations is very large}\SourceUncertain{.}{,} the result which the method of least squares gives is the most probable one, whatever the law of the probability of errors may be.

I shall buy the \textsc{Christian Mayer}[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{Christian Mayer}, \textit{Gründliche Vertheidigung neuer Beobachtungen von Fixsterntrabanten} etc. Mannheim 1779, cf. the letter No. 258 \textsc{Olbers} to \textsc{Gauss} of 29 March 1812.]}\endgroup] for you at the \textsc{Beckmann} auction.

Our \textsc{Gerling} will perhaps obtain a post in our kingdom as teacher of mathematics at a lyceum.

Farewell, my dearest friend, and soon gladden again with a few lines\hfill your very own\hspace*{3em}\par
\noindent\hfill C. F. G.\hspace*{2em}\par
Göttingen, 20 April 1812.

My wife wishes to add a few more words about your little godchild.

\medskip
\noindent[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{From here on in the handwriting of Mrs. \textsc{Gauss}.]}\endgroup]\,I am truly grateful to my husband for leaving some room for me in this letter, so that I may myself offer you my heartfelt congratulations on your appointment --- as a member of the Legislative Corps. But I must not conceal from you that my own interest has greatly increased this joy, for I flatter myself with the pleasant hope that your journey to Paris, occasioned by it, will procure us the happiness of seeing you with us for a few days this summer; and believe me that the fulfilment of this wish would make for us a most happy summer. I therefore also tell you nothing about your little godchild; you
\clearpage\SourceLeaf{258}\HistoricalHead{249}{R}{GAUSS TO OLBERS.}\HistoricalFoot{XII.}{32}
\noindent must come yourself and see that she is a dear little creature, who wins everyone over with her beautiful blue eyes. Now if you did not already know through \textsc{Gauss} who has made so bold as to rob you of a few moments with these lines, you would have to guess, and you would hardly credit the big \textsc{Minna} with this boldness.

\bigskip\Needspace{13\baselineskip}
\begin{center}[5.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Olbers}.\quad Göttingen, 25 May 1812.\end{center}
\indent No. 260a.\par
While I thank you most kindly, dearest friend, for your letter of 12 May, just received, I hasten, with today's post which leaves shortly, to copy out for you, in accordance with your wish, a couple of pieces of the ephemeris of Pallas and Juno. I leave out Ceres, because \textsc{Bode}'s Jahrbuch for 1812 or [the\SourceUncertain{]}{] or ,} Milan Ephemerides will no doubt be in Paris \SourceUncertain{(}{( or no sign}how is it that the Jahrbuch for 1814 or the Mon[atliche] Corr[espondenz] 1811 is not in Paris?), and Vesta, because the ephemeris begins only with 16 July and the \Opposition{} occurs only towards the end of October.

\begin{center}
\begin{tabular}{@{}l r @{\qquad} r@{\ \ }r @{\quad} r@{\ \ }r l @{\qquad} r@{\ \ }r @{\quad} r@{\ \ }r l@{}}
\multicolumn{2}{@{}l}{Midn. at G.} & \multicolumn{5}{c}{\textls[120]{Pallas}} & \multicolumn{5}{c@{}}{\textls[120]{Juno}}\\
May & 29 & \(264^0\) & \(43'\) & \(24^0\) & \(35'\) & North. & \(283^0\) & \(27'\) & \(5^0\) & \(1'\) & South.\\
June & 2 & 263 & 54 & 24 & 50 & & 282 & 54 & 4 & 51 & \\
 & 6 & 263 & 4 & 25 & 1 & & 282 & 17 & 4 & 43 & \\
 & 10 & 262 & 13 & 25 & 6 & & 281 & 36 & 4 & 37 & \\
\cline{1-11}
 & 14 & 261 & 22 & 25 & 6 & & 280 & 50 & 4 & 32 & \\
 & 18 & 260 & 31 & 25 & 2 & & 280 & 2 & 4 & 30 & \\
 & 22 & 259 & 41 & 24 & 52 & & 279 & 12 & 4 & 30 & \\
 & 26 & 258 & 54 & 24 & 38 & & 278 & 20 & 4 & 33 & \\
\cline{1-11}
 & 30 & 258 & 10 & 24 & 20 & & 277 & 27 & 4 & 38 & \\
Jul. & 4 & 257 & 28 & 23 & 57 & & 276 & 34 & 4 & 45 & \\
 & 8 & 256 & 50 & 23 & 31 & & 275 & 41 & 4 & 54 & \\
 & 12 & 256 & 17 & 23 & 0 & & 274 & 50 & 5 & 6 & \\
\end{tabular}
\end{center}

\noindent\Pallas\ \Opposition{} computed by Mr. \textsc{Nicolai} last year\par
\noindent\begin{tabular}{@{\hspace{2.5em}}l r@{\ \ }r l@{}}
1812 Jun. 10. \(3^{\mathrm{u}}\,27'\,35''\) M.\,T. Göttingen & \(259^0\) & \(28'\,51''\) & Longitude,\\
 & 48 & \(16\ \ 36\) & Geoc. Latitude\\
\end{tabular}
\clearpage\SourceLeaf{259}\HistoricalHead{250}{L}{VARIA.}
\noindent I have observed Pallas three times and compared it with \textsc{Piazzi}'s stars. The elements give the AR on 2 and 4 May \(53''\) too large, the declination, according to one obs[ervation], \(5''\) too small, according to the other, less reliable one, a few seconds too large. Juno I have so far looked for only once, but could do nothing except enter a couple of dozen stars down to the 11th a[nd] 12th magnitude in a small chart, and since then it has not been clear again, so that I do not know at all how much the ephemeris is in error. I also doubt\SourceUncertain{,}{.} that one will be able to see it this year with fixed instruments. For Ceres I have not looked at all yet\SourceUncertain{,}{.} but I very much wish that \textsc{Bouvard} might observe it too.

That you give me so little hope of your making a somewhat longer stay here dejects me greatly\SourceUncertain{,}{.} all the more since the possibility of accompanying you to Bremen will disappear if your return journey falls outside our vacation time. At least before the beginning of September two courses of lectures, which I have to give this summer, would not allow me any absence.

These Whitsun holidays I have been very busy with the perturbations of Pallas, although 8 days are always only a drop in the ocean. According to a rough estimate, the perturbations by Jupiter, insofar as they depend only on the first power of the perturbing mass (but then all of these with a completeness that I may call absolute), will require, with my way of computing, where more than half is done in the head, the writing of about 1 million figures (if the comparison with all 8 oppositions can be carried out by my pupils and thus be deducted --- unfortunately, however, I shall soon lose my \textsc{Gerling}, who is going to the Lyceum in Cassel as teacher of mathematics), of which somewhat over 100\,000 have been written so far. --- The difference of \(50''\) from the elements this year I attribute chiefly to the effects of Saturn a[nd] Mars, still neglected. The former I shall also compute[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Cf. the following letter and Werke VII, S. 578 ff.]}\endgroup], since they do not cost \({}^{1}/_{10}\) as much labor as those from \jupiter, but for those arising from \mars{}, which make \textls[120]{a great deal of} labor and yet, because the \mars{} mass is unknown, still teach little\SourceUncertain{,}{.} I have no inclination[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{For this work, which \textsc{Gauss} did undertake after all, though it remained unfinished, see Werke VII, S. 587 ff.]}\endgroup]; others may do that afterwards. I believe\SourceUncertain{,}{.} the new planets, and especially Vesta, will give us the best information about the \mars{} mass in the future.
\clearpage\SourceLeaf{260}\HistoricalHead{251}{R}{GAUSS TO OLBERS.}\HistoricalFoot{}{32*}
My lecture on the transc[endental] functions has been printed for some time now\SourceUncertain{,}{.} I should very much like to send copies of it to the Parisian geometers, if only I find an opportunity. The table for
\[
\log\Pi x\ \ (\Pi x=1\,.\,2\,.\,3\,.\,.\,.\,.\,x)\ \ \text{to 20 decimals and for}\ \ \frac{d\Pi x}{\Pi x\,.\,dx}
\]
\noindent to 18 decimals is, I believe, a meritorious piece of work. The second part of the treatise, which, however, I have no time to work out for the present, will contain still more interesting truths about these subjects.

It is high time to close. Commend me most earnestly to the geometers and astronomers there, and think sometimes, even in Paris,\par
\noindent\hspace*{\fill}of your very own\hspace*{5em}\par
\indent Göttingen, 25 May 1812.\hfill C. F. \textsc{Gauss}.\hspace*{2em}

\bigskip\Needspace{13\baselineskip}
\begin{center}[6.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Olbers}.\quad Göttingen, 6.---11. September 1812.\end{center}
\indent No. 263a.

Most heartfelt thanks, dearest friend, for your two kind letters, of which I received the latter, of 18 Jul[y], only today. M[r]. \textsc{Palm} stayed a month in Frankfurt against his intention. Forgive me for not having answered earlier; the reason was solely that after your first letter (which had taken 18 days to come from Paris to Göttingen) I had to consider it improbable that my answer would still find you in Paris. Since then it was asserted here several times that you would return shortly; indeed once \textsc{Harding} already had the news that you had already arrived back in Bremen. So I expected a letter from you yourself from Bremen with every post and refrained from writing. For the observations of Pallas I give you and M[r]. \textsc{Burckhardt} most heartfelt thanks. You will find enclosed a small note on the results [Werke VI, S. 357]. Juno I have observed myself 4 times; it is no wonder that it has not been observed anywhere else; it was only of the 11th magnitude and was in a region very rich in stars. I shall send the results shortly to M[r]. \textsc{von Lindenau}; the last elements deviate by \({}^{1}\!/\!{}_{2}\) min[ute].
\clearpage\SourceLeaf{261}\HistoricalHead{252}{L}{VARIA.}
I ask you to give \textsc{Laplace}, for the present, my best thanks for the fine gift of the \textit{Traité des probabilités}; the first volume I do not yet have, but I expect it along with other books from \SourceUncertain{M[r].}{H er]rn} \textsc{von Lindenau}, who has been back in Gotha for a few days.

With the greatest pleasure I hear from M[r]. \textsc{Palm} that you will after all make your return journey by way of Göttingen. I do think that you will not refuse me at least to spend a few days with me.

Your reasons from the calculus of probability, that in view of the great inclination of the orbit of Pallas extraordinary circumstances must have been at work, seem to me indeed also of great weight. Since the secular variations of the \Ceres{} a[nd] \Pallas-orbits are now known, I had the radii of \Ceres{} a[nd] \Pallas{} in the common line of nodes and their secular variations computed a few days ago by a very skillful pupil of mine, M[r]. \textsc{En}[c]\textsc{ke}; he finds

\begin{center}
\begin{tabular}{@{}c@{\ \ }c@{\ \ }c@{\ }l@{\qquad}l@{\qquad}l@{}}
 & & & 808 & 1808 & 3475\\[3pt]
$\left.\begin{tabular}{@{}c@{}}\AscNode{} of the \Pallas{} orbit on the\\ \Ceres{} orbit\end{tabular}\right\}$ & \SourceUncertain{R[ad.]}{R ad.]} V[ect.] of & \begin{tabular}{@{}r@{}}\Pallas\\ \Ceres\end{tabular} & \begin{tabular}{@{}l@{}}2,37780\\ 2,67612\end{tabular} & \begin{tabular}{@{}l@{}}2,40346\\ 2,59569\end{tabular} & \begin{tabular}{@{}l@{}}2,49163\\ 2,57987\end{tabular}\\[12pt]
$\left.\begin{tabular}{@{}c@{}}\DescNode{} of the \Pallas{} orbit on the\\ \Ceres{} orbit\end{tabular}\right\}$ & R[ad.] \SourceUncertain{V[ect.]}{V[ect.;} of & \begin{tabular}{@{}r@{}}\Pallas\\ \Ceres\end{tabular} & \begin{tabular}{@{}l@{}}2,70322\\ 2,82294\end{tabular} & \begin{tabular}{@{}l@{}}2,84945\\ 2,92427\end{tabular} & \begin{tabular}{@{}l@{}}2,95743\\ 2,95374\end{tabular}
\end{tabular}
\end{center}

\noindent Accordingly, then, the (mean) orbits would actually intersect at the \DescNode{} around the year 3397: the moment of bursting according to your hypothesis would therefore certainly have to have taken place a couple of myriads of years ago, for over a couple of thousand years the \textls[120]{present} secular changes must surely be able to count at least as approximations. ---

This summer I have done a great deal on the perturbations of Pallas by \SourceUncertain{\Jupiter}{\Jupiter.}; if I can also devote time to it next winter, I expect to be finished in the spring of 1813. I often reproach myself for the fine time that I kill with these mechanical calculations, but I have already advanced too far to drop them entirely. \textsc{Nicolai} is meanwhile to compute the perturbations by \Saturn{}, but those by \Mars{} will be still more considerable and far more laborious to compute than those by \Saturn, others may then make up those later. You know that I treat the elements as variable; for the \AscNode, which is now settled to my complete satisfaction,
\clearpage\SourceLeaf{262}\HistoricalHead{253}{R}{GAUSS TO OLBERS.}
\noindent I have 103 equations that exceed \SourceUncertain{\(0''1\)}{\(0\overset{\prime\prime}{,}1\)}; all the elements will furnish about 800---1000 equations. The numerical computation of all the equations for all 8 oppositions is for one person a work of 2 months. Besides, I am convinced that no other method can give the 1000 equations so completely and so sharply in so short a time (of 1 year) as mine.

The observation of Mr. \textsc{Schübler} in Stuttgardt would be very interesting, although with you I should still be inclined to doubt its reliability. I am exceedingly eager for your explanation by 4 magnetic poles of the earth. To my great shame, however, I must confess that I myself do not see how one can produce any declination by combining two needles (assuming that they form one straight line); I do understand that such a needle must have less magnetic intensity, and so must make slower oscillations, but whence a different inclination or declination should result is not quite clear to me. Since you are now at the source of our best-proven knowledge of the direction of the magnetic needle, you would oblige me \textls[120]{infinitely} if you could procure for me through Mr. v. \textsc{Humboldt} or \textsc{Biot} a number of complete and thoroughly reliable, \textls[120]{approximately} simultaneous determinations at points of the earth very remote from one another, even if it were only half a dozen. But completeness (decl[ination] and inclination together) is the main thing. I have some particular ideas about this subject which I should like to test in this way, but gathering them together would first cost me a great deal of work. Will the work of \textsc{Biot} on this subject, promised for so long, not appear soon, or has it perhaps already appeared?

If at some occasion you would look into the movement and chiefly the \textls[120]{closure} of the revolving roofs at the observatories in Paris, you would do us a very great favor.

Of the comet that Mr. \textsc{Bouvard} is said to have discovered I know nothing more yet; we have searched here for several nights in the Lynx without finding anything.

\noindent\hspace*{3\parindent}\underline{Of 11 Sept.}

By an accident the dispatch of the above to Paris was
\clearpage\SourceLeaf{263}\HistoricalHead{254}{L}{VARIA.}
\noindent postponed a few days, which I am now very glad of, having just received your letter from Bremen. My heartfelt congratulations on your return. That you could not travel back by way of Göttingen I regret now all the more, since I had already promised \textsc{Lindenau}, who has also recently returned from his journey and had very urgently invited me for a visit to Gotha, before receiving your letter, and so this time again I cannot make use of your kind permission to visit you in Bremen. If there are no pressing hindrances next Easter, I reserve this visit for the spring vacation, which will then fortunately already fall in a pleasant season.

On 8 Sept[ember], after I had learned something more precise about the motion of the comet through \textsc{Lindenau}, I too observed it for the first time. This observation, however, is not yet reduced, which must necessarily be done with regard to refraction. Approximately it was
\[
\text{Sept. 8.}\qquad 15^{\mathrm{h}}\,40'\qquad\text{AR.}\ \ 128^0\,13'\qquad\text{D.}\ +14^0\,55'.
\]
\noindent I shall probably leave the observations mostly to others, since it is visible at a far too inconvenient time, especially for an astronomer who does not live in his observatory itself. A single observation costs me a whole day, since in the absence of my most practiced pupils I must make all the reductions myself.

I do enclose the sheet of the G[öttinger] G[elehrten] Anzeigen[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Werke VI, S. 356---357.]}\endgroup], but it will now be superfluous to you, since a more detailed report has already been printed in the August issue of the M[onatlichen] C[orrespondenz\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Werke VI, S. 354---356.]}\endgroup]. Mr. Dr. \textsc{Gerling}, whose trial dissertation on the \(\odot\) eclipse of 1820, annular for us, has now been printed[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{\textsc{Chr. L. Gerling}, \textit{Methodi proiectionis orthographicae usum ad calculos parallacticos facilitandos explicavit}\ .\ .\ ., Göttingen, 1812.]}\endgroup], is coming to the Lyceum at Cassel as teacher of mathematics and will take up this post at Michaelmas.

I must close in haste, since the King arrives here this very morning. Farewell, most revered, dearest friend, and soon gladden again with a letter\hfill your very own\hspace*{4em}\par
\noindent\hfill C. F. \textsc{Gauss}.\hspace*{1em}
\clearpage\SourceLeaf{264}\HistoricalHead{255}{R}{GAUSS TO OLBERS.}
\begin{center}REMARK.\end{center}
The manuscript of the letter printed above under [1.] was found in the year 1921 by D. \textsc{Grawe} and his assistant A. A. \textsc{Karamischew} in a book of the library of the Kiev observatory. The core of this library is formed by a collection of books which come from the estate of \textsc{Olbers} and were sold by the heirs to the observatory at Kiev. \textsc{Grawe} first published the letter in the \textit{Journal \SourceUncertain{für}{fur} reine und angewandte Wissenschaft, Abteilung \SourceUncertain{für}{fur} die physikalischen, mathematischen und technischen Wissenschaften}, which appears in Odessa, volume I, issue 1, 1921, S. 3, 4. --- The manuscripts of the letters [2.] to [6.] were found in May 1925 by Mrs. Professor \textsc{Sattler} née \textsc{Focke}, a great-great-granddaughter of \textsc{Olbers}, in a small wallet among family papers that had until then been kept locked, and through the mediation of Dr. H. \textsc{Schneider} (at that time director of the State Library at Wolfenbüttel) were presented by Mrs. \textsc{Sattler} to the university library at Göttingen. --- In the \textsc{Schilling-Kramer} edition of the \textsc{Gauss-Olbers} correspondence (W. \textsc{Olbers}, \textit{Sein Leben und seine Werke}, volume II, 1, 2 the above 6 letters are missing in volume II, 1 at the following places\SourceUncertain{:}{·} 1. on S. 466 between Nos. 239 and 240; 2. on S. 496 between Nos. 256 and 257\SourceUncertain{,}{;} 3. on S. 500 between Nos. 258 and 259\SourceUncertain{,}{;} 4. on S. 502 between Nos. 259 and 260; 5. on S. 504 between Nos. 260 and 261; 6. on S. 510 between Nos. 263 and 264.

The statements about \textsc{Gauss}'s computation of the perturbations of Pallas in the above letters are in full agreement with the computations and results compiled in detail from the posthumous papers in volume VII of the Werke. In particular, according to the letter of 31 March 1812 (S. \SourceUncertain{213}{218}), the rough calculation printed in volume VII (S. 604) of the rational ratio of the mean motions of Jupiter and Pallas is confirmed, on which no further investigations by \textsc{Gauss} are extant.

\begin{flushright}\textsc{Brendel}, \textsc{Schlesinger}.\end{flushright}
\clearpage\endgroup

%% ---- begin parts/varia_43_IV_schumacher_265_317.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{265}\NoSourceHead
\pdfbookmark[0]{IV. On the Gauss-Schumacher Correspondence.}{en-div-varia_43_IV_schumacher_265_317-0}\hypertarget{en-div-varia_43_IV_schumacher_265_317-0}{}\zlabel{en-div-varia_43_IV_schumacher_265_317-0}\begin{center}\textbf{IV. On the Gauss-Schumacher Correspondence.}\end{center}

\bigskip
\begin{center}[1.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 3 November 1823.\end{center}

\indent No. 189\,a.\par
Only in two words I inform you once more today\SourceUncertain{,}{.} dearest friend, that under today's date I have drawn a bill of exchange for \(4^{\mathrm{m}}\)/M.\,gold, payable at sight to the order of M[iste]r Archive Councilor G. \textsc{Kestner} in Hannover\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{a son of Werther's Lotte.}\endgroup{} payable\SourceUncertain{,}{.} and I once more ask your pardon for having thereby expected of you a small advance until the receipt of the money for the medal.

\noindent\hspace*{\fill}Wholly yours\hspace*{3em}\par
\noindent\hspace*{\parindent}Göttingen 3 Nov. 1823.\hfill C. F. \textsc{Gauss}.\par

\bigskip\bigskip
\begin{center}[2.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 23 December 1824.\end{center}

\indent No. 228\,a.\par
For a long time I have had no surprise so distressing as the one the evening before last through young \textsc{Klausen}. He was announced to me as a stranger who wished to speak to me alone. He informed me that he had been dismissed by you, did not know at all\SourceUncertain{,}{.} what he should do, and had come to Göttingen to obtain my advice. My first question naturally concerned the cause of his dismissal; he then confessed that he had had the misfortune of breaking the \textsc{Fortin} barometer. But however painful this loss must be to you, I was nevertheless convinced that
\clearpage\SourceLeaf{266}\HistoricalHead{257}{R}{GAUSS TO SCHUMACHER.}\HistoricalFoot{XII.}{33}
\noindent this could not possibly be the only cause, and I therefore pressed him to tell me everything with complete sincerity and completeness\SourceUncertain{,}{.} since otherwise I could not advise him at all. He then confessed a couple of incidents with Prof. \textsc{Hansteen}, which indeed betrayed that he had probably often forgotten his position and, with his complete lack of worldly education and manners, may well have imposed on you many a hard trial of patience. For the rest, however, he said, he was not aware of ever having done anything bad. Of your services to him, on the other hand, he spoke with grateful emotion.

Since I saw no possibility at all of how he could have found his subsistence here for any length of time, it did not seem advisable to me to arrange\SourceUncertain{,}{.} that he should remain here until an answer to a letter to you could arrive. But when I began merely to touch on this point, he declared that this was not at all his intention\SourceUncertain{,}{.} rather he wished to go back at once; it was his most ardent wish only to regain your favor, and in his helplessness he had only wanted to ask me for my intercession.

After I had considered these circumstances, I told him that if his account had been sincere, I hoped his case would not be beyond redress, and that I promised him to join my request to his. At the same time, however, I impressed upon him most emphatically that he could certainly not count \textls[120]{in the long run} on the renewal of your goodwill if in future he did not pull himself together and watch over himself, so as always to deserve it a[nd] never to lose sight of his position. This he then also vowed to me, himself remarking how strongly he felt that gratitude alone obliged him to do so, and he has departed a[nd] will probably present himself to you soon after the arrival of this letter, to receive his verdict. I have told you everything that I myself know. Since I saw him in Apensen and here for only so short a time, I naturally cannot judge him as \textls[120]{thoroughly} as you yourself, but perhaps more impartially insofar as \textls[120]{you} have probably often had to suffer from his lack of education and I have not. \textls[120]{To me} he seemed an artless, uneducated child of nature; moreover he has shown \textls[120]{me not the slightest} trace of arrogance and conceit. That he has outstanding talents, on that we are both agreed. Whether he combines them with character[-]\textls[120]{energy}, you will know best.
\clearpage\SourceLeaf{267}\HistoricalHead{258}{L}{VARIA.}
Dear \textsc{Schumacher}! You have until now taken care of him in a truly fatherly way; if it is therefore possible, do not let him sink. Without your support his gifts for science might well be entirely lost.

Meanwhile, if, as I hope, you take him on again now as well, I am nevertheless worried about what is to become of him some day in the future. The story with the barometer, which is perhaps not the only one, makes me fear that he lacks skill for \textls[120]{practical} astronomy. But this a[nd] the teaching profession are now in Europe almost the only ways in which a mathematician who has no means of his own can secure his subsistence. You know how our academies are constituted now, a[nd] only if he achieved something \textls[120]{quite} eminent would there be some hope that he might some day find a position in an academy, and \textls[120]{even} then one may wager 99 to 1 that this will not succeed. Whether he can some day hold a professorship I do not know; you will be able to judge this better. But if you fear that he is not suited for that either, then I do not know whether he would not do best to choose some other profession, e.g. as a soldier or otherwise, and then devote his leisure to mathematics as he pleases. Indeed, if one needs a breadwinning occupation besides, it is fairly immaterial which it is, whether one lectures beginners on the abc of the sciences or makes shoes. The only real question is in which work one retains the most and the most carefree time.

Only the one thing I wish to add\SourceUncertain{.}{,} that if chastisement can produce improvement, the 2 or 3 weeks, certainly very hard for him, will be a lesson to him forever.

In order not to miss the post today, I must close and can add only a little more. My last letter you have, I hope, received. Your children, I hope, happily got over the measles at that time. Now my 2nd son has been struck by them, a[nd] it is to be expected that my two youngest children will get them as well. What disturbs me most is the circumstance that my wife has not yet had them either.

It is now decided that I shall not go to Berlin. More about this another time

\medskip\noindent\hspace*{.45\linewidth}from your ever faithfully devoted\par
\indent Göttingen, 23 December 1824.\hfill C. F. G.\hspace*{2em}
\clearpage\SourceLeaf{268}\HistoricalHead{259}{R}{GAUSS TO SCHUMACHER.}\HistoricalFoot{}{33*}
\begin{center}[3.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Schumacher}.\quad Varrel\SourceUncertain{,}{.} 23 Jun[e] 1825.\end{center}
\noindent\hspace*{4em}No.\ 253\,a.\par
To my annoyance I notice only now\SourceUncertain{,}{.} my dearest friend, that I gave you the direction from Neuwerk to Langwarden quite incorrectly. I had set down the azimuths with reference to a parallel to the Göttingen meridian:

\noindent\hspace*{6em}\begin{tabular}{@{}r@{.}l@{\quad}l}
159&6 & Langwarden\\
191&3 & Eiderstedt\\
263&50 & Marne\\
351&48 & Bremerlehe
\end{tabular}\par
\noindent and from them presumably gave you the directions in the following form:

\noindent\hspace*{6em}\begin{tabular}{@{}r@{.}l@{\quad}l@{\hspace{8em}}l}
\multicolumn{1}{r@{\phantom{.}}}{0} & & Langwarden & \\
31&57 & Eiderstedt & always counting from the left\\
104&44 & Marne & to the right\\
192&42 & Bremerlehe. &
\end{tabular}\par
\noindent But the azimuth of Langwarden is quite incorrect through an oversight, and [there] shoul[d] stand the complement to \(180^0\), thus

\noindent\hspace*{6em}\begin{tabular}{@{}r@{.}l@{\quad}l}
20&54 & Langwarden\\
191&3 & Eiderstedt\\
263&50 & Marne\\
351&48 & Bremerlehe.
\end{tabular}\par
\noindent Thus, counted from Langwarden, it \textls[120]{should be}:

\noindent\hspace*{6em}\begin{tabular}{@{}r@{.}l@{\quad}l}
\multicolumn{1}{r@{\phantom{.}}}{0} & & Langwarden\\
170&9 & Eiderstedt\\
242&56 & Marne\\
330&54 & Bremerlehe.
\end{tabular}\par
The weather here is astonishingly unfavorable for me; in the 3 days since my last letter I have not been able to do the slightest thing for the principal angles. Before the 27th I therefore cannot be in Langwarden, and even then only in the case that the weather becomes good from now on. The nights are often clear, and the mornings, when however nothing sensible is to be seen, but the afternoons almost constantly overcast.
\clearpage\SourceLeaf{269}\HistoricalHead{260}{L}{VARIA.}
\indent With my health still little better. That things may go better with you is the heartfelt wish of\hfill\hbox to .36\textwidth{your wholly own\hfill}\par
\noindent\hfill C. F. G.\hspace*{2em}\par

\bigskip\bigskip
\begin{center}[4.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Schumacher}.\quad Without date\SourceUncertain{,}{.} about 20 January 1830.\end{center}
\indent No. 374a.\par
Enclosed I send you, my dearest friend, also the sheet which \textsc{Tychsen} has delivered to me concerning the inscription on the bracelet. It is quite unnecessary to see the bracelet itself\SourceUncertain{,}{.} since your assurance that the copy has been made with accuracy suffices. I know of no other Orientalist here in Göttingen from whom a deciphe[r]ment could have been expected.

Many thanks for the kind sending of the Cambridge problems and of the microscope[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Cf. \textsc{Schumacher} to \textsc{Gauss} of 30 December 1829 and 5 January 1830, Werke XI, 1, S. 53, 54; it concerned \SourceUncertain{sioh}{sich} a microscope for making visible the \textsc{Brown}ian molecular motions.]}\endgroup]. Until now I have not been able to make a proper experiment with the latter, since partly I have lately been much overburdened with business, partly the weather has always been very overcast. To the latter circumstance I attribute the fact that in one experiment (on the day when I received it a[nd] when it was also already somewhat approaching dusk) I could notice no motion of the particles. At the first strong daylight, however, I will repeat the experiment.

I am very glad that you intend to extend your measurements as far as the Sound. So that we understand each other with respect to your questions concerning my method, I must remark that I have computed my principal triangles in two entirely different ways, both of which are peculiar to me, the one at least with regard to the methods of computation, the other also in its whole nature. The question is namely how one should represent the actual results of the measurements, i.e. by what two quantities one should express the position of each point that occurs. One could name here a great variety of ways, which \textls[120]{all} have their particular value, so that for one purpose this one,
\clearpage\SourceLeaf{270}\HistoricalHead{261}{R}{GAUSS TO SCHUMACHER.}
\noindent for another purpose another may be more advantageous. The two ways that I have carried out completely for my triangles are

\indent\phantom{I}I) Representation of each point by its longitude and latitude,

\indent II) Representation of each point by two numbers \(x\), \(y\), which, plotted as coordinates in the plane\SourceUncertain{,}{.} give a figure similar to the original in the smallest parts. — This latter condition can, as is well known, be satisfied in infinitely many ways. For my purposes it was most appropriate to fix the arbitrariness in such a way that one given meridian is to be represented 1) by a straight line and 2) along its whole length at one and the same scale. Under other circumstances I would have chosen another solution.

Now as regards \textls[120]{you}, the question\SourceUncertain{,}{.} whether it is more advantageous for you to choose I and II (namely in case you do not wish to apply both)\SourceUncertain{,}{.} depends on this,

{\leftskip=2.5em\hangindent=2.5em\hangafter=1\noindent whether you have to do \textls[120]{only with the principal triangle points} and in any case want to have longitude and latitude of all these points\SourceUncertain{.}{,}\par}

{\leftskip=2.5em\hangindent=2.5em\hangafter=1\noindent or whether you have to do only with the principal triangle points\SourceUncertain{,}{.} but only the longitudes and latitudes of a part of them are of interest, e.g. of the last ones,\par}

{\leftskip=2.5em\hangindent=2.5em\hangafter=1\noindent or whether you also have to do with a number of other points\SourceUncertain{,}{.} whose longitude and latitude are of no concern to you at all.\par}

In the first case method I alone would be advisable, and it would be foolish to apply No. II.

In the second case it will be fairly indifferent which of the two you choose, and in the third method II will have the preference the more decidedly, the greater the number of points whose longitude and latitude are of no concern to you.

The treatment of the measurements by method II is almost just as easy as if everything really lay in one plane, insofar as they do not extend all too far east or west from the fundamental[-]meridian. If the Göttingen-Altona meridian is chosen, Copenhagen does not yet lie too far to the east (about 166\,000 meters) (my westernmost ones, Bentheim etc.,
\clearpage\SourceLeaf{271}\HistoricalHead{262}{L}{MISCELLANEOUS.}
\noindent lie farther, without the computation having ceased to be convenient\SourceUncertain{)}{]}. The modifications rest on very simple formulas, which I shall gladly communicate to you shortly. Likewise the computation of the longitude a[nd] latitude of a place and of the angle which its actual meridian makes with the abscissa line, from the coordinates, as well as the computation of the actual length of a side of a triangle (which in the representation is unavoidably enlarged all the more, the farther one moves away from the base meridian), is quite easy by my methods, as soon as one has constructed the required auxiliary tables\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{which depend only on the flattening, i.e. not also on the absolute size of the terrestrial spheroid.}\endgroup{}. I have computed, and had computed, such tables for \textsc{Walbeck}'s flattening for my own use, but shall in time rework them for \textsc{Schmidt}'s most recent flattening.

Likewise a few auxiliary tables also belong to my method I, to which the foregoing applies. But I must at the same time remark that these auxiliary tables are necessary in their full extent only insofar as one regards geodetic measurements from \textls[120]{my} point of view. For I regard it as the ideal goal that the mutual position should be represented as exactly as the state of the art permits at all nowadays\SourceUncertain{,}{.} in this respect, however, with longitude and latitude, regard for the accuracy\SourceUncertain{,}{.} that can be attained by astronomical observation is a complete displacement of the point of view, and gives an entirely false standard. The astronomer is content if he can determine latitude to \(1''\), at most \SourceUncertain{\(0''5\)}{\(0\overset{\prime\prime}{,}5\)}, longitude to \(3''\)---\(5''\); his means go no further. But in the geodesist that would be barbarism. My principle is: if longitudes and latitudes are chosen for representing the positions, then these must be computed so sharply\SourceUncertain{.}{,} that from them one could in turn compute the measurements backwards at least as exactly as they were made. Thus, e.g., from the longitude and latitude \(\lambda\), \(\beta\)\SourceUncertain{;}{:} \(\lambda'\), \(\beta'\); \(\lambda''\), \(\beta''\) of three places, about as far apart from one another as the smaller sides in large triangle systems usually are, one should be able to compute backwards the angles of the triangle again at least to within half or a quarter of a second. For \textls[120]{that} purpose, however, it must be possible to compute longitudes and latitudes with certainty to at least 3 to 4 decimal places:
\clearpage\SourceLeaf{272}\HistoricalHead{263}{R}{GAUSS TO SCHUMACHER.}
\noindent at least the dignity of the theory requires\SourceUncertain{,}{.} that the means for it be available (and, where possible, can be applied with \textls[120]{ease}). My methods accomplish this\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{I.e. the \textls[120]{use} is always easy, but the genuine \textls[120]{derivation} of the formulas rests for the most part on very subtle investigations.}\endgroup; but whoever is willing to content himself with one decimal place in longitude and latitude\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{or with an accuracy not much greater than that of the methods otherwise customary.}\endgroup, will be able to dispense entirely with all or most of such auxiliary tables.

If one has the results in form II, then there is naturally no longer any question of the kind of projection of a map\SourceUncertain{;}{:} one has the data immediately, and needs only to have, say, the coordinates of a dozen intersection points of the network of longitudes and latitudes, which can easily be computed (again with auxiliary tables, if it is to be very exact). But if one has the results in form I, one will choose an arbitrary projection; in \textls[120]{general} the stereographic is to be preferred to any other\SourceUncertain{;}{:} but for a \textls[120]{small} area \textls[120]{all} projections which are homoeomerous (similar in the smallest parts) will not differ from one another at all on paper.

\begin{flushright}Ever and wholly\hspace*{7em}\\
yours\hspace*{1em}\\
C. F. G.\hspace*{1.6em}\end{flushright}

P.S. One more inquiry: a few days ago someone named \textsc{Dunker} from Hamburg was with me a[nd] referred to a recommendation which you had written to me on his behalf. I do not remember any such. What is to be made of this \textsc{Dunker}?

\bigskip\bigskip\Needspace{10\baselineskip}
\begin{center}[5.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 3 September 1830.\end{center}
\noindent\hspace*{4em}No. 383a.
\begin{center}Dearest \textsc{Schumacher}.\end{center}
I hasten to inform you that the whereabouts of my son have been discovered. He is in Nienburg. He has not sunk quite as low as you per-
\clearpage\SourceLeaf{273}\HistoricalHead{264}{L}{MISCELLANEOUS.}
\noindent haps could conclude from my letter: but his existence in Europe is forfeited, a thorough reform is possible only if, in a foreign part of the world, without the support of the hope that I will take further care of him, he is thrown solely upon his own conduct.

I am about to take him myself to Bremen, as the nearest place where I can hope for an early passage to North America for him, no matter to which place. I would perhaps have gone with him straight to Hamburg, where such opportunities are doubtless even more frequent, had I not been anxious that you might perhaps no longer be there at all, or might be under the necessity of departing soon, and without your vigorous cooperation and advice I would have been quite forsaken in Hamburg. In any case, however, I ask you, as a precaution for the case that opportunities of this kind should be all too rare in Bremen, to inquire in Hamburg about what is required. Very important to me, insofar as I had a choice, would also be the personality of the captain or of the rest of the ship's company --- but why the details! Perhaps you can put yourself in my situation and the prevailing needs. When you write to me, address it to \textsc{Olbers}.

With a torn heart\par
\noindent\hfill yours\hspace*{3em}\par
\indent 3 September 1830.\hfill G.\hspace*{1.5em}\par

\bigskip\Needspace{13\baselineskip}
\begin{center}[6.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 6 May 1836.\end{center}
\noindent\hspace*{3\parindent}No\textperiodcentered\ 533\,a.\par
From Mr. \textsc{Peters} I have received today, my dearest friend, the magnetic trial observations.

I see that these consist in this: that in each case the position was recorded six times from \(20''\) to \(20''\), then the mean was taken of all of them and regarded as the position valid for the mean of the times.

Further explanations necessary for the matter have not been added.

This procedure, however, is absolutely inadmissible.

1) Observing from \(20''\) to \(20''\) is permissible only if \textls[120]{actually}
\clearpage\SourceLeaf{274}\HistoricalHead{265}{R}{GAUSS TO SCHUMACHER.}\HistoricalFoot{XII.}{34}
\noindent\textls[120]{the period of oscillation} of the needle is \(20''\) or differs from it by only a few tenths of a second.

But M[r.] \textsc{Peters} has not communicated the period of oscillation at all.

Formerly, as I remember, it was \textls[120]{much} smaller, and it is not probable that it has increased so much. Also, on closer discussion of the obs[ervations], I find internal reasons enough for holding it to be entirely unbelievable that \(20''\) is the period of oscillation.

Recording at intervals that differ \textls[120]{considerably} from the period of oscillation, however, gives results that are utterly useless.

The \textls[120]{beginning} must be made, before anything else whatever can be done, with an at least fairly sharp determination of the period of oscillation. It goes without saying that for this purpose one must let the needle make \textls[120]{large} oscillations and observe the passages across a division mark lying near the middle of the arc. The treatment is then this: if such passages were, e.g.,

\begin{center}
\begin{tabular}{@{}l@{\quad}l@{\qquad}l@{\qquad}r@{}}
\(a\) & rising & \multicolumn{2}{l}{then\SourceUncertain{,}{.} the observation being regarded as absolutely exact,}\\[2pt]
\(b\) & falling & \(\tfrac{1}{2}\,(a+b)\) & \\[2pt]
\(a'\) & rising & \(\tfrac{1}{2}\,(b+a'\) & would proceed in arithmetic progression,\\[2pt]
\(b'\) & falling & \(\tfrac{1}{2}\,(a'+b'\) & whose difference is the\\[2pt]
\(a''\) & rising & \(\tfrac{1}{2}\,(b'+a''\) & required period of oscillation.\\[2pt]
\multicolumn{2}{c}{etc.} & \hspace*{1.5em}etc. & \\
\end{tabular}
\end{center}

\noindent From the first half dozen, however, one seeks only the approximate value\SourceUncertain{.}{,} then leaves the needle to itself, goes back to it after \(\tfrac{1}{4}\) or \(\tfrac{1}{2}\) hour, makes similar recordings, whose results one can then easily \textls[120]{connect} with the first ones, i.e. judge \textls[120]{how many} oscillations there have been in between, from which the duration of one oscillation then follows more sharply.

If \(\theta\) is the period of oscillation, or rather the nearest round number of seconds or \textls[120]{clock beats} (if one does not observe with a seconds clock), then for the term-day obs[ervations], which are to serve for determining the position
\clearpage\SourceLeaf{275}\HistoricalHead{266}{L}{MISCELLANEOUS.}
\noindent for the time \(T\), the recordings at the moments
\begin{center}
\begin{tabular}{l|c|cl}
\(T-\tfrac{5}{2}\theta\) & \multicolumn{1}{c}{} & \(\alpha\) & \\
\(T-\tfrac{3}{2}\theta\) & \multicolumn{1}{c}{are to be made,} & \(\beta\) & \\
\(T-\tfrac{1}{2}\theta\) & \multicolumn{1}{c}{} & \(\gamma\) & \\
\(T+\tfrac{1}{2}\theta\) & \raisebox{.6\baselineskip}[0pt][0pt]{which scale} & \(\delta\) & \raisebox{.6\baselineskip}[0pt][0pt]{\qquad I wish to denote.}\\
\(T+\tfrac{3}{2}\theta\) & divisions by & \(\varepsilon\) & \\
\(T+\tfrac{5}{2}\theta\) & & \(\zeta\) &
\end{tabular}
\end{center}

2) But these recordings themselves must also be treated differently. Namely, one sets
\[
\begin{array}{l@{\;=\;}l}
\tfrac{1}{2}(\alpha+\beta) & p\\
\tfrac{1}{2}(\beta+\gamma) & q\\
\tfrac{1}{2}(\gamma+\delta) & r\\
\tfrac{1}{2}(\delta+\varepsilon) & s\\
\tfrac{1}{2}(\varepsilon+\zeta) & t
\end{array}
\qquad\qquad
\begin{array}{c}
\text{and then has the final result}\\[6pt]
=\dfrac{p+q+r+s+t}{5}\,.
\end{array}
\]
\noindent The partial means \(p\), \(q\), \(r\), \(s\), \(t\) may, extraordinary cases excepted, not differ from one another by more than a few tenths\SourceUncertain{,}{.} otherwise one has observed badly.

When I treat the obs[ervations] sent in in this way, enormous differences sometimes appear, e.g. from \(10^{\mathrm{h}}\,15'\,43''\ .\ .\ .\ 10^{\mathrm{h}}\,17'\,23''\)
\[
\begin{array}{rl@{\qquad\qquad}rl}
441.0 & =\alpha & & \\
 & & 459.0 & =p\\
477.0 & =\beta & & \\
 & & 459.25 & =q\\
441.5 & =\gamma & & \\
 & & 458.15 & =r\\
474.8 & =\delta & & \\
 & & 465.05 & =s\\
455.3 & =\varepsilon & & \\
 & & 467.15 & =t\text{[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup]}\\
479.0 & =\zeta & &
\end{array}
\]
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{In the manuscript the number for \(\varepsilon\) is corrected in pencil to 435.3, that for \(s\) to 455.05 and that for \(t\) to 457.65, and in the margin\SourceUncertain{,}{.} likewise in pencil, a comprehensive bracket with the number 457.82 is written. These pencil numbers seem to come from \textsc{Schumacher}'s hand.]}\endgroup
With differences as enormous as here between \(r\) and \(t\) (unless gross writing errors have been made) one can hardly doubt\SourceUncertain{,}{.} that \(20''\) was not the right period of oscillation.
\clearpage\SourceLeaf{276}\HistoricalHead{267}{R}{GAUSS TO SCHUMACHER.}\HistoricalFoot{}{34*}
See how the nearly simultaneous observations for the moment in quest[ion] agree here. I say \textls[120]{nearly} simultaneous observations, insofar as the \textls[120]{correction} of the clock [was] \(-\,1'\,27''\,96\ .\ .\ .\ 1'\,21''\,32\), which I understand to mean that the clock showed too little.

\begin{center}Göttingen for \(10^{\mathrm{h}}\,18\).\end{center}
\[
\left.\begin{aligned}
p&=651.50\\
q&=651.35\\
r&=651.15\\
s&=651.25\\
t&=651.25
\end{aligned}\right\}\ \text{mean }651.30
\]

To have a copy made of all the results here would be quite unnecessary this time\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{I nevertheless enclose the copy of the extract just received from Dr. \textsc{Goldschmidt}.}\endgroup, since the obs[ervations] there, if a wrong period of oscillation underlies them, must be regarded as nonexistent\SourceUncertain{,}{.} since nothing at all can be concluded from them.

Finally, care must also be taken that the needle does not make such very large oscillations as in the example cited. 36 scale divisions is \textls[120]{far} above what is permitted. If larger oscillations get into the needle through accidents, it must first be calmed with an auxiliary bar. This, however, is certainly an art that must be learned and cannot be set out in a short letter. For it I always need a couple of hours in my oral lectures.\hfill Ever yours\hspace*{4em}

Göttingen, 6 May 1836.\hfill C. F. \textsc{Gauss}.

\begin{center}In extreme haste.\end{center}

\bigskip\bigskip
\begin{center}[7.]\end{center}
\begin{center}\textsc{Schumacher} to \textsc{Gauss}.\quad Altona, 22 September 1836.\end{center}

\hspace*{2\parindent}On No. 564, {\small [Briefwechsel, Volume III, S. 123, postscript.]}

\{\textsc{Rümcker} has just sent me a nice problem which I did not know. Is it already known elsewhere?
\clearpage\SourceLeaf{277}\HistoricalHead{268}{L}{MISCELLANEOUS.}
An ellipse and, in its plane, a point outside it are given. To draw tangents to the ellipse from the point without using a compass

\noindent\begin{minipage}[c]{0.39\textwidth}\centering
\begin{tikzpicture}[x=0.0085cm,y=-0.0085cm,line width=0.6pt,font=\sffamily\small]
\draw (309,708) ellipse [x radius=269,y radius=153];
\draw (78,910)--(300,370)--(205,950);
\draw (300,370)--(440,940);
\draw (300,370)--(553,885);
\draw (220,567)--(220,857);
\draw (119,815)--(269,560);
\draw (345,555)--(515,808);
\draw (396,565)--(415,840);
\draw (22,648)--(598,633);
\node at (328,362) {A};
\node at (203,545) {b};
\node at (283,538) {c};
\node at (320,535) {d};
\node at (405,540) {e};
\node at (40,623) {F};
\node at (568,603) {G};
\node at (210,686) {f};
\node at (413,684) {g};
\node at (96,826) {b'};
\node at (537,810) {e'};
\node at (233,880) {c'};
\node at (401,873) {d'};
\node at (100,915) {B};
\node at (226,940) {C};
\node at (458,920) {D};
\node at (563,868) {E};
\end{tikzpicture}
\end{minipage}\hfill\begin{minipage}[c]{0.58\textwidth}
\noindent Let \(A\) be the point; draw 4 arbitrary lines cutting the ellipse through the point \(A\)
\begin{center}\(AB\), \(AC\), \(AD\), \(AE\),\end{center}
\noindent then join the points \(b\,c'-b'c-d\,e'-d'e\) by lines, which intersect in \(f\), \(g\). A line drawn through \(f\), \(g\) cuts the ellipse in the sought points of contact \(F\), \(G\). I should like to believe that it is his own; for he has obviously drawn one line too many and can manage with 3 lines through \(A\) that cut the ellipse.\}
\end{minipage}

\bigskip\Needspace{13\baselineskip}
\begin{center}[8.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen 28 September 1836.\end{center}
\indent\qquad No.\ 564\,a.

For communicating the nice theorem of \textsc{Rümcker} I thank you most humbly; I do not remember having read it anywhere else.

You rightly remark that \textsc{R[ümcker]} draws too many lines, and that instead of with 4 lines one manages with three.

\noindent\begin{minipage}[c]{0.38\textwidth}\centering
\begin{tikzpicture}[x=0.0085cm,y=-0.0085cm,line width=0.6pt,font=\sffamily\small]
\draw[rotate around={-22:(465,250)}] (465,250) ellipse [x radius=135,y radius=70];
\draw (350,80)--(402,337);
\draw (350,80)--(518,315);
\draw (65,400)--(430,195);
\draw (65,400)--(518,315);
\draw (381,223)--(518,315);
\draw (430,195)--(402,337);
\draw[dashed] (65,400)--(590,175);
\node at (355,50) {P};
\node at (50,425) {p};
\node at (353,205) {A};
\node at (437,168) {B};
\node at (402,365) {a};
\node at (540,340) {b};
\node at (433,285) {Q};
\node at (338,283) {o};
\node at (600,155) {O};
\end{tikzpicture}
\end{minipage}\hfill\begin{minipage}[c]{0.6\textwidth}
\indent I further remark on this that even that is still too many, and that one manages with two. If these are \(PAa\) and \(PBb\), further \(p\) the intersection of \(AB\) and \(ab\), \(Q\) the intersection of \(Ab\) and \(Ba\), then \(o\), \(O\) (the intersections of the ellipse with \(PQ\)) are the sought points.

\indent\qquad With cordial greetings
\end{minipage}

\noindent\hspace*{\parindent}Göttingen 28 September 1836.\hfill G.\hspace*{2em}
\clearpage\SourceLeaf{278}\HistoricalHead{269}{R}{SCHUMACHER TO GAUSS.}
\begin{center}[9.]\end{center}
\begin{center}\textsc{Schumacher} to \textsc{Gauss}.\quad Altona, 5 January 1838.\end{center}
\indent On No. 603, {\small [Briefwechsel, Volume III, S. 191, to be inserted at the beginning\SourceUncertain{],}{]:}}

\{When your last letter arrived, my dearest friend, I was just about to send a letter to Mr. v. \textsc{Humboldt}, with whom I am now in correspondence about an unpleasant dispute, but after more mature consideration I cancelled the letter and wrote it anew. This has delayed my answer to you. The dispute concerns \textsc{Bessel} and \textsc{Encke}. For some time the latter has changed his conduct toward the former in a striking manner. You know that he owes his appointment in Berlin mainly to \textsc{Bessel}. He owes him still more, for at my last visit but one to Berlin I was myself present at a conversation in which \textsc{Bessel} most vehemently opposed the plan of that time to appoint \textsc{Argelander} at the Berlin observatory jointly with \textsc{Encke} (the one for obs[ervations], the other for computations) and insisted that \textsc{Encke} must have the directorship \textls[120]{alone}. Notwithstanding this, \textsc{Encke} asserts that \textsc{Bessel} wanted to place \textsc{Argelander} at the Berlin observatory, that he wanted to suppress him (\textsc{Encke}), that he treated him with superiority, etc. Since you know \textsc{Bessel}, you will easily see that \textsc{Encke} is mistaken. Superiority is indeed on \textsc{Bessel}'s side, but the craving to make it felt \textsc{Bessel} certainly does not have. The real reason may well lie in the fact that \textsc{Bessel} does not acknowledge the \textls[120]{necessity} of a fluid in cosmic space (Mr. v. \textsc{Humboldt} very aptly calls this fluid \textsc{Encke}'s life-fluid and believes he can explain the phenomena from other causes as well, roughly as you once told me that \textsc{Dango}'s comet obs[ervations] could be defended against \textsc{Encke}'s assertion that he had made a mistake in the characteristic of a logarithm[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Cf. above Nr. 37, S. 172ff.]}\endgroup]. Until now the expressions of this ill-feeling remained only in private letters and private communications, but now \textsc{Encke} has publicly attacked \textsc{Bessel} in the Jahrbuch for 1839[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Astronomisches Jahrbuch für 1839, Berlin 1837, S. 269.]}\endgroup], and asserts that an explanation communicated to him by \textsc{Bessel} of the lack of firmness of the \textsc{Repsold} transit instruments (this lack of firmness lay not in
\clearpage\SourceLeaf{279}\HistoricalHead{270}{L}{VARIA.}
\noindent the instrument, but in the way in which \textsc{Bessel} set it up, and disappeared when he changed his earlier procedure) seemed to him to contain \textls[120]{an internal contradiction}, without at the same time making \textsc{Bessel}'s explanation known together with the accusation. \textsc{Bessel} could not remain silent in the face of such an imputation and has sent me an article for the astron[omischen] Nachrichten which contains that explanation and has a few closing words for \textsc{Encke} that are not exactly obliging.

Mr. v. \textsc{Humboldt} and I have taken every pains to move \textsc{Encke} to a declaration that he had been mistaken, but so far, and probably for ever, without success, although it seems that he sees that there was no contradiction in \textsc{B[essel]}'s explanation, and so \textsc{Bessel}'s article will probably be printed[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{F. W. \textsc{Bessel}, \textit{Eine Bemerkung über die Aufstellungsart beweglicher Instrumente,} Astronomische Nachrichten Bd. 15, 1838, Nr. 344, column 121---126.]}\endgroup]. That is the subject of my present correspondence with Mr. v. \textsc{Humboldt}. He writes to me that he spent hours taking pains with \textsc{Encke}, but\par
\noindent\hspace*{\parindent}»the reasoned\SourceUncertain{,}{.} half-philosophical rancor is the most unconquerable«.\}

\bigskip\Needspace{8\baselineskip}
\begin{center}[10.]\end{center}
\begin{center}\textsc{Schumacher} to \textsc{Gauss}.\quad Altona, 8 January 1838.\end{center}
\noindent\hspace*{3\parindent}To Nr. 605, {\small [Correspondence, Volume III, S. 195, to be inserted before the last paragraph:]}\par
\indent\{.\ .\ .\ .\ \textsc{Bessel}'s letter contains yet another point, on which I ask you for a confidential answer. In my previous letter I wrote to you of the tension between him and \textsc{Encke}. He informs me in this one that he has proofs that \textsc{Encke} used garbled remarks from his earlier conversations with him in order to make enemies for him in Berlin, and he also believes that he did the same with you, especially with regard to your magnetic arrangements, to which at first, because he knew them too little, he had not attached the importance they deserved. Everything, moreover, that he might have said about them at that time had naturally been only of such a kind that he could have said it \textls[120]{in its context} in your presence, but it was very easily possible that individual remarks, torn from
\clearpage\SourceLeaf{280}\HistoricalHead{271}{R}{SCHUMACHER TO GAUSS.}
\noindent their context, seem to take on an entirely different character. Now I suspect that \textsc{Bessel}, provoked by some Berlin correspondent, is mistaken and is doing \textsc{Encke} an injustice, and it is precisely in the case that my suspicion is correct that I ask you to confirm my view. I shall then be in a position to assure \textsc{Bessel} that \textsc{Encke} is innocent, and so to remove at least \textls[120]{one} stumbling block. If on the other hand \textsc{Bessel} is right, I neither expect that you should communicate to me remarks made to you in confidence, nor would such a communication be of any use to me, since I, far from stoking the fire, wish for nothing more than to be able to put it out.\}

\bigskip\Needspace{13\baselineskip}
\begin{center}[11.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 15 January 1838.\end{center}
\indent To Nr. 608, {\small [Correspondence, Volume III, S. 198, to be inserted before the penultimate paragraph.]}\par
\indent If I am not in error, then for many years not even B[\textsc{essel}]'s name has occurred in E[\textsc{ncke}]'s letters to me; at least I can say with certainty that he has never mentioned private conversations to me, still less distorted them, of which he is certainly quite incapable. I am surprised that B[\textsc{essel}] lends his ear to such gossip.

\bigskip\Needspace{13\baselineskip}
\begin{center}[12.]\end{center}
\begin{center}\textsc{Schumacher} to \textsc{Gauss}.\quad Altona, 28 March 1838.\end{center}
\indent Nr. 609a.\par
\indent \{I have to ask you, my dearest friend, for your decision, to which the matter has been submitted.

The unfortunate dispute between \textsc{Encke} and \textsc{Bessel} almost set me at odds with the latter, although no one has taken more pains than I to prevent at least its public outbreak. \textsc{Bessel} thinks I ought not to have accepted \textsc{Encke}'s article[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{J. F. \textsc{Encke}, \textit{Über einige Äusserungen von Bessel} etc., Astronomische Nachrichten, Bd. 15, 1838, Nr. 346, column 173---178.]}\endgroup] at all. \textsc{Encke} had attacked \textls[120]{him} (in the Berl[iner] Jahrbuch), not \textls[120]{he} \textsc{Encke}. He had defended himself against the at-
\clearpage\SourceLeaf{281}\HistoricalHead{272}{L}{VARIA.}
\noindent tack, and with that I ought to have regarded the matter as closed and rejected \textsc{Encke}'s further statements. I answered him that I regard it as the simplest demand of justice to grant to the one against whom something has been said in my journal (and that had happened against \textsc{Encke} on the part of \textsc{Bessel}) a place for reply in \textls[120]{the same} journal as well, and that in this respect it made no difference who had started the dispute. Moreover, as editor I would gladly have made a number of changes in \textsc{Encke}'s article, whose wording I by no means approve, had \textsc{Encke} not expressly and urgently demanded that it be printed unaltered. My reasons have, to be sure, not convinced him that \textsc{Encke}'s article ought to have been printed at all, but they have nevertheless achieved this much, that he does not hold it against me\SourceUncertain{,}{.} that in the printing I followed \textls[120]{my} conviction.

If this point of difference may thus be regarded as settled, there still remains another, on which we are still of different opinions. \textsc{Bessel} believes that he cannot reconcile it with his honor to insert his works again in future in a journal in which precisely »base attacks have been made on his honor«. I answered him that I would indeed see reason for such a resolution if the editor had taken part directly or indirectly in these attacks, but not if, instead of doing so, he had done everything in his power to prevent the attack (\textsc{Humboldt} was even requested by me to do so, but tried in vain), and had merely not refused the insertion because he regarded it as an indispensable duty to allow it. One can, to be sure, object that the public does not know these circumstances and that \textsc{Bessel}'s honor therefore requires him to consider the matter not as it is\SourceUncertain{,}{.} but as it is generally taken; yet this objection too does not seem tenable to me. We have therefore agreed to leave the matter to the decision of yourself and \textsc{Olbers}, which I ask of you, now that I have given you the exposition as faithfully and impartially as I can. If your answer were so framed that I could send it to \textsc{Bessel} in the original, it would be all the more welcome to me. I must also confess that \textsc{Bessel} sees a sacrifice in his withdrawal, because he is thereby deprived of the means of making his works known, and that I regarded this de-
\clearpage\SourceLeaf{282}\HistoricalHead{273}{R}{GAUSS TO SCHUMACHER.}\HistoricalFoot{XII.}{35}
\noindent cision as a loss which the astronomischen Nachrichten suffer, and am of the opinion that he still has means enough to bring his works into the world.

\textsc{Hansen} was prevented by the schedule of the stagecoaches from coming to Göttingen, and has sent you the answer of \textsc{Kessels} by post\SourceUncertain{,}{.} which in fact was not worth the trouble. It is nothing but a joke, which one might perhaps pass on when the occasion arises, but which does not merit being sent on its own. The newspapers say that \textsc{Ewald} has been appointed in Tübingen; but I am so accustomed to reading nothing but untruths in them\SourceUncertain{,}{.} that this time too I have paid no particular attention to it.

\begin{flushright}Wholeheartedly yours\hspace*{6em}\end{flushright}
\noindent\hspace*{\parindent}Altona 1838, March 28.\hfill\textsc{Schumacher}.\SourceUncertain{]}{\textbar}

\bigskip\Needspace{13\baselineskip}
\begin{center}[13.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen 30 March 1838.\end{center}
\noindent\hspace*{4em}No. 609b.

I cannot, my dearest friend, write you a letter on the matter in question that could be shown to B[\textsc{essel}]. In my name you may merely inform him that, at a moment when questions of life of such importance for me myself, questions of life perhaps in the literal sense, are at stake, I unfortunately feel all too far removed from the calm state of mind needed to take on the office of arbiter, but that I wish nothing more heartily than that he may not withdraw from the rest of us the accustomed communication of his ever welcome works.

To you yourself, however, though of course only in the strictest confidence, I will not hesitate to communicate my view.

First I must confess that at the time I read the lines in \textsc{En[c]ke}'s Jahrbuch 1839[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{See the footnote **) on S. 269.]}\endgroup], which \textsc{Bessel} regards as an attack, without thinking \textls[120]{the least} ill of them. I had purely and entirely forgotten them when I was later led back to them by your letters, which mentioned \textsc{Bessel}'s sensitivity about them. But even then I have
\clearpage\SourceLeaf{283}\HistoricalHead{274}{L}{MISCELLANEOUS.}
\noindent found absolutely nothing offensive in them, but only something unsuitable \textls[120]{insofar} as it could be of no \textls[120]{interest} to anyone to read. that \textsc{Bessel} had asserted something in a letter to \textsc{E[ncke]} in which \textsc{E[ncke]} found an internal contradiction, and about which the particulars were not known. The proper course of the matter at that time would therefore have been for \textsc{B[essel]}, quite \textls[120]{calmly and without any personal barbs}, to have treated solely the question itself and to have left it to the astronomers to judge on whose side the right lay. But \textsc{B[essel]} did \textls[120]{not} do that; rather, at the end of his article[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{See the footnote *) on S. 270.]}\endgroup{} he spoke in a \textls[120]{tone} which he has perhaps \textls[120]{grown accustomed} to in his dealings with his subordinates, and whose impropriety toward a man like \textsc{En[c]ke} he does not sufficiently feel, but which I would not permit myself toward anyone, even one who stood far below \textsc{En[c]ke}. I wish you had firmly refused to accept that article \textls[120]{in this form}; but once that had happened, in my opinion you did \textls[120]{only} what was your duty in also accepting \textsc{En[c]ke}'s reply[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{See the footnote *) on S. 271.]}\endgroup]. If you will not take amiss the frank expression of my opinion, I add that \textls[120]{if} you were now to accept a new article by \textsc{B[essel]} in this deplorable affair, you will not \textls[120]{be entitled} to refuse \textsc{E[ncke]} the last word either.

Two further things I wish to remark in this connection

1) \textsc{En[c]ke} has to this hour not written me a single line concerning this matter; indeed, earlier too his letters contain not a single line from which I could even have suspected that he stood in any other than the most friendly relation to \textsc{B[essel]}.

2) The remarks of \textsc{E[ncke]} about the adulation so frequent nowadays are written straight from my own heart. Of course I do not say this with reference to \textsc{Repsold}, whom, from everything I know of him, I consider a quite excellent artist (even if I would not particularly approve of the very arrangement on the foot plates of the transit instrument which has given rise to the present dispute) --- but chiefly with reference to \textls[120]{literary} adulation. It seems to me that \textsc{B[essel]} is by no means to be acquitted of it. \textbf{Between ourselves}, for example, the work of \textsc{Argelander}
\clearpage\SourceLeaf{284}\HistoricalHead{275}{R}{SCHUMACHER TO GAUSS.}\HistoricalFoot{}{35*}
\noindent on the proper mot[ion] of the stars seems to me to have been done with inexcusable carelessness. You perhaps know that I myself made many a calculation on this subject as long as 16 years ago, to which I have now, prompted precisely by \textsc{Argelander}'s book\,[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{Fr. Argelander}, \textit{Über die eigene Bewegung des Sonnensystems, hergeleitet aus den eigenen Bewegungen der Sterne}, Mémoires présentés à l'Académie de St. Pétersbourg par divers savants, St. Petersburg 1837, 45\,p. Cf. the letter of \textsc{Gauss} to \textsc{Argelander} of 16 February 1838, Werke XI,\,1, S. 433---437 and the associated remark by O. \textsc{Birck}, ibid., S. 501.]}\endgroup]\SourceUncertain{,}{.} returned. On this occasion I find that the table on S. 33---38 teems with computational errors. On request an extract is at your service for any examination of your own you may wish. Since, however, A[\textsc{rgelander}] himself, as regards the unseemly adulation which \textsc{Struve} and \textsc{Bessel} have poured out over him\SourceUncertain{,}{.} is entirely innocent, I shall, if I soon make my own work known, certainly not make him pay for it, but shall touch on the matter in the most considerate way.

The news about E[\textsc{wald}] is, to be sure, \textls[120]{as yet} not literally true; but unless a Deus ex machina intervenes\SourceUncertain{,}{.} I have little or no hope left of keeping my d[aughter] here. If I then also lose my beloved W[\textsc{eber}] --- to keep whom, the circumstances have again become more complicated a[nd] more difficult than ever, --- then I face a most dismal future here.

\begin{flushright}Ever yours\qquad\qquad\end{flushright}
\noindent\hspace*{4\parindent}Göttingen, 30 March 1838.\hfill C. F. G.\qquad\par

\bigskip\bigskip\Needspace{8\baselineskip}
\begin{center}[14.]\end{center}
\begin{center}\textsc{Schumacher} to \textsc{Gauss}.\quad Altona, 5 April 1838.\end{center}
\noindent\hspace*{4\parindent}No. 609\,c.

\{I thank you, my dearest friend, for your last letter, from which I shall communicate to \textsc{Bessel} what concerns the matter. Since in it you occupy yourself merely with the point of view from which a reader of the astron[omischen] Nachrichten would regard the absence of \textsc{Bessel}'s articles,
\clearpage\SourceLeaf{285}\HistoricalHead{276}{L}{MISCELLANEOUS.}
\begin{quote}
\noindent (“but that I wish nothing more heartily than that he may not withdraw from \textls[120]{the rest of us} the accustomed communication of his ever welcome works”)
\end{quote}
\noindent he will probably conclude from it that you had deliberately not touched upon the point whether it was compatible with his honor still to supply his contributions, — and this is the real point at issue, — because you yourself doubted it. He can of course tell himself that you cannot possibly heartily wish for something by which he would be disgraced; but I do not know whether he may not explain away this objection too by some subtlety. As for me, I will calmly await the outcome. I can do nothing further than tell him my opinion openly, as is fitting toward a friend, namely that I do not consider his honor in the least compromised by it, and then calmly await the outcome. His letters, moreover, have for some time been written with such morbid irritability\SourceUncertain{,}{.} that I seriously fear for his health. How matters stand with it I shall soon be able to judge from my own observation. He is already in Berlin, and I leave for there on the 14th (unfortunately I cannot do so earlier), in order to carry out with him the final operations for the adjustment of our foot measure. If I can finish everything within 14 days, I would very gladly return by way of Göttingen. But if I must stay longer in Berlin, I see no possibility\SourceUncertain{,}{.} of carrying out my wish. For I am supposed to go to Kopenhagen before the King's journey to Jütland (beginning of June) and present to him there all sorts of things concerning the measurements and the system of measures, and receive his decisions.

If you knew the whole connection of the matter between \textsc{Encke} and \textsc{Bessel}, you would probably not find the end of his article as inexplicable as you do now; but this exposition is too lengthy for a letter, and, if it otherwise interests you, I must reserve it until the time when I have the pleasure of seeing you; only as concerns myself do I permit myself a few remarks.

\textsc{Bessel}'s reply at first had an even more vehement ending than the one that is printed. I persuaded him to change it. Thus, after some correspondence, the printed one came about. When I saw no further prospect here of changing anything, I asked \textsc{Bessel} to suppress everything if \textsc{Encke} would declare in a few
\clearpage\SourceLeaf{286}\HistoricalHead{277}{R}{SCHUMACHER TO GAUSS.}
\noindent words that he had been mistaken when he earlier believed he saw an internal contradiction in \textsc{Bessel}'s declaration. Now, at my request, \textsc{Humboldt} turned to \textsc{Encke} and did his utmost to move him to a declaration which would have suppressed the public outbreak of the dispute, and which he could have given without hesitation, since, whether \textsc{Bessel}'s declaration be correct or incorrect, there is \textls[120]{no internal contradiction} in it itself. I hold that everyone, where he has been mistaken, should also have the courage to say so.

\textsc{Encke}, however, refused everything; on the contrary, he said, after \textsc{Humboldt}'s letter he wished that \textsc{Bessel}'s answer be printed. What \textsc{Bessel} said was all the same to him etc. etc.

You see, my dearest friend, that after all my efforts to suppress the scandal had been in vain, I could do nothing but permit what it was not in my power to prevent. \textsc{Bessel}'s second answer you will find in the next number[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{See Astronomische Nachrichten Bd. 15, 1838, Nr. 349, columns 231, 232.]}\endgroup]. Over this one I have again corresponded, in order to give it a calmer wording, and this time with more success. It seems to me that \textsc{Encke} has nothing to reply to it, and in this conviction I have asked him, should he nevertheless wish to say something, to do so in his Yearbook. \textsc{Bessel} says in it nothing more than this: \textsc{Encke} considered it his (\textsc{Bessel}'s) duty to explain himself about his work; he therefore hereby declared that he considered the Berlin pendulum obs[ervations] one of his best works. He himself, however, considered it his duty to answer no further attacks of the Professor. I believe you will agree with me if I thereby regard the matter as closed as far as the Astronomische Nachrichten are concerned. Moreover, according to the original wording this would have turned out quite differently. In the original it read »\textls[120]{of the worthy Professor}«.

Should you, my dearest friend, write to me in Berlin, I ask you to do so under cover of Privy Councilor W. \textsc{Beer}, Heilige Geiststrasse. I do not yet quite know where I shall lodge.

\begin{flushright}Wholeheartedly yours\hspace*{6em}\end{flushright}
\noindent\hspace*{\parindent}Altona 1838, April 5.\hfill\textsc{Schumacher}.\SourceUncertain{]}{\}}
\clearpage\SourceLeaf{287}\HistoricalHead{278}{L}{VARIA.}
\begin{center}[15.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen 18 April 1838.\end{center}
\noindent\hspace*{2\parindent}To Nr. 611, {\small [Correspondence, Volume III, S. 200, to be inserted after the first paragraph:]}\par
\indent I should like to ask you, in confidence, for a favor. I do not know whether you otherwise already know Prof[essor \textsc{Heinrich Wilhelm}] \textsc{Dove} there. But in any case it will not be difficult for you to find out, partly what concerns his personality, partly whether he has an eye on \textsc{Weber}'s position here or would possibly accept it, or whether he would perhaps enter into a negotiation at bottom only in order thereby to secure advantages for himself in Berlin itself. I must, however, expressly add that any sounding-out on your part in this respect must not have any appearance of intent, still less must you let it be noticed that \textls[120]{I} prompted you to it. Indeed I would not put the request to you at all if I were not convinced that you will fulfill the last-named parts of it to the letter, and thus naturally also not go further in any inquiries you may make than is compatible with that. At the same time, however, I must add \textls[120]{this} request, that for the present you draw \textls[120]{no conclusions whatever} from this, since those which might seem most obvious to you might perhaps be entirely wrong.

It would probably be less easy for you to bring me quite similar information with regard to Professor [\textsc{Ludwig Friedrich}] \textsc{Kämtz} in Halle as well. I mention it, however, since you may perhaps by chance find some opportunity for it in B[erlin]. Incidentally, this wish is subject to exactly the same restrictions as the first.

The more detailed explanations of this, which are not well suited to the present letter, I reserve for oral communication.

\bigskip
\begin{center}[16.]\end{center}
\begin{center}\textsc{Schumacher} to \textsc{Gauss}.\quad Altona, 25 August 1838.\end{center}
\noindent\hspace*{2\parindent}Nr. 613a.\par
\indent\{I must, my dearest friend, return once more to an old matter. Last year it was settled with \textsc{Cotta} that for the
\clearpage\SourceLeaf{288}\HistoricalHead{279}{R}{GAUSS TO SCHUMACHER.}
\noindent articles in the Yearbook from 1838 on he pays an honorarium of 10 thalers per sheet. In this connection he has now asked me to inquire of you, or rather to request, whether you would not permit him to pay you this honorarium also for your article in the Yearbook of 1836 [\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textbf{\textit{Erdmagnetismus und Magnetometer}}, Jahrbuch für 1836 edited by \textsc{Schumacher}, Stuttgart and Tübingen 1836; Werke V, S. 315—344.]}\endgroup], which, as is well known, is the first of all the articles printed in the Yearbooks, and not merely in chronological order. Since you would accept no compensation from me, or more correctly no token of the wish to be able to give compensation, this might seem to speak against \textsc{Cotta}'s request; but I hope that you will not disturb a bookseller whose conscience is stirring in his good intentions right from the outset by a refusal.

Is there no hope at all that you will for once visit your old friend, who has now already been with you several times? Would it not be possible in particular that you use the autumn vacation for it, and that the two of us make an excursion to Bremen on 11 October, perhaps to celebrate the last birthday of our excellent \textsc{Olbers} with him?

\begin{flushright}Yours\hspace*{4em}\end{flushright}
\noindent\hspace*{\parindent}Altona 1838, August 25.\hfill\textsc{Schumacher}.\SourceUncertain{]}{\}}

\bigskip\Needspace{13\baselineskip}
\begin{center}[17.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 28 August 1838.\end{center}
\noindent\hspace*{3\parindent}Nr. 613b.

Your kind invitation to visit you, my dearest friend, I cannot accept during the coming vacation, since during this time my daughter from Tübingen will give me the pleasure of a visit.

I had undertaken the working out of the article in your Yearbook, as you know, only as a favor to you. As an answer to Mr. \textsc{Cotta} it will probably be most appropriate if you reply to him that you do not believe you can offer me the honorarium in question.

\begin{flushright}Ever yours\hspace*{2em}\end{flushright}
\noindent\hspace*{\parindent}Göttingen 28 August 1838.\hfill C. F. \textsc{Gauss}.
\clearpage\SourceLeaf{289}\HistoricalHead{280}{L}{VARIA.}
\begin{center}[18.]\end{center}
\begin{center}\textsc{Schumacher} to \textsc{Gauss}.\quad Altona, 2 September 1838.\end{center}
\indent To Nr. 614, {\small [Correspondence, Volume III, S. 203, to be inserted at the beginning:]}\par
\{Your last letter, my dearest friend, is so short that I almost fear you have taken it amiss of your old and faithful friend that he merely passed on \textsc{Cotta}'s offer to you. I certainly would not have done so had I been able to foresee this result. The fact that a bookseller offers an honorarium where he is not obliged to do so seemed to me after all to deserve mention. I know very well that what was offered cannot as such be regarded as even a rough approximation, but I hoped you would look only at the conditions of the problem as they have once been fixed. In any case I heartily beg your forgiveness if I have, certainly not intentionally, caused you a vexatious moment, and I add the further request that you allow me to write to \textsc{Cotta}, who surely had no bad intention either\SourceUncertain{,}{.} nothing more than that you had written the article only for your friend and could not accept his offer.

My request regarding your visit I withdraw at once, if you are expecting your daughter\SourceUncertain{,}{.} but I reserve the right to be allowed to come back to it.

\bigskip\bigskip
\begin{center}[19.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 7 March 1839.\end{center}
\indent Nr. 630 a.\par
Your commission, my dearest friend, to Dr. \textsc{Peters} I cannot carry out. I am surprised that last summer, when he returned from Flensburg to Göttingen, he did not inform you of the engagement he had entered into with Mr. \textsc{Sartorius}. They departed (if I remember rightly, in September of last year) for Italy. Where they are at this moment I cannot say; in December of l[ast] year Mr. \textsc{Sartorius} wrote to me from Catania. Since then, to my knowledge, no other letters from him have arrived here either.
\clearpage\SourceLeaf{290}\HistoricalHead{281}{R}{GAUSS TO SCHUMACHER.}\HistoricalFoot{XII.}{36}
You do not mention my last letter and the request contained in it; I hope it has reached you safely.

\begin{flushright}Ever yours\hspace*{4em}\end{flushright}
\noindent\hspace*{\parindent}Göttingen 7 March 1839.\hfill C. F. \textsc{Gauss}.

\bigskip\Needspace{13\baselineskip}
\begin{center}[20.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 13 April 1840.\end{center}
\noindent\hspace*{\parindent}Nr. 691\,a.

It is with much regret that I have gathered from your last letter, my dearest friend\SourceUncertain{,}{.} that the earlier promise that Mr. \textsc{Repsold} would deliver the inclinatorium before the end of June\SourceUncertain{,}{.} has been withdrawn. I have already indicated to you earlier the only admissible point of view\SourceUncertain{,}{.} namely that in the current fiscal year I could spend an extraordinary sum on acquisitions; it cannot be explained more fully in a letter that I can only make use of this, but, without putting myself in a false position, cannot \textls[120]{request} any modifications whatsoever. The most I could take upon myself would be to delay the submission of my accounts by \SourceUncertain{1}{4} weeks. If therefore Mr. \textsc{Repsold} could promise with certainty, or with a probability bordering on it, to deliver the inclinatorium by then, I would gladly stand by the order. In the opposite case I would indeed be very glad to see Mr. \textsc{Repsold} undertake an inclinatorium, but it could not be regarded as \textls[120]{definitely ordered for me}\SourceUncertain{,}{.} because later I shall not have definite funds at my disposal with certainty. In any case, however, even in the first case I would have to have a declaration, since otherwise, so as not to leave the opportunity \textls[120]{entirely} unused, I would soon have to think of one or another other acquisition.

Among the instruments sent by \textsc{Boguslawsky} there was presumably also a so-called vertical force magnetometer. Have you perhaps examined it more closely, and could you not give me a more detailed description? Already 3 months ago, in a letter that passed through your hands, I had asked \textsc{Sabine} for such a description and for an account of the performance that previous experience has shown, but up to now I have received no answer.
\clearpage\SourceLeaf{291}\HistoricalHead{282}{L}{MISCELLANEA.}
I shall be very grateful to you for the porcelain tablets, if you do not need them yourself at all. Larger ones than the one I already have are quite welcome to me. It seems to me, by the way, as though, after I have written the latter full perhaps a dozen times, wiping it clean were becoming ever more difficult, and as though I had to rub ever harder than at first. Might the graphite perhaps, with longer use, so to speak eat itself in more deeply? Or is it due to the sponge with which I rub it off? although I carefully wash it out again each time. \textls[120]{With} suitably hard rubbing, however, I do still bring back the original whiteness completely.

I do not wish to reject Mr. \textsc{Struve}'s request outright, but in any case I must be granted time. At this time I am living in great distress because of the illness of my daughter, who has already been bedridden for some weeks, and for this and for various other reasons I am at present not disposed to sit for a painter. Professor \textsc{Osterley} here is considered one of the most distinguished painters of our time, and probably also occupies himself with portrait painting. According to some reports he also catches a likeness \textls[120]{well} --- according to others not always. I myself have seen no portraits by him. Presumably he charges very high prices, which I shall inquire about on occasion. His historical pieces are always paid for with hundreds of louis d'or. Is a frame also wanted, and what kind?\hfill Ever yours\hspace*{3em}\par
\indent Göttingen, 13 April 1840.\hfill C. F. \textsc{Gauss}.\hspace*{1em}

\bigskip
P.\,S. Through the working up of the trigonometric measurements which \textsc{Müller} made last year in the Bremen territory, and with which I am now occupied, I have been able to determine the positions of the first 5 points of the Hamburg telegraph line (1. near Cuxhafen, lighthouse; 2. Otterndorf; 3. Fahlberg N.\,E. of the Wingst; 4. Bülteberg-Johannisberg-Loomühlen; 5. east., not far from Stade, on or near the Schwarzenberg). No. 6, which presumably lies not far from Wedel, has been intersected only from one side, from Stade. If you perhaps possess intersections from the right bank of the Elbe for this 6\,th telegraph, I ask you to communicate them.
\clearpage\SourceLeaf{292}\HistoricalHead{283}{R}{GAUSS TO SCHUMACHER.}\HistoricalFoot{}{36*}
\begin{center}[21.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 20 June 1840.\end{center}
No. 697\,a.

Herewith, my dearest friend, I send you back \textsc{Clausen}'s paper. I have read it with pleasure, even though, as to its \textls[120]{essential} content, it is only an analytic dressing of that principle which I indicated in \textls[120]{geometric} form in the last (24th) article of my paper of 1799, just as I also remarked there (end of the 23rd art.) that its nerve properly coincides with \textsc{d'Alembert}'s principle. Meanwhile, the turn that Mr. \textsc{Clausen} has given it doubtless makes it fully worthy of inclusion in the A[stronomischen] N[achrichten]. The execution, however, is not entirely satisfactory and sufficient for the ancient rigor, since from the mere fact that a quantity [is] continually changing in one and the same sense, e.g., as with \textsc{Clausen}, a real negative one which can always decrease still further (absolutely), it is not yet evident that it can actually reach every value lying on the way, thus in \textsc{Clausen}'s case reach the value 0. I noted this circumstance myself in the last lines of that paper, as well as at the same time that it can indeed be removed; but precisely because this cannot be done in the \textls[120]{spirit of the ancient rigor} without some laboriousness, I later did not carry out this procedure myself[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Up to this point the letter has already been printed in Werke X, 1, S. 108.]}\endgroup]. Very nice is what you mention in your letter about the fraction of the \textsc{Bernoulli} numbers; do by all means include this article (with proper justification, of course).

In accordance with your advice I have instructed \textsc{Robinson} to address the inclinatorium to Mr. \textsc{Repsold}, and I therefore ask you to request him in my name kindly to take care of the rest.

Considering the most expedient way of using the inclination observations has led me to some wishes which will presumably \textls[120]{not} be fulfilled in \textsc{Robinson}'s instrument; but I would be glad if Mr. \textsc{Repsold} took them into account in his, if there is still time.

First, I wish that the graduation numbers run continuously from 0 to \(360^0\) and \textls[120]{not} twice, forward and backward, from 0 to \(90^0\), as is presumably
\clearpage\SourceLeaf{293}\HistoricalHead{284}{L}{MISCELLANEA.}
\noindent otherwise customary with all inclinatoria. The former serves for greater convenience if one is not content always to take the mean only from corresponding numbers (as has generally been done)\SourceUncertain{,}{.} but if, in the spirit of the more recent art of observation, one demands that \textls[120]{all} numbers be taken into account \textls[120]{individually} and receive their due, and then it is naturally convenient if the individual quadrants distinguish themselves of their own accord, without one's needing to do this by roundabout means.

Second, for entirely the same reason, I wish\SourceUncertain{,}{.} that on each needle both the one point be distinguished from the other and the one pivot from the other, so that the record can accordingly be kept without ambiguity in this respect. Naturally it is not necessary to have this distinction on the points and pivots themselves\SourceUncertain{,}{.} but, e.g., any recognizable mark on \textls[120]{one side face} of the needle is sufficient, thus, e.g., a fine little dot, by which at the same time one point is distinguished from the other and one pivot from the other.

\begin{center}
\begin{tikzpicture}[line width=.8pt]
\draw (0,0) .. controls (1,.32) and (2.1,.32) .. (3.1,.02) -- (2.95,-.04) .. controls (2,-.32) and (1,-.32) .. (0,0);
\draw (1.55,0) circle (.045);
\node[align=center,font=\scriptsize] at (1.55,-.75) {(or a very\\faint file mark)};
\end{tikzpicture}
\end{center}

If a needle by chance already presents some such mark, e.g., a small bluish spot, which is not at the same time located symmetrically on the three other half-faces, then naturally everything further is unnecessary. But something \textls[120]{must be there}. An ink, or paint dot could probably not well be used, because it might rub off during remagnetizing.

That your journey to Copenhagen turned out to your satisfaction has given me great pleasure.

\begin{flushright}Ever yours\hspace*{3em}\end{flushright}
\noindent\hspace*{\parindent}Göttingen 20 June 1840.\hfill C. F. \textsc{Gauss}.\hspace*{1em}

\medskip
If, by the way, Mr. \textsc{Repsold} has already engraved the numbers in another way, then this too does not matter so much, and it may then remain as it is.

From Mr. \textsc{Merz} I have received a comet seeker and at the same time a 15-fold magnification, the latter of which is not usable at all. It must rest on a wrong calculation, for \SourceUncertain{it}{s ie (faint)} gives no image at all. Even if I take out the collective lens (which surely cannot really be the intended way\SourceUncertain{,}{.} to \SourceUncertain{change}{w.chseln (broken)} the magnification), then even
\clearpage\SourceLeaf{294}\HistoricalHead{285}{R}{SCHUMACHER TO GAUSS.}
\noindent with the eyepiece tube pushed in completely there is still \textls[120]{very much} lacking for even a quite far-sighted eye to be able to see distinctly, and much more still for a short-sighted one. It is incomprehensible how Mr. \textsc{Merz} can send off such a thing. Even with the weak magnification, the range of pushing in is \textls[120]{scarcely} sufficient for a short-sighted eye by day, and still less by night, when I am considerably more short-sighted than by day. \textls[120]{This} defect, which by the way I have also encountered earlier with \textsc{Fraunhofer}'s \SourceUncertain{c[omet seekers}{K[ometen-]Suchern}, can, however, easily be remedied if a little is taken off the sleeve in which the eyepiece tube slides.

\bigskip\Needspace{13\baselineskip}
\begin{center}[22\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{The passages of letters, or letters, 22 to 32 refer to a polemic between W. \textsc{Weber} and J. \textsc{Lamont}. Like so much else of a more personal nature, they have been omitted from the printed correspondence. Cf. also the note after Nr. 32.]}\endgroup.]\end{center}
\begin{center}\textsc{Schumacher} to \textsc{Gauss}.\quad Altona, 26 September 1842.\end{center}
\indent On Nr. 789, {\small \SourceUncertain{[}{(}Correspondence Volume IV, S. 90, to be inserted before the signature}

\SourceUncertain{\{}{]}I still have to write to you about another point, entirely in confidence. \textsc{Weber} and I found it appropriate, during his presence here, that \textsc{Lamont}'s pretensions and false assertions should be illuminated somewhat more closely. Accordingly \textsc{Weber} wrote an article for the A[stronomische] N[achrichten]. Now this article seems to me, the longer I consider it, not clear and definite enough, I might almost say somewhat weak, so that I do not dare to print it on my own authority alone. Unfortunately I am too little acquainted with magnetic matters to be able to rework it entirely, which has already been done in some places with \textsc{Weber}'s consent, and by which it might perhaps gain something as regards style. Will you permit me to send it to you for examination, and will you then tell me whether I can print it as it is? Our excellent friend must know nothing of my request, which is really founded only on his own best interest. It must at bottom be agreeable to him himself if an article on individual passages of which he could be subjected to chicanery\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{I mean the chicanery only insofar as one might perhaps, because \textsc{Weber} has not spoken definitely enough, attribute to his words a sense other than the one he gives them. That what he \textls[120]{means} to say is correct, I do not doubt.}\endgroup{} is not
\clearpage\SourceLeaf{295}\HistoricalHead{286}{L}{MISCELLANEOUS.}
\noindent printed, and likewise nothing is more desirable than that it be printed, if there is nothing to object to in the article; but nevertheless he might perhaps take my apprehensions amiss.\}

\bigskip\Needspace{13\baselineskip}
\begin{center}[23.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 12 October 1842.\end{center}
\indent Nr. 790a.

I still have to offer you, my dearest friend, my best thanks for the kind communications about W[\textsc{eber}]. Incidentally, I have heard nothing further about the matter, and so presumably everything will rest only on a misunderstanding. On the other hand, Mr. \textsc{Littrow} has honored me with a letter in which he pours out at great length his complaints about \textsc{Kreill} and \textsc{Ettingshausen}, without making clear to me the purpose for which he makes these communications to \textls[120]{me}. In it he also refers to the appointment, made more than a year ago, of Mr. \textsc{Kreill} as correspondent of the Society here, which in fact stands in no connection whatever with that affair, since it was \textls[120]{only} through you, in August of this year, that I learned something of \textsc{Kreill}'s and \textsc{Littrow}'s application for the position at the Vienna Observatory, something. That appointment was nothing more than a recognition of the laudable \textls[120]{zeal} for magnetic observations shown by K[\textsc{reill}].

What you write to me about W[\textsc{eber}]'s article puts me in some embarrassment. For a threefold reason I cannot wish it to be sent here, at least not now.

1) because, according to my feeling, there is something hurtful to W[\textsc{eber}] in it, a feeling which is not set at rest by the fact that W[\textsc{eber}] is to know nothing of it.

2) because it is entirely against my principles to enter into any polemic that more or less touches my own works; I must therefore also avoid any such shared knowledge as could put me in the position of having myself to mix in alterations from my own pen, which would thus make me a participant.

3) because at present I entirely lack the time that would be necessary for such a
\clearpage\SourceLeaf{296}\HistoricalHead{287}{R}{GAUSS TO SCHUMACHER.}
\noindent possible reworking, indeed even just the time\SourceUncertain{,}{.} to be able to read \textsc{Lamont}'s things completely.

I should think, by the way, that in any case the printing is in no particular hurry, and that, if you do not put the article aside altogether, it at least does not much matter whether it is printed a couple of months earlier or later.

For everything you do to hasten the delivery of the prism circle I shall be very grateful to you.

With cordial wishes for your well-being

\smallskip
\noindent\hfill ever\hspace*{9em}\par
\noindent\hspace*{\parindent}Göttingen 12 October 1842.\hfill Yours\hspace*{5em}\par
\noindent\hfill C. F. \textsc{Gauss}.\hspace*{1em}\par

\bigskip\Needspace{13\baselineskip}
\begin{center}[24.]\end{center}
\begin{center}\textsc{Schumacher} to \textsc{Gauss}.\quad Altona, 4 December 1842.\end{center}
\noindent\hspace*{2\parindent}On Nr. 798, {\small [Correspondence, Volume IV, S. 101, to be inserted before the signature\SourceUncertain{:}{}]}

\{During this time I have read through \textsc{Weber}'s article once more, and it seems to me that on closer examination my earlier misgivings disappear more and more. This would prove that the article does not at once have, for a layman, the clarity that one really finds in it on continued reflection. Now since the article is really not written for laymen, I do not see that anything would stand in the way of its publication, and I intend to have it printed if you have no objection. It would always be best if you saw it beforehand, but since you do not wish this, and it does not now seem to me absolutely necessary, it can, I think, also be printed as it is. In the meantime, however, it shall lie until I know \textls[120]{your} opinion.\}

\bigskip\Needspace{13\baselineskip}
\begin{center}[25.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 11 December 1842.\end{center}
\noindent\hspace*{2\parindent}On Nr. 800, {\small [Correspondence, Volume IV, S. 103, line 3 ff., to be inserted:]}

1) Whether you wish to have \textsc{Weber}'s article against \textsc{Lamont} printed or not printed, I must leave entirely to your own judgment. \textsc{Weber}
\clearpage\SourceLeaf{297}\HistoricalHead{288}{L}{MISCELLANEOUS.}
\noindent himself has never mentioned this article to me, but it seems that he has spoken of it to \textsc{Goldschmidt}, and from some remarks of the latter I conclude that \textsc{Weber} himself believes he has thereby given a \textls[120]{sharp} rebuke to the p. \textsc{Lamont}, with which an earlier remark of yours \textls[120]{seems} to be in contradiction; I say seems, for \textsc{Weber} is so mild a nature that he may well himself believe he has judged with sharpness where others recognize only undeserved forbearance[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{The following paragraphs, designated 1) 2) in the printed correspondence, bear the designations 2) 3) in the manuscript.]}\endgroup].

\bigskip\Needspace{13\baselineskip}
\begin{center}[26.]\end{center}
\begin{center}\textsc{Schumacher} to \textsc{Gauss}.\quad Altona, 14 December 1842.\end{center}
\begin{center}On Nr. 801, {\small [Correspondence, Volume IV, S. 105, to be inserted before the signature:]}\end{center}
\{\textsc{Weber}'s article shall be printed, now that I know your view of it. He has certainly not said \textls[120]{too much}.\}

\bigskip\Needspace{13\baselineskip}
\begin{center}[27.]\end{center}
\begin{center}\textsc{Schumacher} to \textsc{Gauss}.\quad Altona, 28 December 1842.\end{center}
\begin{center}On Nr. 803, {\small [Correspondence, Volume IV, S. 108, to be inserted after the salutation:]}\end{center}
\{I am sending you at once a copy of \textsc{Weber}'s article, and confess to you at the same time that now that I see it \textls[120]{printed}, everything seems to me too soft and too indefinite. It almost gives the impression that W[\textsc{eber}] is not sure of his case, and one must know W[\textsc{eber}] to know that this is an entirely false impression. Why it may be that one often reads the same thing differently when it is printed than before, when it was written, I do not know.

For a week I have been suffering from abdominal complaints (which, to be sure, may also have an influence on my present judgment of W[\textsc{eber}]'s article) . . .\}
\clearpage\SourceLeaf{298}\HistoricalHead{289}{R}{SCHUMACHER TO GAUSS.}\HistoricalFoot{XII.}{37}
\begin{center}[28.]\end{center}
\begin{center}\textsc{Schumacher} to \textsc{Gauss}.\quad Altona, 29 December 1843.\end{center}
\hspace*{3em}On Nr. 804, {\small [Correspondence, Volume IV, S. 109---110 to be inserted\SourceUncertain{:]}{]}}

\hspace*{1.5em}{\small [At the beginning, page 109]} \{My dearest friend,

Your letter of the 27th came today, after I had sent off yesterday the one with \textsc{Weber}'s article.

\hspace*{1.5em}{\small [At the end, top of page 110]}

I had indicated to \textsc{Weber} the passage from \textsc{Herschel}'s Astronomy to which he refers, but it seems to me that he has not used it with due clarity. \textsc{Herschel} relates that he had come upon the idea of measuring gravity, (instead of using pendulums\SourceUncertain{)}{) or no sign} at different places on the earth, by the greater or lesser extension of a spiral spring loaded with a constant weight, but that he had given up this idea because of the imperfections of springs and the influence of temperature on their elasticity. The words of \textsc{Herschel} quoted by \textsc{Weber} say the same, to be sure, but the introduction is not natural and clear enough for me.\}

\bigskip\Needspace{13\baselineskip}
\begin{center}[29.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 23 January 1843.\end{center}
\hspace*{3em}On Nr. 805, {\small [Correspondence, Volume IV, S. 111, 112, to be inserted before the signature}

I did, after all, find \textsc{Weber}'s article sharper than I had expected from your remarks. I mean, it is called \textls[120]{sharp} when I tell someone that he has forgotten to turn the leaf, as \textsc{Zach} once said to \textsc{Delambre} (or was it the other way round?), and \textsc{Weber} after all says something rather similar to \textsc{Lamont}. As soon as the key signature of the piece is indicated by One such passage, one finds in the whole a lightly veiled and therefore all the more effective irony. The passage mentioned by me above is in any case sharper than anything that, almost 30 years ago, in a review of the C[onnaissance] des temps (G. G. A. 1815, S. 392[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Werke VI, S. 581 ff., see in particular S. 585, 586.]}\endgroup], I said about a hypothesis of \textsc{Arago}
\clearpage\SourceLeaf{299}\HistoricalHead{290}{L}{VARIA.}
\noindent and which the latter even now \SourceUncertain{(Comptes rendus Nro.\ 21)}{[Comptes rendus Nro.\ 21]} describes as severity.

\bigskip\Needspace{13\baselineskip}
\begin{center}[30.]\end{center}
\begin{center}\textsc{Schumacher} to \textsc{Gauss}.\quad Altona, 8 February 1843.\end{center}
On Nr. 808, {\small [Briefwechsel, Volume IV, S. 118. The omitted text of the letter reads:]}

\{I am sending you, my dearest friend, a letter from \textsc{Lamont}, which I shall of course \textls[120]{not} print, and my reply (which I ask you to return to me with the letter), in order to learn whether you approve of it.

Once I smiled at \textsc{Lamont}'s letter, namely where he says that he no longer wishes to make any term-day observ[ations]. He foresees that they would not be heeded. You may, if you find it suitable, show both documents to \textsc{Weber}.\}

\bigskip\Needspace{13\baselineskip}
\begin{center}[31.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 13 February 1843.\end{center}
On Nr. 810. {\small [Briefwechsel, Volume IV, S. 119, to be inserted after the heading:]}

Herewith I send you back \textsc{Lamont}'s article a[nd] your reply, which, in accordance with your wish, I have communicated to \textsc{Weber}: he approves of it completely, a[nd] it surely goes without saying that I am in the same position.

From \textsc{Lamont}'s declaration that he wished to make no more term-day observations \textls[120]{henceforth}, I first learned or inferred that he had been making some until now. Had he sent such observations here earlier, it would already have been possible, by comparison with the observ[ations] from other places, to recognize from them whether his instruments deserve confidence, and how much, or not.

Should he later send you new articles directed against \textsc{Weber}'s article which you did not at once recognize as unworthy of further attention, then, in order to obtain \textsc{Weber}'s judgment and possibly a reply, the shortest way will probably be for you to send it to him directly in Leipzig, where he will now be going shortly.
\clearpage\SourceLeaf{300}\HistoricalHead{291}{R}{SCHUMACHER TO GAUSS.}\HistoricalFoot{}{37*}
\begin{center}[32.]\end{center}
\begin{center}\textsc{Schumacher} to \textsc{Gauss}.\quad Altona, 15 May 1843.\end{center}

On Nr. 834, {\small \SourceUncertain{[}{(}Briefwechsel, Volume IV, S. 150, to be inserted before the signature:}

\{I do not know whether I have told you that immediately upon my reply to \textsc{Lamont} this gentleman honored me with a rather rude letter, in which he accuses me of partiality and declares that he does not wish to change anything in his rejoinder against \textsc{Weber}. Without answering a word I have filed everything away, and shall now probably soon be pelted with \textls[120]{some} mud in some journal or other. I say \textls[120]{some}, for \textsc{Weber} will probably receive the most. There is a Danish proverb: when it rains on the priest, it drips on the sexton (Naar det regner paa Prästen, saa dropper det paa Degnen), which, however, is used only when it rains money, and which I am therefore really applying, against the spirit of the language, to \textsc{Lamont}'s eventual shower of mud.\}

\bigskip\bigskip
\begin{OtherRights}{Clemens Schaefer}\relax% 7 lines by Clemens Schaefer are left out of this deposit (their rights are not ours)
\end{OtherRights}
\clearpage\SourceLeaf{301}\HistoricalHead{292}{L}{VARIA.}
\begin{OtherRights}{Clemens Schaefer}\relax% 2 lines by Clemens Schaefer are left out of this deposit (their rights are not ours)
\end{OtherRights}

\bigskip\Needspace{13\baselineskip}
\begin{center}[33.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 1 April 1843.\end{center}
\noindent\hspace*{\parindent}\textbf{Nr. 822\,a.}

The estimate, occurring in my last letter to you, my dearest friend, of the precision of elements, insofar as it depends on larger or smaller intervals, requires a small correction, which, to be sure, has a quite insignificant influence in the present case. Two systems of elements, from equally reliable observations, the one with intervals of \(\alpha\) and \(\beta\) days, the other with the intervals \(\alpha'\) and \(\beta'\) days, have, if the intervals are in general only short, a precision which one may take, relative to the quantities
\[
\frac{\alpha\beta(\alpha+\beta)}{\sqrt{\alpha\alpha+\alpha\beta+\beta\beta}}\quad\text{and}\quad\frac{\alpha'\beta'(\alpha'+\beta')}{\sqrt{\alpha'\alpha'+\alpha'\beta'+\beta'\beta'}}
\]
\noindent as proportional, thus in the present case of 1\,;\,1 and 5\,;\,3 days, to the quantities \(\dfrac{2}{\sqrt{3}}\) and \(\dfrac{120}{7}\), or they are in the ratio \(1:15\sqrt{\dfrac{48}{49}}\). If, then, the estimates used by me had just \(\dfrac{1}{15\sqrt{\dfrac{48}{49}}}\) as much precision as those employed by \textsc{Galle}, the reliability of the results would be equal. What is otherwise called weight is, as is well known, proportional to the square of the precision. Thus even if \textsc{Galle}'s observations may have \textls[120]{much} more than 15 times as much precision as the estimates used by me, a doubt about the reliability of \textsc{Galle}'s elements nevertheless seems to become natural through such a rough calculation; the whole question is, to be sure, a very idle one insofar
\clearpage\SourceLeaf{302}\HistoricalHead{293}{R}{GAUSS TO SCHUMACHER.}
\noindent as sufficiently reliable determinations will very soon be available, and presumably have already been made by Mr. \textsc{Galle} himself.

In the elements of \textsc{Galle}'s communicated by you I still miss the statement of the local time in which the passage through perihelion is given. In those calculations which I have carried out with them, I have assumed that Berlin time is meant.

\begin{center}\small [The part of the letter that follows here is printed in Werke VI, S. 191---193 and VII, S. 371---373.]\end{center}

I believed that this communication would be welcome to you, my dearest friend, and I have no objection if you wish to include it in the A[stronomischen] N[achrichten] (but not what I have said about the possible unreliability of \textsc{Galle}'s elements, since this discussion, as already remarked, would now be an idle one). I reserve for another time communicating to you a small shortcut which I use with advantage in the \textls[120]{first} computation of a comet's orbit. It requires a small auxiliary table [\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Cf. Werke VII, S. 331 and the \textit{Remarks}, ibid. S. 374.]}\endgroup], which I computed long ago for my private use, and indeed to seven decimals, although for that purpose it is needed only to 5. But since in the table, \textls[120]{as I have it}, the 7\,th digit may be uncertain by more than half a unit, and since I like to attain completeness even in small matters, I shall in otherwise idle hours first compute it anew in such a way that everywhere the last digit, i.e. the 7\,th, becomes really reliable to half a unit, and shall then communicate it to you soon.

\begin{flushright}Ever yours\hspace*{4em}\end{flushright}
\noindent\hspace*{\parindent}Göttingen, 1 April 1843.\hfill C. F. \textsc{Gauss}.\hspace*{1em}

\medskip
P. S. Should \textsc{Galle}'s perihelion distance really come at least close to the truth, one might believe that through the great heat at perihelion the greater part of the nucleus has been volatilized into the tail, and might explain from this the tininess of the head, which over a space of a number of square minutes hardly has as much light as a star of the 8\,th magnitude. But if this were the case, I should not be very much surprised if the motion of the head could not be reconciled at all with \textsc{Kepler}'s laws. In this respect, therefore, the
\clearpage\SourceLeaf{303}\HistoricalHead{294}{L}{VARIA.}
\noindent comet might perhaps become especially interesting; hopefully we shall at least receive a long series of observations from the southern hemisphere, from the Cape, the island of Helena, or from Brazil or New Zealand a[nd] Van Diemen's Land.

\bigskip\Needspace{13\baselineskip}
\begin{center}[34.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 2 January 1844[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{This letter is printed in the Astronom. Nachrichten, Bd. 21, 1844, Nr. 494, columns 221---222.]}\endgroup].\end{center}
\noindent\hspace*{4em}Nr. 265\,a.

\noindent\hspace*{2em}{\small[The beginning of this letter is printed in Werke XI, 1, S. 279.]}

Since the attempts made by Mr. \textsc{Petersen} to reconcile the motion with a parabolic orbit had not yielded a satisfactory result, I induced Dr. \textsc{Goldschmidt} to compute an orbit independent of \SourceUncertain{[}{}any] hypothesis. He took as basis the observations of 24 November, 1 Dec[ember], 9 Dec[ember] and obtained the following \textls[120]{elliptic} elements

\medskip
\noindent Epoch of the m[ean] longitude 1843 December 2,11876 m[ean] Berlin time\\
\hspace*{\fill}\(58^0\,31'\,39''\) (appar. equin.)\hspace*{3.2em}
\begin{center}
\begin{tabular}{@{}l@{\qquad}r@{}}
mean daily motion & \(535''7079\)\\
Perihelion & \(52^0\,32'\,55''\)\\
Angle of eccentricity & \(31^0\,29'\,39''\)\\
log of the semi-major axis & 0,5473857\\
Node & \(208^0\,21'\,20''\)\\
Inclination & \(10^0\,58'\,58''\)\\
\multicolumn{2}{@{}l@{}}{\hspace*{3em}Motion direct.}
\end{tabular}
\end{center}

If these elements, founded on so short an interval of 15 days, may already count as an approximation, then the orbit of this comet comes much closer to a circular one than that of any other known comet, and with telescopes of very great light-gathering power one will perhaps be able to observe it at all or most of its oppositions. According to Dr. \textsc{Goldschmidt}'s computation, the comparison of the elements with the observations so far stands as follows
\clearpage\SourceLeaf{304}\HistoricalHead{295}{R}{GAUSS TO SCHUMACHER.}
\begin{center}Deviation of the computation\\
\(+\) when the computation gives too large a value.\end{center}
\begin{center}
\begin{tabular}{r@{\ }l@{\ }r@{\qquad}r@{\ }r@{\qquad}r@{\ }r@{\qquad}c@{\quad}l}
 & & & \multicolumn{2}{c}{AR} & \multicolumn{2}{c}{Decl.} & \multicolumn{2}{l}{Place of observation}\\[2pt]
1843 & Nov. & 24 & \(-\) & \(0\overset{\prime\prime}{.}4\) & \(-\) & \(4\overset{\prime\prime}{.}4\) & Paris & \\
 & & 26 & \(-\) & \(21.4\) & \SourceUncertain{\(+\)}{\(+\) or \(-\)} & \(6.8\) & --- & \\
 & & 27 & \(-\) & \(13.6\) & \(+\) & \(7.3\) & --- & \\
 & & 28 & \(-\) & \(12.4\) & \(-\) & \(11.8\) & & \\
 & & 29 & \(+\) & \(3.7\) & \(+\) & \(1.1\) & & \\
 & Dec. & 1 & \(+\) & \(3.6\) & \(+\) & \(5.6\) & Altona & \\
 & & 2 & \(+\) & \(0.3\) & \(-\) & \(5.5\) & Paris & \\
 & & 4 & \(+\) & \(5.4\) & \SourceUncertain{\(-\)}{\(-\) or \(+\)} & \(0.2\) & Altona & \\
 & & 9 & \(-\) & \(9.6\) & \(-\) & \(4.9\) & --- & \\
 & & --- & \(-\) & \(5.1\) & \(-\) & \(10.2\) & --- & (Merid. obs.)\\
 & & 10 & \(-\) & \(13.5\) & \(-\) & \(20.1\) & --- & \\
 & & --- & \(-\) & \(9.3\) & & \(24.8\) & & (M. B.)\\
 & & 11 & \(-\) & \(33.3\) & \(-\) & \(30.9\) & Paris & \\
 & & --- & \(-\) & \(14.0\) & \(-\) & \(24.7\) & Altona & \\
 & & --- & \(-\) & \(14.4\) & \(-\) & \(22.4\) & --- & (M. B)\\
 & & 12 & \(-\) & \(25.8\) & \(-\) & \(38.4\) & Paris & \\
 & & 13 & \(-\) & \(7.3\) & \(-\) & \(27.0\) & Altona & \\
 & & --- & \(-\) & \(23.1\) & \(-\) & \(22.8\) & Göttingen. & \\
\end{tabular}
\end{center}
Since 13 December it has been continuously overcast here up to today.
\begin{flushright}Ever yours\hspace*{3em}\\
C. F. G.\end{flushright}
Just now, at \(5^{\mathrm{h}}\) p.m., it is snowing.

\bigskip\Needspace{13\baselineskip}
\begin{center}[35.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 1 June 1844.\end{center}
\indent Nr. 906a.

Enclosed I send you, my dearest friend, the observations made here of yesterday's lunar eclipse[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{These observations are printed in Werke VI, S. 466.]}\endgroup], which were favored by an uninterruptedly
\clearpage\SourceLeaf{305}\HistoricalHead{296}{L}{VARIA.}
\noindent clear sky. I observed with the 6-foot \textsc{Merz}, Dr. \textsc{Goldschmidt} with [the] 10-f[oot] \textsc{Herschel}.

The very limited time permits me to add nothing further today than that, through an oversight, among the emersions Aristarch has been written before Keppler, an error against the chronological order which, if you consider it worth the trouble, you will kindly correct in printing[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Is also corrected in Werke VI, S. 466.]}\endgroup\ .

\noindent\hfill Ever yours\hspace*{8em}\par
\noindent\hspace*{\parindent}Göttingen, 1 June 1844.\hfill C. F. \textsc{Gauss}.

\bigskip
\begin{center}[36.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen\SourceUncertain{,}{.} 28 July \SourceUncertain{1844}{1814}[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Printed in Astronomische Nachrichten, Bd. 22, 1844, Nr. 512, columns 115, 116; only mentioned in Werke VI, S. 467.]}\endgroup].\end{center}
\noindent\hspace*{4em}Nr. 915a.

Since the elements of the comet now visible that have so far become known to me are all founded only on \textls[120]{very} short intervals\SourceUncertain{,}{.} I have asked Doctor \textsc{Goldschmidt} to carry out, for his part as well, the computation of the parabolic elements; he took as basis the Paris observations of the 7th, the Hamburg ones of the 16th, and mine of 23 July, and found the following elements

\begin{center}
\begin{tabular}{@{}l@{\qquad}r@{\ \ }r@{\ \ }r@{\ \ }l@{}}
Passage through perihelion & \multicolumn{4}{l}{1844, Oct. 17,3537 m. Berlin time}\\
Ascending node & \(31^0\) & \(45'\) & \(13''\) & \\
Inclination of the orbit & 48 & 38 & 23 & \\
Longitude of perihelion & 180 & 17 & 50 & \\
Logarithm of the distance at & & & & \\
\hspace*{5em}perihelion & \multicolumn{3}{r}{9,9309242} & \\
Motion & \multicolumn{4}{l}{retrograde.}\\
\end{tabular}
\end{center}

These elements, which represent the first and the last observation exactly, deviate from the Berlin observation of the 11th, from the Hamburg one of the 16th and the Hamburg one of the 17th, in right ascension \(+7''\), \(+24''\), \(+15''\), in declination \(-6''\), \(-1''\), \(+1''\).

A small ephemeris, computed from these elements and enclosed here, will,
\clearpage\SourceLeaf{306}\HistoricalHead{297}{R}{GAUSS TO SCHUMACHER.}\HistoricalFoot{XII.}{38}
\noindent although unnecessary for the finding, nevertheless be able to serve to ease somewhat the preparations for the respective observations. The brightness is continually increasing and on 1 September is \(=1{,}72\), if for the day of discovery it is set \(=1\).

\begin{flushright}Ever yours\hspace*{4em}\\ C. F. \textsc{Gauss}.\end{flushright}
\noindent\hspace*{\parindent}in haste.

\bigskip\Needspace{13\baselineskip}
\begin{center}37.\end{center}
\begin{center}\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 8 August 1844.\end{center}
\noindent\hspace*{\parindent}Nr. 915 b.\par
\noindent{\small [The beginning of this letter is printed in Werke VI, S. 467.}\par
\indent From you, my dearest friend, I have had no news since your letter of 21 July; nor has anything else about the comet come to my knowledge.

Of the A[stronomischen] N[achrichten], Nro. 510 reached me in the last few days, but Nro. 509 I have not yet received.

\begin{flushright}Ever yours\hspace*{4em}\end{flushright}
\noindent\hspace*{\parindent}Göttingen, 8 August 1844.\hfill C. F. \textsc{Gauss}.

\bigskip\Needspace{13\baselineskip}
\begin{center}38.\end{center}
\begin{center}\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 10 August 1844.\end{center}
\noindent\hspace*{\parindent}Nr. 915c.\par
\noindent{\small [The text of this letter is printed in Werke VI, S. 467.]}\par
\begin{flushright}Ever yours\hspace*{4em}\end{flushright}
\noindent\hspace*{\parindent}Göttingen, 10 August 1844.\hfill C. F. \textsc{Gauss}.

\medskip
I am not quite certain whether in my last letter I correctly stated the \textls[120]{sign} of the difference of \textsc{Goldschmidt}'s elements for August 7. The computation gave, just as yesterday, the AR greater, the declination smaller than the observation.
\clearpage\SourceLeaf{307}\HistoricalHead{298}{L}{VARIA.}
\begin{center}[39.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 18 August 1844.\end{center}

No. 918a.

In the hope that you my dearest friend, are now completely recovered, I send you

{\small[The further text of this letter is printed in Werke VI, S. 467—468.]\par}

\hfill Ever yours\hspace*{3em}\par
Göttingen, 18 August 1844.\hfill C. F. \textsc{Gauss}.\par

A[stronomische] N[achrichten] Nro. 509 I have now received, also already 511. Observations by others later than those contained in them I have not yet seen (\textls[120]{about which}\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{i. e. about whether I get to see those of others a few weeks earlier or later.}\endgroup\ I do not, incidentally, much care either).

\bigskip
\begin{center}[40.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen\SourceUncertain{,}{.} 1 September 1844.\end{center}

No. 918b.

{\small[Apart from the signature printed in Werke VI, S. 468.]\par}

\bigskip
\begin{center}[41.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 3 September 184\SourceUncertain{4}{1}.\end{center}

No. 918c.

{\small[With the omission of a few words printed in Werke VI, S. 468—469.]\par}

\bigskip
\begin{center}[42.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 6 September 1844.\end{center}

No. 919a.

{\small[The beginning of this letter is printed in Werke VI, S. 469.]\par}

In my last letter I mentioned that the observations of P[\textsc{iazzi}] 13,194 and P[\textsc{iazzi}] 13,208[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{In the letter of 3 September 1844, Werke VI, S. 468, 469, the two stars in question are designated XIII, 194 and 208, which means: star No. 194 and No. 208 respectively in 13\textsuperscript{h} right ascension.]}\endgroup] made over the last 50 years make the difference of right
\clearpage\SourceLeaf{308}\HistoricalHead{299}{R}{GAUSS TO SCHUMACHER.}\HistoricalFoot{}{38*}
\noindent ascension appear ever increasing; but if I remember rightly, I added that the annual precession of the first is greater by a couple of hundredths of a second than that of the second. This is indeed quite correct\SourceUncertain{;}{:} but, to prevent a momentary misinterpretation, it should probably have been said, a couple of hundredths of an \textls[120]{arc second}, since the difference of right ascension of the stars themselves\SourceUncertain{,}{.} if I am not mistaken\SourceUncertain{,}{.} was given in seconds of time. But it is also possible\SourceUncertain{,}{.} that a couple of hundredths of an \textls[120]{arc} second already stood in my letter[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{This is in fact the case; see Werke VI, S. 469, line 2.]}\endgroup]. --- The comet observations will now probably soon be over.

\begin{flushright}Ever yours\hspace*{8em}\end{flushright}
\noindent\hspace*{\parindent}Göttingen, 6 September 1844.\hfill C. F. \textsc{Gauss}.\hspace*{1.5em}\par

\bigskip\Needspace{13\baselineskip}
\begin{center}[43.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 15 August 1847.\end{center}
\noindent\hspace*{\parindent}No. 1171 a.\par
The parcel given to Mr. \textsc{Meierstein} for you, my dearest friend\SourceUncertain{.}{,} you will probably have received already, or will receive at about the same time as this letter. I do not remember with certainty whether in the letter[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Of 13 August 1847, Briefwechsel Bd. V, S. 340---342.]}\endgroup] enclosed with that parcel I already communicated to you my first observation of Neptune, and will therefore list it here together with the two following ones.

{\small [The observations are printed in Werke VI, S. 472.]\par}

\textsc{Goldschmidt} has not yet returned from his journey to the spa, nor have I had any news from him for a long time.

\begin{flushright}Ever yours\hspace*{6em}\end{flushright}
\noindent\hspace*{\parindent}Göttingen, 1847 Aug. 15.\hfill \textsc{Gauss}.\hspace*{1.5em}
\clearpage\SourceLeaf{309}\HistoricalHead{300}{L}{VARIA.}
\bigskip\Needspace{13\baselineskip}
\begin{center}44.\end{center}
\begin{center}\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 20 January \SourceUncertain{1848}{1818}.\end{center}
\hspace*{\parindent}No. 1222a.

With many thanks I return to you, my dearest friend, the letters from \textsc{Olde} a[nd] \textsc{Busch}. It would have been done earlier had I not hoped to be able to add a new observation of Flora, a hope that has been frustrated by the[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{The manuscript has »das«.]}\endgroup] weather, bad every time at that hour. Some later obs[ervations] by \textsc{Rümcker} give the deviation of \textsc{Goldschmidt}'s elements
\begin{center}\begin{tabular}{@{}l@{\quad}r@{\qquad}l@{\qquad\qquad}l@{}}
1848 Jan. & 6 & \(+24''\) & \(-3''5\)\\
 & 7 & \(+25.1\) & \(-1.7\)\\
 & 8 & \(+21.1\) & \(+2.3\)
\end{tabular}\end{center}

As I learn at the same time from this, the obs[ervations] in Bonn have been discontinued because the planet could not be found; I therefore regret that \textsc{Goldschmidt}'s ephemeris (as well as his elements), sent to you some time ago, has not yet been printed.

I am curious about the outcome of the squabbles in Pulkowa. That with reg[ard] to Königsberg \textsc{Jacobi} is against the proposal originating from \textsc{En[c]ke} does not surprise me, since the former, according to everything you have told me earlier, is not very kindly disposed toward \textsc{E[ncke]}. \textsc{Galle} perhaps also recommends himself by adroit social manners; at least it seems to me as if I had read that he is always invited to the soirées of the Princess of Prussia, who, as is well known, is also the foundress of the public winter lectures in the Singakademie on various subjects.

The note of p. \textsc{de Gasparis} returned herewith you could, I believe, leave unprinted even if it had been sent to you merely in manuscript.
\begin{flushright}Ever yours\hspace*{3em}\end{flushright}
\noindent\hspace*{\parindent}Göttingen, 20 January 1848.\hfill C. F. \textsc{Gauss}.\hspace*{1em}
\clearpage\SourceLeaf{310}\HistoricalHead{301}{R}{GAUSS TO SCHUMACHER.}
\begin{center}[45.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 31 October 1848[\begingroup\GaussNewcommand{\thefootnote}{*}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Together with some other letters which \textsc{Schumacher} had had the most eminent astronomers write to him in the autumn of 1848, in order to help secure the continued existence of the Altona observatory, whose existence was threatened by the political upheavals, this letter of \textsc{Gauss} was also printed in a very small number of copies and sent to suitable persons.]}\endgroup].\end{center}
\indent No. 1239a.\par
I thank you, my esteemed friend, for kindly sending me the circular with the discovery of the comet by M[iste]r Dr. \textsc{Petersen}, whose often proven vigilance does him credit. Prof. \textsc{Goldschmidt} looked for it in vain for two nights, since the sky remained overcast in the region concerned.

It is a long time since I have had news of your health and circumstances. During the tumult of war, and as long as everything with you hung in the balance, I could not but think of you constantly with anxiety, though the uninterrupted continued appearance of your Astronomische Nachrichten, furnished with contents as rich as ever in the most peaceful times, kept me in good hope. Now, when an orderly state of affairs is again setting in there, guided by men who, as I am informed by several well-informed persons, enjoy general high esteem, I gladly give myself over to the confident trust that you too, your institution, and your activity, so important for the whole astronomical world, or, as I may fittingly say, indispensable, will enjoy the fruits of the regulated conditions and the same protection as under the Danish government.

Several Danish monarchs, even if one goes back some centuries, have by their conduct toward astronomical endeavors earned places in the annals of this science, and one cannot refrain from drawing a striking parallel. King \textsc{Friedrich} 2 [1558—1588] promoted \textsc{Tycho}'s works in so grand a style as has never happened before or since; his successor \textsc{Christian} 4 [1588—1648], or rather his minister, whose name \textsc{Lalande} fastened to a pillory, made it his business to shatter that creation. The fugitive astronomer first found hospitable reception and support
\clearpage\SourceLeaf{311}\HistoricalHead{302}{L}{VARIA.}
\noindent of his works in your narrower fatherland Holstein, and soon afterwards \SourceUncertain{(}{.}precisely now exactly a quarter of a millennium ago) he was received with open arms by the head of the German Empire, Emperor \textsc{Rudolf} 2 [1576---1611\SourceUncertain{]}{\textasciigrave}. A contrast that for a long, very long time served the Danes as an object of shame and us Germans as an object of pride; and even if one has pointed to the generally low level of culture of that age --- compared with our present (true or supposed) height, yet thereby\SourceUncertain{.}{,} as much as is taken away from the Danish guilt is precisely added to our triumph. King \textsc{Friedrich} 6 [1808---1839] has made amends for the blot in a noble manner. He founded in Germany and through a German astronomer an institution which, \textls[120]{without luxury} but on a solid basis, as a central point and a means of connection for all astronomical works on the whole earth, has for about 30 years exercised so beneficial an activity, and his successor \textsc{Christian} 8 [1839---1848] did not stint the care of the institution. It is impossible that a purely German administration should now let such an ornament of the country decline, as long as you can still be its bearer!

That \textsc{Ewald} has been reinstated here you will have known for some time from public reports; about \textsc{Weber} something similar was probably also rumored even \textls[120]{before} it was actually settled: but now his reinstatement is \textls[120]{completely} settled, and at Easter 1849 he will take up his post here again.

\textsc{Bessel}'s letters to me I shall gather together against the time when you need them, and reserve further matters for then.

May I soon receive truly gratifying news of your health\hfill Ever your most faithfully devoted\hspace*{4.5em}\par
\indent Göttingen 31 October 1848.\hfill C. F. \textsc{Gauss}.\hspace*{1em}

\bigskip\Needspace{8\baselineskip}
\begin{center}[46.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 8 May 1850.\end{center}
\noindent\hspace*{3em}No. 1283\,a.
\begin{center}My dearest friend.\end{center}
In the letter of Mr. Prof. \textsc{Peters} kindly communicated to me, which I have just received and send back herewith\SourceUncertain{.}{,} he remarks that it had
\clearpage\SourceLeaf{312}\HistoricalHead{303}{R}{GAUSS TO SCHUMACHER.}
\noindent at first not been clear to him why I seek the difference between (1) the azimuth of the great circle which, in the conformal transfer of the ellipse onto the sphere, connects two points \(A\,B\), and (2) that of the first element at \(A\) of the transfer of the geodesic line, since properly, instead of (2) the latter, it is (3) the inclination of the plane which passes through the vertical line of the place of observation and the observed point, to the meridian plane of the place of observation, that is valid, [and] in the end he explains this to himself thus, that he thinks I have neglected the inequality of (2) and (3) on account of its smallness.

In this Mr. Prof. \textsc{Peters} is entirely mistaken.

In my own triangles (number of sides \(=75\)) I have \textls[120]{not} neglected this difference, but computed it throughout with the greatest care. Admittedly it would not have been worth the trouble, for the largest reduction to be made on this account was, for the side (Hohehagen-Inselsberg), only \(0''00750\). If I am not mistaken, \textsc{Bessel} too mentioned this difference somewhere in the A[stronomischen] N[achrichten] and gave formulas for it; I just have no time to look for it, and therefore do not know whether his formulas agree with mine.

But besides this reduction there is yet another, theoretically just as necessary, which, as far as I remember, \textsc{Bessel} has not mentioned, and which, though it too remains only very small, nevertheless [in] my triangles rises almost to 6\,times that maximum. The largest values in my system are

\medskip
\begin{center}
\begin{tabular}{@{}llllll@{}}
Station & Hils & Target point & Lichtenberg & Reduction & \(+0''01700\)\\
 & Hils & & Brocken & & \(-0,01815\)\\
 & Hohehagen & & Inselsberg & & \(-0,03690\)\\
 & Hohehagen & & Brocken & & \(+0,04230\)\\
\end{tabular}
\end{center}
\medskip

\textls[120]{This} reduction depends on the \textls[120]{height} of the target point above that surface[\begingroup\GaussNewcommand{\thefootnote}{*}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{In the margin stands: level layer.]}\endgroup] onto which one imagines all points projected (in itself indifferent; I take the sea surface). For since the vertical lines of two points, e.g. Hils a[nd] Lichtenberg, extended downward do not meet (which takes place only when both places lie either [in]
\clearpage\SourceLeaf{313}\HistoricalHead{304}{L}{VARIA.}
\noindent the same meridian or in the same parallel\SourceUncertain{.}{,} then to the eye at Hils the different points of that straight line which at Lichtenberg forms one vertical there\SourceUncertain{;}{,} do not appear in one and the same azimuth; hence the reduction.

The formulas for \textls[120]{both kinds of} reductions I do not set down here\SourceUncertain{.}{,} since Mr. Prof. \textsc{Peters} can easily develop them himself.

But that the difference between \SourceUncertain{2)}{(2)} and (3) is not mentioned in my trea[tise\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textit{Untersuchungen über Gegenstände der höhern Geodaesie,} Werke IV, S. 259 ff.]}\endgroup] has its reason not in my neglecting it, but in that a mention did \textls[120]{not at all} belong there. Mr. \textsc{Peters} could just as well have taken offense at my not mentioning any centering. I regard those two reductions (\textls[120]{if} one does not wish to ignore them on account of their smallness), just as much as centering, as necessary preliminary preparations which must already have been made before one may regard the angles as finished. My treatise was meant to teach what is further to be done with the finished angles (by which I mean precisely the angles between the first elements of the geodesic lines\SourceUncertain{)}{,} but not what must have been done beforehand. This would have been just as foreign to the spirit of the treatise as if, in solving a problem of spherical or theoretical astronomy, one always wished first to teach how measured zenith distances must be freed from refraction.

So much for today only, in great haste
\par\noindent\hspace*{\fill}Ever yours\hspace*{6em}
\par\indent Göttingen 8 May 1850.\hfill C. F. \textsc{Gauss}.\hspace*{1em}

\medskip
On account of the constantly overcast sky I have not yet been able to look for the comet.

\bigskip\Needspace{13\baselineskip}
\begin{center}[47.]\end{center}
\begin{center}\textsc{Schumacher} to C. A. F. \textsc{Peters}.\quad Altona, 6 June 1850.\end{center}
\noindent\hspace*{3\parindent}No. 1289a.

\{\textsc{Gauss} seems, my dear Professor, not entirely satisfied with your remarks. In a reply which I received only today (June 5), he remarks that you would probably expect no answer, for
\clearpage\SourceLeaf{314}\HistoricalHead{305}{R}{SCHUMACHER TO PETERS.}\HistoricalFoot{XII.}{39}
\noindent the question came down roughly to why one occupies oneself with one particular subject and not with another? He continues:\}

»It seems to me most natural to start from the fact that in a large survey a system of triangles has been formed, which can be treated further in all sorts of ways. The triangle conceived as already present before any artificial treatment can, if it is to lie on the surface of the spheroid, be none other than that of the shortest lines; at least every other kind will have to contain something quite arbitrary.

\noindent\begin{minipage}[t]{.68\textwidth}\setlength{\parindent}{1.2em}\indent That at \(A\) one directly measures only the dihedral angle between the two vertical planes in which \(A\) and \(B\) on the one hand, \(A\) and \(C\) on the other, lie, is well known; but it is at the same time clear that in this way no \textls[120]{triangle arises}\begingroup\GaussNewcommand{\thempfootnote}{*)}\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup, for the vertical plane at \(A\) in which \(B\) lies and the vertical plane at \(B\) in which \(A\) lies are not the same, but intersect\end{minipage}\hfill\begin{minipage}[t]{.28\textwidth}\vspace{0pt}\centering\begin{tikzpicture}[scale=.95]
\draw[line width=1pt] (0,0) to[bend left=10] (1.3,1.65) to[bend left=14] (3.25,-1.13) to[bend left=16] (0,0);
\node[left] at (0,-.15) {\sffamily A};
\node[above] at (1.3,1.75) {\sffamily B};
\node[below right] at (3.2,-1.1) {\sffamily C};
\end{tikzpicture}\end{minipage}
\noindent the ellipsoid surface in two \textls[120]{different} elliptic arcs. Without taking the geodesic lines as sides of the original triangle, the whole investigation would, as it were, lose its cleanliness\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\endgroup{}.\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotetext{\{You might perhaps answer: “precisely because no triangle arises, I would rather treat points”.\}}\GaussNewcommand{\thefootnote}{**)}\footnotetext{\{For what G[\textsc{auss}] means, this is a happily chosen expression. One word stands in place of a long circumlocution.\}}\endgroup

I can understand Mr. \textsc{Peters}'s remark only insofar as he will tolerate no triangles at all on the spheroid itself, but only systems of points. Only after a conformal representation of these has been carried onto the surface of the sphere are the points so represented to be joined by arcs of great circles into triangles. That I prefer my whole conception is a matter of taste, and rests in part also on the fact that that conformal transfer is only one of innumerably many possible modes of treatment, and that precisely for this reason I require that what is to be treated should already appear with a certain substantiality. Finally it may also be mentioned that those sides of the triangles on the spheroid, as shortest distances, always belong among the quantities whose determination is required.«
\clearpage\SourceLeaf{315}\HistoricalHead{306}{L}{VARIA.}
\{I confess to you openly, my dear Professor, that I share \textsc{Gauss}'s taste, but I do not believe that we do well. to carry the discussion further, since it concerns nothing essential and it is difficult to come to agreement on matters of taste, even when they relate only to \textls[120]{forms}\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{With \textls[120]{wines} it is still more difficult.}\endgroup.

\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .

\noindent\hspace*{\parindent}With cordial greetings\hfill Yours\hspace*{6em}\par
\noindent\hspace*{\parindent}Altona 1850, Jun. 6.\hfill \textsc{Schumacher}.\}\par

\bigskip
\begin{center}REMARKS.\end{center}
{\small
List of the places at which the letters printed above, in the edition by C. A. F. \textsc{Peters} of the
\begin{center}\textit{Briefwechsel zwischen C. F. Gauss und H. C. Schumacher}\\
Bde. I to VI, Altona 1860 to 1865,\end{center}
\noindent would have to be inserted.
\begin{center}
\begin{tabular}{r@{\qquad}r@{\ }l@{\ }r@{\quad}c@{\ }r@{\quad}c@{\quad}r}
1. & Bd. I, & S. & 336 & between No. & 189 & and & 190\\
2. & & S. & 418 & » & 228 & & 229\\
3. & II, & S. & 23 & » & 253 & & 254\\
4. & & S. & 224 & » & 374 & & 375\\
5. & & S. & 251 & » & 383 & & 384\\
6. & III. & S. & 56 & » & 533 & & 534\\
7. & & S. & 123 & belongs to No. & 564 & & \\
8. & & S. & 123 & between No. & 564 & and & 565\\
9. & & S. & 191 & belongs to No. & 603 & & \\
10. & & S. & 195 & » & 605 & & \\
11. & & S. & 198 & » & 608 & & \\
12. & & S. & 199 & between No. & 609 & and & 610\\
13. & & S. & 199 & » & 609 & & 610\\
14. & & S. & 199 & » & 609 & & 610\\
15. & & S. & 200 & belongs to No. & 611 & & \\
16. & & S. & 203 & between No. & 613 & and & 614\\
17. & & S. & 203 & » & 613 & & 614\\
18. & & S. & 203 & belongs to No. & 614 & & \\
19. & & S. & 226 & between No. & 630 & and & 631\\
20. & & S. & 369 & » & 691 & & 692\\
21. & & S. & 380 & » & 697 & & 698\\
22. & IV, & S. & 90 & belongs to No. & 789 & & \\
23. & & S. & 91 & between No. & 789 & and & 790\\
24. & & S. & 101 & belongs to No. & 798 & & \\
\end{tabular}
\end{center}
}
\clearpage\SourceLeaf{316}\HistoricalHead{307}{R}{REMARKS.}\HistoricalFoot{}{39*}
\begin{center}
\begin{tabular}{r@{\qquad}r@{\ }l@{\ }r@{\quad}c@{\quad}r@{\quad}c@{\quad}r}
25. & & S. & 103 & belongs to No. & 800 & & \\
26. & & S. & 105 & » & 801 & & \\
27. & & S. & 108 & \SourceUncertain{»}{» or ·} & 803 & & \\
28. & & S. & 109/10 & » & 804 & & \\
29. & & S. & 111,2 & » & 805 & & \\
30. & & S. & 118 & » & 808 & & \\
31. & & S. & 119 & » & 810 & & \\
32. & & S. & 150 & » & 834 & & \\
33. & & S. & 135 & between No. & 822 & and & 823\\
34. & & S. & 202 & » & 865 & & 866\\
35. & & S. & 263 & » & 906 & & 907\\
36. & & S. & 281 & » & 915 & & 916\\
37. & & S. & 281 & » & 915 & & 916\\
38. & & S. & 281 & & 915 & & 916\\
39. & & S. & 282 & \SourceUncertain{»}{» or ·} & 918 & & 919\\
40. & & S. & 282 & » & 918 & & 919\\
41. & & S. & 282 & » & 918 & & 919\\
\SourceUncertain{42.}{42. or 12.} & & S. & 284 & » & 919 & & 920\\
43. & V, & S. & 342 & » & 1171 & & 1172\\
44. & & S. & 424 & » & 1222 & & 1223\\
45. & VI, & S. & 4 & » & 1239 & & 1240\\
46. & & S. & 75 & » & 1283 & & 1284\\
47. & & S. & 81 & » & 1289 & & 1290.
\end{tabular}
\end{center}

These letters fall into three different kinds. Letters 1. to 6., 8., 19. to 21. and 44. to 47. were apparently not known at the time when the \textit{Briefwechsel} was printed. The letters or passages of letters 9. to 14. concern a dispute between \textsc{Bessel} and \textsc{Encke}, 15. two physicists who presumably came into consideration in 1838 as a replacement for \textsc{Wilhelm Weber}, 16. to 18. an offer of an honorarium by the publisher \textsc{Cotta}, 22. to 32. the dispute between \textsc{Lamont} and \textsc{Wilhelm Weber}, and they were suppressed by \textsc{Peters} out of consideration for the persons involved who were then still living (cf. the editor's preface, \textit{Briefwechsel} Bd. I, S. IV). Finally, letters 33. to 43., which essentially contain results of observations, were published by \textsc{Schumacher} in the Astronomische Nachrichten and, with the exception of letters 34. and 37., reprinted in volume VI of the Werke. In the foregoing, letters 34. and 37. are reproduced, and, of the others, the passages omitted by \textsc{Schumacher}.

The manuscripts of the letters, with the exception of those belonging to numbers 3., 4., 31. and 43., are in the \textsc{Gauss} Archive. The manuscripts of letters 34. and 43. are in the possession of the heirs of C. F. A. \textsc{Peters}; the printing is based on copies made by \textsc{Paul Stäckel}. --- Furthermore, a number of letters from \textsc{Gauss} to \textsc{Schumacher} are in the archive of the Danish Arc Measurement at Kopenhagen\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Cf. also the \textit{Vorwort des Herausgebers} by C. A. F. \textsc{Peters} in Bd. I of the \textit{Briefwechsel}, S. III.}\endgroup. These are, first, the letters of 22. 12. 1827 (printed in the \textit{Briefwechsel Gauss-Schumacher}, volume II, S. 141---145), of 7. 1. 1828 (printed ibid., S. 145---150), of 28. 1. 1828 (printed ibid., S. 152---155), of 17. 5. 1831 (printed ibid., S. 258---261) and of 25. 6. 1831 (printed ibid., S. 263---266). Further, there is in Kopenhagen the letter of 28. 11. 1824 (printed ibid., S. 1---4), and, of the letter of 10. 12. 27 (printed ibid., S. 135---139), the first part (in the printing S. 135---137,
\clearpage\SourceLeaf{317}\HistoricalHead{308}{L}{VARIA.}
\noindent line 10, ending with the words »subtract«), while the original of the second part (S. 137---139 of the printing) is in the \textsc{Gauss} Archive. Finally, however, the Danish Arc Measurement also possesses the letter of 23. 6. 1825 and an undated letter, both of which are missing from the printing and which are therefore reproduced above under 3. and 4. Comparison with letters Nos. 371---376 of the printing shows that the undated letter reached \textsc{Schumacher}'s hands on 21 or 22 January 1830. In the year 1920, through the kindness of the then director of the Danish Arc Measurement, F. A. \textsc{Buchwaldt}, photographic reproductions of all these letters were presented as a gift to the \textsc{Gauss} Archive.

The collection of the letters of \textsc{Gauss} to \textsc{Schumacher}, acquired from \textsc{Schumacher}'s heirs for the \textsc{Gauss} Archive in the year 1898 through the mediation of P. \textsc{Stäckel}, was later supplemented by letters 33. to 42., \SourceUncertain{45}{15}., 46. and 47., found in the files of the editorial office of the Astronomische Nachrichten; the manuscript of the letter of \textsc{Gauss} reproduced in excerpt in letter 47. from \textsc{Schumacher} to \textsc{Peters} is apparently lost.

\begin{flushright}\textsc{Schlesinger}.\end{flushright}
\clearpage\endgroup

%% ---- begin parts/varia_43_V_dirichlet_318_320.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{318}\NoSourceHead
\vspace*{0.3\textheight}
\pdfbookmark[0]{V. On the Correspondence Gauss-Dirichlet.}{en-div-varia_43_V_dirichlet_318_320-0}\hypertarget{en-div-varia_43_V_dirichlet_318_320-0}{}\zlabel{en-div-varia_43_V_dirichlet_318_320-0}\begin{center}\textbf{V.\ \ On the Correspondence Gauss-Dirichlet.}\end{center}
\begin{center}\textsc{Gauss} to P.\ G.\ \textsc{Lejeune Dirichlet}.\quad Göttingen, 2 November 1838.\end{center}
\indent No. V\,a.

I have still to render you, my most highly esteemed friend\SourceUncertain{,}{.} my most sincere thanks, both for the kind communication of your beautiful treatises and for the friendly lines with which you accompanied them. I must regret, however, that the hope held out to me of seeing you here has been frustrated for this time, all the more so as being together with you in this gloomy time would also have contributed to my own cheering up.

You mention in this connection the communication made earlier by me to Mr. \textsc{Krone} and the discretion imposed on him. I wish that you may not misinterpret the latter, and I therefore explain that, in indicating to him from the outset the expectation that nothing of it would be made \textls[120]{publicly} known, neither directly nor indirectly in consequence of further communication to others, I only wished to preserve for myself the possibility of publishing my investigations myself, a possibility which vanishes as soon as the working out has lost all charm for me. With pleasure I would develop the same subjects for you, for which, however, in any case \textls[120]{two} circumstances would have to combine: on your side a somewhat longer stay and on mine sufficient leisure (and cheerfulness) to bring the subjects into the order required for communication, which is all the more difficult since \textls[120]{little}, and \textls[120]{nothing ordered} at all, has been written down by me about them. I can assure you, however, that I myself ardently wish that circumstances may soon permit me the working out.
\clearpage\SourceLeaf{319}\HistoricalHead{310}{L}{VARIA.}
For the \textls[120]{very immediate} future, to be sure, I shall have to use the little time that is left to me by other business, which I must call nonscientific, for the completion of \textls[120]{another} investigation, which, meanwhile, will perhaps not be entirely without interest for you as well.

When you mention in your letter several subjects of higher arithmetic, my heart aches. For the higher I place this part of mathematics above all others, and have always placed it, the more painful it is to me that --- directly or indirectly through \textls[120]{external} circumstances --- I am so far removed from my favorite occupation. My theory of the number of classes of quadratic forms, which I already possessed in 1801, and to the working out of which I looked forward as to a particularly delightful task, I have had to postpone from one time to another. About 2 or 3 years ago, however, I believed I had found the right time, and at that time I actually already worked out a piece, on which occasion several interesting, entirely new things presented themselves to me (not in relation to the substance of the theory itself, which has been complete since 1801, but in relation to the truths leading or introductory to it). But unfortunately I had to break off the task again and have so far not been able to take it up again, however painful this has been to me. Surely you also know yourself, moreover, from much experience of your own what such \textls[120]{taking up again} means; it is not with it as with day-laborer's work, in which one can break off at any moment and begin again at any moment. It always requires first much exertion a[nd] much free time to bring everything back to its former freshness.

What you write about \textsc{Poinsot}'s or \textsc{Poisson}'s disputes concerning the attraction of elliptic spheroids has remained unknown to me. I did indeed notice, when leafing through the Com[p]tes Rendus, that such a dispute was being discussed, but I skipped these pages, since such squabbling is repugnant to me. Indeed, just as nothing is more gratifying to me than when I notice that someone cultivates science only for its own sake, so nothing is more repugnant to me than when persons whom I otherwise highly esteem for their talents display their pettiness of character.
\clearpage\SourceLeaf{320}\HistoricalHead{311}{R}{GAUSS TO DIRICHLET.}
Conveying to you heartfelt greetings from our beloved \textsc{Weber}, I commend myself to your kind remembrance

\noindent\hfill Most devotedly yours\hspace*{3em}

\noindent\hspace*{\parindent}Göttingen, 2 November 1838.\hfill C. F. \textsc{Gauss}.

\bigskip\bigskip
\begin{center}REMARKS.\end{center}
The letter reproduced above was, together with other papers belonging to the posthumous papers of \textsc{Dirichlet}, in the possession of the Göttingen professor \textsc{Leonard Nelson}, who died in October 1927, a great-grandson of \textsc{Dirichlet}, who shortly before his death informed one of us of the existence of this letter and authorized its printing in \textsc{Gauss}'s works. A photograph of the manuscript is now in the \textsc{Gauss} archive. --- As a reply to \textsc{Dirichlet}'s letter to \textsc{Gauss} of 9 September 1838, the letter belongs, in the printing of the \textit{Briefwechsels zwischen Lejeune Dirichlet und Gauss} in volume II of \textit{G. Lejeune Dirichlets Werken} (Berlin, 1897), S. 371--387, on S. 383, between letters V. and VI; cf. ibid. S. 371 the footnote of the editor \textsc{L. Fuchs}.

\begin{flushright}\textsc{Brendel}. \textsc{Schlesinger}.\hspace*{2em}\end{flushright}
\clearpage\endgroup

%% ---- begin parts/varia_43_VI_a_humboldt_321_328.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{321}\NoSourceHead
\pdfbookmark[0]{VI. On the Correspondence Gauss-A. v. Humboldt.}{en-div-varia_43_VI_a_humboldt_321_328-0}\hypertarget{en-div-varia_43_VI_a_humboldt_321_328-0}{}\zlabel{en-div-varia_43_VI_a_humboldt_321_328-0}\begin{center}\textbf{VI. On the Correspondence Gauss-A. v. Humboldt.}\end{center}

\bigskip
\begin{center}[1.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Alexander} v. \textsc{Humboldt}.\quad Göttingen, 13 June 1833.\end{center}

\indent No. 22a.

Long ago I ought to have offered you, my most deeply revered friend, my warmest thanks for your so exceedingly kind letter and for the effort, so honorable to me, which you took with the article in our local G[elehrten] A[nzeigen\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{See the letter of A. v. \textsc{Humboldt} to \textsc{Gauss} of 17 February 1833, \textit{Briefe zwischen A. v. Humboldt und Gauss}, edited by K. \textsc{Bruhns}, Leipzig 1877, S. 22---26. It concerns the notice of the treatise \textit{Intensitas vis magneticae terrestris ad mensuram absolutam revocata}, of 24 December 1832, Werke V, S. 293---304. The treatise itself appeared in the Commentationes soc. reg. sc. Gott. recentiores, vol. VIII, Werke V, S. 79---118.]}\endgroup]. I have delayed in doing so because I wished to be able to combine it with \textls[120]{definite} news of the local magnetic observatory. Some difficulties were placed in the way of its construction (although it was already approved in January) on the part of the town (the chosen site was disputed): now these have been removed, construction has begun and will, it is hoped, be completed in a short time. That public use has been made in Paris of the translation of which you deemed the said article worthy has not yet come to my knowledge. Meanwhile the treatise itself, although it is only to appear in the 8th volume of the Commentationes (and the 7th has not yet been issued, although it is finished), has nevertheless, by way of exception, already been printed, and I ask you to receive the enclosed copy with the goodwill to which you have accustomed me.

That the insignificant experiments which I had the pleasure of making at your house 5 years ago had turned me toward occupation with magnetism
\clearpage\SourceLeaf{322}\HistoricalHead{313}{R}{GAUSS TO HUMBOLDT.}\HistoricalFoot{XII.}{40}
\noindent I cannot, it is true, properly say, for in fact my \textls[120]{desire} for it is as old as my occupation with the exact sciences in general, thus well over 40 years; but I have the fault that I only like to occupy myself really eagerly with a matter when the means for a real penetration into it are at my disposal, a[nd] these were lacking earlier. The friendly relation in which I stand to our excellent \textsc{Weber}, his uncommonly great kindness in placing all the resources of the Physic[al] Cabinet at my disposal and in supporting me with his own wealth of practical ideas, first made the first steps possible for me, and yet the first impulse to them was again given by \textls[120]{you}, through a letter to \textsc{Weber} in which you (end of 1831) mentioned the establishments for observation of the daily variation set up under your auspices.

In the present year I have used my apparatus chiefly for electromagnetism, and further for induction, which can thereby be made measurable in the most beautiful way. Most recently we have been occupied with galvanomagnetic experiments on a large scale. A \textls[120]{wire connection} between the observatory a[nd] the Physical Cabinet has been set up; total length of wire about 5000 feet. Our \textsc{Weber} has the merit of having strung these wires (over the Johannis tower and the lying-in hospital) entirely alone. In doing so he showed indescribable patience. Almost countless times the wires, when they were already wholly or partly finished, were torn again (through mischief or accident). At last, for some days now, the connection has, as it seems, been \textls[120]{securely} established; instead of the earlier fine copper wire, somewhat thick iron wire (varnished) has been used. The effect is \textls[120]{very imposing}, indeed it is now too strong for my actual purposes. For I wish to try to use it for \textls[120]{telegraphic} signals, for which I have devised a method; there is no doubt that it will work, a[nd] indeed with one apparatus one letter will require less than 1 minute. If one wishes to set up several apparatus a[nd] circuits, one will be able, by division of the work, to attain any desired speed. A quite similar principle I recently applied to telegraphic signals with the heliotrope, Mr. Professor \textsc{Weber} observing. Although we were both still little practiced,
\clearpage\SourceLeaf{323}\HistoricalHead{314}{L}{MISCELLANEOUS.}
\noindent a phrase of 21 letters was nevertheless transmitted within about 7 minutes, a[nd] indeed in such a way that no ambiguity whatever occurred. Telegraphing with the heliotrope is applicable to any distance however great (wherever the earth offers an open view), but of course it is dependent on sunshine. However, the same would be done at night with lamps, and distances of 6 or more miles could readily be employed. On the other hand, telegraphing with electrogalvanism would be entirely independent of weather a[nd] time of day, and I am inclined to believe that one could employ enormous distances at one stroke. If only the costs could be provided for, I think one would be able to correspond \textls[120]{directly} from Göttingen to Hannover. I have myself had the idea whether in future, once railways are more general, one could not use the \textls[120]{tracks} themselves (whereby, to be sure, one would have to ensure lasting metallic contact between the individual rails) instead of the conducting wires. To be sure, it is probably to be feared that, if these tracks touch long stretches of damp earth, a large part, if not almost all, of the current is dispersed along the way; meanwhile only experience on a large scale can decide this. Some experiments that have a similar tendency we shall soon undertake.

I am writing this letter just in the midst of a series of experiments in which M[r.] Professor \textsc{Weber} in the Cabinet in manifold combinations of metals a[nd] liquids) sends galvanic currents through our wire circuit. in order to measure their strength on my apparatus. Half a dozen have been made, all of which (one excepted) far exceed the measuring capacity of my apparatus, i.~e. seem to give deflections of at least 1000 scale divisions, while my apparatus only goes from \(-640\) to \(+640\). Well, \textls[120]{such} a defect can surely be remedied (my multiplier has 160 windings; I need only substitute one of 50 or 30). During these experiments, however, I notice an unusually strong fluctuation of the needle; the declination has decreased in \textonequarter{} hour (from 6\textonehalf---6\textthreequarters{} o'clock, \Jupiter{} [Thursday] Jun. 13) by c[ir]ca 20 scale divisions (about \(7'20''\)); thus a magnetic storm somewhere; it is not an after-effect of the galvanic currents (which I should be inclined to regard altogether as imaginary), for my \textls[120]{two}
\clearpage\SourceLeaf{324}\HistoricalHead{315}{R}{GAUSS TO HUMBOLDT.}\HistoricalFoot{}{40*}
\noindent instruments show the same. I see (somewhat later \(7^{\mathrm{h}}\ldots 7\SourceUncertain{\tfrac{1}{2}}{\tfrac{1}{4}}^{\mathrm{h}}\)) that the needles turn back again almost as quickly.

Perhaps it is not uninteresting to you if I add that for those experiments no strong piles at all are necessary; indeed, at noon today an experiment was made with \textls[120]{one} pair of plates of only 1 inch diameter, where the result was nevertheless still far too strong. Moreover, this last circumstance is not as wonderful as it at first appears, for since here the great length of wire makes up by far the greatest part of the resistance, the resistance in the liquid, even with very small plates, is in comparison only a fraction of it, and the effect is therefore little stronger, however large the plates one might wish to take. It is different, however, if one connects \textls[120]{several} pairs (as a pile); then the effect is nearly proportional to the number of pairs of plates.

Just now \textsc{Weber} has informed me \textls[120]{which} combinations he has made (incidentally always small zinc a[nd] copper plates). In \textls[120]{four} experiments the result was immeasurably large for me; in these there were taken:
\begin{center}\begin{tabular}{@{}r@{\ \ }r@{\quad}c@{\quad}c@{\quad}r@{\ \ }l@{\quad}l@{\quad}c@{}}
1) & 10 & pairs of plates & with & 10 & p[er] & c[ent] & salt water\\[2pt]
2) & 20 & \textemdash & \textemdash & 10 & p. & c. & \textemdash\\[2pt]
3) & 10 & \textemdash & \textemdash & 20 & p. & c. & \textemdash\\[2pt]
4) & 5 & \textemdash & \textemdash & 20 & [p. & c.] & \textemdash
\end{tabular}\end{center}
\noindent In a fifth experiment, on the other hand, the effect was indeed at first also still too strong, but after some minutes the force had decreased so far that it became measurable: it amounted to 602 scale divisions (\(3^0\,40'\)), in this case there were taken
\begin{center}\begin{tabular}{@{}r@{\ \ }r@{\quad}c@{\quad}c@{\quad}r@{\ \ }l@{\quad}l@{\quad}c@{}}
5) & 5 & pairs of plates & with & 10 & p. & c. & salt water.
\end{tabular}\end{center}
\noindent Most remarkable was the sixth experiment, in which the deflection was only moderate, but, strangely enough, the intensity constantly \textls[120]{grew} from 80 to 160 scale divisions (\(\tfrac{1}{2}\) degree\,—\,1 degree). In this experiment 10 pairs of plates were used, but the quite new cloth disks were soaked only with \textls[120]{distilled} water. Tomorrow we shall continue these experiments, and also try a new mode of telegraphing which has meanwhile occurred to me. But I must not weary you any longer with my thoughts, which in part still lack maturity,
\clearpage\SourceLeaf{325}\HistoricalHead{316}{L}{MISCELLANEOUS.}
\tolerance=9999\emergencystretch=6em
\noindent and I close, commending myself most earnestly and obediently to the continuance of your goodwill:

\indent Göttingen, the 13th of June 1833.\hfill C. F. \textsc{Gauss}.

\bigskip\Needspace{13\baselineskip}
\begin{center}[2.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Alexander} v. \textsc{Humboldt}.\quad Göttingen, 9 July 1845.\end{center}
\noindent\hspace*{3\parindent}No. 35a.

\noindent\hspace*{8\parindent}Most highly revered friend and patron!

Since I have been requested by the circular of the Royal Prussian Commission of the Order of 7 June of this year to submit by the 14th of this month a consultative vote concerning the re-conferral of the Order pour le mérite in place of the late Professor A. W. v. \textsc{Schlegel}: I do not fail to place for it
\begin{center}Professor \textsc{Dirichlet} in Berlin\end{center}
\noindent in nomination. To my knowledge he has, it is true, not yet published any large work at all, and his individual papers, too, do not yet exactly fill a large volume. But they are jewels, and one does not weigh jewels on the shopkeeper's scales.

The request did indeed enjoin that the proposals be made \textls[120]{independently} \penalty0 \textls[120]{of} \penalty0 \textls[120]{every} \penalty0 \textls[120]{consideration}; but from the context it nevertheless seems to follow that what is meant by this is, in the first place, that the new knight may very well belong to an entirely different field from the departed one. Should that injunction, however, have to be taken quite literally, namely independently of \textls[120]{every} consideration, hence also of whether there be any prospect that the proposal, however unusual it may be, could be acted upon, then I confess that the choice between Mr. \textsc{Dirichlet} and Mr. \textsc{Eisenstein} would have been difficult for me, since the works of the latter deserve in full measure the same predicate as those of the former. I have believed, however, that I must in any case express this confession here, in order thereby now to reciprocate the recommendation with which you accompanied the highly gifted young man to Göttingen a year ago[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{See A. v. \textsc{Humboldt}'s letter of 14 June 1844, \textit{Briefe zwischen A. v. Humboldt und Gauss}, edited by K. \textsc{Bruhns}, Leipzig 1877, S. 51.]}\endgroup].
\tolerance=1000\emergencystretch=3em
\clearpage\SourceLeaf{326}\HistoricalHead{317}{R}{GAUSS TO HUMBOLDS.}
Since that letter of recommendation I have had no direct news from you\SourceUncertain{,}{.} my revered friend\SourceUncertain{,}{.} but have often found mention in public papers of your longer journeys, from which I have joyfully concluded that you continue in good health. Of myself I cannot boast quite the same. I would gladly have made the journey to Cambridge, but (admittedly alongside other reasons as well) concern for my health kept me from it, and I now rejoice in this renunciation, since this year's summer is turning out so terribly hot that even to me\SourceUncertain{,}{.} where I may remain within my own four walls, it becomes almost unbearable. The thunderstorm that set in here last night seems to bring some relief. \textsc{Weber} has, since he left Göttingen in 1843, often gladdened me with a visit, most recently a month ago. But that is no substitute for his lost, wandering presence, and my occupations with the branch of the natural sciences that had formerly become so dear to me have since that time been very much restricted or suspended.

At present, moreover, I am occupied with an entirely heterogeneous work, which has little that is attractive for the mind and demands a very great expenditure of time, which I nevertheless make gladly, since it concerns an important institution of the university[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{This concerns the professors' widows' fund at Göttingen. See 'the \textit{Votum} of \textsc{Gauss} in the written vote in the university senate of 9 January 1845, printed Werke IV, S. 119—125, and the \textit{Untersuchung des gegenwärtigen Zustandes der Professorenwitwenkasse zu Göttingen}, printed ibid. S. 125—188.]}\endgroup] to which for 38 years I have owed my outward position.

Continue to keep in kind remembrance
\begin{flushright}your\hspace*{10em}\\
devoted admirer\hspace*{3em}\end{flushright}
\noindent\hspace*{\parindent}Göttingen 9 July 1845.\hfill C. F. \textsc{Gauss}.\hspace*{1em}

\bigskip\Needspace{8\baselineskip}
\begin{center}[3.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Alexander v. Humboldt}.\quad Göttingen, 28 February 1851.\end{center}
\noindent\hspace*{3\parindent}Nr. 39\,a.\par
Forgive, my highly revered friend, the delay of my reply to your kind letter. I first had a search made in our library for
\clearpage\SourceLeaf{327}\HistoricalHead{318}{L}{VARIA.}
\noindent the book in question, although, to my great regret, in vain[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{In the margin there stands in \textsc{Alexander} v.\ \textsc{Humboldt}'s hand:] On account of the silly planetary law of \textsc{Titius} and \textsc{Bode} I wanted to have a translation of [\textsc{Charles}] \textsc{Bonnet} [\textit{Contemplation de la Nature}, Amsterdam 1764---65] by \textsc{Titius} of 1772.}\endgroup]. It is a principle of our library not to acquire translations of such works of which it possesses the originals, and [it] is departed from only rarely. Equally unsuccessful so far have been my efforts to track the book down in a private collection. Perhaps attempts in Leipzig or Wittenberg would offer more hope.

The news of your ever undisturbed well-being gives me great joy. Who could be more worthy of such rare good fortune than you. I myself cannot say the same of myself. To be sure, for many years I have had no actual illness. On the other hand, for just as long I have seen all sorts of small ailments grow ever greater, among others an insomnia that has become almost absolute. Connected with this is the ever more imperative necessity of the utmost care and of the most uniform way of life of all, and the greatest sensitivity to external influences, psychic ones above all included. Thus I have been greatly bowed down by the two losses suffered in the last two months, of \textsc{Schumacher} and \textsc{Goldschmidt}[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{H.~C.~\textsc{Schumacher} died on 28 December 1850 in Altona, C.~W.~B.~\textsc{Goldschmidt}, observer at the observatory and extraordinary professor at the University of \SourceUncertain{Göttingen}{Gottingen}, there on 15 February 1851.]}\endgroup], and do not know\SourceUncertain{,}{.} whether I shall be able to find a replacement for the latter.

Yet I was also moved by the passing of \textsc{Jacobi}[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{C.~G.~J.~\textsc{Jacobi} died on 18 February 1851 in Berlin.]}\endgroup], almost simultaneous with that of the latter, although he had stood much less close to me. I have always held his position in science to be a very high one. To you in any case it must be a pleasant feeling that it was you who first brought his talent forward and were able to be an effective support to him in so many vicissitudes (in which I gladly attribute his aberrations in the last years preferably to his sickly condition). Some share I do not let be taken from myself either, and I still think with pleasure of the fact that I was the one who \textls[120]{first} recommended to you the young man, then 21 years old, as indeed I still keep (among all the others) also your
\clearpage\SourceLeaf{328}\HistoricalHead{319}{R}{GAUSS TO HUMBOLDT.}
\noindent letter written at the beginning of 1827[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{See the letter of A. v. \textsc{Humboldt} to \textsc{Gauss} of 16 February 1827, \textit{Briefe zwischen A. v. Humboldt und Gauss}, edited by K. \textsc{Bruhns}, Leipzig 1877, S. 19, 20.]}\endgroup], in which you \textls[120]{thank} me for having drawn your attention to this budding talent.

After such a departure I cannot possibly refrain from thinking \textls[120]{of an entirely similar and certainly no lesser} talent. Presumably that, after all, offers the easier possibility of giving young \textsc{Eisenstein} a better position, and I would certainly beg you most urgently of all to exert yourself most vigorously on his behalf, if I did not have to believe that this would be entirely superfluous. For I know indeed that you formerly bestowed your goodwill generously on this \textls[120]{highly gifted young man}, and I consider it impossible\SourceUncertain{.}{,} that it could have been weakened by anything in later times.

If you fully knew\SourceUncertain{.}{,} how much the receipt of every direct communication refreshes and gladdens me, you would soon again prepare such a feast day

\noindent\hfill for your faithfully devoted\hspace*{4em}\par
\noindent\hspace*{2\parindent}Göttingen 28 February 1851.\hfill C. F. \textsc{Gauss}.\hspace*{1em}\par

\bigskip
\begin{center}REMARKS.\end{center}
{\small The manuscripts of the first and third of the three preceding letters are in the possession of the State Library in Berlin, photographic reproductions are in the \textsc{Gauss} Archive; of the second, on the other hand, only a copy deriving from the posthumous papers of C. G. J. \textsc{Jacobi} is known. In the \textit{Briefen zwischen A. v. Humboldt und Gauss}, Leipzig 1877, edited by K. \textsc{Bruhns} for the hundredth anniversary of \textsc{Gauss}'s birth on 30 April 1877, the preceding letters would have to be inserted at the following places: 1. on S. 26 between Nrn. 22 and 23; 2. on S. 51 between Nrn. 35 and 36; 3. on S. 59 between Nrn. 39 and 40. --- Whereas in the said collection of letters 30 letters of A. v. \textsc{Humboldt} to \textsc{Gauss} are \SourceUncertain{reproduced}{reproduced}, the number of letters of \textsc{Gauss} to A. v. \textsc{Humboldt} amounts to only 4, so that with those published here for the first time a total of 7 letters of \textsc{Gauss} to A. v. \textsc{Humboldt} are now known. \textsc{Bruhns} says about this in his \textit{Preface}: »The small number of letters of \textsc{Gauss} to A. v. \textsc{Humboldt} has its reason in the fact that \textsc{Humboldt} destroyed all letters to himself that he did not directly use as manuscript.«\par
\noindent\hfill\textsc{Brendel}.\ \ \textsc{Schlesinger}.\hspace*{1em}\par}

\vspace{2\baselineskip}
\begin{center}\rule{4cm}{0.4pt}\end{center}
\clearpage\endgroup

%% ---- begin parts/varia_43_VII_w_humboldt_329_331.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{329}\NoSourceHead
\pdfbookmark[0]{VII. On the Correspondence Gauss-W. v. Humboldt.}{en-div-varia_43_VII_w_humboldt_329_331-0}\hypertarget{en-div-varia_43_VII_w_humboldt_329_331-0}{}\zlabel{en-div-varia_43_VII_w_humboldt_329_331-0}\begin{center}\textbf{VII. On the Correspondence Gauss-W. v. Humboldt.}\end{center}

\begin{center}\textsc{Gauss} to \textsc{Wilhelm v. Humboldt}.\quad Göttingen, 24 May 1810.\end{center}

\noindent\hspace*{4em}No. 5a.

\noindent\hspace*{7em}Highborn

\noindent\hspace*{14em}Most highly esteemed Privy State Councilor.

Above all I must apologize to Your Excellency for answering so late your[e] letter, which is in so many respects most agreeable to me. A journey, which I began toward the end of April, from which I returned only a few days ago and during which I had no letters forwarded to me, because at first I had imagined its duration to be much shorter, will justify me in this before you[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{Gauss} was in Braunschweig in the period between about 20 April and 15 May.]}\endgroup].

I wished I could find words to tell you fully how dear to me are both the honorable opinion that you have of me and the proposal made in your letter. Just as working on my own in my favorite sciences has always been my highest enjoyment, so it has always been my highest wish to be in a position where, wholly and undisturbed by secondary occupations, which I have always regarded as a kind of sacrifice\SourceUncertain{,}{.} I could devote myself to my inclination. The position that you offer me in Berlin would entirely fulfill my wishes. I say, I wished I could find words that would fully express how deeply I feel what has just been said, so as not to be misjudged by you when I must add that \textls[120]{for the present} \textbf{moment} there are circumstances in my personal situation which force from me the wish to postpone still the decision whether I am to see my dearest hope fulfilled.
\clearpage\SourceLeaf{330}\HistoricalHead{321}{R}{GAUSS TO W. V. HUMBOLDT.}\HistoricalFoot{XII.}{41}
Among these circumstances, the one in which I stand toward our government might well not be so difficult to resolve. I have no complaint about it; only recently, on the occasion of another call, it made me partly such improvements, partly such assurances, that, once the latter had been carried out, I would, through what I receive directly from the government, be still about 100 \Thaler{} better off than in Berlin according to the offers made. If I now add to this, first, that living in Berlin is certainly more expensive than here, and second, that here a very considerable widow's pension (300 \Thaler{} in treasury coin) has been assured to me from the outset, which, in case I die without leaving a widow, passes to my children who are not yet grown: then I could not well justify it[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{The manuscript has \textls[120]{könnte}.]}\endgroup] to our government now, if I insisted on leaving G[öttingen] in order in a certain respect to worsen my position. \textls[120]{These} difficulties, however, could probably be removed after some time, in view of the hints that you have given me, and secondly in view of the slowness with which, as I fear, the assurances indicated above (construction of our new observatory) will be fulfilled, when perhaps precisely this slowness would form a part of my justification. I must add that practical-astronomical occupations do indeed have an uncommonly high attraction for me, yet always only a much smaller one than theoretical work.

A second difficulty lies in my personal family circumstances[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{\textsc{Gauss} was at that time engaged to \textsc{Minna Waldeck}, later his second wife. Cf. \textit{Carl Friedrich Gauss und die Seinen}, edited by \textsc{Heinrich Mack}, Braunschweig 1927, S. 65\,ff.]}\endgroup]. It pains me, since you do not know me at all as regards my way of thinking, that I do not know whether you will believe in my sincerity when I assure you that in all human probability these circumstances, which I admittedly cannot touch upon more closely, do not stand absolutely in the way of my separation from Göttingen at all, but rather after some time will perhaps even contribute to it. It \textls[120]{may} be that this point in time arrives \textls[120]{very soon}; but I would be staking too much if I wanted to venture the decision already now.

Given the great attraction that the position in B[erlin] would
\clearpage\SourceLeaf{331}\HistoricalHead{322}{L}{VARIA.}
\noindent have for me personally, you will readily believe that I, if you do not now require a decisive answer and continue to preserve your kind sentiments toward me, I shall do everything that I can and may in order to prepare for myself the fulfillment of my wishes.

Not only would it be very flattering for me, but it would already become a kind of bond between me and the Academy, if the latter were inclined \textls[120]{in the meantime} to admit me as its foreign member.

Accept once more the expression of my highest veneration and of the liveliest gratitude from

\medskip
\noindent\hspace*{.45\linewidth}Your Excellency's\par
\noindent\hspace*{.6\linewidth}most humble servant\par
\noindent\hspace*{\parindent}Göttingen, 24 May 1810.\hfill C. F. \textsc{Gauss}.\par

\bigskip\bigskip
\begingroup\small
\begin{center}REMARK.\end{center}
The preceding letter, whose original is in the \textsc{Darmstädter} collection of the State Library in Berlin (the \textsc{Gauss} Archive possesses a photographic reproduction), represents \textsc{Gauss}'s reply to the two letters of \textsc{Wilhelm} v. \textsc{Humboldt} of 25 and 27 April 1810, which are printed in the collection \textit{Briefe zwischen A. v. Humboldt und Gauss,} Leipzig 1877, as Nos. 1 and 5, S. 3 to 5, and whose originals are present in the \textsc{Gauss} Archive.

Letter No. 5 of 27 April 1810 is written in W. v. \textsc{Humboldt}'s own hand, while that of 25 April (No. 4), the »enclosure« of the former, the official letter of the »Section for Public Instruction in the Ministry of the Interior«, is written in the hand of a chancery clerk and only signed by \textsc{Humboldt}. --- In the printing of letter No. 5, loc. cit., S. 4, 5, there are several deviations from th\SourceUncertain{e}{\textperiodcentered} manuscript which evidently rest on misreadings and which, since they distort the sense, may be corrected here.

On S. 4, lines 12, 13 of the letter text proper must read:

\noindent»to win, I need not \textls[120]{justify} [instead of »excuse«]\SourceUncertain{,}{.} he is too just in every respect. \textls[120]{But} [instead of »My«] duty it is to tell you why«.

On S. 5, lines 14, 15 must read:

\noindent to turn to me. You can surely be convinced\SourceUncertain{'}{} that \textls[120]{whatever} [instead of »it never ever«] could be done, \textls[120]{by me} [instead of »and never«] would be done. But«

and line 22 of the same page:

\noindent»esteem highly, it would be \textls[120]{for me} [instead of »never«] in itself impossible \textls[120]{to speak otherwise} [instead of »to fall out«], and«\hfill\textsc{Brendel}.\quad\textsc{Schlesinger}.\par
\endgroup

\medskip
\begin{center}\rule{4cm}{0.4pt}\end{center}
\clearpage\endgroup

%% ---- begin parts/varia_43_nachtrag_kellner_332_334.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{332}\NoSourceHead\HistoricalFoot{}{41\textsuperscript{*}}
\vspace*{8\baselineskip}
\pdfbookmark[0]{Supplement to No. 29.}{en-div-varia_43_nachtrag_kellner_332_334-0}\hypertarget{en-div-varia_43_nachtrag_kellner_332_334-0}{}\zlabel{en-div-varia_43_nachtrag_kellner_332_334-0}\begin{center}\textbf{Supplement to No. 29.}\end{center}
\begin{center}\textsc{Gauss} to \textsc{Carl Kellner}.\quad Göttingen, 14 March 1850.\end{center}
\noindent\hspace*{10em}Well-born\\
\hspace*{10em}Most highly esteemed Sir.\par
I surely may not postpone any longer informing you of the safe receipt of the eyepiece that you kindly sent here, although the causes that have occasioned a delay of such a notice still continue even now. I set my mind at rest about this involuntary delay somewhat more easily because it seems probable to me that you have already learned of its safe arrival in an indirect way. For I had incidentally written a couple of words to Mr. Confer[ence] Councilor \textsc{Schumacher} in Altona about its performance, as far as I had tested it, and concluded from his answer that he too would presumably have a sample sent to him by you.

The causes of my delayed answer are, moreover, the following. I first had a mounting made in order to be able to screw your eyepiece onto the 6\,foot \textsc{Merz} telescope, and the completion of this mounting dragged on longer than I had expected. Then our unfavorable winter weather has been almost more persistent this year than I can remember from any earlier year, and it still continues now. In addition, toward the end of the winter semester, the press of many kinds of business, which only in the vacation will first allow me somewhat more free time (although this too is already occupied in advance by much that has been repeatedly put aside).

So it has come about that, apart from one test on a terrestrial object, I have so far been able to make only a single one in the sky, on the
\clearpage\SourceLeaf{333}\HistoricalHead{324}{L}{VARIA.}
\noindent moon, and that moreover under unfavorable circumstances, namely at a very high altitude and with undulating air. What I have found consists in the following: the eyepiece, fitted to this telescope, magnifies 96\,times, and is thus in this respect entirely equal to the one existing \textsc{Merz} eyepiece. In the distinctness and freedom from color of the image I have not been able to notice any decided inequality. But your eyepiece has a field of view of \(27'\,30''\) diameter, the \textsc{Merz} one only \(18'\,25''\). The area of the field of view of your eyepiece is therefore more than twice as large as that of the \textsc{Merz} one at equal magnification. The distinctness of vision in your eyepiece is, if not entirely, then certainly almost entirely equally good up to the edge of the field of view. The same, to be sure, I must also say of the \textsc{Merz} one; but one may well \textls[120]{assume} with certainty that, if a diaphragm with such an aperture were fitted to the latter that the field also had \(27'\,30''\) diameter, the distinctness a[nd] freedom from color would show a considerable decrease toward the edge.

This is all that I can say about your eyepiece so far. I wish to keep it for the \textls[120]{observatory}, for which purpose, however, it is \textls[120]{necessary} that you send me a formal receipt:
\begin{list}{}{\setlength{\leftmargin}{3em}\setlength{\topsep}{0pt}}\item[]»that for an eyepiece supplied to the Royal Observatory a[t] G[öttingen],\\
»an orthosc[opic] one, you had been paid the price of .\ .\ .\ by me\\
»in full.\end{list}
\noindent In case you do not prefer another way of collecting this price, I then also have no objection to your drawing it by postal cash on delivery.

Later on one might perhaps also think of a further use of your arrangement on other instruments, particularly on those where a greatly enlarged field of view is of special importance (thus chiefly on comet seekers).

That you, moreover, still keep the composition of the double lens secret at present is indeed something to which one cannot deny you the right; but I doubt whether it is exactly to your advantage. For, firstly, many a person might thereby rather be moved to mistrust, and secondly it cannot be at all difficult to find out this composition if one possesses a specimen, even without separating the compound lens. In fact I myself had measured the radii
\clearpage\SourceLeaf{334}\HistoricalHead{325}{R}{GAUSS TO KELLNER.}
\noindent of the 4 accessible surfaces immediately after receipt, a[nd] likewise the focal lengths of the two lenses separately and that of the whole; I wanted to send you the numbers for any comparison you might like, but cannot find the sheet at this moment. One will now easily be able to determine by calculation how, those quantities being regarded as given, the compound lens must be curved at the separating surface in order to produce the best possible effect. For the present, to be sure, I lack the time for it.

\noindent\hspace*{3em}With high esteem I remain Your Honor's\par
\noindent\hfill most obedient servant\hspace*{7em}\par
\noindent\hspace*{3em}Göttingen, 14 March 1850.\hfill C. F. \textsc{Gauss}.\hspace*{1em}\par

\bigskip\bigskip
\begin{center}REMARK.\end{center}
{\small Among the letters of \textsc{Gauss} »to unknown recipients« kept in the \textsc{Gauss} archive there was found, after No. 29 of the \textit{Varia} (see above S. 149---151) had already been printed, a copy of the above letter made by E. \textsc{Schering}, which, since it contains the passage reproduced above on S. 150 under [4.] from the Giessen annual report for 1849 (with some minor deviations), but also by the rest of its contents, was undoubtedly addressed to C. \textsc{Kellner} in Wetzlar. Nothing could be ascertained about the whereabouts of the manuscript.\par
\noindent\hfill\textsc{Brendel}.\quad\textsc{Schlesinger}.\hspace*{1em}\par}

\vspace{6\baselineskip}
\begin{center}\rule{0.3\textwidth}{0.4pt}\end{center}
\clearpage\endgroup

%% ---- begin parts/varia_register_335_342.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{335}\NoSourceHead
\pdfbookmark[0]{Index to the Varia.}{en-div-varia_register_335_342-0}\hypertarget{en-div-varia_register_335_342-0}{}\zlabel{en-div-varia_register_335_342-0}\begin{center}{\Large\textbf{Index to the Varia.}}\end{center}

\noindent\hfill{\footnotesize\textbf{Page}}

\noindent 1. \textls[200]{From the correspondence between \textsc{Gauss} and \textsc{Hansen}}\dotfill 3

\noindent\hspace*{1.2em}\textsc{Hansen} to \textsc{Gauss}, 27. Nov. 1825\dotfill 3

\begingroup\leftskip=4em\noindent On map projections.\quad A passage of the \textit{Encyclop. Britannica}.\par\endgroup

\noindent\hspace*{1.2em}\textsc{Gauss} to \textsc{Hansen}, 11. Dec. 1825\dotfill 6

\begingroup\leftskip=4em\noindent Similarity of the smallest parts in mapping.\quad Higher levels of arithmetical operations.\quad General theory of surfaces.\quad Metaphysics of the theory of space.\par\endgroup

\medskip
\noindent 2. \textls[200]{Problem}\dotfill 10

\begingroup\leftskip=4em\noindent Solution of a system of equations.\par\endgroup

\medskip
\noindent 3. \textls[200]{Relations between the sums of the numbers and of their cubes}\dotfill 11

\noindent\hspace*{1.2em}\textsc{Gauss} to \textsc{Schumacher}, 26. Sept. 1844\dotfill 11

\begingroup\leftskip=4em\noindent Proof of the equation \((\Sigma a)^2=1+8+\cdots+(a-1)^3+a^3\).\par\endgroup

\noindent\hspace*{1.2em}\textsc{Schumacher} to \textsc{Gauss}, 12. April 1847\dotfill 12

\begingroup\leftskip=4em\noindent On a remark of \textsc{Jacobi}.\par\endgroup

\medskip
\noindent 4. \textls[200]{\textsc{Euler}ian (magic) squares}\dotfill 13

\noindent\hspace*{1.2em}\textsc{Schumacher} to \textsc{Gauss}, 12. March 1842\dotfill 13

\noindent\hspace*{1.2em}\textsc{Gauss} to \textsc{Schumacher}, 2. April 1842\dotfill 14

\begingroup\leftskip=4em\noindent \textsc{Euler}ian squares of 16 elements.\quad Their relation to the magic squares.\par\endgroup

\noindent\hspace*{1.2em}\textsc{Schumacher} to \textsc{Gauss}, 5. April 1842\dotfill 15

\noindent\hspace*{1.2em}\textsc{Schumacher} to \textsc{Gauss}, 10. August 1842\dotfill 16

\begingroup\leftskip=4em\noindent On conjectures of \textsc{Clausen}.\par\endgroup

\medskip
\noindent 5. \textls[200]{Eight queens problem}\dotfill 19

\noindent\hspace*{1.2em}\textsc{Gauss} to \textsc{Schumacher}, 1. Sept. 1850\dotfill 19

\begingroup\leftskip=4em\noindent Formulation of the problem.\quad Finds 76 solutions.\par\endgroup

\noindent\hspace*{1.2em}\textsc{Schumacher} to \textsc{Gauss}, 4. Sept. 1850\dotfill 20

\noindent\hspace*{1.2em}\textsc{Gauss} to \textsc{Schumacher}, 12. Sept. 1850\dotfill 20

\begingroup\leftskip=4em\noindent Questions of symmetry.\par\endgroup

\noindent\hspace*{1.2em}\textsc{Schumacher} to \textsc{Gauss}, 24. Sept. 1850\dotfill 21

\noindent\hspace*{1.2em}\textsc{Gauss} to \textsc{Schumacher}, 27. Sept. 1850\dotfill 22

\begingroup\leftskip=4em\noindent Arithmetical criterion.\quad Application of complex quantities.\par\endgroup

\medskip
\noindent 6. \textls[200]{Interpolation method for half intervals of the argument}\dotfill 29

\begingroup\leftskip=4em\noindent From \textsc{Schumacher-Warnstorff}, \textit{Sammlung von Hülfstafeln}, 1845.\par\endgroup

\medskip
\noindent 7. \textls[200]{Mechanical quadrature}\dotfill 31

\noindent\hspace*{1.2em}\textsc{Bessel} to \textsc{Gauss}, 10. Jan. 1816\dotfill 31

\noindent\hspace*{1.2em}\textsc{Gauss} to \textsc{Bessel}, 27. Jan. 1816\dotfill 31

\begingroup\leftskip=4em\noindent Application to the perturbations of Pallas.\par\endgroup
\clearpage\SourceLeaf{336}\HistoricalHead{327}{R}{INDEX TO THE VARIA.}
\noindent\hangindent=2.5em\hangafter=1\makebox[2.5em][l]{8.}\textls[200]{On \textsc{Weidenbach}'s tables for the difference of the logarithms of the sum and the difference of two numbers}\dotfill\ 33\par
\noindent\hspace*{2.5em}\textsc{Gauss} to \textsc{Schumacher}, 4. March 1829\dotfill\ 33\par
\noindent\hspace*{2.5em}Preface to \textsc{Weidenbach}'s table\dotfill\ 35\par
\smallskip
\noindent\makebox[2.5em][l]{9.}\textls[200]{Practice of numerical computation}\dotfill\ 37\par
\noindent\hspace*{2.5em}\textsc{Schumacher} to \textsc{Gauss}, 13. Nov. 1841\dotfill\ 37\par
\noindent\hspace*{2.5em}\textsc{Gauss} to \textsc{Schumacher}, 6. Jan. 1842\dotfill\ 37\par
\noindent\hspace*{6em}Use of higher arithmetic in computing.\par
\smallskip
\noindent\hspace*{2.5em}\textsc{Gauss} to \textsc{Schumacher}, 3. Oct. 1844\dotfill\ 38\par
\noindent\hspace*{6em}Adding and subtracting from left to right.\par
\smallskip
\noindent\hspace*{2.5em}\textsc{Schumacher} to \textsc{Gauss}, 30. June 1840\dotfill\ 39\par
\noindent\hspace*{6em}On \textsc{Dase}.\par
\smallskip
\noindent\hspace*{2.5em}\textsc{Gauss} to \textsc{Schumacher}, 6. July 1840\dotfill\ 40\par
\noindent\hspace*{6em}Proof that the \((4n+1)\)th power of a number has the same units digit as the number itself.\par
\smallskip
\noindent\hspace*{2.5em}\textsc{Gauss} to \textsc{Schumacher}, 10. April 1847\dotfill\ 41\par
\noindent\hspace*{6em}On \textsc{Dase}.\quad On counting in rhythm.\par
\smallskip
\noindent\hspace*{2.5em}\textsc{Gauss} to \textsc{Schumacher}, 16. April 1847\dotfill\ 42\par
\noindent\hspace*{6em}On \textsc{Dase}.\quad Factor tables.\par
\smallskip
\noindent\hspace*{2.5em}\textsc{Gauss} to \textsc{Zacharias Dase}, 7. Dec. 1850\dotfill\ 44\par
\noindent\hspace*{6em}From the preface to \textsc{Dase}'s \textit{Faktorentafeln,} 1862.\par
\smallskip
\noindent\makebox[2.5em][l]{10.}\textls[200]{Three notes on the calculus of variations}\dotfill\ 49\par
\noindent\hspace*{2.5em}The homogeneous body of greatest attraction\dotfill\ 49\par
\noindent\hspace*{6em}Treatment of four problems relating to it.\par
\noindent\hspace*{2.5em}On the calculus of variations\dotfill\ 50\par
\noindent\hspace*{6em}Derivation of the differential equation for the problem of making \(\int nds\) a minimum.\par
\noindent\hspace*{2.5em}Problem\dotfill\ 51\par
\noindent\hspace*{6em}Determination of the elastic curve.\par
\smallskip
\noindent\makebox[2.5em][l]{11.}\textls[200]{Area of a polygon of \(n\) sides}\dotfill\ 53\par
\noindent\hspace*{6em}General area formula, also for self-intersecting polygons.\par
\smallskip
\noindent\makebox[2.5em][l]{12.}\textls[200]{Geometrical problem}\dotfill\ 54\par
\noindent\hspace*{2.5em}\textsc{Schumacher} to \textsc{Gauss}, 17. Oct. 1847\dotfill\ 54\par
\noindent\hspace*{6em}Problem of the three marksmen from \textsc{Kastner}'s \textit{Geschichte der Mathematik.}\par
\noindent\hspace*{2.5em}\textsc{Gauss} to \textsc{Schumacher}, 21. Oct. 1847\dotfill\ 55\par
\noindent\hspace*{6em}Arithmetical solution of the problem.\par
\smallskip
\noindent\makebox[2.5em][l]{13.}\textls[200]{On the metaphysics of mathematics}\dotfill\ 57\par
\noindent\hspace*{6em}Quantity, number, unit.\quad Arithmetic, geometry.\quad Whole and part.\quad The four species.\par
\smallskip
\noindent\makebox[2.5em][l]{14.}\textls[200]{On philosophers.}\quad\textls[200]{Center of gravity of a body}\dotfill\ 62\par
\noindent\hspace*{2.5em}\textsc{Schumacher} to \textsc{Gauss}, 29. Oct. 1844\dotfill\ 62\par
\noindent\hspace*{6em}On a passage in \textsc{Wolf}'s \textit{Anfangsgründen der Mathematik.}\par
\noindent\hspace*{2.5em}\textsc{Gauss} to \textsc{Schumacher}, 1. Nov. 1844\dotfill\ 62\par
\noindent\hspace*{6em}Confusion in concepts and definitions among some philosophers.\par
\smallskip
\noindent\makebox[2.5em][l]{15.}\textls[200]{Equation of the center according to \textsc{Ulughbe} in thirds of time}\dotfill\ 64\par
\noindent\hspace*{6em}Application of the method of least squares in the year 1799.
\clearpage\SourceLeaf{337}\HistoricalHead{328}{L}{VARIA.}
\tolerance=9999\emergencystretch=6em
{\leftskip=1.8em\noindent\llap{\makebox[1.8em][l]{16.}}\textls[200]{A} \penalty0 \textls[200]{letter} \penalty0 \textls[200]{to} \penalty0 \textls[200]{\textsc{Encke}.}\dotfill\ 69\par}
{\leftskip=1.8em\noindent\textsc{Gauss} to \textsc{Encke}, 9. July 1826\dotfill\ 69\par}
{\leftskip=4.5em\noindent On the \textit{Supplementum theoriae combinationis observationum.} Difficulty of the choice of notations.\ \ On \textsc{Dirichlet}.\par}
\smallskip
{\leftskip=1.8em\noindent\llap{\makebox[1.8em][l]{17.}}\textls[200]{Child mortality}\dotfill\ 71\par}
{\leftskip=1.8em\noindent\textsc{Gauss} to \textsc{Schumacher}, 12. July 1847\dotfill\ 71\par}
{\leftskip=4.5em\noindent Formula for child mortality.\par}
\smallskip
{\leftskip=1.8em\noindent\llap{\makebox[1.8em][l]{18.}}\textls[200]{Documents} \penalty0 \textls[200]{on} \penalty0 \textls[200]{the} \penalty0 \textls[200]{trigonometric} \penalty0 \textls[200]{measurements} \penalty0 \textls[200]{in} \penalty0 \textls[200]{the Bremen territory}\dotfill\ 73\par}
{\leftskip=1.8em\noindent Letter from W. \textsc{Olbers} to the Senate of the City of Bremen\dotfill\ 73\par}
{\leftskip=1.8em\noindent\textsc{Gauss} to \textsc{Hoppenstedt}, 5. Feb. 1823\dotfill\ 78\par}
{\leftskip=4.5em\noindent Plan for a connection of the Danish-Hanoverian arc measurement with the English-French one.\par}
{\leftskip=1.8em\noindent To the High Senate of the Free City of Bremen\dotfill\ 80\par}
{\leftskip=4.5em\noindent Report on the work carried out in the year 1824 and earlier for connecting the various triangulations.\par}
\smallskip
{\leftskip=1.8em\noindent\llap{\makebox[1.8em][l]{19.}}\textls[200]{Two} \penalty0 \textls[200]{letters} \penalty0 \textls[200]{from} \penalty0 \textls[200]{\textsc{Gauss}} \penalty0 \textls[200]{to} \penalty0 \textls[200]{\textsc{Joh. Georg Soldner}}\dotfill\ 88\par}
{\leftskip=4.5em\noindent On the connection with the Bavarian triangulations.\par}
{\leftskip=1.8em\noindent\textsc{Gauss} to \textsc{Soldner}, 12. Nov. 1823\dotfill\ 88\par}
{\leftskip=1.8em\noindent\textsc{Gauss} to \textsc{Soldner}, 21. Jan. 1824\dotfill\ 92\par}
\smallskip
{\leftskip=1.8em\noindent\llap{\makebox[1.8em][l]{20.}}\textls[200]{Six} \penalty0 \textls[200]{letters} \penalty0 \textls[200]{to} \penalty0 \textls[200]{\textsc{Friedrich Wilhelm Spehr}} \penalty0 \textls[200]{on} \penalty0 \textls[200]{the} \penalty0 \textls[200]{Braunschweig} \penalty0 \textls[200]{state survey} \penalty0 \textls[200]{1828—1832}\dotfill\ 96\par}
{\leftskip=4.5em\noindent Surveys of Braunschweig points and connection to the neighboring triangles.\par}
{\leftskip=1.8em\noindent\textsc{Gauss} to \textsc{Spehr}, 18. Nov. 1828\dotfill\ 96\par}
{\leftskip=1.8em\noindent\textsc{Gauss} to \textsc{Spehr}, 4. April 1829\dotfill\ 99\par}
{\leftskip=1.8em\noindent\textsc{Gauss} to \textsc{Spehr}, 18. June 1829\dotfill\ 99\par}
{\leftskip=1.8em\noindent\textsc{Gauss} to \textsc{Spehr}, 9. June 1830\dotfill\ 101\par}
{\leftskip=1.8em\noindent\textsc{Gauss} to \textsc{Spehr}, 6. Dec. 1830\dotfill\ 104\par}
{\leftskip=1.8em\noindent\textsc{Gauss} to \textsc{Spehr}, 17. Feb. 1832\dotfill\ 107\par}
\smallskip
{\leftskip=1.8em\noindent\llap{\makebox[1.8em][l]{21.}}\textls[200]{Area} \penalty0 \textls[200]{of the} \penalty0 \textls[200]{great} \penalty0 \textls[200]{Ocean} \penalty0 \textls[200]{and} \penalty0 \textls[200]{of some} \penalty0 \textls[200]{countries}\dotfill\ 108\par}
{\leftskip=4.5em\noindent Contributions to the work of E. A. W. \textsc{von Zimmermann}, \textit{Australien und der Grosse Ocean.}\par}
\smallskip
{\leftskip=1.8em\noindent\llap{\makebox[1.8em][l]{22.}}\textls[200]{On} \penalty0 \textls[200]{a} \penalty0 \textls[200]{new} \penalty0 \textls[200]{aid} \penalty0 \textls[200]{for} \penalty0 \textls[200]{the} \penalty0 \textls[200]{magnetic} \penalty0 \textls[200]{observations}\dotfill\ 109\par}
{\leftskip=4.5em\noindent Introduction to the commemorative lecture at the centenary celebration of the Göttingen University.\par}
\smallskip
{\leftskip=1.8em\noindent\llap{\makebox[1.8em][l]{23.}}\textls[200]{Extract} \penalty0 \textls[200]{of a} \penalty0 \textls[200]{memoir,} \penalty0 \textls[200]{containing} \penalty0 \textls[200]{a} \penalty0 \textls[200]{new} \penalty0 \textls[200]{theory} \penalty0 \textls[200]{of the} \penalty0 \textls[200]{attractions} \penalty0 \textls[200]{of a} \penalty0 \textls[200]{homogeneous} \penalty0 \textls[200]{body} \penalty0 \textls[200]{of} \penalty0 \textls[200]{elliptic} \penalty0 \textls[200]{spheroidal} \penalty0 \textls[200]{figure:} \penalty0 \textls[200]{which} \penalty0 \textls[200]{will appear} \penalty0 \textls[200]{in} \penalty0 \textls[200]{the} \penalty0 \textls[200]{2nd} \penalty0 \textls[200]{Volume} \penalty0 \textls[200]{of the} \penalty0 \textls[200]{Nouveaux} \penalty0 \textls[200]{Memoires} \penalty0 \textls[200]{de} \penalty0 \textls[200]{la} \penalty0 \textls[200]{Societé} \penalty0 \textls[200]{royale} \penalty0 \textls[200]{de} \penalty0 \textls[200]{Göttingen}\dotfill\ 110\par}
{\leftskip=4.5em\noindent Extract for \textsc{Laplace} from the treatise on the attraction of a spheroid.\par}
\smallskip
{\leftskip=1.8em\noindent\llap{\makebox[1.8em][l]{24.}}\textls[200]{Two} \penalty0 \textls[200]{letters} \penalty0 \textls[200]{from} \penalty0 \textls[200]{\textsc{Gauss}} \penalty0 \textls[200]{to} \penalty0 \textls[200]{\textsc{Joh. Friedr. Benzenberg}}\dotfill\ 114\par}
{\leftskip=1.8em\noindent\textsc{Gauss} to \textsc{Benzenberg}, 25 Aug. 1830\dotfill\ 114\par}
{\leftskip=4.5em\noindent On \textsc{Dalton}'s hypothesis.\par}
{\leftskip=1.8em\noindent\textsc{Gauss} to \textsc{Benzenberg}, 27 Oct. 1830\dotfill\ 116\par}
{\leftskip=4.5em\noindent Critique of a work by \textsc{Benzenberg}.\par}
\smallskip
{\leftskip=1.8em\noindent\llap{\makebox[1.8em][l]{25.}}\textls[200]{Correspondence} \penalty0 \textls[200]{between} \penalty0 \textls[200]{\textsc{Gauss}} \penalty0 \textls[200]{and} \penalty0 \textls[200]{\textsc{Karl August v. Steinheil}}\dotfill\ 117\par}
{\leftskip=1.8em\noindent\textsc{Steinheil} to \textsc{Gauss}, 3 Dec. 1835\dotfill\ 117\par}
{\leftskip=4.5em\noindent Magnetic term-day observations in Munich.\par}
{\leftskip=1.8em\noindent\textsc{Gauss} to \textsc{Steinheil}, 20 Dec. 1835\dotfill\ 120\par}
{\leftskip=4.5em\noindent Induction observations.\par}
\tolerance=1000\emergencystretch=3em
\clearpage\SourceLeaf{338}\HistoricalHead{329}{R}{INDEX TO THE VARIA.}\HistoricalFoot{XII.}{42}
\tolerance=9999\emergencystretch=6em
\begingroup\setlength{\parindent}{0pt}\setlength{\parskip}{2pt plus 1pt}
{\leftskip=1.5em \textsc{Steinheil} to \textsc{Gauss}, 10 Feb. 1836\dotfill\makebox[2em][r]{124}\par}
{\leftskip=4em \rightskip=2em Galvanic telegraph. New inductor. Telescope with variable distances between the objective lenses.\par}
{\leftskip=1.5em \textsc{Gauss} to \textsc{Steinheil}, 16 March 1836\dotfill\makebox[2em][r]{127}\par}
{\leftskip=4em \rightskip=2em On \textsc{Steinheil}'s attempt to construct a new inductor.\par}
{\leftskip=1.5em \textsc{Steinheil} to \textsc{Gauss}, 5 April 1836\dotfill\makebox[2em][r]{128}\par}
{\leftskip=1.5em \textsc{Steinheil} to \textsc{Gauss}, 18 June 1836\dotfill\makebox[2em][r]{130}\par}
{\leftskip=4em \rightskip=2em Galvanic telegraph to Bogenhausen. Atmospheric electricity.\par}
{\leftskip=1.5em \textsc{Gauss} to \textsc{Steinheil}, 1 August 1836\dotfill\makebox[2em][r]{132}\par}
{\leftskip=4em \rightskip=2em Electricity of the air. Principal magnetic term days.\par}
{\leftskip=1.5em \textsc{Gauss} to \textsc{Steinheil}, 28 August 1838\dotfill\makebox[2em][r]{135}\par}
{\leftskip=4em \rightskip=2em Galvanic conductivity of the earth.\par}
{\leftskip=1em \makebox[4.5em][l]{Appendix:}\textsc{Gauss} to \textsc{Schumacher}, 24 June 1836\dotfill\makebox[2em][r]{136}\par}
{\leftskip=5.5em \textsc{Gauss} to \textsc{Schumacher}, 31 July 1836\dotfill\makebox[2em][r]{136}\par}
{\leftskip=5.5em Correction for the magnetic term days\dotfill\makebox[2em][r]{137}\par}
{\leftskip=5.5em \textsc{Schumacher} to \textsc{Gauss}, 5 Aug. 1836\dotfill\makebox[2em][r]{137}\par}
{\leftskip=5.5em \textsc{Gauss} to \textsc{Schumacher}, 17 Aug. 1836\dotfill\makebox[2em][r]{138}\par}
{\hangindent=1.5em\hangafter=1 26.\ \textls[120]{A} \penalty0 \textls[120]{letter} \penalty0 \textls[120]{from} \penalty0 \textls[120]{\textsc{Gauss}} \penalty0 \textls[120]{to} \penalty0 \textls[120]{\textsc{Christopher Hansteen}}\dotfill\makebox[2em][r]{138}\par}
{\leftskip=1.5em \textsc{Gauss} to \textsc{Hansteen}, 29 May 1832\dotfill\makebox[2em][r]{138}\par}
{\leftskip=4em \rightskip=2em Distribution of terrestrial magnetism over the earth. Arrangement for intensity measurements.\par}
{\hangindent=1.5em\hangafter=1 27.\ \textls[120]{\textsc{Gauss}} \penalty0 \textls[120]{to} \penalty0 \textls[120]{\textsc{Carl Ludwig Harding},} \penalty0 \textls[120]{28} \penalty0 \textls[120]{Nov.} \penalty0 \textls[120]{1806}\dotfill\makebox[2em][r]{145}\par}
{\leftskip=4em \rightskip=2em First outlook on the theory of terrestrial magnetism.\par}
{\hangindent=1.5em\hangafter=1 28.\ \textls[120]{Two} \penalty0 \textls[120]{letters} \penalty0 \textls[120]{from} \penalty0 \textls[120]{\textsc{Gauss}} \penalty0 \textls[120]{to} \penalty0 \textls[120]{\textsc{Johann Georg Repsold}} \penalty0 \textls[120]{in} \penalty0 \textls[120]{Hamburg}\dotfill\makebox[2em][r]{145}\par}
{\leftskip=4em \rightskip=2em Manufacture of a double objective (cf. Werke XI 1, S. 135).\par}
{\leftskip=1.5em \textsc{Gauss} to \textsc{Repsold}, 30 Sept. 1807\dotfill\makebox[2em][r]{145}\par}
{\leftskip=1.5em \textsc{Gauss} to \textsc{Repsold}, 2 Sept. 1809\dotfill\makebox[2em][r]{147}\par}
{\hangindent=1.5em\hangafter=1 29.\ \textls[120]{Judgment} \penalty0 \textls[120]{on} \penalty0 \textls[120]{\textsc{Kellner}'s} \penalty0 \textls[120]{orthoscopic} \penalty0 \textls[120]{eyepiece}\dotfill\makebox[2em][r]{149}\par}
{\leftskip=1.5em \textsc{Gauss} to \textsc{Schumacher}, 22 Feb. 1850\dotfill\makebox[2em][r]{149}\par}
{\leftskip=1.5em \textsc{Carl Kellner} to \textsc{Gauss}, 12 March 1850\dotfill\makebox[2em][r]{149}\par}
{\leftskip=1.5em \textsc{Gauss} to \textsc{Kellner}, 14—17 March 1850\dotfill\makebox[2em][r]{150}\par}
{\leftskip=4em \rightskip=2em See the \textit{Supplement} further below, S. 320.\par}
{\leftskip=1.5em \textsc{Carl Kellner} to \textsc{Gauss}, 19 March 1850\dotfill\makebox[2em][r]{150}\par}
{\leftskip=1.5em \textsc{Carl Kellner} to \textsc{Gauss}, 13 May 1850\dotfill\makebox[2em][r]{150}\par}
{\hangindent=1.5em\hangafter=1 30.\ \textls[120]{Letter} \penalty0 \textls[120]{from} \penalty0 \textls[120]{Mr.} \penalty0 \textls[120]{Ministerial Councilor} \penalty0 \textls[120]{v.} \penalty0 \textls[120]{\textsc{Steinheil}} \penalty0 \textls[120]{to} \penalty0 \textls[120]{the} \penalty0 \textls[120]{editor} \penalty0 \textls[120]{of the} \penalty0 \textls[120]{Astronomische} \penalty0 \textls[120]{Nachrichten}\dotfill\makebox[2em][r]{151}\par}
{\leftskip=4em \rightskip=2em On an achromatic objective by \textsc{Gauss} (cf. Werke XI 1, S. 135).\par}
{\hangindent=1.5em\hangafter=1 31.\ \textls[120]{A} \penalty0 \textls[120]{letter} \penalty0 \textls[120]{from} \penalty0 \textls[120]{\textsc{Gauss}} \penalty0 \textls[120]{to} \penalty0 \textls[120]{\textsc{Adolf}} \penalty0 \textls[120]{and} \penalty0 \textls[120]{\textsc{Georg Repsold}} \penalty0 \textls[120]{in} \penalty0 \textls[120]{Hamburg}, 23 Sept. 1836\dotfill\makebox[2em][r]{153}\par}
{\leftskip=4em \rightskip=2em Standard pounds. \textsc{Repsold}'s balance (cf. Werke XI 1, S. 3 f.).\par}
{\hangindent=1.5em\hangafter=1 32.\ \textls[120]{German} \penalty0 \textls[120]{draft} \penalty0 \textls[120]{of the} \penalty0 \textls[120]{introduction} \penalty0 \textls[120]{to the} \penalty0 \textls[120]{Theoria} \penalty0 \textls[120]{motus} \penalty0 \textls[120]{corporum} \penalty0 \textls[120]{coelestium}\dotfill\makebox[2em][r]{156}\par}
{\hangindent=1.5em\hangafter=1 33.\ \textls[120]{Addition} \penalty0 \textls[120]{to} \penalty0 \textls[120]{the} \penalty0 \textls[120]{treatise} \penalty0 \textls[120]{»Summarische} \penalty0 \textls[120]{Übersicht} \penalty0 \textls[120]{der} \penalty0 \textls[120]{zur} \penalty0 \textls[120]{Bestimmung} \penalty0 \textls[120]{der} \penalty0 \textls[120]{Bahnen} \penalty0 \textls[120]{der} \penalty0 \textls[120]{beiden} \penalty0 \textls[120]{neuen} \penalty0 \textls[120]{Hauptplaneten} \penalty0 \textls[120]{angewandten} \penalty0 \textls[120]{Methoden«}\dotfill\makebox[2em][r]{163}\par}
{\leftskip=4em \rightskip=2em Some formulas of theoretical astronomy not printed in this treatise (Werke VI, S. 148).\par}
{\hangindent=1.5em\hangafter=1 34.\ \textls[120]{On} \penalty0 \textls[120]{a} \penalty0 \textls[120]{letter} \penalty0 \textls[120]{from} \penalty0 \textls[120]{\textsc{Gauss}} \penalty0 \textls[120]{to} \penalty0 \textls[120]{J.} \penalty0 \textls[120]{\textsc{Bertrand},} \penalty0 \textls[120]{concerning} \penalty0 \textls[120]{a} \penalty0 \textls[120]{passage} \penalty0 \textls[120]{in} \penalty0 \textls[120]{the} \penalty0 \textls[120]{Theoria} \penalty0 \textls[120]{motus}\dotfill\makebox[2em][r]{165}\par}
{\leftskip=4em \rightskip=2em \textsc{Gauss} protests against an alleged error in the \textit{Theoria motus}, art. 160.\par}
\endgroup
\tolerance=1000\emergencystretch=3em
\clearpage\SourceLeaf{339}\HistoricalHead{330}{L}{VARIA.}
\noindent\hangindent=2em\hangafter=1\makebox[2em][l]{\SourceUncertain{35}{85}.}\textls[200]{A letter from \textsc{Gauss} to W. v. \textsc{Struve},} 2 March 1820\nobreak\dotfill\nobreak\,167

\noindent\hangindent=5em\hangafter=1\hspace*{5em}On the joint observation of lunar culminations for determining the difference of longitude of various observatories (cf. Werke VI, S. 441, 443).

\smallskip
\noindent\hangindent=2em\hangafter=1\makebox[2em][l]{36.}\textls[200]{Examination of a chronometer made by the clockmaker Mr. I. C. \textsc{Hanneke} at Bremerlehe}\nobreak\dotfill\nobreak\,170

\smallskip
\noindent\hangindent=2em\hangafter=1\makebox[2em][l]{37.}\textls[200]{On d'\textsc{Angos}'s Comet}\nobreak\dotfill\nobreak\,172

\noindent\hangindent=5em\hangafter=1\hspace*{5em}\SourceUncertain{On}{On} the proof of the fabrication of d'\textsc{Angos}'s comet observations.

\noindent\hangindent=2em\hangafter=1\hspace*{2em}\textsc{Gauss} to \textsc{Schumacher}, 30 May 1846\nobreak\dotfill\nobreak\,172

\noindent\hangindent=2em\hangafter=1\hspace*{2em}Letter of Mr. C. \textsc{Behrmann} to the editor of the Astron. Nachrichten\nobreak\dotfill\nobreak\,173

\smallskip
\noindent\hangindent=2em\hangafter=1\makebox[2em][l]{38.}\textls[200]{Astronomical Inaugural Lecture}\nobreak\dotfill\nobreak\,177

\smallskip
\noindent\hangindent=2em\hangafter=1\makebox[2em][l]{39.}\textls[200]{\textsc{Gauss} to \textsc{Encke},} 25 Feb. 1819\nobreak\dotfill\nobreak\,200

\noindent\hangindent=5em\hangafter=1\hspace*{5em}On the probable error of observation.

\smallskip
\noindent\hangindent=2em\hangafter=1\makebox[2em][l]{40.}\textls[200]{Two Letters to \textsc{Jakob Friedrich Fries}}\nobreak\dotfill\nobreak\,201

\noindent\hangindent=2em\hangafter=1\hspace*{2em}\textsc{Wilhelm Weber} to \textsc{Fries}, 12 Feb. 1841\nobreak\dotfill\nobreak\,201

\noindent\hangindent=5em\hangafter=1\hspace*{5em}\textsc{Gauss}'s views on erroneous and correct application of the calculus of probabilities.

\noindent\hangindent=2em\hangafter=1\hspace*{2em}\textsc{Gauss} to \textsc{Fries}, 11 May 1841\nobreak\dotfill\nobreak\,204

\noindent\hangindent=5em\hangafter=1\hspace*{5em}On philosophers.\quad Supposed lunar volcano (cf. Werke VI, S. 436).

\smallskip
\noindent\hangindent=2em\hangafter=1\makebox[2em][l]{41.}\textls[200]{A Letter of \textsc{Gauss} to \textsc{Joh. Chr. Ludwig Hellwig}}\nobreak\dotfill\nobreak\,206

\noindent\hangindent=2em\hangafter=1\hspace*{2em}\textsc{Gauss} to \textsc{Hellwig}, 28 July 1800\nobreak\dotfill\nobreak\,207

\noindent\hangindent=5em\hangafter=1\hspace*{5em}Complete solution of an arithmetical problem from \textsc{Uflakker}'s \textit{Exempelbuch}.

\smallskip
\noindent\hangindent=2em\hangafter=1\makebox[2em][l]{42.}\textls[200]{Prize Questions}\nobreak\dotfill\nobreak\,218

\noindent\hangindent=2em\hangafter=1\hspace*{2em}\textls[200]{For the Philosophical Faculty}\nobreak\dotfill\nobreak\,218

\noindent\hangindent=2em\hangafter=1\hspace*{2em}\textsc{Gauss} to \textsc{Schumacher}, 25 Jan. 1842\nobreak\dotfill\nobreak\,218

\noindent\hangindent=2em\hangafter=1\hspace*{2em}\textsc{Gauss} to \textsc{Schumacher}, 8 April 1842\nobreak\dotfill\nobreak\,219

\noindent\hangindent=2em\hangafter=1\hspace*{2em}\textsc{Gauss} to \textsc{Schumacher}, 17 April 1849\nobreak\dotfill\nobreak\,219

\noindent\hangindent=2em\hangafter=1\hspace*{2em}Prize questions proposed by \textsc{Gauss}\nobreak\dotfill\nobreak\,220

\noindent\hangindent=5em\hangafter=1\hspace*{5em}From the years 1830, 1834, 1842, 1849.

\smallskip
\noindent\hangindent=2em\hangafter=1\hspace*{2em}\textls[200]{For the Society of Sciences}\nobreak\dotfill\nobreak\,222

\noindent\hangindent=2em\hangafter=1\hspace*{2em}Proposals of 1819 Oct. 7\nobreak\dotfill\nobreak\,222

\noindent\hangindent=2em\hangafter=1\hspace*{2em}\textsc{Gauss} to \textsc{Olbers}, 31 Jan. 1829\nobreak\dotfill\nobreak\,223

\noindent\hangindent=2em\hangafter=1\hspace*{2em}\textsc{Gauss} to W. v. \textsc{Struve}, 14 Aug. 1843\nobreak\dotfill\nobreak\,224

\noindent\hangindent=2em\hangafter=1\hspace*{2em}For November 1843\nobreak\dotfill\nobreak\,225

\noindent\hangindent=2em\hangafter=1\hspace*{2em}For November 1855\nobreak\dotfill\nobreak\,226

\smallskip
\noindent\hangindent=2em\hangafter=1\makebox[2em][l]{43.}\textls[200]{Supplements to the Printed Correspondences}\nobreak\dotfill\nobreak\,228

\noindent\hangindent=4em\hangafter=1\hspace*{2em}\makebox[1.5em][r]{I.}\ \textls[200]{To the \textsc{Gauss-Bessel} Correspondence}\nobreak\dotfill\nobreak\,228

\noindent\hangindent=4em\hangafter=1\hspace*{4em}\textsc{Gauss} to \textsc{Bessel}, 28 Oct. 1843\nobreak\dotfill\nobreak\,228

\noindent\hangindent=7em\hangafter=1\hspace*{7em}On \textsc{Goldschmidt}'s observations of Uranus.

\smallskip
\noindent\hangindent=4em\hangafter=1\hspace*{2em}\makebox[1.5em][r]{II.}\ \textls[200]{To the \textsc{Gauss-Wolfgang Bolyai} Correspondence}\nobreak\dotfill\nobreak\,229

\noindent\hangindent=4em\hangafter=1\hspace*{4em}\textsc{Gauss} to \textsc{Bolyai}, 18 July 1798\nobreak\dotfill\nobreak\,229

\noindent\hangindent=7em\hangafter=1\hspace*{7em}On the Physical Society.

\noindent\hangindent=4em\hangafter=1\hspace*{4em}\textsc{Gauss} to \textsc{Bolyai}, n. d.\nobreak\dotfill\nobreak\,230

\noindent\hangindent=4em\hangafter=1\hspace*{4em}\textsc{Gauss} to \textsc{Bolyai}, 11 March 1799\nobreak\dotfill\nobreak\,230

\noindent\hangindent=4em\hangafter=1\hspace*{4em}\textsc{Gauss} to \textsc{Bolyai}, 5 April 1799\nobreak\dotfill\nobreak\,231

\noindent\hangindent=7em\hangafter=1\hspace*{7em}A commission for Court Councilor \textsc{Zimmermann}.
\clearpage\SourceLeaf{340}\HistoricalHead{331}{R}{INDEX TO THE VARIA.}\HistoricalFoot{}{42*}
\noindent III. \textls[120]{To the \textsc{Gauss-Olbers} Correspondence}\dotfill 234

\noindent\hspace*{1.5em}\textsc{Gauss} to \textsc{Olbers}, 12 March 1811\dotfill 234

\noindent\hangindent=4em\hangafter=0 Perturbations of Pallas.\quad Occultation of a star and other observations.

\noindent\hspace*{1.5em}\textsc{Gauss} to \textsc{Olbers}, 20 March 1812\dotfill 236

\noindent\hangindent=4em\hangafter=0 The tables for \(\log\Pi z\) and \(\Psi z\).\quad Perturbations of Pallas.\quad Dome of the observatory.

\noindent\hspace*{1.5em}\textsc{Gauss} to \textsc{Olbers}, 31 March 1812\dotfill 241

\noindent\hangindent=4em\hangafter=0 Elements of Pallas.\quad On 61 Cygni.

\noindent\hspace*{1.5em}\textsc{Gauss} to \textsc{Olbers}, 20 April 1812\dotfill 245

\noindent\hangindent=4em\hangafter=0 Pallas and Juno.\quad Method of least squares.

\noindent\hspace*{1.5em}\textsc{Gauss} to \textsc{Olbers}, 25 May 1812\dotfill 249

\noindent\hangindent=4em\hangafter=0 Ephemeris of Pallas and Juno.\quad Perturbations of Pallas.\quad Table for \(\log\Pi z\) and \(\Psi z\).

\noindent\hspace*{1.5em}\textsc{Gauss} to \textsc{Olbers}, 6—11 Sept. 1812\dotfill 251

\noindent\hangindent=4em\hangafter=0 Pallas and Juno.\quad Terrestrial magnetism.\quad Comet observation.

\noindent IV. \textls[120]{To the \textsc{Gauss-Schumacher} Correspondence}\dotfill 256

\noindent\hspace*{1.5em}\textsc{Gauss} to \textsc{Schumacher}, 3 Nov. 1823\dotfill 256

\noindent\hangindent=4em\hangafter=0 Remittance of money.

\noindent\hspace*{1.5em}\textsc{Gauss} to \textsc{Schumacher}, 23 Dec. 1824\dotfill 256

\noindent\hangindent=4em\hangafter=0 On the young \textsc{Clausen}.

\noindent\hspace*{1.5em}\textsc{Gauss} to \textsc{Schumacher}, 23 June 1825\dotfill 259

\noindent\hangindent=4em\hangafter=0 Land survey.

\noindent\hspace*{1.5em}\textsc{Gauss} to \textsc{Schumacher}, 20 Jan. 1830\dotfill 260

\noindent\hangindent=4em\hangafter=0 Bracelet inscription.\quad \textsc{Brown}ian motions.\quad Representation of the results of geodetic measurements.

\noindent\hspace*{1.5em}\textsc{Gauss} to \textsc{Schumacher}, 3 Sept. 1830\dotfill 263

\noindent\hangindent=4em\hangafter=0 On \textsc{Eugen Gauss}.

\noindent\hspace*{1.5em}\textsc{Gauss} to \textsc{Schumacher}, 6 May 1836\dotfill 264

\noindent\hangindent=4em\hangafter=0 On \textsc{Peters}' magnetic trial observations.

\noindent\hspace*{1.5em}\textsc{Schumacher} to \textsc{Gauss}, 22 Sept. 1836\dotfill 267

\noindent\hangindent=4em\hangafter=0 A geometrical construction by \textsc{Rümcker}.

\noindent\hspace*{1.5em}\textsc{Gauss} to \textsc{Schumacher}, 28 Sept. 1836\dotfill 268

\noindent\hangindent=4em\hangafter=0 On the theorem of \textsc{Rümcker}.

\noindent\hspace*{1.5em}\textsc{Schumacher} to \textsc{Gauss}, 5 Jan. 1838\dotfill 269

\noindent\hangindent=4em\hangafter=0 Dispute between \textsc{Bessel} and \textsc{Encke}.

\noindent\hspace*{1.5em}\textsc{Schumacher} to \textsc{Gauss}, 8 Jan. 1838\dotfill 270

\noindent\hangindent=4em\hangafter=0 Ditto.

\noindent\hspace*{1.5em}\textsc{Gauss} to \textsc{Schumacher}, 15 Jan. 1838\dotfill 271

\noindent\hangindent=4em\hangafter=0 Ditto.

\noindent\hspace*{1.5em}\textsc{Schumacher} to \textsc{Gauss}, 28 March 1838\dotfill 271

\noindent\hangindent=4em\hangafter=0 Ditto.

\noindent\hspace*{1.5em}\textsc{Gauss} to \textsc{Schumacher}, 30 March 1838\dotfill 273

\noindent\hangindent=4em\hangafter=0 Ditto.\quad \textsc{Argelander}'s work on the motion of the stars.\quad \textsc{Ewald} and \textsc{Weber}.

\noindent\hspace*{1.5em}\textsc{Schumacher} to \textsc{Gauss}, 5 April 1838\dotfill 275

\noindent\hangindent=4em\hangafter=0 Dispute \textsc{Bessel-Encke}.

\noindent\hspace*{1.5em}\textsc{Gauss} to \textsc{Schumacher}, 18 April 1838\dotfill 278

\noindent\hangindent=4em\hangafter=0 Inquiry about \textsc{Dove} and \textsc{Kämtz}.

\noindent\hspace*{1.5em}\textsc{Schumacher} to \textsc{Gauss}, 25 Aug. 1838\dotfill 278

\noindent\hangindent=4em\hangafter=0 \textsc{Cotta}'s offer of a fee.
\clearpage\SourceLeaf{341}\HistoricalHead{332}{L}{VARIA.}
\noindent\textsc{Gauss} to \textsc{Schumacher}, 28. Aug. 1838\dotfill\SourceUncertain{279}{278}\par
{\leftskip=3em\noindent The same.\par}
\noindent\textsc{Schumacher} to \textsc{Gauss}, 2. Sept. 1838\dotfill 280\par
{\leftskip=3em\noindent The same.\par}
\noindent\textsc{Gauss} to \textsc{Schumacher}, 7. March 1839\dotfill 280\par
{\leftskip=3em\noindent On \textsc{Peters} and \textsc{Sartorius}.\par}
\noindent\textsc{Gauss} to \textsc{Schumacher}, 13. April 1840\dotfill 281\par
{\leftskip=3em\noindent \textsc{Repsold}'s inclinatorium.\quad Vertical force magnetometer.\quad Portrait for \textsc{Struve}.\par}
\noindent\textsc{Gauss} to \textsc{Schumacher}, 20. June 1840\dotfill 283\par
{\leftskip=3em\noindent \textsc{Clausen}'s proof of the fundamental theorem of algebra.\quad Inclination observations.\quad Comet seeker.\par}
\noindent\textsc{Schumacher} to \textsc{Gauss}, 26. Sept. 1842\dotfill 285\par
{\leftskip=3em\noindent The \textsc{Lamont-Weber} dispute.\par}
\noindent\textsc{Gauss} to \textsc{Schumacher}, 12. Oct. 1842\dotfill 286\par
{\leftskip=3em\noindent The same. On \textsc{Littrow} and \textsc{Kreil}.\par}
\noindent\textsc{Schumacher} to \textsc{Gauss}, 4. Dec. 1842\dotfill 287\par
{\leftskip=3em\noindent The \textsc{Lamont-Weber} dispute.\par}
\noindent\textsc{Gauss} to \textsc{Schumacher}, 11. Dec. 1842\dotfill 287\par
{\leftskip=3em\noindent The same.\par}
\noindent\textsc{Schumacher} to \textsc{Gauss}, 14. Dec. 1842\dotfill 288\par
{\leftskip=3em\noindent The same.\par}
\noindent\textsc{Schumacher} to \textsc{Gauss}, 28. Dec. 1842\dotfill 288\par
{\leftskip=3em\noindent The same.\par}
\noindent\textsc{Schumacher} to \textsc{Gauss}, 29. Dec. 1842\dotfill 289\par
{\leftskip=3em\noindent The same.\par}
\noindent\textsc{Gauss} to \textsc{Schumacher}, 23. Jan. 1843\dotfill\SourceUncertain{289}{290}\par
{\leftskip=3em\noindent The same.\par}
\noindent\textsc{Schumacher} to \textsc{Gauss}, 8. Febr. 1843\dotfill 290\par
{\leftskip=3em\noindent The same.\par}
\noindent\textsc{Gauss} to \textsc{Schumacher}, \SourceUncertain{13}{18}. Febr. 1843\dotfill 290\par
{\leftskip=3em\noindent The same.\par}
\noindent\textsc{Schumacher} to \textsc{Gauss}, 15. May 1843\dotfill 291\par
{\leftskip=3em\noindent The same.\par}
\noindent\textsc{Gauss} to \textsc{Schumacher}, 1. April 1843\dotfill 292\par
{\leftskip=3em\noindent Estimation of the precision of elements.\par}
\noindent\textsc{Gauss} to \textsc{Schumacher}, 2. Jan. 1844\dotfill 294\par
{\leftskip=3em\noindent Computation of a comet's orbit by \textsc{Goldschmidt}.\par}
\noindent\textsc{Gauss} to \textsc{Schumacher}, 1. June 1844\dotfill 295\par
\noindent\textsc{Gauss} to \textsc{Schumacher}, 28. July 1844\dotfill 296\par
{\leftskip=3em\noindent Comet's orbit.\par}
\noindent\textsc{Gauss} to \textsc{Schumacher}, 8. Aug. 1844\dotfill 297\par
\noindent\textsc{Gauss} to \textsc{Schumacher}, 10. Aug. 1844\dotfill 297\par
\noindent\textsc{Gauss} to \textsc{Schumacher}, 18. Aug. 1844\dotfill 298\par
\noindent\textsc{Gauss} to \textsc{Schumacher}, 1. Sept. 1844\dotfill 298\par
\noindent\textsc{Gauss} to \textsc{Schumacher}, 3. Sept. 1844\dotfill 298\par
\noindent\textsc{Gauss} to \textsc{Schumacher}, 6. Sept. 1844\dotfill 298\par
\noindent\textsc{Gauss} to \textsc{Schumacher}, 15. Aug. 1847\dotfill 299
\clearpage\SourceLeaf{342}\HistoricalHead{333}{R}{INDEX TO THE VARIA.}
\noindent\hspace*{2em}\textsc{Gauss} to \textsc{Schumacher}, 20. Jan. 1848\dotfill 300\par
\begingroup\leftskip=4.5em\noindent Observation of Flora.\quad Personal matters.\par\endgroup
\noindent\hspace*{2em}\textsc{Gauss} to \textsc{Schumacher}, 31. Oct. 1848\dotfill 301\par
\begingroup\leftskip=4.5em\noindent For the preservation of the Altona observatory.\par\endgroup
\noindent\hspace*{2em}\textsc{Gauss} to \textsc{Schumacher}\SourceUncertain{.}{,} 8. May 1850\dotfill 302\par
\begingroup\leftskip=4.5em\noindent On the reduction of triangle measurements.\par\endgroup
\noindent\hspace*{2em}\textsc{Schumacher} to C. A. F. \textsc{Peters}, 6. June 1850\dotfill 304\par
\begingroup\leftskip=4.5em\noindent The same.\par\endgroup
\medskip
\noindent\makebox[2em][r]{V.\ }\textls[120]{On the correspondence \textsc{Gauss}-\textsc{Dirichlet}}\dotfill 309\par
\noindent\hspace*{2em}\textsc{Gauss} to \textsc{Dirichlet}, 2. Nov. 1838\dotfill 309\par
\begingroup\leftskip=4.5em\noindent On the theory of attraction.\quad Class number of quadratic forms.\quad Attraction of spheroids.\par\endgroup
\medskip
\noindent\makebox[2em][r]{VI.\ }\textls[120]{On the correspondence \textsc{Gauss}-A. v. \textsc{Humboldt}}\dotfill 312\par
\noindent\hspace*{2em}\textsc{Gauss} to \textsc{Humboldt}, 13. June 1833\dotfill 312\par
\begingroup\leftskip=4.5em\noindent On the beginnings of the work on terrestrial magnetism.\quad Electric telegraphy.\par\endgroup
\noindent\hspace*{2em}\textsc{Gauss} to \textsc{Humboldt}, 9. July 1845\dotfill 316\par
\begingroup\leftskip=4.5em\noindent Proposal for the order pour le mérite.\par\endgroup
\noindent\hspace*{2em}\textsc{Gauss} to \textsc{Humboldt}, 28. Febr. 1851\dotfill 317\par
\begingroup\leftskip=4.5em\noindent Deaths of \textsc{Schumacher}, \textsc{Goldschmidt}, \textsc{Jacobi}.\quad Recommendation of \textsc{Eisenstein}.\par\endgroup
\medskip
\noindent\makebox[2em][r]{VII.\ }\textls[120]{On the correspondence \textsc{Gauss}-W. v. \textsc{Humboldt}}\dotfill 320\par
\noindent\hspace*{2em}\textsc{Gauss} to W. v. \textsc{Humboldt}, 24. May 1810\dotfill 320\par
\begingroup\leftskip=4.5em\noindent On \textsc{Gauss}'s first call to Berlin.\par\endgroup
\medskip
\noindent\hspace*{0.3em}\textls[120]{Supplement to No.} 20\dotfill 323\par
\noindent\hspace*{2em}\textsc{Gauss} to \textsc{Kellner}, 14. March 1850\dotfill 323\par
\begingroup\leftskip=4.5em\noindent On the orthoscopic eyepiece; test on terrestrial objects and on the sky. Composition of the double lens.\par\endgroup
\clearpage\endgroup

%% ---- begin parts/atlas_title_344.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{344}\NoSourceHead
\pdfbookmark[0]{ATLAS OF TERRESTRIAL MAGNETISM DESIGNED ACCORDING TO THE ELEMENTS OF THE THEORY.}{en-div-atlas_title_344-0}\hypertarget{en-div-atlas_title_344-0}{}\zlabel{en-div-atlas_title_344-0}\begin{center}
{\fontsize{40}{46}\selectfont\textls[400]{ATLAS}}\par
\vspace{1.2\baselineskip}
{\large\textls[300]{OF}}\par
\vspace{1.2\baselineskip}
{\fontsize{34}{40}\selectfont TERRESTRIAL MAGNETISM}\par
\vspace{1\baselineskip}
{\large DESIGNED ACCORDING TO THE ELEMENTS OF THE THEORY.}\par
\vspace{1.5\baselineskip}
\rule[.5ex]{3em}{.3pt}\par
\vspace{2.5\baselineskip}
{\Large\textls[200]{SUPPLEMENT}}\par
\vspace{.6\baselineskip}
{\small TO THE}\par
\vspace{.4\baselineskip}
RESULTS FROM THE OBSERVATIONS OF THE MAGNETIC ASSOCIATION\par
WITH THE COLLABORATION OF C. W. B. GOLDSCHMIDT\par
\vspace{.8\baselineskip}
{\small\textbf{PUBLISHED}}\par
\vspace{.6\baselineskip}
{\small\textbf{BY}}\par
\vspace{.6\baselineskip}
{\LARGE CARL FRIEDRICH GAUSS}\par
\vspace{.6\baselineskip}
{\small\textbf{AND}}\par
\vspace{.6\baselineskip}
{\LARGE WILHELM WEBER.}\par
\vspace{5\baselineskip}
\rule{14em}{.8pt}\\[-.9\baselineskip]
\rule{14em}{.3pt}\par
\vspace{1\baselineskip}
{\Large\textls[250]{LEIPZIG,}}\par
\textls[150]{WEIDMANN'SCHE BUCHHANDLUNG.}\par
\vspace{.3\baselineskip}
{\footnotesize\textbf{LONDON: BLACK AND ARMSTRONG. --- PARIS: BROCKHAUS ET AVENARIUS. --- STOCKHOLM: FRITZE UND BAGGE. --- MAILAND: TENDLER UND SCHAEFER. --- ST. PETERSBURG: W. GRAEFF.}}\par
\vspace{.3\baselineskip}
\textls[250]{1840.}
\end{center}
\clearpage\endgroup

%% ---- begin parts/atlas_vorrede_346_347.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{346}\NoSourceHead\HistoricalFoot{XII.}{43}
\pdfbookmark[0]{Preface.}{en-div-atlas_vorrede_346_347-0}\hypertarget{en-div-atlas_vorrede_346_347-0}{}\zlabel{en-div-atlas_vorrede_346_347-0}\begin{center}\textbf{\textls[120]{Preface.}}\end{center}

The point of view from which I myself have regarded, from the outset, the \textls[120]{numerical} \textls[120]{part} of my \textit{Allgemeine Theorie des Erdmagnetismus}[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Werke V, S. 119---193.]}\endgroup], made known in the third volume of the Resultate des magnetischen Vereins, is stated in various places in that treatise. My immediate purpose was to explain the method, which departs entirely from all the paths taken earlier: from the numerical results themselves I expected no more than a remote approximation, since the first attempt had to be founded on data that were for the most part extremely meager and unreliable. The outcome, however, has greatly exceeded my expectations. The table, communicated in that paper[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Werke V, S. 158---161.]}\endgroup] and now reprinted with new extensions, of the comparisons between the observations made at more than a hundred places from all parts of the earth and the calculation carried out according to the theory, exhibits so high a degree of agreement, one satisfying all reasonable expectations, that one may regard the theory as coming very near the truth and must earnestly wish to see this theory represented not merely in the numerical elements, which are indeed weighty in content but do not speak directly to the senses, but also, in all its relations for the whole surface of the earth, in a \textls[120]{visual} survey.

My esteemed friend, Professor \textsc{Weber}, who shrinks from no sacrifice where it is a matter of rendering a service to science, undertook to arrange such a representation to the senses by means of a number of maps that represent graphically, in the greatest completeness, all the magnetic conditions for the whole
\clearpage\SourceLeaf{347}\HistoricalHead{338}{L}{ATLAS OF TERRESTRIAL MAGNETISM.}
\noindent surface of the earth, as that theory yields them. For this purpose he joined with Dr. \textsc{Goldschmidt}, who with no less praiseworthy zeal carried out the computation and the drawing for maps I---IV\SourceUncertain{.}{,} IX, X, XV---XVIII. The obliging assistance of Messrs. \textsc{Draschussof} and \textsc{Heine} must also be gratefully mentioned, who took on a part of the computations required for maps VII and VIII, just as the latter also took care of the drawing of maps V and VI. The remaining work required for sheets V---VIII, and likewise the whole of that for sheets XI---XIV, Prof. \textsc{Weber} had taken upon himself, as well as the arrangement and supervision of the printing of the numerical tables; the whole of the following explanation of the maps was also composed by him, with the exception of paragraphs 21---25, which are due to Dr. \textsc{Goldschmidt}. This explanation exhausts everything that is necessary for understanding the maps and for judging the usefulness they can afford so completely that nothing remains for me to add but the wish that this laborious and meritorious work may find just recognition among the friends of the natural sciences.

\medskip
\hspace*{2\parindent}\textls[120]{Göttingen, May 1840.}

\medskip
\begin{flushright}\textsc{Gauss}.\hspace*{4em}\end{flushright}
\clearpage\endgroup

%% ---- begin parts/atlas_erklaerung_348_414.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{348}\NoSourceHead\HistoricalFoot{}{43*}
\tolerance=9999\emergencystretch=6em
\pdfbookmark[0]{Explanation of the Maps and Numerical Tables.}{en-div-atlas_erklaerung_348_414-0}\hypertarget{en-div-atlas_erklaerung_348_414-0}{}\zlabel{en-div-atlas_erklaerung_348_414-0}\begin{center}\textbf{Explanation of the Maps and Numerical Tables.}\end{center}

\begin{center}§ 1.\quad \textls[120]{Arrangement} \penalty0 \textls[120]{of the} \penalty0 \textls[120]{Maps.}\end{center}

In the present maps the surface of the earth has always been divided into \textls[120]{three} \textls[120]{sections}, the \textls[120]{first} of which represents, in \textsc{Mercator}'s projection, the whole zone of the earth between \(70^0\) northern and \(70^0\) southern latitude (with the meridian of Greenwich, from which longitude is reckoned, in the middle), and the \textls[120]{second} and \textls[120]{third}, in stereographic projection, the northern and southern polar regions down to the 65th degree of latitude. The \textls[120]{first} \penalty0 \textls[120]{section} is by itself on one plate, the \textls[120]{second} \penalty0 \textls[120]{and} \penalty0 \textls[120]{third} \penalty0 \textls[120]{sections} are together on another; the \textls[120]{whole} \penalty0 \textls[120]{surface of the earth} is thus drawn on two plates. In this way the surface of the earth has been represented \textls[120]{nine times}, in order to give a survey:

{\leftskip=2.5em\noindent\llap{1)\ }of the \textls[120]{magnetic} \penalty0 \textls[120]{potenials}[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{According to the definition given by \textsc{Gauss}, it is not \(\frac{V}{R}\) but \(-V\) that is the magnetic potential; with regard to this oversight of \textsc{Weber}'s one reads the following remark on S. 36 of the original edition:]\par {\normalsize In the text \(\frac{V}{R}\) has always been designated by the name of the \textls[120]{magnetic} \textls[120]{potential} explained in § 25; but by it one should understand \(-V\), i.e. the product of \(\frac{V}{R}\) by the radius of the earth with the opposite sign. See on this \textls[120]{Resultate} 1839, S. 4, Art. 3 [Werke V, S. 199, 200] and compare \textls[120]{Resultate} 1838, S. 8, Art. 4 [Werke V, S. 127, 128].}}\endgroup] \(\frac{V}{R}\), whose meaning will be explained later (\textls[120]{First} \penalty0 \textls[120]{map} for the values of \(\frac{V}{R}\), Pl. I. II.);\par}

{\leftskip=2.5em\noindent\llap{2)\ }of the ideal distribution of the \textls[120]{magnetic} \penalty0 \textls[120]{fluids} (\textls[120]{Second} \penalty0 \textls[120]{map}: Ideal distribution of magnetism on the surface of the earth, Pl. III. IV.);\par}

{\leftskip=2.5em\noindent\llap{3)\ }4) and 5) of the \textls[120]{three} \penalty0 \textls[120]{rectangular} components of the magnetic forces (\textls[120]{Third} \penalty0 \textls[120]{map} for the calculated values of the north-\par}
\tolerance=1000\emergencystretch=3em
\clearpage\SourceLeaf{349}\HistoricalHead{340}{L}{ATLAS OF TERRESTRIAL MAGNETISM.}
\noindent\hangindent=2.2em\hangafter=0 ern intensity \(X\), Pl. V. VI. --- \textls[120]{Fourth map} for the calculated values of the western intensity \(Y\), Pl. VII. VIII. --- \textls[120]{Fifth map} for the calculated values of the vertical intensity \(Z\), Pl. IX. X.);

\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{6)}of the \textls[120]{horizontal intensity} (\textls[120]{Sixth map} for the calculated values of the horizontal intensity, Pl. XI. XII.);

\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{7)}of the \textls[120]{declination} by the isogonic lines (\textls[120]{Seventh map} for the calculated values of the declination, Pl. XIII. XIV.);

\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{8)}of the \textls[120]{inclination} by the isoclinic lines (\textls[120]{Eighth map} for the calculated values of the inclination, Pl. XV. XVI.);

\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{9)}of the (total) \textls[120]{intensity} by the isodynamic lines (\textls[120]{Ninth map} for the calculated values of the total intensity, Pl. XVII. XVIII.).

\bigskip\bigskip
\begin{center}§ 2.\quad\textls[120]{Magnetic Poles of the Earth.}\end{center}
If one designates by the name of the \textls[120]{magnetic poles of the earth} those points of the earth's surface where the horizontal magnetic force vanishes, and where therefore the total magnetic force can only be vertical, then there are only \textls[120]{two} poles, namely a northern one and a southern one, the former in the north of America

\noindent\hspace*{9.5em}\begin{tabular}{@{}r@{\,}l@{}}
\(73^0\) & \(35'\) N. latitude\\
\(264^0\) & \(21'\) longitude (east of Greenwich),
\end{tabular}

\noindent the latter in the south of Van-Diemensland

\noindent\hspace*{9.5em}\begin{tabular}{@{}r@{\,}l@{}}
\(72^0\) & \(35'\) S. latitude,\\
\(152^0\) & \(30'\) longitude.
\end{tabular}

A great circle passing through both poles cuts the equator at an angle of \(75^0\,53'\) in \(25^0\,46'\) and \(205^0\,46'\) longitude; the chord connecting them spans \(161^0\,13'\); a diameter parallel to this chord cuts the surface of the earth in the north at \(75^0\,52'\) N. latitude, \(299^0\,32'\) longitude, in the south at \(75^0\,52'\) S. latitude, \(119^0\,32'\) longitude. One finds these poles very easily in the following maps: Pl. II. XII. XIV. XVI., where they are very recognizable by the shape of the magnetic curves; for in part these curves intersect in them, as Pl. XIV., in part they are enclosed all around by the curves,
\clearpage\SourceLeaf{350}\HistoricalHead{341}{R}{MAGNETIC POLES OF THE EARTH.}
\noindent as Pl. II. XII. XVI. --- Incidentally it may be recalled that these poles must not be confused either with the points of greatest accumulation of magnetism, which stand out particularly on Pl. IV., or with the points of greatest intensity of the magnetic force, which stand out particularly on Pl. XVIII. ---

According to Cap[tain \textsc{James Clark}] Ross's observation[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{J. C. Ross, \textit{On the position of the north magnetic pole,} Philosophical Transactions of the Roy. Soc. 1834, Part. I, S. 47.]}\endgroup] the northern magnetic pole falls at
\[
70^0\,5'\ \text{N. latitude}\ \ 263^0\,14'\ \text{longitude,}
\]
\noindent that is, about \(3^0\,30'\) further south than on our map, at a place where according to Pl. XVI. the inclination is \(1^0\,12'\) smaller than at the pole. --- In the vicinity of the southern magnetic pole observations are lacking; however, an observation in Hobarttown, as the nearest place of observation, gives grounds for the conjecture that the southern magnetic pole is to be sought roughly in the region of
\[
66^0\ \text{S. latitude}\ \ 146^0\ \text{longitude}
\]
\noindent at a place where according to Pl. XVI. the inclination is \(4^0\,56'\) smaller than at the pole.

»Some physicists\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{Resultate 1838, S. 14, 15 [Werke V, S. 134, 135].}\endgroup{} have put forward the opinion that the earth has two magnetic north poles and two south poles: but it does not appear that the most essential condition had previously been satisfied and a \textls[120]{precise} definition given of what one wishes to understand by a magnetic pole. We shall designate by this name every point of the earth's surface where the horizontal intensity is \(=0\): generally speaking, the inclination there is \(=90^0\); but the singular case (if it occurred) in which the total intensity is \(=0\) is also included. If one wished to call magnetic poles those places where the total intensity has a maximum value (i.e. a greater one than all around in the immediate vicinity), one must not forget that this is something entirely different from that definition, that the latter points have no necessary connection with the former either in location or in number, and that it leads to confusion when dissimilar things are called by the same name.«
\clearpage\SourceLeaf{351}\HistoricalHead{342}{L}{ATLAS OF TERRESTRIAL MAGNETISM.}
»If we disregard the actual constitution of the earth and take the question generally, then more than two magnetic poles can indeed exist; but it does not yet seem to have been noticed that as soon as, e.g., two north poles are present, there must necessarily be between them yet a third point, which is likewise a magnetic pole\SourceUncertain{,}{.} but properly neither a north pole nor a south pole or, if one prefers, both at once.«

Of the various cases possible according to this\ \ on which the \textit{Allmeine Theorie des Erdmagnetismus} in the Resultate 1838, S. 15 to 18 [Werke V, S. 135---137] may be consulted) the one in which there is only one northern and one southern magnetic pole is the \textls[120]{simplest}.

»We can assert\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Resultate 1838, S. 18 [Werke V, S. 137].}\endgroup, that deviations on any large scale from the type of the simplest case do not occur on the earth. But local deviations are quite conceivable where magnetic masses are located close beneath the earth's surface which, though at a somewhat considerable distance they no longer exert any noticeable effect, yet in the immediate vicinity exert one so strong that the terrestrial magnetic force, acting in regular progression, is entirely overpowered by it and made unrecognizable.«

\bigskip\bigskip
\begin{center}§ 3.\quad\textls[120]{Magnetic Axis of the Earth}.\end{center}

»Although one\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{Resultate 1838, S. 44\SourceUncertain{.}{,} 45 [Werke V, S. 163, 164].}\endgroup\ may well ascribe to the two points on the earth's surface\SourceUncertain{,}{.} where the horizontal force vanishes, and which are called the magnetic poles, a certain significance on account of their relation to the configuration of the phenomena of the horizontal force over the whole surface of the earth, one must nevertheless beware of giving this significance any wider extent; in particular, the chord that joins those two points is without any significance whatever, and it would be an inappropriate blunder to wish to distinguish \textls[120]{this} straight line by the name \textls[120]{magnetic axis} of the earth. The only way in which one can give the concept of the magnetic axis of a body a generally valid footing is the one laid down in the 5th article of the \textit{Intensitas vis magneticae} [Werke V, S. 89, 90], according to which
\clearpage\SourceLeaf{352}\HistoricalHead{343}{R}{MAGNETIC AXIS. MAGNETIC MOMENT.}
\noindent a straight line is understood thereby with respect to which the moment of the free magnetism contained in the body is a maximum.« The magnetic axis in this sense is determined by the fact that its magnetic north pole is turned toward the south and that its direction is parallel to the earth's diameter from \(77^0\,50'\) N. latitude \(296^0\,29'\) longitude to \(77^0\,50'\) S. latitude \(116^0\,29'\) longitude. Accordingly it makes with the chord joining the two poles, or with an earth's diameter parallel to it (which goes from \(75^0\,52'\) N. latitude \(299^0\,32'\) longitude to \(75^0\,52'\) S. latitude \(119^0\,32'\) longitude), an angle of \(2^0\,5'\).

\bigskip
\begin{center}\S\ 4.\quad\textls[120]{Magnetic Moment of the Earth.}\end{center}
»According to the\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Resultate 1838, S. 46 [Werke V, S. 164, 165].}\endgroup{} absolute unit of magnetic moment laid down in the \textit{Intensitas vis magneticae}, the magnetic moment of the earth is expressed by a number. whose logarithm \(=29{,}93136\), or by 853800 quadrillions. In the same absolute unit the magnetic moment of a one-pound magnetic bar was found \(=100877000\) from the experiments made in the year 1832 (\textit{Intensitas}, Art. 21 [Werke V, S. 109, 110]); the magnetic moment of the earth is therefore 8464 trillion times greater. Hence 8464 trillions of such magnetic bars, with parallel magnetic axes, would be required to replace the magnetic action of the earth in outer space, which, with a uniform distribution through the whole volume of the earth, amounts to nearly eight bars (more precisely 7,831) for every cubic meter. Stated in this way, this result retains its significance even if one did not wish to regard the earth as an actual magnet, but wished to ascribe terrestrial magnetism to mere permanent galvanic currents in the earth. But if we regard the earth as an actual magnet, we are compelled to ascribe, \textls[120]{on average} at least\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{›Inasmuch, namely, as we are not entitled to presuppose entirely parallel magnetic axes in all magnetized parts of the earth. The more such parallelism is lacking, the stronger the average magnetization of the parts must be in order to produce the same total magnetic moment.‹}\endgroup{}, to every part of it that is one eighth of a cubic meter in size, an equally strong magneti-
\clearpage\SourceLeaf{353}\HistoricalHead{344}{L}{ATLAS OF TERRESTRIAL MAGNETISM.}
\noindent zation as that magnetic bar contains, a result that will probably be unexpected to physicists.«

\bigskip\Needspace{6\baselineskip}
\begin{center}§ 5.\quad \textls[120]{Maximum and Minimum Values}\\ \textls[120]{of the Magnetic Intensity on the Earth's Surface.}\end{center}

In § 2 a distinction was made between the magnetic poles of the earth, or those points of the earth's surface where the horizontal intensity vanishes, and the maximum values of the total magnetic intensity, or those points of the earth's surface where the action of terrestrial magnetism is greatest. It was mentioned that these points have no necessary connection with those poles either in position or in number. In fact there are, as was stated in § 2, only \textls[120]{two} magnetic poles of the earth, a north pole and a south pole; on the other hand there are \textls[120]{three} maximum values of the magnetic intensity, two of which lie in the northern and one in the southern hemisphere, namely those at

\noindent\begin{tabular}{@{}p{0.36\textwidth}@{}r@{\ }r@{\ }l@{\ }r@{\ }r@{\ }l@{}}
 & \(54^0\) & \(32'\) & N. latitude & \(261^0\) & \(27'\) & longitude,\\
 & \(71^0\) & \(20'\) & N. latitude & \(119^0\) & \(57'\) & longitude,\\
this one at & \(70^0\) & \(9'\) & S. latitude & \(160^0\) & \(26'\) & longitude.
\end{tabular}

\noindent Accordingly the \textls[120]{first} falls \(19^0\,3'\) south of the northern magnetic pole in North America, the \textls[120]{second} in the region of Siberia where \textsc{Hansteen} conjectured a second pole, the \textls[120]{third} \(2^0\,26'\) north and \(7^0\,56'\) east of the southern magnetic pole, south of Van-Diemensland, as Pl. XVII. and XVIII. show.

The intensity at these three points amounts, in the absolute unit laid down in the \textit{Intensitas vis magneticae}, to
\begin{center}\begin{tabular}{@{}l@{\ }l@{\ }r@{}}
at the & \textls[120]{first} & 6,1614,\\
at the & \textls[120]{second} & 5,9113,\\
at the & \textls[120]{third} & 7,8982.
\end{tabular}\end{center}
\noindent It must be remarked here that all the maps and numerical tables are based not on the absolute unit laid down in the \textit{Intensitas vis magneticae}, but on the arbitrary unit commonly used hitherto, according to which the total intensity at London is expressed by the number 1,372, which, to avoid fractions, has been multiplied by the number 1000
\clearpage\SourceLeaf{354}\HistoricalHead{345}{R}{EXTREME VALUES OF MAGNETIC INTENSITY.}\HistoricalFoot{XII.}{44}
\noindent in addition. The values of the intensity expressed in that unit can, however, easily be brought to that absolute unit by the reduction factor 0,0034941. This reduction factor was obtained by comparing the intensity at Göttingen in that arbitrary unit and in this absolute unit, which were in the ratio 1,357 : 4,7414\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{According to an absolute measurement of intensity made at Göttingen in 1834 on 19 July, the horizontal intensity was 1,7748, from which, with the inclination \(68^0\,1'\), the total intensity in the absolute unit \(=\) 4,7414 follows.}\endgroup. Hence it comes about that, instead of the above values in the absolute unit, one finds in the maps and numerical tables, in that arbitrary unit, the values
\begin{center}
1763,4\\
1691,8\\
2260\SourceUncertain{,}{.}5
\end{center}
\noindent given as the intensity at the above three points. The intensity at the magnetic poles, on the other hand, amounts to
\begin{center}
\begin{tabular}{lcc}
 & in the absolute unit & according to the map\\
at the northern pole & 5,9433, & 1701,\\
at the southern pole & 7,8720, & 2253.
\end{tabular}
\end{center}
\noindent The minimum values of the magnetic intensity on the earth's surface lie in the vicinity of the equator. There are two of them:
\begin{center}
\(5^0\,7'\) N. latitude \(178^0\,28'\) longitude,\\
\(18^0\,9'\) S. latitude \(350^0\,12'\) longitude.
\end{center}
\noindent The intensity there amounts to
\begin{center}
\begin{tabular}{cc}
in the absolute unit & according to the map\\
3,2481, & 929,6,\\
2,8281, & 809,4,
\end{tabular}
\end{center}
\noindent See Pl. XVII.

\bigskip\bigskip
\noindent §\,6.\quad\textls[120]{Ideal Accumulations of Magnetism on the Earth's Surface.}

There is no point on the earth or within it, and there can be none, where all the magnetism might be thought of as concentrated, in the way in which all the mass of the earth can be imagined as concentrated at its center. But there can be points where one can imagine a particularly large amount of magnetism con-
\clearpage\SourceLeaf{355}\HistoricalHead{346}{L}{ATLAS OF TERRESTRIAL MAGNETISM.}
\noindent centrated. These points, however, must not be confused with the magnetic poles (§ 2), with which they stand in no necessary connection either in number or in position. In fact it turns out that, while only \textls[120]{two} magnetic poles exist, the magnetism can be thought of as most accumulated at \textls[120]{three} places of the earth's surface, the south magnetism at two, the north magnetism at one, namely at
\begin{center}
\(55^0\,26'\) N. latitude \(262^0\,54'\) longitude,\\
\(70^0\,51'\) N. latitude \(115^0\,38'\) longitude,\\
\(70^0\,28'\) S. latitude \(159^0\,13'\) longitude.
\end{center}
These three places lie very close to the points where the (total) intensity has its maximum values. They are shown in Pl. III. and IV.

But where the most magnetism may be imagined as accumulated, the most magnetism need not actually be; rather it is possible that at those places there is only little or no magnetism at all, just as at the center of the earth there need actually be little or no mass, notwithstanding that the attractive force of the earth outward is such that all the mass of the earth can be thought of as concentrated there. Actual large accumulations of magnetic masses near the earth's surface will act very little, even at a small distance, in comparison with the magnetism of the whole earth, and consequently will exert a \textls[120]{local influence} only within a narrow circle. But the elements of the theory are not, and for a long time yet will not be, determined with such completeness and precision as would be necessary if such \textls[120]{local influences} were to be included as well. If one found such a region, magnetic \textls[120]{special maps} of it could be drawn up, and their comparison with the present general maps would lead to probable conjectures about the location and magnitude of the magnetic masses actually present.

\bigskip\Needspace{4\baselineskip}
\begin{center}§ 7.\quad \textls[120]{Lines without deviation.}\end{center}
There has never been a time when the magnetic needle pointed exactly to the north everywhere on the surface of the Earth; but there have always been individual regions where this was the case. These regions have, in the course of time,
\clearpage\SourceLeaf{356}\HistoricalHead{347}{R}{ACCUMULATION POINTS. LINES WITHOUT DEVIATION.}\HistoricalFoot{}{44*}
\noindent been shifted. The declination chart Taf. XIII. and XIV. gives information on\SourceUncertain{,}{.} how these regions lie at present. Their position is surveyed very easily in the above chart, where the lines that connect all the points at which the declination is zero or \(\SourceUncertain{\pm}{+}\,180^0\) are drawn somewhat more heavily. One finds \textls[120]{two} such lines, a larger and a smaller one. The \textls[120]{former} is seen coming, in the north of America, from the magnetic south pole of the Earth and continuing across Taf. XIII. to \(70^0\) S. latitude. Its further course is seen on Taf. XIV. (3rd section). It passes, namely, through the south pole of the Earth and then through the magnetic north pole (Taf. XIII.) to New Holland, through Arabia, Persia and Russia (Taf. XIV. 2nd section) to the north pole of the Earth, from where it returns to the magnetic south pole and at the same time into itself. The \textls[120]{other} line also returns into itself, but is confined to a much narrower space, in eastern Siberia, China and the adjoining sea. --- The \textls[120]{former} line falls into 4 sections\SourceUncertain{,}{.} into two where the compass points to the north, and two where it points to the south, i.\,e. where the north pole of the needle is directed to the south. From the magnetic south pole (\(73^0\,35'\) N. latitude \(264^0\,21'\) longitude) to the south pole of the Earth reaches the first section, where the north pole of the needle everywhere points to the north; between the south pole of the Earth and the magnetic north pole (\(72^0\,35'\) S. latitude \(152^0\,30'\) longitude) falls the second part, where the north pole of the needle points to the south; from the magnetic south pole to the north pole of the Earth extends the third part, where the needle again points northward with its north pole; finally, from the north pole of the Earth to the magnetic south pole runs the fourth part of our line, where the needle again points to the south with its south pole. On Taf. XIII. and XIV. the declination in the first and third sections is marked \(0^0\), in the second and fourth sections, on the other hand, on Taf. XIV. with \(\pm\,180^0\). --- In the other line the needle everywhere points northward with its north pole, which is indicated on Taf. XIII. by the declination being marked \(0^0\).

The same two lines are also found on Taf. VII. and VIII., which represent the lines of equal westerly intensity; for it is self-evident that where the compass points exactly to the north or south (i.\,e. where the declination is zero), the westerly (or easterly) intensity must also be zero. If one therefore looks in these charts for the lines where the westerly
\clearpage\SourceLeaf{357}\HistoricalHead{348}{L}{ATLAS OF TERRESTRIAL MAGNETISM.}
\noindent (or easterly) intensity is given as 0, one recognizes that they have exactly the same position and shape as the lines of vanishing declination on Taf. XIII. and XIV. These lines are the only ones\SourceUncertain{,}{.} which these charts have in common with one another, and no other chart contains these lines. If, however, on Taf. I. and II. one considers, among all the curves represented there, all the points where these curves run exactly from east to west, one easily recognizes that by connecting all these points one would obtain the same lines.

\bigskip\Needspace{6\baselineskip}
\begin{center}\S~8.\quad\textls[200]{Continuity of the magnetic curves.}\end{center}
All the lines represented in these charts, which we shall call magnetic curves for short, however different they are, have this in common, that they run on continuously and without interruption, nowhere break off suddenly or end, that two lines never unite into one nor does one line split into two branches, but that where two lines meet in a point, they cross each other. In this is shown the lawfulness in the action of the magnetic forces, which nowhere permits a jump, and where even the changes occur only gradually, nowhere suddenly. Among all 18 plates there are 8 in which no crossing of the lines occurs either, namely Taf. I. II. III. IX. X. XII. XV. XVI.

\bigskip\Needspace{6\baselineskip}
\begin{center}\S~9.\quad\textls[200]{Plate XIII.}\\
\textls[200]{Chart of the isogonic lines in \textsc{Mercator}'s projection.}\end{center}
With the consideration of the declination chart we shall begin the consideration of the plates individually. In the declination chart we distinguish Taf. XIII., which in \textsc{Mercator}'s projection comprises the whole belt of the Earth from \(70^0\) northern to \(70^0\) southern latitude, and Taf. XIV., which in stereographic projection represents the northern and southern polar regions as far as the 65th parallel of latitude (\S~1). We consider Taf. XIII. first. On this plate one finds some isogonic lines drawn completely, as far as they fall on the chart, others incompletely, as far as they were necessary to make clear the transition from one line to another. The former
\clearpage\SourceLeaf{358}\HistoricalHead{349}{R}{XIII. MERCATOR CHART OF ISOGONIC LINES.}
\noindent correspond to the following declinations
\begin{center}
\(0^0\)\SourceUncertain{,}{.}\ \(10^0\), \(20^0\), \(22^0\,13'\), \(25^0\), \(30^0\), \(40^0\)\SourceUncertain{,}{.}\ \(50^0\), \(60^0\) west,\\
\(0^0\)\SourceUncertain{,}{.}\ \ \ \(5^0\), \(10^0\), \(10^0\,15'\), \(12^0\), \(15^0\), \(20^0\), \(30^0\), \(40^0\)\SourceUncertain{,}{.}\ \(50^0\) east.
\end{center}
\noindent The latter correspond to the following declinations
\begin{center}
\(2^0\) west,\\
\(1^0\,14'\), \(2^0\,30'\), \(6^0\), \(7^0\,30'\), \(8^0\,46'{,}5\) east.
\end{center}
\noindent Finally one sees two single points given on the plate with the following declinations
\begin{center}
\(2^0\,30'\) west,\\
\(5^0\,15'\) east.
\end{center}

\bigskip
\begin{center}\textbf{Regions where the declination is westerly.}\end{center}
The regions where the declination is \textls[120]{westerly} are recognized on this plate by the fact that the declination there is marked as \textls[120]{positive}. One finds two areas separated from each other where the declination is westerly, a \textls[120]{larger} and a \textls[120]{smaller} one. The \textls[120]{larger} lies between \(264^0\) and \(152^0\) longitude and extends in latitude over the whole plate from \(70^0\) northern to \(70^0\) southern latitude. It comprises the eastern parts of North and South America, Greenland, the Atlantic Ocean, western Europe, all of Africa, Arabia and the western part of Australia. In the west it is bounded by the line of vanishing declination which goes from the magnetic south pole to the south pole of the Earth, in the east by the line of vanishing declination which comes from the north pole of the Earth and goes to the magnetic north pole. The \textls[120]{smaller} area lies in eastern Asia and comprises a part of Siberia and of the adjoining sea. It is enclosed by the line of vanishing declination that returns into itself and does not pass through the poles of the Earth. This boundary is easily surveyed, because the lines of vanishing declination are drawn more heavily. In each area there is a region where the declination changes little. In the first area this region lies in Africa (about \(13^0\) northern latitude \(4^0\) longitude), in the second in China (about \(45^0\) northern latitude \(130^0\) longitude). These two regions differ essentially from each other in that in the former there lies a crossing point of two lines of equal westerly declination, namely of two lines where the declination amounts to \(+22^0\,13'\), whereas in the latter there lies a maximum
\clearpage\SourceLeaf{359}\HistoricalHead{350}{L}{ATLAS OF TERRESTRIAL MAGNETISM.}
\noindent of westerly declination of \(2^0\,30'\). The region around the crossing point falls into 4 sectors. Toward NNW and SSE lie two sectors where the declination is somewhat greater than \(22^0\,13'\), toward WWS and NNE two sectors where it is somewhat smaller. In China, all around the point where a westerly declination of \(2^0\,30'\) occurs, the declination is somewhat smaller.

\begin{center}\textbf{Regions where the declination is easterly.}\end{center}
The regions where the declination is \textls[120]{easterly} are recognized in our plate by the fact that the declination there is marked as \textls[120]{negative}. One finds that this region forms a single connected area, which only on our map appears to fall into two parts, because the countries which in fact border on one another on this side and the other side of the 180th degree of longitude are torn apart from one another, the latter lying on the left, the former on the right side of the map. In order, however, to survey better the connection of the lines of equal declination, i.\,e. of the isogonic lines, in these border regions, the first 20 degrees of longitude are repeated at the end of the plate. This area comprises the whole plate with the exception of the two areas considered above, where the declination was westerly; it encloses the smaller of these and is separated from it by the line of vanishing declination returning into itself, which does not pass through the poles of the earth. This area contains \textls[120]{four} regions where the declination changes little, namely at
\begin{center}
\begin{tabular}{r@{\ }l@{\quad}r@{\ }l@{\quad}c@{\quad}r@{\ }l@{\quad}l}
\(0^0\) & latitude & \(116^0\) & longitude & \(-\) & \(1^0\) & \(14'\) & declination,\\
\(0^0\) & latitude & \(177^0\) & longitude & \(-\) & \(10^0\) & \(15'\) & declination,\\
\(15^0\) & S. latitude & \(220^0\) & longitude & \(-\) & \(5^0\) & \(15'\) & declination,\\
\(6^0\) & N.\,latitude & \(260^0\) & longitude & \(-\) & \(8^0\) & \(46'{,}5\) & declination.
\end{tabular}
\end{center}
In the first, second and fourth lie points of intersection of two lines of equal declination, by which each of these regions is divided into four sections, in two of which the declination is somewhat greater, in the other two somewhat smaller than at the point of intersection. In the third region lies a point where the easterly declination is a minimum, namely \(-\ 5^0\,15'\), and becomes greater all around.
\clearpage\SourceLeaf{360}\HistoricalHead{351}{R}{XIV. STEREOGRAPHIC MAP OF ISOGONIC LINES.}
\begin{center}\textls[120]{§ 10.}\quad\textls[120]{Plate XIV.}\quad\textls[120]{Map for the isogonic lines}\\ \textls[120]{in stereographic projection.}\end{center}
The map of the lines of equal declination, or of the isogonic lines, drawn in stereographic projection represents the two polar regions as far as the 65\,th degree of latitude. One finds the isogonic lines represented here completely from \(10^0\) to \(10^0\); incompletely, to illustrate the transition from one line to another, the lines corresponding to \(5^0\), \(12^0\) and \(15^0\) of easterly declination. Since these polar regions are for the most part inaccessible\SourceUncertain{,}{.} this map is indeed of less practical interest than the preceding one, but this map is nevertheless noteworthy because of the peculiar configuration of its lines. \textls[120]{First}, it strikes the eye that all these lines, in the northern as well as in the southern polar region, intersect in two points, all in the same two points. These points are, in the northern polar region, the north pole of the earth and the magnetic south pole, in the southern polar region the south pole of the earth and the magnetic north pole. The declination is the angle which two planes form with each other, the plane of the \textls[120]{astronomical} meridian with the plane of the \textls[120]{magnetic} meridian. If one draws a very small circle about the magnetic pole, the magnetic meridian is normal to it at all points, or the magnetic meridian has all possible positions at the various points of this circle. For the magnetic pole it follows from this that the position of the magnetic meridian is indeterminate, or \textls[120]{every} vertical plane laid through the pole can here be regarded as a \textls[120]{magnetic} meridian. With all these vertical planes the plane of the \textls[120]{astronomical} meridian now forms all possible declinations, and the lines of the most diverse declinations must therefore intersect in the magnetic poles. --- At the astronomical pole, on the other hand, \textls[120]{every} vertical plane laid through the pole can count as an \textls[120]{astronomical} meridian, and the plane of the magnetic meridian here forms all possible declinations with all these vertical planes; hence here too the lines of all different declinations must intersect.

Each of the two polar regions falls into two areas; in the one the declination is everywhere \textls[120]{westerly}, in the other \textls[120]{easterly}. They are recognized in our plate by the fact that the declinations are marked in the former as \textls[120]{positive}, in the latter as \textls[120]{negative}.
\clearpage\SourceLeaf{361}\HistoricalHead{352}{L}{ATLAS OF TERRESTRIAL MAGNETISM.}
\noindent These areas are separated by the \textls[120]{single} line of vanishing declination\SourceUncertain{.}{,} which is found in each polar region, and which on the map are marked between the magnetic and the true pole with \(\pm\,180^0\), outside it with \(0^0\). This boundary line is also recognizable by the fact that it is heavier than the others and alone is drawn through the true pole, which, in order to gain room for the marking of the pole, has been omitted for the others.

Noteworthy is the difference which appears in the configuration of this system of lines of equal declination in the northern and southern polar regions. In the latter this configuration is evidently far simpler and approaches a system of circles which have two points in common. In the northern polar region these lines deviate far more from the circular form and, especially in northern Siberia, form irregular figures, which lends some probability to the conjecture that the seat of the magnetic forces in the northern polar region may lie nearer to the surface than in the southern.

The consideration of the isogonic lines in the polar regions shows quite clearly that through the \textls[120]{arbitrary} intrusion of the \textls[120]{astronomical} meridian into the pictorial representation of the direction of the magnetic forces the simplicity of the pictorial representation that corresponds to nature is lost; for in these maps the astronomical pole appears as an especially remarkable point, although in the purely magnetic conditions there is nothing at all there that would correspond to this\SourceUncertain{.}{·} For the needle has at the north pole the direction of that meridian which is determined by \(247^0\,51'\) longitude, at the south pole the direction of that meridian which is determined by \(337^0\,49'\) longitude. Far simpler and more in accordance with nature would the pictorial representation of the direction of the magnetic forces be if, instead of a system of lines of equal declination, one followed the \textls[120]{lines of direction of the magnetic needle} themselves, which would run from one magnetic pole to the other through a system of points of the equator, or lines which everywhere cut the direction of the needle perpendicularly and, running around the earth like parallel circles, would pass through a system of points of some meridian circle. Of this more will be said later in the consideration of the first two plates.
\clearpage\SourceLeaf{362}\HistoricalHead{353}{R}{XV. MERCATOR MAP OF ISOCLINIC LINES.}\HistoricalFoot{XII.}{45}
\begin{center}\S\ 11.\quad\textls[120]{Plate XV}.\end{center}
\begin{center}\textls[120]{Map for the isoclinic lines in \textsc{Mercator}'s projection}.\end{center}
This plate represents completely the isoclinic lines corresponding to the inclinations proceeding from \(10^0\) to \(10^0\), so far as they fall on the map, as well as the line corresponding to \(85^0\) inclination. Even though the map of the isoclinic lines, i.~e. of the lines of equal inclination, can less often serve practical purposes than the map of the isogonic lines, i.~e. of the lines of equal declination, its consideration in itself nevertheless affords greater interest in that it gives a purer, simpler and more natural picture of the direction of the magnetic forces. If there were in the earth a single small, very powerful magnet at the center, the isoclinic lines on the surface would form nothing but parallel circles about the axis of that magnet. It is interesting to see how in reality the isoclinic lines approach that parallelism or depart from it. One notices on our plate that the isoclinic lines in fact nowhere intersect, any more than those parallel circles. In that particular case the earth's surface would fall into two parts, in one of which the magnetic needle would everywhere dip with its north pole, in the other with its south pole, and both parts would be separated by a great circle which would be perpendicular to the magnetic axis of the small central magnet. --- On this boundary line the needle would not dip at all. Indeed we see on our map the earth's surface fall into two such parts, which are separated by a line of vanishing inclination; this boundary line also comes very close to a great circle in that it cuts the equator in two almost diametrically opposite points (near \(8^0\) and \(188^0\) longitude); but it deviates greatly from a great circle in that the two points where it departs farthest from the equator do not lie diametrically opposite each other, but approximately at
\begin{center}\begin{tabular}{r@{\,}r@{\ }l@{\quad}r@{\ }l}
\(14^0\) & \(43'\) & N. latitude & \(52^0\) & longitude,\\
\(15^0\) & \(4'\) & S. latitude & \(320^0\) & longitude.
\end{tabular}\end{center}
\noindent North of this boundary line one sees the inclination on the map marked everywhere as \textls[120]{positive}, south of it as \textls[120]{negative}. The former means that the north pole of the needle dips, the latter that the south pole of the needle dips.
\clearpage\SourceLeaf{363}\HistoricalHead{354}{L}{ATLAS OF TERRESTRIAL MAGNETISM.}
\begin{center}§ 12.\quad\textbf{\textls[200]{Plate XVI.}}\quad\textls[200]{Map for the isoclinic lines}\\ \textls[200]{in stereographic projection.}\end{center}
This plate represents the isoclinic lines that correspond to the inclinations advancing from \(5^0\) to \(5^0\), and in addition the line for \(88^0\) in the northern polar region. There is only \textls[120]{one} point on the whole earth where the dipping needle stands vertical and turns its north pole downward, and likewise \textls[120]{one} point where it turns its south pole downward and stands vertical. The former point is found in our plate in the northern polar region, marked \(+90^0\); the latter in the southern polar region, marked \(-90^0\). These points are the two magnetic poles of the earth: the former, the northern one, a magnetic south pole; the latter, the southern one, a magnetic north pole. Both points are the same ones that we came to know in § 2. and Taf. XIV., as the comparison of the two plates XIV. and XVI. also shows.

On the assumption of a single central magnet these points would lie diametrically opposite each other, and the lines of equal dip would form circles around them. In reality, on the other hand, a great circle laid through those points is divided by them into a larger arc of \(198^0\,47'\) and a smaller one of \(161^0\,13'\), and the lines of equal dip depart from the circular form, especially in the northern polar region. If one wished to take the arc that they form in northern Siberia for a circular arc, one would look for the center of this circle somewhat north of Siberia and perhaps suspect a second magnetic pole there. How erroneous such an assumption or suspicion would be is shown by our map through the \textls[120]{elliptic} shape of the isoclinic lines in the northern polar region.

\bigskip
\begin{center}§ 13.\quad\textbf{\textls[200]{Plate XVII.}}\\ \textls[200]{Map of the isodynamic lines on \textsc{Mercator}'s projection.}\end{center}
In this plate of the isodynamic lines, i.e. the lines of equal intensity, the magnitude of the magnetic force is given by a number according to the hitherto customary arbitrary unit, by which the intensity in London is taken to be \(=1{,}372\). Only, to avoid fractions, all numbers have been multiplied by 1000. In § 5 the reduction factor has been given for converting all
\clearpage\SourceLeaf{364}\HistoricalHead{355}{R}{XVI. ISOCLINIC LINES.\quad XVII. ISODYNAMIC LINES.}\HistoricalFoot{}{45*}
\noindent these data into data according to the absolute unit established in the \textit{Intensitas vis magneticae}, namely 0,0034941.

This map represents the total intensity, i.e. the intensity in the direction of the dipping needle, and must be carefully distinguished from Plate XI., to be considered afterwards\SourceUncertain{.}{,} which gives a system of lines of equal horizontal intensity. One finds the isodynamic lines for all intensities advancing from 100 to 100 (according to the above unit), in addition for the intensities 825, 850, 950, 1044,4, 1650, incompletely also those for the intensities 1055 and 1675; finally three single points with the following intensities: 809,4; 929,6; 1763,1.

In general one always finds in this map two entirely separate lines for the same value of the intensity, each of which returns into itself, of which the one lies wholly or for the most part north of the equator, the other wholly or for the most part south of it. For example, one sees a line for which the intensity is given as 1500 lying entirely north of the equator, which it approaches to about \(24^0\) at \(280^0\) longitude, while at \(12^0\) longitude it departs almost \(66^0\) from it. The other line, for which the intensity is likewise given as 1500, we see falling entirely south of the equator, which it approaches to about \(26^0\) at \(135^0\) longitude, but at \(350^0\) longitude departing about \(68^0\) from it. We find the same confirmed for the lines for which the intensity is given as 1400, 1300, 1200 and 1100. The two lines for 1100 are seen to come very close to each other at two places, namely at \(110^0\) and \(250^0\) longitude, and the two lines for 1055 meet in one point at about \(7^0\) S. latitude and \(252^0\) longitude and thus form the figure of an 8. Of this curve only a small part (the crossing point) is represented in the map; but the missing parts can easily be supplied, because they are enclosed between the lines for 1100 and 1044,4 and lie very close to the latter. The upper loop of the 8 is formed by the two northern branches, the lower by the two southern ones. The whole resembles a thread that is wound twice around a cylinder and tied together at its ends. Hitherto the surface of the earth was divided by two lines corresponding to equal intensity into three parts, a northern and a southern one, where the intensity was greater, and a middle zone, where it was smaller. From now on those
\clearpage\SourceLeaf{365}\HistoricalHead{356}{L}{ATLAS OF TERRESTRIAL MAGNETISM.}
\noindent two parts unite, as the third ceases to form a full zone around the earth. Every isodynamic line for an intensity that is smaller than 1055 and greater than 1044,4 forms one single closed line. The enclosed space, however, becomes ever narrower at \(110^0\), until finally here too (in \(6^0\) N. latitude \(111^0\) longitude) the two boundaries meet and the whole line takes on the form of a horizontal \(\infty\). From now on only two islands remain of the middle zone of smaller intensities, of which, however, the one soon vanishes for the intensity 929,6 (in \(5^0\,9'\) N. latitude \(178^0\,27'\) longitude). The other vanishes in \(18^0\,27'\) S. latitude \(350^0\,12'\) longitude when one descends to the intensity 809,4. This is the \textls[120]{smallest intensity} that occurs on the whole earth. This point lies near St. Helena. --- We have so far considered the isodynamic lines for 1500 and smaller intensities. For greater intensities these lines no longer fall entirely on our map, with the exception of a line for 1750 north of the equator, which returns into itself in a narrow circuit. In the enclosed area there is a point where the intensity amounts to 1763,1, i.e. more than at all points round about. This is therefore a maximum value of the intensity, which lies in \(54^0\,32'\) N. latitude \(261^0\,27'\) longitude.

\bigskip\Needspace{6\baselineskip}
\begin{center}§ 14.\quad \textls[120]{Plate XVIII.}\quad \textls[120]{Map of the isodynamic lines}\\ \textls[120]{on stereographic projection.}\end{center}
In this map one sees, in the northern polar region, the isodynamic lines for the intensities advancing from 50 to 50 (according to the unit used here), and in addition the lines for the following intensities:
\begin{center}1675, 1688,3, 1690, 1720;\end{center}
\noindent in the southern polar region the isodynamic lines for the intensities advancing from 100 to 100 and in addition the line for 2250.

The last of these lines, for the intensity 2250, lies entirely on our map, in the southern polar region, and encloses a point where the intensity is 2260,5, i.e. greater than at all points round about and indeed on the whole earth. This maximum value of the intensity is on the map at
\begin{center}\(70^0\,9'\) S. latitude \(160^0\,26'\) longitude\end{center}
\clearpage\SourceLeaf{366}\HistoricalHead{357}{R}{XVIII. ISODYNAMIC LINES.\quad V. LINES OF EQUAL N. INTENSITY.}
\noindent indicated. In the northern polar region the shape of the isodynamic lines is less simple. The lines for intensities \SourceUncertain{1500,}{1500.} 1550, 1600, 1650 and 1675 here form lines returning into themselves\SourceUncertain{,}{.} which fall for the most part outside our plate. The space enclosed by them, in which the intensity is greater than in the boundary line, narrows for the last value at \(160^0\) longitude; for the value 1688,3 the boundary lines from both sides meet in one point, and there then remain of the space of greater intensities formerly enclosed two separate islands, of which one lies entirely on our plate, while the other, for the most part outside it, has been considered with the preceding plate. For the value 1691,8 the former vanishes in \(71^0\,21'\) N. latitude \(119^0\,57'\) longitude.

\bigskip
\begin{center}\textls[120]{\S\ 15.\quad Plate V.\quad Map of the lines}\\
\textls[120]{of equal northern intensity} \(X\) \textls[120]{on \textsc{Mercator}'s projection.}\end{center}

The maps of the isogonic, isoclinic and isodynamic lines considered so far have been drawn according to the theory of terrestrial magnetism given by Court Councilor \textsc{Gauss} (in the Resultate aus den Beobachtungen des magnetischen Vereins im Jahre 1838[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Werke V, S. 119 ff.]}\endgroup]). These maps are the only ones that people had also tried earlier, before the guiding thread of theory was available, to draw directly from experience, although, owing to the imperfection and deficiency of the observations, manifold arbitrary choices could not be avoided. See the comparison of these maps with ours below in \S~42. Here attention may only be drawn to the fact that without the guiding thread of theory no map other than those named was attempted, and that all the remaining maps, which are drawn here according to the guiding thread of theory, appear here for the first time. The reason for this does not lie in those maps having been considered more important in practice, since this reason would apply only to the declination map, but in the fact that only for those maps could the direct observations be used; for all observations consisted of declination, inclination and intensity observations. If, nevertheless, in the execution of those maps great arbitrariness could not be
\clearpage\SourceLeaf{367}\HistoricalHead{358}{L}{ATLAS OF TERRESTRIAL MAGNETISM.}
\noindent avoided, then it was evident that for other maps there would be almost no secure basis at all (whereby they would lose confidence and value); for in all other maps only such places could have been used where all \textls[120]{three} elements have been observed, of which there are as yet comparatively few. It is otherwise, however, if one follows the guidance of \textls[120]{theory}. The results that are obtained from experience by means of theory are so general that they can be cast into any form and possess equal value and deserve equal confidence in every form. Theory therefore frees one from those narrow limits and permits one to seek out and carry into execution those forms of representation which are most appropriate to the matter and to our purposes. This has been done in the following maps. Already by analogy with the way other forces of nature are usually considered and treated, it could be expected that the forces of terrestrial magnetism at the earth's surface can be considered most simply if at each point they are resolved according to the three dimensions of space, namely \textls[120]{first} the whole force into a vertical and a horizontal one, \textls[120]{then} the horizontal force into a northern (or southern) and a western (or eastern) one. This is completely justified by theory, which proves that the usual expression of the magnetic force by the three elements: total intensity, inclination and declination, is not directly suited to deeper investigations, but must for that purpose be translated into the other form. Of the forces obtained by that resolution, however, theory demonstrates so simple a connection among themselves and so simple a manner of dependence on a single function (the \textls[120]{potential}) that they are for that reason far better suited to serve as the foundation of the theory. Of these forces the following maps now give a pictorial representation.

First we consider Plate V. for the lines of equal northern (or southern) intensity, which is denoted briefly by \(X\). It represents the belt of the earth from \(70^0\) northern to \(70^0\) southern latitude in \textsc{Mercator}'s projection. In the two plates for the total intensity only the magnitude of the forces was compared, their direction not being taken into account at all. In the maps now to be considered, of the three rectangular components of the magnetic forces, besides the intensity the two opposite
\clearpage\SourceLeaf{368}\HistoricalHead{359}{R}{V. MERCATOR MAP OF THE LINES OF EQUAL N. INTENSITY.}
\noindent directions which can occur for each component, e.g. for the first, \(X\), the northern and southern direction, must be distinguished. For the northern direction when \(X\) pulls the north pole of the needle toward the north) \(X\) is designated as \textls[120]{positive}, for the southern direction as \textls[120]{negative}. Accordingly it is found that on our Plate V, i.e. between \(70^0\) northern and \(70^0\) southern latitude, \(X\) is everywhere positive, as is proved by the following list of the lines of equal values of \(X\) that are represented on the plate. All lines are drawn completely for all values differing by 100, from \(X=+100\) to \(X=+1000\), and for \(X=+963\)\quad In addition, to make the transitions clear, the lines for \(X=+495\), \(X=+725\), \(X=+816,9\), \(X=+980\) and \(X=+1030\) are drawn incompletely.

The greatest values of \(X\) are seen near the equator, and they decrease toward both poles (with the total intensity it was the reverse). Here too, therefore, one mostly finds double lines for the same value of \(X\), one north, the other south of the equator. E.g. for \(X=+700\) one finds a line north of the equator, which it approaches to within \(22^0\,30'\) at \(330^0\) longitude, while at \(60^0\) longitude it departs from it by more than \(49^0\); a second south of the equator, which it approaches to within \(8^0\) at \(33^0\) longitude, while between \(330^0\) and \(340^0\) longitude it goes beyond the 70th parallel of latitude. The same is also found for \(X=+800\), except that the two lines which correspond to this value of \(X\) come very close to each other at \(357^0\) longitude. For \(X=+816,9\) the two lines meet in one point at \(6^0\) N. latitude, \(357^0\) longitude, and form the figure of an 8 (of which the crossing point is represented on the map). Up to this point the two lines of equal values of \(X\) had divided the map into three parts, into a northern and a southern part of smaller northern intensity and into a middle zone of greater northern intensity. From here on the first two parts unite at the crossing point indicated above. If one considers, e.g., the line for \(X=+900\) (which is present only singly), one sees that it encloses a region of greater intensities near the equator which no longer encircles the whole earth, but leaves a gap from \(321^0\) through \(0^0\) to \(27^0\) longitude. For increasing \(X\) this region narrows at \(160^0\) longitude, and for \(X=+963\) opposite parts of the boundary line meet at \(15^0\) S. latitude, \(160^0\) longitude in one
\clearpage\SourceLeaf{369}\HistoricalHead{360}{L}{ATLAS OF TERRESTRIAL MAGNETISM.}
\noindent point, so that the figure of a recumbent \(\infty\) is formed, which is drawn completely on the map. From here on only two islands remain of the middle zone of greater intensities, one of which vanishes for \(X=+1050{,}6\) at \(12^0\) N. latitude, \(104^0\) longitude, the other for \(X=+1056{,}2\) at \(1^0\) N. latitude, \(255^0\) longitude. At this last point, therefore, the greatest northern intensity on the whole earth is found.

In the description given so far of the present Plate V. a great similarity strikes one with the description of Plate XVII. of the isodynamic lines given in § 13, only with the difference that in the regions where crossing points are found there, minimum values are found here, but where crossing points are found here, maximum values are found there; yet the position of those points stands in no necessary connection with these and by no means agrees exactly.

Remarkable is the shape of the lines of equal values of \(X\) below the southern tip of Africa, where \(X\) has already decreased \(33^0\) from the equator so far that it amounts to only \(+500\), while \(X\) still possesses the same value at the same longitude (about \(40^0\)) also \(70^0\) from the equator. In the bay formed there by the line for \(X=+500\) the value of \(X\) changes only very little.

\bigskip\Needspace{6\baselineskip}
\begin{center}§ 16.\quad \textls[120]{Plate VI.}\quad \textls[120]{Map for the lines of equal northern}\\ \textls[120]{intensity} \(X\) \textls[120]{in stereographic projection.}\end{center}

In the two polar regions, which this map represents in stereographic projection up to the 65\,th parallel of latitude, we shall first direct our attention to the two astronomical and magnetic poles. Since at the magnetic poles the horizontal intensity vanishes (§ 2), the northern intensity \(X\) also vanishes, i.e. the line for \(X=0\) passes through the magnetic poles. Our map confirms this if one locates these poles at
\begin{center}\(73^0\,35'\) N. latitude \(264^0\,21'\) longitude,\\ \(72^0\,35'\) S. latitude \(152^0\,30'\) longitude.\end{center}
\noindent The same line, however, must also pass through the astronomical pole, because this point can be regarded as belonging to that meridian to which the magnetic needle there stands perpendicular, where then the intensity \(X\) in
\clearpage\SourceLeaf{370}\HistoricalHead{361}{R}{VI. STEREOGRAPHIC MAP OF THE LINES OF EQUAL N. INTENSITY.}\HistoricalFoot{XII.}{46}
\noindent the direction of this meridian is zero. Indeed, one sees on the map the lines for \(X=0\) pass through the astronomical pole in the northern as well as in the southern polar region. This point, however, can also be regarded as belonging to that meridian which coincides with the direction of the magnetic needle, where then the intensity \(X\) in the direction of this meridian equals the entire horizontal intensity at this point, i.e. at the North Pole \(=118{,}7\), at the South Pole \(=453{,}0\). From this one easily sees that through the former point all lines for \(X<+118{,}7\) and \(X>-118{,}7\), through the latter point all lines for \(X<+453\) and \(X>-453\) must pass, if one observes that north and south change their meaning on opposite sides of the pole, and that therefore the intensity \(X\) in a line passing through the pole, which on this side was called northern or positive, is designated on the other side as southern or negative, and conversely. It follows from this of itself that in both polar regions there occur areas where the intensity \(X\) is southern or negative, which was not the case in the preceding plate between \(70^0\) northern and southern latitude, where the intensity was everywhere found to be northern or positive. Accordingly, on our plate the lines for positive and negative values of \(X\) have now been drawn in the northern polar region for the values advancing from 50 to 50, with the exception of the values \(+250\) and \(+350\), and in the southern polar region for the values advancing from 100 to 100 and in addition for the value \(+650\). The line for \(X=0\) returns into itself and encloses the area of the southern or negative values of \(X\). In this area there is a point where the value of \(X\) is a minimum, or the southern intensity a maximum. One notices that this point lies not in the middle of the area but at its edge, namely in the pole itself.

\bigskip\bigskip
\begin{center}\textls[120]{§ 17.\quad Plate VII.\quad Map for the lines of equal western}\\
\textls[120]{intensity \(Y\) according to \textsc{Mercator}'s projection.}\end{center}

On this plate the lines between \(70^0\) northern and southern latitude for positive and negative values of \(Y\), namely for the values advancing from 50 to 50 and in addition in part, for a better overview of the transitions, for the following values of \(Y\):
\clearpage\SourceLeaf{371}\HistoricalHead{362}{L}{ATLAS OF TERRESTRIAL MAGNETISM.}
\[
+287{,}9;\quad-19{,}0;\quad-75{,}0;\quad-160{,}9;\quad-166{,}4
\]
\noindent have been represented.

At the very first glance a great similarity in many respects between this plate and Pl. XIII. for the isogonic lines strikes the eye, even if on more attentive consideration very essential differences emerge. Both maps have, \textls[120]{first}, three lines entirely in common, because the lines of vanishing declination are also lines of vanishing western intensity (§ 7), whereby the present plate falls into the same subdivisions as that one (§ 9), namely into two subdivisions where the intensity \(Y\) is western or positive, and into one where it is eastern or negative. \textls[120]{Further}, everywhere the declination is small, the lines for equal values of \(Y\) deviate very little from the isogonic lines. In general this holds of the regions near the equator, where only in Africa does the declination rise to \(22^0\), and for that reason the shape of the two systems of lines also deviates considerably there. Farther from the equator the declination is small in almost the whole of Asia, and one therefore notices there a very great similarity between the two plates, especially near the line of vanishing declination returning into itself in eastern Asia. With the exception of this region the similarity of the two plates decreases with the distance from the equator, and one can expect in advance that in the polar regions nothing at all of such a similarity is perceived. ---

We further note a principal maximum and principal minimum and a secondary maximum and two secondary minima, as well as four crossing points on this map, namely
\begin{center}
\begin{tabular}{@{}l@{\quad}c@{\,}r@{\quad}c@{\quad}r@{\ }l@{\quad}r@{\ }l@{}}
Principal maximum & \(+\) & 339,7 & at & \(5^0\) & N.\,latitude & \(10^0\) & longitude \\
Principal minimum & \(-\) & 224,5 & » & \(41^0\) & N.\,latitude & \(215^0\) & longitude \\
Secondary maximum & \(+\) & 33,7 & » & \(41^0\) & N.\,latitude & \(131^0\) & longitude \\
Secondary minimum 1. & \(-\) & 90,8 & » & \(15^0\) & S.\,latitude & \(220^0\) & longitude \\
Secondary minimum 2. & \(-\) & 87,5 & » & \(30^0\) & N.\,latitude & \(81^0\) & longitude \\[1.5ex]
Crossing point 1. & \(+\) & 287,9 & at & \(34^0\) & S.\,latitude & \(26^0\) & longitude \\
Crossing point 2. & \(-\) & 19,0 & » & \(1^0\) & N.\,latitude & \(118^0\) & longitude \\
Crossing point 3. & \(-\) & 160,9 & » & \(9^0\) & N.\,latitude & \(256^0\) & longitude \\
Crossing point 4. & \(-\) & 166,4 & » & \(4^0\) & N.\,latitude & \(182^0\) & longitude.
\end{tabular}
\end{center}
\clearpage\SourceLeaf{372}\HistoricalHead{363}{R}{VII. VIII. LINES OF EQUAL WESTERN INTENSITY.}\HistoricalFoot{}{46*}
\begin{center}\textls[120]{\S~18.\quad Plate VIII.\quad \SourceUncertain{[}{.}Map] for the lines of equal western}\\ \textls[120]{intensity \(Y\) according to stereographic projection.}\end{center}

On this plate, in both polar regions, the lines for positive and negative values of \(Y\) have been represented for the values advancing from 50 to 50, and in addition, in the northern one, to clarify the transitions, the lines for the following values of \(Y\):
\[
+175;\quad\pm110;\quad\pm106{,}5;\quad\pm60;\quad\pm53{,}3.
\]

This plate agrees with Plate XIV. for the isogonic lines merely in that through each polar region there passes a line of vanishing declination and of vanishing western intensity, which are the same. This line here, as there, bounds the regions of western (positive and eastern (negative) intensities. In this plate, too, several lines intersect at the true pole, but not all, as in Pl. XIV., but only those for which the values of \(X\) are equal to the values of \(Y\) in the lines intersecting on Pl. VI. The northern and the southern polar region are very different on this map: the latter is covered by a very regular, the former by a very irregular system of lines. Particularly striking is the difference that in the southern polar region the larger eastern and western intensities spread out from the true pole at right angles to the 0 line, while both maxima coincide in the pole; in the northern polar region these maxima do not coincide in the pole but fall at a great distance from the pole, outside our plate, and we have learned their position in considering the preceding Pl. VII. --- In the northern polar region two crossing points are still to be mentioned, namely
\begin{align*}
Y&=-\phantom{1}\phantom{0}53{,}3\ \text{ at }\ 77^0\ \text{N. latitude}\ \ \phantom{1}94^0\ \text{longitude,}\\
Y&=-106{,}5\ \text{ at }\ 84^0\ \text{N. latitude}\ \ 181^0\ \text{longitude.}
\end{align*}

\bigskip
\begin{center}\textls[120]{\S~19.\quad Plate XI.\quad Map for the lines of equal horizontal}\\ \textls[120]{intensity according to \textsc{Mercator}'s projection.}\end{center}

Before passing on to the map of the last of the three rectangular components, namely to the map for the lines of equal vertical inten-
\clearpage\SourceLeaf{373}\HistoricalHead{364}{L}{ATLAS OF TERRESTRIAL MAGNETISM.}
\noindent sity, some considerations on the map for the lines of equal horizontal intensity may first be inserted here, because of its closer relations to the preceding maps, which also represented lines of equal horizontal intensity, but separately according to northern and western direction.

Plate XI. for the lines of equal horizontal intensity from \(70^0\) northern to \(70^0\) southern latitude according to \textsc{Mercator}'s projection is in many respects so similar to the corresponding Pl. V. for the lines of equal northern intensity that the description of the latter (\S~15) for the most part fits the former as well. Hence only a few supplementary remarks are needed here. \textls[120]{First}, similar as the two maps are, they nevertheless have neither a line nor a point in common; in particular, the maxima and crossing points on the two maps do lie very close together, but still do not coincide. \textls[120]{Second}, just as in Pl. V. the position of the maxima and crossing points corresponded to the position of the crossing points and minima in Pl. XVIII. for the isodynamic lines, so something similar may now be expected when one compares Pl. XI. and XVIII., which is confirmed by the following compilation of the positions of these points in all three maps.

\begin{center}
\begin{tabular}{l|r|r|lr}
 & \multicolumn{1}{c|}{\footnotesize Latitude} & \multicolumn{1}{c|}{\footnotesize Longitude} & & \\
\hline\hline
Total intensity & \(+\;\;5^0\) & \(178^0\) & Minimum 1\ \ .\ .\ . & \(929{,}6\phantom{5}\) \\
Horiz. intens. & \(-13^0\) & \(155^0\) & Crossing point\ \ . & \(975{,}25\) \\
North. intensity & \(-15^0\) & \(160^0\) & Crossing point & \(+\,963{,}0\phantom{5}\) \\
\hline
Total intensity & \(-18^0\) & \(350^0\) & Minimum 2\ \ .\ .\ . & \(809{,}4\phantom{5}\) \\
Horiz. intens. & \(+\;\;2^0\) & \(345^0\) & Crossing point\ \ . & \(869{,}6\phantom{5}\) \\
North. intensity & \(+\;\;6^0\) & \(357^0\) & Crossing point & \(+\,816{,}9\phantom{5}\) \\
\hline
Total intensity & \(-\;\;7^0\) & \(252^0\) & Crossing point & \(1055{,}0\phantom{5}\) \\
Horiz. intens. & \(+\;\;1^0\) & \(257^0\) & Maximum\ .\ .\ . & \(+\,1068{,}3\phantom{5}\) \\
North. intensity & \(+\;\;1^0\) & \(255^0\) & Maximum\ .\ .\ . & \(+\,1056{,}2\phantom{5}\) \\
\hline
Total intensity & \(+\;\;6^0\) & \(111^0\) & Crossing p.\ 2\ . & \(1044{,}4\phantom{5}\) \\
Horiz. intens. & \(+13^0\) & \(103^0\) & Maximum\ .\ .\ .\ . & \(1051{,}25\) \\
North. intensity & \(+12^0\) & \(104^0\) & Maximum\ .\ .\ . & \(+\,1050{,}6\phantom{5}\) \\
\end{tabular}
\end{center}

Finally, \textls[120]{thirdly}, it is still to be pointed out that in Pl. XI. of the horizontal
\clearpage\SourceLeaf{374}\HistoricalHead{365}{R}{XI. XII. LINES OF EQUAL HORIZONTAL INTENSITY.}
\noindent intensity there are also a maximum, a minimum and two crossing points, which are absent in the other two plates, namely a
\begin{center}\begin{tabular}{@{}l@{\quad}l@{\quad}l@{\ }r@{\ }l@{\ }r@{\ }l@{}}
Maximum\ .\ .\ .\ .\ . & 993 & at & \(23^0\) & S. latitude & \(188^0\) & longitude\\
Minimum\ .\ .\ .\ .\ . & 560 & at & \(36^0\) & S. latitude & \(48^0\) & longitude\\
Crossing point 1. & 987,8 & at & \(17^0\) & S. latitude & \(207^0\) & longitude\\
Crossing point 2. & 581,5 & at & \(48^0\) & S. latitude & \(69^0\) & longitude.
\end{tabular}\end{center}

\bigskip
\begin{center}\S~20.\quad\textls[120]{Plate XII.}\quad\textls[120]{Map for the lines of equal horizontal intensity in stereographic projection.}\end{center}

The polar regions represented on the present map as far as the 65th degree of latitude behave quite differently from the belt of the earth from \(70^0\) northern to \(70^0\) southern latitude represented in the preceding map. Here the lines of equal horizontal intensity show no similarity at all to the lines of equal northern intensity. In the latter map almost all the lines intersected at the astronomical pole; in the present map not only does no intersection take place at the pole, but none takes place anywhere at all. There, there was a line returning into itself, on which the northern intensity was zero and which enclosed the area of the southern intensities; here there is in each polar region only one point where the horizontal intensity is zero, and this point is in the northern polar region the magnetic south pole, in the southern polar region the magnetic north pole. Negative intensities do not occur here at all, because here only the magnitude and not the direction of the force comes into consideration. --- One finds on the map all the lines in which the value of the horizontal intensity advances in steps of 100.

\bigskip
\begin{center}\S~21.\quad\textls[120]{Plate IX.}\quad\textls[120]{Map for the lines of equal vertical intensity} \(Z\) \textls[120]{in} \textsc{Mercator}'s \textls[120]{projection.}\end{center}

This plate contains the lines of equal vertical intensity \(Z\) from \(70^0\) northern to \(70^0\) southern latitude in \textsc{Mercator}'s projection. The values of \(Z\) for which the lines are drawn on our map advance from \(-2200\) to \(+1600\) in steps of 200 units. In addition, the lines for \(+1700\) and \(+1730\) are given, as well as the point at which
\clearpage\SourceLeaf{375}\HistoricalHead{366}{L}{ATLAS OF TERRESTRIAL MAGNETISM.}
\noindent the positive values of \(Z\) reach their maximum. The positive sign indicates that the vertical part of terrestrial magnetism pulls the north pole of the magnetic needle downward, the negative sign that it pulls its south pole downward. On the line for which \(Z=0\), the direction of the magnetic force is horizontal. This line coincides entirely with the one where the inclination is zero (on Pl. XV.), and one will in general find a great similarity between the middle part of our map, to which small values of \(Z\) correspond irrespective of sign, and the corresponding part of the inclination map (Pl. XV.). With increasing distance from the line for which \(Z=0\), this similarity gradually becomes less and is finally lost entirely; instead there emerges a similarity with the lines for equal values of the total intensity, which can be recognized both in the position of the point where a maximum value occurs and in the shape of the lines which immediately surround this point. On our map the point where the vertical intensity is positive and a maximum falls at \(58^0\,41'\) north. latitude and \(262^0\,4'\) longitude; the greatest value itself is found to be \(+1747{,}92\). The curves immediately surrounding this point have an elliptical form whose major axis runs from north-west to south-east. In Pl. XVII. we find the corresponding point, where the total intensity is a maximum, at \(54^0\,26'\) north. latitude and \(261^0\,27'\) longitude, and the curves immediately surrounding it have a position and shape similar to those for \(Z\).

\bigskip
\begin{center}§ 22.\quad \textls[120]{Plate X.}\quad [\textls[120]{Map}] \textls[120]{for the lines of equal vertical intensity} \(Z\) \textls[120]{in stereographic projection.}\end{center}
Plate X. gives the polar regions in the same extent and form as before. The second section contains the lines to which the following values of \(Z\) belong: \(+1500\), \(+1600\), \(+1650\), \(+1675\), \(+1700\), \(+1725\), insofar as these lines lie between the pole and \(65^0\) northern latitude. The similarity to Pl. XVII. indicated for the northern parts of the first section appears here too with Pl. XVIII. second sect., even if less conspicuously. In Pl. XVIII. there appeared a maximum at \(71^0\,21'\) north. latitude and \(119^0\,57'\) longitude, and a crossing point. Both
\clearpage\SourceLeaf{376}\HistoricalHead{367}{R}{IX. X. LINES OF EQUAL VERTICAL INTENSITY.}
\noindent are absent on Pl. X., yet a tendency toward a maximum and toward a point of intersection is unmistakable.

The third section contains, advancing in steps of 200 units, the lines corresponding to the vertical intensities from \(-1400\) to \(-2200\), and in addition the line for \(-2250\). The point at which the vertical intensity reaches the greatest negative value falls in this section, namely at \(70^0\,50'\) southern latitude and \(158^0\,22'\) longitude. The value of this maximum itself is \(-2258{,}76\). The total intensity showed in the corresponding section a maximum at \(70^0\,9'\) latitude and \(160^0\,26'\) longitude. The shape of the lines surrounding the two maximum points again shows a high degree of similarity.

\bigskip\bigskip
\noindent\hangindent=2em\hangafter=1 § 23[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{From this paragraph on, the numbers in the original edition are too large by 1; this oversight is pointed out in a »Correction« on S. 36 of the original edition.]}\endgroup]. \textls[120]{Plate III. Map for the ideal distribution of the magnetic fluids on the earth's surface in \textsc{Mercator}'s projection.}

In the maps considered \textls[120]{so far}, the totality of the \textls[120]{effects} of terrestrial magnetism on the earth's surface has been completely represented, and indeed in a \textls[120]{threefold} manner:
\begin{center}
\textls[120]{first}, by declination, inclination and intensity,\\
Plates XIII. to XVIII.;\\[.3\baselineskip]
\textls[120]{second}, by northern, western and vertical intensity,\\
Plates V. to X.;\\[.3\baselineskip]
\textls[120]{third}, by horizontal and vertical intensity and declination,\\
Plates IX. to XIV.
\end{center}

It would be very interesting if the \textls[120]{causes}, too, could be placed before the eyes in a simple and intelligible way by a pictorial representation. Such a representation is actually possible under the guidance of the theory and is given here in the map Pl. III. and IV., which are headed with the words:
\begin{center}»Ideal distribution of terrestrial magnetism on the earth's surface«.\end{center}
\clearpage\SourceLeaf{377}\HistoricalHead{368}{L}{ATLAS OF TERRESTRIAL MAGNETISM.}
\noindent \textls[120]{Terrestrial magnetism} is the cause of the magnetic phenomena observed on the earth's surface, and a representation of these causes consists in the specification of the \textls[120]{distribution} of that magnetism.

One should recall here\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{See \textsc{Schumacher}'s Jahrbuch für 1836 [Werke V, S. 315---344, especially S. 320.]}\endgroup that by \textls[120]{magnetism} in general one has to imagine two fine substances, which are called magnetic \textls[120]{fluids} (in order to denote their easy mobility in soft iron), and which are distinguished by the additions \textls[120]{northern} and \textls[120]{southern} fluid. Of these magnetic fluids, which are thought of as distributed in the earth as in all magnets, one assumes that they act on one another, those of the same name repelling, those of different name attracting, and indeed we now know from exact experiments that the strength of this repulsion or attraction between two particles of such fluids is in the inverse ratio of the square of the distance. By \textls[120]{terrestrial magnetism} one understands the magnetic fluids distributed in the earth, and the knowledge of the \textls[120]{quantity} of each of these two fluids contained in the earth, together with the knowledge of their \textls[120]{distribution}, constitutes the complete knowledge of the \textls[120]{causes of all phenomena of terrestrial magnetism}.

But it is impossible to attain such a complete knowledge of these causes, even if one had investigated all the effects in the whole of external space; for one can, e.g.\ distribute \textls[120]{more or less or all} of the magnetism actually present in the interior of the earth over the surface at will in such a way that the effects in the whole of space suffer no change whatever thereby. For a \textls[120]{pictorial} representation of the causes it is therefore most expedient to distribute all \textls[120]{magnetism accordingly over the earth's surface}, because the distribution on a \textls[120]{surface} can be represented pictorially, which does not hold for the distribution in a solid space. But since one cannot assert of this distribution that it is the \textls[120]{actual} one, but only that it produces the same effects in the whole of space, it is called an \textls[120]{ideal} one. Since it is impossible to specify that \textls[120]{actual} distribution, one cannot demand more than this \textls[120]{ideal} one when one asks for the causes of the phenomena of terrestrial magnetism.
\clearpage\SourceLeaf{378}\HistoricalHead{369}{R}{III. MERCATOR MAP OF THE IDEAL DISTRIBUTION.}\HistoricalFoot{XII.}{47}
This \textls[120]{ideal} distribution is represented pictorially on Taf. III. and IV., in that all points of the earth's surface at which, according to the theory, the \textls[120]{density} of the magnetic fluid must be assumed to be \textls[120]{equally} large are connected by lines. To determine the \textls[120]{magnitude} of the density, a number has been written beside each line which, it is true, expresses it in an arbitrary measure (on which the customary arbitrary measure of magnetic intensity is based), but which can easily be brought to an absolute measure by the reduction factor 0,0034941 given in § 5.

Let us first consider the belt of the earth between \(70^0\) northern and \(70^0\) southern latitude, as it is represented on Plate III. in \textsc{Mercator}'s projection. Here the lines corresponding to the densities \(-175\) to \(+250\) are given, proceeding 25 by 25 units, and in addition the lines for \(-198{,}2\), \(-203\), \(-207\) and for \(+270\). The line by which the points are connected at which the density of the magnetic fluid is zero intersects the equator at \(6^0\) and \(185^0\) longitude; to the north it recedes from it as far as \(16^0\), to the south as far as \(15\tfrac{1}{2}{}^0\). In addition there is also a second maximum of latitude of \(7^0\,48'\) at \(140^0\) longitude and a minimum of \(7^0\) at \(115^0\) longitude. North of this line the density is given as negative, south of it it is everywhere positive, which is meant to indicate that one must imagine the northern part of the earth's surface covered with southern magnetic fluid, the southern part with north magnetism. In the shape of the more northerly lines we see the greatest northern distances from the equator increase rapidly, while the smallest distance grows much more slowly. At \(55^0\,26'\) northern latitude and \(262^0\,54'\) longitude there is a point where the accumulation of the southern magnetic fluid is a maximum. The density here amounts to 209,1 of the units chosen by us. This point does not coincide with the one where the intensity was a maximum (\(54^0\,32'\) latitude[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{In § 21, above S. 366, the northern latitude of the point where the total intensity is a maximum is given as \(54^0\,26'\).]}\endgroup] and \(261^0\,27'\) longitude), but it lies in its vicinity.

The lines on which one may imagine the northern magnetic fluid equally distributed lie south of the line where the density is
\clearpage\SourceLeaf{379}\HistoricalHead{370}{L}{ATLAS OF TERRESTRIAL MAGNETISM.}
\noindent zero; their shape becomes more regular toward the south, in that the wave form, which emerged ever more strongly in the northern curves, is gradually lost entirely. --- Finally, attention may also be drawn to the great similarity which exists between the system of lines of this map and that of the equal values of the vertical intensity, Taf. IX., which is merely indicated here, because we shall return to it in the following §, after the consideration of the polar regions represented on Taf. IV.

\bigskip\bigskip
\begin{center}§ 24. \textls[120]{Plate IV.}\quad \textls[120]{Map of the ideal distribution of the magnetic fluids on the earth's surface in stereographic projection.}\end{center}
The second section of Taf. IV. contains the lines to which the densities \(-175\), \(-180\), \(-185\), \(-190\), \(-194\), \(-196\), \(-198{,}19\), \(-200\) and \(-203\) correspond, all of which are present only \textls[120]{once}. The two branches of the lines for densities smaller than \(-198{,}19\) come ever closer to each other at \(180^0\) longitude, and for \(-198{,}19\) the two branches meet and form a crossing point at \(78^0\,31'\) north. latitude and \(177^0\,9'\) longitude, whereby two isolated regions arise in which the density is greater than 198,19. In each of these two regions there is a maximum of the density of south magnetism. One of them we have already come to know in considering the first section; the second falls in this section, namely at \(70^0\,51'\) N.\,latitude and \(115^0\,38'\) longitude. At this point the density amounts to 199,95. This point too does not coincide with the one where the total intensity reaches a maximum value in the same region, but lies \(31'\) further south and \(4^0\,19'\) further east than it. All lines to which a density between \(-198{,}19\) and 199,95 corresponds should be found twice in each of the two island-shaped regions; we have, however, given them only once, namely for the values of \(-\;199{,}0\) and \(-\;199{,}5\) on the smaller island, and have omitted them on the larger island because there they would have come too close to the lines for the values of \(-198{,}19\) and \(-200\). ---

\bigskip
The third section of Taf. IV. gives for the southern polar region of our map the lines for the density values from \(+140\) to \(+260\), 20 by
\clearpage\SourceLeaf{380}\HistoricalHead{371}{R}{IV. STEREOGRAPHIC MAP OF THE IDEAL DISTRIBUTION.}\HistoricalFoot{}{47*}
\noindent 20 units\SourceUncertain{,}{.} and in addition the lines\SourceUncertain{,}{.} which correspond to the values \(+272\) and \(+275\). The point\SourceUncertain{,}{.} at which the greatest accumulation of north-magnetic fluid on the earth's surface can be imagined, lies at \(70^0\,28'\) S. latitude and \(159^0\,13'\) longitude. The density there amounts to \(+277{,}66\). This point lies not far from the one where the total intensity is a maximum, namely \(70^0\,9'\) S. latitude and \(160^0\,26'\) longitude.

In the preceding \S\S\ we have frequently drawn attention to the similarities\SourceUncertain{,}{.} which existed in many regions between the maps considered in succession. These similarities among those maps could not excite any surprise\SourceUncertain{,}{.} because they are not accidental, but have their ground in simple and known relations. For in those maps all the objects represented were \textls[120]{elements} of the magnetic forces, of which, however, \textls[120]{many more} than are necessary for the complete determination of the latter\SourceUncertain{,}{.} were represented graphically. For the complete determination of the magnetic forces, as is well known, only 3 elements are necessary; but 7 elements have been represented graphically on Plates V.—XVIII. Between these 7 elements there therefore exist very many and known relations, and it could be conjectured that some of the many affinities of those 7 elements among one another would make themselves recognizable through similarities in their graphical representations, which closer examination has also confirmed. The similarities to which attention has been drawn in those maps could therefore not excite any surprise\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{For the sake of an overview we shall here once more briefly put together the similarities and affinities mentioned above in the maps of those 7 elements, which all refer to the magnitude and direction of the magnetic forces, and in each case indicate how their ground can be demonstrated simply and easily in known relations.\par If for brevity we denote the declination, inclination, horizontal and total intensity by \(\delta\), \(i\), \(\omega\) and \(\psi\), then
\[
\begin{alignedat}{2}
\mathrm{tang}\,\delta&=\frac{Y}{X},&\qquad \omega&=\surd(XX+YY),\\
\mathrm{tang}\,i&=\frac{Z}{\omega},&\qquad \psi&=\surd(ZZ+\omega\omega).
\end{alignedat}
\]
\par If \(Y=0\), then also \(\delta=0\); \textls[120]{the lines without deviation on the declination map and the lines for which the west-}}\endgroup.
\clearpage\SourceLeaf{381}\HistoricalHead{372}{L}{ATLAS OF TERRESTRIAL MAGNETISM.}
\tolerance=9999\emergencystretch=6em
But the case is different with our present map in comparison with all the earlier ones. Here we are not dealing with related elements of the same
% [witness: below this printed line the scan shows only broken dash-like remnants of a line, then a gap; the text resumes with the end of a divided word, »liche«]
\textls[120]{ern} \penalty0 \textls[120]{intensity} \penalty0 \textls[120]{is} \penalty0 \textls[120]{zero} \penalty0 \textls[120]{will therefore coincide}. Small changes of \(\delta\) are connected with the corresponding changes \(\triangle X\) and \(\triangle Y\) of \(X\) and \(Y\) in such a way that the increment of \(\delta\) is proportional to the quantity \(X\triangle Y-Y\triangle X\). The changes of \(Y\) are very large in the vicinity of the points where \(Y=0\), and if \(X\) is considerable and the changes of \(X\) are not very large, then the change of \(\delta\) will be nearly proportional to that of \(Y\), and equal values of \(\triangle Y\) will correspond to nearly equal values of \(\delta\).

\textls[120]{The} \penalty0 \textls[120]{lines} \penalty0 \textls[120]{that} \penalty0 \textls[120]{correspond} \penalty0 \textls[120]{to} \penalty0 \textls[120]{equal,} \penalty0 \textls[120]{not} \penalty0 \textls[120]{too} \penalty0 \textls[120]{considerable} \penalty0 \textls[120]{values} \penalty0 \textls[120]{of the} \penalty0 \textls[120]{westerly} \penalty0 \textls[120]{intensity} \penalty0 \textls[120]{are} \penalty0 \textls[120]{therefore,} \penalty0 \textls[120]{in general,} \penalty0 \textls[120]{very} \penalty0 \textls[120]{similar} \penalty0 \textls[120]{to the} \penalty0 \textls[120]{lines} \penalty0 \textls[120]{of} \penalty0 \textls[120]{equal} \penalty0 \textls[120]{declination} \penalty0 \textls[120]{in the} \penalty0 \textls[120]{same} \penalty0 \textls[120]{region}. Near the magnetic poles, however, this similarity shows itself only to a small degree, because here \(X\) also has very small values. --

If \(X=0\), then \(\delta=90^0\); \textls[120]{the} \penalty0 \textls[120]{lines} \penalty0 \textls[120]{for} \penalty0 \textls[120]{which} \penalty0 \textls[120]{the} \penalty0 \textls[120]{northerly} \penalty0 \textls[120]{intensity} \penalty0 \textls[120]{is} \penalty0 \textls[120]{zero} \penalty0 \textls[120]{therefore} \penalty0 \textls[120]{coincide} \penalty0 \textls[120]{with} \penalty0 \textls[120]{those} \penalty0 \textls[120]{where} \penalty0 \textls[120]{the} \penalty0 \textls[120]{declination} \penalty0 \textls[120]{amounts} \penalty0 \textls[120]{to} \penalty0 \textls[120]{\(90^0\)}.

Since \(X\) receives the value zero only in the region of the magnetic poles, where \(Y\) is also very small, the similarity between the lines for \(X\) and for \(\delta\) will here take place only to a very small extent.

The changes of the horizontal intensity are nearly proportional to the quantity \(X\triangle X+Y\triangle Y\). If \(Y=0\), then \(\omega=X\), \(\triangle\omega=\triangle X\). \textls[120]{In} \penalty0 \textls[120]{the} \penalty0 \textls[120]{regions} \penalty0 \textls[120]{where} \penalty0 \textls[120]{the} \penalty0 \textls[120]{westerly} \penalty0 \textls[120]{intensity} \penalty0 \textls[120]{is small,} \penalty0 \textls[120]{the} \penalty0 \textls[120]{northerly,} \penalty0 \textls[120]{on the other hand,} \penalty0 \textls[120]{is considerable,} \penalty0 \textls[120]{the} \penalty0 \textls[120]{lines} \penalty0 \textls[120]{of equal} \penalty0 \textls[120]{values} \penalty0 \textls[120]{of the} \penalty0 \textls[120]{horizontal} \penalty0 \textls[120]{intensity} \penalty0 \textls[120]{will} \penalty0 \textls[120]{have} \penalty0 \textls[120]{much} \penalty0 \textls[120]{similarity} \penalty0 \textls[120]{to} \penalty0 \textls[120]{the} \penalty0 \textls[120]{lines} \penalty0 \textls[120]{of} \penalty0 \textls[120]{equal} \penalty0 \textls[120]{northerly} \penalty0 \textls[120]{intensity}. This similarity is found in Plate~V. and Plate~XI. in the regions lying near the equator. In the position of the points, however, where a maximum of \(X\) or a crossing point occurs, one must not expect great agreement between the two maps, because here the changes of \(X\) are very small, whereas for \(Y\) they can be very considerable.

Since the values of \(Y\) are greater than the values of \(X\) only in the polar regions, over a small extent, and here in general the changes of \(X\) are more considerable than those of \(Y\), \textls[120]{there} \penalty0 \textls[120]{is} \penalty0 \textls[120]{nowhere} \penalty0 \textls[120]{any} \penalty0 \textls[120]{similarity} \penalty0 \textls[120]{between} \penalty0 \textls[120]{the} \penalty0 \textls[120]{maps} \penalty0 \textls[120]{for} \penalty0 \textls[120]{the} \penalty0 \textls[120]{westerly} \penalty0 \textls[120]{intensity} \penalty0 \textls[120]{and} \penalty0 \textls[120]{for the} \penalty0 \textls[120]{horizontal} \penalty0 \textls[120]{intensity}.

If at the same time \(X=0\) and \(Y=0\), then \(\mathrm{tang}\,\delta=\frac{0}{0}\) and \(\omega=0\); the points where this is the case are the magnetic poles of the earth. In them, therefore, the declination is indeterminate, since the declination needle is in equilibrium in every horizontal
\tolerance=1000\emergencystretch=3em
\clearpage\SourceLeaf{382}\HistoricalHead{373}{R}{IV. STEREOGRAPHIC MAP OF THE IDEAL DISTRIBUTION.}
\noindent forces, but to do with objects that have no similarity or kinship at all with one another. In all earlier maps \textls[120]{forces} were

\vspace{1ex}\noindent\rule{.25\textwidth}{.4pt}\par
{\small\noindent direction, but the horizontal intensity is zero. \textls[120]{The magnetic poles thus stand out as remarkable points both on the declination map and on the map for the horizontal intensity.} The two maps have no lines in common.

Let us now pass to the relations between vertical and horizontal intensity on the one hand and inclination and total intensity on the other. Where \(Z=0\), \(i=0\) must also hold; \textls[120]{the lines of vanishing vertical intensity and the lines without dip are therefore the same.} Near these lines \(\omega\) is large and changes slowly, whereas \(Z\) changes very strongly. \textls[120]{Therefore near the line of vanishing vertical intensity and the line without dip a great similarity takes place between the course of the lines of equal values of \(Z\) and of equal dips.}

Toward the magnetic poles \(Z\) increases, while \(\omega\) decreases. At the poles themselves \(\omega=0\), hence the dip \(=90^0\), \textls[120]{hence the magnetic poles also appear on the dip map as distinguished points.} Near these points \(\omega\) is very small in relation to \(Z\), and the changes of \(\omega\) likewise soon become more considerable than the changes of \(Z\). \textls[120]{From this follows a great agreement between the shape of the lines of equal horizontal intensity and of equal dip near the magnetic poles.}

The map for the total intensity has no similarity to that for the horizontal intensity, because of the two conditions required for this similarity only one is fulfilled. The horizontal intensity has its greatest values in the part of Plate XI. that corresponds to low latitudes, while \(Z\) differs little from zero; on the other hand, \(\omega\) changes very little here, while the changes of \(Z\) are very considerable.

In the regions more distant from the equator \(Z\) is very large in comparison with \(\omega\), and the ratio between the simultaneous changes of \(Z\) and \(\omega\) is in general much greater than that of \(\omega\) to \(Z\). \textls[120]{Therefore a great similarity is found between the course of the lines for equal values of \(Z\) and equal values of the total intensity in the regions nearer the poles, which, however, does not extend to the spaces where the total intensity has a maximum value, or where two lines of equal intensity intersect}, because here the changes of \(Z\) are too small in comparison with the changes of \(\omega\).\par}
\clearpage\SourceLeaf{383}\HistoricalHead{374}{L}{ATLAS OF TERRESTRIAL MAGNETISM.}
\noindent represented according to their direction and magnitude, in the present map, by contrast, \textls[120]{magnetic fluids} (according to an ideal mode of distribution) according to their density. The more heterogeneous these things appear, the more surprising it is to find a really very great similarity between the latter map and \textls[120]{one} of the 7 earlier ones, namely with the map of vertical intensities, all the more because one sees directly no reason at all why the vertical intensity should have a preference over the other 6 elements, whose graphical representations show no such similarity whatever to our map. This similarity relates not merely to one or a few regions, but extends over the entire surface of the earth. In the case of the middle zone of the earth we already drew attention to it at the end of the preceding \S{}. Inspection confirms it also with regard to the polar regions on comparing Plate IV. and X., for even in the northern polar region (i.~e. in the second division of this map) this similarity plainly shows itself, if one disregards the place\SourceUncertain{,}{.} where in the northern polar region the second maximum of density is located, to which no maximum of the vertical intensity corresponds. Yet this dissimilarity, too, appears on closer examination to be of little significance, because in general near maxima and minima very small real differences can produce very large displacements of the graphically represented lines.

From this there arises in advance the conjecture that, if not a \textls[120]{direct}, yet an \textls[120]{indirect} connection must exist between the objects represented on the two maps, so different in their meaning, and this indirect connection is in fact found in the object represented on the last map still to be explained, to which the following \S\S{} are devoted.

\bigskip\Needspace{6\baselineskip}
\begin{center}\S~25.\quad \textls[120]{Plate I.}\end{center}
\begin{center}\textls[120]{Map for the values of}[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{In the original edition it reads, deviating from the heading of Plate I., »Map of the magnetic potentials \(\dfrac{V}{R}\cdots\).« Cf. also, for what follows, the footnote at the top of S. 339.]}\endgroup] \(\frac{V}{R}\) \textls[120]{according to \textsc{Mercator}'s projection.}\end{center}
After these manifold representations of terrestrial magnetism and its effects it remains to consider whether yet another one, essentially different from the pre-
\clearpage\SourceLeaf{384}\HistoricalHead{375}{R}{I. MERCATOR MAP OF THE VALUES \(V/R\).}
\noindent vious ones, is possible or useful. The question may be raised whether, instead of representing \textls[120]{directly} the distribution of the magnetic fluids themselves, or instead of their effects (i.e. the magnetic forces), a \textls[120]{third thing}, entirely different from both but intimately connected with them, could be represented, by which both would be expressed \textls[120]{indirectly} and at the same time their \textls[120]{lawful connection} would be made visible.

Such a representable \textls[120]{third thing} really exists, as the theory proves; it bears the name of the
\begin{center}\textls[120]{magnetic potential}\end{center}
\noindent and is denoted (at least for the earth's surface, for which alone it will occur here) by
\[
\frac{V}{R},
\]
\noindent as one finds it given in the headings of Taf. I. and II.

If this \textls[120]{magnetic potential} had no further \textls[120]{physical significance} and were only something \textls[120]{ideal}, to which the theory led, which one imagined merely to facilitate the survey of what physically exists, one would still make use of this auxiliary means offered by the theory, because there is no reason to disdain any means by which one can facilitate the survey of the phenomena. All the more reason, however, has one to heed and to use that magnetic potential if it is not merely something ideal but really has a \textls[120]{physical significance}, and indeed a very important one. --- In the \textls[120]{former} case that potential would be regarded as an \textls[120]{auxiliary quantity} which would possess for each point of the earth's surface (in general for each point of cosmic space) a definite value, depending on the distance of this point from all particles of the magnetic fluids contained in the earth, the kind of dependence being exactly specified in the theory, and the only question would be \textls[120]{how} it fulfills the purpose of surveying the magnetic \textls[120]{causes} and \textls[120]{effects} and their \textls[120]{concatenation} best and most easily. --- In the \textls[120]{other} case, however, where the magnetic potential has a physical significance, besides the fulfillment of that \textls[120]{purpose} this physical significance in and of itself would also come into consideration
\clearpage\SourceLeaf{385}\HistoricalHead{376}{L}{ATLAS OF TERRESTRIAL MAGNETISM.}
\noindent and would deserve an exact explanation all the more, the more it becomes evident from this that by considering the potentials one grasps the \textls[120]{connection of the phenomena at its root}, whereupon the services they render toward attaining the above purpose become explicable. Therefore \textls[120]{first} such an explanation of the
\begin{center}\textls[120]{physical significance of the potentials}\end{center}
\noindent shall be given in advance, and \textls[120]{then} the use shall be shown that their consideration affords for surveying the magnetic phenomena and their concatenation.

Even to \textls[120]{imperceptible} things \textls[120]{physical significance}, i.e. physical existence and efficacy, can be ascribed; thus, e.g., according to the theory of light a very important physical significance is attributed to the luminiferous ether. If one applies this to our case, we must also ascribe a \textls[120]{physical significance} to the \textls[120]{magnetic fluids} and to the \textls[120]{forces acting} in them. This presupposed, imagine \raisebox{-1.2em}{\begin{tikzpicture}[x=1cm,y=1cm]\draw (0,0.45)--(1.6,0.45)--(1.6,0)--(0,0);\fill (1.95,-0.12) circle (0.035);\node[font=\scriptsize\itshape] at (1.5,-0.32) {A};\node[font=\scriptsize\itshape] at (1.95,-0.32) {C};\end{tikzpicture}}\quad at \(C\) the center of the earth, and let \(A\) be a point of the earth's surface where we consider the potential \(\frac{V}{R}\); imagine at \(A\) the closed end of a tube whose cross-section is equal to the unit of area (square millimeter), and imagine that this tube extends from \(A\) into very distant spaces where the effect of terrestrial magnetism vanishes or becomes entirely imperceptible. Imagine this tube filled with \textls[120]{northern} magnetic fluid in such a way that each unit of volume contains \textls[120]{one} measure of this fluid (according to the absolute measure established in the \textit{Intensitas vis magneticae}):
{\leftskip=2.5em\noindent\textls[120]{the terrestrial-magnetic potential} \(\frac{V}{R}\) \textls[120]{at the point} \(A\) \textls[120]{then signifies the pressure of that fluid, attracted by the earth, on the bottom of the tube.}\par}
\noindent Should this pressure be negative (i.e. should the fluid in the tube be repelled by the earth), one can imagine the tube filled with \textls[120]{southern} fluid, in which case the potential \(\frac{V}{R}\) at the point \(A\) signifies the pressure that holds in equilibrium the pressure of the fluid at the bottom. After an absolute measure of pressure has been fixed (namely the absolute measure of force distributed uniformly over the unit of area), that pressure can be determined by a \textls[120]{number}, and this number is the value of \(\frac{V}{R}\) at the point
\clearpage\SourceLeaf{386}\HistoricalHead{377}{R}{MERCATOR MAP OF THE VALUES \(V/R\).}\HistoricalFoot{XII.}{48}
\noindent\(A\) \textls[120]{in absolute measure}. Concerning the reduction of such values to the \textls[120]{arbitrary measure} on which our maps and numbers are based, nothing needs to be added except that the same reduction factor that has already been cited several times serves for it. --- Finally, the above significance of the potential can, as one easily sees, be extended to all points also outside the earth's surface, but we shall not dwell on this here any longer. --- Let this explanation of the \textls[120]{physical significance} of the magnetic potential suffice here. A survey of the potentials on the earth's surface shall now be given with the help of Plates I. and II., and this shall then be used for a deeper and more thorough insight into the totality of the terrestrial-magnetic phenomena and their concatenation.

To this end the maps Taf. I. and II. shall \textls[120]{first} be considered, which give a pictorial representation of the values of the magnetic potential on the earth's surface; \textls[120]{then} the principal relations shall be developed which hold between the maps of this potential and all maps considered so far.

If one first considers Taf. I. for the magnetic potentials, which represents in \textsc{Mercator}'s projection the zone of the earth between \(70^0\) northern and \(70^0\) southern latitude, one notices \textls[120]{first} that all lines drawn in this plate are lines of equal values of \(\frac{V}{R}\), which are called briefly \textls[120]{equilibrium lines}, a name justified by the physical significance of the potential itself; \textls[120]{secondly}, that these lines nowhere intersect; \textls[120]{thirdly}, that each returns into itself; \textls[120]{fourthly}, that the values of \(\frac{V}{R}\) increase arithmetically from south to north (these values have been noted in the margin for every eighth line); \textls[120]{fifthly}, that through all these lines, according as they approach or recede from one another, a distribution of shade and light arises which is comparable to the distribution of shade and light by which the irregularities of the earth's surface are represented (if lines for still more values of \(\frac{V}{R}\) in arithmetic progression were interpolated, that distribution of shade and light would stand out still more clearly); \textls[120]{sixthly}, that the direction of the lines near the equator runs almost from east to west and deviates considerably only in Africa; that the shape of the lines in Russia and Siberia is a little wavy; that finally the greatest curvatures of these
\clearpage\SourceLeaf{387}\HistoricalHead{378}{L}{ATLAS OF TERRESTRIAL MAGNETISM.}
\noindent lines are found in the north around \(264^0\) longitude, in the south around \(152^0\) longitude; \textls[120]{seventhly}, that the most shaded parts (the greatest approach of the lines) are found near the equator, the lightest (the greatest distances of the lines at the places already designated (in the north at \(264^0\) longitude, in the south at \(152^{\SourceUncertain{0}{\prime\prime}}\) longitude).

These remarks suffice to direct attention to what is peculiar to this system of lines in the shape and mutual position of the lines. Properly this system of lines ought to be transferred to a spherical surface, and all lines there ought to receive equal thickness. In order to reproduce here on a plane surface, as far as possible, the same distribution of light and shade that one would obtain there, the lines have been gradually strengthened toward north and south as the scale of \textsc{Mercator}'s projection increases, according to which the map is drawn.

\bigskip\Needspace{6\baselineskip}
\begin{center}\S~26.\quad Plate II.\quad \textls[120]{Map for the values of}[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Here too the original edition reads, differing from the heading of Plate II., »Map of the magnetic potentials \(\frac{V}{R}\)«.]}\endgroup] \(\frac{V}{R}\),\\
\textls[120]{in stereographic projection.}\end{center}
With regard to Taf. II., which represents the lines for equal values of \(\frac{V}{R}\), i.e. the \textls[120]{equilibrium lines} in the polar regions in stereographic projection down to the 65th degree of latitude, mostly the same remarks can be made as in the preceding \S\ on Taf. I., namely that here too these lines nowhere intersect, that the values of \(\frac{V}{R}\) increase arithmetically from line to line, and that through these lines (if still more were interpolated according to arithmetically increasing values of \(\frac{V}{R}\)) a distribution of light and shade is produced by which one recognizes the mutual approach and recession of the lines. In comparison with the preceding map, three further lines would have had to be interpolated between every two lines, which however has been omitted, because even thereby the intended distribution of light and shade would not yet have been attained. Therefore it has been preferred to replace this distribution of light and shade, as one could attain it by further continued interpolation of lines,
\clearpage\SourceLeaf{388}\HistoricalHead{379}{R}{II. STEREOGRAPHIC MAP OF THE VALUES \(V/R\). RELATIONS TO XIII., XIV.}\HistoricalFoot{}{48*}
\noindent rather by a hatching that is easier to execute. --- In this hatching it has not been possible to make the gradual transitions, but only a series of gradations; yet these gradations have been made such that they correspond \textls[120]{on average} to the shading\SourceUncertain{,}{.} which one would obtain by continued interpolation of lines according to arithmetically increasing values of \(\frac{V}{R}\).

As for the shape of the lines in these polar regions, it is evident that they return into themselves in elliptical form and enclose a point which one easily recognizes, by comparison with the earlier maps, as the \textls[120]{magnetic pole}. One notices here that the elliptical form of the lines is more elongated in the northern region than in the southern.

Finally, as for the distribution of light and shade, it is evident\SourceUncertain{,}{.} that at the magnetic pole there is no shade at all, and that the shade increases with the distance from it. If one compares the two polar regions with each other, one finds much more shade in the southern than in the northern. Moreover, it must be remarked here too that one must really imagine the system of lines transferred onto a sphere.

\bigskip\begin{center}\S~27.\ \textls[120]{Relations between the potential map and the declination map.}\end{center}

Plates I. and II. for the \textls[120]{lines of equilibrium} have been drawn because they have many simple and clear relations to the distribution of magnetism and to all elements of its manifestations of force.

We first consider their relations to the declination map, because these are practically the most important. With regard to declination, the lines of equilibrium represented in Pl. I. and II. can be defined very simply as \textls[120]{lines} which \textls[120]{everywhere cut the direction of the compass at right angles}. Now since all those lines return into themselves, there follows the remarkable theorem that, if a ship could sail around the world in such a way that it always sailed perpendicular to the direction of the compass, it would have to arrive back at the same place from which it had set out, provided that in the meantime terrestrial magnetism had remained entirely unchanged.
\clearpage\SourceLeaf{389}\HistoricalHead{380}{L}{ATLAS OF TERRESTRIAL MAGNETISM.}
A terrestrial globe on which these lines were drawn would further serve to find the \textls[120]{direction} of the compass everywhere on the earth's surface; for one need only drop, at any point, a perpendicular onto the line passing through this point, and one has the direction of the compass at that point. In essence the declination map has the same purpose; but now compare its intricate system of lines in Pl. XIII. and XIV. with the so simple one in Pl. I. and II., in order to recognize the superiority of the latter over the former.

If we consider Pl. I. and II. in detail, we arrive everywhere, with regard to the direction of the compass, at the same results which the declination map gave. If, for example, we look for the places on the earth's surface where the compass points exactly north (i.e. where the declination is \(=0\)), we need only look for the points where the direction of the lines of equilibrium runs exactly from east to west. A \textls[120]{first} row of such points is found if on map I. one goes down from \(70^0\) northern latitude \(265^0\) longitude to \(70^0\) southern latitude \(336^0\) longitude; a \textls[120]{second} row if one goes down from \(70^0\) northern latitude \(40^0\) longitude to \(70^0\) southern latitude \(150^0\) longitude; finally a \textls[120]{third} row in Siberia and China, if one pays close attention to the wavelike shape of the lines in that region. If these points are connected by lines, one easily convinces oneself that these lines are entirely the same as the line of vanishing declination in Pl. XIII. and XIV.

Between the first two rows of points one further sees that all lines run from southwest to northeast, consequently their perpendiculars deviate westward from the meridian\SourceUncertain{,}{.} that consequently in the whole area lying between them the declination is westerly, as the declination map confirms by the positive sign of the declination values. Likewise one recognizes that outside this space everywhere, with the exception of the small area enclosed by the third row of points, our lines are inclined from northwest to southeast, their perpendiculars consequently deviate eastward from the meridian, in proof that the declination here is everywhere easterly, which the declination map confirms by negative signs of the declination values.

Finally, if one wished to look for all points where the tangents of our lines (transferred onto the sphere) make with the parallel circles any arbi-
\clearpage\SourceLeaf{390}\HistoricalHead{381}{R}{RELATIONS BETWEEN I., II. AND XI., XII.}
\noindent trary angle, e.g. of \(10^0\) or \(20^0\) or \(30^0\) etc., one would find again all the lines of the declination map\SourceUncertain{,}{.} in short one could derive Plates XIII. and XIV. completely from Plates I. and II.

The north pole of the compass is always turned toward that direction of the perpendicular to our lines in which the values of \(\frac{V}{R}\) increase.

How much more simply and clearly the direction of the compass is recognized from the maps for the lines of equal values of \(\frac{V}{R}\) than from the maps for the lines of equal declination values is shown especially strikingly on considering the polar regions, or comparing Plates II. and XIV. Our lines in the polar regions Pl. II. have an elliptical shape, and it is easy to draw or imagine perpendiculars at arbitrary points of these lines which give the direction of the compass. One sees that in the northern polar r\SourceUncertain{e}{é}gion the north pole of the compass everywhere points toward the interior of the ellipse, because in this direction the values of \(\frac{V}{R}\) increase, while in the southern polar region the south pole of the compass points into the interior of the ellipse, because in this direction the values of \(\frac{V}{R}\) decrease. In this way one obtains a general overview and picture of the direction of the compass in both polar regions, which it would certainly take much trouble to extract from the declination Plate XIV.

\bigskip\Needspace{6\baselineskip}
\begin{center}§ 28.\quad \textls[120]{Relations between the potential map and the horizontal intensity map.}\end{center}

In the description of Plates I. and II. for the lines of equal values of \(\frac{V}{R}\), § 25. 26., attention has been directed especially to the distribution of light and shade, which was produced by the lines coming very close to one another in some regions and moving apart from one another in other regions. This was done because this distribution of light and shade is very significant with regard to the horizontal intensity, as one will easily notice when one compares those plates with Plates XI. and XII. for the horizontal intensity. To the most shade corresponds the strongest horizontal intensity, to the most light the weakest horizontal intensity. On Plate I., which represents the mid-
\clearpage\SourceLeaf{391}\HistoricalHead{382}{L}{ATLAS OF TERRESTRIAL MAGNETISM.}
\noindent dle zone of the earth from \(70^0\) northern to \(70^0\) southern latitude, places on the equator where the shade is strongest can well be recognized, however small the difference is and in spite of the imperfection of the lines drawn freehand. The one place lies west of America, the other in the East Indies, i.~e. in the regions which in Pl. XI. are enclosed by the lines returning into themselves for the horizontal intensity \(=1000\). It is also evident how slowly the light increases when one goes down southeastward from America to \(70^0\) southern latitude \(340^0\) longitude, i.~e. in the region where the line of horizontal intensity 700 makes a large bend toward the south. By contrast the light increases much faster in southern Africa, and the region southeast of Africa is lit almost equally brightly over a great extent. But this is the region where the line for the horizontal intensity 600 forms a bay toward the north. Finally, toward the two magnetic poles the light increases very rapidly, because the distance of the lines grows very rapidly. It would be easy in these two regions to find out the places where the distance of the lines is equal. If one connected them by a line, one would obtain the lines of equal horizontal intensity represented on map XI. In general one could soon convince oneself by a few such measurements (at least if one transfers the system of lines onto a sphere) that the horizontal intensity is everywhere inversely proportional to the distance of our lines for equal values of \(\frac{V}{R}\), which is the more accurate the more densely these lines are interpolated.

In the two polar regions Pl. II., where the distribution of light and shade that can be produced by the potential lines is indicated only by degrees, the comparison with the map of the lines for equal horizontal intensity is still easier; for the boundaries of the graded steps of light and shade are themselves lines of equal horizontal intensity.

\bigskip\Needspace{4\baselineskip}
\begin{center}\S\ 29.\quad\textls[120]{Relations between the potential map and the maps of the lines for equal northern and western intensity.}\end{center}

The relations which we have come to know between the map of the lines of equilibrium Pl. I. and II. and the map Pl. XIII. and XIV. of the isogonic lines,
\clearpage\SourceLeaf{392}\HistoricalHead{383}{R}{RELATIONS BETWEEN I., II. AND V. TO VII.}
\noindent as well as between that map and the map Pl. XI. and XII. of the lines of equal horizontal intensity, lead of themselves to still other relations, which must hold between that map and the map Pl. V. to VIII. of the lines of equal northern and western intensity and can easily be confirmed by a more exact comparison of the maps.

According to §~27 the direction of the compass is everywhere perpendicular to the direction of the lines for equal values of \(\frac{V}{R}\); according to §~28 the horizontal intensity in the direction of the compass is inversely proportional to the distance of those lines.\enspace From both theorems together there follows of itself:

\noindent\hangindent=4em\hangafter=1\hspace*{2.5em}1) that the northern intensity is inversely proportional to the distance of the lines of equilibrium in the direction of the meridian;

\noindent\hangindent=4em\hangafter=1\hspace*{2.5em}2) that the western intensity is inversely proportional to the distance between the lines of equilibrium in the direction perpendicular to the meridian\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Let \(n\) denote the northern intensity, let \(\frac{h}{a}\) denote the horizontal intensity, which is inversely proportional to the distance \(a\) between the potential lines, let \(\delta\) denote the declination, \(N\) the distance between the potential lines in the direction of the meridian; then
\[
n=\frac{h}{a}\cos\delta,\quad N=\frac{a}{\cos\delta},
\]
\noindent consequently \(n=\frac{h}{N}\), i.e. the northern intensity is inversely proportional to the distance between the potential lines in the direction of the meridian.\par
What holds for the northern force and the northern distance also holds for the western force and the western distance if \(\sin\delta\) is put in place of \(\cos\delta\).}\endgroup.

These rules too are the more correct and exact, the more lines are interpolated according to the law of arithmetically progressing values of \(\frac{V}{R}\). We shall therefore illustrate those rules by considering the plates representing the middle zone of the earth, because that condition is better fulfilled here (in Pl. I.) than in Pl. II. of the polar regions.

As regards Pl. V. of the lines of equal northern intensity, we have come to know its similarity in the middle zone of the earth to the map Pl. XI. of the lines of equal horizontal intensity §~19, which is now explained by considering the map Pl. I. of the lines of equilibrium, because
\clearpage\SourceLeaf{393}\HistoricalHead{384}{L}{ATLAS OF TERRESTRIAL MAGNETISM.}
\noindent we see that the lines of this map near the equator in general deviate little from the direction from east to west. The distances between these lines in the direction of the meridian are therefore nearly equal to the direct distances (in the direction of the compass)\SourceUncertain{,}{.} from which it is explained that the northern and the horizontal intensity, which are inversely proportional to these distances, differ little here. Nearer the magnetic poles, however, there are regions where the lines in Pl. I. make larger angles with the direction from east to west, and there one therefore also notices a greater difference between the lines of equal northern and of equal horizontal intensity, namely that the latter curve more than the former.

As regards the map Pl. VII. for the lines of equal western intensity, a great similarity was noted in §~17 between it and the map Pl. XIII. for the lines of equal declination, the reason for which is now easily found in map Pl. I. Namely, wherever the lines of the latter map run exactly from east to west, their distance in this direction is very large compared with the direct distance (and would become relatively still larger if more lines were interpolated on Pl. I.), from which, by the law of the inverse proportionality of these distances and the western intensity (which is the more correct, the more densely those lines lie in Pl. I.), it follows that the western intensity vanishes at all these points. But at all these points the declination also vanishes, because the compass points exactly to the north. Consequently the lines which connect all those points must be lines both of vanishing western intensity and of vanishing declination, as has already been shown in §~7 and 17.

We shall consider only one more region, where the map Pl. VII. for the lines of equal western intensity deviates considerably from the lines of equal declination Pl. XIII., in order to explain their difference from map Pl. I.; namely, in Africa we see in the one map a crossing point of two lines of equal declination almost exactly at the same place where in the other map a maximum of the western intensity lies.

If one considers \textls[120]{first} the space between \(0^0\) and \(10^0\) longitude from \(70^0\)
\clearpage\SourceLeaf{394}\HistoricalHead{385}{R}{RELATIONS BETWEEN I., II. AND III., IV.; IX., X.}\HistoricalFoot{XII.}{49}
\noindent northern to \(70^0\) southern latitude, one easily notices that the lines in map Pl. I. have almost the same slope throughout this whole space and form angles of nearly \(22^0\) with the parallel circles, which agrees with the fact that in the declination map the line of \(22^0\,13'\) declination passes through this space. Nearly the same slope of the lines in Pl. I. is also found in the space which lies between two lines drawn from \(70^0\) northern latitude \(250^0\) and \(260^0\) longitude to \(70^0\) southern latitude \(140^0\) and \(150^0\) longitude, which agrees with the fact that in the declination map another line of \(22^0\,13'\) declination also passes through this space, which intersects the first in \(13^0\) northern latitude \(4^0\) longitude. If we proceed from this region in the four directions in which the lines in Pl. I. kept almost the same slope, we easily notice that the \textls[120]{distance} between the lines in Pl. I. grows the more, the farther we move away from that region; consequently the horizontal intensity and (because of the unchanging declination) also the western intensity (which is proportional to the horizontal intensity and to the sine of the declination) decrease, and from this it is explained that in that region there lay a maximum of the western intensity, just as that there lay a crossing point of two lines of equal declination, both merely from the consideration of the lines in Pl. I.

\vspace{3\baselineskip}\Needspace{6\baselineskip}
\noindent\S\,30.\quad\textls[120]{Relations between the potential map and the maps for the lines of equal density and of equal vertical intensity.}

In view of the manifold, very simple and very remarkable relations which we have just come to know between the map of the potentials and most of the other maps, one might now also expect similar relations between that map and the last two maps not yet compared with it, namely the map of the vertical intensity and that of the ideal distribution, and perhaps hope thereby to gain an explanation of the very unexpected similarity of these last two maps to each other, mentioned at the end of \S~24. But although it is already announced there that the consideration of the potentials does indeed give an explanation of that remarkable relation, this nevertheless does not yet seem to be the right place for it,
\clearpage\SourceLeaf{395}\HistoricalHead{386}{L}{ATLAS OF TERRESTRIAL MAGNETISM.}
\noindent because here we restrict ourselves merely to the consideration of the \textls[120]{graphic representation} of the potentials, and from this alone that remarkable relation cannot be clearly illustrated. Rather, see on this §~41 below, where an account is given of the drawing of the map of the ideal distribution, from which the desired explanation can easily be obtained.

\begin{center}\rule{6em}{.4pt}\end{center}

\bigskip\Needspace{6\baselineskip}
\begin{center}§~31.\quad\textls[120]{Arrangement of the numerical tables.}\end{center}
On the surface of the earth 1262 points have been chosen, and for each of them, according to the \textit{Theorie des Erdmagnetismus} by \textsc{Gauss} in the »Resultaten aus den Beobachtungen des magnetischen Vereins im Jahre 1838«[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Werke V, S. 119 ff.]}\endgroup], the following \textls[120]{eight} quantities have been computed:

\noindent\hspace*{.22\textwidth}1) the value of the potential \(\frac{V}{R}\),\par
\noindent\hspace*{.22\textwidth}2) the value of the northern intensity \(X\),\par
\noindent\hspace*{.22\textwidth}3) the value of the western intensity \(Y\),\par
\noindent\hspace*{.22\textwidth}4) the value of the vertical intensity \(Z\),\par
\noindent\hspace*{.22\textwidth}5) the value of the declination,\par
\noindent\hspace*{.22\textwidth}6) the value of the inclination,\par
\noindent\hspace*{.22\textwidth}7) the value of the total intensity,\par
\noindent\hspace*{.22\textwidth}8) the value of the horizontal intensity.\par

These 10096 values computed according to the theory have then been compiled in \textls[120]{tables}, and 8 of the above 9 maps have been drawn by interpolation \textls[120]{directly} from these tables. The map Pl. III. and IV., however, which could not be constructed directly from the above tables, has been drawn \textls[120]{indirectly} with the help of a rule to be given below in §~41.

The position of the above 1262 places on the surface of the earth is determined by their being 5 degrees of latitude and 10 degrees of longitude apart, and by the longitude being reckoned from Greenwich.

In order to facilitate the overview and the use of the tables, the following order and arrangement has been adopted. Those ele-
\clearpage\SourceLeaf{396}\HistoricalHead{387}{R}{ARRANGEMENT OF THE NUMERICAL TABLES.}\HistoricalFoot{}{49*}
\noindent ments which are often used together for one point have been compiled together for each point. This holds \textls[120]{first} for the values of the three rectangular components \(X\SourceUncertain{,}{.}\) \(Y\) and \(Z\) of the magnetic force and for the values of the potential \(\frac{V}{R}\) on which they depend. \textls[120]{Second}, it holds for all elements in that form in which they can be compared directly with experience, namely declination, inclination, horizontal and total intensity. The values of those four elements, which are especially suited to \textls[120]{theoretical} considerations, are found compiled for each point in the \textls[120]{first table}; the values of these four elements, which are especially suited to \textls[120]{empirical} considerations, are likewise found together in the \textls[120]{second table}, after which the tables are named:

\par\hangindent=3.2em\hangafter=1\hspace*{2em}1) Table for the computed values of \(\frac{V}{R}\), \(X\), \(Y\) and \(Z\),

\par\hangindent=3.2em\hangafter=1\hspace*{2em}2) Table for the computed values of the declination, inclination, the total and the horizontal intensity.

Each table is divided into two \textls[120]{sections} for the northern and the southern hemisphere: the \textls[120]{first} from \(90^0\) to \(0^0\) northern latitude, the \textls[120]{second} from \(0^0\) to \(90^0\) south. latitude.

Moreover, the arrangement is such that, as in the maps drawn on \textsc{Mercator}'s projection, the table is entered from the top for geographic longitude and from the side for geographic latitude. In each field of the table corresponding to a given longitude and latitude stand four numbers, namely the values of the four elements named in the heading of the table, in the same order in which they are named in the heading and indicated at the side entry of the table.

For the poles, i.e. for \(+90^0\) and \(-90^0\) latitude, it was not necessary to give all values for all longitudes, because the values of
\[
\frac{V}{R}\ \text{and}\ Z
\]
\noindent and for the
\begin{center}inclination, total and horizontal intensity\end{center}
\noindent are the same at the poles for all longitudes; the remaining values, however, of
\[
X\ \text{and}\ Y
\]
\begin{center}and of the declination\end{center}
\clearpage\SourceLeaf{397}\HistoricalHead{388}{L}{ATLAS OF TERRESTRIAL MAGNETISM.}
\noindent depend at the poles so simply on the longitude \(\lambda\) that at the poles it seemed clearer to state this dependence than to list the values for all the individual longitudes themselves.

\bigskip\Needspace{6\baselineskip}
\begin{center}§ 32.\quad\textls[120]{Table of the computed values of} \(\frac{V}{R}\), \(X\), \(Y\) \textls[120]{and} \(Z\).\end{center}
This table takes the first place, because the other is derived from it. --- The degrees of longitude are noted above and below the columns; they proceed from \(10^0\) to \(10^0\), from \(0^0\) to \(360^0\). \(0^0\) at the beginning or \(360^0\) at the end of the table denotes the longitude of Greenwich. From \(90^0\) to \(90^0\) main divisions have been made for easier orientation in the long row of columns. --- The degrees of latitude are noted in the margin on the left and right, namely (in the first division) northern latitude as positive, southern latitude (in the second division) as negative. --- Next to the indication of latitude the order is given in which the elements are listed in the table; at the top, namely, stands the value of \(\frac{V}{R}\), after which follow in turn the northern component \(X\), the western \(Y\) and at the bottom the vertical \(Z\). --- All these values are expressed in such a way that 1000 corresponds to the customary unit according to which the total intensity in London is to be \(=1{,}372\); all are to be multiplied by the factor 0,0034941 if one wishes to obtain values in the absolute measure established in the \textit{Intensitas vis magneticae}[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Cf. above § 5, S. 344, 345.]}\endgroup]. --- The positive sign before \(X\) denotes the northward, before \(Y\) the westward and before \(Z\) the downward directed force which acts on the north pole of the needle; the negative sign denotes in a similar manner that this force is directed southward or eastward or upward.

\bigskip\Needspace{6\baselineskip}
\begin{center}§ 33.\quad\textls[120]{Table of the computed values of the declination, inclination,}\\ \textls[120]{the total and the horizontal intensity.}\end{center}
In this second table the degrees of longitude are given above and below, the degrees of latitude in the margin on the left and right, just as in the first table. Here too, next to the indication of latitude, the order is noted each time in which the elements are listed in the table; at the top
\clearpage\SourceLeaf{398}\HistoricalHead{389}{R}{DRAWING OF THE MAPS WITH THE AID OF THE TABLES.}
\noindent namely stands the declination, then follows the inclination, both in degrees and minutes. Below the inclination stands the total intensity and last the horizontal intensity, the last two values in the customary unit according to which the total intensity in London is set \(=1{,}372\), but both multiplied by 1000 in order to avoid too many fractions. They too are to be multiplied by the factor 0,0034941 if one wishes to obtain values in the absolute measure established in the \textit{Intensitas vis magneticae}. --- Declination and inclination are set \textls[120]{positive} or \textls[120]{negative}, the former to distinguish \textls[120]{western} and \textls[120]{eastern} declination\SourceUncertain{.}{,} the latter to distinguish the \textls[120]{downward} and \textls[120]{upward} tilt of the north pole of the needle.

\bigskip
\begin{center}\S\ 34.\quad \textls[120]{Drawing of the maps with the aid of the tables.}\end{center}

With the aid of these tables it is easy to draw the following maps, namely the maps for the lines
\begin{center}
\begin{tabular}{@{}c@{\hspace{4em}}c@{\quad}l@{\quad}l@{}}
\multicolumn{3}{@{}l@{\quad}}{of equal values of \(\frac{V}{R}\)\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .} & I. II.\\
--- & --- & of the northern intensity \(X\) & V. VI.\\
--- & --- & of the western intensity \(Y\) & VII. VIII.\\
--- & --- & of the vertical intensity \(Z\) & IX. X.\\
--- & --- & of the declination\quad .\ \ .\ \ .\ \ . & XIII. XIV.\\
--- & --- & of the inclination .\ \ .\ \ .\ \ .\ \ .\ \ . & XV. XVI.\\
--- & --- & of the total intensity\quad .\ \ . & XVII. XVIII.\\
--- & --- & of the horizontal intensity . & XI. XII.\\
\end{tabular}
\end{center}

Only the map of the ideal distribution of magnetism on the earth's surface [III., IV.] cannot be drawn \textls[120]{directly} from them; however, in \S\ 41 a rule will be given as to how it can be drawn \textls[120]{indirectly} from them.

For drawing the \textls[120]{northern} polar regions one needs, for the lines of equal values of \(\frac{V}{R}\) and of equal northern, western and vertical intensity, only the \textls[120]{first division} of the first table, and indeed only the upper part from \(+90^0\) to \(+60^0\) latitude. For drawing the \textls[120]{southern} polar regions one needs, for the same lines, only the \textls[120]{second division} of the first table, and indeed only the lower part from \(-60^0\) to \(-90^0\) latitude. For drawing the \textls[120]{middle zone of the earth} one does need for those lines
\clearpage\SourceLeaf{399}\HistoricalHead{390}{L}{ATLAS OF TERRESTRIAL MAGNETISM.}
\noindent\textls[120]{both divisions} of the first table, but of the first only the lower part from \(+75^0\) to \(0^0\) latitude, of the second only the upper part from \(0^0\) to \(-75^0\) latitude. --- The same holds for the drawing of the lines of equal declination, inclination, total and horizontal intensity with respect to the two divisions of the second table.

To draw a line one first looks up the next greater and smaller values in neighboring fields of the table between which the value for the lines is contained. E.g., if in the northern polar region the line is to be drawn in which \(+800\) is the value of \(\frac{V}{R}\), one finds in the table the value of \(\frac{V}{R}\)

\begin{center}
\begin{tabular}{c|r@{\ }l|r@{\ }l|r@{\ }l}
{\footnotesize No.} & \multicolumn{2}{c|}{\footnotesize for} & \multicolumn{2}{c|}{\footnotesize greater} & \multicolumn{2}{c}{\footnotesize smaller}\\
\hline
1. & \(0^0\) & longitude & \(+70^0\) & lat. & \(+65^0\) & lat.\\
2. & \(10^0\) & --- & \(+70^0\) & --- & \(+65^0\) & ---\\
3. & \(20^0\) & --- & \(+70^0\) & --- & \(+65^0\) & ---\\
4. & \(30^0\) & --- & \(+70^0\) & --- & \(+65^0\) & ---\\
5. & \(+70^0\) & latitude & \(30^0\) & long. & \(40^0\) & long.\\
6. & \(40^0\) & longitude & \(+75^0\) & lat. & \(+70^0\) & lat.\\
7. & \(50^0\) & --- & \(+75^0\) & --- & \(+70^0\) & ---\\
8. & \(+70^0\) & latitude & \(60^0\) & long. & \(50^0\) & long.\\
9. & \(60^0\) & longitude & \(+70^0\) & lat. & \(+65^0\) & lat.\\
 & \multicolumn{2}{c|}{u. s. w.} & \multicolumn{2}{c|}{u. s. w.} & \multicolumn{2}{c}{u. s. w.}\\
\end{tabular}
\end{center}

Then one \textls[120]{interpolates} between these greater and smaller values and finds between each two of them a point for which the value of \(\frac{V}{R}\) is \(=+800\) and which consequently is a point of the line. These points come to lie close enough together that a line drawn freely through all the points cannot deviate noticeably from the line sought. In the interpolation sometimes the longitude is known and only the latitude is sought (in the above example, e.g., for the 1st, 2nd, 3rd, 4th, 6th, 7th, 9th point), sometimes the latitude is known and the longitude is sought (in the above example for the 5th and 8th point).
\clearpage\SourceLeaf{400}\HistoricalHead{391}{R}{INTERPOLATION BETWEEN THE VALUES OF THE TABLES.}
\begin{center}§ 35.\quad\textls[120]{Interpolation between the values of the tables.}\end{center}
As a rule one can interpolate according to the law of proportionality, e.g. if one has from the tables:
\[
\begin{array}{r@{\;}l@{\quad}c@{\quad}l@{\quad}c@{\quad}l}
\frac{V}{R} & =+794{,}1 & \text{in} & 0^0 & \text{longitude} & +65^0\ \ \text{latitude}\\[1ex]
\frac{V}{R} & =+820{,}2 & \text{—} & 0^0 & \text{—} & +70^0\qquad\text{—}
\end{array}
\]
\noindent and one seeks at \(0^0\) longitude the latitude for which
\[
\frac{V}{R}=800
\]
\noindent holds, then one finds this latitude by interpolation according to the law of proportionality
\[
+65^0+\frac{5{,}9}{26{,}1}\cdot5^0=66^0\,8'.
\]
In individual cases, however, this rule does not suffice, especially near maxima, minima and crossing points. Then it is usually most convenient, following a very simple rule given by Court Councilor \textsc{Gauss}, according to which the second and third differences are also taken into account, \textls[120]{first} to interpolate in the table a term for the middle of the given longitudes or latitudes, and \textls[120]{then} to interpolate between this new term and one of the values given in the table merely according to the law of proportionality. That rule may be presented in the following example.

For map V. the longitude is sought at \(0^0\) latitude for which the value of \(\mathbf{X}=+800\). The table gives for
\[
\begin{array}{l@{\quad}c@{\quad}r|l}
20^0 & \text{longitude} & \mathbf{X}=+789{,}9 & \raisebox{-1.6ex}{$+\phantom{1}5{,}1$}\\
30^0 & \text{—} & \mathbf{X}=+795{,}0 & \raisebox{-1.6ex}{$+14{,}5$}\\
40^0 & \text{—} & \mathbf{X}=+809{,}5 & \raisebox{-1.6ex}{$+23{,}9$}\\
50^0 & \text{—} & \mathbf{X}=+833{,}4 &
\end{array}
\]
\noindent where the inequality of the differences noted behind the line proves that interpolation according to the law of proportionality does not suffice.

\noindent\hspace*{2\parindent}\textls[120]{First} a term for \(35^0\) longitude is now interpolated by the following rule:
{\leftskip=4\parindent\noindent the mean of the two middle values, moved away from the mean of the two outer values by the 8th part of their difference, gives the interpolated value sought.\par}
\clearpage\SourceLeaf{401}\HistoricalHead{392}{L}{ATLAS OF TERRESTRIAL MAGNETISM.}
In the present example we now have
\begin{quote}
\(+802{,}25\) the mean of the two middle values,\\
\(+811{,}65\) the mean of the two outer values.
\end{quote}
The 8th part of their difference \(\left(\frac{9{,}4}{8}=1{,}175\right)\) must be \textls[120]{subtracted} from the former mean in order to move it away from the other; consequently
\[
+802{,}25-1{,}175=+801{,}075
\]
\noindent is the interpolated value sought for \(35^0\) longitude.

\textls[120]{Then} interpolation is carried out between this new value and one of the two nearest values given in the table according to the law of proportionality, thus between
\[
\begin{aligned}
X&=+795{,}0\ \text{ for }30^0\text{ longitude and}\\
X&=+801{,}075\ \text{ for }35^0\text{ longitude,}
\end{aligned}
\]
\noindent and it follows that in \(0^0\) latitude \textls[120]{the longitude sought}, for which \(X=+800\), is
\[
35^0-\frac{1{,}075}{6{,}075}\cdot5^0=34^0\,7'
\]
\noindent Now and then a further halving of the interval was carried out according to the above rule. ---

Finally, some remarks may find a place here on how the position of individual remarkable points (maxima, minima and crossing points) has been found from the tables.

The region in which an element reaches a greatest value is distinguished in the table of its computed values by the fact that a number there is greater than those immediately surrounding it. If, for example, we pick out the following place from the table of the computed values of \(Z\):
\begin{center}
\begin{tabular}{r|c|c|c}
 & {\small\(250^0\)} & {\small\(260^0\)} & {\small\(270^0\)}\\
\hline
\(+70^0\) & \(1722{,}64\) & \(1719{,}87\) & \(1710{,}08\)\\
\(+65^0\) & \(1736{,}29\) & \(1737{,}84\) & \(1729{,}39\)\\
\(+60^0\) & \(1739{,}64\) & \(1747{,}45\) & \(1742{,}18\)\\
\(+55^0\) & \(1727{,}72\) & \(1742{,}99\) & \(1742{,}72\)\\
\(+50^0\) & \(1695{,}60\) & \(1719{,}42\) & \(1725{,}75\)
\end{tabular}
\end{center}
\clearpage\SourceLeaf{402}\HistoricalHead{393}{R}{INTERPOLATION BETWEEN THE VALUES OF THE TABLES.}\HistoricalFoot{XII.}{50}
\noindent then we find that in the vicinity of \(60^0\) northern latitude and \(260^0\) longitude a maximum must occur. In order to find this maximum and its location, we look for the greatest values of \(Z\) on the three meridians lying nearest to this maximum, those of \(250^0\), \(260^0\), \(270^0\). That is, on each of them we represent by an interpolation formula the relation between the changes of \(Z\) in the vicinity of its greatest value and the corresponding differences of latitude from the latitude at which the greatest value of \(Z\) is found in our table. If we denote the changes of \(Z\) by \(\triangle Z\) and the changes of the latitude \(\varphi\) by \(\triangle\varphi\), taking \(5^0\) as the unit, we obtain for
\[
\begin{aligned}
&250^0\ \text{longitude}\quad\triangle Z=+4{,}3\,\triangle\varphi-7{,}6\,\triangle\varphi^2,\\
&260^0\ \text{longitude}\quad\triangle Z=-2{,}6\,\triangle\varphi-7{,}0\,\triangle\varphi^2,\\
&270^0\ \text{longitude}\quad\triangle Z=+8{,}2\,\triangle\varphi-8{,}8\,\triangle\varphi^2.
\end{aligned}
\]
\noindent On the first two meridians the greatest value lies nearest to \(60^0\) latitude, on the third nearest to \(55^0\). One now seeks the maximum of \(\triangle Z\) for each of these three formulas and finds for
\[
\begin{aligned}
&250^0\ \text{longitude}\quad\triangle Z=+1{,}54\,\triangle\varphi=+0{,}280=+1^0,\,40,\\
&260^0\ \text{longitude}\quad\triangle Z=+0{,}26\,\triangle\varphi=-0{,}186=-0^0,\,93,\\
&270^0\ \text{longitude}\quad\triangle Z=+1{,}91\,\triangle\varphi=+0{,}466=+2^0,\,33.
\end{aligned}
\]
\noindent By adding these values of \(\triangle Z\) to the greatest ones on our 3 meridians, we obtain the maxima on them for
\[
\begin{aligned}
&250^0\ \text{longitude}\quad Z=1740{,}98\quad\text{at}\quad61^0{,}40\quad\text{latitude,}\\
&260^0\ \text{longitude}\quad Z=1747{,}71\quad\text{at}\quad59{,}07\quad\ \text{latitude,}\\
&270^0\ \text{longitude}\quad Z=1744{,}63\quad\text{at}\quad57{,}33\quad\ \text{latitude.}
\end{aligned}
\]
\noindent If one now sets up a formula for these three values of \(Z\) and the corresponding differences of longitude from \(260^0\), denoting these by \(\triangle\lambda\) and taking \(10^0\) as the unit, one obtains
\[
Z=1747{,}71+2{,}18\,\triangle\lambda-5{,}35\,\triangle\lambda^2,
\]
\noindent and the greatest value of \(Z\) resulting from this is the maximum sought. One thus finds \(Z=1747{,}93\) and \(\triangle\lambda=+0{,}204=+2^0{,}04\), and hence the longitude itself \(262^0{,}04\). Finally, in order to obtain the corresponding latitude, one seeks
\clearpage\SourceLeaf{403}\HistoricalHead{394}{L}{ATLAS OF TERRESTRIAL MAGNETISM.}
\noindent the relation between the latitudes to which the maxima of \(Z\) on our three meridians correspond and the differences of longitude from \(260^0\), where again \(10^0\) is taken as the unit, thus in our case
\[
\varphi=59^0{,}07-2{,}03\,\triangle\lambda+0{,}3\,\triangle\lambda^2.
\]
\noindent If one puts \(\triangle\lambda=+\,0{,}204\) here, the value to which the absolute maximum of \(Z\) corresponds, one obtains \(\varphi=58^0{,}78\) as the corresponding latitude.

One proceeds in quite the same way in determining a minimum.

A crossing point is distinguished by the fact that, if one draws through it two lines perpendicular to each other, and these do not happen to coincide with the crossing lines themselves, this point corresponds on the one line to a greatest value, on the other to a least value of the function. As two lines of this kind we take the meridian and the parallel of the point. Consideration of the values of the function in this region then shows whether the maximum corresponds to the meridian and the minimum to the parallel, or whether the reverse holds. In the first case one seeks, as in the determination of a maximum, the maxima on the three nearest meridians and the latitudes belonging to them, then sets up an interpolation formula between these maxima and the corresponding longitudes, and determines from it the longitude to which a minimum of the function corresponds, and this minimum itself. The minimum then gives the value of the function for which a crossing point occurs; the longitude found is the one corresponding to it. Its latitude is found in the same way as the latitude of an absolute maximum.

One proceeds in a similar way when the point is a minimum on the meridian and a maximum on the parallel.

In this way the remarkable points are determined from the values which the function has at nine points lying near them; in several cases they were computed from 25 values, the interpolation formulas being made to consist of five terms.
\clearpage\SourceLeaf{404}\HistoricalHead{395}{R}{RELATIONS BETWEEN THE VALUES IN THE NUMERICAL TABLES.}\HistoricalFoot{}{50*}
\begin{center}\S~36.\ \textls[120]{Relations of the values of the declination, inclination and the total and horizontal intensity in the second table to the values contained in the first table of} \(X\), \(Y\) \textls[120]{and} \(Z\).\end{center}

Let the declination be denoted by \(\delta\) and the horizontal intensity by \(\omega\); then, as is well known, one has the following relations:
\[
X=\omega\cos\delta,\quad Y=\omega\sin\delta,
\]
\noindent according to which the values of the declination \(\delta\) and horizontal intensity \(\omega\) contained in the second table can be computed, and actually have been computed, from the values of \(X\) and \(Y\) contained in the first table.

If, further, the inclination is denoted by \(i\) and the total intensity by \(\psi\), then, as is well known, one has the following relations:
\[
\omega=\psi\cos i,\quad Z=\psi\sin i,
\]
\noindent according to which the values of the inclination \(i\) and of the total intensity \(\psi\) contained in the second table can be computed, and actually have been computed, from the values of \(Z\) contained in the first table and from the values of the horizontal intensity \(\omega\) already found.

One sees from this how all the values contained in the second table, namely of the declination, inclination and the total and horizontal intensity, have been derived from the values of \(X\), \(Y\) and \(Z\) contained in the first table.

\bigskip
\begin{center}\S~37.\ \textls[120]{Relations of the values of} \(X\) \textls[120]{and} \(Y\)\\ \textls[120]{to the values of} \(\frac{V}{R}\) \textls[120]{in the first table.}\end{center}

There exist remarkable relations between the values of \(X\) and \(Y\) and the values of \(\frac{V}{R}\) in the first table, which deserve attention if one wishes to survey the regularity that prevails in these tables. These remarkable relations are easily discovered if one compares the differences of the values of \(\frac{V}{R}\) for the same longitude and different latitudes, or for the same latitude and different longitudes, the former with the values of \(X\), the latter with the values of \(Y\). For example, let one compare the following \textls[120]{differences} of the values of \(\frac{V}{R}\), corresponding to a difference of latitude of \(10^0\), with the accompanying values of \(X\):
\clearpage\SourceLeaf{405}\HistoricalHead{396}{L}{ATLAS OF TERRESTRIAL MAGNETISM.}
\begin{center}
\begin{tabular}{c|c|c|cc}
\textbf{Longitude} & \textbf{Latitude} & \textbf{Differences} & \(\boldsymbol{X}\) & \textbf{Ratio}\\
\hline
\(0^0\) & \(+65^0\) & \(+56{,}4\) & \(323{,}4\) & \(1:5{,}73\)\\
\(0^0\) & \(+60^0\) & \(+65{,}0\) & \(371{,}8\) & \(1:5{,}72\)\\
\(0^0\) & \(+55^0\) & \(+73{,}8\) & \(422{,}2\) & \(1:5{,}72\)\\
\(0^0\) & \(+50^0\) & \(+82{,}9\)\,[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup] & \(474{,}9\) & \(1:5{,}73\)
\end{tabular}
\end{center}
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{In the column headed »Differences« the original edition has the evidently incorrect numbers\par{\centering 32,40; 371,8; 422,3; 474,9.\par}\noindent The numbers we have entered in their place in the text were calculated in such a way that, for each of the four latitudes in question \(\varphi=65^0,\ 60^0,\ 55^0,\ 50^0\), the difference was taken between the values of \(\frac{V}{R}\) given in the first table for \(\varphi+5^0\) and \(\varphi-5^0\). If one divides each of these numbers by the corresponding value of \(X\), one does in fact obtain the ratio values given in the last column. --- In the column of the \(X\) the original edition has in the first place (for the latitude \(\varphi=65^0\)), instead of the value 323,4 recorded in the first table, the value 322,4.]}\endgroup
\noindent One sees that the ratio given last is nearly constant; it is the ratio of the difference of latitude (\(=10^0\)) for which the given differences hold to the radius (\(=57^0{,}295\ \ldots\)). Accordingly, one can thus calculate the values of \(X\) \textls[120]{approximately} from the differences of the values of \(\frac{V}{R}\), if one divides the latter by the differences of latitude expressed in parts of the earth's radius; one calculates the values of \(X\) \textls[120]{exactly} if one takes differentials instead of differences.

The same relations as between the values of \(X\) and the differences or differentials of \(\frac{V}{R}\) for variable latitude also hold between the values of \(Y\) and the differences or differentials of \(\frac{V}{R}\) for variable longitude, which one can make clear to oneself by a similar inspection of the tables.

\bigskip\bigskip
\begin{center}§ 38.\quad\textls[120]{Expression of the dependence of the potential} \(\frac{V}{R}\)\\
\textls[120]{on longitude and latitude.}\end{center}

The values of \(X\) and \(Y\) contained in the table have not been derived from the values of \(\frac{V}{R}\) contained in the table and their differences with respect to latitude and longitude, because they could \textls[120]{not exactly} be calculated from these, but have been calculated in a similar way to \(\frac{V}{R}\) itself. For this the
\clearpage\SourceLeaf{406}\HistoricalHead{397}{R}{EXPRESSION OF \(V/R\) BY LONGITUDE AND LATITUDE.}
\noindent theory offered the \textls[120]{expression of the dependence on longitude and latitude} for \(\frac{V}{R}\), which besides longitude and latitude contains merely constant numerical coefficients.

If one has such an \textls[120]{expression}, then, \textls[120]{first}, one can calculate the value of \(\frac{V}{R}\) itself for every given longitude and latitude; \textls[120]{second}, that expression can be \textls[120]{differentiated with respect to latitude}, and one thereby obtains an exact expression of the dependence on longitude and latitude for \(X\), which serves to calculate the value of \(X\) for every given longitude and latitude; \textls[120]{third}, that expression can be \textls[120]{differentiated with respect to longitude}, and from this one derives an exact expression of the dependence on longitude and latitude for \(Y\), which serves to calculate the value of \(Y\) for every given longitude and latitude; \textls[120]{fourth}, that expression can finally also be used, according to a rule offered by the theory, to express, besides the horizontal components \(X\) and \(Y\), also the vertical component \(Z\) of the terrestrial magnetic force in its dependence on longitude and latitude, and this expression of \(Z\) serves to calculate the value of \(Z\) for every given longitude and latitude. See the following §.

Accordingly, therefore, all magnetic forces on the entire surface of the earth can be derived completely from the single expression of the dependence on longitude and latitude which the theory offers for the potential \(\frac{V}{R}\). It has, however, been remarked that this expression, besides the longitude and latitude occurring in it as variable quantities, contains only \textls[120]{constant numerical coefficients}, so that one can say that, if these \textls[120]{numbers} are known, \textls[120]{first all values} of \(\frac{V}{R}\) for the entire surface of the earth, \textls[120]{further} all values of \(X\), \(Y\) and \(Z\), and \textls[120]{finally}, from these, all values of the declination, inclination and of the total and horizontal intensity for any place whatever on the surface of the earth can be calculated, --- in short, that one obtains complete knowledge of all magnetic forces on the earth through the knowledge of those \textls[120]{numbers}. These \textls[120]{numbers} --- from which all values contained in the present tables were also originally derived --- are therefore
\begin{center}\textls[120]{the elements of the theory of terrestrial magnetism}\end{center}
\noindent called.
\clearpage\SourceLeaf{407}\HistoricalHead{398}{L}{ATLAS OF TERRESTRIAL MAGNETISM.}
\begin{center}\S~39.\quad\textls[120]{Elements of the theory of terrestrial magnetism.}\end{center}

Court Councilor \textsc{Gauss} has now, in his \textit{Theorie des Erdmagnetismus}, derived these \textls[120]{elements} of the theory of terrestrial magnetism from experience and, by the calculus of probabilities, found the following values for them[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Werke V, S. 150.]}\endgroup]:

\begin{center}
\begin{tabular}{r@{\quad}l@{\,}r@{\hspace{6em}}r@{\quad}l@{\,}r}
1. & $+$ & $925{,}782$ & 13. & $+$ & $0{,}493$\\
2. & $-$ & $22{,}059$ & 14. & $-$ & $73{,}193$\\
3. & $-$ & $18{,}868$ & 15. & $-$ & $45{,}791$\\
4. & $-$ & $108{,}855$ & 16. & $-$ & $39{,}010$\\
5. & $+$ & $89{,}024$\rlap{[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\endgroup]} & 17. & $-$ & $22{,}766$\\
6. & $-$ & $144{,}913$ & 18. & $+$ & $42{,}573$\\
7. & $+$ & $122{,}936$ & 19. & $+$ & \SourceUncertain{$1{,}396$}{$1.396$}\\
8. & $+$ & $152{,}589$ & 20. & $+$ & $19{,}774$\\
9. & $-$ & $178{,}744$ & 21. & $-$ & $18{,}750$\\
10. & $-$ & $6{,}030$ & 22. & $-$ & $0{,}178$\\
11. & $+$ & $47{,}794$ & 23. & $+$ & $4{,}127$\\
12. & $+$ & $64{,}112$ & 24. & $+$ & $3{,}175$
\end{tabular}
\end{center}
\begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{The original edition here erroneously has 98,024.]}\endgroup

At the same time he indicated how these numbers are to be combined with the longitude and latitude, regarded as variable quantities, in order to obtain the sought general expression of \(\frac{V}{R}\). Let the longitude be denoted by \(\lambda\), the latitude by \(u\), and let one form from these, with the above numbers, the following expressions:

\noindent\hspace*{3em}\textls[120]{first}:
\[
\begin{aligned}
&+925{,}782\sin u\\
&+(89{,}024\cos\lambda-178{,}744\sin\lambda)\cos u,
\end{aligned}
\]
\noindent\hspace*{3em}\textls[120]{second}:
\[
\begin{aligned}
&-22{,}059\,(\sin u^2-{}^1\!/\!{}_3)\\
&-(144{,}913\cos\lambda+6{,}030\sin\lambda)\sin u\cos u\\
&+(0{,}493\cos 2\lambda-39{,}010\sin 2\lambda)\cos u^2,
\end{aligned}
\]
\clearpage\SourceLeaf{408}\HistoricalHead{399}{R}{ELEMENTS OF THE THEORY OF TERRESTRIAL MAGNETISM.}
\indent\textls[120]{third:}
\begin{align*}
&-18{,}868\,(\sin u^3-{}^{3}\!/\!{}_{5}\sin u)\\
&+(122{,}936\cos\lambda+47{,}794\sin\lambda)\,(\sin u^2-{}^{1}\!/\!{}_{5})\cos u\\
&-(73{,}193\cos2\lambda+22{,}766\sin2\lambda)\sin u\cos u^2\\
&+(1{,}396\cos3\lambda-18{,}750\sin3\lambda)\cos u^3,
\end{align*}
\indent\textls[120]{fourth:}
\begin{align*}
&-108{,}855\,(\sin u^4-{}^{6}\!/\!{}_{7}\sin u^2+{}^{3}\!/\!{}_{35})\\
&-(152{,}589\cos\lambda-64{,}112\sin\lambda)\,(\sin u^3-{}^{3}\!/\!{}_{7}\sin u)\cos u\\
&-(45{,}791\cos2\lambda-42{,}573\sin2\lambda)\,(\sin u^2-{}^{1}\!/\!{}_{7})\cos u^2\\
&+(19{,}774\cos3\lambda-0{,}178\sin3\lambda)\sin u\cos u^3\\
&+(4{,}127\cos4\lambda+3{,}175\sin4\lambda)\cos u^4.
\end{align*}
\noindent If one denotes these 4 expressions in order by
\[
P^{\mathrm{I}},\ P^{\mathrm{II}},\ P^{\mathrm{III}},\ P^{\mathrm{IV}};
\]
\noindent then their \textls[120]{sum} gives the sought expression of the dependence on longitude and latitude for \(\frac{V}{R}\)\,[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Cf. Werke V, S. 151.]}\endgroup]:
\[
\frac{V}{R}=P^{\mathrm{I}}+P^{\mathrm{II}}+P^{\mathrm{III}}+P^{\mathrm{IV}}.
\]
\noindent Besides the expressions of the dependence on longitude and latitude which one derives from this for the \textls[120]{horizontal} components \(X\) and \(Y\), one also finds, as prescribed by the theory, the expression of the dependence on longitude and latitude for the \textls[120]{vertical} component \(Z\) in the following simple way[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Cf. Werke V, S. 152.]}\endgroup]:
\[
Z=2P^{\mathrm{I}}+3P^{\mathrm{II}}+4P^{\mathrm{III}}+5P^{\mathrm{IV}}.
\]

\bigskip\Needspace{6\baselineskip}
\begin{center}§ 40.\quad\textls[120]{Calculation of the values contained in the first table}\\ \textls[120]{of} \(\frac{V}{R}\), \(X\), \(Y\) \textls[120]{and} \(Z\).\end{center}

The actual execution of the computation according to the given expressions of \(\frac{V}{R}\), \(X\), \(Y\) and \(Z\), by substituting in them definite values for longitude and latitude (e.g. for the longitude the values \(0^0\), \(10^0\), \(20^0\), \(30^0\), \(\ldots\ 350^0\), for the latitude \(+90^0\), \(+85^0\), \(+80^0\), \(+75^0\), \(+\cdots-90^0\)), presents in itself no
\clearpage\SourceLeaf{409}\HistoricalHead{400}{L}{ATLAS OF TERRESTRIAL MAGNETISM.}
\noindent difficulty, to be sure, but would cause much labor. Hence it may only be remarked here that Court Councilor \textsc{Gauss} has greatly facilitated this computation by \textls[120]{auxiliary tables}, which he appended to his \textit{Theorie des Erdmagnetismus} (Resultate etc. 1838)[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Werke V, S. 181---193.]}\endgroup] and for whose use he gave instructions there, to which it suffices to refer here.

\bigskip\Needspace{6\baselineskip}
\begin{center}§ 41.\quad \textls[120]{Use of the values of} \(\frac{V}{R}\) \textls[120]{and} \(Z\) \textls[120]{contained in the first table for the ideal distribution of magnetism on the earth's surface.}\end{center}
Above, in § 23, 24, the map Plate III. and IV. was described, which represents the ideal distribution of magnetism on the earth's surface. There, too, the purpose and the significance of this map were explained. But it has not yet been explained how this map came about. Of all the other maps we know from § 31\,ff. that they were drawn \textls[120]{directly} from the numerical tables computed for them; for the map Plate III. and IV., however, reference was made to this §, where a rule was to be given by means of which this map, too, could be constructed \textls[120]{indirectly} from those tables. Court Councilor \textsc{Gauss} gave this rule in the \textit{Allgemeine Theorie des Erdmagnetismus} § 32[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{The original edition erroneously has § 12 here; see Werke V, S. 165, 166.]}\endgroup] (Resultate etc. 1838. S. 46, 47), where it says:

{\leftskip=4em\noindent »The manner of the actual distribution of the magnetic fluids in the earth necessarily remains undetermined. Indeed, by a general theorem, which was already mentioned in the \textit{Intensitas} Art. 2[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{Werke V, S. 87.]}\endgroup] and is to be treated in detail on another occasion, in place of any arbitrary distribution of the magnetic fluids within a solid space one may always substitute a distribution on the surface of this space, such that the action at every point of the exterior space remains exactly the same; from which one easily concludes that \textls[120]{one and the same} action in the entire exterior space is to be derived from infinitely many \textls[120]{different} distributions of the magnetic fluids in the interior.«\par}
\clearpage\SourceLeaf{410}\HistoricalHead{401}{R}{USE OF THE FIRST TABLE.}\HistoricalFoot{XII.}{51}
\begin{quote}
\hspace*{\parindent}»On the other hand we can state that fictitious distribution on the surface of the earth which is completely equivalent to the actual one in the interior with respect to the forces arising from it toward the outside, and indeed, owing to the spherical shape of the earth, in a most simple manner. Namely, the density of the magnetic fluid at every point of the earth's surface, i.e. the quantity of the fluid. which corresponds to the unit of area, is by the formula
\[
\frac{1}{4\pi}\left(\frac{V}{R}-2Z\right)
\]
\noindent expressed.«
\end{quote}
\noindent From this one now sees that it is easy to obtain the values of the density of the magnetic fluid for just as many points of the earth's surface as the tables contain. In each field of the first table one subtracts twice the last number from the first number and divides the remainder by the known number \(4\pi\); one then has, for the longitude and latitude to which this field corresponds, the value of the density of the magnetic fluid. With the help of all these values of the density of the magnetic fluid, however, the map Plate III. and IV. of the ideal distribution of magnetism on the earth's surface can be drawn in the same manner as, according to § 34, all other maps are drawn with the help of the values contained directly in the tables. If one observes here in the tables that the values of \(Z\) are almost throughout, without regard to the signs, far greater than the values of \(\frac{V}{R}\), one finds in this the reason why the map of the ideal distribution (Plate III. IV.) is very similar to the map of the vertical intensity (Plate IX. X.), to which attention was drawn in § 24[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{S. 374, cf. also § 23, S. 370.]}\endgroup]. The \textls[120]{above manner of the dependence of both} (the vertical intensity and the ideal density) on the \textls[120]{potentials} thus gives the explanation called for in § 24 and 30 of the remarkably similar behavior of those two maps with respect to each other.
\clearpage\SourceLeaf{411}\HistoricalHead{402}{L}{ATLAS OF TERRESTRIAL MAGNETISM.}
\noindent\textbf{\S\ 42.}\quad\textbf{\textls[120]{Comparison of the results of theory and of experience.}}

The comparison of the results of theory and of experience can be carried out in a threefold way: \textls[120]{first}, the maps can be compared which have been drawn with the help and without the help of the theory; \textls[120]{second}, individual observations can be entered into the maps drawn with the help of the theory and the differences \textls[120]{represented graphically}; \textls[120]{third}, the \textls[120]{computed} and \textls[120]{observed} values of the declination, inclination and intensity for the same points of the earth's surface can be put together in a table and their differences \textls[120]{written beside} them.

As regards, \textls[120]{first}, the comparison of theory and experience through the maps which have been drawn with the help of each of the two, it can easily be carried out, and it requires merely a closer designation of the maps of the latter kind suited for it. Not every one of the existing magnetic maps may be compared with the present maps, but only those which, like these\SourceUncertain{.}{,} relate to the magnetic state of the earth around the year 1830. The following three maps, however, can be counted as such:

\noindent\hspace*{1.5em}1.\enspace\textsc{Barlow}'s map for the declination, Philosophical Transactions 1833[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Philosophical Transactions of the Royal Society 1833, Part. I, S. 667 ff. contains the paper \textit{On the present Situation of the Magnetic Lines of equal variation etc.} by \textsc{Peter Barlow} and in it, between S. 668 and 669, \textit{A Chart of Magnetic Curves of equal variation} Plate XVII, XVIII.]}\endgroup].

\noindent\hspace*{1.5em}2.\enspace\textsc{Horner}'s map for the inclination, \textit{Physikalisches Wörterbuch}, Bd. 6 [\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{\textsc{Horner}'s map is found in J. S. T. \textsc{Gehler}'s \textit{Physikalischem Wörterbuch}, Bd. 6, 2nd part, Leipzig 1836, maps II and IV; cf. there S. 1117.]}\endgroup].

\noindent\hangindent=5.5em\hangafter=1\hspace*{1.5em}3.\enspace\textsc{Sabine}'s map for the total intensity, Report of the British association for the advancement of science[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{Report of the seventh meeting of the British association for the advancement of science, Vol. VI, 1837, S. 1 ff. contains the paper \textit{Report on the Variations of the Magnetic Intensity observed at different Points of the Earth's Surface} by \textsc{Edward Sabine}; between S. 42 and 43 there is Plate 3: \textit{Chart exhibiting the Observations of the Magnetic Intensity between the Latitudes of \(60^0\) N. \& \(60^0\) S.} and at the end of the volume \textit{North Polar Chart exhibiting the Observations of Magnetic Intensity.}]}\endgroup].

The comparison of these maps with the present Plates XIII. to XVIII. can serve merely to place vividly before the eyes the advantages which have been gained through the theory, but not to serve\SourceUncertain{.}{,} for subjecting the theory
\clearpage\SourceLeaf{412}\HistoricalHead{403}{R}{COMPARISON OF THEORY AND EXPERIENCE.}\HistoricalFoot{}{51*}
\noindent itself to a test by experience; for the said maps have in part, owing to deficient observations, been drawn very \textls[120]{arbitrarily}. Moreover, the present maps can be regarded as an improved edition of those maps, founded on laws of nature, in which countless contradictions and impossibilities have been removed, a harmony and continuity in all parts corresponding to nature has been established, and all spaces left empty there have been filled in, not arbitrarily, but according to the principles of probability. Those maps are therefore not suited for testing the present ones, but rather will from now on be replaced by these in all respects with great gain. A glance at these and those maps shows, moreover, that the new maps reproduce in essence everything that the old ones contained, and are far more complete.

\textls[120]{Secondly}. As regards the comparison of theory and experience by entering individual observations in our maps and representing the differences graphically, this would indeed not be without interest, but it would nevertheless be useful only if the observations were sufficiently numerous, reliable and nearly simultaneous, in which case this comparison could become the basis of a correction calculation. For this it is not necessary that these observations date from the time (1830) for which the magnetic state of the Earth is determined in the present maps, a time from which no such observations exist; rather, these observations may be made only in the future, and their comparison with the theory, by entering them in our maps and representing the differences graphically, will nevertheless be able to serve as. the basis of a correction calculation, by which the magnetic state of the Earth can indeed no longer be determined better for the past epoch, but can be determined for the new epoch with an accuracy that far surpasses that which is now attainable. --- There is hope that such a more complete and more reliable system of simultaneous observations will really soon be carried out, and that the use of it indicated here will really soon be made.

\textls[120]{Thirdly}, however, in order to test how far it has been possible, with the existing incomplete and unreliable data of experience, to determine \textls[120]{the elements of the theory of terrestrial magnetism} approximately even now, the best means is a \textls[120]{comparison table} of the calculated and ob-
\clearpage\SourceLeaf{413}\HistoricalHead{404}{L}{ATLAS OF TERRESTRIAL MAGNETISM.}
\tolerance=9999\emergencystretch=6em
\noindent served values of the declination, inclination and intensity for the same points of the Earth's surface, with the differences noted. The \textls[120]{following} \textls[120]{table}[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{In the original edition the two tables »Comparison of Calculation and Observation« are placed immediately after the text, before the »Contents«. Here, for typographical reasons, they have been placed after the »Contents«, before the »Maps«.]}\endgroup] gives such a comparison for 103 points from all parts of the Earth. Only observations from the most recent time (from the last 20 years) have been admitted into the comparison, and preferably from those places where all three elements of magnetism have been observed. The requirement of exact simultaneity could not yet be imposed at present without reducing the empirical data to an extremely small number. If one considers that \textls[120]{on the one hand} the first attempt to determine the elements of the theory of terrestrial magnetism had to be ventured with extremely precarious means, such as are possessed at present\SourceUncertain{,}{.} according to which one could expect little more than a rough approximation (see on this Resultate etc. 1838, S. 29[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Werke V, S. 148.]}\endgroup]), and that \textls[120]{on the other hand} the observations have not only been collected from some 20 years, but are also for the most part so unreliable that even within short intervals the results of different observers at the same place often differ by as much as 10 to 15 percent (see on this Resultate etc. 1838, S. 42. 43, Note[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{Werke V, S. 162.]}\endgroup]), then one is convinced that the agreement in the following comparison table certainly could not have been expected to be greater than it is. The result to be drawn from this comparison is therefore: \textls[120]{the} \penalty0 \textls[120]{above} \penalty0 \textls[120]{given} \penalty0 \textls[120]{elements} \penalty0 \textls[120]{of the} \penalty0 \textls[120]{theory} \penalty0 \textls[120]{of} \penalty0 \textls[120]{terrestrial magnetism} \penalty0 \textls[120]{have} \penalty0 \textls[120]{been} \penalty0 \textls[120]{found} \penalty0 \textls[120]{approximately} \penalty0 \textls[120]{correct.} Thus terrestrial magnetism has now for the first time (like the orbits of planets and comets by their elements) been completely determined \textls[120]{by} \penalty0 \textls[120]{its} \penalty0 \textls[120]{elements}, namely by the \textls[120]{24} \penalty0 \textls[120]{numbers} given in § 40.

Similar determinations will be repeated in future, whereby the \textls[120]{changes} which take place in the Earth with respect to its magnetic state \textls[120]{as a} \penalty0 \textls[120]{whole}, just as in detail, will be investigated, and the empirical data for a \textls[120]{history} of \textls[120]{terrestrial magnetism} will be obtained, a goal which, without theory, through mere
\tolerance=1000\emergencystretch=3em
\clearpage\SourceLeaf{414}\HistoricalHead{405}{R}{COMPARISON OF THEORY AND EXPERIENCE.}
\noindent experience, it was impossible to attain, because mere experiences, though they teach us the changes of many \textls[120]{individual} effects, never teach us the changes which \textls[120]{the whole} undergoes. The present \textls[120]{Atlas of Terrestrial Magnetism} therefore opens the series of atlases which are to appear at suitable intervals, in order from now on to set the fundamental data of the history of terrestrial magnetism completely and clearly before the eyes. It is not possible to go back to the history of past time.
\clearpage\endgroup

%% ---- begin parts/atlas_inhalt_415_417.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{415}\NoSourceHead
\pdfbookmark[0]{Contents.}{en-div-atlas_inhalt_415_417-0}\hypertarget{en-div-atlas_inhalt_415_417-0}{}\zlabel{en-div-atlas_inhalt_415_417-0}\begin{center}{\Large\bfseries\textls[120]{Contents.}}\end{center}
\bigskip
\noindent Preface\dotfill 337\par
\noindent Explanation of the maps and numerical tables\dotfill 339\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§\ \ 1.}\textls[120]{Arrangement of the maps}\dotfill 339\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§\ \ 2.}Magnetic poles of the earth\dotfill \SourceUncertain{340}{310}\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§\ \ 3.}Magnetic axis of the earth\dotfill 342\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§\ \ 4.}Magnetic moment of the earth\dotfill 343\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§\ \ 5.}Maximum and minimum values of the magnetic intensity on the earth's surface\dotfill 344\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§\ \ 6.}Ideal accumulations of magnetism on the earth's surface\dotfill 345\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§\ \ 7.}Lines without declination\dotfill 346\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§\ \ 8.}Continuity of the magnetic curves\dotfill 348\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§\ \ 9.}Pl.\ XIII.\quad Map of the isogonic lines in \textsc{Mercator}'s projection\dotfill 348\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§ 10.}Pl.\ XIV.\quad Map of the isogonic lines in stereographic projection\dotfill 351\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§ 11.}Pl.\ XV.\quad Map of the isoclinic lines in \textsc{Mercator}'s projection\dotfill 353\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§ 12.}Pl.\ XVI.\quad Map of the isoclinic lines in stereographic projection\dotfill 354\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§ 13.}Pl.\ XVII.\quad Map of the isodynamic lines in \textsc{Mercator}'s projection\dotfill \SourceUncertain{354}{351}\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§ 14.}Pl.\ XVIII.\quad Map of the isodynamic lines in stereographic projection\dotfill 356\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§ 15.}Pl.\ V.\quad Map of the lines of equal northern intensity \(X\) in \textsc{Mercator}'s projection\hfill 357\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§ 16.}Pl.\ VI.\quad Map of the lines of equal northern intensity \(X\) in stereographic projection\hfill 360\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§ 17.}Pl.\ VII.\quad Map of the lines of equal western intensity \(Y\) in \textsc{Mercator}'s projection\hfill 361\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§ 18.}Pl.\ VIII.\quad Map of the lines of equal western intensity \(Y\) in stereographic projection\dotfill 363\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§ 19.}Pl.\ XI.\quad Map of the lines of equal horizontal intensity in \textsc{Mercator}'s projection\hfill 363\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§ 20.}Pl.\ XII.\quad Map of the lines of equal horizontal intensity in stereographic projection\dotfill 365\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§ 21.}Pl.\ IX.\quad Map of the lines of equal vertical intensity \(Z\) in \textsc{Mercator}'s projection\hfill 365\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§ 22.}Pl.\ X.\quad Map of the lines of equal vertical intensity \(Z\) in stereographic projection\hfill 366\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§ 23.}Pl.\ III.\quad Map of the ideal distribution of the magnetic fluids on the earth's surface in \textsc{Mercator}'s projection\dotfill 367\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§ 24.}Pl.\ IV.\quad Map of the ideal distribution of the magnetic fluids on the earth's surface in stereographic projection\dotfill 370\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§ 25.}Pl.\ I.\quad Map of the values of \(\dfrac{V}{R}\) in \textsc{Mercator}'s projection\dotfill 374\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§ 26.}Pl.\ II.\quad Map of the values of \(\dfrac{V}{R}\) in stereographic projection\dotfill 378
\clearpage\SourceLeaf{416}\HistoricalHead{407}{R}{CONTENTS.}
\noindent\hangindent=3em\hangafter=1\makebox[3em][l]{\S\ 27.}Relations between the potential map and the declination map\dotfill\ 379\par
\noindent\hangindent=3em\hangafter=1\makebox[3em][l]{\S\ 28.}Relations between the potential map and the horizontal-intensity map\dotfill\ 381\par
\noindent\hangindent=3em\hangafter=1\makebox[3em][l]{\S\ 29.}Relations between the potential map and the maps of the lines for equal northern and western intensity\dotfill\ 382\par
\noindent\hangindent=3em\hangafter=1\makebox[3em][l]{\S\ 30.}Relations between the potential map and the maps for the lines of equal density and equal vertical intensity\dotfill\ 385\par
\medskip
\noindent\hangindent=3em\hangafter=1\makebox[3em][l]{\S\ 31.}\textls[120]{Arrangement of the numerical tables}\dotfill\ 386\par
\noindent\hangindent=3em\hangafter=1\makebox[3em][l]{\S\ 32.}Table of the calculated values of \(\dfrac{V}{R}\), \(X\), \(Y\) and \(Z\)\dotfill\ \SourceUncertain{386}{388}\par
\noindent\hangindent=3em\hangafter=1\makebox[3em][l]{\S\ 33.}Table of the calculated values of the declination, inclination, the total and the horizontal intensity\dotfill\ 388\par
\noindent\hangindent=3em\hangafter=1\makebox[3em][l]{\S\ 34.}Drawing of the maps with the aid of the tables\dotfill\ 389\par
\noindent\hangindent=3em\hangafter=1\makebox[3em][l]{\S\ 35.}Interpolation between the values of the tables\dotfill\ 391\par
\noindent\hangindent=3em\hangafter=1\makebox[3em][l]{\S\ 36.}Relations of the values of the declination, inclination and the total and horizontal intensity in the second table to the values of \(X\), \(Y\) and \(Z\) contained in the first table\hfill\ 395\par
\noindent\hangindent=3em\hangafter=1\makebox[3em][l]{\S\ 37.}Relations of the values of \(X\) and \(Y\) to the values of \(\dfrac{V}{R}\) in the first table\dotfill\ \SourceUncertain{395}{3?5}\par
\noindent\hangindent=3em\hangafter=1\makebox[3em][l]{\S\ 38.}Expression of the dependence of \(\dfrac{V}{R}\) on longitude and latitude\dotfill\ 396\par
\noindent\hangindent=3em\hangafter=1\makebox[3em][l]{\S\ 39.}Elements of the theory of terrestrial magnetism\dotfill\ 398\par
\noindent\hangindent=3em\hangafter=1\makebox[3em][l]{\S\ 40.}Calculation of the values of \(\dfrac{V}{R}\), \(X\), \(Y\) and \(Z\) contained in the first table\dotfill\ 399\par
\noindent\hangindent=3em\hangafter=1\makebox[3em][l]{\S\ 41.}Use of the values of \(\dfrac{V}{R}\) and \(Z\) contained in the first table for the ideal distribution of magnetism on the earth's surface\dotfill\ 400\par
\noindent\hangindent=3em\hangafter=1\makebox[3em][l]{\S\ 42.}Comparison of the results of theory and of experience\dotfill\ 402\par

\bigskip
\begin{center}\textbf{[Tables.}\end{center}
\noindent\hspace*{3em}Comparison of calculation and observation.]\par

\bigskip
\begin{center}\textbf{Maps.}\end{center}
\noindent\makebox[5.5em][l]{Pl. I.}Map of the values of \(\dfrac{V}{R}\). 1st section\dotfill\ \S\ 25\par
\noindent\makebox[5.5em][l]{Pl. II.}Map of the values of \(\dfrac{V}{R}\). 2nd and 3rd section\dotfill\ \S\ 26\par
\noindent\makebox[5.5em][l]{Pl. III.}Ideal distribution of magnetism on the earth's surface. 1st section\dotfill\ \S\ 23\par
\noindent\makebox[5.5em][l]{Pl. IV.}Ideal distribution of magnetism on the earth's surface. 2nd and 3rd section\hfill\ \S\ 24\par
\noindent\makebox[5.5em][l]{Pl. V.}Map of the calculated values of the northern intensity \(X\). 1st section\dotfill\ \S\ 15\par
\noindent\makebox[5.5em][l]{Pl. VI.}Map of the calculated values of the northern intensity \(X\). 2nd and 3rd section\hfill\ \S\ 16\par
\noindent\makebox[5.5em][l]{Pl. VII.}Map of the calculated values of the western intensity \(Y\). 1st section\dotfill\ \S\ 17\par
\noindent\makebox[5.5em][l]{Pl. VIII.}Map of the calculated values of the western intensity \(Y\). 2nd and 3rd section\hfill\ \S\ 18\par
\noindent\makebox[5.5em][l]{Pl. IX.}Map of the calculated values of the vertical intensity \(Z\). 1st section\dotfill\ \S\ 21\par
\noindent\makebox[5.5em][l]{Pl. X.}Map of the calculated values of the vertical intensity \(Z\). 2nd and 3rd section\hfill\ \S\ 22\par
\noindent\makebox[5.5em][l]{Pl. XI.}Map of the calculated values of the horizontal intensity. 1st section\dotfill\ \S\ 19\par
\noindent\makebox[5.5em][l]{Pl. XII.}Map of the calculated values of the horizontal intensity. 2nd and 3rd section\hfill\ \S\ 20\par
\noindent\makebox[5.5em][l]{Pl. XIII.}Map of the calculated values of the declination. 1st section\dotfill\ \S\ \phantom{1}9\par
\noindent\makebox[5.5em][l]{Pl. XIV.}Map of the calculated values of the declination. 2nd and 3rd section\dotfill\ \S\ 10\par
\noindent\makebox[5.5em][l]{Pl. XV.}Map of the calculated values of the inclination. 1st section\dotfill\ \S\ 11\par
\noindent\makebox[5.5em][l]{Pl. XVI.}Map of the calculated values of the inclination. 2nd and 3rd section\dotfill\ \S\ 12
\clearpage\SourceLeaf{417}\HistoricalHead{408}{L}{ATLAS OF TERRESTRIAL MAGNETISM.}
\noindent Pl. XVII.\quad Map of the calculated values of the total intensity.\quad 1st section\ .\ .\ .\ .\ .\hfill § 13

\noindent Pl. XVIII.\quad Map of the calculated values of the total intensity.\quad 2nd and 3rd section\quad .\hfill § 14

\begin{center}\textbf{Numerical tables.}\end{center}
\noindent Table of the calculated values of \(\dfrac{V}{R}\), \(X\), \(Y\) and \(Z\).\quad First section.

\noindent Table of the calculated values of \(\dfrac{V}{R}\), \(X\), \(Y\) and \(Z\).\quad Second section.

\noindent\hangindent=6em\hangafter=1 Table of the calculated values of the declination, \SourceUncertain{inclination}{Inclinatiom}, the total and the horizontal intensity. First section.

\noindent\hangindent=6em\hangafter=1 Table of the calculated values of the declination, inclination, the total and the horizontal intensity. Second section.

\vspace{6\baselineskip}
\begin{center}REMARK.\end{center}
The reprinting of the \textit{Atlas des Erdmagnetismus} by \textsc{Gauss} and \textsc{Weber} in the Werke was omitted when Volume V of the Werke, which contains the works on physics, was prepared, »since«, as the editor of that volume, E. \textsc{Schering}, remarks on S. 177, »copies of this \textit{Atlas} were at the time still available in sufficient number«. Since at present no copy can any longer be obtained from the publisher of the original edition, it was decided to reprint the \textit{Atlas} in the present volume. The text of the explanations of the maps and numerical tables has been newly printed after careful revision; on the other hand, the tables for the comparison of calculation and observation, as well as the tables for the computed values of \(\dfrac{V}{R}\), \(X\), \(Y\), \(Z\), and of the declination, the inclination, the total and the horizontal intensity, are reproduced directly from the original edition by a photomechanical process. The maps were redrawn from the plates of the original edition and printed from stone. In doing so, slight deviations from the original could not be avoided, even at the points where the curves intersect the graticule, because the coordinate curves in the original plates appear somewhat deformed, probably as a result of the shrinking of the paper, which was printed damp. The significance of the maps as a means of illustration is not impaired by this; for quantitative determinations one will in any case always have recourse to the numerical tables themselves.

All changes from the original edition, of any importance at all, that were found necessary in the newly printed text are marked as such in footnotes. Also all the »Corrections« given on S. 36 of the original edition have been made\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Including the one relating to the last (fourth) numerical table. In the heading of this table the original edition also erroneously reads »\(90^0\) to \(0^0\) north latitude« instead of »\(0^0\) to \(90^0\) south latitude«.}\endgroup. In this connection it should be remarked that, corresponding to the reduction of the paragraph numbers by one from § 24 of the original edition, i.e. § 23 of the preceding reprint, onward (cf. above, S. 367), the paragraphs designated in the »Preface« (above, S. 338) as originating from C. W. B. \textsc{Goldschmidt} should probably also be not 21 to 25, but 21 to 24.

\begin{flushright}\textsc{Schlesinger}.\end{flushright}
\vfill
\begin{center}\rule{4cm}{0.4pt}\end{center}
\clearpage\endgroup

%% ---- begin parts/atlas_vergleichung_418_419.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{418}\NoSourceHead
\pdfbookmark[0]{Comparison of Calculation and Observation.}{en-div-atlas_vergleichung_418_419-0}\hypertarget{en-div-atlas_vergleichung_418_419-0}{}\zlabel{en-div-atlas_vergleichung_418_419-0}\begin{center}{\Large\bfseries Comparison of Calculation and Observation.}\end{center}
\bigskip
\noindent\resizebox{\textwidth}{!}{{\bfseries\boldmath
\begin{tabular}{|r|l||l@{\,}r|r||l@{\,}r|l@{\,}r|l@{\,}r||l@{\,}r|l@{\,}r|l@{\,}r||r|r|l@{\,}r|}
\hline
 & & \multicolumn{3}{c||}{} & \multicolumn{6}{c||}{\textls[500]{Declination}} & \multicolumn{6}{c||}{\textls[500]{Inclination}} & \multicolumn{4}{c|}{\textls[500]{Intensity}}\\
 & & \multicolumn{2}{c}{\raisebox{1.4ex}[0pt][0pt]{Latitude}} & \multicolumn{1}{c||}{\raisebox{1.4ex}[0pt][0pt]{Longitude}} & \multicolumn{2}{c}{Calc.} & \multicolumn{2}{c}{Observ.} & \multicolumn{2}{c||}{Diff.} & \multicolumn{2}{c}{Calc.} & \multicolumn{2}{c}{Observ.} & \multicolumn{2}{c||}{Diff.} & \multicolumn{1}{c}{Calc.} & \multicolumn{1}{c}{Observ.} & \multicolumn{2}{c|}{Diff.}\\
\hline
1 & Spitzbergen & $+$ & $79^0 50'$ & $11^0 40'$ & $+$ & $26^0 31'$ & $+$ & $25^0 12'$ & $+$ & $1^0 19'$ & $+$ & $82^0\phantom{0}1'$ & $+$ & $81^0 11'$ & $+$ & $0^0 50'$ & 1599 & 1562 & $+$ & 37\\
2 & On the ice & $+$ & $70^0 53'$ & $170^0\phantom{0}0'$ & $-$ & $16^0 47'$ & $-$ & $18^0 49'$ & $+$ & $2^0\phantom{0}2'$ & $+$ & $79^0 27'$ & $+$ & $81^0\phantom{0}9'$ & $-$ & $1^0 42'$ & 1675 & & & \\
3 & Hammerfest & $+$ & $70^0 40'$ & $36^0 46'$ & $+$ & $12^0 23'$ & $+$ & $10^0 50'$ & $+$ & $1^0 33'$ & $+$ & $77^0 19'$ & $+$ & $77^0 15'$ & $+$ & $0^0\phantom{0}4'$ & 1545 & 1506 & $+$ & 39\\
4 & Magn.\,Pole\,acc.\,to Ross & $+$ & $70^0\phantom{0}5'$ & $263^0 14'$ & $-$ & $22^0 23'$ & & & & & $+$ & $88^0 48'$ & $+$ & $90^0\phantom{0}0'$ & $-$ & $1^0 12'$ & 1717 & & & \\
5 & Reikiavik & $+$ & $64^0\phantom{0}8'$ & $338^0\phantom{0}5'$ & $+$ & $40^0 12'$ & $+$ & $43^0 14'$ & $-$ & $3^0\phantom{0}2'$ & $+$ & $80^0 40'$ & $+$ & $77^0\phantom{0}0'$ & $+$ & $3^0 40'$ & 1527 & & & \\
6 & Jakutsk & $+$ & $62^0\phantom{0}1'$ & $129^0 45'$ & $+$ & $0^0\phantom{0}5'$ & $+$ & $5^0 50'$ & $-$ & $5^0 45'$ & $+$ & $74^0 36'$ & $+$ & $74^0 18'$ & $+$ & $0^0 18'$ & 1661 & 1697 & $-$ & 36\\
\hline
\end{tabular}}}
\clearpage\SourceLeaf{419}\NoSourceHead
\begin{center}{\Large\bfseries Comparison of Calculation and Observation.}\end{center}

\bigskip
\begingroup\bfseries\boldmath
\noindent\resizebox{\textwidth}{!}{%
\begin{tabular}{|r|l||c|c||c|c|c||c|c|c||c|c|c|}
\hline
 & & & & \multicolumn{3}{c||}{\textls[300]{Declination}} & \multicolumn{3}{c||}{\textls[300]{Inclination}} & \multicolumn{3}{c|}{\textls[300]{Intensit\SourceUncertain{y}{y}}}\\
 & & Latitude & Longitude & Calc. & Obs. & Diff. & Calc. & Obs. & Diff. & Calc. & Obs. & Diff.\\
\hline
51 & Abagaitujewskoi & $+\ 49^0\,35'$ & $117^0\,50'$ & $+\ 1^0\ 8'$ & $+\ 2^0\,54'$ & $-\ 1^0\,46'$ & $+\ 65^0\,33'$ & $+\ 64^0\,48'$ & $+\ 0^0\,45'$ & 1577 & 1583 & $-\ 6$\\
52 & Altanskoi & $+\ 49^0\,28'$ & $111^0\,30'$ & $-\ 0^0\,16'$ & $+\ 0^0\,48'$ & $-\ 1^0\ 4'$ & $+\ 65^0\,46'$ & $+\ 65^0\,20'$ & $+\ 0^0\,26'$ & 1585 & 1619 & $-\ 34$\\
53 & Mendschinskoi & $+\ 49^0\,26'$ & $108^0\,55'$ & $-\ 0^0\,56'$ & $+\ 0^0\,12'$ & $-\ 1^0\ 8'$ & $+\ 65^0\,48'$ & $+\ 65^0\,31'$ & $+\ 0^0\,17'$ & 1587 & 1630 & $-\ 43$\\
54 & Paris & $+\ 48^0\,52'$ & $2^0\,21'$ & $+\ 24^0\ 6'$ & $+\ 22^0\ 4'$ & $+\ 2^0\ 2'$ & $+\ 66^0\,45'$ & $+\ 67^0\,24'$ & $-\ 0^0\,39'$ & 1389 & 1348 & $+\ 41$\\
55 & Chunzal & $+\ 48^0\,13'$ & $106^0\,27'$ & $-\ 1^0\,30'$ & $-\ 1^0\ 6'$ & $-\ 0^0\,24'$ & $+\ 64^0\,42'$ & $+\ 64^0\,29'$ & $+\ 0^0\,13'$ & 1574 & 1612 & $-\ 38$\\
56 & Urga & $+\ 47^0\,55'$ & $106^0\,42'$ & $-\ 1^0\ 6'$ & $-\ 1^0\,16'$ & $-\ 0^0\,10'$ & $+\ 64^0\,25'$ & $+\ 64^0\ 4'$ & $+\ 0^0\,21'$ & 1571 & 1583 & $-\ 12$\\
\hline
\end{tabular}}
\endgroup
\clearpage\endgroup

%% ---- begin parts/atlas_tafeln_I_XVIII_421_438.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{421}\NoSourceHead\HistoricalFoot{\textit{Gauss' Werke XII}}{}
% Tafel I of the Atlas des Erdmagnetismus: the left half of the folding plate (the scans hold no right half).
% The lettering of the leaf is set as text: the title in script (it ends with the last word of the left leaf; it runs on across the fold),
% and the imprint at the foot. The point before the script capitals is the hairline start
% of the letter and is not transcribed. The map is the scan's own pixels at full resolution, with the lettering set here
% blanked out of it; its graduation and the values on its curves are part of the picture.
\pdfbookmark[0]{Maps. Plates I to XVIII.}{en-div-atlas_tafeln_I_XVIII_421_438-0}\hypertarget{en-div-atlas_tafeln_I_XVIII_421_438-0}{}\zlabel{en-div-atlas_tafeln_I_XVIII_421_438-0}\begin{flushright}\itshape\large Map for the\end{flushright}
\begin{center}
\includegraphics[width=\linewidth,height=.76\textheight,keepaspectratio]{orig_XII_s0421_tafel_I.png}
\end{center}
\clearpage\SourceLeaf{422}\NoSourceHead\HistoricalFoot{\textit{Gauss' Werke XII}}{}
% Tafel II of the Atlas des Erdmagnetismus: the left half of the folding plate (the scans hold no right half).
% The lettering of the leaf is set as text: the title in script (it ends with the last word of the left leaf; it runs on across the fold),
% the subtitle and the imprint at the foot. The point before the script capitals is the hairline start
% of the letter and is not transcribed. The map is the scan's own pixels at full resolution, with the lettering set here
% blanked out of it; its graduation and the values on its curves are part of the picture.
\begin{flushright}\itshape\large Map for the\end{flushright}
\begin{flushright}\itshape 2\textsuperscript{\underline{nd}}. Part\hspace*{6em}\end{flushright}
\begin{center}
\includegraphics[width=\linewidth,height=.76\textheight,keepaspectratio]{orig_XII_s0422_tafel_II.png}
\end{center}
\clearpage\SourceLeaf{423}\NoSourceHead\HistoricalFoot{\textit{Gauss' Werke XII.}}{}
% Tafel III of the Atlas des Erdmagnetismus: the left half of the folding plate (the scans hold no right half).
% The lettering of the leaf is set as text: the title in script (it is cut by the edge of the leaf after the letters given; it runs on across the fold),
% and the imprint at the foot. The point before the script capitals is the hairline start
% of the letter and is not transcribed. The map is the scan's own pixels at full resolution, with the lettering set here
% blanked out of it; its graduation and the values on its curves are part of the picture.
\begin{flushright}\itshape\large Ideal distribution of the mag\end{flushright}
\begin{center}
\includegraphics[width=\linewidth,height=.76\textheight,keepaspectratio]{orig_XII_s0423_tafel_III.png}
\end{center}
\clearpage\SourceLeaf{424}\NoSourceHead\HistoricalFoot{\textit{Gauss' Werke XII}}{}
% Tafel IV of the Atlas des Erdmagnetismus: the left half of the folding plate (the scans hold no right half).
% The lettering of the leaf is set as text: the title in script (it is cut by the edge of the leaf after the letters given; it runs on across the fold),
% the subtitle and the imprint at the foot. The point before the script capitals is the hairline start
% of the letter and is not transcribed. The map is the scan's own pixels at full resolution, with the lettering set here
% blanked out of it; its graduation and the values on its curves are part of the picture.
\begin{flushright}\itshape\large Ideal distribution of the magn\end{flushright}
\begin{flushright}\itshape 2\textsuperscript{\underline{nd}}. Part\hspace*{6em}\end{flushright}
\begin{center}
\includegraphics[width=\linewidth,height=.76\textheight,keepaspectratio]{orig_XII_s0424_tafel_IV.png}
\end{center}
\clearpage\SourceLeaf{425}\NoSourceHead\HistoricalFoot{\textit{Gauss' Werke XII}}{}
% Tafel V of the Atlas des Erdmagnetismus: the left half of the folding plate (the scans hold no right half).
% The lettering of the leaf is set as text: the title in script (it is cut by the edge of the leaf after the letters given; it runs on across the fold),
% and the imprint at the foot. The point before the script capitals is the hairline start
% of the letter and is not transcribed. The map is the scan's own pixels at full resolution, with the lettering set here
% blanked out of it; its graduation and the values on its curves are part of the picture.
\begin{flushright}\itshape\large Map for the calculated value\end{flushright}
\begin{center}
\includegraphics[width=\linewidth,height=.76\textheight,keepaspectratio]{orig_XII_s0425_tafel_V.png}
\end{center}
\clearpage\SourceLeaf{426}\NoSourceHead\HistoricalFoot{\textit{Gauss' Werke XII.}}{}
% Tafel VI of the Atlas des Erdmagnetismus: the left half of the folding plate (the scans hold no right half).
% The lettering of the leaf is set as text: the title in script (it is cut by the edge of the leaf after the letters given; it runs on across the fold),
% the subtitle and the imprint at the foot. The point before the script capitals is the hairline start
% of the letter and is not transcribed. The map is the scan's own pixels at full resolution, with the lettering set here
% blanked out of it; its graduation and the values on its curves are part of the picture.
\begin{flushright}\itshape\large Map for the calculated value\end{flushright}
\begin{flushright}\itshape 2\textsuperscript{\underline{nd}}. Part\hspace*{6em}\end{flushright}
\begin{center}
\includegraphics[width=\linewidth,height=.76\textheight,keepaspectratio]{orig_XII_s0426_tafel_VI.png}
\end{center}
\clearpage\SourceLeaf{427}\NoSourceHead\HistoricalFoot{\textit{Gauss' Werke XII.}}{}
% Tafel VII of the Atlas des Erdmagnetismus: the left half of the folding plate (the scans hold no right half).
% The lettering of the leaf is set as text: the title in script (it is cut by the edge of the leaf after the letters given; it runs on across the fold),
% and the imprint at the foot. The point before the script capitals is the hairline start
% of the letter and is not transcribed. The map is the scan's own pixels at full resolution, with the lettering set here
% blanked out of it; its graduation and the values on its curves are part of the picture.
\begin{flushright}\itshape\large Map for the calculated value\end{flushright}
\begin{center}
\includegraphics[width=\linewidth,height=.76\textheight,keepaspectratio]{orig_XII_s0427_tafel_VII.png}
\end{center}
\clearpage\SourceLeaf{428}\NoSourceHead\HistoricalFoot{\textit{Gauss' Werke XII}}{}
% Tafel VIII of the Atlas des Erdmagnetismus: the left half of the folding plate (the scans hold no right half).
% The lettering of the leaf is set as text: the title in script (it is cut by the edge of the leaf after the letters given; it runs on across the fold),
% the subtitle and the imprint at the foot. The point before the script capitals is the hairline start
% of the letter and is not transcribed. The map is the scan's own pixels at full resolution, with the lettering set here
% blanked out of it; its graduation and the values on its curves are part of the picture.
\begin{flushright}\itshape\large Map for the calculated va\end{flushright}
\begin{flushright}\itshape 2\textsuperscript{\underline{nd}}. Part\hspace*{6em}\end{flushright}
\begin{center}
\includegraphics[width=\linewidth,height=.76\textheight,keepaspectratio]{orig_XII_s0428_tafel_VIII.png}
\end{center}
\clearpage\SourceLeaf{429}\NoSourceHead\HistoricalFoot{\textit{Gauss' Werke XII.}}{}
% Tafel IX of the Atlas des Erdmagnetismus: the left half of the folding plate (the scans hold no right half).
% The lettering of the leaf is set as text: the title in script (it is cut by the edge of the leaf after the letters given; it runs on across the fold),
% and the imprint at the foot. The point before the script capitals is the hairline start
% of the letter and is not transcribed. The map is the scan's own pixels at full resolution, with the lettering set here
% blanked out of it; its graduation and the values on its curves are part of the picture.
\begin{flushright}\itshape\large Map for the calculated valu\end{flushright}
\begin{center}
\includegraphics[width=\linewidth,height=.76\textheight,keepaspectratio]{orig_XII_s0429_tafel_IX.png}
\end{center}
\clearpage\SourceLeaf{430}\NoSourceHead\HistoricalFoot{\textit{Gauss' Werke XII}}{}
% Tafel X of the Atlas des Erdmagnetismus: the left half of the folding plate (the scans hold no right half).
% The lettering of the leaf is set as text: the title in script (it is cut by the edge of the leaf after the letters given; it runs on across the fold),
% the subtitle and the imprint at the foot. The point before the script capitals is the hairline start
% of the letter and is not transcribed. The map is the scan's own pixels at full resolution, with the lettering set here
% blanked out of it; its graduation and the values on its curves are part of the picture.
\begin{flushright}\itshape\large Map for the calculated va\end{flushright}
\begin{flushright}\itshape 2\textsuperscript{nd}. Part\hspace*{6em}\end{flushright}
\begin{center}
\includegraphics[width=\linewidth,height=.76\textheight,keepaspectratio]{orig_XII_s0430_tafel_X.png}
\end{center}
\clearpage\SourceLeaf{431}\NoSourceHead\HistoricalFoot{\textit{Gauss' Werke XII}}{}
% Tafel XI of the Atlas des Erdmagnetismus: the left half of the folding plate (the scans hold no right half).
% The lettering of the leaf is set as text: the title in script (it is cut by the edge of the leaf after the letters given; it runs on across the fold),
% and the imprint at the foot. The point before the script capitals is the hairline start
% of the letter and is not transcribed. The map is the scan's own pixels at full resolution, with the lettering set here
% blanked out of it; its graduation and the values on its curves are part of the picture.
\begin{flushright}\itshape\large Map for the calculated values\end{flushright}
\begin{center}
\includegraphics[width=\linewidth,height=.76\textheight,keepaspectratio]{orig_XII_s0431_tafel_XI.png}
\end{center}
\clearpage\SourceLeaf{432}\NoSourceHead\HistoricalFoot{\textit{Gauss' Werke XII.}}{}
% Tafel XII of the Atlas des Erdmagnetismus: the left half of the folding plate (the scans hold no right half).
% The lettering of the leaf is set as text: the title in script (it is cut by the edge of the leaf after the letters given; it runs on across the fold),
% the subtitle and the imprint at the foot. The point before the script capitals is the hairline start
% of the letter and is not transcribed. The map is the scan's own pixels at full resolution, with the lettering set here
% blanked out of it; its graduation and the values on its curves are part of the picture.
\begin{flushright}\itshape\large Map for the calculated va\end{flushright}
\begin{flushright}\itshape 2\textsuperscript{\underline{nd}}. Part\hspace*{6em}\end{flushright}
\begin{center}
\includegraphics[width=\linewidth,height=.76\textheight,keepaspectratio]{orig_XII_s0432_tafel_XII.png}
\end{center}
\clearpage\SourceLeaf{433}\NoSourceHead\HistoricalFoot{\textit{Gauss' Werke XII.}}{}
% Tafel XIII of the Atlas des Erdmagnetismus: the left half of the folding plate (the scans hold no right half).
% The lettering of the leaf is set as text: the title in script (it ends with the last word of the left leaf; it runs on across the fold),
% and the imprint at the foot. The point before the script capitals is the hairline start
% of the letter and is not transcribed. The map is the scan's own pixels at full resolution, with the lettering set here
% blanked out of it; its graduation and the values on its curves are part of the picture.
\begin{flushright}\itshape\large Map for the computed\end{flushright}
\begin{center}
\includegraphics[width=\linewidth,height=.76\textheight,keepaspectratio]{orig_XII_s0433_tafel_XIII.png}
\end{center}
\clearpage\SourceLeaf{434}\NoSourceHead\HistoricalFoot{\textit{Gauss' Werke XII}}{}
% Tafel XIV of the Atlas des Erdmagnetismus: the left half of the folding plate (the scans hold no right half).
% The lettering of the leaf is set as text: the title in script (it ends with the last word of the left leaf; it runs on across the fold),
% the subtitle and the imprint at the foot. The point before the script capitals is the hairline start
% of the letter and is not transcribed. The map is the scan's own pixels at full resolution, with the lettering set here
% blanked out of it; its graduation and the values on its curves are part of the picture.
\begin{flushright}\itshape\large Map for the computed\end{flushright}
\begin{flushright}\itshape 2\textsuperscript{nd}. Section\hspace*{6em}\end{flushright}
\begin{center}
\includegraphics[width=\linewidth,height=.76\textheight,keepaspectratio]{orig_XII_s0434_tafel_XIV.png}
\end{center}
\clearpage\SourceLeaf{435}\NoSourceHead\HistoricalFoot{\textit{Gauss' Werke XII.}}{}
% Tafel XV of the Atlas des Erdmagnetismus: the left half of the folding plate (the scans hold no right half).
% The lettering of the leaf is set as text: the title in script (it ends with the last word of the left leaf; it runs on across the fold),
% and the imprint at the foot. The point before the script capitals is the hairline start
% of the letter and is not transcribed. The map is the scan's own pixels at full resolution, with the lettering set here
% blanked out of it; its graduation and the values on its curves are part of the picture.
\begin{flushright}\itshape\large Map for the computed\end{flushright}
\begin{center}
\includegraphics[width=\linewidth,height=.76\textheight,keepaspectratio]{orig_XII_s0435_tafel_XV.png}
\end{center}
\clearpage\SourceLeaf{436}\NoSourceHead\HistoricalFoot{\textit{Gauss' Werke XII.}}{}
% Tafel XVI of the Atlas des Erdmagnetismus: the left half of the folding plate (the scans hold no right half).
% The lettering of the leaf is set as text: the title in script (it ends with the last word of the left leaf; it runs on across the fold),
% the subtitle and the imprint at the foot. The point before the script capitals is the hairline start
% of the letter and is not transcribed. The map is the scan's own pixels at full resolution, with the lettering set here
% blanked out of it; its graduation and the values on its curves are part of the picture.
\begin{flushright}\itshape\large Map for the computed\end{flushright}
\begin{flushright}\itshape 2\textsuperscript{\underline{nd}}. Section\hspace*{6em}\end{flushright}
\begin{center}
\includegraphics[width=\linewidth,height=.76\textheight,keepaspectratio]{orig_XII_s0436_tafel_XVI.png}
\end{center}
\clearpage\SourceLeaf{437}\NoSourceHead\HistoricalFoot{\textit{Gauss' Werke XII.}}{}
% Tafel XVII of the Atlas des Erdmagnetismus: the left half of the folding plate (the scans hold no right half).
% The lettering of the leaf is set as text: the title in script (it ends with the last word of the left leaf; it runs on across the fold),
% and the imprint at the foot. The point before the script capitals is the hairline start
% of the letter and is not transcribed. The map is the scan's own pixels at full resolution, with the lettering set here
% blanked out of it; its graduation and the values on its curves are part of the picture.
\begin{flushright}\itshape\large Map for the computed\end{flushright}
\begin{center}
\includegraphics[width=\linewidth,height=.76\textheight,keepaspectratio]{orig_XII_s0437_tafel_XVII.png}
\end{center}
\clearpage\SourceLeaf{438}\NoSourceHead\HistoricalFoot{\textit{Gauss' Werke XII.}}{}
% Tafel XVIII of the Atlas des Erdmagnetismus: the left half of the folding plate (the scans hold no right half).
% The lettering of the leaf is set as text: the title in script (it ends with the last word of the left leaf; it runs on across the fold),
% the subtitle and the imprint at the foot. The point before the script capitals is the hairline start
% of the letter and is not transcribed. The map is the scan's own pixels at full resolution, with the lettering set here
% blanked out of it; its graduation and the values on its curves are part of the picture.
\begin{flushright}\itshape\large Map for the computed\end{flushright}
\begin{flushright}\itshape 2\textsuperscript{nd}. Section\hspace*{6em}\end{flushright}
\begin{center}
\includegraphics[width=\linewidth,height=.76\textheight,keepaspectratio]{orig_XII_s0438_tafel_XVIII.png}
\end{center}
\clearpage\endgroup

%% ---- begin parts/atlas_zahlentafeln_439_442.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{439}\NoSourceHead
\pdfbookmark[0]{Table of the computed values of V/R, X, Y and Z.}{en-div-atlas_zahlentafeln_439_442-0}\hypertarget{en-div-atlas_zahlentafeln_439_442-0}{}\zlabel{en-div-atlas_zahlentafeln_439_442-0}\noindent\hfill{\large\bfseries\textls[200]{Table} of the computed values of V/R, X, Y and Z.}\hfill{\large\bfseries First}\par
\bigskip
{\tiny\setlength{\arraycolsep}{1.5pt}\noindent\resizebox{\textwidth}{!}{$
\begin{array}{|r@{\;\vrule width 1.2pt\;}c@{\;\vrule width 1.2pt\;}r|r|r|r|r|r|r|r|r|r@{\;\vrule width 1.2pt\;}r|r|r|r|r|r|r|r|r@{\;\vrule width 1.2pt\;}r|r|r}
\hline
 & & 0^0 & 10^0 & 20^0 & 30^0 & 40^0 & 50^0 & 60^0 & 70^0 & 80^0 & 90^0 & 100^0 & 110^0 & 120^0 & 130^0 & 140^0 & 150^0 & 160^0 & 170^0 & 180^0 & 190^0 & 200^0 & 210^0 \\
\hline
+90^0 & \multicolumn{23}{r}{\mathbf{V/R}=+878{,}6;\ \mathbf{X}=118{,}7\sin(\lambda+22^0\,9');\ \mathbf{Y}=118{,}7\cos(\lambda+2} \\
\hline
 & \mathbf{V/R} & +871{,}8 & +870{,}1 & +868{,}7 & +867{,}7 & +866{,}9 & +866{,}5 & +866{,}4 & +866{,}5 & +866{,}9 & +867{,}6 & +868{,}4 & +869{,}4 & +870{,}5 & +871{,}8 & +873{,}1 & +874{,}6 & +876{,}1 & +877{,}7 & +879{,}3 & +880{,}9 & +882{,}5 & +883{,} \\
+85^0 & \mathbf{X} & +111{,}6 & +131{,}1 & +146{,}5 & +157{,}4 & +163{,}8 & +165{,}9 & +164{,}3 & +159{,}7 & +152{,}8 & +144{,}3 & +134{,}9 & +124{,}8 & +114{,}3 & +103{,}2 & +91{,}0 & +78{,}2 & +63{,}7 & +47{,}6 & +30{,}0 & +11{,}2 & -8{,}1 & -27{,} \\
 & \mathbf{Y} & +115{,}7 & +99{,}8 & +83{,}8 & +60{,}1 & +38{,}7 & +17{,}8 & -1{,}8 & -19{,}6 & -35{,}2 & -48{,}6 & -60{,}0 & -72{,}7 & -78{,}2 & -85{,}7 & -92{,}5 & -98{,}3 & -103{,}0 & -106{,}1 & -106{,}9 & -104{,}7 & -95{,}9 & -89{,} \\
 & \mathbf{Z} & +1622{,}5 & +1622{,}3 & +1623{,}4 & +1625{,}5 & +1628{,}7 & +1632{,}7 & +1637{,}2 & +1642{,}0 & +1646{,}9 & +1651{,}6 & +1656{,}0 & +1659{,}9 & +1663{,}3 & +1666{,}1 & \SourceUncertain{+1668{,}4}{+1663{,}4} & +1670{,}3 & +1671{,}7 & +1672{,}8 & +1673{,}6 & +1674{,}0 & +1674{,}1 & +1673{,} \\[3pt]
 & \mathbf{V/R} & +859{,}4 & +855{,}9 & +853{,}2 & +851{,}2 & +850{,}0 & +849{,}6 & +849{,}8 & +850{,}6 & +851{,}8 & +853{,}2 & +854{,}9 & +856{,}6 & +858{,}4 & +860{,}4 & +862{,}4 & +864{,}7 & +867{,}3 & +870{,}1 & +873{,}2 & +876{,}5 & +879{,}9 & +883{,} \\
\hline
\end{array}$}}
\clearpage\SourceLeaf{440}\NoSourceHead
\noindent\hfill\textbf{\textls[120]{Table} for the computed values of V/R, X, Y and Z.\qquad Second}

\bigskip
\noindent{\fontsize{4.5}{5.6}\selectfont\setlength{\tabcolsep}{1.2pt}%
\adjustbox{max width=\linewidth}{\begin{tabular}{|l|l!{\vrule width 1pt}r|r|r|r|r|r|r|r|r|r!{\vrule width 1pt}r|r|r|r|r|r|r|r|r!{\vrule width 1pt}r|r|r}
\hline
 & & $0^0$ & $10^0$ & $20^0$ & $30^0$ & $40^0$ & $50^0$ & $60^0$ & $70^0$ & $80^0$ & $90^0$ & $100^0$ & $110^0$ & $120^0$ & $130^0$ & $140^0$ & $150^0$ & $160^0$ & $170^0$ & $180^0$ & $190^0$ & $200^0$ & $210^0$ \\
\hline
 & V/R & $+75{,}0$ & $+17{,}0$ & $-41{,}1$ & $-93{,}9$ & $-136{,}6$ & $-166{,}0$ & $-181{,}6$ & $-185{,}5$ & $-181{,}6$ & $-174{,}4$ & $-167{,}7$ & $-162{,}9$ & $-159{,}7$ & $-155{,}4$ & $-147{,}2$ & $-132{,}9$ & $-111{,}9$ & $-85{,}5$ & $-56{,}6$ & $-28{,}1$ & $-2{,}3$ & $+20{,}$ \\
$0^0$ & X & $+804{,}2$ & $+793{,}4$ & $+789{,}9$ & $+795{,}0$ & $+809{,}5$ & $+833{,}4$ & $+865{,}4$ & $+902{,}8$ & $+941{,}5$ & $+977{,}0$ & $+1004{,}5$ & $+1020{,}7$ & $+1023{,}9$ & $+1014{,}7$ & $+995{,}9$ & $+972{,}2$ & $+948{,}9$ & $+931{,}4$ & $+923{,}7$ & $+927{,}6$ & $+942{,}8$ & $+966{,}$ \\
 & Y & $+322{,}0$ & $+337{,}9$ & $+322{,}9$ & $+277{,}4$ & $+208{,}2$ & $+128{,}2$ & $+52{,}8$ & $-4{,}4$ & $-35{,}9$ & $-42{,}6$ & $-33{,}4$ & $-21{,}3$ & $-18{,}8$ & $-32{,}8$ & $-63{,}0$ & $-101{,}7$ & $-137{,}8$ & $-161{,}3$ & $-167{,}1$ & $-157{,}0$ & $-138{,}5$ & $-121$ \\
 & Z & $+115{,}5$ & $-39{,}7$ & $-196{,}6$ & $-335{,}6$ & $-438{,}9$ & $-494{,}8$ & $-501{,}8$ & $-469{,}5$ & $-415{,}2$ & $-358{,}9$ & $-316{,}0$ & $-293{,}6$ & $-287{,}6$ & $-286{,}3$ & $-275{,}9$ & $-245{,}8$ & $-193{,}7$ & $-125{,}9$ & $-55{,}0$ & $+6{,}1$ & $+48{,}7$ & $+72$ \\[1.5pt]
 & V/R & $+5{,}7$ & $-50{,}8$ & $-108{,}1$ & $-160{,}9$ & $-204{,}5$ & $-235{,}9$ & $-254{,}4$ & $-261{,}7$ & $-261{,}5$ & $-257{,}8$ & $-253{,}8$ & $-250{,}9$ & $-248{,}2$ & $-243{,}4$ & $-233{,}9$ & $-217{,}7$ & $-195{,}0$ & $-167{,}3$ & $-137{,}9$ & $-109{,}8$ & $-85{,}2$ & $-64$ \\
\hline
\end{tabular}}}
\clearpage\SourceLeaf{441}\NoSourceHead
\begin{center}\large\textbf{\textls[120]{Table} of the computed values of the declination, inclination, of the total and of the}\end{center}

\bigskip
\noindent{\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.05}%
\resizebox{\textwidth}{!}{%
\begin{tabular}{r|l||r|r|r|r|r|r|r|r|r|r||r|r|r|r|r|r|r|r|r||r|r}
\hline
 & & $0^0$ & $10^0$ & $20^0$ & $30^0$ & $40^0$ & $50^0$ & $60^0$ & $70^0$ & $80^0$ & $90^0$ & $100^0$ & $110^0$ & $120^0$ & $130^0$ & $140^0$ & $150^0$ & $160^0$ & $170^0$ & $180^0$ & $190^0$ & $200^0$ \\
\hline
$+90^0$ & \multicolumn{22}{r}{\textbf{Declination} $=67^0\,51'-\lambda$; \textbf{Inclination} $=+\,85^0\,53',7$; \textbf{Intensity} $=1657,1$; \textbf{Hor}} \\
\hline
 & \textbf{Declination} & $+46^0\,3'$ & $+37^0\,17'$ & $+29^0\,47'$ & $+20^0\,54'$ & $+13^0\,19'$ & $+6^0\,7'$ & $-0^0\,38'$ & $-7^0\,0'$ & $-12^0\,58'$ & $-18^0\,37'$ & $-23^0\,58'$ & $-30^0\,13'$ & $-34^0\,22'$ & $-39^0\,42'$ & $-45^0\,27'$ & $-51^0\,30'$ & $-58^0\,16'$ & $-65^0\,50'$ & $-74^0\,18'$ & $-83^0\,54'$ & $-94^0\,51'$ \\
$+85^0$ & \textbf{Inclination} & $+84^0\,20'$ & $+84^0\,12'$ & $+84^0\,7'$ & $+84^0\,5'$ & $+84^0\,6'$ & $+84^0\,10'$ & $+84^0\,16'$ & $+84^0\,24'$ & $+84^0\,34'$ & $+84^0\,44'$ & $+84^0\,54'$ & $+85^0\,2'$ & $+85^0\,15'$ & $+85^0\,24'$ & $+85^0\,33'$ & $+85^0\,42'$ & $+85^0\,51'$ & $+86^0\,1'$ & $+86^0\,12'$ & $+86^0\,24'$ & $+86^0\,42'$ \\
 & \textbf{Intensity} & $1630,5$ & $1630,6$ & $1632,1$ & $1632,3$ & $1637,4$ & $1641,2$ & $1645,4$ & $1649,9$ & $1654,4$ & $1658,6$ & $1662,6$ & $1666,2$ & $1669,0$ & $1671,5$ & $1673,4$ & $1675,0$ & $1676,1$ & $1676,9$ & $1677,3$ & $1677,3$ & $1676,9$ \\
 & \textbf{Horiz. Int.} & $160,8$ & $164,8$ & $168,8$ & $168,5$ & $168,3$ & $166,8$ & $164,3$ & $160,9$ & $156,8$ & $152,3$ & $147,6$ & $144,4$ & $138,5$ & $134,1$ & $129,7$ & $125,6$ & $121,1$ & $116,3$ & $111,0$ & $105,3$ & $96,3$ \\[3pt]
 & \textbf{Declination} & $+36^0\,0'$ & $+28^0\,0'$ & $+20^0\,28'$ & $+13^0\,16'$ & $+6^0\,40'$ & $+0^0\,41'$ & $-4^0\,35'$ & $-9^0\,3'$ & $-12^0\,40'$ & $-15^0\,26'$ & $-17^0\,28'$ & $-19^0\,7'$ & $-20^0\,30'$ & $-22^0\,15'$ & $-24^0\,38'$ & $-27^0\,53'$ & $-32^0\,6'$ & $-37^0\,17'$ & $-43^0\,27'$ & $-50^0\,35'$ & $-59^0\,3'$ \\
\hline
\end{tabular}}}
\clearpage\SourceLeaf{442}\NoSourceHead
\begingroup
\GaussNewcommand*{\Fs}{\phantom{0}}%
\GaussNewcommand*{\U}[2]{\text{\SourceUncertain{$#1$}{$#2$}}}%
\begin{center}\Large\bfseries\textls[200]{Table} of the computed values of the declination, inclination, of the total and of the h\end{center}
\bigskip
\noindent{\boldmath\bfseries\scriptsize\resizebox{\textwidth}{!}{$
\GaussNewcommand{\arraystretch}{1.05}
%
$}}
\clearpage\endgroup
\clearpage\endgroup

%% ---- begin parts/druckfehler_ergaenzungen_444.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{444}\NoSourceHead\HistoricalFoot{XII.}{52}
\pdfbookmark[0]{MISPRINTS AND ADDITIONS TO VOLUME XII.}{en-div-druckfehler_ergaenzungen_444-0}\hypertarget{en-div-druckfehler_ergaenzungen_444-0}{}\zlabel{en-div-druckfehler_ergaenzungen_444-0}\begin{center}\textbf{\large MISPRINTS AND ADDITIONS TO VOLUME XII.}\end{center}

{\small
\indent On page 289 the date of letter [28] should read: 29 December 1842.

\indent On page 294 the no. of letter [34] should read: 865\,a instead of 265\,a.
}

\begin{center}\rule{.25\textwidth}{.4pt}\end{center}

\begin{center}\textbf{\large ADDITIONS TO THE VARIA.}\end{center}

{\small
\noindent\textbf{On No. 9.}

A further remark by \textsc{Gauss} about \textsc{Dase} is found in a letter addressed to \textsc{Encke} on 11 March 1851. — The passage of the letter in question is to be reproduced in essay 6 of Volume X,\,2 (\textit{Gauss als Zahlenrechner} by \textsc{Ph. Maennchen}).

\noindent\textbf{On No. 20.}

A letter from \textsc{Gauss} to \textsc{Spehr} of 7 November 1832 is in the possession of Chief Director Dr. ing. \textsc{Armin Weiner} in Brünn, who has given the \textsc{Gauss} Archive a photographic copy of it. — Among other things this letter says:
}

»The definitive determination of the angle measured by me at the same place [at the Hils station] in the year 1821 between Brocken and Hohehagen is \(84^0\,40'\,26\overset{\prime\prime}{,}275\). Accordingly the angle between Hohehagen and Köterberg comes out as \(76^0\,58'\,59\overset{\prime\prime}{,}425\) and the sum of all three angles as \(180^0\,0'\,6\overset{\prime\prime}{,}035\). I have not yet had time to compute the spheroidal excess for this triangle; in any case, however, it is already evident that the triangle has been measured in a satisfactory manner.«

{\small
\noindent\textbf{On No. 28.}

Under the title \textit{Briefwechsel zwischen Gauss und J. G. Repsold} several letters from the manuscripts of this correspondence held in the \textsc{Gauss} Archive have been published in the Mitteilungen der Mathematischen Gesellschaft in Hamburg, Bd. VI, issue 8, 1928, S. 398—431.

\noindent\textbf{On No. 41.}

In the possession of Dr. ing. \textsc{Armin Weiner}\SourceUncertain{.}{} in Brünn there is also an undated letter from \textsc{Gauss} to \textsc{Hellwig}, which likewise refers to problem 250 from \textsc{Uflakker}'s \textit{Exempelbuch} and evidently preceded the one printed above on S. 207—216, since it treats the problem in a much less complete manner. Of this letter too the \textsc{Gauss} Archive has received a photographic reproduction.
}

\begin{center}\rule{.25\textwidth}{.4pt}\end{center}
\clearpage\endgroup

%% ---- begin parts/berichtigungen_XI1_445.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{445}\begingroup\HistoricalHead{410}{L}{CORRECTIONS TO VOLUME XI, 1.}
\vspace*{5\baselineskip}
\pdfbookmark[0]{CORRECTIONS TO VOLUME XI, 1.}{en-div-berichtigungen_XI1_445-0}\hypertarget{en-div-berichtigungen_XI1_445-0}{}\zlabel{en-div-berichtigungen_XI1_445-0}\begin{center}{\Large\textbf{CORRECTIONS TO VOLUME XI, 1.}}\end{center}
\medskip
\noindent\makebox[3.2em][l]{Page}\makebox[2.6em][l]{\SourceUncertain{488}{483},}\makebox[2.8em][l]{line}\makebox[4em][l]{12 from top}for »in the next year« read »in the two next years«.\par
\noindent\hangindent=12.6em\hangafter=1\makebox[3.2em]{}\makebox[2.6em][l]{494}\makebox[2.8em]{}\makebox[4em][l]{\hspace*{.2em}20\quad »}for »printed and proved on S. 438« read »printed on S. 438 and proved on S. 503—505«.\par
\noindent\makebox[3.2em]{}\makebox[2.6em][l]{499}\makebox[2.8em]{}\makebox[4em][l]{\hspace*{.2em}12 from bottom}for »about it, that he« read »about it.\ \ That he«.\par
\noindent\makebox[3.2em]{}\makebox[2.6em][l]{499}\makebox[2.8em]{}\makebox[4em][l]{\hspace*{.2em}10\quad »}for »final result gives«; this« read »final result gives« — that«.\par
\noindent\hangindent=12.6em\hangafter=1\makebox[3.2em]{}503, first line below formula (45), after »of the star be« one should add: »set equal to one and«.\par
\clearpage\endgroup
\clearpage\endgroup

%% ---- begin parts/bemerkungen_band_446.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{446}\NoSourceHead\HistoricalFoot{}{52*}
\pdfbookmark[0]{REMARKS ON THE TWELFTH VOLUME.}{en-div-bemerkungen_band_446-0}\hypertarget{en-div-bemerkungen_band_446-0}{}\zlabel{en-div-bemerkungen_band_446-0}\begin{center}\textbf{REMARKS ON THE TWELFTH VOLUME.}\end{center}

The present volume contains, under the general title \textit{Varia}, a number of smaller notes and essays, partly from the posthumous papers, partly from the correspondence, which are to be regarded as additions to the material published in the preceding volumes; further, the prize questions of the Philosophical Faculty and of the Society of Sciences at Göttingen that originate from \textsc{Gauss}, as well as supplements to the printed correspondences of \textsc{Gauss} with \textsc{Bolyai}, \textsc{Bessel}, \textsc{Olbers}, \textsc{Schumacher}, \textsc{Dirichlet}, \textsc{Alexander} and \textsc{Wilhelm von Humboldt}. — The editing of these pieces was undertaken by the two undersigned, partly individually, partly jointly; however, the remarks on No. 2 are by \textsc{Ph. Maennchen}, those on Nos. 4 and 5 by \textsc{W. Ahrens} (\textdagger), and those on the passages of the \textsc{Gauss-Schumacher} correspondence relating to the dispute \textsc{Lamont-Wilhelm Weber} by \textsc{Cl. Schaefer}. — There follows a reproduction of the \textit{Atlas des Erdmagnetismus}, which \textsc{Schlesinger} has edited and about which what is necessary is said in the remark on S. 408.

The general editorship lay in the hands of the undersigned. In the editing of individual parts of the \textit{Varia}, as well as in procuring the often hardly accessible material of letters and other items, we enjoyed the help and advice of \textsc{Eduard Berend}, \textsc{Friedrich Engel}, \textsc{Robert Fritzsche}, \textsc{Andreas Galle}, \textsc{Harald Geppert}, \textsc{Leonard Nelson} (\textdagger), \textsc{N. E. Nörlund}, \textsc{Oskar Perron}, \textsc{Rudolf Steinheil}, \textsc{Armin Weiner}, as well as of the information office of the Prussian State Library and of the firm \textsc{Karl Ernst Henrici} in Berlin. Particular mention must further be made of the exceedingly valuable preparatory work that \textsc{Paul Staeckel} (\textdagger) had done, especially for the additions to the \textsc{Gauss-Schumacher} correspondence. On individual questions concerning the \textit{Atlas des Erdmagnetismus}, \textsc{Adolf Schmidt}'s advice has been of importance.

With this volume the edition of \textsc{Gauss}'s collected works in the narrower sense appears concluded. What still remains no longer originates from \textsc{Gauss} himself but deals with him and his work. To this belong above all the essays on \textsc{Gauss}'s scientific activity in the various fields, which, insofar as they concern pure mathematics, appear in the second part of Volume X (cf. Werke X, 1, S. 577), and, insofar as they relate to geodesy, physics and astronomy, in the second part of Volume XI (cf. Werke XI, 1, S. 509), as well as the planned \textls[120]{supplementary volume} (cf. \textit{Über den Stand der Herausgabe von Gauss' Werken}, Nachrichten der K. Gesellschaft der Wissenschaften zu Göttingen, Geschäftliche Mitteilungen 1898, issue I, public session of 30 April 1898; Mathematische Annalen, Volume 51, S. 129—133, in particular S. 132), which is to contain detailed indexes, a description of the posthumous papers and, if possible, further biographical material.

\begin{flushright}\textsc{M. Brendel}.\quad \textsc{L. Schlesinger}.\end{flushright}
\clearpage\endgroup

%% ---- begin parts/inhalt_448_450.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{448}\NoSourceHead
\vspace*{6\baselineskip}
\pdfbookmark[0]{Contents.}{en-div-inhalt_448_450-0}\hypertarget{en-div-inhalt_448_450-0}{}\zlabel{en-div-inhalt_448_450-0}\begin{center}{\Large\bfseries\textls[200]{Contents.}}\end{center}
\medskip
\begin{center}{\large GAUSS WORKS VOLUME XII.}\\[2pt]{\large MISCELLANEA.\quad ATLAS OF TERRESTRIAL MAGNETISM.}\end{center}
\begin{center}\rule{6em}{.4pt}\end{center}
\begin{center}MISCELLANEA.\end{center}
{\bfseries
\noindent\hangindent=2.5em\hangafter=1\makebox[2.5em][l]{1.}From the correspondence between \textsc{Gauss} and \textsc{Hansen}\dotfill\makebox[3.5em][c]{Page}\makebox[2em][r]{3}\par
\noindent\hspace*{2.5em}Remarks\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{9}\par
\noindent\hangindent=2.5em\hangafter=1\makebox[2.5em][l]{2.}Problem\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{10}\par
\noindent\hspace*{2.5em}Remark\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{11}\par
\noindent\hangindent=2.5em\hangafter=1\makebox[2.5em][l]{3.}Relations between the sums of numbers and of their cubes\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{11}\par
\noindent\hangindent=2.5em\hangafter=1\makebox[2.5em][l]{4.}\textsc{Euler}'s (magic) squares\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{13}\par
\noindent\hspace*{2.5em}Remarks\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{16}\par
\noindent\hangindent=2.5em\hangafter=1\makebox[2.5em][l]{5.}Eight queens problem\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{19}\par
\noindent\hspace*{2.5em}Remarks\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{27}\par
\noindent\hangindent=2.5em\hangafter=1\makebox[2.5em][l]{6.}Interpolation method for half intervals of the argument\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{29}\par
\noindent\hangindent=2.5em\hangafter=1\makebox[2.5em][l]{7.}Mechanical quadrature\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{31}\par
\noindent\hangindent=2.5em\hangafter=1\makebox[2.5em][l]{8.}On \textsc{Weidenbach}'s tables for the difference of the logarithms of the sum and\newline difference of two numbers\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{33}\par
\noindent\hangindent=2.5em\hangafter=1\makebox[2.5em][l]{9.}Practice of numerical computation\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{37}\par
\noindent\hspace*{2.5em}Remark\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{48}\par
\noindent\hangindent=2.5em\hangafter=1\makebox[2.5em][l]{10.}Three notes on the calculus of variations\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{49}\par
\noindent\hspace*{2.5em}Remark\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{52}\par
\noindent\hangindent=2.5em\hangafter=1\makebox[2.5em][l]{11.}Area of a polygon of \(n\) sides\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{53}\par
\noindent\hspace*{2.5em}Remarks\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{53}\par
\noindent\hangindent=2.5em\hangafter=1\makebox[2.5em][l]{12.}Geometric problem\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{54}\par
\noindent\hspace*{2.5em}Remark\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{56}\par
\noindent\hangindent=2.5em\hangafter=1\makebox[2.5em][l]{13.}On the metaphysics of mathematics\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{57}\par
\noindent\hspace*{2.5em}Remark\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{61}\par
\noindent\hangindent=2.5em\hangafter=1\makebox[2.5em][l]{14.}On philosophers.\quad Center of gravity of a body\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{62}\par
\noindent\hspace*{2.5em}Remark\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{63}\par
\noindent\hangindent=2.5em\hangafter=1\makebox[2.5em][l]{15.}Equation of the center according to \textsc{Ulughbe} in thirds of time\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{64}\par
\noindent\hspace*{2.5em}Remarks\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{65}\par
\noindent\hangindent=2.5em\hangafter=1\makebox[2.5em][l]{16.}A letter to \textsc{Encke}\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{69}\par
\noindent\hspace*{2.5em}Remarks\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{70}\par
\noindent\hangindent=2.5em\hangafter=1\makebox[2.5em][l]{17.}Infant mortality\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{71}\par
}
\clearpage\SourceLeaf{449}\HistoricalHead{414}{L}{CONTENTS.}
\tolerance=9999\emergencystretch=6em
\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{18.}Documents on the trigonometric measurements in the Bremen territory\dotfill\makebox[3.2em][r]{Page}\makebox[2.6em][r]{73}\par
\noindent\hangindent=2.2em\hangafter=0 Overview of the trigonometric measurements of 1824 together with a part of the earlier Hanoverian, the Dutch and the Danish triangles. Map between page 86 and 87.\par
\noindent\hangindent=2.2em\hangafter=0 Remarks\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{87}\par
\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{19.}Two letters from \textsc{Gauss} to \textsc{Johann Georg Soldner}\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{88}\par
\noindent\hangindent=2.2em\hangafter=0 Remark\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{95}\par
\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{20.}Six letters to \textsc{Friedrich Wilhelm Spehr} on the land survey of Braunschweig 1828 to 1832\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{96}\par
\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{21.}Area of the Great Ocean and of some countries\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{108}\par
\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{22.}On a new aid for magnetic observations\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{109}\par
\noindent\hangindent=2.2em\hangafter=0 Remark\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{110}\par
\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{23.}Extract from a memoir containing a new theory of the attractions of a homogeneous body of elliptic spheroidal figure: which will appear in the 2nd Volume of the Nouveaux Memoires de la Societé royale de Göttingen\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{110}\par
\noindent\hangindent=2.2em\hangafter=0 Remark\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{114}\par
\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{24.}Two letters from \textsc{Gauss} to \textsc{Johann Friedrich Benzenberg}\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{114}\par
\noindent\hangindent=2.2em\hangafter=0 Remark\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{117}\par
\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{25.}Correspondence between \textsc{Gauss} and \textsc{Karl August v. Steinheil}\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{117}\par
\noindent\hangindent=2.2em\hangafter=0 Remarks\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{138}\par
\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{26.}A letter from \textsc{Gauss} to \textsc{Christopher Hansteen}\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{138}\par
\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{27.}\textsc{Gauss} to \textsc{Karl Ludwig Harding}, 28 November 1806\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{145}\par
\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{28.}Two letters from \textsc{Gauss} to \textsc{Johann Georg Repsold} in Hamburg\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{145}\par
\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{29.}Judgment on \textsc{Kellner}'s orthoscopic eyepiece\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{149}\par
\noindent\hangindent=2.2em\hangafter=0 Remark\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{151}\par
\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{30.}Letter from Herr Ministerial Councilor \textsc{v. Steinheil} to the editor [of the Astronomische Nachrichten]\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{151}\par
\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{31.}A letter from \textsc{Gauss} to \textsc{Adolf} and \textsc{Georg Repsold} in Hamburg\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{153}\par
\noindent\hangindent=2.2em\hangafter=0 Remark\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{155}\par
\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{32.}German draft of the introduction to the Theoria motus corporum coelestium\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{156}\par
\noindent\hangindent=2.2em\hangafter=0 Remarks\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{162}\par
\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{33.}Addendum to the treatise »Summarische Übersicht der zur Bestimmung der Bahnen der beiden neuen Hauptplaneten angewandten Methoden«\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{163}\par
\noindent\hangindent=2.2em\hangafter=0 Remarks\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{164}\par
\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{34.}On a letter from \textsc{Gauss} to \textsc{J. Bertrand}, concerning a passage in the Theoria motus\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{165}\par
\noindent\hangindent=2.2em\hangafter=0 Remark\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{167}\par
\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{35.}A letter from \textsc{Gauss} to \textsc{W. v. Struve}\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{167}\par
\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{36.}Examination of a chronometer made by the watchmaker Herr I. C. \textsc{Hanneke} in Bremerlehe\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{170}\par
\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{37.}On \textsc{d'Angos}'s comet\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{172}\par
\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{38.}Astronomical inaugural lecture\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{177}\par
\noindent\hangindent=2.2em\hangafter=0 Remarks\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{198}\par
\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{39.}\textsc{Gauss} to \textsc{Encke}, 25 February 1819\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{200}\par
\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{40.}Two letters to \textsc{Jakob Friedrich Fries}\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{201}\par
\noindent\hangindent=2.2em\hangafter=0 Remarks\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{206}\par
\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{41.}A letter from \textsc{Gauss} to \textsc{Joh. Chr. Ludwig Hellwig}\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{206}\par
\noindent\hangindent=2.2em\hangafter=0 Remark\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{216}
\tolerance=1000\emergencystretch=3em
\clearpage\SourceLeaf{450}\HistoricalHead{415}{R}{CONTENTS.}
\noindent 42. Prize problems\dotfill\makebox[3.2em][r]{Page}\makebox[2.4em][r]{218}\par
\noindent\hspace*{3em}A. For the Faculty of Philosophy\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{218}\par
\noindent\hspace*{3em}B. For the Society of Sciences\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{222}\par
\noindent\hspace*{1.6em}Remarks\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{226}\par
\noindent 43. Supplements to the printed correspondences\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{228}\par
\noindent\hspace*{2.8em}\makebox[2.2em][r]{I.} On the correspondence \textsc{Gauss}-\textsc{Bessel}\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{228}\par
\noindent\hspace*{5.4em}Remark\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{228}\par
\noindent\hspace*{2.8em}\makebox[2.2em][r]{II.} On the correspondence \textsc{Gauss}-\textsc{Wolfgang Bolyai}\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{229}\par
\noindent\hspace*{5.4em}Remarks\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{232}\par
\noindent\hspace*{2.8em}\makebox[2.2em][r]{III.} On the correspondence \textsc{Gauss}-\textsc{Olbers}\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{234}\par
\noindent\hspace*{5.4em}Remark\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{255}\par
\noindent\hspace*{2.8em}\makebox[2.2em][r]{IV.} On the correspondence \textsc{Gauss}-\textsc{Schumacher}\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{256}\par
\noindent\hspace*{5.4em}Remark on Nos. [22] to [32]\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{291}\par
\noindent\hspace*{5.4em}Remarks\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{306}\par
\noindent\hspace*{2.8em}\makebox[2.2em][r]{V.} On the correspondence \textsc{Gauss}-\textsc{Dirichlet}\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{309}\par
\noindent\hspace*{5.4em}Remarks\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{311}\par
\noindent\hspace*{2.8em}\makebox[2.2em][r]{VI.} On the correspondence \textsc{Gauss}-A. \textsc{v. Humboldt}\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{312}\par
\noindent\hspace*{5.4em}Remarks\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{319}\par
\noindent\hspace*{2.8em}\makebox[2.2em][r]{VII.} On the correspondence \textsc{Gauss}-W. v. \textsc{Humboldt}\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{320}\par
\noindent\hspace*{5.4em}Remark\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{322}\par
\noindent Supplement to No. 29\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{323}\par
\noindent\hspace*{1.6em}Remark\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{325}\par
\noindent Index to the Varia\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{326}\par
\begin{center}\rule{2.5em}{.4pt}\end{center}
\begin{center}ATLAS.\end{center}
\noindent\hangindent=5.6em\hangafter=1 Atlas of terrestrial magnetism, designed according to the elements of the theory. Supplement to the results from the observations of the Magnetic Union. Edited with the collaboration of C. W. B. \textsc{Goldschmidt} by C. F. \textsc{Gauss} and W. \textsc{Weber}\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{335}\par
\noindent\hspace*{2em}Preface\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{337}\par
\noindent\hspace*{2em}Explanation of the maps and numerical tables\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{339}\par
\noindent\hspace*{2em}Contents\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{406}\par
\noindent\hspace*{2em}Remark\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{408}\par
\noindent\hspace*{2em}Plates.\quad Comparison of calculation and observation.\par
\noindent\hspace*{2em}Maps.\quad Plates I to XVIII.\par
\noindent\hspace*{2em}Numerical tables.\par
\begin{center}\rule{5em}{.4pt}\end{center}
\noindent Misprints and additions to Volume XII\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{409}\par
\noindent Corrections to Volume XI, 1\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{410}\par
\noindent Remarks on Volume XII\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{411}\par
\vspace{3\baselineskip}
\begin{center}\rule{8em}{.4pt}\end{center}
\vspace{5\baselineskip}
\begin{center}Göttingen, printed by the Dieterich University Printing Office (W. Fr. \textls[120]{Kaestner}).\end{center}
\clearpage\endgroup

%% ---- begin edition_notice.tex (inlined; the line after its last line continues the line that input it)
\clearpage\NoSourceHead\begingroup\sloppy
\pdfbookmark[0]{About this translation}{en-translation-notice}\hypertarget{en-translation-notice}{}\zlabel{en-translation-notice}
\begin{center}\large About this translation\end{center}
\noindent This is an English translation of Carl Friedrich Gauss, \textit{Werke}, Volume XII (Göttingen, 1929). It translates our original-language edition of 9 December 2026 (\nolinkurl{original-language/volume-XII/edition-20261209} in the repository gauss-collected-works) line for line: every line of every part file of that edition has its line here, and every formula, table, figure and page mark of the source stands as it stands there. The notice of that edition, printed after this one in its own language, names the source scans and the human editors of the historical volume, and says how the transcription was made.
\par\medskip\noindent \textbf{AI-translated, draft translation.} No person translated this text: it was AI-translated, and its typesetting is the AI-produced typesetting of the original-language edition. It is a draft translation, because the transcription it follows has not yet been read a second time against the scans. The translation was checked by script: each translated line has the LaTeX commands, dollar signs, braces, footnote marks and numbers of its source line (a word, a number or a formula may move to the neighbouring line of the same sentence), no line is empty that has words in the source, and no text is replaced by a bracketed note.
\par\medskip\noindent \textbf{Translation.} Anthropic Claude Opus 5.5 translated all 63 part files over the Anthropic Message Batches API on 15 December 2026 (59 at effort high and 4 at effort xhigh; a part translated at effort xhigh is one whose first answer, at effort high, failed a check and was translated again). \nolinkurl{TRANSLATED_BY.tsv} beside this file names the model and its setting for every part file.
\par\medskip\noindent \textbf{Rights.} Gauss's texts and those of the historical editors and authors who died in 1955 or earlier and were first published in 1930 or earlier are in the public domain in the European Union and the United States. Our translation and typesetting were produced by AI; where any right of ours exists in them, it is dedicated to the public domain under CC0 1.0.
\par\medskip\noindent \textbf{Texts whose rights are not ours.} This notice concerns Clemens Schaefer's remark on Nos.~[22] to [32] of Varia No.~43 (supplements to the correspondence between Gauss and Schumacher, printed pages 291 and 292; part file \nolinkurl{varia_43_IV_schumacher_265_317}). The rights in the original work belong to its author or the author's representatives or heirs. Our transcription, translation, corrections and typesetting were produced by AI. They have no human author and, in our understanding, are not protected by copyright; where any right of ours exists nonetheless, it is dedicated to the public domain under CC0 1.0. All of this work reproduces or translates the original work, so nothing here licenses or authorizes any reproduction, translation or other use of that work. This edition is published for educational, non-profit purposes, and we claim no rights we do not hold. If you hold rights in this work and object to its publication here, please open a GitHub issue and we will take it down. A build that sets \texttt{\textbackslash OmitOtherRightstrue} before \texttt{\textbackslash begin\{document\}} leaves these texts out.
\par\endgroup

%% ---- begin edition_notice_original.tex (inlined; the line after its last line continues the line that input it)
\clearpage\NoSourceHead
\begin{center}\large Zur digitalen Ausgabe\end{center}
Diese Ausgabe enthält den zwölften Band von Gauss' Werken (Göttingen 1929) vollständig: die Titelblätter mit dem Bildnis; die Varia, Nr.~1 bis 43, mit dem Register; den Atlas des Erdmagnetismus mit seinem Titel, der Vorrede, der Erklärung der Karten und Zahlentafeln, dem Inhalt, der Vergleichung der Rechnung und Beobachtung, den achtzehn Tafeln und den Zahlentafeln; die Druckfehler und Ergänzungen, die Berichtigungen zur ersten Abteilung des elften Bandes, die Bemerkungen zum Bande und das Inhaltsverzeichnis. Wiedergegeben sind die Digitalisatblätter \SourceScope; die übrigen Blätter sind leer.

Text, Formeln, Tabellen und Figuren wurden von einer KI in bearbeitbares LaTeX transkribiert und gesetzt: von Claude Opus 5.5 (Anthropic) mit der Einstellung effort high, über die Message Batches API, mit einer Anfrage je Digitalisatblatt, am 8. Dezember 2026. Grundlage ist das \href{https://gdz.sub.uni-goettingen.de/id/PPN236060120}{Göttinger Digitalisat PPN236060120}. 325 Blätter wurden zweimal gelesen; wo die beiden Lesungen im Inhalt voneinander abweichen, wurde am Digitalisat entschieden, und wo keine der beiden dem Druck entsprach, wurde nach dem Druck berichtigt (READINGS.tsv). Zusammensetzung, Satz und die Prüfung einzelner Blätter am Digitalisat (CHECKED\_PAGES.tsv) besorgte Claude Opus 5.5 mit der Einstellung effort max am 9. Dezember 2026. Die historische Autorschaft von Gauss, seinen Briefpartnern und W.~Weber sowie die Bemerkungen der Bearbeiter L.~Schlesinger, M.~Brendel, Ph.~Maennchen, W.~Ahrens und Cl.~Schaefer bleiben erhalten. Die moderne Schrift und der neue Seitenumbruch bilden keine historische Typenidentität ab. Die Druckseitenzahlen stehen im Kopf, die fortlaufende Seitenzählung dieser Ausgabe unten in der Mitte.

Historische Schreibweise, Zahlen und Angaben sind beibehalten, auch offensichtliche Druckfehler der Vorlage. Eine mathematische oder sachliche Berichtigung des historischen Textes ist nicht Gegenstand dieser Ausgabe.

Unsichere Lesungen sind im Quelltext mit dem Befehl \texttt{\textbackslash SourceUncertain} ausgezeichnet. Der Satz zeigt die wahrscheinlichere Lesung; jede solche Stelle steht mit den anderen Lesungen, die das Digitalisat zulässt, in DOUBTS.tsv neben dieser Datei. So ist in der Vergleichung der Rechnung und Beobachtung (Digitalisatblatt 419, Nr.~97, Hobarttown) die dritte Ziffer der berechneten Intensität im Digitalisat beschädigt; gesetzt ist 1894, das mit dem gedruckten Unterschied $+77$ gegen den beobachteten Wert 1817 übereinstimmt.

Die achtzehn Tafeln des Atlas liegen im Digitalisat nur mit der linken Hälfte jedes gefalteten Blattes vor; ihr Titel läuft über den Falz und ist hier so weit wiedergegeben, wie ihn die linke Hälfte trägt. Jede Karte ist als Bild aus dem Digitalisat in voller Auflösung wiedergegeben (ILLUSTRATIONS.tsv); ihre Gradzahlen und die Werte an den Kurven sind Teil des Bildes. Titel, Untertitel und Unterschrift (\textit{Gauss' Werke XII}) jeder Tafel sind als Text gesetzt und im Bild ausgespart. Das Bildnis auf dem Titelblatt ist ebenfalls ein Bild aus dem Digitalisat. Die Übersicht der trigonometrischen Messungen von 1824 und die übrigen Figuren sind als bearbeitbare Zeichnungen gesetzt, ihre Beschriftung als Text.

Hinweis zu den Rechten an der Bemerkung von Clemens Schaefer zu den Nrn.~[22] bis [32] der Varia Nr.~43 (Nachträge zum Briefwechsel zwischen Gauss und Schumacher, Druckseiten 291 und 292): Die Rechte am Originalwerk liegen bei seinem Verfasser oder dessen Vertretern oder Erben. Unsere Transkription, Übersetzung, Korrekturen und unser Satz wurden von KI erstellt. Sie haben keinen menschlichen Urheber und sind nach unserem Verständnis nicht urheberrechtlich geschützt; soweit dennoch ein Recht von uns besteht, ist es unter CC0 1.0 der Gemeinfreiheit gewidmet. Diese gesamte Arbeit gibt das Originalwerk wieder oder übersetzt es; nichts hier lizenziert oder gestattet daher eine Vervielfältigung, Übersetzung oder sonstige Nutzung dieses Werkes. Diese Ausgabe wird zu Bildungszwecken und ohne Gewinnabsicht veröffentlicht, und wir beanspruchen keine Rechte, die wir nicht haben. Wenn Sie Rechte an diesem Werk haben und seiner Veröffentlichung hier widersprechen, eröffnen Sie bitte ein Issue auf GitHub; wir nehmen es dann herunter.

\clearpage
\endgroup
\clearpage
\markboth{}{}
\pagenumbering{arabic}
\renewcommand{\EdPrefix}{de-}
\pdfbookmark[-1]{Part III. Modern German translation}{de-edition}
\hypertarget{part-de}{}\zlabel{part-de}
\begingroup
% Part III. Modern German translation, from the edition translations/volume_XII/german/main.tex in the repository gauss-collected-works; only the font set-up, anchors and image paths changed
%% the edition's own definitions, from its preamble, set inside its part
% the edition's language
\selectlanguage{ngerman}
\setlength{\parindent}{1.2em}
\setlength{\parskip}{0pt plus .3pt}
\setlength{\emergencystretch}{1.4em}
\widowpenalty=10000\clubpenalty=10000\displaywidowpenalty=10000
\pagestyle{fancy}\fancyhf{}\fancyfoot[C]{\thepage}
\GaussNewcommand{\headrulewidth}{0pt}\raggedbottom
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{\EdPrefix native-#1}{}\label{\EdPrefix native-#1}}
\GaussNewcommand{\NoSourceHead}{\fancyhead{}\fancyfoot[L]{}\fancyfoot[R]{}}
\GaussNewcommand{\HistoricalHead}[3]{\NoSourceHead\fancyhead[#2]{\small #1}\fancyhead[C]{\fontsize{7.5}{9}\selectfont #3}}
\GaussNewcommand{\HistoricalFoot}[2]{\fancyfoot[L]{\small #1}\fancyfoot[R]{\small #2}}

\providecommand{\SourceUncertain}[2]{#1}
\providecommand{\AstroFont}{}
\providecommand{\GreekFont}{}
\providecommand{\CyrFont}{}
\providecommand{\SignSerif}{}
\GaussNewcommand{\AstroSign}[1]{\ensuremath{\mathord{\text{\GaussSignCode{#1}}}}}
\providecommand{\Sun}{\AstroSign{2609}}\providecommand{\SunSign}{\AstroSign{2609}}\providecommand{\SignSun}{\AstroSign{2609}}
\providecommand{\Sunsign}{\AstroSign{2609}}\providecommand{\AstroSun}{\AstroSign{2609}}
\providecommand{\MoonSign}{\AstroSign{263E}}\providecommand{\Moon}{\AstroSign{263E}}\providecommand{\SignMoon}{\AstroSign{263E}}
\providecommand{\AstroMoon}{\AstroSign{263E}}
\providecommand{\SignEarth}{\AstroSign{2641}}\providecommand{\AstroEarth}{\AstroSign{2641}}
\providecommand{\Mercury}{\AstroSign{263F}}\providecommand{\PlanetMercury}{\AstroSign{263F}}
\providecommand{\Venus}{\AstroSign{2640}}\providecommand{\PlanetVenus}{\AstroSign{2640}}
\providecommand{\Mars}{\AstroSign{2642}}\providecommand{\PlanetMars}{\AstroSign{2642}}\providecommand{\mars}{\AstroSign{2642}}
\providecommand{\Jupiter}{\AstroSign{2643}}\providecommand{\PlanetJupiter}{\AstroSign{2643}}\providecommand{\jupiter}{\AstroSign{2643}}
\providecommand{\Saturn}{\AstroSign{2644}}\providecommand{\PlanetSaturn}{\AstroSign{2644}}\providecommand{\Saturnsign}{\AstroSign{2644}}
\providecommand{\Uranus}{\AstroSign{2645}}
\providecommand{\Ceres}{\AstroSign{26B3}}\providecommand{\Pallas}{\AstroSign{26B4}}\providecommand{\PallasSign}{\AstroSign{26B4}}
\providecommand{\PlanetPallas}{\AstroSign{26B4}}\providecommand{\Juno}{\AstroSign{26B5}}\providecommand{\Vesta}{\AstroSign{26B6}}
\providecommand{\AscNode}{\AstroSign{260A}}\providecommand{\AscendingNode}{\AstroSign{260A}}\providecommand{\Node}{\AstroSign{260A}}
\providecommand{\Knoten}{\AstroSign{260A}}\providecommand{\DescNode}{\AstroSign{260B}}
\providecommand{\Conjunction}{\AstroSign{260C}}\providecommand{\Opposition}{\AstroSign{260D}}
\providecommand{\VernalEquinox}{\AstroSign{2648}}
\providecommand{\PointingHand}{\AstroSign{261B}}
\providecommand{\Thaler}{{\GaussResponse}}
\providecommand{\Reichsthaler}{\raisebox{.3ex}{\scriptsize.}\kern-.05em\textit{\textflorin{}}}
\providecommand{\ThalerSign}{\raisebox{.3ex}{\scriptsize.}\kern-.05em\textit{\textflorin{}}}
\providecommand{\UprightNeq}{\mathrel{\ooalign{$=$\cr\hidewidth$\vert$\hidewidth\cr}}}
\providecommand{\varbeta}{\text{\GaussGlyph{03D0}{GaussBetaSymbol.pdf}}}
\providecommand{\GreekText}[1]{{\GreekFont #1}}
\providecommand{\CyrText}[1]{{\CyrFont #1}}
\providecommand{\cyrillicfont}{\CyrFont}
\providecommand{\TextFraktur}[1]{\textfrak{#1}}
\providecommand{\SourcePlate}[2]{\begin{center}\includegraphics[width=\linewidth]{#1}\end{center}}

\providecommand{\OtherRightsOmittedText}[1]{[\textit{A passage by #1 is left out of this deposit: its rights belong to its author or
  heirs. It is in our edition on GitHub.}]}
\ifcsname OtherRights\endcsname\expandafter\RenewEnviron\else\expandafter\NewEnviron\fi{OtherRights}[1]{%
  \ifOmitOtherRights\par\noindent\OtherRightsOmittedText{#1}\par
  \else\par\BODY\par\fi}
\providecommand{\OtherRightsInput}[2]{\ifOmitOtherRights\clearpage\par\noindent\OtherRightsOmittedText{#1}\par\else\input{#2}\fi}
\GaussNewcommand{\OtherRightsOmittedText}[1]{[\textit{Ein Text von #1 ist in dieser Ausgabe ausgelassen: Die Rechte daran liegen bei seinem Verfasser oder dessen Erben. Er steht in unserer Ausgabe auf GitHub.}]}
\GaussNewcommand{\SourceScope}{2, 6, 10--94, 96--342, 344, 346--419, 421--442, 444--446, 448--450}
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{\EdPrefix native-#1}{}}
\OmitOtherRightstrue

%% the text

%% ---- begin parts/opening_titles_002_006.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{2}\NoSourceHead

\noindent\fbox{\begin{minipage}[t][0.9\textheight][t]{\dimexpr\linewidth-2\fboxsep-2\fboxrule\relax}
\centering
\vspace*{0.18\textheight}
{\fontsize{30}{36}\selectfont\bfseries CARL FRIEDRICH GAUSS\par}
\vspace{2.5em}
{\fontsize{34}{40}\selectfont\bfseries\textls[300]{WERKE}\par}
\vspace{4em}
{\Large\bfseries ZWÖLFTER BAND\par}
\vspace{3em}
{\scriptsize\bfseries HERAUSGEGEBEN\par}
\vspace{1.5em}
{\tiny\bfseries VON DER\par}
\vspace{2em}
{\Large\bfseries GESELLSCHAFT DER WISSENSCHAFTEN\par}
\vspace{1.8em}
{\tiny\bfseries ZU\par}
\vspace{2em}
{\Large\bfseries\textls[400]{GÖTTINGEN}\par}
\vfill
{\large\bfseries IN KOMMISSION BEI JULIUS SPRINGER IN BERLIN\par}
\vspace{1.5em}
{\large\bfseries 1929\par}
\vspace*{0.1\textheight}
\end{minipage}}
\clearpage\SourceLeaf{6}\NoSourceHead
\begin{center}
{\fontsize{30}{36}\selectfont CARL\ \ FRIEDRICH\ \ GAUSS}\par
\vspace{2.2\baselineskip}
{\fontsize{44}{52}\selectfont\bfseries WERKE}\par
\vspace{3\baselineskip}
{\large\textls[150]{ZWÖLFTER BAND.}}\par
\vspace{3\baselineskip}
\includegraphics[width=.36\textwidth]{orig_XII_s0006_portrait.png}\par
\vspace{3\baselineskip}
{\small\bfseries HERAUSGEGEBEN}\par
\vspace{.8\baselineskip}
{\footnotesize\bfseries VON\ \ DER}\par
\vspace{.8\baselineskip}
{\Large GESELLSCHAFT\ \ DER\ \ WISSENSCHAFTEN}\par
\vspace{.8\baselineskip}
{\footnotesize\bfseries ZU}\par
\vspace{.8\baselineskip}
{\LARGE\textls[400]{GÖTTINGEN.}}\par
\vspace{.8\baselineskip}
{\large IN\ \ KOMMISSION\ \ BEI\ \ JULIUS\ \ SPRINGER\ \ IN\ \ BERLIN.}\par
\vspace{.8\baselineskip}
{\large\bfseries 1929.}\par
\end{center}
\clearpage\endgroup

%% ---- begin parts/varia_01_hansen_010_016.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{10}\NoSourceHead\HistoricalFoot{}{1\textsuperscript{*}}
\pdfbookmark[0]{1. Aus dem Briefwechsel zwischen Gauss und Hansen.}{de-div-varia_01_hansen_010_016-0}\hypertarget{de-div-varia_01_hansen_010_016-0}{}\zlabel{de-div-varia_01_hansen_010_016-0}\begin{center}\textbf{1. Aus dem Briefwechsel zwischen Gauss und Hansen.}\end{center}

\bigskip
\begin{center}\textsc{Hansen} an \textsc{Gauss}.\end{center}

\medskip
\begin{flushright}Seeberg, 27. November 1825.\end{flushright}
\begin{center}Ew. Hochwohlgeboren\end{center}
\noindent wollen gütigst entschuldigen, dass ich so frei bin, Sie mit diesen Zeilen zu behelligen.

Vor 14 Tagen erhielt ich von Hrn. Prof. \textsc{Schumacher} das 3. Heft der Astronomischen Abhandlungen, in dem Ihre letzte Preisabhandlung[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textit{Allgemeine Auflösung der Aufgabe, die Theile einer gegebnen Fläche auf einer andern gegebnen so abzubilden, dass die Abbildung dem abgebildeten in den kleinsten Theilen ähnlich wird,} Altona 1825. Werke IV, S. 189---216.]}\endgroup] abgedruckt ist. Ich hatte das Manuskript zwar früher in Händen gehabt, aber mir fehlte die nötige Zeit, um es aufmerksam durchzugehen; daher machte ich dies jetzt zu meiner vordringlichsten Aufgabe\ \ Mit der Ihnen so eigenen Gründlichkeit und Klarheit haben Sie, wie ich sehe, auch diesen Gegenstand bearbeitet und dadurch in diesem Zweig der Mathematik ein umso erwünschteres Licht verbreitet, als das darüber Bekannte bisher in einem bunten Chaos durcheinanderlag. Größtenteils haben die Urheber der bisherigen Projektionsarten willkürlich eine Bedingung, zum mehr oder minder großen Nachteil der übrigen, zu erfüllen gesucht, ohne dabei zu zeigen, inwiefern diese mit der Aufgabe in wesentlicher Verbindung stehe. Ein wesentliches Erfordernis für die Darstellung irgendeiner Fläche auf einer anderen scheint mir zu sein, dass die Ähnlichkeit in den kleinsten Teilen besteht; ohne diese könnte man noch weniger auf die Ähnlichkeit irgendeines endlichen Teils rechnen, und ich wäre geneigt, nur eine solche Darstellung
\clearpage\SourceLeaf{11}\HistoricalHead{4}{L}{VERSCHIEDENES.}
\noindent einer Fläche Projektion zu nennen. Aber abgesehen davon\SourceUncertain{,}{.} dass die meisten der bisherigen Kartenprojektionen aufhören würden, Projektionen zu sein\SourceUncertain{,}{.} finde ich einen stärker scheinenden Einwand in mancher perspektivischen Darstellung\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{*)}\footnotetext{Z. B. der orthographischen (Projektion).}\endgroup, bei der die Ähnlichkeit in den kleinsten Teilen nicht besteht. Gewiss ist jedoch, dass irgendeine Bedingung vorhanden sein muss, um die Übertragung irgendeiner Fläche nach gewissen Regeln auf eine andere eine Darstellung der ersteren nennen zu können. Man würde nämlich ohne eine solche Bedingung immer (in den Zeichen Ihrer Abhandlung)
\[
\begin{aligned}
T&=f\,(t,u)\\
U&=f'(t,u),
\end{aligned}
\]
\noindent wobei die durch \(f\) und \(f'\) angedeuteten Funktionen ganz willkürlich wären, eine Darstellung oder Niederlegung oder Projektion der durch \(t\) und \(u\) bestimmten Fläche nennen müssen. Es wäre mir sehr angenehm, wenn Sie die Güte hätten, mir gelegentlich einige Aufklärung darüber zu geben, falls es mit wenig Mühe geschehen könnte.

Der Artikel 11 Ihrer schätzbaren Abhandlung gibt, wie ich sehe, Anlass zu interessanten Resultaten über die stereographische Projektion; auch habe ich andere daraus abgeleitet, von denen die verschiedentlich angeordneten stereographischen spezielle Fälle sind. Die von Ihnen pag. 16[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Werke IV, S. 203, 204.]}\endgroup] gegebene Projektion habe ich Hrn. Legationsrat \textsc{Stieler} mitgeteilt, der sie bei seinen Karten anwenden wird. Gewiss sieht jeder wie ich sehnlich dem Erscheinen spezieller Anwendungen jener Aufgabe auf die höhere Geodäsie entgegen, für die sie gewiss sehr fruchtbar ist. Sind nicht unter anderem in Art. 13 die Grundzüge einer sphäroidischen Trigonometrie enthalten?

Vor einigen Tagen erhielt ich von Hrn. v. \textsc{Lindenau} \textit{Supplement to the fourth}, \textit{fifth}, \textit{and sixth editions of the Encyclopaedia Britannica}, Vol. third.[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{Edinburgh, 1824.]}\endgroup] In dem Artikel »Differential calculus«[\begingroup\GaussNewcommand{\thefootnote}{†)}\footnotemark\GaussNewcommand{\thefootnote}{[†)}\footnotetext{a. a. O. S. 568—572.]}\endgroup] finde ich manches Sonderbare, unter anderem viele Bezeichnungen, die ich früher nirgends gesehen habe; ferner behauptet der Verf., dass die Differentialrechnung noch sehr unvollkommen
\clearpage\SourceLeaf{12}\HistoricalHead{5}{R}{HANSEN AN GAUSS.}
\noindent sei, dass man nicht jede Funktion differenzieren könne. Letztere Behauptung scheint er besonders auf Folgendes zu stützen. Er sagt [S. 569]

Es sei]
\[
\begin{aligned}
x^1a&=x+a\\
x^2a&=x\times a\\
&=x+\{x+\{\cdots&&\qquad\qquad\text{bis zu }(a)\text{ Gliedern}\\
x^3a&=x^a\\
&=x\times\{x\times\{\cdots&&\qquad\qquad\text{bis zu }(a)\text{ Gliedern}\\
x^4a&=x^{x^{x^{\cdot^{\cdot^{\cdot}}}}}&&\qquad\qquad\text{bis zu }(a)\text{ Gliedern}
\end{aligned}
\]

Dann allgemein
\[
x^{n+1}a=x^n\{x^n\{\cdots\qquad\qquad\text{bis zu }(a)\text{ Gliedern}
\]
\noindent Dann sagt er auf dem folgenden Blatt [S. 571] unter anderem: »Der geschickteste Analytiker möge . . . versuchen, \((x+h)^na\) in Analogie zu Sir \textsc{Isaac Newton}s Entwicklung von \((x+h)^3a\) zu entwickeln; oder er suche nach dem Differential von
\[
a^4x=a^{a^{a^{\cdot^{\cdot^{\cdot}}}}}\qquad\qquad\text{bis zu }(x)\text{ Gliedern,}
\]
\noindent und er wird gezwungen sein, die großen Unvollkommenheiten des Instruments zuzugeben.«

Ich wäre sehr geneigt, dies Unsinn zu nennen, denn der obige allgemeine Ausdruck für \(x^{n+1}a\) passt nicht zu den beigefügten speziellen. Es ist nicht angegeben, wie viele »Glieder« \(x^n\) enthalten soll, aber der Analogie nach kann es doch nur entweder 1 oder 0 Glieder enthalten; Letzteres würde die Funktion auf null reduzieren, also muss es wohl 1 »Glied« enthalten. Hieraus folgt:
\[
x^{\underline{n}}=x^{\underline{n-1}}=x^{n-2}=\text{etc. bis }=x\ \text{ oder }\ =x+1
\]
\noindent je nachdem man bei \(x^{\underline{2}}\) oder \(x^{\underline{1}}\) aufhört. Also
\[
x^{\underline{n+1}}a=x^a\ \text{ oder }\ =(x+1)^a
\]
\noindent und ebenso \(x^{\underline{n}}a\), ferner \((x+h)^na=(x+h)^a\) oder \(=(x+h\) . . . . . . . .[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{An dieser Stelle ist der Brief beschädigt.]}\endgroup] mit dessen Entwicklung man fertig werden kann.
\clearpage\SourceLeaf{13}\HistoricalHead{6}{L}{VERSCHIEDENES.}
Außer einigen Kometenbeobachtungen habe ich bis jetzt nichts Wesentl[iches\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{An dieser Stelle ist der Brief beschädigt.]}\endgroup] beobachten können, da der Meridiankreis noch nicht eingetroffen ist. Ich würde mir die Freiheit nehmen, Ihnen diese Beobachtungen zu übersenden, aber ich hoffe, sie werden bald in den Astr. Nachr. erscheinen.

\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
Entschuldigen Sie gütigst diesen langen Brief.

Indem ich um Ihr weiteres Wohlwollen bitte, verbleibe ich mit der größten Hochachtung
\begin{flushright}Ihr ergebenster\\ C. A. \textsc{Hansen}.\end{flushright}
\indent Sternwarte Seeberg 1825 Nov. 27.

\bigskip
\begin{center}\textsc{Gauss} an \textsc{Hansen}.\end{center}
\begin{flushright}Göttingen, 11. Dezember 1825.\end{flushright}
\begin{center}Hochgeschätzter Herr Direktor!\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
Ihr gütiger Brief hat mir umso mehr Vergnügen bereitet, je seltener jetzt in Deutschland warmes Interesse an Mathematik ist. So erfreulich die gegenwärtige hohe Blüte der astronomischen Wissenschaften ist, so scheint doch die praktische Tendenz fast zu ausschließlich vorzuherrschen\SourceUncertain{,}{.} und die meisten sehen die abstrakte Mathematik höchstens als Magd der Astronomie an, die nur deswegen zu tolerieren ist.

Sie haben ganz recht, dass bei allen Kartenprojektionen die Ähnlichkeit der kleinsten Teile die \textls[120]{wesentlichste} Bedingung ist, die man nur in ganz speziellen Fällen und bei ganz speziellen Bedürfnissen hintansetzen darf. Es wäre wohl zweckmäßig, den Darstellungen, die jener Bedingung Genüge leisten, einen eigenen Namen zu geben. Indessen ist sie, allgemein betrachtet, doch nur eine Unterabteilung des allgemeinen Begriffs der Darstellung einer Fläche auf der anderen, die in der Tat \textls[120]{gar nichts weiter} enthält, als dass jedem Punkt der einen nach irgendeinem stetigen \textls[120]{Gesetz} ein Punkt der anderen entsprechen soll. Es mag zunächst etwas Abstraktion kosten, sich zu diesem
\clearpage\SourceLeaf{14}\HistoricalHead{7}{R}{GAUSS AN HANSEN.}
\noindent allgemeinen Begriff zu erheben; dann fühlt man sich aber auch wirklich auf einem höheren Standpunkt, wo alles in vergrößerter Klarheit erscheint. Es soll also \(T\) eine beliebige Funktion von \(t\) und \(u\) und \(U\) eine andere, gleichfalls beliebige Funktion von \(t\) und \(u\) bedeuten, wobei \(t\), \(u\) die bestimmenden veränderlichen Größen auf der einen Fläche, \(T\), \(U\) die auf der anderen sind; auf welche Art \(t\), \(u\) jedes Paar \SourceUncertain{seiner}{seine'} Punkte bestimmt, ist gleichfalls willkürlich. Die einzige Bedingung ist, dass reellen Werten von \(t\), \(u\) reelle von \(T\), \(U\) entsprechen\SourceUncertain{,}{.} obwohl dies auch nicht einmal im ganzen Umfang der Fall zu sein braucht, wobei dann aber freilich nur ein \textls[120]{Teil} der einen Fläche einer Darstellung auf der anderen fähig ist. Dass der Fall eintreten kann, dass die eine Fläche oder ein Teil derselben wiederholte Darstellungen auf der anderen erhält, ist von selbst einleuchtend, und viele gängige Projektionen, wie z. B. die von \textsc{Mercator}, liefern dafür Beispiele.

Man kann leicht zeigen, dass, wie allgemein dieser Begriff auch sei, doch allemal jeder unendlich kleine Teil (mit Ausnahme der Stellen an singulären Punkten der Linien) wahrhaft perspektivisch dargestellt wird, entweder \textls[120]{mit} völliger Ähnlichkeit, so wie bei perspektivischer Darstellung auf paralleler Tafel, oder mit halber Ähnlichkeit, indem in einer Richtung eine Verkürzung stattfindet.

Was die von Ihnen herangezogene Stelle der \textit{Encyclopaedia Britannica} betrifft, so habe ich sie zwar nicht selbst nachsehen können, aber es scheint mir doch nach dem, was Sie anführen, dass Sie dem Verfasser (vielleicht \textsc{Babbage}?[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{A. a. O. S. 569 wird der \textit{Essay towards the Calculus of Functions}, Phil. Transact. 1815, 1816, von \textsc{Charles Babbage} erwähnt.]}\endgroup]) Unrecht tun. Er hat die Idee der Abhängigkeit von zwei Größen, die in \(x+a\), \(xa\), \(x^a\) vorliegt, verallgemeinern wollen, aber nicht bemerkt, dass beim Fortschreiten zu einer neuen Ordnung eigentlich eine Willkür stattfindet, da man \(x^{x^x}\) auf zweifache Art, nämlich
\[
(x^x)^x\quad\text{oder}\quad x^{(x^x)}
\]
\noindent lesen könnte; vermutlich haben Sie es auf die erste Art getan, der Verf[asser] aber ohne Zweifel, schon nach der Art, wie er die Klammern schreibt, auf die zweite. Seine allgemeine Formel ist aber etwas verworren, gewissermaßen unrichtig ausgedrückt, sie sollte lauten
\clearpage\SourceLeaf{15}\HistoricalHead{8}{L}{VARIA.}
\[
x^{\underline{n+1}}a=x^{\underline{n}}(x^{\underline{n}}(x^{\underline{n}}\ldots \SourceUncertain{x^{n}}{x^{\underline{n}}}(a-1))\ldots),
\]
\noindent so dass \(x^{n}\)\ \ \(a\)-mal geschrieben gedacht wird.

Klarer wäre der Ausdruck:
\[
f(x,\ n,\ a)=f(x,\ n-1,\ f(x,\ n,\ a-1)),
\]
\noindent so dass also aus der Natur der Funktion für die Größe (Ordnungszahl) \(n-1\) die Natur für die folgende \(n\) abgeleitet werden soll. Offenbar hat dies aber nur einen \textls[120]{Sinn}, wenn \(n\) eine ganze Zahl ist, und kann nur dann eine Bestimmung der Funktion für \textls[120]{ganze} Werte von \(a\) geben, wenn ein Anfangswert vorgeschrieben ist. Aber hier gibt es nicht einmal ein allgemeines Prinzip: Der Verfasser scheint \textls[120]{stillschweigend} vorauszusetzen, dass \(f(x,\ n,\ 1)=x\) werden soll (bei seinem \(n=4\)), allein dies trifft nur bei \(n=2\) und \(n=3\) zu, aber nicht bei \(n=1\). Aufrichtig gesagt, glaube ich nicht, dass dies[e] Nebel-Spekulation zu etwas führt; sonst wäre es wohl nicht schwer, seine erste Aufgabe \((x+h)^{\SourceUncertain{n}{\underline{n}}}a\) in der Form, deren sie fähig ist, aufzulösen, während die andere, bei der in \(a^{\underline{4}}x\) die Werte für nicht ganze \(x\) eigentlich durch die Bedingung nicht bestimmt werden, keiner bestimmten Auflösung zugänglich ist.

Ich habe mich in diesem Herbst sehr viel mit der allgemeinen Betrachtung der krummen Flächen beschäftigt, was in ein unabsehbares Feld führt. Es hängt aber als höheres Prinzip eng mit meiner Theorie der höheren Geodäsie zusammen, und so wird es damit nicht ganz so schnell gehen, zumal da meine Arbeiten durch andere unangenehme Geschäfte sehr gestört werden, die dann wieder umso abspannender und ermüdender wirken, je mehr das heterogene Abspringen die Wiederanknüpfung der Ideenfäden erschwert. Jene Untersuchungen greifen tief in vieles andere ein, ich möchte sogar sagen, in die Metaphysik der Raumlehre, und nur mit Mühe kann ich mich von solchen daraus entspringenden Folgen, wie z. B. die wahre Metaphysik der negativen und imaginären Größen ist, losreißen. Der wahre Sinn der \(\sqrt{-1}\) steht mir dabei mit großer Lebendigkeit vor der Seele, aber es wird sehr schwer sein, ihn in Worte zu fassen, die immer nur ein vages, in der Luft schwebendes Bild geben können.

Ich schließe mit der Versicherung, dass jede Mitteilung über Ihre astronomischen Arbeiten mir immer willkommen sein wird; die Astron[omischen] Nachrichten kommen nicht in regelmäßigen Abständen, und ich erfahre daher
\clearpage\SourceLeaf{16}\HistoricalHead{9}{R}{GAUSS AN HANSEN.}\HistoricalFoot{XII.}{2}
\noindent sonst manches erst viel später. Den Kometen, d. h. den letzten, habe ich am 4. 6. Okt. im Meridian beobachtet.\ .\ .\ .\ .\ .\ .

\begin{flushright}Hochachtungsvoll\hspace*{9em}\\
und\hspace*{7.5em}\\
ergebenst\hspace*{3em}\end{flushright}
\noindent\hspace*{3em}Göttingen, den 11. Dezember 1825.\hfill C. F. \textsc{Gauss}.\par

\bigskip
\begingroup\small
\begin{center}BEMERKUNGEN.\end{center}
Von C. A. \textsc{Hansen} sind insgesamt sechsundzwanzig Briefe an \textsc{Gauss} im Gaussarchiv \SourceUncertain{(}{( or no parenthesis}Kapsel 98) vorhanden, der vorstehend abgedruckte Brief von \textsc{Gauss} an \textsc{Hansen} befindet sich ebenfalls im Gaussarchiv \SourceUncertain{(}{( or no parenthesis}Kapsel 118\SourceUncertain{)}{) or no parenthesis}.

Die von \textsc{Hansen} berührte Stelle der \textit{Encyclop. Britannica}, zu der \textsc{Gauss} in seinem Antwortschreiben auch einige Bemerkungen macht, bezieht sich auf die sogenannten \SourceUncertain{höheren}{höheren / hoheren} Rechenstufen, denen man auch sonst in der Literatur mehrfach begegnet. Wir begnügen uns mit der Angabe der folgenden einschlägigen Abhandlungen

\noindent\hangindent=4em\hangafter=1 L. \textsc{Euler}, \textit{De formulis exponentialibus replicatis}, Acta Acad. Sc. Petrop. 1777: I (1778), S. 38---60. Nr. 489 des Eneströmschen Verzeichnisses.\par

\noindent\hangindent=4em\hangafter=1 G. \textsc{Eisenstein}, \textit{Entwicklung von} \(\alpha^{\SourceUncertain{\alpha}{\alpha / a}^{\alpha^{\cdot^{\cdot^{\cdot}}}}}\). \textsc{Crelle}s Journal für Mathem. 28 (1844\SourceUncertain{),}{), / , / )} S. 49---52.\par

\noindent\hangindent=4em\hangafter=1 F. \textsc{Woepcke}, \textit{Note sur l'expression} \(\SourceUncertain{((}{(( / (}a^{a}\SourceUncertain{)}{) / /}^{a})^{\cdot^{\cdot^{\cdot^{a}}}}\) \textit{et les fonctions inverses correspondantes.} \textsc{Crelle}s Journal für Mathem. 42 (1852), S. 83---90.\par

In Bezug auf die »Metaphysik der Raumlehre« und die »wahre Metaphysik der negativen und imaginären Größen«, die \textsc{Gauss} am Schluss seines Briefes erwähnt, vgl. die Notiz 13 weiter unten und die zugehörigen Bemerkungen.

\begin{flushright}\textsc{Schlesinger}.\end{flushright}
\endgroup
\clearpage\endgroup

%% ---- begin parts/varia_02_aufgabe_017_018a.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{17}\NoSourceHead
\pdfbookmark[0]{2. Aufgabe.}{de-div-varia_02_aufgabe_017_018a-0}\hypertarget{de-div-varia_02_aufgabe_017_018a-0}{}\zlabel{de-div-varia_02_aufgabe_017_018a-0}\begin{center}\textbf{2.\ \ Aufgabe.}\end{center}
\begin{center}{\small [Einzelner Zettel.]}\end{center}

In der Illustrierten Zeitung findet sich eine Aufgabe, bei der drei unbekannte Größen \(x\), \(y\), \(z\) (Buchstabenzahlen des Wortes Don\SourceUncertain{)}{,} vier Gleichungen Genüge leisten sollen

\medskip
\noindent\begin{minipage}[t]{.3\textwidth}\vspace{0pt}
\(\begin{array}{@{}l@{\quad}r@{\;=\;}l}
(1) & xy-z & 43\\
(2) & xz-y & 38\\
(3) & yz-x & 178\\
(4) & xyz & 728
\end{array}\)
\end{minipage}\hspace{.5em}\vrule\hspace{1em}\begin{minipage}[t]{.62\textwidth}\vspace{0pt}
\hspace*{\parindent}Jede der drei Gleichungen (1), (2), (3) mit (4) verbunden ergibt eine quadratische Gleichung für \(z\), \(y\), \(x\), woraus \(x=4\), \(y=14\), \(z=13\).
\end{minipage}
\medskip

Allerdings ist offenbar nur nötig\SourceUncertain{,}{.} von den Gleichungen (1), (2), (3) zwei zu benutzen, z. B. (2), (3), woraus \(x\) und \(y\) bestimmt werden, wobei \(z\) dann aus (4) von selbst folgt. Schwieriger ist die Auflösung, wenn (4) unbenutzt bleiben soll. Es wird dann
\[
z=xy-43
\]
\noindent also
\[
xxy-43x-y=38
\]
\[
xyy-x-43y=178
\]
\[
y=\frac{43x+38}{xx-1}
\]
\[
x\left(\frac{43x+38}{xx-1}\right)^2-\frac{43\,(43x+\SourceUncertain{3}{8}8)}{xx-1}-x-178=0
\]
\noindent oder entwickelt
\[
x^5+178x^4-2x^3-1990xx-3292x-1456=0.
\]
\noindent Diese Gleichung hat zwei rationale Wurzeln \(x=4\) und \(x=-2\). Die drei anderen Wurzeln sind enthalten in der Gleichung
\[
x^3+180xx+366x+182=0.
\]
\clearpage\SourceLeaf{18}\HistoricalHead{11}{R}{AUFGABE. GAUSS AN SCHUMACHER.}\HistoricalFoot{}{2*}
\noindent Schreibt man \(x=p-1\SourceUncertain{,}{.}\) so wird sie \(p^3+177pp+9p-5=0\), deren Wurzeln
\begin{align*}
p&=+0{,}14451126\\
p&=-0{,}19553345\\
p&=-176{,}94898,
\end{align*}
\noindent also
\begin{align*}
x&=-0{,}8554887\\
x&=-1{,}1955330\\
x&=-177{,}9489782.
\end{align*}
\noindent Als Buchstabenzahl ist bloß die Wurzel \(x=4\) zulässig, woraus \(y=14\), \(z=13\) von selbst folgen.
\begin{flushright}1852 Sept. 22.\end{flushright}

\bigskip
\begin{center}{\small BEMERKUNG.}\end{center}
{\small Gauss hat wahrscheinlich darum \(x=p-1\) gesetzt, weil dann in der neuen Gleichung eine Wurzel leicht und scharf abgeschätzt werden kann. Diese Wurzel liegt nämlich in der Nähe von \(-177\), und zwar muss die Abweichung von 177 so groß sein, dass ihr 177-Faches die Zahl 9 um den 177. Teil von 5 übertrifft. Man hat also:
\[
5:177=0{,}028,\quad 9{,}028:177=0{,}051;\quad p=-(177-0{,}051)=-176{,}949.
\]
\noindent Durch Anwendung des sogenannten Hornerschemas erhält man hieraus
\[
p=-176{,}9489782\ \text{und}\ x=-177{,}9489782.
\]
\noindent Der letztere Wert stimmt vollständig mit dem von \textsc{Gauss} an dritter Stelle angegebenen überein. Der zweite Wert für \(p\) lautet nicht, wie bei \textsc{Gauss}, \(-0{,}19553345\), sondern \(-0{,}19553307\), damit würde auch der von \textsc{Gauss} gegebene entsprechende Wert von \(x\) besser übereinstimmen.\par}
\begin{flushright}{\small\textsc{Maennchen}.}\end{flushright}

\bigskip\bigskip
\clearpage\endgroup

%% ---- begin parts/varia_03_summen_wuerfel_018b_019.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{de-native-18b}{}\HistoricalHead{11}{R}{AUFGABE. GAUSS AN SCHUMACHER.}
\pdfbookmark[0]{3. Beziehungen zwischen den Summen der Zahlen und ihrer Würfel.}{de-div-varia_03_summen_wuerfel_018b_019-0}\hypertarget{de-div-varia_03_summen_wuerfel_018b_019-0}{}\zlabel{de-div-varia_03_summen_wuerfel_018b_019-0}\begin{center}{\large\bfseries 3. Beziehungen zwischen den Summen der Zahlen und ihrer Würfel.}\end{center}
\begin{center}[1.]\end{center}
\begin{center}\rule{.7\linewidth}{.4pt}\\{\small Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} IV, Altona 1862, S. 310.}\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\end{center}
\begin{flushright}Göttingen, 26. September 1844.\end{flushright}
\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ . Ich glaube nicht, dass sich die Relation zwischen den Summen der Zahlen u[nd] Würfel einfacher beweisen lässt als auf folgende Art.
\clearpage\SourceLeaf{19}\HistoricalHead{12}{L}{VARIA.}
Zur Abkürzung setze ich \(1+2+3+\cdots+x=\Sigma x\).

Man hat identisch
\[
a^3=a\left\{\begin{array}{l}1+2+3+4+\cdots+(a-1)+a\\+(a-1)+(a-2)+(a-3)+(a-4)+\cdots+1\end{array}\right\}
\]
\[
=a\{2\Sigma(a-1)+a\}=[\Sigma(a-1)+a]^2-[\Sigma(a-1)]^2=\SourceUncertain{(\Sigma a)^2}{(\Sigma a^2}-[\Sigma(a-1)]^2
\]
\noindent oder so geschrieben
\[
(\Sigma a)^2=\SourceUncertain{\Sigma(a-1)^2}{(\Sigma(a-1))^2}+a^3.
\]
\noindent Setzt man nun statt \(a\) der Reihe nach \(a-1\), \(a-2\), \(a-3\) usw. bis 1 und addiert, so hat man unmittelbar, weil \(\Sigma 0=0\),
\[
(\Sigma a)^2=a^3+(a-1)^3+(a-2)^3+\cdots+8+1.
\]
\noindent Diese an sich zierliche Relation steht nur isoliert, wie Sie selbst schon bemerkt haben. . . . . . . . .

\bigskip
\begin{center}[2.]\end{center}
\begin{center}\rule{0.7\textwidth}{0.4pt}\\[2pt]{\small Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} V, Altona 1863, S. 299.}\\[-2pt]\rule{0.7\textwidth}{0.4pt}\end{center}
\begin{center}\textsc{Schumacher} an \textsc{Gauss}.\end{center}
\begin{flushright}Altona, 12. April 1847.\end{flushright}
\{. . . . \textsc{Jacobi} bemerkt sonst in diesem Brief in Bezug auf die Summen der Potenzen der natürlichen Zahlen, dass freilich die Relation \((\Sigma x^1)^2=\Sigma x^3\) isoliert stehe, dass aber die Summen von zwei und mehreren dieser Reihen, mit bestimmten Koeffizienten multipliziert, gleich einer Potenz einer einzelnen sein können, z. B.
\[
\tfrac{1}{2}(\Sigma x^7+\Sigma x^5)=(\Sigma x^3)^2=(\Sigma x^1)^4.
\]
\noindent Dass \((\Sigma x^1)^2=\Sigma x^3\), sagt \textsc{Jacobi}, stehe schon in \textsc{Luca di Borgos} \textit{Summa Arithmetica}[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{Luca Paciuolo} (nach seinem Geburtsort auch \textsc{Luca di Borgo Sancti Sepulchri} genannt), \textit{Summa de Arithmetica, Geometria, Proporzioni e Proporzionalità,} Venet. 1494 (neuer Abdruck ebenda 1523), fol. 44 recto.]}\endgroup] . . . . . .\}
\begin{center}\rule{2.5em}{0.4pt}\end{center}
\clearpage\endgroup

%% ---- begin parts/varia_04_euler_quadrate_020_025.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{20}\NoSourceHead
\pdfbookmark[0]{4. Eulersche (magische) Quadrate.}{de-div-varia_04_euler_quadrate_020_025-0}\hypertarget{de-div-varia_04_euler_quadrate_020_025-0}{}\zlabel{de-div-varia_04_euler_quadrate_020_025-0}\begin{center}{\large\textbf{4.\ \ Eulersche (magische) Quadrate.}}\end{center}

\begin{center}{\footnotesize [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} IV, Altona 1862, S\SourceUncertain{.}{no point} 61--65, 80\SourceUncertain{--}{no dash} 81.]}\end{center}

\begin{center}[1.]\end{center}
\begin{center}\textsc{Schumacher} an \textsc{Gauss}.\quad 12. März 1842\end{center}

\{Ich sende Ihnen, mein teuerster Freund, ein paar Kleinigkeiten von \textsc{Clausen}.

1\ \ .\ \ .\ \ .\ \ .

2\ \ .\ \ .\ \ .\ \ .

3\ \ Ist eine Art magisches Quadrat.\ \ Man schreibt auf \(n\) Zettel \(A\) und bei \(A\) die natürlichen Zahlen von 1 bis \(n\), ebenso auf \(n\) Zettel \(B\) und die natürlichen Zahlen von 1 bis \(n\), und so fort, bis man \(n\) Buchstaben hat.\ \ Aus diesen \(nn\) Zetteln soll ein Quadrat gelegt werden, mit der Bedingung, dass sowohl in jeder horizontalen als auch vertikalen Reihe \textls[120]{alle} Buchstaben und alle Zahlen vorkommen.\ \ Für \(n=2\) ist dies unmöglich\SourceUncertain{.}{,} für \(n=3\) leicht, und ich glaubte früher von Ihnen verstanden zu haben, dass es auch für \(n=4\) unmöglich sei, muss mich aber geirrt haben, da \textsc{Clausen} mir beifolgende Auf-

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm]
\draw[line width=1.6pt] (-0.6,-0.6) rectangle (4.6,4.6);
\draw[line width=0.8pt] (0,0) rectangle (4,4);
\foreach \i in {1,2,3}{\draw[line width=0.8pt] (\i,0) -- (\i,4); \draw[line width=0.8pt] (0,\i) -- (4,\i);}
\node at (0.5,3.5) {\sffamily A{\small 4}};
\node at (1.5,3.5) {\sffamily B{\small 1}};
\node at (2.5,3.5) {\sffamily C{\small 2}};
\node at (3.5,3.5) {\sffamily D{\small 3}};
\node at (0.5,2.5) {\sffamily C{\small 1}};
\node at (1.5,2.5) {\sffamily D{\small 4}};
\node at (2.5,2.5) {\sffamily A{\small 3}};
\node at (3.5,2.5) {\sffamily B{\small 2}};
\node at (0.5,1.5) {\sffamily D{\small 2}};
\node at (1.5,1.5) {\sffamily C{\small 3}};
\node at (2.5,1.5) {\sffamily B{\small 4}};
\node at (3.5,1.5) {\sffamily A{\small 1}};
\node at (0.5,0.5) {\sffamily B{\small 3}};
\node at (1.5,0.5) {\sffamily A{\small 2}};
\node at (2.5,0.5) {\sffamily D{\small 1}};
\node at (3.5,0.5) {\sffamily C{\small 4}};
\end{tikzpicture}

{\small\textbf{Figur 1.}}
\end{center}
\clearpage\SourceLeaf{21}\HistoricalHead{14}{L}{VARIA.}
\noindent lösung brachte. Darf ich fragen, wenn Ihnen die Untersuchung sonst keine Mühe macht, für welche Werte von \(n\) (das nur eine ganze Zahl sein kann) es unmöglich ist?

\bigskip\Needspace{13\baselineskip}
\begin{center}[2.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 2. April 1842.\end{center}
Von den verschiedenen \textsc{Clausen}’schen Sachen, die Sie, mein teuerster Freund, in einem Ihrer letzten Briefe mitgeteilt haben, habe ich nur der dritten einige Minuten widmen können. Dass ich jemals behauptet haben sollte, die fragliche Aufgabe werde für \(n=4\) unmöglich, kann ich schlechterdings nicht glauben, da man sogar auf den ersten Blick erkannt hat, dass Hr. \textsc{Clausen} die Bedingungen sogar noch zu eng gestellt hat. Man muss nämlich noch diejenige hinzufügen, dass auch in den beiden Diagonalen alle \(ABCD\) und alle 1234 vorkommen sollen, was in dem von Ihnen mitgeteilten Diagramm nicht zutrifft, aber sehr leicht zu erreichen ist. Z. B. (die erste Zeile nach \textsc{Clausen} beibehaltend)

\begin{center}
\begin{tikzpicture}[x=1.1cm,y=1.1cm]
\draw[line width=1.6pt] (-0.42,-0.43) rectangle (4.42,4.40);
\draw[line width=0.7pt] (0,0) grid[step=1] (4,4);
\node at (0.5,3.5) {\textsf{A4}};
\node at (1.5,3.5) {\textsf{B1}};
\node at (2.5,3.5) {\textsf{C2}};
\node at (3.5,3.5) {\textsf{D3}};
\node at (0.5,2.5) {\textsf{C3}};
\node at (1.5,2.5) {\textsf{D2}};
\node at (2.5,2.5) {\textsf{A1}};
\node at (3.5,2.5) {\textsf{B4}};
\node at (0.5,1.5) {\textsf{D1}};
\node at (1.5,1.5) {\textsf{C4}};
\node at (2.5,1.5) {\textsf{B3}};
\node at (3.5,1.5) {\textsf{A2}};
\node at (0.5,0.5) {\textsf{B2}};
\node at (1.5,0.5) {\textsf{A3}};
\node at (2.5,0.5) {\textsf{D4}};
\node at (3.5,0.5) {\textsf{C1}};
\end{tikzpicture}

\smallskip{\small\textbf{Figur} 2.}
\end{center}

Aus jeder gegebenen Auflösung kann man unmittelbar 575 andere erhalten, indem man die Elemente \(ABCD\) auf beliebige Art vertauschen kann, u[nd] daneben wieder auf beliebige Art die Elemente 1, 2, 3, 4. Dann können Sie auch jede Seite zur oberen machen und auch jede Auflösung im Spiegel eine andere ergeben lassen. Das eigentlich Interessante der Aufgabe besteht darin, dass jede Auflösung ein wirkliches magisches Quadrat ergibt, indem Sie
\clearpage\SourceLeaf{22}\HistoricalHead{15}{R}{EULERSCHE (MAGISCHE) QUADRATE.}
\noindent \(A=0\), \(B=4\), \(C=8\), \(D=12\)[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{Gauss} schrieb zuerst »\(D=4\)« und korrigierte dann die 4 in 16; in der Handschrift steht neben dieser Zahl, wahrscheinlich von \textsc{Schumacher}s Hand, »(12?)«, was in der Tat dem nachfolgenden Schema entspricht.]}\endgroup] (für \(n=4\)) setzen und die beiden zusammenstehenden Elemente addieren, wodurch also obiges Diagr[amm] ergibt
\begin{center}
\begin{tabular}{@{}r@{\quad}r@{\quad}r@{\quad}r@{}}
4. & 5. & 10. & 15\\
11. & 14. & 1. & 8\\
13. & 12. & 7. & 2\\
6. & 3. & 16. & 9.
\end{tabular}
\end{center}
Ob aber auch das Umgekehrte allgemein gilt, nämlich dass es keine anderen magischen Quadrate gibt als die, die aus dieser Quelle abgeleitet werden können, ist wohl etwas schwerer zu entscheiden. Wenn ich nicht irre, findet sich in dem von \textsc{Mollweide} besorgten Band von \textsc{Klügel}s mathem. Wörterbuch\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{G. S. \textsc{Klügel}, \textit{Mathematisches Worterbuch,} 1. Abteilung, 4. Teil, 1823, S. 13--46, Artikel »Quadrat, magisches«.]}\endgroup{} ein langer Artikel über magische Quadrate u[nd] auch eine besondere Dissertation von \textsc{Mollweide}\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{C. B. \textsc{Mollweide}, \textit{De quadratis magicis commentatio,} Lipsiae 1816.]}\endgroup{} über diesen Gegenstand. Mir fehlt es an Zeit, darüber jetzt Nachforschungen anzustellen.

\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .

\bigskip\Needspace{13\baselineskip}
\begin{center}[3.]\end{center}
\begin{center}\textsc{Schumacher} an \textsc{Gauss}.\quad Altona, 5. April 1842.\end{center}
\noindent (.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent Vielen Dank für Ihre Belehrungen über die Quadrate mit doppelten Elementen. Eine Frau v. \textsc{Rosenkranz} in Kopenhagen beschäftigte sich damit, und ich meine, dass Sie 1826 bei meiner Durchreise durch Göttingen mir Fälle genannt hätten, bei denen das Problem unmöglich sei, namentlich meinte ich dies für \(n=4\), \textls[120]{aber ich kann mich sehr gut irren}. Ist \(n=2\) denn der einzige unmögliche Fall?

\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .)
\clearpage\SourceLeaf{23}\HistoricalHead{16}{L}{VARIA.}
\bigskip\Needspace{13\baselineskip}
\begin{center}[4.]\end{center}
\begin{center}\textsc{Schumacher} an \textsc{Gauss}.\quad Altona, 10. August 1842.\end{center}
\indent\{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\textsc{Clausen} ist noch hier und wird erst in 14 Tagen abreisen. Er hat unterdessen über die magischen Quadrate mit doppelten Charakteren gearbeitet, an die Sie sich wohl aus unserer Korrespondenz vor etwa einem halben Jahr erinnern (z. B. aus 9 kleinen, mit \(a\)\,1, \(a\)\,2, \(a\)\,3, \(b\)\,1, \(b\)\,2, \(b\)\,3, \(c\)\,1\SourceUncertain{,}{.} \(c\)\,2, \(c\)\,3 bezeichneten Quadraten ein Quadrat zusammensetzen, in dem jede Horizontal- und Vertikalreihe alle Buchstaben und alle Zahlen, aber keinen Charakter mehr als einmal enthält), und kann beweisen, dass dies für 6 (6 Buchstaben und 6 Zahlen) \textls[120]{unmöglich} ist, ebenso wie für 2. Er bringt für 6 alle möglichen Fälle auf 17 Grundformen, deren Diskussion die Unmöglichkeit ergibt. Sie haben mir früher auch eine Zahl genannt, bei der es nicht möglich war (obgleich Sie sich an die Sache nicht mehr erinnern\SourceUncertain{)}{}, dies wird auch 6 und nicht 4, wie ich irrtümlich glaubte, gewesen sein. Ich meine, es war 1817 bei meiner Durchreise nach München. \textsc{Clausen} \textls[120]{vermutet}, dass es für jede Zahl von der Form \(4\,n+2\) unmöglich sei, kann es aber noch nicht beweisen und glaubt auch nicht, dass ihm der Beweis überhaupt gelingen wird, da nach seiner Meinung die Auflösung dieser Aufgabe mit der Theorie der Kombinationen und deren Anwendung auf die analytische \textls[120]{Auflösung der algebraischen Gleichungen} sehr eng zusammenhängt. Der Beweis der vermuteten Unmöglichkeit für 10, so geführt, wie er ihn für 6 geführt hat, würde, wie er sagt, vielleicht für menschliche Kräfte undurchführbar sein.
\par\noindent.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\}

\bigskip\bigskip
\begin{center}BEMERKUNGEN.\end{center}
{\small Das hier in Rede stehende Problem ist bereits von \textsc{Leonhard Euler} näher untersucht und eingehend behandelt worden (»\textit{Recherches sur une nouvelle espèce de quarrés magiques}« [1779]. Verhandelingen uitgegeven door het Genootschap der Wetenschappen te Vlissingen IX, 1782, p. 85--239 \(=\) \textsc{Leonh. Euleri} \textit{Comment. arithm. coll.} Bd. II, 1849, p. 302--361 \(=\) \textsc{Leonhardi Euleri} \textit{Opera omnia}, Series I, Vol. VII, 1923, p. 291--392). Es erscheint dort in einer Fassung, nach der es heute zumeist als das »Problem der \(n^2\) Offiziere« bezeichnet wird. In dieser Fassung und unter Beschränkung auf den von \textsc{Gauss} hier besonders betrachteten Fall \(n=4\) würde es so lauten: »16 Offiziere gehören 4 verschiedenen Regimentern und 4 verschiedenen Chargen an, und zwar in der Weise, dass jedes Regiment durch jede der 4 Chargen\par}
\clearpage\SourceLeaf{24}\HistoricalHead{17}{R}{BEMERKUNGEN.}\HistoricalFoot{XII.}{3}
\noindent einmal vertreten ist. Die 16 Offiziere sollen nun in die 4\(\cdot\)4 Felder eines Quadrats so eingeordnet werden, dass jede »Zeile« (Horizontalreihe) und ebenso jede »Spalte« (Vertikalreihe) des Quadrats jedes Regiment und ebenso jede Charge aufweist.«

Der Sonderfall \(n=4\) zumal legt es nahe, der Aufgabe auch folgende Einkleidung zu geben: »Die Asse, Könige, Damen und Buben eines Kartenspiels sollen so in die 4\(\cdot\)4 Felder eines Quadrats eingeordnet werden, dass jede der 4 Zeilen und ebenso jede der 4 Spalten des Quadrats ein Ass, einen König, eine Dame, einen Buben und überdies auch jede der vier »Farben« des Kartenspiels aufweist.«

In derselben Fassung wie \textsc{Euler} untersuchte nun \textsc{Th. Clausen} das Problem, ohne dass jedoch über seine Ergebnisse mehr bekannt geworden wäre als das, was \textsc{Schumacher} in diesen Briefen an \textsc{Gauss} mitgeteilt hat.

Die Forderung des Problems, die bei \textsc{Euler} und \textsc{Clausen}, wie gesagt, für alle »\textls[120]{Zeilen}« und »\textls[120]{Spalten}« des Quadrats gestellt wird, dehnt \textsc{Gauss} hier nun, insbesondere für seinen Fall \(n=4\), auch auf die \textls[120]{beiden Diagonalen} aus. Ein Anlass zu dieser weiteren Erschwerung bestand für \textsc{Euler} umso weniger, als sich der Fall \(n=6\), von dem er ausging, \textls[120]{schon} unter den \textls[120]{leichteren} Problembedingungen, also ohne das Diagonalenpostulat, als \textls[120]{unlösbar} erweist. Andererseits ist es \textsc{Euler} gewiss nicht entgangen, dass in besonderen Fällen Lösungen möglich sind, in denen auch die Diagonalen die sonst nur von den Zeilen und Spalten geforderten Eigenschaften besitzen; für \(n=4\) gibt \textsc{Euler} selbst die beiden einzigen wesentlich verschiedenen Anordnungen an, die für diesen Fall unter den \textsc{Gauss}schen Bedingungen existieren, darunter also auch die von \textsc{Gauss} hier gegebene Lösung.

Um einen einfachen Ausdruck zu haben, sollen die hier in Rede stehenden (aus Buchstaben und Zahlen zusammengesetzten) Quadrate -- ohne Rücksicht darauf, ob sie nur den \textsc{Euler}schen oder den weitergehenden \textsc{Gauss}schen Bedingungen genügen -- »\textsc{Euler}sche Quadrate« genannt werden, wie sie meist auch in der Literatur heißen.

Nach den hier wiedergegebenen brieflichen Äußerungen \textsc{Schumacher}s ist anzunehmen, dass die Unmöglichkeit »\textsc{Euler}scher Quadrate« im Falle \(n=6\) auch von \textsc{Gauss} einst bemerkt und im Gespräch erwähnt worden war. Eine solche Äußerung von \textsc{Gauss} glaubt \textsc{Schumacher} bei einer Durchreise durch Göttingen gehört zu haben, und zwar entweder im Jahre 1817 (über \textsc{Schumacher}s damalige Durchreise durch Göttingen s. den Briefw., Bd. I, S. \SourceUncertain{131}{13}) oder im Jahre 1826 (vgl. Briefw., Bd. II, S. 77--79).

Der Erste, der für diese Unlösbarkeit des Falles \(n=6\) einen \textls[120]{Beweis} fand, dürfte \textsc{Clausen} gewesen sein. Der Erste, der einen solchen Beweis \textls[120]{veröffentlichte}, war \textsc{G. Tarry} (»\textit{Les permutations carrées de base 6}«, Mém. de la Soc. Roy. des Sc. de Liège (3), II, 1900 \SourceUncertain{=}{--} Mathesis (2) X, Juillet 1900, Suppl. p. 23--30, und »\textit{Le problème des 36 officiers}«, Assoc. franç. pour l'avanc. des sc., XXIX, Congrès de Paris 1900, 1\textsuperscript{re} partie, p. 122--123; 2\textsuperscript{e} partie, 1901, p. 170--\SourceUncertain{263}{203}). Nach \textsc{Schumacher}s Angaben muss man übrigens annehmen, dass \textsc{Clausen}s Beweis im Wesentlichen dasselbe Verfahren befolgte wie der \textsc{Tarry}s (vgl. \textsc{W. Ahrens}, »\textit{Mathematische Unterhaltungen und Spiele}«, 2. Aufl., Bd. II, 1918, S. 62). Über weitere einschlägige Veröffentlichungen von \textsc{J. Petersen} und \textsc{Ed. Barbette} s. \textsc{Ahrens}, a. a. O.

Wenn \textsc{Clausen} für die von ihm vermutete Unlösbarkeit des Problems im Falle \textls[120]{jedes ungerad-geraden} \(n\) den Beweis von der Seite der Substitutionstheorie und der Algebra her erwartete, so war diese Erwartung in ihm vermutlich durch seine damalige Beschäftigung mit algebraischen Untersuchungen (s. den Briefw. \textsc{Gauss-Schumacher}, Bd. IV, S. 65) geweckt worden. Einen Beweisversuch für die Unlösbarkeit des Problems für jedes ungerad-gerade \(n\) veröffentlichte \textsc{P. Wernicke} (»\textit{Das Problem der 36 Offiziere}«, Jahresbericht d. Deutsch. Mathem.-Vereinig., XIX, 1910, S. 264--266), doch hat dieser der Kritik (\textsc{H. F. Mac Neish}, ebenda, XXX, 1921, S. 151--153) nicht standhalten können.

Erwähnt sei noch, dass die Darstellung, die \textsc{S. Günther} in der Abhandlung »\textit{Die magischen Quadrate bei \textsc{Gauss}}« (Zeitschr. f. Math. u. Phys., XXI, 1876, Hist.-litt. Abt., S. 61--64) von der Problemfassung
\clearpage\SourceLeaf{25}\HistoricalHead{18}{L}{VARIA.}
\noindent bei \textsc{Euler} und bei \textsc{Gauss} gibt, irrtümlich ist (s. darüber \textsc{Ahrens}, »\textit{Mathematische Unterhaltungen und Spiele}«, \textls[120]{erste} Aufl., 1901, S. 401/402).

Wenn \textsc{Gauss} schließlich im letzten Teil des Briefabschnitts das Verhältnis erörtert, in dem die von ihm hier betrachteten, also unsere »\textsc{Euler}schen Quadrate«, zu den eigentlichen »magischen« Zahlenquadraten stehen, so ist dazu Folgendes zu bemerken\SourceUncertain{:}{.} Offenbar hat \textsc{Gauss}, wie auch die Schlussworte \SourceUncertain{(}{}»Mir fehlt es an Zeit« .\ .\ .) zu bestätigen scheinen, dieser ganzen, im Brief ja nur flüchtig erörterten Frage der »\textsc{Euler}schen Quadrate« keine nennenswerte Beachtung geschenkt; bei näherer Prüfung hätte er sehr leicht solche »magischen« Quadrate gefunden, die aus jener »Quelle« der »\textsc{Euler}schen Quadrate« \textls[120]{nicht} herleitbar sind. Für den \textsc{Gauss}schen Spezialfall \(n = 4\) insbesondere ist das Verhältnis der Quadrate beider Kategorien zahlenmäßig das folgende\SourceUncertain{:}{.} Eigentlich »magische« Quadrate, d.\,h. Quadrate aus den Zahlen 1 bis 16, gibt es 880 wesentlich verschiedene; von diesen lassen sich \SourceUncertain{304}{301} aus jener »Quelle« der »\textsc{Euler}schen Quadrate« herleiten, während dies bei allen übrigen 576 nicht möglich ist \SourceUncertain{(}{}s. W. \textsc{Ahrens} in der Zeitschrift »Der Islam«, Bd. \SourceUncertain{14}{11}, 1924, S. 105\,f). Wenn \textsc{Gauss}, wie es nach \textsc{Schumachers} Zeugnis doch scheint, sich bereits Jahre zuvor über den Fall \(n \SourceUncertain{=}{} 6\) im angegebenen Sinne geäußert hatte, so war ja auch damit bereits implizit ausgesprochen, dass keineswegs alle »magischen« Quadrate aus »\textsc{Euler}schen« herleitbar sind; denn in diesem Falle gibt es, wie \textsc{Gauss} eben damals schon bemerkt hatte, »\textsc{Euler}sche Quadrate« ja überhaupt nicht, während »magische« für \(n = 6\) doch in großer Zahl existieren.

Wenn übrigens \textsc{Moritz Cantor} in einer auf dem Pariser \textit{Congrès d'histoire des Sciences} \SourceUncertain{(}{}1900) vorgelegten Abhandlung »\textit{Beiträge zur Lebensgeschichte von \textsc{Carl Friedrich Gauss}}« (S. 18/19) in Bezug auf den von \textsc{Gauss} (S. 15) erwähnten Artikel des \textsc{Klügel}schen \textit{Wörterbuchs} über magische Quadrate sagt, \textsc{Gauss} sei von \textsc{Klügel} für die Bearbeitung dieses wie anderer Artikel des \textit{Wörterbuchs} vorgesehen gewesen, so stützt sich \textsc{Cantor} nur auf den folgenden, von ihm erwähnten Satz aus \textsc{Gauss}' Brief an \textsc{Olbers} vom 24. Oktober 1810:

\begin{quote}\large\noindent »\textsc{Klügel} hat mich neulich ersucht, das zur höheren Arithmetik Gehörige für sein \textit{Wörterbuch} auszuarbeiten. Ich werde mich aber nur unter der Bedingung dazu bereit erklären, dass ich nicht gedrängt werde.«\end{quote}

\noindent In Wahrheit hat \textsc{Gauss} zum \textsc{Klügel}schen \textit{Wörterbuch} keine Beiträge geliefert, auch dürfte \textsc{Klügel} bei seiner an \textsc{Gauss} gerichteten Aufforderung kaum an einen Artikel über magische Quadrate gedacht haben. Diesen Artikel hat überhaupt erst \textsc{Klügels} Nachfolger, der sich für diesen Gegenstand besonders interessierende \textsc{Mollweide}, in das Programm des \textit{Wörterbuchs} eingefügt und auch selbst bearbeitet.

\begin{flushright}\textsc{Ahrens}.\end{flushright}

\vspace{6\baselineskip}
\begin{center}\rule[.5ex]{1.5em}{.4pt}\ \rule[.5ex]{10em}{.4pt}\ \rule[.5ex]{1em}{.4pt}\end{center}
\clearpage\endgroup

%% ---- begin parts/varia_05_achtkoeniginnen_026_035.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{26}\NoSourceHead\HistoricalFoot{}{3*}
\pdfbookmark[0]{5. Achtköniginnenproblem.}{de-div-varia_05_achtkoeniginnen_026_035-0}\hypertarget{de-div-varia_05_achtkoeniginnen_026_035-0}{}\zlabel{de-div-varia_05_achtkoeniginnen_026_035-0}\begin{center}\textbf{5.\quad Achtköniginnenproblem.}\end{center}

\begin{center}{\small \SourceUncertain{[}{}Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} VI, Altona 1865, S\SourceUncertain{.}{} 106--121.]}\end{center}

\bigskip
\begin{center}[1.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\end{center}
\begin{flushright}Göttingen, den 1. September 1850.\end{flushright}

\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .

\begin{center}
\begin{tikzpicture}[x=0.5cm,y=0.5cm]
\draw[thick] (-0.9,-0.9) rectangle (9,8.9);
\foreach \x in {0,...,8} \draw (\x,0) -- (\x,8);
\foreach \y in {0,...,7} \draw[very thin] (0,\y) -- (8,\y);
\foreach \l [count=\i] in {A,B,C,D,E,F,G,H} \node[font=\sffamily\scriptsize] at ({\i-0.5},8.45) {\l};
\foreach \r in {1,...,8} \node[font=\sffamily\scriptsize] at (-0.45,{\r-0.5}) {\r};
\foreach \c/\r in {5/8,7/7,1/6,4/5,2/4,8/3,6/2,3/1} \draw ({\c-0.5},{\r-0.5}) circle (0.2);
\end{tikzpicture}

{\small Figur 3.}
\end{center}

\noindent Sie sind\SourceUncertain{,}{.} wenn ich nicht irre, ein großer Freund des Schachspiels. So interessiert Sie vielleicht eine Aufgabe, die einige Ähnlichkeit mit dem Rösselsprung hat\SourceUncertain{,}{.} und worüber Sie das Nähere in No. 361 der Illustrirten Zeitung finden \SourceUncertain{(}{}vom 1. Junius 1850). Die Sache ist: Man soll 8 Königinnen auf dem Schachbrett so aufstellen, dass keine von den anderen geschlagen werden kann. Der Urheber bemerkt, dass es 60 verschiedene Aufstellungen gebe; zunächst wird nur die verlangt\SourceUncertain{,}{.} bei der zwei Königinnen auf \(B\)\,1 und \(D\)\,5 stehen; es sei sehr leicht, 7 unterzubringen\SourceUncertain{,}{.} aber man wisse dann nicht, wohin man mit der 8\textsuperscript{ten} solle. Ich habe nach einigen Versuchen den speziellen Fall leicht gelöst. Aber insgesamt finde ich nicht 60, sondern 76 verschiedene Lösungen[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Die Fortsetzung dieses Briefes ist in Werke Bd. X\,1, S. 434 abgedruckt.]}\endgroup].
\clearpage\SourceLeaf{27}\HistoricalHead{20}{L}{VARIA.}
\bigskip\Needspace{13\baselineskip}
\begin{center}[2.]\end{center}
\begin{center}\textsc{Schumacher} an \textsc{Gauss}.\quad 4. September 1850.\end{center}
\indent\{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent Ihr Schachproblem ist sehr interessant, weil es schwieriger ist, als es auf den ersten Blick scheint.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\noindent 76 ist doch die Zahl der Lösungen des allgemeinen Problems, nicht des speziellen Falles, wenn zwei Königinnen auf \(B4\), \(D5\) stehen?\quad .\ .\ .\ .\quad\}

\bigskip\Needspace{13\baselineskip}
\begin{center}[3.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\end{center}
\begin{flushright}Göttingen, den 12. September 1850.\hspace*{2em}\end{flushright}
\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\ Hinsichtlich der in meinem letzten Brief erwähnten Aufgabe muss ich bemerken, dass die Anzahl der von mir gefundenen Lösungen nicht 76, sondern 72 beträgt; mit Gewissheit kann ich jedoch nicht verbürgen, dass keine weiteren möglich sind. Für die spezielle Aufgabe, bei der \(B4\) und \(D5\) vorgeschrieben sind, habe ich nur die eine, Ihnen mitgeteilte gefunden[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Siehe zu dieser Stelle jedoch im letzten Absatz des weiter unten folgenden \textsc{Gauss}schen Briefes (S. 27) die Berichtigung bzw. Ergänzung, mit der »die spezielle Aufgabe« nunmehr erschöpft ist.]}\endgroup]. Die 72 Lösungen reduzieren sich übrigens auf nur 9 wesentlich verschiedene, indem jede Lösung 8 Variationen repräsentiert. Es gehen nämlich zunächst aus jeder Lösung durch Drehung um \(90^0\), \(180^0\), \(270^0\), oder, was dasselbe ist, indem man der Reihe nach jede der Quadratseiten nach unten stellt, 3 andere hervor; und jede dieser 4 Lösungen liefert in ihrem Spiegelbild, oder, was dasselbe ist, auf der Rückseite des Papiers eine neue. Bei einer mehr oder weniger symmetrischen Aufstellung wäre denkbar, dass die 8 Variationen sich auf nur 4 oder 2 oder eine reduzierten. Allerdings kann ich von dem letzten und vorletzten Fall sagen, dass sie mit den Bedingungen der Aufgabe unvereinbar sind; hingegen kann ich die Möglichkeit einer solchen Symmetrie, bei der die 8 Variationen auf 4 zusammenschmelzen, noch nicht unbedingt verneinen; ich hatte tatsächlich kurz vor Absendung meines letzten Briefes gemeint, eine solche Lösung gefunden zu haben (daher die 76 anstatt 72), gleich
\clearpage\SourceLeaf{28}\HistoricalHead{21}{R}{ACHTKÖNIGINNENPROBLEM.}
\noindent nach Absendung des Briefes, als ich die Stellung genauer besah, fand ich, dass sie unrichtig war. Indessen scheint es mir doch höchst wahrscheinlich, dass eine derartig symmetrische Lösung wirklich nicht existiert[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\footnotetext{Von \textsc{Gauss} im folgenden Brief, S. 23, berichtigt]}\endgroup]. . . . . . . . . . .

\bigskip\Needspace{8\baselineskip}
\begin{center}[4.]\end{center}
\begin{center}\textsc{Schumacher} an \textsc{Gauss}.\end{center}
\begin{flushright}Altona, den 24. September 1850.\end{flushright}
[Nehmen Sie, mein teuerster Freund, meinen besten Dank für die Belehrungen über das Problem der 8 Damen.

Wenn, sobald 2 Damen in der \(a\)- und \(b\)-Spalte ihren Platz erhalten haben, nur \textls[120]{eine} Lösung möglich ist, so ließe sich vielleicht die Zahl der möglichen Lösungen des Problems durch die Anzahl der Stellungen, die den Damen in diesen beiden Spalten gegeben werden dürfen, entscheiden.

Es scheint mir, man brauche in der \(a\)-Spalte nur die Stellungen \(a\,1\), \(a\,2\), \(a\,3\), \(a\,4\) zu beachten, denn durch Drehung des Bretts um \(180^0\) und Spiegelbild entspricht
\begin{center}\begin{tabular}{lll}
\(a\,1\) & der Stellung & \(a\,8\),\\
\(a\,2\) & & \(a\,7\),\\
\(a\,3\) & & \(a\,6\),\\
\(a\,4\) & & \(a\,5\).
\end{tabular}\end{center}
Vielleicht darf die Dame aber nicht in den Ecken stehen, und dann wären nur 3 Stellungen in der \(a\)-Spalte zu betrachten.

Jede Stellung in der Ecke schließt unmittelbar 2 Stellungen in der \(b\)-Spalte aus, es sind also für die Stellung \(a\,1\) 6 Fälle zu betrachten
\begin{center}\(a\,1\) mit \(b\,3\), \(b\,4\), \(b\,5\), \(b\,6\), \(b\,7\), \(b\,8\).\end{center}
Für jede andere Stellung auf \(a\) werden unmittelbar 3 Felder der \(b\)-Spalte ausgeschlossen. Nämlich
\begin{center}\begin{tabular}{rlll}
bei & \(a\,2\) & sind möglich & \(b\,4\), \(b\,5\), \(b\,6\), \(b\,7\), \(b\,8\),\\
& \(a\,3\) & & \(b\,1\), \(b\,5\), \(b\,6\), \(b\,7\), \(b\,8\),\\
& \(a\,4\) & & \(b\,1\), \(b\,2\), \(b\,6\), \(b\,7\), \(b\,8\).
\end{tabular}\end{center}
\clearpage\SourceLeaf{29}\HistoricalHead{22}{L}{VARIA.}
Dies ergäbe also 21 mögliche Stellungen der Damen in den beiden ersten Spalten, wenn nicht aus Gründen, die ich nicht kenne, einige davon unzulässig sind, und, wenn die Eckstellungen ausgeschlossen sind, 15. Es wären also \(8\times21=168\) oder \(8\times15=120\) verschiedene Lösungen des Problems, von denen nur 21 oder 15 Grundlösungen sind, aus denen die anderen durch Drehung des Bretts und Spiegelbild abgeleitet werden.

Wenn die Zahl 9, die Sie erwähnen, exklusiv ist, so müssen die Stellungen in der \(a\)- und \(b\)-Spalte Beschränkungen unterworfen sein, die ich nicht kenne, aber gern wissen möchte, vorausgesetzt, dass die Erklärung Ihnen keine Mühe macht.

\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .

Indem ich das Schachproblem erneut überdenke, werde ich besorgt, dass in meinen Schlüssen etwas vorausgesetzt ist, was vielleicht nicht zutrifft. Sie haben mir gesagt, dass, wenn man 2 Damen auf \(a\,6\), \(b\,4\) stellt, keine andere als die von Ihnen gegebene Lösung möglich ist[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Nicht richtig und von \textsc{Gauss} auch nicht behauptet: gemeint ist: \(b\,4\), \(d\,5\).]}\endgroup]; Sie haben aber nicht gesagt, dass für jede beliebige Stellung der Damen in der \(a\)- und \(b\)-Spalte nur \textls[120]{eine} Lösung des Problems möglich sei. Nur wenn der letzte Satz wahr wäre, scheinen mir meine Schlüsse richtig; denn bei jeder Lösung des Problems muss eine Dame in der \(a\)-Spalte, die andere in der \(b\)-Spalte in irgendeiner Stellung stehen; da nun für diese Stellung (den von Ihnen nicht aufgestellten Satz als richtig angenommen) die gegebene Lösung die einzig mögliche ist, so hängt die Zahl der Lösungen von den verschiedenen möglichen Stellungen in den erwähnten beiden Spalten ab.

\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\}

\bigskip\Needspace{8\baselineskip}
\begin{center}[5.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\end{center}
\begin{flushright}Göttingen, den 27. September 1850.\qquad\end{flushright}
Da Sie, mein teuerster Freund, an der Aufgabe, die Königinnen auf dem Schachfeld unterzubringen, ein Interesse zu nehmen scheinen, so will ich noch einiges darüber hinzufügen.
\clearpage\SourceLeaf{30}\HistoricalHead{23}{R}{ACHTKÖNIGINNENPROBLEM.}
Ich hatte in meinem letzten Brief bemerkt, dass von meinen 76 Lösungen \SourceUncertain{1}{4} zu streichen seien, weil ich eine unrichtige symmetrische mitaufgenommen hatte. Ich ließ es damals unentschieden, ob eine symmetrische möglich sei: Bald danach gelang es mir aber doch, eine richtige symmetrische zu finden: Es ist die untenstehende Nro.~1[\begingroup\GaussNewcommand{\thefootnote}{*}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Im Nachlass befindet sich noch eine kleine Bleistiftskizze von \textsc{Gauss} (die aus dem Besitz von J. B. \textsc{Listing} stammt, die das Spiegelbild der Nr.~1 darstellt.]}\endgroup]:

\begin{center}
\begin{tikzpicture}[x=0.45cm,y=0.45cm,font=\scriptsize]
\draw[thick] (0,0) rectangle (30,21.2);
\draw[thick] (10,0)--(10,21.2);
\draw[thick] (20,0)--(20,21.2);
\draw[thick] (0,11)--(30,11);
\node at (5,21.8) {\textbf{Nr 3}};
\node at (15,21.8) {\textbf{Nr 2}};
\node at (25,21.8) {\textbf{Nr 1}};
\node[fill=white] at (5,11) {\textbf{Nr 4}};
\node[fill=white] at (15,11) {\textbf{Nr 5}};
\node[fill=white] at (25,11) {\textbf{Nr 6}};
\foreach \xo/\yo in {0/12,10/12,20/12,0/1.5,10/1.5,20/1.5}{
  \draw (\xo+1,\yo) rectangle (\xo+9,\yo+8);
  \foreach \i in {1,...,7} \draw (\xo+1+\i,\yo)--(\xo+1+\i,\yo+8);
  \foreach \j in {1,...,7} \draw[densely dashed] (\xo+1,\yo+\j)--(\xo+9,\yo+\j);
}
\foreach \xo in {0,10,20}{
  \foreach \c [count=\k] in {A,B,C,D,E,F,G,H} \node at (\xo+\k+0.5,20.6) {\textbf{\c}};
  \foreach \c [count=\k] in {A,B,C,D,E,F,G,H} \node at (\xo+\k+0.5,0.8) {\textbf{\c}};
}
\foreach \r in {1,...,8}{
  \node at (0.5,12+\r-0.5) {\textbf{\r}};
  \node at (29.5,12+\r-0.5) {\textbf{\r}};
  \node at (0.5,1.5+\r-0.5) {\textbf{\r}};
  \node at (29.5,1.5+\r-0.5) {\textbf{\r}};
}
\foreach \r [count=\c] in {2,5,7,1,3,8,6,4} \draw[thick] (\c+0.5,12+\r-0.5) circle (0.3);
\foreach \r [count=\c] in {2,5,7,4,1,8,6,3} \draw[thick] (10+\c+0.5,12+\r-0.5) circle (0.3);
\foreach \r [count=\c] in {3,5,2,8,1,7,4,6} \draw[thick] (20+\c+0.5,12+\r-0.5) circle (0.3);
\draw[thick] (1.5,1.5+0.5) circle (0.3);
\draw[thick] (2.5,1.5+2.5) circle (0.3);
\foreach \r [count=\c] in {1,5,8,6,3,7,2,4} \draw[thick] (10+\c+0.5,1.5+\r-0.5) circle (0.3);
\foreach \r [count=\c] in {1,6,8,3,7,4,2,5} \draw[thick] (20+\c+0.5,1.5+\r-0.5) circle (0.3);
\end{tikzpicture}

\smallskip
{\small Figur 1.}
\end{center}

Das, was Sie über eine Vorausbestimmung der Gesamtzahl der Lösungen unter den beiden Voraussetzungen\par
\indent 1\SourceUncertain{)}{} dass es, wenn zwei Königinnen in der ersten u[nd] zweiten Vertikalreihe auf zulässige Art platziert sind, immer eine und\par
\indent 2) \textls[120]{nur} eine Art gebe, die übrigen 6 zu platzieren,\par
\noindent sagen, nämlich, da diese Stellungen in den beiden ersten Reihen auf 42 Arten erfolgen können oder, wenn man jedes Mal das Spiegelbild ausschließt, auf 21 Arten, dass es dann \(8\times21=168\) Lösungen geben müsse,\par
\noindent kann ich nicht gelten lassen, sondern es wären, \textls[120]{falls} jene 2 Voraussetzungen richtig wären, mit jenen 42 Arten \textls[120]{alle} Lösungen erschöpft.
\clearpage\SourceLeaf{31}\HistoricalHead{24}{L}{VARIA.}
Beide Voraussetzungen treffen aber nicht zu.

Die erste nicht, da es Anfangsstellungen gibt, wie in Nr. 4, deren Vervollständigung unmöglich ist. (Es wäre übrigens irrig zu glauben, die Königin dürfe auf keinem Eckfeld stehen; Nr. 5 beweist das Gegenteil, ebenso Nr. 6.)

Die zweite nicht. Denn es gibt bestimmte Besetzungen der beiden ersten Vertikalreihen, die \textls[120]{mehrere} Ergänzungen der übrigen zulassen. Ein bemerkenswertes Beispiel enthalten die Lösungen 2 und 3, bei denen nicht nur die beiden ersten Vertikalreihen, sondern zugleich die 3., 6. und 7. auf \textls[120]{gleiche} Weise besetzt sind. Ich könnte noch ein zweites, ganz ähnliches Beispiel hinzufügen[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vielleicht sind die Lösungen 3\ 5\ 2\ 8\ 1\ 7\ 4\ 6\newline\hspace*{\fill}und 3\ 5\ 8\ 4\ 1\ 7\ 2\ 6 gemeint, die auch in nicht weniger als fünf Vertikalreihen übereinstimmende Besetzung haben.]}\endgroup].

Das Merkwürdigste aber, was ich noch zu berichten habe, ist, dass der Aufgabensteller (ein gewisser Dr. \textsc{Nau[c]k} irgendwo in Thüringen) in Nr. 377 der Illustrirten Zeitung vom 21. September selbst seine früher angegebene Zahl 60 widerrufen und sie auf 92 festgesetzt hat, die er auch alle hat abdrucken lassen. Es gibt nämlich 11 nicht symmetrische (zu je 8 Variationen) und eine symmetrische (zu je 4 Variationen). Ich schreibe Ihnen die 12 wesentlich verschiedenen hierher. Sie bemerken leicht, dass die Zahlen bloß die Nummerierung der Horizontalreihen sind, in die die Königin in den aufeinanderfolgenden Vertikalreihen zu platzieren ist:
\begin{center}
\begin{tabular}{r@{\qquad}*{8}{c}@{\quad}l}
(1) & 1 & 5 & 8 & 6 & 3 & 7 & 2 & 4 & ist obige Nr. 5\\
(2) & 1 & 6 & 8 & 3 & 7 & 4 & 2 & 5 & ist obige Nr. 6\\
(3) & 2 & 4 & 6 & 8 & 3 & 1 & 7 & 5 & \\
(4) & 2 & 5 & 7 & 1 & 3 & 8 & 6 & 4 & ist obige Nr. 3\\
(5) & 2 & 5 & 7 & 4 & 1 & 8 & 6 & 3 & ist obige Nr. 2\\
(6) & 2 & 6 & 1 & 7 & 4 & 8 & 3 & 5 & \\
(7) & 2 & 6 & 8 & 3 & 1 & 4 & 7 & 5 & \\
(8) & 2 & 7 & 3 & 6 & 8 & 5 & 1 & 4 & \\
(9) & 2 & 7 & 5 & 8 & 1 & 4 & 6 & 3 & \\
(10) & 3 & 5 & 2 & 8 & 1 & 7 & 4 & 6 & ist obige Nr. 1\\
(11) & 3 & 5 & 8 & 4 & 1 & 7 & 2 & 6 & \\
(12) & 3 & 6 & 2 & 5 & 8 & 1 & 7 & 4 & \\
\end{tabular}
\end{center}
\clearpage\SourceLeaf{32}\HistoricalHead{25}{R}{ACHTKÖNIGINNENPROBLEM.}\HistoricalFoot{XII.}{4}
Herr \textsc{Nauck} behauptet nun, dass es außer den 92 (deren Kern diese 12 sind) weiter keine gebe; da er aber nicht angibt, auf \textls[120]{welche Weise} er sich die Gewissheit verschafft hat, so kann man, da er früher irrtümlich 60 angab, wohl einstweilen noch zweifeln. Schwer ist es übrigens nicht, sich durch ein \textls[120]{methodisches} Ausprobieren diese Gewissheit zu verschaffen, wenn man 1 oder ein paar Stunden darauf verwenden will. Auf einem vorbereiteten Quadratnetz (am besten wohl, wenn man auf einer Schiefertafel die Linien etwas tief einritzt und die \(\bigcirc\)-Zeichen mit dem Stift, also leicht auslöschbar, einschreibt) kann man die erforderlichen Versuche leicht durchführen. Ohne Tafel können auch die bloßen Zahlen dazu dienen, wozu ich Folgendes bemerke.

Die Aufgabe lässt sich so formulieren. Man soll die 8 Zahlen 1. 2. 3. 4. 5. 6. 7. 8 in eine solche Ordnung bringen, dass

1) wenn man sie der geordneten Reihe nach bzw. um 1. 2. 3. 4. 5. 6. 7. 8 vergrößert, lauter ungleiche Summen hervorgehen;

2) dass auch, wenn man der Reihe nach 8. 7. 6. 5. 4. 3. 2. 1 addiert, lauter ungleiche Summen erscheinen.

Es sind z. B. diese Summen bei Lösung 1:

2. 7. 11. 10. 8. 13. 9. 12 oder geord[net] 2. 7. 8. 9. 10. 11. 12. 13, alle ungleich;

und 9. 12. 14. 11. 7. 10. 4. 5 oder geordnet 4. 5. 7. 9. 10. 11. 12. 14, alle ungleich

Das Ausprobieren ist nun sehr leicht. Z. B. versuche ich, den Anfang
\begin{center}1.\ 3.\ .\ .\ .\ .\ .\ .\end{center}
\noindent zu vervollständigen. Aufgrund jener zwei Bedingungen darf in der dritten Reihe nicht 2 und nicht 4 stehen, also nur 5. 6. 7 oder 8. Es müssen also die Anfänge

\medskip\noindent\(\left.\begin{tabular}{@{}l@{}}1.\ 3.\ 5.\ .\ .\ .\\ 1.\ 3.\ 6.\ .\ .\ .\\ 1.\ 3.\ 7.\ .\ .\ .\\ 1.\ 3.\ 8.\ .\ .\ .\end{tabular}\right\}\)\hspace{.6em}\parbox[c]{.74\textwidth}{durchprobiert werden. Ich fange an mit 1. 3. 5. Aufgrund jener Bedingungen darf am 4\,ten Platz nicht 4 und nicht 6 stehen. Es bleiben also bloß 2. 7. 8 übrig, oder es sind durch-}

\noindent zuprobieren die Anfänge:

\medskip\noindent\(\left.\begin{tabular}{@{}l@{}}1.\ 3.\ 5.\ 2\\ 1.\ 3.\ 5.\ 7\\ 1.\ 3.\ 5.\ 8\end{tabular}\right\}\)\hspace{.6em}\parbox[c]{.78\textwidth}{Ich fange wieder an mit 1. 3. 5. 2, wo infolge jener Bedingungen am 5. Platz 6 und 7 nicht stehen dürfen.}
\clearpage\SourceLeaf{33}\HistoricalHead{26}{L}{VARIA.}
Es bleiben also bloß die Anfänge:

\noindent\hspace*{\parindent}\(\left.\begin{tabular}{@{}l@{}}1. 3. 5. 2. 4[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup]\\\llap{und }1. 3. 5. 2. 8\end{tabular}\right\}\)\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Hier bei \textsc{Gauss} versehentlich 6 statt 4.]}\endgroup\ Die Berücksichtigung obiger Bedingungen ergibt, dass beim Anfang 1. 3. 5. 2. 4[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup] auf dem 6. Platz 6[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Hier bei \textsc{Gauss} demzufolge 4 statt 6.]}\endgroup] 7. 8 nicht stehen dürfen. Es fällt also dieser Anfang weg. Ebenso darf auch beim Anfang 1. 3. 5. 2. 8 auf dem 6. Platz weder 4 noch 6 noch 7 stehen. Es fällt also auch dieser Anfang weg. Der Anfang 1. 3. 5. 2 ist also überhaupt unzulässig. Ebenso verfährt man mit 1. 3. 5. 7 und 1. 3. 5. 8, die sich beide als unzulässig erweisen. Folglich ist der Anfang 1. 3. 5 überhaupt unzulässig, und man wird ebenso 1. 3. 6; 1. 3. 7; 1. 3. 8 durchprobieren.

Auf einem passend vorbereiteten Quadratnetz geht das Ausprobieren schneller. Sobald ein Platz besetzt wird, etwa mit einem \(\oplus\), fallen schon von allen übrigen 63 Plätzen viele aus, die durch ein Zeichen \(\bigcirc\) als gestrichen betrachtet werden. Besetzt man von den übrigen einen zweiten, so fallen wieder sehr viele aus, und man gelangt bald dahin. entweder alle Plätze teils mit \(\oplus\), teils mit \(\bigcirc\) besetzt zu finden oder zu einer wirklichen Lösung zu gelangen.

Man könnte über diese Gegenstände leicht noch 1 oder ein paar Bogen vollschreiben, aber man muss aufzuhören wissen. Am elegantesten ist es, die Sache so einzukleiden, dass sie den \textls[120]{komplexen Zahlen} angehört. Es heißt dann, man soll 8 verschiedene komplexe Zahlen \(a+bi\) finden, sodass

1) sowohl \(a\) als auch \(b\) eine der 8 reellen positiven Zahlen 1. 2. 3. 4. 5. 6. 7. 8 bedeutet,

2) dass jeder Wert von \(a\) nur einmal vorkommt, und ebenso jeder Wert von \(b\),

3) dass die Werte, die \(a+b\) bei jeder jener komplexen Zahlen erhält, ungleich sind,

4) dass ebenso die acht Werte von \(a-b\) ungleich sind.

Es lässt sich dann der Zusammenhang der 8 zusammengehörigen Lösungen zierlich so darstellen:
\clearpage\SourceLeaf{34}\HistoricalHead{27}{R}{ACHTKÖNIGINNENPROBLEM.}\HistoricalFoot{}{4*}
\[
\begin{array}{@{}c@{\;}l@{\qquad\qquad}l@{}}
 & & \hphantom{9-a+{}}\text{Spiegelbilder}\\[2pt]
\begin{array}{c}\text{durch Stellung}\\ \text{auf die 4 Quadrat-}\\ \text{seiten}\end{array}
& \left\{\begin{array}{@{}l@{}}
\phantom{9-{}}a+\phantom{(9-{})}bi\\
\phantom{9-{}}b+(9-a\SourceUncertain{)}{})i\\
9-a+(9-b)i\\
9-b+\phantom{(9-{})}ai
\end{array}\right.
& \begin{array}{@{}l@{}}
\phantom{9-{}}a+(9-b)i\\
\phantom{9-{}}b+\phantom{(9-{})}ai\\
9-a+\phantom{(9-{})}bi\\
9-b+(9-a)i
\end{array}
\end{array}
\]
\noindent Noch eleganter ist es\SourceUncertain{,}{.} wenn man für \(a\) und \(b\) nicht die reellen positiven, sondern die ungeraden positiven und negativen \(-7\)\SourceUncertain{,}{.} \(-5\), \(-3\), \(-1\), \(+1\), \(+3\), \(+5\), \(+7\) wählt; in diesem Fall sind die 8 Variationen
\[
\begin{array}{r|r}
a+bi & a-bi\\
b-ai & b+ai\\
-a-bi & -a+bi\\
-b+ai & -b-ai.
\end{array}
\]
\noindent Man kann auch sagen: Ist eine der komplexen Zahlen \(n\), ihre Adjunkte \(n'\), so sind alle 8 Variationen

\medskip
\noindent\begin{minipage}[t]{.27\linewidth}
\hfill\(\begin{array}[t]{r@{\qquad}r}
n & n'\\
in & in'\\
-n & -n'\\
-in & -in'
\end{array}\)\hspace*{1em}
\end{minipage}\hfill\begin{minipage}[t]{.69\linewidth}
Vgl. \textit{Theoria Residuorum Biquadraticorum}, Comm. secunda art. 31 [\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup], der vollkommen verständlich ist, auch wenn man nicht das Geringste von biquadratischen Resten weiß.
\end{minipage}
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Werke II, S. 102/103.]}\endgroup

\medskip
Ich muss noch anmerken, dass die spezielle Aufgabe, bei der \(B4\), \(D5\) besetzt werden sollen, \textls[120]{zwei} Lösungen zulässt, die aus Nr. 5 und 11 folgen (von denen man nur die Spiegelbilder zu nehmen braucht); die erstere war die, die ich übersehen hatte.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .

\bigskip\bigskip
\begin{center}BEMERKUNGEN.\end{center}
\begingroup\small
Das »Achtköniginnenproblem«, das Problem der Aufstellung von acht sich gegenseitig nicht schlagenden Königinnen auf dem Schachbrett, wurde zum ersten Mal im Jahr 1848 in der von der Berliner Schachgesellschaft herausgegebenen »Schachzeitung« (Bd. III, S. 363) von einem ungenannten »Schachfreund« --- d. i. \textsc{Max Bezzel} in Ansbach\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{Nach \textsc{Max Lange}, \textit{Handbuch der Schachaufgaben}, Leipzig 1862, S. 30, Anm. 6.}\endgroup{} --- gestellt. Diese Fragestellung rief damals jedoch nur zwei spezielle Lösungen (ebda., Bd. IV, 1849, S. 40) hervor und weckte also kein größeres Interesse an dem Problem.

Von Neuem, und vermutlich ohne jede Kenntnis des früheren Vorkommens, stellte dann zwei Jahre später (1850) Dr. \textsc{Nauck} in Schleusingen dasselbe Problem auf, und zwar in der »Illustrierten Zeitung« (14. Bd., Nr. 361, 1. Juni 1850, S. 352), wo die »in das Gebiet der Mathematik fallende Aufgabe« nun einem wesentlich größeren Leserkreis, darunter auch \textsc{Gauss}, zu Gesicht kam. Mit lebhaftem Eifer be-\par
\endgroup
\clearpage\SourceLeaf{35}\HistoricalHead{28}{L}{VARIA.}
\noindent teiligten sich die Leser an der Lösung der Aufgabe. Freilich gab nur \textls[120]{ein} Leser, ein Blindgeborener, die vollständige Reihe aller 92 Lösungen an (s. ebda, Bd. 15, Nr. 378 v. 28. Sept. 1850, S. 207). Alle diese 92 Lösungen hatte schon vorher \textsc{Nauck} selbst in Nr. 377 (Bd. 15, 21. Sept. 1850, S. 182) angegeben, während er bei der Stellung der Aufgabe nur 60 Lösungen besessen hatte. — Weiteres über die Literatur des Problems s. bei W. \textsc{Ahrens}, \textit{Mathematische Unterhaltungen und Spiele}, Bd. I, 3. Aufl. 1921, S. 212.

Eine Ausdehnung der Fragestellung auf andere Schachbretter von \(n^2\) Feldern (\(n=4\), 5, 6, 7, 9, 10, 11, 12 .\ .\ .) liegt nahe, und für die angegebenen, kleineren Werte von \(n\) sind die Lösungen ermittelt (siehe \textsc{Ahrens}, a. a. O., S. 225 ff.).

Über die acht durch Drehungen und Spiegelungen ineinander übergehenden »Variationen« einer Lösung, von denen \textsc{Gauss} im zweiten seiner Briefe spricht und die sich unter besonderen Symmetrieverhältnissen auf 4, 2 oder 1 »reduzieren« könnten oder können, sei noch Folgendes bemerkt: Eine Reduktion auf 1 kann freilich — aufgrund der Art der »Bedingungen der Aufgabe« — tatsächlich nicht vorkommen. Vielmehr muss die \textls[120]{Spiegelung} zu jeder Lösung immer eine weitere, davon verschiedene \SourceUncertain{Losung}{Lösung} hinzuliefern (\textsc{Ahrens}, a.\,a.\,O., S. 222 und 249). Auch eine Reduktion der 8 »Variationen« auf nur 2 ist im Fall des \textls[120]{gewöhnlichen} Schachbretts — und nur diesen Fall betrachtet \textsc{Gauss} ja — nicht möglich. Dagegen gibt es für andere quadratische Bretter solche »doppelt-symmetrischen« Lösungen, wie man diese \SourceUncertain{Losungen}{Lösungen} mit der »Variationen«-Zahl 2 nennen \SourceUncertain{konnte}{könnte}, sehr wohl, so beispielsweise bereits für \(n=4\) und \(n=5\) und vielleicht überhaupt für jedes \(n\equiv\genfrac{}{}{0pt}{}{1}{0}\) mod 4, ausgenommen \(n=8\) und \(n=9\) (vgl. \textsc{Ahrens}, a. a. O., S. 250/251); über die Existenz »doppelt-symmetrischer« Lösungen s. insbesondere auch die Abhandlung von G. \textsc{Pólya} bei \textsc{Ahrens}, a.\,a. O., Bd. II (2. Aufl.), S. 370 ff.

Die Ausführungen von \textsc{Gauss} im dritten seiner Briefe dienen zum Teil der Widerlegung und Berichtigung der vorausgegangenen, wenig durchdachten Entwicklungen \textsc{Schumachers}. Dieser Teil des \textsc{Gauss}schen Briefes bedarf keiner weiteren Zusätze; dagegen sei zu den übrigen, bedeutsameren Ausführungen von \textsc{Gauss} in diesem Brief Folgendes bemerkt: Bekanntlich stellt die Gangart der Königin im Schachspiel eine Vereinigung von »Turm«- und »Läufer«\,-\,Gangart dar. Sollen also die Forderungen unseres Problems erfüllt sein, so muss sowohl der »Turm«- als auch der »Läufer«-Angriff ausgeschaltet sein. In den \textsc{Gauss}schen Problemansatz (S. 25) — in die Schreibweise 1.\ 2.\ 3.\ 4.\ 5.\ 6.\ 7.\ 8 — ist nun bereits die Unmöglichkeit eines »Turm«-Angriffs hineingelegt, und es kann daher für \textsc{Gauss} nur noch darum gehen, auch den »Läufer«-Angriff auszuschalten, für den er ein arithmetisches Kriterium angibt. Eine invers-korrespondierende Methode, bei der also durch die Wahl der Bezeichnungen der »Läufer«-Angriff ausgeschlossen ist und bei der das Verfahren nun dazu dient, auch alle Fälle von »Turm«-Angriff auszuscheiden, gab S. \textsc{Günther} an (»\textit{Zur mathem. Theorie des Schachbretts}«, Arch. f. Math. u. Phys. 56, 1874, S. 281—292).

Schließlich noch ein Wort über die von \textsc{Gauss} für die Zwecke dieses Problems gewählte Feldernotation: \(a+bi\) usw.! »Wie gern er [\textsc{Gauss}] mit dem »\(i\)« arbeitete«, so sagt \textsc{Stäckel}\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{P. \textsc{Stäckel}, \textit{C. F. \textsc{Gauss} als Geometer}, Werke X, 2 Abh. IV, S. 69.}\endgroup, »zeigt übrigens auch sein Ansatz für das Problem der acht Königinnen, bei dem die Felder des Schachbrettes mit den Zahlen \(a+ib\) (\(a\), \(b=1\), 2 .\ .\ ., 8) bezeichnet werden«. Es ist im Grunde allerdings ziemlich nebensächlich, ob man sich unter dem »\(i\)« dieser \textsc{Gauss}schen Bezeichnung die imaginäre Einheit oder nur ein Symbol zur Unterscheidung von »Zeilen«- und »Spalten«-Notation vorstellt. Auf jeden Fall aber ist \textsc{Gauss}' Bezeichnung, wie er selbst sagt, »elegant« und auch geeignet, in manchen Spezialuntersuchungen wertvolle Dienste zu leisten (s. \textsc{Ahrens}, a. a. O., Bd. I, S. 221, und Bd. II, 2. Aufl., S. 349).

Die obigen Figuren 3, 4 weichen insofern von \textsc{Gauss}' eigenhändigen Skizzen ab, als \textsc{Gauss} die Stellungen der Königinnen in den Eckpunkten eines quadratischen Gitters markiert, während sie hier in üblicher Weise in die Felder eines Schachbretts eingezeichnet wurden.\hfill\textsc{Ahrens}.

\begin{center}\rule{.3\textwidth}{.4pt}\end{center}
\clearpage\endgroup

%% ---- begin parts/varia_06_interpolation_036_038a.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{36}\begingroup\NoSourceHead
\pdfbookmark[0]{6. Interpolationsmethode für halbe Intervalle des Arguments.}{de-div-varia_06_interpolation_036_038a-0}\hypertarget{de-div-varia_06_interpolation_036_038a-0}{}\zlabel{de-div-varia_06_interpolation_036_038a-0}\begin{center}\large\textbf{6. Interpolationsmethode für halbe Intervalle des Arguments[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vgl. hierzu den Aufsatz \textit{Über Interpolation} von J. F. \textsc{Encke} im Jahrgang 1830 des Berliner Astronomischen Jahrbuchs, Gesammelte mathematische und astronomische Abhandlungen von J. F. \textsc{Encke}, I, Berlin 1888, S. 1---20, über den der Verfasser in einer Fußnote (a. a. O., S. 1) Folgendes sagt: »Der folgende Aufsatz ist den Vorlesungen entnommen, die ich im Jahre 1812 bei Herrn Hofrat \textsc{Gauss} zu hören das Glück hatte. Im ganzen Gang der Entwicklung bin ich, soweit die Erinnerung es gestattete, dem Vortrag meines hochverehrten Lehrers gefolgt.\ .\ .\ .«]}\endgroup].}\end{center}
\begin{center}Von \textsc{Gauss}.\end{center}
\begin{center}\rule{.6\textwidth}{.4pt}\end{center}
\begin{center}\small[Sammlung von Hülfstafeln, herausgegeben im Jahre 1822 von H. C. \textsc{Schumacher},\\
neu herausgegeben und vermehrt von \SourceUncertain{G. H. L.}{G. H L.} \textsc{Warnstorff}, Altona 1845, Seite 133.]\end{center}
\begin{center}\rule{.6\textwidth}{.4pt}\end{center}
\indent Diese bei der Berechnung von Tafeln, Ephemeriden usw. sehr bequeme Methode\SourceUncertain{,}{.} bei der man nur die geraden Differenzen braucht, lässt sich nach folgendem Schema leicht überblicken

\begin{center}
\begin{tabular}{c|c|c|c|c|c|c|c|c}
\hline
Argument & Funktion & 1. Diff. & 2. Diff. & 3. Diff. & 4. Diff. & 5. Diff. & 6. Diff. & \\
\hline
\(*\) & \(*\) & & & & & & & \\
& & \(*\) & & & & & & \\
\(*\) & \(*\) & & \(*\) & & & & & \\
& & \(*\) & & \(*\) & & & & \\
\(*\) & \(*\) & & \(*\) & & \(*\) & & & \\
& & \(*\) & & \(*\) & & \(*\) & & \\
\(p\) & \(a\) & & \(b\) & & \(c\) & & \(d\) & \\
& & \(*\) & & \(*\) & & \(*\) & & u.s.w. \\
\(p+\delta\) & \(a'\) & & \(b'\) & & \(c'\) & & \(d'\) & \\
& & \(*\) & & \(*\) & & \(*\) & & \\
\(*\) & \(*\) & & \(*\) & & \(*\) & & & \\
& & \(*\) & & \(*\) & & & & \\
\(*\) & \(*\) & & \(*\) & & & & & \\
& & \(*\) & & & & & & \\
\(*\) & \(*\) & & & & & & & \\
\end{tabular}
\end{center}

\noindent Zu dem Argument \(p+\tfrac{1}{2}\delta\) gehört dann der Wert der Funktion
\[
\tfrac{1}{2}\left((a+a')-\tfrac{1}{8}(b+b')+\tfrac{1}{8}\cdot\tfrac{3}{16}(c+c')-\tfrac{1}{8}\cdot\tfrac{3}{16}\cdot\tfrac{5}{24}(d+d')+\cdots\right)
\]
\clearpage\endgroup
\clearpage\SourceLeaf{37}\HistoricalHead{30}{L}{VARIA.}
Das Gesetz des Fortschreitens ist von selbst klar. Es versteht sich, dass die Vorzeichen der betreffenden Größen gehörig beachtet werden müssen. Für die numerische Berechnung ist es vorteilhafter, die Formel in diese Gestalt zu bringen
\[
\tfrac{1}{2}\,(a+a'-\tfrac{1}{8}\,(b+b'-\tfrac{\SourceUncertain{3}{8}}{16}\,(c+c'-\tfrac{5}{24}\,(d+d'+\ \text{u.s.w.}
\]
\noindent und die Rechnung von hinten zu beginnen, indem man mit den letzten Differenzen die vorletzten und so weiter mit den folgenden die unmittelbar vorhergehenden korrigiert.

Ein Beispiel wird dies deutlicher zeigen. Man sucht, wenn die 10-stelligen Logarithmen der Sinus für ganze Grade gegeben sind, den log sin \(30^0\,30'\)

\medskip
\noindent{\small\GaussNewcommand{\arraystretch}{1.15}%
\adjustbox{max width=\linewidth}{\begin{tabular}{@{}l|r|r|r|r|r|r|r@{}}
\hline
Argument & log sin & 1. Differenz & 2. Differenz & 3. Diff. & 4. Diff. & 5. Diff. & 6. Diff.\\[4pt]
\(27^0\,0'\) & \(9{,}657\,0467\,649\) & & & & & & \\
& & \(+\,14\,5625\,260\) & & & & & \\
\(28\ \ 0\) & \(9{,}671\,6092\,909\) & & \(-\,6005\,878\) & & & & \\
& & \(+\,13\,9619\,382\) & & \(+\,374\,248\) & & & \\
\(29\ \ 0\) & \(9{,}685\,5712\,291\) & & \(5631\,630\) & & \(-\,37\,052\) & & \\
& & \(+\,13\,3987\,752\) & & \(337\,196\) & & \(-\,4688\) & \\
\(30\ \ 0\) & \(\ast9{,}698\,9700\,043\) & & \(\ast5294\,434\) & & \(\ast32364\) & & \(\ast\,-\,722\)\\
& & \(+\,12\,8693\,318\) & & \(304\,832\) & & \(3966\) & \\
\(31\ \ 0\) & \(\ast9{,}711\,8393\,361\) & & \(\ast4989\,602\) & & \(\ast28378\) & & \(\ast\,-\,594\)\\
& & \(+\,12\,3703\,716\) & & \(276\,454\) & & \(+\,3372\) & \\
\(32\ \ 0\) & \(9{,}724\,2097\,077\) & & \(4713\,148\) & & \(-\,25\,006\) & & \\
& & \(+\,11\,8990\,568\) & & \(+\,251\,448\) & & & \\
\(33\ \ 0\) & \(9{,}736\,1087\,645\) & & \(-\,4461\,700\) & & & & \\
& & \(+\,11\,4528\,868\) & & & & & \\
\(34\ \ 0\) & \(9{,}747\,5616\,513\) & & & & & & \\
\end{tabular}}}
\medskip

\noindent Die Rechnung sieht dann so aus, wie man mit der Feder in der Hand leicht versteht:
\[
\begin{array}{r@{\qquad}r@{\qquad}r@{\qquad}r}
-\,1316 & -\,60\,742 & -\,1\,0284\,036 & 19{,}410\,8093\,404\\
& +\hspace{2em}274 & +\hspace{2em}11\,338 & +\hspace{3em}1284\,088\\
\cline{2-4}
& -\,60\,468 & -\,1\,0272\,698 & 19{,}410\,9377\,492\\
& & & 9{,}705\,4688\,746\\
\multicolumn{3}{r}{\text{Die Tafeln geben .\ .\ .}} & 9{,}705\,4688\,745.
\end{array}
\]
\clearpage\SourceLeaf{38}\HistoricalHead{31}{R}{INTERPOLATION. MECHANISCHE QUADRATUR.}
Die Zwischenrechnung, nämlich \({}^{5}\!/\!_{24}\cdot1316=274\), \({}^{3}\!/\!_{16}\cdot60468=11338\), \({}^{1}\!/\!_{8}\cdot10272698=1284087\), führt man auf einem gesonderten Papier aus. Statt der letzten, am nächsten kommenden Zahl ist 1284088 gesetzt, weil sich sonst eine ungerade Summe ergeben würde und man beim Halbieren zwischen \SourceUncertain{9,7054688745}{9.7054688745} und 9,7054688746 zu wählen hätte.

\bigskip\bigskip
\clearpage\endgroup

%% ---- begin parts/varia_07_mechanische_quadratur_038b_039.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{de-native-38b}{}\HistoricalHead{31}{R}{INTERPOLATION. MECHANISCHE QUADRATUR.}
\pdfbookmark[0]{7. Mechanische Quadratur.}{de-div-varia_07_mechanische_quadratur_038b_039-0}\hypertarget{de-div-varia_07_mechanische_quadratur_038b_039-0}{}\zlabel{de-div-varia_07_mechanische_quadratur_038b_039-0}\begin{center}\textbf{7. Mechanische Quadratur}[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vgl. hierzu die Aufsätze \textit{Über mechanische Quadratur} (1837) und \textit{Über die Cotesischen Integrations-Faktoren} (1863) von J. F. \textsc{Encke} im Berliner Astronomischen Jahrbuch, Gesammelte Abhandlungen von J. F. \textsc{Encke}, I, S. 21—60 bzw. 100—124, deren erster vom Verfasser mit folgenden Worten eingeleitet wird (a. a. O., S. 21, Fußnote): »Bei meinem Aufenthalt in Göttingen im Jahre 1812 übertrug mir Herr Hofrat \textsc{Gauss} die Berechnung der speziellen Störungen der Pallas und leitete mir zu diesem Zweck seine Methoden und Formeln her, deren er sich seit längerer Zeit bedient hatte. Er hatte damals die Absicht, selbst etwas über diesen Gegenstand bekanntzumachen, und behielt sich diese Erläuterung vor. Jetzt, wo leider die Aussicht auf ein eigenes Werk von \textsc{Gauss} wegen seiner vielfachen anderen wichtigen Untersuchungen so gut wie verschwunden scheint, hat er mir gestattet, das, was ich aus seinen Vorträgen für die spätere häufige Anwendung auf Kometen und kleine Planeten benutzt habe, hier zu veröffentlichen. . . .«]}\endgroup].\end{center}
\begin{center}\small[Briefwechsel zwischen \textsc{Gauss} und \textsc{Bessel}, Berlin 1885, S. 228, 230.]\end{center}

\begin{center}\textsc{Bessel} an \textsc{Gauss}.\quad Königsberg, 10. Januar 1816.\end{center}
\noindent\hspace*{\parindent}\{. . . . Erlauben Sie mir eine Frage, lieber \textsc{Gauss}! — Es ist klar, dass man durch die \textsc{Cotes}ischen Formeln immer mehr Genauigkeit erhält, je mehr Ordinaten man zwischen \textls[120]{zwei gegebenen} annimmt; — dies trifft aber nicht immer zu, wenn die äußeren durch die Vermehrung der Anzahl der dazwischenliegenden auseinanderrücken; — oder, wenn die Ordinaten einmal bestimmte Intervalle haben, so wird es oft vorteilhafter sein, weniger miteinander zu verbinden als mehr. — Lässt sich dafür eine \textls[120]{bestimmte Regel} angeben? . . .\}

\bigskip
\begin{center}\textsc{Gauss} an \textsc{Bessel}.\quad Göttingen, 27. Januar 1816.\end{center}
\noindent\hspace*{\parindent}. . . . Das Integrieren durch Näherung bei \textls[120]{bestimmten} Intervallen habe ich bei meinen ersten Störungsrechnungen über die Pallas immer in folgender
\clearpage\SourceLeaf{39}\HistoricalHead{32}{L}{VARIA.}
\noindent Form ausgeführt
\begin{center}
Differenzreihen\\[4pt]
\begin{tabular}{l|c|c|c|c|c|l}
\hline
\multicolumn{1}{l|}{} & I & II & III & IV & V & \\[10pt]
$\varphi(x-2)$ & & & & & & \\
 & $*$ & & & & & \\
$\varphi(x-1)$ & & $*$ & & & & \\
 & $*$ & & $*$ & & & \\
$\varphi x$ & & $*$ & & $*$ & & \\
 & $A$ & & $B$ & & $C$ & etc. \\
$\varphi(x+1)$ & & $*$ & & $*$ & & \\
 & $*$ & & $*$ & & & \\
$\varphi(x+2)$ & & & & & & \\
\end{tabular}
\end{center}
\begin{align*}
&\int\varphi x\,dx=fx\\
&f(x+\tfrac{1}{2})=\Sigma x+\frac{1}{24}A-\frac{17}{5760}B+\frac{367}{967\,680}C-\frac{27\,859}{464\,486\,400}D+\text{ etc.}
\end{align*}
In der Regel divergiert diese Reihe, wenn sie \textls[120]{weit} fortgesetzt wird; ich glaube, dass man aufhören muss, wenn die Divergenz beginnt; ich habe aber meine Intervalle immer so klein genommen, 50 Tage, dass ich mit \(\tfrac{1}{24}A\) abschließen, ja selbst dieses Glied gewöhnlich vernachlässigen konnte. Die Koeffizienten der obigen Reihe findet man, wenn man 1 durch
\[
1-\frac{1}{6}\left(\frac{x}{2}\right)+\frac{3}{40}\left(\frac{x}{2}\right)^{2}-\frac{5}{112}\left(\frac{x}{2}\right)^{3}+\text{ etc.}
\]
\noindent dividiert; in diesem Divisor sind die Koeff[izienten] dieselben wie in Arc.\ sin., abgesehen vom Wechsel der Vorzeichen.\ .\ .\ .\ .\ .
\clearpage\endgroup

%% ---- begin parts/varia_08_weidenbach_040_043.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{40}\NoSourceHead\HistoricalFoot{XII.}{5}
\pdfbookmark[0]{8. Zu den Weidenbachschen Tafeln für den Unterschied der Logarithmen von Summe und Differenz zweier Zahlen.}{de-div-varia_08_weidenbach_040_043-0}\hypertarget{de-div-varia_08_weidenbach_040_043-0}{}\zlabel{de-div-varia_08_weidenbach_040_043-0}\begin{center}\textbf{\Large 8. Zu den Weidenbachschen Tafeln für den Unterschied der Logarithmen von Summe und Differenz zweier Zahlen.}\end{center}

\begin{center}[1.]\end{center}

\begin{center}\rule{.8\textwidth}{.4pt}\\[2pt]
{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} II, Altona 1861, S. 203.]}\\[-2pt]
\rule{.8\textwidth}{.4pt}\end{center}

\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 4. März 1829.\end{center}

Beiliegend übersende ich Ihnen durch H[er]rn H[au]ptm[ann] \textsc{Olsen} eine kleine Tafel, die einer meiner Hörer, H[err] v. \textsc{Weidenbach}, auf meine Veranlassung mit großer Sorgfalt berechnet hat. Sie ist ein Gegenstück zu meinen kleinen Tafeln für Logarithmen von Summen und Differenzen und in ihrer Art fast ebenso nützlich. Die Tafel gibt für das Argument \(A=\log x\) daneben \(B=\log\frac{x+1}{x-1}\). Man berechnet damit also \(\log\frac{a+b}{a-b}\) durch \textls[120]{ein einziges} Nachschlagen, wenn \(a\) und \(b\) nur durch ihre Logarithmen gegeben sind, während man sonst 4- oder 3-mal oder wenigstens (wenn man einen Hilfswinkel verwendet) zweimal nachschlagen muss. Ich brauche Ihnen nicht zu sagen, dass diese Aufgabe häufig vorkommt, bei der Auflösung ebener Dreiecke, bei denen 2 Seiten und der Winkel dazwischen gegeben sind, allgemein bei der Bestimmung von \(P\) und \(p\) aus zwei Gleichungen wie diesen:
\[
\begin{gathered}
p\sin(A+P)=a\\
p\sin(B+P)=b
\end{gathered}
\]
\noindent oder
\[
\begin{gathered}
p\cos(A+P)=a\\
p\cos(B+P)=b.
\end{gathered}
\]

Die Absicht der Zusendung ist, Sie zu fragen, ob Sie geneigt sind, diese kleine Tafel zu drucken; in diesem Fall steht sie Ihnen zur Verfügung, und ich kann, falls Sie es wünschen, auch noch ein paar Worte zur Erklärung beifügen
\clearpage\SourceLeaf{41}\HistoricalHead{34}{L}{VARIA.}
\noindent und bitte lediglich für mich und H[er]rn v. \textsc{Weidenbach} um einige Abzüge auf starkem Papier.

Wenn der Druck in hohem Format erfolgt, sodass z. B. jeweils 40 Glieder in eine Spalte kommen, so werden Sie die dadurch notwendig werdende Änderung dem Setzer leicht verständlich machen können. Die Tafel ist \textls[120]{absolut komplett}, da die Beziehung zwischen \(A\) und \(B\) wechselseitig ist, sodass, was in der ersten Spalte nicht steht, in der zweiten gesucht werden muss.

Im entgegengesetzten Fall, dass Sie die Tafel nicht drucken können, erbitte ich sie zurück, da ich, bis sich eine andere Gelegenheit findet, die Bequemlichkeit ihres Gebrauchs nicht gern entbehren möchte und nur das eine Exemplar besitze.

Die 5. Ziffer wird überall die nächstliegende sein. Die Tafel ist ursprünglich auf 7 Ziffern berechnet, und in den wenigen Fällen, in denen dies nicht ausreichte, wurden sogar 10 Ziffern zurate gezogen. . . . .

Der Titel könnte lauten:

Tafel für den Unterschied der Logarithmen von Summe und Differenz zweier Zahlen, die nur durch ihre Logarithmen gegeben sind, berechnet von H. v. \textsc{Weidenbach}.

\vspace{4\baselineskip}
\begin{center}\rule{.3\textwidth}{.4pt}\end{center}
\clearpage\SourceLeaf{42}\HistoricalHead{35}{R}{ZU DEN WEIDENBACHSCHEN TAFELN.}\HistoricalFoot{}{5*}
\begin{center}[2.]\end{center}
\noindent{\small[S.~1]}\hfill{\large\textls[200]{TAFEL}}\hfill\null
\begin{center}
um den Logarithmus von \(\frac{x+1}{x-1}\) zu finden,\\
wenn der Logarithmus von \(x\) gegeben ist,\\
von\\
Herrn v. \textsc{Weidenbach}\\
berechnet.\\
Mit einem Vorwort\\
von\\
Herrn Hofrat \textsc{Gauss}.\\[-.3\baselineskip]
\rule{6em}{.4pt}\\
Für die Astronomischen Nachrichten.\\[-.5\baselineskip]
{\tiny\rule[.5ex]{.3em}{.4pt}\hspace{.8em}\rule[.5ex]{.3em}{.4pt}}\\
COPENHAGEN,\\
Gedruckt bei dem Direktor J. \textsc{Hostrup Schultz}\\
königl. und Univers[itäts-]Buchdr[uckerei].\\
1829.
\end{center}
\noindent{\small[S.~3]}\quad Die vorliegende Tafel ist das Gegenstück zu der zuerst im Jahre 1812 veröffentlichten und seitdem oft wieder abgedruckten Tafel für die Logarithmen von Summen und Differenzen und von fast ebenso häufiger Brauchbarkeit. Der Zusammenhang der beiden Spalten ist der, dass, wenn die eine den Logarithmus von \(x\) darstellt, die andere den Logarithmus von \(\frac{x+1}{x-1}\) gibt. Diese Beziehung ist wechselseitig, und daher ist die Tafel absolut vollständig, indem man jeden positiven Logarithmus entweder in der einen oder in der anderen Spalte antrifft. Anstatt die Argumente mit 0.382 beginnen zu lassen, hätte man sie auch bei 0 beginnen und mit 0.383 enden lassen können; die Tafel wäre dann aber nicht so bequem für den Gebrauch ausgefallen.

Die Tafel ist von H[er]rn v. \textsc{Weidenbach} ursprünglich auf sieben Dezimalstellen berechnet worden, um die fünfte auf eine halbe Einheit verbürgen zu können; in den Fällen, in denen für die Entscheidung selbst sieben Ziffern noch nicht ausreichten, wurden sogar noch mehr herangezogen.
\clearpage\SourceLeaf{43}\HistoricalHead{36}{L}{VARIA.}
Man sieht leicht, dass eine Hauptanwendung der Tafel bei der so häufig vorkommenden Aufgabe stattfindet, bei der zwei unbekannte Größen \(p\), \(P\) durch zwei Gleichungen
\[
\begin{aligned}
p\cos\,(P+A)&=a\\
p\cos\,(P+B)&=b
\end{aligned}
\]
\noindent oder
\[
\begin{aligned}
p\sin\,(P+A)&=a\\
p\sin\,(P+B)&=b
\end{aligned}
\]
\noindent{\small[S.\,4]}\quad oder
\[
a\cos\,(P+A)=b\cos\,(P+B)=p
\]
\noindent oder
\[
a\sin\,(P+A)=b\sin\,(P+B)=p
\]
\noindent bestimmt werden sollen. Dazu gehört der Fall der ebenen Trigonometrie, in dem aus zwei Seiten eines Dreiecks \(a\), \(b\) und dem eingeschlossenen Winkel \(C\) die beiden anderen Winkel \(A\), \(B\) bestimmt werden sollen und in dem man bekanntlich
\[
\frac{a+b}{a-b}\cdot\mathrm{tang}\,{}^{1}\!/\!{}_{2}\,C=\mathrm{tang}\,(B+{}^{1}\!/\!{}_{2}\,C)
\]
\noindent hat; indem man hier \(a\) die größere gegebene Seite bedeuten lässt, gibt die Tafel, wenn man mit \(\log a-\log b\) in sie eingeht, ohne Weiteres den Logarithmus von \(\frac{a+b}{a-b}\), wozu man sonst, wenn man erst \(a\) und \(b\) aus den Logarithmen berechnen wollte, viermaliges Nachschlagen oder, wenn man nach der Form
\[
\frac{\dfrac{a}{b}+1}{\dfrac{a}{b}-1}
\]
\noindent rechnete, dreimaliges oder, wenn man den Hilfswinkel einführte, dessen Tangens \(\frac{a}{b}\) ist, doch zweimaliges Nachschlagen nötig hätte. Zahlenbeispiele hier beizufügen, wäre wohl überflüssig.
\begin{flushright}\textsc{Gauss}.\end{flushright}
\begin{center}\rule{.25\textwidth}{.4pt}\end{center}
\clearpage\endgroup

%% ---- begin parts/varia_09_numerisches_rechnen_044_055.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{44}\NoSourceHead
\pdfbookmark[0]{9. Praxis des numerischen Rechnens.}{de-div-varia_09_numerisches_rechnen_044_055-0}\hypertarget{de-div-varia_09_numerisches_rechnen_044_055-0}{}\zlabel{de-div-varia_09_numerisches_rechnen_044_055-0}\begin{center}{\large\textbf{9.\ Praxis des numerischen Rechnens.}}\end{center}
\begin{center}\rule{\linewidth}{0.4pt}\\[2pt]{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} IV, Altona 1862, S. 44, 50, 315.]}\\[-4pt]\rule{\linewidth}{0.4pt}\end{center}

\bigskip
\begin{center}[1.]\end{center}
\begin{center}\textsc{Schumacher} an \textsc{Gauss}.\quad Altona, 13. November 1841.\end{center}
\{.\ .\ .\ .\ .\ Ein Kuriosum muss ich noch hinzufügen. Ich sprach neulich mit \textsc{Lübsen} über Ihre bewunderswürdige Fertigkeit im numerischen Rechnen. Er gestand, dass diese Fertigkeit ihm ganz unbegreiflich sei, wenn Sie nicht eigene Vorteile dabei hätten. Auf meine Frage, welche Vorteile er meine, nannte er die — biquadratischen Reste. Es war dies kein Scherz, wie mitunter Personen witzig zu sein glauben, wenn sie irgendeine ungereimte Behauptung aus der Luft greifen, sondern sein voller Ernst.\ .\ .\ .\ .\ .\}

\bigskip\bigskip
\begin{center}[2.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, den 6. Januar 1842.\end{center}
.\ .\ .\ .\ .\ In einem früheren Brief erwähnten Sie \textsc{Lübsens} Meinung von der mir zugeschriebenen Fertigkeit im numerischen Rechnen. Die biquadratischen Reste haben, speziell betrachtet, freilich \textls[120]{gar nichts} damit zu schaffen, aber meine jetzt fast 50-jährigen Beschäftigungen mit der höheren Arithmetik überhaupt haben allerdings insofern einen großen Anteil daran, als dadurch von selbst vielerlei Zahlenbeziehungen in meinem Gedächtnis unwillkürlich hängen geblieben sind, die beim Rechnen oft zustattenkommen. Z. B. solche Produkte wie \(13\times29=377\), \(19\times53=1007\) und dergl[eichen] schaue ich unmittelbar an, ohne mich zu besinnen, und bei anderen, die sich aus solchen sogleich ableiten lassen, ist des Besinnens so wenig, dass ich mich dessen
\clearpage\SourceLeaf{45}\HistoricalHead{38}{L}{VARIA.}
\noindent kaum selbst bewusst werde. Übrigens habe ich niemals Rechenfertigkeit absichtlich irgendwie \textls[120]{kultiviert}, sonst hätte sie sich ohne Zweifel viel weiter treiben lassen; ich lege darauf gar keinen Wert, außer insofern sie \textls[120]{Mittel}, nicht aber Zweck ist. . . . .

\bigskip\Needspace{13\baselineskip}
\begin{center}[3.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 3. October 1844.\end{center}
\indent . . . . für mich ist immer das Subtrahieren etwas bequemer als das Addieren (beim Rechnen, mitunter auch in anderen Dingen). Obgleich der Unterschied sehr gering ist, so steht er doch als Faktum bei mir seit 50 Jahren fest: aber erst heute, da Sie sagen, dass es bei Ihnen umgekehrt sei, habe ich darüber nachgedacht, was wohl bei mir der Grund dafür sein möge: Ich glaube, es ist folgender. Ich bin gewohnt, wenn zwei übereinanderstehende Zahlen addiert oder subtrahiert werden sollen, \textls[120]{immer} die Summe oder die Differenz sogleich von links nach rechts niederzuschreiben. Allen meinen Schülern, die sich Rechenfertigkeit erwerben wollten, habe ich immer gleich anfangs empfohlen, sich daran zu gewöhnen (was in \textls[120]{sehr} kurzer Zeit geschieht), und alle ohne Ausnahme haben es mir nachher sehr gedankt. Der Vorteil davon besteht darin, dass jeder, der kein Jude ist, viel geläufiger und kalligraphischer von links nach rechts schreibt als umgekehrt, und auf ein zierliches Ziffernschreiben und darauf, dass die Ziffern immer recht ordentlich untereinander und nebeneinander stehen, kommt ja sehr viel an.

Dies vorausgesetzt, beantwortet sich obige Frage nun so: Während man Summe oder Differenz von links nach rechts schreibt, muss man immer zugleich die folgenden Ziffern berücksichtigen, die es beim Addieren nötig machen können, eine um 1 größere, beim Subtrahieren eine um 1 kleinere Zahl zu schreiben. Diese \textls[120]{Berücksichtigung} wird nun zwar bald so mechanisch, dass man gar nicht daran denkt, immer aber bleibt \textls[120]{sie} beim Subtrahieren ein klein wenig einfacher als beim Addieren: z. B. wird addiert

\medskip
\noindent\hspace*{8em}387\ .\ .\ .\\
\hspace*{8em}218\ .\ .\ .\ so kann die Summe 605 oder 606 sein,
\clearpage\SourceLeaf{46}\HistoricalHead{39}{R}{PRAXIS DES NUMERISCHEN RECHNENS.}
\noindent wird subtrahiert, so kann die Differenz 169 oder 168 sein; allein die Entscheidung hängt beim Subtrahieren nur von Gleichheit oder Ungleichheit der übereinanderstehenden folgenden Ziffern ab, beim Addieren aber davon, ob die Summe der übereinanderstehenden die 9 überschreitet, und das Erstere ist einfacher als das andere. Mit Worten ausgedrückt\SourceUncertain{,}{.} würde der Entscheidungsgrund lauten:

Beim Subtrahieren: wenn (von der betreffenden Stelle nach rechts fortschreitend und die übereinanderstehenden Ziffern immer als ein Paar bildend betrachtet) --- \textls[120]{das erste ungleiche} Paar die größere Ziffer \(\left|\begin{array}{@{}c@{}}\text{\scriptsize oben}\\[-3pt]\text{\scriptsize unten}\end{array}\right|\) hat, tritt \(\left|\begin{array}{@{}c@{}}\text{\scriptsize keine}\\[-3pt]\text{\scriptsize eine}\end{array}\right|\) Verminderung um eine Einheit ein.

Beim Addieren: wenn [für] das erste Paar, welches eine von 9 verschiedene Summe gibt, diese Summe \(\left|\begin{array}{@{}c@{}}\text{\scriptsize größer}\\[-3pt]\text{\scriptsize kleiner}\end{array}\right|\) ist als 9, tritt \(\left|\begin{array}{@{}c@{}}\text{\scriptsize eine}\\[-3pt]\text{\scriptsize keine}\end{array}\right|\) Vergrößerung um eine Einheit ein.\ .\ .\ .\ .\ .

\bigskip\bigskip
\begin{center}\rule{.62\textwidth}{.4pt}\\[2pt]{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} III, Altona 1861, S. 382 ff.]}\\[-2pt]\rule{.62\textwidth}{.4pt}\end{center}
\begin{center}[4.]\end{center}
\begin{center}\textsc{Schumacher} an \textsc{Gauss}.\quad Junius 30. 1840.\end{center}
\SourceUncertain{[}{\{}.\ .\ .\ .\ Es war hier ein Kopfrechner \textsc{Dahse}, der mitunter auffallende Beweise seines Talents gab, mitunter aber auch sich bedeutend verrechnete, was zu seinem Glück seltener als das Erste vorkam. Vorzugsweise gern zog er im Kopf die fünfte (rationale) Wurzel aus, weil er bemerkt hatte, dass bei der fünften Potenz die Einer dieselben wie bei der Wurzel sind. Ich sah, dass bei unserem Zahlensystem die \((4n+1)\)te Potenz dieselben Einer wie die Wurzel hat, ein Satz, von dem der seinige nur ein einzelner Fall (für \(n=1\)) ist. Lässt sich dies einfach beweisen?

Von Mathematik versteht er übrigens nichts, und \textsc{Petersen} hat sich vergeblich bemüht, ihm nur die ersten Elemente beizubringen. Jetzt ist er einem Hoboisten oder Unteroffizier beim Hamburger Militär in die Hände gefallen, der mit ihm herumreist und von seinen Kunststücken lebt, obgleich ich nicht recht begreife, warum die Leute Geld ausgeben, um ihn im Kopf rechnen \textls[120]{zu sehen}. Wenn man aus glaubwürdigen Zeugnissen weiß, dass er es kann, so erfährt man durch die Vorführung nichts Neues. Man sieht einen
\clearpage\SourceLeaf{47}\HistoricalHead{40}{L}{VARIA.}
\noindent jungen Menschen mit einem einfältigen Gesicht, der nach einiger Zeit die verlangten Zahlen ausspricht.\ .\ .\ .\ .\}

\bigskip\Needspace{13\baselineskip}
\begin{center}[5.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 6. Julius 1840.\end{center}
.\ .\ .\ .\ Genügender kann ich Ihnen auf Ihre zweite Frage Antwort geben: 1) Wenn \(a\) eine durch 5 nicht teilbare ganze Zahl ist, so ist \(a^4\equiv1\) (mod. 5); dies wird bekanntlich gelesen: \(a^4\) ist kongruent 1 nach dem Modul 5, und bedeutet (vgl. \S\ 1 der \textit{Disq. Ar.}), dass \(a^4-1\) durch 5 teilbar ist. Kongruenz hat sehr große Analogie mit Gleichheit, und unzählige Sätze, die für das Gleichsein gelten, gelten auch für das Kongruentsein. Also z. B., wenn \(a\equiv b\), \(c\equiv d\), so ist auch \(ac\equiv bd\), alles nach \textls[120]{einem und demselben} beliebigen Modul. So mögen Sie obigen Satz \(a^4\equiv1\) (mod. 5) als ein \textls[120]{Faktum} annehmen, für das es genügt, es bloß für \(a\equiv1,\ 2,\ 3,\ 4\) erkannt zu haben. Allgemeiner ist es ein konkreter Fall des sogenannten \textsc{Fermat}schen Satzes (jetzt ein trivialer ABC-Satz), dass allgemein \(a^{p-1}\equiv1\) (mod.\,\(p\)), wenn \(p\) eine beliebige \textls[120]{Primzahl} und \(a\) durch \(p\) nicht teilbar ist.

2) Es ist also auch \(a^{4n}\equiv1\) (mod. 5), wenn \(n\) eine beliebige nichtnegative ganze Zahl ist.

3) Daher auch \(a^{4n+1}\equiv a\) (mod. 5).

Alles dies gilt für jedes \(a\), das durch 5 nicht teilbar ist; offenbar gilt aber (3) auch für den Fall, dass \(a\) durch 5 teilbar ist, also allgemein für \textls[120]{alle} ganzen Zahlen \(a\).

4) Offenbar ist auch \(a^k\equiv a\) (mod. 2), wenn \(a\) eine beliebige ganze Zahl und \(k\) eine positive ganze Zahl ist. Denn offenbar ist jede Potenz einer geraden Zahl gerade, die einer ungeraden ungerade.

5) Wir haben also \(a^{4n+1}\equiv a\) \textls[120]{sowohl} nach mod. 5 \textls[120]{als} nach mod. 2, daraus nach einem anderen ABC-Satz

6) \(a^{4n+1}\equiv a\) (auch mod. 10).

Nämlich \(a^{4n+1}-a\) ist jedes Mal \textls[120]{sowohl} durch 5 \textls[120]{als} durch 2, mithin \textls[120]{auch} durch 10 teilbar.

Entschuldigen Sie diese Ausführlichkeit. Ich schließe aus Ihrer Frage, dass Sie mit der höheren Arithmetik \textls[120]{ganz} unbekannt sind, und wünschte, Ihnen
\clearpage\SourceLeaf{48}\HistoricalHead{41}{R}{PRAXIS DES NUMERISCHEN RECHNENS.}\HistoricalFoot{XII.}{6}
\tolerance=9999\emergencystretch=6em
\noindent nachzuweisen, dass in ihren ersten Teilen nicht bloß \textls[120]{gar} \penalty0 \textls[120]{nichts} \textls[120]{Abschreckendes}, sondern ohne alle Mühe die \textls[120]{Quelle} \penalty0 \textls[120]{mannigfaltigen} \penalty0 \textls[120]{Genusses} zu finden ist, wozu ich Sie gern einladen wollte. . . . .

\bigskip\bigskip
\begin{center}\rule{.8\textwidth}{.4pt}\\[1pt]{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} V, Altona 1863, S. 296 ff., S. 302.]}\\[-6pt]\rule{.8\textwidth}{.4pt}\end{center}

\begin{center}[6.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 10. April 1847.\end{center}
\noindent\hspace*{\parindent}. . . . . Was durch Briefe oder öffentliche Blätter [über \textsc{Dase}] zu meiner Kenntnis gekommen ist, enthält eigentlich noch gar kein Zeugnis \textls[120]{für} \penalty0 \textls[120]{eine} \penalty0 \textls[120]{ganz} \penalty0 \textls[120]{außerordentliche} \penalty0 \textls[120]{Rechenfertigkeit}. Man muss hier zwei Dinge unterscheiden: ein bedeutendes Zahlengedächtnis und eigentliche Rechenfertigkeit. Dies sind eigentlich zwei ganz voneinander unabhängige Eigenschaften, die verbunden sein können, es aber nicht immer sind. Es kann einer ein sehr starkes Zahlengedächtnis haben, ohne gut rechnen zu können, wie z. B. der \textsc{Hirsch Dänemark}, auch ein anderer wandernder Jude, dessen Namen ich vergessen habe. Umgekehrt kann jemand eine überlegene Rechenfertigkeit haben, ohne ein ungewöhnlich starkes Zahlengedächtnis. Das Letztere besitzt H[er]r \textsc{Dase} ohne Zweifel in eminentem Grad; ich gestehe aber, dass ich darauf sehr wenig Wert legen kann. Rechenfertigkeit kann nur danach eingeschätzt werden, ob jemand \textls[120]{auf} \penalty0 \textls[120]{dem} \penalty0 \textls[120]{Papier} ebenso viel oder mehr leistet als andere. Ob dies bei H[er]rn \textsc{Dase} der Fall ist, weiß ich nicht; nur wenn er, um zwei Zahlen, jede von 100 Ziffern, miteinander im Kopf zu multiplizieren, \(8\,{}^{3}\!/\!_{4}\) Stunden braucht, so ist dies doch am Ende eine törichte Zeitverschwendung, da ein einigermaßen geübter Rechner dasselbe auf dem Papier in \textls[120]{viel} kürzerer, in weniger als der halben Zeit leisten könnte. Als Beweis eines stupenden Zahlengedächtnisses --- aber hat man denn die \textls[120]{Richtigkeit} seiner Rechnung kontrolliert? --- ist jene Leistung allerdings etwas Außerordentliches; psychologisch recht interessant könnte es aber erst dadurch werden, dass man sich ein ganz adäquates Bild von dem machen könnte, was dabei in seinem Geist vorgeht. Schwerlich wird der H[er]r \textsc{Dase} uns [die] dazu nötige Erklärung geben können, worüber ich aber weit
\tolerance=1000\emergencystretch=3em
\clearpage\SourceLeaf{49}\HistoricalHead{42}{L}{VARIA.}
\noindent davon entfernt wäre, ihm einen Vorwurf zu machen. Denn in der Tat habe ich bei mir selbst manche Erfahrungen gemacht, die mir selbst rätselhaft bleiben. Eine davon ist folgende. Ich fange zuweilen, wenn ich zu Fuß einen gewissen Weg mache, an, in Gedanken die Schritte zu zählen (nebenbei bemerkt, immer taktmäßig zu gehen, so:
\begin{center}\begin{tabular}{@{}l@{\qquad\quad}l@{}}
eins eins eins eins eins & eins eins eins eins eins\\
zwei zwei zwei zwei zwei & \hspace*{6em}\&c.)
\end{tabular}\end{center}
\noindent So zähle ich weiter bis hundert und fange dann wieder bei 1 an. Aber all dies tue ich, wenn es einmal eingeleitet ist, \textls[120]{unbewusst} von selbst; ich denke an ganz andere Dinge, beachte allerlei mir Auffallendes mit Aufmerksamkeit --- nur \textls[120]{sprechen} darf ich nicht dazwischen --- und erst nach einiger Zeit werde ich wieder gewahr, dass ich noch immer im Takt weiterzähle, z. B.
\begin{center}neun\textbar und\textbar sieb\textbar zig\textbar neun\textbar\quad und\textbar neun\textbar und\textbar sieb\textbar zig\end{center}
\noindent und immer richtig, natürlich aber ohne zu wissen, ob oder wie oft ich durch hundert gegangen bin.

Ähnliches gilt beim Sekundenzählen (nur dass hier nicht zehn---zehn vereinigt werden, sondern einfach bis sechzig gezählt wird); auch hier kann ich an ganz andere Dinge denken, beobachten, schreiben, auf und ab gehen --- nur nicht \textls[120]{sprechen}! Übrigens hat, wenn ich nicht irre, \textsc{Lalande} diese Fertigkeit von jedem praktischen Astronomen verlangt, auch ohne das \textls[120]{Sprechen} auszuschließen. \textbf{So} kann ich es, wie gesagt, \textls[120]{nicht}. Ich weiß auch niemanden, der es kann. Ich erwähne die Sache hier nur, weil das Zählen bei mir durchaus \textls[120]{unbewusst} sein kann.

\bigskip\Needspace{13\baselineskip}
\begin{center}[7.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 16. April 1847.\end{center}
In Nro. 589 der A[stronomischen] N[achrichten] führen Sie die Berechnung von \(\pi\), mein teuerster Freund, als Ihnen von \textsc{Dase} mitgeteilt an. Sie scheinen also nicht gewusst zu haben (was ich selbst auch erst heute bemerkt oder, nachdem ich es vielleicht früher vergessen hatte, \textls[120]{wieder} bemerkt habe), dass das Resultat der \textsc{Dase}schen Rechnung schon vor mehreren Jahren gedruckt worden ist; lesen Sie nur
\clearpage\SourceLeaf{50}\HistoricalHead{43}{R}{PRAXIS DES NUMERISCHEN RECHNEMS.}\HistoricalFoot{}{6*}
\noindent freundlicherweise in \textsc{Crelles} Journal 27, S. 198 nach. Da derselbe, wie dort bemerkt ist, auch in Wien mit seinen Vorführungen nicht einmal seine Kosten gedeckt hat, so scheint meine Besorgnis, dass es in Göttingen ebenso gehen werde[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{Dase} hatte die Absicht, Göttingen zu besuchen, um \textsc{Gauss} seine Aufwartung zu machen und sich dort hören zu lassen, siehe den Brief von \textsc{Schumacher} vom 7. April 1847.]}\endgroup], dadurch eine Bestätigung zu erhalten. Wenn es hier wenigstens \textls[120]{sehr wahrscheinlich} ist, dass seine Erwartung nicht erfüllt werden wird, so ist dagegen ein ähnlicher Ausgang in Bezug auf seine anderen Zwecke[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{\textsc{Gauss} sollte seinen Rat geben, wie \textsc{Dase} »große und wirklich nützliche Rechnungen machen« könne; Brief von \textsc{Schumacher} vom 13. April 1847.]}\endgroup] \textls[120]{gewiss}. Ich habe hin und her überlegt, weiß ihm aber keine seinen Kräften angemessene Arbeit nachzuweisen, denen die in Ihrem Brief erwähnten Qualifikationen beigelegt werden könnten. Noch viel weniger aber eine solche, die für ihn irgendein greifbares Resultat ergeben könnte. Ich für meine Person wünschte wohl, dass die Faktorentafel, die \textsc{Burckhardt} bekanntlich bis 3 Millionen geliefert hat, weiter fortgesetzt würde. Allein

1) ist dazu eine besonders große Rechenfertigkeit keineswegs erforderlich, und einer, der nur sehr mäßige Fertigkeit besitzt, wird die Arbeit ebenso gut, ja auch beinahe ebenso schnell machen können.

2) Existiert wirklich schon ein M[anu]s[kri]pt, eine solche Fortsetzung bis 6 Millionen, welches Mspt. sich bei der Akademie in Berlin befindet; es scheint aber nicht, dass diese geneigt ist, die Druckkosten dafür aufzuwenden. In der Tat ist auf eine irgend nennenswerte Anzahl von Käufern wenig zu rechnen, noch weniger auf ein Honorar für den, der eine ähnliche Arbeit ausführt.

Ich selbst habe in meinem Leben sehr viele und zum Teil sehr große Rechnungen ausgeführt, auch zuweilen dabei einige fremde Hilfe in Anspruch genommen; ich wüsste mich aber kaum eines Falles zu erinnern, in dem die Hilfe von jemandem, der \textls[120]{bloß} mechanische Rechenfertigkeit gehabt hätte --- mochte diese auch noch so groß gewesen sein --- mir von irgendeinem Nutzen hätte sein können.

\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent Ich selbst werde schwerlich jemals noch Arbeiten auf mich nehmen, bei denen ich mechanischen Rechnern Beschäftigung geben könnte. . . . . . .
\clearpage\SourceLeaf{51}\HistoricalHead{44}{L}{VARIA.}
\begin{center}[7.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Zacharias Dase}.\end{center}
{\small\begin{center}\rule{.8\textwidth}{.4pt}\\[2pt]
Aus dem \textls[120]{Vorwort} zu den \textit{Factoren-Tafeln \SourceUncertain{fur}{für} alle Zahlen der Siebenten Million von Zacharias Dase}, Hamburg 1862, \textsc{Perthes-Besser} \& \textsc{Mauke}.\\[-2pt]
\rule{.8\textwidth}{.4pt}\end{center}}
\noindent\hspace*{10em}Mein lieber Herr \textsc{Dase}\SourceUncertain{!}{'}\par
Ich habe keine Bedenken, Ihrem Wunsch gemäß das, was ich Ihnen über Faktorentafeln mündlich erklärt habe, hier schriftlich zu wiederholen.

Das Bedürfnis, vorliegende Zahlen in ihre Faktoren zu zerlegen oder die Unmöglichkeit der Zerlegbarkeit zu erkennen, tritt bei jedem, der sich viel mit Zahlenrechnungen zu beschäftigen hat, sehr häufig auf. Bei kleinen Zahlen sieht jeder, der einige Fertigkeit im Rechnen hat, die Beantwortung einer solchen Frage sogleich unmittelbar, bei größeren mit mehr oder weniger Mühe; diese Mühe wächst aber, wenn die Zahlen größer werden, in steigendem Verhältnis, sodass auch einem sehr geübten Rechner dazu Stunden, ja ganze Tage für eine einzige Zahl erforderlich werden können, und bei noch größeren Zahlen die Ermittlung durch spezielle Rechnung zuletzt als ganz undurchführbar gelten muss. Sind aber ein für alle Mal Tafeln berechnet, so geben sie, soweit sie reichen, die Antwort unmittelbar, die Zahl mag klein oder groß sein. In dieser Erkenntnis hat man schon vor langer Zeit angefangen, solche Tafeln herauszugeben und immer mehr zu erweitern. Als die eigentlichen Epochen müssen folgende Zeitpunkte betrachtet werden:

\par\noindent\hangindent=6.2em\hangafter=1\hspace*{3em}1658 Faktorentafel in \textsc{Rahn}s \textit{deutscher Algebra} bis 24000[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{Johann Heinrich Rahn}, \textit{Teutsche Algebra oder algebraische Rechenkunst usw.}, Zürich 1659.]}\endgroup].\par
\noindent\hangindent=6.2em\hangafter=1\hspace*{3em}1668 \textsc{Pell}s bis 100000 erweiterte Tafel in der englischen Übersetzung dieses Werks[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{\textit{An Introduction to Algebra}, translated out of the High-Dutch into English by \textsc{Thomas Brancker}, augmented by D. P. [= Dr. \textsc{Pell}], London 1668.]}\endgroup].\par
\noindent\hangindent=6.2em\hangafter=1\hspace*{3em}1776 \textsc{Felkel}s Tafel bis 336\,000[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{\textsc{Anton Felkel}, \textit{Tafel aller einfachen Factoren der durch 2, 3, 5 nicht theilbaren Zahlen von 1 bis 10000\,000}. I. Theil. Enthaltend die Factoren von 1 bis 144\,000. Wien 1776 (auch mit lateinischem Titel). Der zweite (bis 336\,000 reichende) und der dritte (bis 408\,000 reichende) Teil der \textsc{Felkel}schen Tafel ist zwar veröffentlicht, jedoch im Jahre 1788 vernichtet und zu Patronenpapier verarbeitet worden; es gibt nur ganz wenige Exemplare; vgl. weiter unten im Text.]}\endgroup].
\clearpage\SourceLeaf{52}\HistoricalHead{45}{R}{PRAXIS DES NUMERISCHEN RECHNENS.}
1811 \textsc{Chernacs} Tafel für die vollständige erste Million[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{L. \textsc{Chernac}, \textit{Cribum arithmeticum}, Daventriae 1811 (vgl. \textsc{Gauss}' Werke II, S. 181, 182).]}\endgroup].

1814 und 1816 \textsc{Burckhardts} Tafel für die zweite und dritte Million[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{J. K. \textsc{Burckhardt}, \textit{Tables des Diviseurs pour tous les nombres du 1., 2. et 3. million.} Paris 1814—1817. Vgl. \textsc{Gauss}' Werke II, S. 183—186].}\endgroup].

Dies sind vollständig die bisherigen \textls[120]{Originalarbeiten}, die, soweit sie \textls[120]{gedruckt} sind, Gemeingut des Publikums geworden sind.

Diejenigen zwischen diese Zeitpunkte fallenden Publikationen, die \textls[120]{nicht} Originalarbeiten sind, hier anzuführen, würde überflüssig sein\SourceUncertain{,}{.} zumal da sie fast unzählbar sind. Sie unterscheiden sich meistens nur durch die verschiedenen Formen. So ist z. B. \textsc{Pells} Tafel (die zumindest in Deutschland überaus selten ist) vielfach wieder abgedruckt worden, z. B. in \textsc{Lamberts} Supplementen[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{J. H. \textsc{Lambert}, \textit{Zusätze zu den logarithmischen und trigonometrischen Tabellen u.\,s.\,w.}, Berlin 1770. Eine lateinische Übersetzung hiervon von A. \textsc{Felkel} erschien unter dem Titel: J. H. \textsc{Lambert}, \textit{Supplementa tabularum logarithmicarum et trigonometricarum}, curante A. \textsc{Felkel}, Olisipone 1798.]}\endgroup], wo jedes Mal nur der kleinste Faktor angegeben ist, in \textsc{Vegas} Tafeln[\begingroup\GaussNewcommand{\thefootnote}{\textdagger)}\footnotemark\GaussNewcommand{\thefootnote}{[\textdagger)}\footnotetext{G. \textsc{Vega}, \textit{Tabulae logarithmico-trigonom.}, Leipzig 1797. Vgl. im Übrigen die auf Faktorentafeln bezüglichen Angaben in L. E. \textsc{Dickson}, \textit{History of the theory of numbers}, vol. I, Washington 1919, S. 347\,ff. und in der Vorrede von F. \textsc{Rudio} zu L. \textsc{Euler}, Opera omnia ser. \textit{I}, vol. 3, \textit{Comm. arithm. II}, Leipzig 1917, S.\,X\,ff.}\endgroup], wo alle Faktoren angegeben sind. Auf den letzten Umstand legt ein Sachkenner durchaus gar keinen Wert und sieht die Konzentrierung auf einen viel kleineren Raum, die möglich ist, wenn nur der kleinste Faktor gegeben wird, als einen viel wichtigeren Vorteil an. \textsc{Chernacs} Tafel gibt alle Faktoren; \textsc{Burckhardt} gibt in den angeführten beiden Tafeln nur den kleinsten und hat 1817 auch die erste Million in derselben handlichen Gestalt nachgeliefert.

Ziemlich viele Originalarbeiten, die nicht publiziert sind, fallen zwischen jene Zeitpunkte. Sie liefern den Beweis, wie viele Personen das Bedürfnis nach solchen Tafeln verspürt haben und dass es allerdings schwierig ist, berechnete Tafeln, die immer nur einen mäßigen Käuferkreis haben, zur Veröffentlichung zu bringen. So hatte z. B. \textsc{Obereit} die Tafel bis 500000 berechnet und in \textsc{Lamberts} Hände gelegt; \textsc{Rosenthal} eine bis 750\,000, die in \textsc{Kästners} Händen war[\begingroup\GaussNewcommand{\thefootnote}{\textdagger\textdagger)}\footnotemark\GaussNewcommand{\thefootnote}{[\textdagger\textdagger)}\footnotetext{Vgl. hierzu in J. H. \textsc{Lambert}, \textit{Deutscher gelehrter Briefwechsel}, herausgegeben von \textsc{Joh. Bernoulli}, \textbf{5}, Berlin und Leipzig 1787, die Briefe von \textsc{Stamford}, \textsc{Rosenthal}, \textsc{Felkel} und \textsc{Hindenburg}.]}\endgroup]; \textsc{Felkel} hatte die Tafel im Manuskript bis 2 Millionen fertig, und der
\clearpage\SourceLeaf{53}\HistoricalHead{46}{L}{VARIA.}
\noindent Druck war bis 408\,000 fortgeschritten, dann aber eingestellt worden, und die ganze Auflage wurde bis auf wenige Exemplare des bis 336\,000 gehenden Teils vernichtet, von denen die hiesige Bibliothek eines besitzt. Was aus jenen Manuskripten geworden ist (das \textsc{Felkel}sche hatte \textsc{Felkel} noch 1798, als er in Lissabon lebte), ist unbekannt. \textsc{Burckhardt} selbst erklärt, dass wenig Zeit erforderlich wäre, sein eigenes Manuskript bis 6 Millionen zu vollenden, was aber nicht geschehen ist, da \textsc{Burckhardt} in den 20er Jahren [1825] gestorben ist. \textsc{Felkel} hatte gleich anfangs seinen Plan auf 10 Millionen ausgedehnt, was sogar auf dem Titel des oben erwähnten Werkes (von 1776) steht; in einer späteren Nachricht aus Lissabon ist sogar von 24\,600\,000 die Rede, obwohl man nicht mit Gewissheit erkennt, ob hier nicht vielleicht durch einen Druckfehler eine Null zu viel gesetzt ist.

Die wichtigste Arbeit dieser Art ist aber das Manuskript, das die 4., 5. und 6. Million (also vor 3000000 bis 6000000) enthält und von Herrn \textsc{Crelle} vor mehreren Jahren der Berliner Akademie zur Verwahrung übergeben worden ist. Gegen Untergang ist es also geschützt, und ich zweifle nicht, dass es über kurz oder lang auch publiziert werden wird[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vgl. hierzu noch die folgende Stelle aus dem Brief von \textsc{Gauss} an \textsc{Schumacher} vom 25. Januar 1842 (Briefwechsel, Bd. IV, S. 54): »dagegen wünschte ich sehr, dass die Faktorentafel von 3\,000\,000 bis 6\,000\,000, deren Berechnung \textsc{Crelle} veranlasst und deren Manuskript er der Berliner Akademie übergeben hat, gedruckt wird«. Tatsächlich ist dieses Manuskript nicht gedruckt worden.]}\endgroup].

In diesem Vertrauen ist also in meinen Augen das zunächst Wünschenswerte, dass auch die vier Millionen von 6000000 bis 10\,000\,000 bearbeitet werden, natürlich unbeschadet einer künftigen noch weiteren Fortsetzung, sofern Kräfte zur Ausführung vorhanden sind. Sie selbst besitzen mehrere dazu erforderliche Eigenschaften in besonderem Grade, eine ausgezeichnete Fertigkeit und Sicherheit in der Handhabung der arithmetischen Operationen und, wie Sie schon in mehreren Fällen bewiesen haben, eine unverwüstliche Beharrlichkeit und Ausdauer\ \ Sollten Sie also durch Unterstützung der begüterten, den wissenschaftlichen Bestrebungen freundlich gesinnten Bürger Ihrer Vaterstadt oder auf andere Weise in den Stand gesetzt werden, sich einer solchen Arbeit zu unterziehen, so könnte dies den Freunden der Arithmetik nur angenehm sein.

Um jedoch alles auf sein gehöriges Maß zurückzuführen und nicht übertriebene Erwartungen zu wecken, darf ich auch die Kehrseite nicht verschweigen.
\clearpage\SourceLeaf{54}\HistoricalHead{47}{R}{PRAXIS DES NUMERISCHEN RECHNENS.}
Was den Nutzen betrifft, so darf nicht unbemerkt bleiben, dass das Bedürfnis\SourceUncertain{,}{.} die Faktoren zu ermitteln, bei großen Zahlen lange nicht so oft vorkommt wie bei kleineren. Man braucht also die Tafeln bis 100\,000 viel häufiger als die folgenden Hunderttausende; ebenso die erste Million viel häufiger als die folgenden 9, wenn sie erst einmal alle vorliegen. Es muss aber dagegen auch in Erwägung gezogen werden, dass es, wenn nun doch bei einer sehr großen Zahl ein solches Bedürfnis eintritt, (wie schon oben bemerkt wurde) so gut wie unmöglich wird, dieses ohne Tafeln zu befriedigen\SourceUncertain{,}{.} während man es bei kleineren Zahlen mit einigem Zeitaufwand doch möglich machen könnte\SourceUncertain{,}{.} ohne Tafeln fertig zu werden.

Zweitens muss ich auf das Bestimmteste erklären, dass ein Absatz der Tafeln durch Verkauf niemals ausreichen wird, die Kosten zu decken. Ein Buchhändler\SourceUncertain{,}{.} der sie in Verlag nimmt, kann gewiss kein Honorar zahlen, ja er wird vielleicht nicht einmal die Druckkosten gedeckt sehen, und es wird also auch auf dieser Seite einiger Unterstützung bedürfen. Man muss hoffen, dass, soweit Privatmittel nicht ausreichen, die eine oder andere Akademie hilfreich die Hand bieten wird.

Für wichtig halte ich noch, dass Sie, wenn Sie die Arbeit unternehmen, das Manuskript gleich so einrichten, wie es ohne jede Abänderung demnächst gedruckt werden soll. Unbedingt halte ich hier die Einrichtung der \textsc{Burckhardt}schen Tafel für die beste.

Endlich mache ich Sie noch darauf aufmerksam, dass \textsc{Burckhardt} bei der Ausführung seiner Arbeit mehrere \textls[120]{sehr} wichtige Erleichterungsmittel angewandt hat, ohne die das Geschäft \textls[120]{viel} beschwerlicher und zeitraubender wäre. Sie finden diese erwähnt in der Vorrede von \textsc{Burckhardt}s Tafeln und vielleicht noch etwas deutlicher in meiner Anzeige dieser Tafeln, Göttingische Gelehrte Anzeigen 1814, S. 1758 [Werke II, S. 183, 184]. Auch werden Sie noch allerlei Sie vielleicht interessierende Bemerkungen in den Göttingischen Gelehrten Anzeigen 1812, S. 477 [Werke II, S. 180, 181] und 1816 S. 1776 [Werke II, S. 184, 185] finden, wo \textsc{Chernac}s Tafeln und \textsc{Burckhardt}s dritte Million angezeigt sind.

Göttingen, den 7. Dezember 1850.

\begin{flushright}Ihr ergebenster\\
C. F. \textsc{Gauss}.\end{flushright}
\clearpage\SourceLeaf{55}\HistoricalHead{48}{L}{VARIA.}
\begin{center}BEMERKUNG.\end{center}

Zu der Angabe von \textsc{Gauss} (oben S. 45), die \textsc{Pell}sche Tafel sei in \textsc{Lamberts} \textit{Zusätzen} wieder abgedruckt, vgl. man die Einleitung \textsc{Lamberts} S. 3—7. \SourceUncertain{Ubrigens}{Übrigens} hat \textsc{Gauss} das \textsc{Lambert}sche Tafelwerk schon sehr früh besessen; das im \textsc{Gauss}archiv befindliche Exemplar der \textit{Zusätze} zeigt den eigenhändigen Namenseintrag

\begin{center}\rule{0.2\textwidth}{0.4pt}\\[2pt]{\Large\TextFraktur{K. Gau\ss.} 1793.}\\[-2pt]\rule{0.2\textwidth}{0.4pt}\end{center}

\noindent und enthält noch zahlreiche handschriftliche Notizen von \textsc{Gauss}.

Von \textsc{Dase} erschienen die folgenden Tafelwerke:

\begin{center}\adjustbox{max width=\linewidth}{\begin{tabular}{@{}r@{\ }l@{\ }l@{}}
I. & Faktoren-Tafel für alle Zahlen der & siebenten Million, 1862,\\
II. & \hspace*{6em}desgl. & achten Million, 1863,\\
III. & \hspace*{6em}desgl. & neunten Million, ergänzt von H. \textsc{Rosenberg}, 1865
\end{tabular}}\end{center}

\noindent alles im Verlag von W. \textsc{Mauke}, Hamburg. Eine Anzeige dieser Tafeln befindet sich in den Astronomischen Nachrichten, Bd. 57, 1862, Nr. 1345, Sp. 11, wo es heißt: »Diese auf Anraten und den Wunsch von \textsc{Gauss} berechneten Tafeln haben dieselbe Einrichtung wie die \textsc{Burckhardt}schen und schließen sich als Fortsetzung an diese und an die von \textsc{Crelle} berechneten Faktorentafeln an, von denen die letzteren jedoch noch nicht veröffentlicht sind.«

\hfill\textsc{Schlesinger}.
\clearpage\endgroup

%% ---- begin parts/varia_10_variationsrechnung_056_059.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{56}\NoSourceHead\HistoricalFoot{XII.}{7}
\pdfbookmark[0]{10. Drei Notizen zur Variationsrechnung.}{de-div-varia_10_variationsrechnung_056_059-0}\hypertarget{de-div-varia_10_variationsrechnung_056_059-0}{}\zlabel{de-div-varia_10_variationsrechnung_056_059-0}\begin{center}{\large\textbf{10. Drei Notizen zur Variationsrechnung.}}\end{center}
\begin{center}[1.]\end{center}
\noindent\rule{\textwidth}{.4pt}
\begin{center}\small [Aus Handbuch 16, Bb, Den astronomischen Wissenschaften gewidmet, November 1801, S. 107.]\end{center}
\noindent\rule{\textwidth}{.4pt}

\begin{center}\textls[120]{Der homogene Körper der größten Attraktion.}\end{center}
Man \SourceUncertain{übersieht}{übersicht} leicht, dass jedes Teilchen an seiner Oberfläche gleich starke Anziehung beitragen muss. Daher entsteht der Körper durch Umdrehung einer Kurve, deren Gleichung
\[
\frac{\cos u}{rr}=\frac{1}{A^2}\,\mbox{[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup]}.
\]
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{In der Handschrift ist die rechts vom Gleichheitszeichen auftretende Konstante mit \(A\) bezeichnet; will man aber mit den folgenden Formeln für die Masse und Anziehung in Übereinstimmung bleiben, so muss man die im Text angebrachte Änderung der Bezeichnung vornehmen.]}\endgroup
\begin{center}
\begin{tabular}{@{}r@{}l|c@{}l@{}}
\multicolumn{2}{@{}l|}{Hiernach wird, die Dichtigk[eit] \(=1\) gesetzt,} & \multicolumn{2}{l@{}}{\ bei der Kugel vom Halbmesser \(r\)}\\
die Masse dieses Körpers \(=\) & \(\dfrac{4\pi A^3}{15}\) & \(\dfrac{4\pi r^3}{3}\) & \\[1ex]
die Anziehung \(=\) & \(\dfrac{4\pi A}{5}\) & \(\dfrac{4\pi r}{3}\) & \ an der Oberfläche.
\end{tabular}
\end{center}
\noindent Sind also die Massen gleich, so wird \(r=A\sqrt[3]{\tfrac{1}{5}}\), und die Anziehungen verhalten sich wie \(3\sqrt[3]{5}:5\) oder wie \(3:\sqrt[3]{25}=\sqrt[3]{\tfrac{27}{25}}:1=1{,}025985\)[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Vgl. die Angabe in den \textit{Principia generalia theor. fig. fluid. etc.} 1829, Werke V, S. 31 Fußnote.]}\endgroup].

Wenn man \(a\) die halbe große Achse eines Sphäroids und die halbe kleine \(a\cos\varphi\) nennt, so ist
\begin{align*}
\text{Anziehung der Sphäroids im Pol}&=\frac{4\pi a\cos\varphi^2}{\sin\varphi^3}(\mathrm{tg}\,\varphi-\varphi)\\
\text{Masse}&=\frac{4\pi}{3}a^3\cos\varphi.
\end{align*}
\noindent Der Radius der Kugel \(r\), die dieselbe Masse hat, wird mithin \(=a\sqrt[3]{\cos\varphi}\) und die Anziehung der Kugel \(=\tfrac{4}{3}a\pi\sqrt[3]{\cos\varphi}\). Also, letztere Anziehung \(=1\)
\clearpage\SourceLeaf{57}\HistoricalHead{50}{L}{VARIA.}
\noindent gesetzt, wird die des Sphäroids
\[
=\frac{3\cos\varphi^{\frac{5}{3}}}{\sin\varphi^3}\,(\mathrm{tg}\,\varphi-\varphi).
\]
\noindent Dieser Ausdruck wird ein Maximum, wenn
\[
\varphi=\frac{9\,\mathrm{tg}\,\varphi+2\,\mathrm{tg}\,\varphi^3}{9+5\,\mathrm{tg}\,\varphi^2},\quad\text{also für }\varphi=43^0\,59'\,2'',
\]
\noindent und jener Wert selbst
\[
=\frac{\mathrm{secans}\,\varphi^{\frac{4}{3}}}{1+\frac{5}{9}\,\mathrm{tg}\,\varphi^2}=1{,}02204.
\]
Eine ähnliche Untersuchung soll von Herrn \textsc{Playfair} im VI. Band der Transactions of the Royal Society of Edinburgh angestellt worden sein (1812) [S. 187 bis 243], siehe die Göttinger Gel. Anz. für 1818, p. 860[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Der letzte Absatz scheint ein späterer Zusatz zu sein, da andere Schriftzüge und dunklere Tinte. Der Titel der von J. \textsc{Playfair} am 5. Jan. 1807 vorgelegten Abhandlung lautet: \textit{Of the solids of greatest attraction, or those wich, among all the solids that have certain properties, attract with the greatest force in a given direction.}]}\endgroup].

\bigskip\Needspace{12\baselineskip}
\begin{center}[2.]\end{center}
\begin{center}\rule{12em}{0.4pt}\\[2pt]{\small [Aus Handbuch 21, Bf, S. 48.]}\\[-2pt]\rule{12em}{0.4pt}\end{center}
\begin{center}\textls[200]{Zur Variationsrechnung.}\end{center}
Es soll
\[
\int n\,ds=\int n\surd(1+pp)\,dx
\]
\noindent ein Minimum werden, wobei
\[
p=\frac{\partial y}{\partial x},\qquad ds=\surd(\partial x^2+\partial y^2).
\]
\noindent Die Variation davon ist
\[
\begin{aligned}
&\int\Big\{\partial x\Big(\frac{\partial n}{\partial y}\Big)\surd(1+pp)\,\delta y+\frac{np}{\surd(1+pp)}\,\partial\delta y\Big\}=\int\Big\{\partial x\Big(\frac{\partial n}{\partial y}\Big)\frac{\delta y}{\cos\varphi}+n\sin\varphi\,\partial\delta y\Big\}\\
&\quad=n\sin\varphi\,.\,\delta y+\int\Big(\partial x\Big(\frac{\partial n}{\partial y}\Big)\frac{\delta y}{\cos\varphi}-n\cos\varphi\,.\,\partial\varphi\,.\,\delta y-\sin\varphi\,.\,\delta y\Big(\frac{\partial n}{\partial x}\Big)\partial x\\
&\hspace{14em}-\sin\varphi\,.\,\delta y\Big(\frac{\partial n}{\partial y}\Big)\partial y\Big)\\
&\quad=n\sin\varphi\,.\,\delta y+\int\partial x\,.\,\delta y\Big\{\Big(\frac{\partial n}{\partial y}\Big)\frac{1}{\cos\varphi}-n\cos\varphi\cdot\frac{\partial\varphi}{\partial x}-\sin\varphi\cdot\Big(\frac{\partial n}{\partial x}\Big)-\Big(\frac{\partial n}{\partial y}\Big)\frac{\sin\varphi^2}{\cos\varphi}\Big\}\\
&\quad=n\sin\varphi\,.\,\delta y+\int\partial x\,.\,\delta y\Big\{\Big(\frac{\partial n}{\partial y}\Big)\cos\varphi-\Big(\frac{\partial n}{\partial x}\Big)\sin\varphi-n\cos\varphi\cdot\frac{\partial\varphi}{\partial x}\Big\}
\end{aligned}
\]
\clearpage\SourceLeaf{58}\HistoricalHead{51}{R}{ZUR VARIATIONSRECHNUNG.}\HistoricalFoot{}{7*}
\noindent Die Bedingung des Minimums erfordert demnach, dass
\[
\left(\frac{\partial n}{\partial y}\right)\cos\varphi-\left(\frac{\partial n}{\partial x}\right)\sin\varphi=n\cos\varphi\cdot\frac{\partial\varphi}{\partial x}=\frac{n\,\partial\varphi}{\partial s}
\]
\noindent werde.

\bigskip\Needspace{8\baselineskip}
\begin{center}[3.]\end{center}
\begin{center}\rule{8em}{.4pt}\\[.3ex]{\small [Einzelner Zettel].}\\[-.6ex]\rule{8em}{.4pt}\end{center}

\indent\textbf{Aufgabe.}

\indent Zwischen zwei gegebenen Punkten soll eine krumme Linie gezogen werden\\
\hspace*{2\parindent}1) von gegebener Länge \(=S\),\\
\hspace*{2\parindent}2) mit gegebenen Tangentenrichtungen im Anfangs- und Endpunkt,\\
\hspace*{2\parindent}3) von der Beschaffenheit, dass das Integral
\[
\int_0^S\frac{ds}{\rho\rho}
\]
\noindent ein Minimum werde.

\noindent\hspace*{4\parindent}\begin{tabular}{@{}r@{\ }l@{}}
\(\rho\) & bedeutet hier den Krümmungshalbmesser,\\
\(ds\) & ein Element der Länge.
\end{tabular}

\medskip
\indent\textbf{Lösung.}

\indent Wir nennen

\noindent\hspace*{4\parindent}\begin{tabular}{@{}r@{\ }l@{}}
\(x,\ y\) & die Koordinaten eines unbestimmten Punktes der Kurve\\
\(s\) & die Länge der Kurve bis zu diesem Punkt,\\
\(\varphi\) & den Winkel, den das Element \(ds\) mit der Achse der \(x\) bildet.
\end{tabular}

\indent Es ist also
\[
\rho=\frac{ds}{d\varphi},
\]
\[
\delta\int\frac{ds}{\rho\rho}=\delta\int\left(\frac{d\varphi}{ds}\right)^2ds=2\int\frac{d\varphi}{ds}\,d\delta\varphi=2\,\delta\varphi\,\frac{d\varphi}{ds}-2\int\delta\varphi\,\frac{dd\varphi}{ds^2}\,ds.
\]
\noindent Ferner ist
\[
\begin{array}{r@{\;=\;}l@{\qquad}r@{\;=\;}l}
x & \int\cos\varphi\,.\,ds & \delta x & -\int\delta\varphi\sin\varphi\,.\,ds\\[1ex]
y & \int\sin\varphi\,.\,ds & \delta y & \phantom{-}\int\delta\varphi\cos\varphi\,.\,ds.
\end{array}
\]
\clearpage\SourceLeaf{59}\HistoricalHead{52}{L}{VARIA.}
Aus den vorgeschriebenen Bedingungen folgt also leicht, dass
\[
\frac{dd\varphi}{ds^2}+A\cos\varphi+B\sin\varphi=0
\]
\noindent sein muss, wobei \(A\), \(B\) Konstanten bedeuten. Durch Integration folgt hieraus auch
\[
\frac{1}{\rho}=\frac{d\varphi}{ds}=-Ax-By-C.
\]
Man kann hier die willkürliche Lage der Abszissen so wählen, dass \(A=0\), \(C=0\) und \(B\) positiv. Also
\[
\frac{1}{\rho}=\frac{d\varphi}{ds}=[-]\,By=\frac{\sin\varphi\,.\,d\varphi}{\sin\varphi\,.\,ds}=\frac{\sin\varphi\,.\,d\varphi}{dy}
\]
\noindent oder
\[
\cos\varphi=\tfrac12Byy+\cos2\theta,
\]
\noindent wobei \(\cos2\theta\) eine Konstante ist. Diese Gleichung zeigt, dass \(y\) die Grenzen
\[
\pm\sqrt{\frac{2-2\cos2\theta}{B}}=\pm\frac{2\sin\SourceUncertain{\theta}{0}}{\surd B}
\]
\noindent nicht überschreiten darf, ebenso wie \(\varphi\) nicht die Grenzen \(\pm2\theta\). Wir dürfen also eine neue Veränderliche \(u\) einführen, sodass

\noindent\hspace*{2em}1)\hfill\(\sin\tfrac12\varphi=\cos u\,.\,\sin\theta.\)\hfill\null

\noindent Dadurch wird

\noindent\hspace*{2em}2)\hfill\(\displaystyle y=\frac{2}{\sqrt{B}}\sin\SourceUncertain{\theta}{0}\,.\,\sin u\)\hfill\null
\[
ds=[-]\,\frac{d\varphi}{2\surd B\sin\SourceUncertain{\theta}{0}\,.\,\sin u}=\frac{du}{\surd B\cos\frac12\varphi}=\frac{du}{\sqrt{B}\,\surd(1-\sin\theta^2\cos u^2)}
\]
\[
dx=\cos\varphi\,.\,ds=\frac{(1-2\cos u^2\sin\theta^2)\,du}{\sqrt{B}\,\surd(1-\sin\theta^2\cos u^2)}.
\]

\bigskip
\begin{center}BEMERKUNG.\end{center}
{\small
Die drei vorstehend abgedruckten Notizen dürften aus der Zeit um 1825 stammen. Den auf \textsc{Playfair} bezüglichen Zusatz zu [1.] hat \textsc{Gauss} wahrscheinlich angebracht, als er die \textit{Principia generalia} verfasste; die oben S. 49 angeführte Fußnote Werke V, S. 31 beginnt nämlich mit dem Wort »Constat«, was sich nur auf die Arbeit \textsc{Playfairs} beziehen kann.

Eine eingehende Analyse der drei vorstehend abgedruckten Notizen gibt O. \textsc{Bolza} in dem Aufsatz \textit{Gauss und die Variationsrechnung}, Werke X, 2, Abhandlung 5, IV. Teil, S. 84 ff.

\hfill\textsc{Schlesinger}.\par}

\begin{center}\rule{.3\textwidth}{.4pt}\end{center}
\clearpage\endgroup

%% ---- begin parts/varia_11_vieleck_060_061a.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{60}\NoSourceHead
\pdfbookmark[0]{11. Inhalt eines Vielecks von n Seiten.}{de-div-varia_11_vieleck_060_061a-0}\hypertarget{de-div-varia_11_vieleck_060_061a-0}{}\zlabel{de-div-varia_11_vieleck_060_061a-0}\begin{center}\textbf{11.\quad Inhalt eines Vielecks von \textit{n} Seiten}\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup.\end{center}
\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotetext{Nachtrag zu den in Band IV der Werke, S. 393 ff. abgedruckten \textit{Zusätzen} zu \textsc{Schumachers} Übersetzung der \textit{Geometrie der Stellung} von \textsc{Carnot}, Altona 1810.}\endgroup

\noindent[Teil II, S. 362.]

\{\textls[120]{Anmerkung des Herausgebers}.

Es ist nach einem schönen Satz des Herrn Professor \textsc{Gauss} der Inhalt eines Vielecks von \(n\) Seiten, wenn die Koordinaten der Eckpunkte, der Reihe nach in einer Richtung gezählt:
\[
x,\ y;\ \ x',\ y';\ \ \ldots;\ \ x^{(n-1)},\ y^{(n-1)}
\]
\noindent sind
\[
=\ {}^{1}\!/\!_{2}\,[x(y'-y^{(n-1)})+x'(y''-y)+x''(y'''-y')+\cdots+x^{(n-1)}(y-y^{(n-2)})],
\]
\noindent worüber er selbst uns vielleicht bei einer anderen Gelegenheit eine vollständigere Abhandlung schenken wird.\}

\bigskip
\begin{center}BEMERKUNGEN.\end{center}

Man vergleiche hierzu die Bemerkung, die \textsc{Gauss} in dem in Werke VIII, S. 398 abgedruckten Brief an \textsc{Olbers} vom 30. Oktober 1825 macht und die mit den Worten beginnt: »Ich hätte auch die Lehre von dem Flächeninhalt der Figuren überhaupt nennen können, die ich gleichfalls seit 30 und mehr Jahren aus einem von mir bisher für neu gehaltenen Gesichtspunkt betrachtet habe. Dies Letztere ist aber zum Teil ein Irrtum: In der Tat habe ich erst vor Kurzem eine Abhandlung von \textsc{Meister} (einem meiner Meinung nach sehr genialen Kopf) im ersten Band der \textit{Novi Commentarii Gotting}. kennengelernt, worin die Sache fast auf ganz gleiche Art betrachtet und sehr schön entwickelt wird«. Die Abhandlung, von der hier die Rede ist, führt den Titel: \textit{Generalia de genesi figurarum planarum et inde pendentibus earum affectionibus}, Novi Commentarii Soc. Reg. Scient. Gotting., t. I. ad a. 1769 et 1770, 1771, S. 144—180; ihr Verfasser, A. L. F. \textsc{Meister} (1724—1788), war ord. Professor der Philosophie in Göttingen. Die Figur 27, VIII der \textsc{Meister}schen Abhandlung zeigt eine auffallende Übereinstimmung mit derjenigen, die in Werke Band X, 1, S. 142 in der Nr. [8] der \textit{Exercitationes Mathematicae} wiedergegeben ist\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{Sternförmiges Fünfeck, sogen. Drudenfuß.}\endgroup; überdies sagt \textsc{Meister} im Text S. 164, dass die Anzahl der verschiedenen Polygone von \textit{N} Seiten gleich der Anzahl der Darstellungen von \textit{N} als Summe von zwei teilerfremden Zahlen sei, und das ergibt genau die von \textsc{Gauss} a. a. O. in der
\clearpage\SourceLeaf{61}\HistoricalHead{54}{L}{VARIA.}
\noindent\textit{Antwort} auf die Frage: Wie viele verschiedene Formen kann ein Vieleck haben? gegebene Zahl\SourceUncertain{.}{(} \({}^{1}\!/_{2}\,\varphi(N)\)). Da die \textit{Exercitationes} aus dem Jahr 1796 stammen, wird dadurch die Zeitangabe von \textsc{Gauss} in dem Brief an \textsc{Olbers} (seit 30 und mehr Jahren) sehr gut bestätigt, ein neuer Beweis dafür, wie außerordentlich zuverlässig derartige von \textsc{Gauss} gemachte Zeitangaben sind, da er solche Angaben nicht nach dem Gedächtnis allein, sondern, wie auch hier, aufgrund von Aufzeichnungen zu machen pflegte. --- Dass \textsc{Gauss} \textsc{Meister} als einen »genialen Kopf« bezeichnet, erinnert an die Bemerkung über \textsc{Johann Bolyai} (siehe Werke Band VIII, S. 220): »Ich halte diesen jungen Geometer v. \textsc{Bolyai} für ein Genie erster Größe«.

Die von \textsc{Gauss} gegebene Formel für den Flächeninhalt eines Polygons stimmt mit der von \textsc{Jacobi} (\textsc{Jacobis} Werke, Bd. VII, S. 40) aufgestellten überein. Sie gilt allgemein, auch für nicht konvexe Polygone. Vgl. P. \textsc{Stäckel}, \textit{Gauss als Geometer}, Nr. 24, Werke X 2, Abh. 4, S. 75.

\begin{flushright}\textsc{Schlesinger}.\end{flushright}

\bigskip\bigskip
\clearpage\endgroup

%% ---- begin parts/varia_12_geometrische_aufgabe_061b_063.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{de-native-61b}{}\HistoricalHead{54}{L}{VARIA.}
\pdfbookmark[0]{12. Geometrische Aufgabe.}{de-div-varia_12_geometrische_aufgabe_061b_063-0}\hypertarget{de-div-varia_12_geometrische_aufgabe_061b_063-0}{}\zlabel{de-div-varia_12_geometrische_aufgabe_061b_063-0}\begin{center}{\Large\bfseries 12.\quad Geometrische Aufgabe.}\end{center}
\begin{center}\rule{.8\textwidth}{.4pt}\\[2pt]
{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} V, Altona 1863, S. 375---376.]}\\[-2pt]
\rule{.8\textwidth}{.4pt}\end{center}

\begin{center}[1.]\end{center}
\begin{center}\textsc{Schumacher} an \textsc{Gauss}.\quad Altona, 1847. Oktober 17.\end{center}

\indent\{.\ .\ .\ .\ .\ .\ Ich las zufällig gestern Abend in \textsc{Kästners} Nachrichten von mathematischen Büchern, die er \textit{Geschichte der Mathematik} nennt, und fand Th. 3, p. 294 ein Problem von 3 Schützen angeführt, die respektive 50, 66 und 104 Fuß voneinander und alle gleich weit von der Vogelstange, nämlich 65 Fuß, abstehen[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{A. G. \textsc{Kaestner}, \textit{Geschichte der Mathematik}, 3. Band, Göttingen 1799; auf S. 293 ff. wird der \textit{Tractatus geometricus u.\,s.\,w.} von Herrn \textsc{Sybrand Hanss}\,.\,.\,. in Hochdeutsch transferirt durch \textsc{Sebastianum Curtium}, Amsterdam 1617, besprochen, aus dem die Schützenaufgabe wiedergegeben ist.]}\endgroup]. Aus Neugier rechnete ich nach, und der Halbmesser des einem geradlinigen Dreieck, dessen Seiten 50, 66 und 104 Fuß sind, umschriebenen Kreises ist wirklich 65 Fuß. \textsc{Kästner} meint, es sei eine nicht ganz leichte Aufgabe, die Seiten eines geradlinigen Dreiecks in ganzen Zahlen so zu bestimmen, dass der Halbmesser des umschriebenen Dreiecks auch in ganzen Zahlen ausgedrückt werde.\ .\ .\ .\}
\clearpage\SourceLeaf{62}\HistoricalHead{55}{R}{GEOMETRISCHE AUFGABE.}
\begin{center}[2.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, den 21. Oktober 1847.\end{center}
Die arithmetische Aufgabe hätte \textsc{Diophant} gewiss recht gut lösen können, da dazu gar keine tieferen Einsichten, sondern nur eine gewisse Geschicklichkeit gehört. Mein Urteil über \textsc{Diophants} Verdienste können Sie in der Vorrede der \textit{Disquisitiones Arithmeticae} [Werke I, S. 5, 6] (etwas zwischen den Zeilen) lesen. Ich würde mich nicht wundern, wenn die Aufgabe in \textsc{Diophants} Werk schon vorkäme, habe aber weder Zeit --- noch Lust ---, es deshalb durchzugehen. Lieber schicke ich Ihnen eine \textls[120]{allgemeine} Lösung. Diese lässt sich in verschiedenen Formen geben, auch in solchen, die, genauer besehen, der nachfolgenden an Eleganz noch vorzuziehen sind; ich setze aber doch lieber diese her, teils wei[l] der Unterschied überhaupt ganz unerheblich ist, teils weil der Vorzug einer etwas anderen Form nur durch einige erläuternde Entwicklungen ins Licht gesetzt werden könnte.

Es seien \(a\), \(b\), \(f\), \(g\) vier beliebige ganze positive Zahlen; bildet man dann ein Dreieck, dessen Seiten
\begin{center}
\begin{tabular}{@{}r@{\qquad}c@{}}
1) & \(4abfg(aa+bb)\)\\[4pt]
2) & \(4ab(f+g)(aaf-bbg)\)\quad oder\quad \(4ab(f+g)(bbg-aaf)\),
\end{tabular}
\end{center}
\noindent je nachdem\hfill\(aaf\gtrless bbg,\)\hfill\null
\begin{center}
\begin{tabular}{@{}r@{\qquad}c@{}}
3) & \(4ab(aaff+bbgg)\)
\end{tabular}
\end{center}
\noindent sind, so ist der Halbmesser des um das Dreieck beschriebenen Kreises
\begin{center}
\begin{tabular}{@{}r@{\qquad}c@{}}
4) & \((aa+bb)(aaff+bbgg).\)
\end{tabular}
\end{center}
\noindent Die Zahlen 1), 2), 3), 4) sind offenbar ganze; haben sie einen gemeinschaftlichen Teiler, so ist es erlaubt, alle vier durch ihn zu dividieren.

Es gibt keine Lösung, die nicht in dieser Vorschrift enthalten wäre. \textsc{Curtius}' Zahlen [50, 66, 104; 65] erhalten Sie, [indem Sie] \(a=1\), \(b=2\), \(f=10\), \(g=1\) setzen und durch den gemeinschaftl[ichen] Teiler 8 dividieren. Eine andere Lösung für denselben Halbmesser 65 ergibt sich, indem Sie \(a=2\), \(b=1\), \(f=1\), \(g=3\) setzen, woraus die Dreiecksseiten 120, 32[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{Gauss} hat 112, vgl. die unten folgende \textit{Bemerkung}.]}\endgroup], 104.
\clearpage\SourceLeaf{63}\HistoricalHead{56}{L}{VARIA.}
\noindent Es ist wohl überflüssig zu bemerken, dass man \(a\), \(b\), \(f\), \(g\) immer so wählt, dass \(a\) keinen Teiler mit \(b\) gemeinsam hat und \(f\) keinen mit \(g\), weil sonst das Quadrat eines solchen gemeinschaftl[ichen] Teilers schon von selbst als gemeinschaftlicher Teiler aller 4 Zahlen auftreten würde. Übrigens ist die Aufgabe etwas \textls[120]{ganz Elementares}.

Auch kann man noch hinzufügen, dass \(a\), \(b\), \(f\), \(g\) nicht so gewählt werden dürfen, dass \(aaf=bbg\) wird. Die Formeln geben dann zwei einander gleiche Seiten und die dritte \(=0\). Mit anderen Worten: ein Dreieck, von dessen drei Ecken zwei zusammenfallen. Um ein solches lassen sich unendlich viele Kreise beschreiben, oder mit anderen Worten, der Halbmesser ist unbestimmt. Aus allen diesen unendlich vielen gibt die Formel einen bestimmten. Es ist derjenige, dem man sich unendlich annähert, wenn man eine der vier Größen \(a\), \(b\), \(f\), \(g\) als veränderlich und (wenn z.\,B. \(g\) als solche gewählt ist) als sich dem Wert \(\frac{aaf}{bb}\) unendlich nähernd annimmt.

\bigskip\bigskip
\begin{center}BEMERKUNG.\end{center}
{\small
Auf dem Brief \textsc{Schumachers} vom 17. Okt. 1847 hat \textsc{Gauss} nicht nur die in dem oben abgedruckten Brief angegebenen Formeln 1) bis 4) mit den zugehörigen Werten, die nach Unterdrückung des gemeinsamen Teilers 8 die \textsc{Curtius}schen Zahlen geben, aufgezeichnet, sondern auch noch ein zweites Formelsystem mit entsprechenden, die \textsc{Curtius}schen Zahlen liefernden Werten, nämlich:
\[
[\mathrm{II}]\qquad\left\{\begin{array}{l}
4fg(aa+bb)\\
4(bf+ag)(af-bg)\\
4ab(ff+gg)\\
(aa+bb)(ff+gg)
\end{array}\right.\qquad
\begin{array}{l}
a=1,\ b=2\\
f=5,\ g=1
\end{array}\qquad\text{Teiler 2.}
\]
\noindent Auch die im Brief erwähnte zweite Lösung, die zu dem Halbmesser 65 gehört, hat \textsc{Gauss} dort notiert, mit den unrichtigen Seitenzahlen 104, 112 [statt 32], 120. Auf dieses Versehen von \textsc{Gauss} hat schon W. \textsc{Schrader} im 45. Teil von \textsc{Grunerts} Archiv der Math. und Phys. (1866), S. 226 aufmerksam gemacht. Ebenda gibt \textsc{Schrader} (S. 224 ff.) eine Ableitung der \textsc{Gauss}schen Formeln 1) bis 4) und fügt von sich aus noch andere Lösungssysteme hinzu, von denen eines (S. 228) mit dem oben aus der Handschrift wiedergegebenen \textsc{Gauss}schen Formelsystem [II] übereinstimmt. Ebendieses System findet sich auch a.\,a.\,O., S. 222 in einer Note von H. \textsc{Gretschel}. \textsc{Grunert} hatte nämlich im 44. Teil seines Archivs (1865), S. 504 ff., die kurz vorher im Briefwechsel \textsc{Gauss-Schumacher} erschienenen, oben wiedergegebenen Briefe abgedruckt und daran die Aufforderung geknüpft, die \textsc{Gauss}schen Formeln zu verifizieren. Der Teil 45 des Archivs enthält auf den Seiten 220—231 die Lösungen von fünf verschiedenen Verfassern, darunter die beiden oben genannten. Wegen weiterer Literatur zu der Aufgabe vgl. man L. E. \textsc{Dickson}, \textit{History of the Theory of Numbers}, vol. II, 1920, S. 191, 195, 200, 211.

\hfill\textsc{Schlesinger}.\par
}
\begin{center}\rule{4cm}{0.4pt}\end{center}
\clearpage\endgroup

%% ---- begin parts/varia_13_metaphysik_064_068.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{64}\NoSourceHead\HistoricalFoot{XII.}{8}
\pdfbookmark[0]{13. Zur Metaphysik der Mathematik.}{de-div-varia_13_metaphysik_064_068-0}\hypertarget{de-div-varia_13_metaphysik_064_068-0}{}\zlabel{de-div-varia_13_metaphysik_064_068-0}\begin{center}{\large\bfseries 13.\ Zur Metaphysik der Mathematik.}\end{center}
\begin{center}\rule{.33\textwidth}{.4pt}\\[2pt]{\small\bfseries [Aus Varia (M), Kapsel 46, b.]}\\[-4pt]\rule{.33\textwidth}{.4pt}\end{center}

1. Gegenstand der Mathematik sind alle extensiven Größen (solche, bei denen sich Teile denken lassen); intensive Größen (alle nicht extensiven Größen) nur insofern, als sie von extensiven abhängen. Zu der ersteren Art von Größen gehören: der Raum oder die geometrischen Größen, welche Linien, Flächen, Körper und Winkel umfassen, die Zeit, die Zahl; zu der letzteren: Geschwindigkeit, Dichte, Härte, Höhe und Tiefe der Töne, Stärke der Töne und des Lichts, Wahrscheinlichkeit usw.

2. \textls[120]{Eine} Größe für sich kann noch kein Gegenstand einer wissenschaftlichen Untersuchung werden: Die Mathematik betrachtet die Größen nur in Beziehung aufeinander. Die Beziehung der Größen aufeinander, die sie nur insofern haben, als sie Größen sind, nenne man arithmetische Beziehung. Bei geometrischen Größen findet auch eine Relation hinsichtlich der Lage statt, und diese nenne man geometrische Beziehung. Es ist klar, dass geometrische Größen auch arithmetische Beziehungen zueinander haben können.

3. Die Mathematik lehrt nun eigentlich allgemeine Wahrheiten, welche die Relationen der Größen betreffen, und ihr Zweck ist es, Größen, \textls[120]{die zu bekannten Größen} oder \textls[120]{zu denen bekannte Größen} bekannte Beziehungen haben, \textls[120]{darzustellen}, d.\,h. eine Vorstellung davon möglich zu machen. Nun aber können wir von einer Größe auf zweifache Art eine Vorstellung haben, entweder durch unmittelbare Anschauung (eine unmittelbare Vorstellung) oder durch Vergleich mit anderen, durch unmittelbare Anschauung gegebenen Größen (mittelbare Vorstellung). Die Pflicht des Mathematikers ist demnach, die gesuchte Größe entweder wirklich darzustellen (geometrische Darstellung oder Konstruktion) oder die Art und Weise
\clearpage\SourceLeaf{65}\HistoricalHead{58}{L}{VARIA.}
\noindent anzugeben, wie man von der Vorstellung einer unmittelbar gegebenen Größe zu der Vorstellung der gesuchten Größe gelange \SourceUncertain{(}{[}arithmetische Darstellung\SourceUncertain{)}{]}. Dieses Letztere geschieht nämlich mittels der \textls[120]{Zahlen}, welche anzeigen, wie viele Male man sich die unmittelbar gegebene Größe wiederholt vorstellen müsse\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Zuweilen auch, wie viele Male man sich einen Teil derselben als wiederholt vorstellen müsse, was dann den Begriff der gebrochenen Zahl ergibt.}\endgroup, um von der gesuchten Größe eine Vorstellung zu bekommen. Jene Größe nennt man hierbei die \textls[120]{Einheit} und das Verfahren selbst \textls[120]{messen}.

4. Diese verschiedenen Beziehungen der Größen und die verschiedenen Darstellungsarten der Größen sind die Grundlage der beiden Hauptdisziplinen der Mathematik. Die Arithmetik betrachtet Größen in arithmetischen Beziehungen und stellt sie arithmetisch dar; die Geometrie betrachtet Größen in geometrischen Beziehungen und stellt sie geometrisch dar. Größen, die arithmetische Beziehungen haben, geometrisch darzustellen, was bei den Alten so gewöhnlich war, ist es gegenwärtig nicht mehr, sonst würde man dies als einen Teil der Geometrie anzusehen haben. Im Gegenteil wendet man die arithmetische Darstellungsart äußerst häufig auf Größen in geometrischen Beziehungen an, z[um] B[eispiel] in der Trigonometrie, auch in der Lehre von den krummen Linien, welche man als geometrische Disziplinen betrachtet. Dass die Neueren der arithmetischen Darstellungsart so sehr den Vorzug vor der geometrischen geben, geschieht nicht ohne Grund, besonders da unsere Methode zu \textls[120]{zählen} (nach dem Dezimalsystem) so unendlich viel leichter ist als die der Alten.

5. Da unter den arithmetischen Beziehungen der Größen aufeinander eine große Verschiedenheit stattfinden kann, so sind auch die Teile der arithmetischen Wissenschaften von sehr verschiedener Natur. Am wichtigsten ist der Umstand, ob bei dieser Beziehung der Begriff des Unendlichen vorausgesetzt werden muss oder nicht; der erste Fall gehört in die Rechnung des Unendlichen oder die höhere Mathematik, der letztere in die gewöhnliche oder niedere Mathematik. Die ferneren Unterabteilungen, die sich aus den vorigen Begriffen ableiten lassen, übergehe ich.

6. In der Arithmetik bestimmt man demnach alle Größen dadurch, dass man angibt, wie viele Male man eine bekannte Größe (die Einheit) oder einen aliquoten Teil derselben wiederholen oder zusammensetzen müsse, um eine
\clearpage\SourceLeaf{66}\HistoricalHead{59}{R}{ZUR METAPHYSIK DER MATHEMATIK.}\HistoricalFoot{}{8\,*}
\noindent ihr gleiche Größe zu bekommen, d. h. man drückt sie durch eine Zahl aus, und hierdurch wird der eigentliche Gegenstand der Arithmetik \textls[120]{die Zahl}. Damit es indes möglich wird, hierbei von der Bedeutung der Einheit zu abstrahieren, muss es Mittel geben, Größen, die durch verschiedene Einheiten bestimmt sind, auf eine einzige zurückzuführen: Diese Aufgabe wird im Folgenden gelöst werden.

7. Da der eigentliche Gegenstand der Mathematik die Relationen der Größen sind\SourceUncertain{,}{.} so haben wir uns mit den wichtigsten dieser Beziehungen und besonders mit denen vertraut zu machen, die ihrer Einfachheit wegen als die Elemente der übrigen angesehen werden\SourceUncertain{,}{.} wiewohl eigentlich selbst hier die ersteren (Addition und Subtraktion) den übrigen (Multiplik[ation] und Division) zugrunde liegen\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Obgleich übrigens die folgenden Wahrheiten nicht weniger von Brüchen als von ganzen Zahlen gelten, so werden sie doch hier nur für ganze Zahlen bewiesen werden können, so wie auch die Erklärungen, um auch auf Brüche zu passen, im Folgenden zum Teil einer kleinen Abänderung bedürfen werden.}\endgroup.

8. Die einfachste Beziehung unter Größen ist unstreitig die zwischen dem \textls[120]{Ganzen} und seinen \textls[120]{Teilen}, welche schon eine unmittelbare Folge des Begriffs der extensiven Größe ist. Der Hauptsatz bei dieser Beziehung, den man als \textls[120]{Grundsatz} ansehen kann, ist, dass »\textls[120]{die Teile, in irgendeiner Ordnung vereinigt, wenn nur keiner übergangen wird, dem Ganzen gleich sind}«. Aus den Teilen das Ganze zu finden, lehrt die erste Rechnungsart (Spezies), die \textls[120]{Addition}; wie man aus dem Ganzen und einem Teil den anderen findet, wird in der zweiten R. A., der Subtraktion, gezeigt. In Beziehung auf die Addition heißen die Teile die \textls[120]{summierenden Größen}, das Ganze die \textls[120]{Summe} oder das \textls[120]{Aggregat}; in Beziehung auf die \textls[120]{Subtraktion} heißt das Ganze der \textls[120]{Maior} oder \textls[120]{Minuend}, der bekannte Teil der \textls[120]{Minor}, der gesuchte die \textls[120]{Differenz} oder der \textls[120]{Rest}. Es ist klar, dass Minor und Differenz sich miteinander vertauschen lassen müssen.

9. Nächst der Beziehung zwischen dem Ganzen und seinen Teilen hat man die Beziehung des Einfachen und Vielfachen zu beachten, welche gleichfalls zwei Rechnungsarten ergibt. Bei dieser Beziehung haben wir auf drei Größen zu achten: das Einfache, das Vielfache und die Zahl, welche angibt,
\clearpage\SourceLeaf{67}\HistoricalHead{60}{L}{VARIA.}
\noindent was für ein Vielfaches es sei. Aus der ersten und der letzten die zweite zu finden, lehrt die Multiplikation, aus den ersten beiden die letzte die Division: In Beziehung auf die Multiplikation heißt das Einfache der \textls[120]{Multiplikand}, die Zahl, welche die Art des Vielfachen bestimmt, der \textls[120]{Multiplikator}, beide die \textls[120]{Faktoren}, das Vielfache das \textls[120]{Produkt}. In Beziehung auf die Division heißt das Einfache der Divisor, die Zahl, die die Art des Vielfachen bestimmt, der \textls[120]{Quotient} und das Vielfache der Dividend.

\textbf{10.} Die wichtigsten Wahrheiten, welche die Multiplikation betreffen, sind folgende:

1) Der Multiplikator, mit dem Multiplikanden multipliziert, gibt ebendas Produkt, das die Multiplikation des letzteren mit dem ersteren gibt, oder die Faktoren lassen sich vertauschen; \(a\,.\,b=b\,.\,a\).

2) Wenn der \SourceUncertain{Multiplikator}{Mulciplikator} ein Produkt ist, so kann man, anstatt den M-and mit dem M-tor zu m-zieren, den M-and mit dem einen Faktor des M-ators und das daraus entstandene Produkt mit dem zweiten Faktor multiplizieren; \((a\,.\,b)\,.\,c=a\,.\,(b\,.\,c)\).

3) Ein Produkt aus mehreren Faktoren bleibt unverändert, in welcher Reihenfolge man diese Faktoren auch nimmt;
\[
a\,.\,b\,.\,c\,.\,d=a\,.\,d\,.\,c\,.\,b=c\,.\,b\,.\,a\,.\,d\quad\text{\&cc.}
\]

4) Es ist gleichgültig, ob man den M-and auf einmal oder seine Teile einzeln mit dem M-tor m-ziert und die daraus entstehenden Produkte addiert: \((a+b)\,.\,c=ac+bc\).

5) Es ist gleichgültig, ob man mit dem M-tor auf einmal oder mit seinen Teilen einzeln den M-and m-ziert und die Produkte vereinigt;
\[
a(b+c)=ab+ac.
\]

\textbf{11.} Die Division lehrt, aus dem Vielfachen und dem Einfachen die Größe zu finden, welche die Art des Vielfachen bestimmt. Hier stehen also drei Größen völlig in derselben Beziehung zueinander wie bei der Multiplikation, und was dort von ihnen bewiesen wird, muss auch hier gelten, nur dass man die bei dieser Rechnungsart üblichen Namen hier statt der bei der Multiplikation gewöhnlichen gebraucht. Wenn dort bewiesen wird, dass Multipl-tor und M-and sich vertauschen lassen (d. h. dass das Einfache sich als eine Bestimmungsgröße des Vielfachen und die Best[immungs]größe des Vielfachen
\clearpage\SourceLeaf{68}\HistoricalHead{61}{R}{ZUR METAPHYSIK DER MATHEMATIK.}
\noindent sich als das Einfache ansehen lasse), so heißt das hier so viel wie: Quotient und Divisor lassen sich vertauschen; und sind folglich der Quotient und der Dividend gegeben, so findet man den Divisor durch völlig dieselbe Operation, als wenn der Divisor und der Dividend gegeben wären. Daher sieht man, dass, ungeachtet drei Kombinationen möglich sind, dennoch nur zwei Rechnungsarten entstehen.

\bigskip\bigskip
\begin{center}BEMERKUNG.\end{center}

{\small \textsc{Sartorius von Waltershausen} bemerkt in seiner Schrift \textit{Gauss zum Gedächtniss} (1856, S. 80, vgl. auch Werke VIII, Seite 267), \textsc{Gauss} habe sich in früherer Zeit, als er noch daran denken musste, irgendwo als Lehrer der Mathematik aufzutreten, ein Papier ausgearbeitet, auf dem er die Anfänge der Mathematik philosophisch entwickelt habe. Dieses Papier enthält (vgl. auch die Bemerkung von P.~\textsc{Stäckel}, Werke VIII, S. 268) die vorstehend abgedruckte Notiz, die man also auf eine recht frühe Zeit, etwa die ersten Jahre des XIX. Jahrhunderts, datieren müsste\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\footnotetext{Auf S. 98 der angeführten Schrift gibt \textsc{Sartorius von Waltershausen} eine mündliche Äußerung von \textsc{Gauss} wieder, in der auf den ersten Satz unserer Notiz (»Gegenstand der Mathematik sind alle extensiven Größen usw.«, siehe oben S. 50) ausdrücklich Bezug genommen wird.}\endgroup. In der Werke X 1, S. 396 abgedruckten Aufzeichnung, die aus den Jahren 1825—26 stammt, finden wir in gewissem Sinne eine Fortführung der Gedanken, die in der vorstehenden älteren Notiz entwickelt werden, und dies zeigt die Zulässigkeit der gewählten Überschrift. — Metaphysik bedeutet nämlich bei \textsc{Gauss} und überhaupt zu \textsc{Gauss}' Zeit nicht etwa die Lehre vom Übersinnlichen, sondern das innere Wesen, den Kern eines Gegenstandes, in dem Sinne, wie es \textsc{Goethe} meint, wenn er Faust sagen lässt: »dass ich erkenne, was die Welt im Innersten zusammenhält«. So verstehen die Mathematiker des XVIII. Jahrhunderts unter der Metaphysik einer Beweisführung den Grundgedanken, aus dem der Beweis geschöpft ist, und ähnlich spricht auch \textsc{Gauss} z. B. in dem Brief an \textsc{Bessel} vom 28. Febr. 1839 \SourceUncertain{(}{}\textit{Briefwechsel} Nr. 176, S. 523) von der in der \textit{Theoria Motus} angewandten Metaphysik für die Methode der kleinsten Quadrate, in dem oben (Nr. 1) abgedruckten Brief an \textsc{Hansen} von der Metaphysik der Raumlehre und von der der negativen und komplexen Größen, in dem Brief an \textsc{Drobisch} (Werke X 1, S. 101) von der Metaphysik der Mathematik, in dem an \textsc{Grassmann} (ebenda S. 436) wie auch in der \textit{Anzeige} (Werke II, S. 175\SourceUncertain{)}{} von der Metaphysik der komplexen bzw. imaginären Größen usw. Man wird also dem, was \textsc{Gauss} im Auge hat, wenn er von der »Metaphysik« der Mathematik oder einzelner mathematischer Disziplinen handelt, am nächsten kommen, wenn man ihm das moderne Wort »Grundlagenforschung« an die Seite stellt, wenn auch nicht immer im Sinne von Axiomatik.\par}

\begin{flushright}\small\textsc{Schlesinger}.\end{flushright}
\clearpage\endgroup

%% ---- begin parts/varia_14_philosophen_069_070.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{69}\HistoricalHead{62}{L}{VERMISCHTES.}
\vspace*{3\baselineskip}
\pdfbookmark[0]{14. Über Philosophen. Schwerpunkt eines Körpers.}{de-div-varia_14_philosophen_069_070-0}\hypertarget{de-div-varia_14_philosophen_069_070-0}{}\zlabel{de-div-varia_14_philosophen_069_070-0}\begin{center}\large\textbf{14. Über Philosophen.\quad Schwerpunkt eines Körpers.}\end{center}
\begin{center}\rule{.7\textwidth}{.3pt}\\[2pt]\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} IV, Altona 1862, S. 332 ff.]\\[-2pt]\rule{.7\textwidth}{.3pt}\end{center}

\begin{center}[1.]\end{center}
\begin{center}\textsc{Schumacher} an \textsc{Gauss}.\quad Altona, 29. Oktober 1844.\end{center}
\{Ich sah neulich in \textsc{Wolfs} \textit{Anfangsgründe der Mathem. Wiss.}[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{Christian Freiherr v. Wolf}, \textit{Anfangsgründe aller Mathematischen Wissenschaften}, 4 Bände, Halle 1710 und zahlreiche spätere Auflagen.]}\endgroup] . . . .; und fand zu meinem Erstaunen eine Nachlässigkeit und Verwirrung der Begriffe in manchen Definitionen, die man einem Philosophen von Berufs wegen kaum zutrauen sollte. Z. B. Anfangsgründe der Mechanik, 17. Erklärung:
\begin{quote}\noindent 34. Der Mittelpunkt der Schwere (centrum gravitatis) ist derjenige \textls[120]{Punkt}, durch den \textls[120]{der Körper} in zwei gleich schwere[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{»Gleichwichtige« steht bei \textsc{Wolf}.]}\endgroup] Teile geteilt wird.\end{quote}
\noindent Ein Körper kann also durch einen Punkt in zwei Teile geteilt werden. Es ist kein Druckfehler, denn unmittelbar darauf folgt:
\begin{quote}\noindent 35. Der M[ittelpunkt] der Größe (centrum magnitudinis) ist derjenige, durch den \textls[120]{der Körper} in zwei gleich große Teile geteilt wird.\}\end{quote}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .

\bigskip\Needspace{13\baselineskip}
\begin{center}[2.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 1. November 1844.\end{center}
\noindent\hspace*{\parindent}. . . . Dass Sie einem Philosophen von Berufs wegen keine Verworrenheiten in Begriffen und Definitionen zutrauen, wundert mich fast. Nirgends sind solche ja mehr zu Hause als bei Philosophen, die keine Mathematiker sind, und \textsc{Wolf} war kein Mathematiker, auch wenn er billige Kompendien verfasst hat. Sehen Sie sich doch nur bei den heutigen Philosophen um, bei
\clearpage\SourceLeaf{70}\HistoricalHead{63}{R}{ÜBER PHILOSOPHEN. SCHWERPUNKT.}
\noindent\textsc{Schelling}, \textsc{Hegel}, \textsc{Nees von Esenbeck} und Konsorten, stehen Ihnen bei ihren Definitionen nicht die Haare zu Berge? Lesen Sie in der Geschichte der alten Philosophie nach, was die damaligen Männer des Tages \textsc{Plato} und andere (\textsc{Aristoteles} will ich ausnehmen) für Erklärungen gegeben haben. Aber selbst mit \textsc{Kant} steht es oft nicht viel besser; seine Unterscheidung zwischen analytischen und synthetischen Sätzen ist meines Erachtens eine solche, die entweder nur auf eine Trivialität hinausläuft oder falsch ist. Was \textsc{Wolf} übrigens hat sagen \textls[120]{wollen}, scheint mir zu sein: »In jedem Körper gibt es\SourceUncertain{,}{.} wie sich nachweisen lässt, einen und nur Einen Punkt, der die Eigenschaft hat, dass jede durch ihn gelegte Ebene den Körper in zwei Stücke (oder, man verzeihe den Ausdruck, Hälften) scheidet, die« — nicht, wie \textsc{Wolf} sagt, gleich schwer sind, sondern — »in Bezug auf diese Ebene gleiche Momente haben: Diesen Punkt nennt man den Schwerpunkt«. — Einen Punkt, der, auf ähnliche Art verstanden, einen Körper in zwei gleich große Hälften zerteilte, gibt es im Allgemeinen nicht, sondern nur in speziellen Fällen, es sei denn, man verstünde anstatt gleich großer Hälften Räume mit gleichen Momenten, wobei dann [der] Mittelpunkt der Größe der Schwerpunkt eines den Raum homogen erfüllenden Körpers wäre. . . . . . .

\bigskip\bigskip
\begin{center}BEMERKUNG.\end{center}
{\small Äußerungen von \textsc{Gauss} über Philosophen finden sich nur spärlich. Abgesehen von einer Stelle in dem Brief an \textsc{Drobisch} vom 14. Aug. 1834 (Werke X 1, S. 106) beziehen sich die meisten auf \textsc{Kants} Lehre vom Raum (so \textit{Anzeige}, 1816, Werke VIII, S. 172; \textit{Anzeige}, 1831, Werke II, S. 177 Fußnote; Brief an W. \textsc{Bolyai} vom 6. März 1832, Werke VIII, S. 224; Brief an \textsc{Schumacher} vom 8. Febr. 1846, Werke VIII, S. 247), während die vorstehend wiedergegebene Briefstelle zu \textsc{Kants} Lehre von den analytischen und synthetischen Urteilen Stellung nimmt. Nach einer mündlich überlieferten Äußerung des Jenaer Botanikers \textsc{Schleiden} (siehe A. \textsc{Galle}, \textit{Das Weltall}, 24, 1925, S. 230) soll \textsc{Gauss} sich eingehend mit Schriften von \textsc{Kant} beschäftigt haben.\par
\begin{flushright}\textsc{Schlesinger}.\end{flushright}}
\clearpage\endgroup

%% ---- begin parts/varia_15_ulughbe_071_075.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{71}\HistoricalHead{64}{L}{VARIA.}

\vspace*{2\baselineskip}
\pdfbookmark[0]{15. Mittelpunktsgleichung nach Ulughbe in Zeittertien.}{de-div-varia_15_ulughbe_071_075-0}\hypertarget{de-div-varia_15_ulughbe_071_075-0}{}\zlabel{de-div-varia_15_ulughbe_071_075-0}\begin{center}{\large\textbf{15.\quad Mittelpunktsgleichung nach Ulughbe in Zeittertien.}}\end{center}

\begin{center}\([=]\ 4\cdot\frac{36525}{36625}\,\mathrm{Arc}\sin e\sin\mathrm{Anom}[\mathrm{alie}]\)\end{center}

\noindent\(e=0{,}0237037\)\hfill\(\log e\,[=]\,8{,}5276776\)\hfill Aphel \([=]\ 93^0\,0'\,18''\)

\medskip
\begin{center}

\end{center}

\begin{center}[Zu \(Z\) hinzugefügte Konstante nach \textsc{Gauss} \(=\) 55114\('''\).]\end{center}

\noindent\rule{.3\textwidth}{.4pt}

[*) Die Zahl enthält einen kleinen Rechenfehler; sie sollte lauten: 27698,72.]

\noindent[**)\quad »\quad »\quad »\quad »\quad »\quad »\quad »\quad »\quad »\ : 89622,10.]
\clearpage\SourceLeaf{72}\HistoricalHead{65}{R}{MITTELPUNKTSGLEICHUNG NACH ULUGH BEIGH.}\HistoricalFoot{XII.}{9}
Die berechneten Werte enthalten noch Fehler
\[
+0\overset{\prime\prime\prime}{,}278\sin 2A+0\overset{\prime\prime\prime}{,}108-0\overset{\prime\prime\prime}{,}217\sin A-0\overset{\prime\prime\prime}{,}443\cos A.
\]
Nähme man noch einen Fehler von \(+0\overset{\prime\prime\prime}{,}732\cos 2A\) an, so würde die Übereinstimmung noch sehr vergrößert: doch ein solcher Fehler ist unzulässig.

\noindent\begin{tabular}{@{}l l}
\hspace*{\parindent}Korrigierte Konstante & \(55113\overset{\prime\prime\prime}{,}722\)\,[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup].\\
Korrektur von \(e\) & \(-0{,}00000055148\)\\
\end{tabular}
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Über vermutlich unterlaufene Rechenfehler siehe S. 67 unten.]}\endgroup
\[
e=0{,}0337031485\qquad\log e=8{,}5276705
\]
\noindent\begin{tabular}{@{}l l}
Korrekt[ur] des Aphels & \(-1\overset{\prime\prime}{,}4430\)\\
Also Aphel & \(93^0\,0'\,16\overset{\prime\prime}{,}557\)\\
Korrektur der Schiefe & \(-0\overset{\prime\prime}{,}16054\)\,[\textsuperscript{*)}]\\
Also Schiefe & \(23^0\,30'\,16\overset{\prime\prime}{,}83946\).\\
\end{tabular}

\bigskip\bigskip
\begin{center}BEMERKUNGEN.\end{center}
\small
In den »Allgemeinen Geographischen Ephemeriden«, herausgegeben von v. \textsc{Zach}, dritter Band, Februar 1799, Seite 179, sind aus einem Brief von \textsc{Burckhardt} an \textsc{Zach} einige Mitteilungen über die astronomischen Tafeln \textsc{Ulugh Beighs}, des Fürsten von Samarkand und bekannten Astronomen aus dem XV. Jahrhundert, abgedruckt. Dabei findet sich auch ein Abdruck von »\textit{Ulugh Beighs Zeitgleichungstafel im Auszuge, zur Verwandlung der mittleren Zeit in scheinbare}«. Dieser Tafel liegen nach \textsc{Burckhardt} die Werte:
\begin{center}\begin{tabular}{@{}l l}
Schiefe der Ekliptik & \(=23^0\,30'\,17''\)\\
Länge des Aphels & \(=92^0\,36'\,37''\)\\
Größte Mittelpunktsgleichung & \(=\phantom{0}1^0\,55'\,53\overset{\prime\prime}{,}2\)\\
\end{tabular}\end{center}
\noindent zugrunde, und die Zeitgleichung ist um die Konstante \(15'\,17''\) vergrößert worden, um durchweg positive Werte zu erhalten.

\textsc{Gauss} hat 1799 diese Zeitgleichungstafel einer Nachrechnung unterzogen und versucht, schärfere Werte der dort benutzten Konstanten abzuleiten, wobei er die Methode der kleinsten Quadrate bereits in vollem Umfang angewandt hat. Er schrieb darüber an \textsc{Zach} in einem Brief, der nicht mehr erhalten ist, und äußert sich später öfter darüber, besonders in einem Brief an \textsc{Schumacher} vom 3. Dezember 1831; die auf diese Rechnung und auf die »Entdeckung« der Methode der kleinsten Quadrate bezüglichen Briefstellen sind in den Werken VIII, S. 136—141 und X 1, S. 373 und 380 abgedruckt.

Die Papiere mit den Rechnungen, die den Beweis für diese frühe, im Frühjahr 1799 erfolgte Anwendung der Methode erbringen sollten, waren nach dem Brief an \textsc{Olbers} vom 24. Januar 1812 (Werke VIII, S 140) »verloren gegangen«. Indessen scheint es (vgl. die Bemerkung, Werke X 1, S. 445, Fußnote *)), dass \textsc{Gauss} wenigstens einen Teil jener Papiere im Jahr 1850 wiedergefunden hat, zusammen mit Aufzeichnungen über den Grad der Konvergenz der Entwicklung der Mittelpunktsgleichung. Über
\clearpage\SourceLeaf{73}\HistoricalHead{66}{L}{VARIA.}
\noindent diese Aufzeichnungen berichtet \textsc{Gauss} nämlich in Briefen an \textsc{Schumacher} vom 6. Dezember 1849 und 5. Februar 1850 (Werke X 1, S. 432, 433), und zwar datiert er sie im ersten Brief aus dem Gedächtnis auf eines der ersten Jahre des XIX. Jahrhunderts, während er im Brief vom 5. Febr. 1850 sagt, er habe jene Aufzeichnungen aufgefunden und das Blatt sei »wohl 50 \(\pm\) Jahre alt«. Dass er die Datierung jetzt bis in die letzten Jahre des XVIII. Jahrhunderts zurückverlegt, könnte seinen Grund darin haben, dass bei diesen auf die Entwicklung der Mittelpunktsgleichung bezüglichen Blättern (abgedruckt Werke X 1, S. 420—428) auch der mit Sicherheit aus dem Jahr 1799 stammende, vorstehend abgedruckte Zettel lag, der zu den 1812 vermissten Papieren gehört. Tatsächlich fanden sich auch im Nachlass beide Aufzeichnungen in einem gemeinsamen Umschlag. Die vorstehend abgedruckte, auf \textsc{Ulugh Beigh} bezügliche trägt jetzt die Bezeichnung Astr. d. 7; sie enthält einen Teil der Rechnung und deren wesentliches Ergebnis, woraus sich der von \textsc{Gauss} eingeschlagene Weg lückenlos feststellen lässt.

Die Zeitgleichung setzt sich bekanntlich aus der Mittelpunktsgleichung und der Reduktion auf die Ekliptik zusammen. Der erste dieser beiden Teile ergibt sich in der \textsc{Ptolemä}ischen Theorie, gleichgültig, ob man den exzentrischen Kreis oder den Epizykel verwendet, aus der Formel

\medskip\noindent\hspace*{2em}1)\hfill\(\sin\mu=e\sin v=e\sin(A-\pi),\)\hfill\null\medskip

\noindent wobei \(\mu\) die Mittelpunktsgleichung, \(v\) die wahre Anomalie, \(A\) die wahre Länge, \(\pi\) die Länge des Perihels und \(e\) die Exzentrizität bedeutet; letztere ist doppelt so groß wie bei der \textsc{Kepler}schen Bewegung. Zur Umwandlung der in Bogensekunden gefundenen Mittelpunktsgleichung in Sonnenzeittertien ist der Faktor \(4\cdot\frac{36525}{36625}\) hinzuzufügen. Die \textsc{Gauss}sche Rechnung nach dieser Formel ist in aller Ausführlichkeit auf dem Zettel vorhanden. Als Argument dient die wahre Länge \(A\) und nicht die mittlere, wie man fälschlich aus der Überschrift schließen könnte, die \textsc{Burckhardt} der Tafel gegeben hat.

Die \textsc{Gauss}sche Berechnung der Reduktion auf die Ekliptik ist nicht mehr vorhanden; die Werte weichen zum Teil um einige Einheiten der letzten Dezimale von den strengen Werten ab. Vielleicht hat sich \textsc{Gauss} einer der vorhandenen Näherungsformeln bedient.

Die Zeitgleichung samt der hinzuzufügenden Konstante ist dann\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{\(\alpha=\) wahre Rektaszension, \(c=\) Konstante, \(A-\alpha=\) Reduktion auf die Ekliptik.}\endgroup

\medskip\noindent\hspace*{2em}2)\hfill\(Z=(A-\alpha)-\mu+c\)\hfill\null\medskip

Beim Abdruck des Zettels ist die ausführliche Berechnung der Mittelpunktsgleichung unterdrückt worden; dagegen sind in der Tabelle zu den Angaben des Originals zwei Spalten hinzugefügt. Das Original enthält außer dem Argument nur die Spalten 2, 5 und 6. Die Zahlen der Spalte 3 sind der Originalrechnung der Mittelpunktsgleichung entnommen, die Spalte 4 ist der Übersicht halber aus den \textsc{Gauss}schen Werten abgeleitet und hinzugefügt worden.

Die Angaben \textsc{Ulugh Beigh}s sind in mittleren Sonnenzeittertien ausgedrückt; \textsc{Gauss} legt seiner Rechnung die zum Teil abgerundeten, durch die Ausgleichung zu verbessernden Näherungswerte

\begin{center}
\begin{tabular}{@{}l@{\ }c@{\ }l@{}}
Exzentrizität & \(=\) & \(0,0337037\)\\
Aphel & \(=\) & \(93^0\,0'\,18''\)\\
Schiefe & \(=\) & \(23^0\,30'\,17''\)\\
Hinzuzufügende Konstante & \(=\) & \(55114\) Zeittertien
\end{tabular}
\end{center}

\noindent zugrunde und rechnet bis auf Hundertstel Tertien. Er bildete (Spalte 6) die Differenz, \textsc{Gauss} minus \textsc{Ulugh Beigh} \(=\Delta Z\). Diese Differenz zeigte einen deutlichen Gang und musste sich daher für eine Ausgleichung nach der Methode der kleinsten Quadrate eignen. Hierbei muss auffallen, dass dieser Gang nicht stärker durch die Abrundung von \textsc{Ulugh Beigh}s Zahlen auf volle Tertien verwischt wird. Bei seiner Rechnung
\clearpage\SourceLeaf{74}\HistoricalHead{67}{R}{BEMERKUNGEN.}\HistoricalFoot{}{9\,*}
\noindent hat \textsc{Gauss} die Gelegenheit genutzt, die Werte der Spalte 2 für \(A=0^0,\ 100^0,\ 160^0\) zu verbessern, da der \textsc{Burckhardt}sche Abdruck hier offenbar Druckfehler enthält. Dort lauten die Angaben \(7'\,16''\,54'''=26214'''\), \(12'\,53''\,16'''=46396'''\), \(16'\,14''\,27'''=58467'''\).

Für die Ausgleichung der Größen \(e\), \(\pi\), \(\varepsilon\) und \(c\) gelten nach den Gleichungen 1) und 2) die Bedingungsgleichungen
\[
\Delta Z=-\sin A\,.\,\Delta(e\cos\pi)+\cos A\,.\,\Delta(e\sin\pi)+\sin 2A\,.\,\Delta(\mathrm{tg}\,\tfrac{1}{2}\varepsilon^2)+\Delta c,
\]
\noindent wenn man \(\mu\), \(A-\alpha\) und \(\mathrm{tg}\,\tfrac{1}{2}\varepsilon^2\) als kleine Größen ansieht\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\footnotetext{\(\varepsilon=\) Schiefe der Ekliptik. --- Unter Vernachlässigung von \(\mathrm{tg}\,\tfrac{1}{2}\varepsilon^4\) ist \(A-\alpha=\mathrm{tg}\,\tfrac{1}{2}\varepsilon^2\,.\,\sin 2A\).}\endgroup.

Infolge des Fortschreitens des Arguments \(A\) in gleichen Intervallen werden die Normalgleichungen zur Bestimmung der Unbekannten besonders einfach, nämlich
\[

\]
\noindent womit man, abweichend von \textsc{Gauss}, erhält:
\[
\Delta Z=+0\overset{\prime\prime\prime}{,}002\sin A-0\overset{\prime\prime\prime}{,}404\cos A+0\overset{\prime\prime\prime}{,}167\sin 2A-0\overset{\prime\prime\prime}{,}003.
\]

\textsc{Gauss} hat aber offenbar den Wert für \(A=260^0\) weggelassen, weil er so stark abweicht, dass er, außer den drei oben erwähnten, ebenfalls als fehlerhaft anzunehmen ist; damit ändern sich die Normalgleichungen wie folgt:
\[
%
\]
\noindent Ihre Lösung führt zu den Werten
\[
\text{3)}\hspace{6em}
%
\]

Diese Zahlen stimmen so nahe mit den \textsc{Gauss}schen überein, dass kein Zweifel über den von ihm eingeschlagenen Weg bestehen kann; vielleicht sind auch bei dieser Rechnung, die nicht mehr vorhanden ist, kleinere Rechenfehler unterlaufen.

Aus \textsc{Gauss}' Werten für die Fehler
\[
%
\]
\noindent erhält man die Korrektionen
\[
%
\]

Der erste dieser Werte stimmt genau mit dem \textsc{Gauss}schen überein, der zweite sehr nahe. Bei der Korrektion der Schiefe hat \textsc{Gauss} offenbar versehentlich\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\footnotetext{Siehe S. 65.}\endgroup{} den halben Wert genommen, da ja tatsächlich die Größe \(\tfrac{1}{2}\varepsilon\) in den Formeln vorkommt. Ebenso\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\endgroup{} dürfte \textsc{Gauss} bei der Berechnung der »korrigierten Konstanten« den Faktor des Arguments \(\sin 2A\), nämlich \(0{,}278\), anstelle von \(0{,}108\) genommen haben.
\clearpage\SourceLeaf{75}\HistoricalHead{68}{L}{VARIA.}
Die \textsc{Gauss}sche Bemerkung über den Fehler mit dem Argument \(\cos 2A\) erklärt sich, wenn man bei der Ausgleichung noch das Glied mit diesem Argument berücksichtigt. Man erhält dann, wieder unter Ausschluss des Wertes für \(A=260^0\):
\[
-0\overset{\prime\prime\prime}{,}183\sin A-0\overset{\prime\prime\prime}{,}437\cos A+0\overset{\prime\prime\prime}{,}231\sin 2A+0\overset{\prime\prime\prime}{,}722\cos 2A+0\overset{\prime\prime\prime}{,}091.
\]
Das Glied in \(\cos 2A\) ist hier bei weitem das größte, und doch ist ein solches durch die Form der Funktion nicht gerechtfertigt. Es ist zu erwarten, dass die Übereinstimmung, wie \textsc{Gauss} sagt, bei Mitnahme dieses Gliedes »noch sehr vergrößert« wird. Man findet nach der Ausgleichung, unter Weglassung des Wertes für \(A=260^0\), die Summe der Fehlerquadrate
\begin{center}
\begin{tabular}{@{}l@{\qquad}c@{\quad}l@{}}
mit Berücksichtigung des Gliedes in \(\cos 2A\) & zu & \(6,17\)\\
ohne diese Berücksichtigung & » & \(15,34\).
\end{tabular}
\end{center}
\textsc{Gauss} sagt in dem Brief an \textsc{Schumacher} vom 3. Dezember 1831 (Werke VIII, S. 138), dass seine Rechnung »zu manchen ganz kuriosen Resultaten geführt« habe, was nach dem Vorigen verständlich ist.

Nach dem Ergebnis der Rechnung hat der Gang der Differenzen \textsc{Gauss} minus \textsc{Ulugh Beigh} als Hauptglied ein solches von der Periode \(\pi\), was schon der bloße Anblick lehrt, der vier Nullstellen zeigt. Da diese Nullstellen nicht bei \(A=0^0\), \(90^0\), \(180^0\), \(270^0\) liegen, sich dort vielmehr Maxima zeigen, muss bei der Kleinheit der übrigen Glieder neben dem Glied in \(\sin 2A\) ein beträchtliches in \(\cos 2A\) erscheinen. Die Bestimmung der Konstanten wird damit gegenstandslos, und das Bemerkenswerte bleibt der ausgeprägte Gang der Differenzen nach dem genannten Glied.

\begin{flushright}\textsc{Brendel}.\end{flushright}
\clearpage\endgroup

%% ---- begin parts/varia_16_encke_076_078a.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{76}\NoSourceHead
\pdfbookmark[0]{16. Eiu Brief an Encke.}{de-div-varia_16_encke_076_078a-0}\hypertarget{de-div-varia_16_encke_076_078a-0}{}\zlabel{de-div-varia_16_encke_076_078a-0}\begin{center}\textbf{16.\quad Eiu Brief an Encke.}\end{center}

\begin{center}\textsc{Gauss} an \textsc{Encke}.\quad 9. Juli 1826.\end{center}

\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent Den Gebrauch, den Sie in Ihren Vorlesungen von solchen Dingen machen, die meinen Vorträgen etwa eigentümlich sein mögen, kann ich ganz Ihrer Beurteilung überlassen.

Ich habe jetzt angefangen, einen 3\textsuperscript{ten} Teil oder ein \textit{Supplementum} meiner \textit{Theoria Combinationis Observationum}[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textit{Supplementum theoriae combinationis observationum etc.}\quad Werke IV, S. 55.]}\endgroup] aufzusetzen für den Fall\SourceUncertain{.}{,} in dem die Daten der Aufgabe nicht in \textls[120]{der} Form vorliegen, die im 1\textsuperscript{ten} Teil vorausgesetzt wird. Obgleich man sie immer in diese Form bringen \textls[120]{kann}, ist es doch oft vorteilhafter, es nicht zu tun, sondern die Aufgabe auf eine ganz eigene Art zu behandeln. Was mir bei dieser Ausarbeitung ganz besonders viel Plage macht, ist die Wahl der Bezeichnungen. Ihnen ist es nicht unbekannt, dass ich bei allen meinen Arbeiten darauf immer große Sorgfalt verwandt habe, gewöhnlich \textls[120]{viel} größere, als man der Arbeit nachher ansieht. Wenn das griechische Alphabet durchweg dem lateinischen entspräche und die großen griechischen Buchstaben dann auch durchweg von den lateinischen verschieden wären, würde man das Ziel der größten, elegantesten Übersichtlichkeit viel leichter erreichen. Das deutsche Alphabet ist mir immer nur ein Notbehelf, zu dem ich mich ungern entschließe, und ebenso wenig mag ich die oben und unten zugleich akzentuierten Bezeichnungen leiden. Im gegenwärtigen Fall vergrößert sich die Schwierigkeit durch einen Nebenumstand. Fast alle Relationen in der 2\textsuperscript{ten} Behandlung haben nämlich eine bewundernswerte Analogie zu denen der ersteren, sodass sich, analytisch betrachtet, fast ganz dieselben Gleichungen ergeben, obwohl hier die darin vorkommenden Größen etwas ganz anderes bedeuten.
\clearpage\SourceLeaf{77}\HistoricalHead{70}{L}{VARIA.}
Aber hin und wieder reichen die Alphabete nicht aus, um immer eine symmetrische Bezeichnung zu gewinnen. Ich denke, in dieser Abhandlung auch einige Zahlenbeispiele zu geben, die meinen und \textsc{Krayenhoffs} Messungen entlehnt sind; durch jene wird dann \textls[120]{implizit} das unverständige Urteil über meine Dreiecke im Lüneburgischen beseitigt, das \textsc{Zach} sich vor einigen Jahren nicht geschämt hat, in seiner Corr. zu drucken[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Siehe Correspondance astronomique etc. du Baron \textsc{de Zach}, vol. X (Genève 1824), S. 164.]}\endgroup], und von dem ich natürlicherweise explizit keine Notiz nehmen kann.

Zugleich wird dadurch das Verständnis erleichtert. Meine beiden ersten Abhandlungen über diesen Gegenstand[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{\textit{Theoria combinationis observationum etc.} Pars prior, Werke IV, S. 1, Pars posterior, ibid. S. 27.]}\endgroup] sind, wie mir scheint, bisher erst von wenigen in Saft und Blut verwandelt worden.

Ein junger Deutscher aus Aachen, \textsc{Dirichlet}, der sich in Paris aufhält, hat mir vor Kurzem eine kleine Abhandlung aus der höheren Arithmetik[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{P. G. \textsc{Lejeune Dirichlet}, \textit{Mémoire sur l'impossibilité de quelques équations indéterminées du cinquième degré,} Paris 1825, Imprimerie de \textsc{Huzard-Courcier}, \textsc{Dirichlet}s Werke I, S. 1 ff.]}\endgroup] zugesandt, die ein ausgezeichnetes Talent verrät. Je seltener die Beispiele sind, dass sich jemand mit diesen Gegenständen vertraut macht --- in Deutschland weiß ich gar keines ---, und je mehr ich überzeugt bin, dass dies eines der besten Mittel ist, das mathematische Talent auch für andere, ganz verschiedene Zweige der Mathematik zu schärfen, umso erfreulicher ist mir das Phänomen und umso betrüblicher würde es sein, wenn sein Vaterland, Preußen, sich zuvorkommen ließe und Frankreich sich auch dieses ausgezeichnete Talent aneignete. Vielleicht haben Sie einmal Gelegenheit, die Aufmerksamkeit einflussreicher Personen auf dasselbe zu lenken. Soweit sich über den Charakter des jungen Mannes aus seinem Brief[\begingroup\GaussNewcommand{\thefootnote}{\textdagger)}\footnotemark\GaussNewcommand{\thefootnote}{[\textdagger)}\footnotetext{Dieser vom 28. Mai 1826 aus Paris datierte Brief ist abgedruckt in \textsc{Dirichlet}s Werken II, S. 373, 374; das Antwortschreiben von \textsc{Gauss} vom 13. September 1826 findet sich in \textsc{Gauss}' Werken II, S. 514, 515.]}\endgroup] schließen lässt, müsste es Ihnen, glaube ich, auch in dieser Hinsicht angenehm sein, wenn er in Berlin fixiert werden könnte. . . . . . . . . .

\bigskip\bigskip
\begin{center}BEMERKUNGEN.\end{center}
{\small Auf das in der \textsc{Zach}schen Correspondance astronomique enthaltene Urteil über die lüneburgischen Dreiecke wurde \textsc{Gauss} aufmerksam gemacht durch \textsc{Olbers} in dem Brief vom 8. Juni 1824 (W. \textsc{Olbers},}
\clearpage\SourceLeaf{78}\HistoricalHead{71}{R}{BRIEF AN ENCKE.\quad KINDERSTERBLICHKEIT.}
{\small\noindent\textit{Sein Leben und seine Werke}, II, 2, S. 310) und durch \textsc{Bessel} in dem Brief vom 23. Oktober 1824 (\textit{Briefwechsel}, S. 440). Eine Äußerung von \textsc{Gauss} über diesen Angriff in dem Brief an \textsc{Bessel} vom 15. Januar 1825 \SourceUncertain{(}{}\textit{Briefwechsel}, S. 444\SourceUncertain{)}{} und der Wortlaut des Angriffs selbst sind wiedergegeben in dem Aufsatz von A. \textsc{Galle}, \textit{Über die geodätischen Arbeiten von Gauss}, Werke XI\,2, Abhandl. 1, S. 93, 94 Fußnote. --- Der erste, hier weggelassene Teil des vorstehend abgedruckten Briefes an \textsc{Encke} enthält unter anderem die Tabelle von \textsc{Gauss}' Pallas-Beobachtungen, die aus einem Brief an \textsc{Bode} vom 10. Juli 1826 im Astronomischen Jahrbuch für 1829 (Berlin 1826), S. 144, 145 (Werke VI, S. 454, 455) wiedergegeben ist.

\begin{flushright}\textsc{Schlesinger}.\end{flushright}}

\bigskip
\begin{center}\rule{.3\textwidth}{.4pt}\end{center}
\bigskip
\clearpage\endgroup

%% ---- begin parts/varia_17_kindersterblichkeit_078b_079.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{de-native-78b}{}\HistoricalHead{71}{R}{BRIEF AN ENCKE.\quad KINDERSTERBLICHKEIT.}
\pdfbookmark[0]{17. Kindersterblichkeit.}{de-div-varia_17_kindersterblichkeit_078b_079-0}\hypertarget{de-div-varia_17_kindersterblichkeit_078b_079-0}{}\zlabel{de-div-varia_17_kindersterblichkeit_078b_079-0}\begin{center}{\Large\textbf{17.\quad Kindersterblichkeit.}}\end{center}
\begin{center}\rule{.7\textwidth}{.4pt}\\[2pt]
[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} V, Altona 1863, S. 325.]\\[-2pt]
\rule{.7\textwidth}{.4pt}\end{center}

\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 12. Juli 1847.\end{center}
Anliegend übersende ich Ihnen, mein teuerster Freund, Ihrer Erlaubnis zufolge mein Schreiben an H[er]rn Geh[eimen] Konferenzrat \textsc{Collin}[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vorsitzender der dänischen Tabellen-Kommission für Sammlung statistischer Angaben. \textsc{Gauss} dankt in diesem Brief für die Übersendung eines statistischen Werkes, die durch Vermittlung von \textsc{Schumacher} geschah.]}\endgroup]. Ich hoffe, dass die Adresse so richtig sein wird. Sie haben es zu verantworten, dass ich mir die Freiheit genommen habe, in dem Brief einige Wünsche anzudeuten, namentlich besonders den, dass das Absterben der Kinder im frühesten Lebensalter in engeren Abstufungen angesetzt werden möge. Veranlasst bin ich zu diesem Wunsch durch die Bemerkung, die ich vor längerer Zeit gemacht habe, dass die bei \textsc{Quetelet} gegebene Tafel (nämlich im Annuaire stereotyp.[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Gemeint ist wohl das von \textsc{Quetelet} herausgegebene »Annuaire de l'Observatoire Royal de Bruxelles« ; dieses enthält in der Tat an den weiter im Text von \textsc{Gauss} angegebenen Stellen eine \textit{Table de Mortalité}.]}\endgroup], z. B. für 1844, p. 193, für 1846, p. 185) sich für die ersten sechs Monate durch Eine Formel mit einer fast wunderbaren Übereinstimmung darstellen lässt. Ich habe dabei freilich in dem Brief noch eine Äußerung hinzugesetzt, die ich etwas modifizieren könnte, nämlich dass ich nicht genau wisse, auf welche Tatsachen sich \textsc{Quetelets} Angaben gründen. Nachdem ich nämlich jenen Brief schon beendet und versiegelt hatte, fand ich bei \textsc{Quetelet} \textit{sur l'homme} p. 144 der
\clearpage\SourceLeaf{79}\HistoricalHead{72}{L}{VARIA.}
\noindent\textsc{Rie}[c]\textsc{ke}schen Übersetzung[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{A. \textsc{Quetelet}, \textit{Sur l'homme et le développement de ses facultés, ou essai de physique sociale,} 2 voll., Paris 1835; deutsche Ausgabe besorgt von Dr. V. A. \textsc{Riecke} unter dem Titel: \textit{Über den Menschen und die Entwicklung seiner Fähigkeiten oder Versuch einer Physik der Gesellschaft,} Stuttgart 1838.]}\endgroup] Zählungen aus Westflandern, die, wie es scheint, die Grundlage der Zahlen im Annuaire gewesen sind. Ich habe jedoch deshalb den Brief nicht noch einmal öffnen und abändern wollen.

Vielleicht interessiert es Sie, wenn ich jene Formel hier beifüge. Die letzte Spalte[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Die Anzahl der lebenden Kinder des Alters \(n\)]}\endgroup] wird nämlich für die ersten sechs Monate durch die Formel
\[
10000-A\sqrt[3]{n}\,,
\]
\noindent wo \(\log A=3{,}98273\) und \(n\) die Anzahl der Monate, mit einem Grad von Übereinstimmung dargestellt, den man sonst bei Mortalitätstafeln niemals findet. Weiter hinaus, von 1 Jahr---4 Jahren, gibt die Formel mehr als die Tafel, von 5 Jahren bis zum Ende aber weniger. Die große Übereinstimmung in den ersten sechs Monaten würde ich, wenn sie sich durch andere Zählungen in anderen Ländern (versteht sich eventuell mit anderen Konstanten) gleichfalls fände, daraus erklären, dass in den ersten 6 Monaten eine vergleichsweise geringe Komplikation von Todesursachen stattfindet; das nachherige Überschreiten der Todesfälle der Formel durch die Todesfälle der Wirklichkeit durch das Eintreten neuer Todesursachen, Kinderkrankheiten, die eben erst im zweiten Halbjahr zum Vorschein kommen; endlich die Abweichung im entgegengesetzten Sinn von 5 Jahren an sehe ich bloß als einen Beweis dafür an, dass jene Formel nicht die wahre naturgemäße Form\begingroup\GaussNewcommand{\thefootnote}{***)}\footnote{Es ist im Übrigen ein kurioser Umstand, dass die Formel das Lebensende auf 100 Jahre 7 Monate ergibt; ein Umstand, der aber infolge der obigen Bemerkung eigentlich gar keine Bedeutung hat.}\endgroup{} hat, aber einer naturgemäßeren für kleine Werte von \(n\) nahezu äquivalent ist. Übrigens bemerke ich, dass \textsc{Moser}[\begingroup\GaussNewcommand{\thefootnote}{†)}\footnotemark\GaussNewcommand{\thefootnote}{[†)}\footnotetext{\textsc{Ludwig F. Moser}, \textit{Die Gesetze der Lebensdauer u.\,s.\,w.}, Berlin 1839. Dort wird S. 281---283 für die Anzahl der von je einem Neugeborenen im Alter \(x\) noch Lebenden für die 30 ersten Lebensjahre die Formel gegeben: \(y=1-0{,}2\sqrt[4]{x}\).]}\endgroup] eine ähnliche Formel wie die obige angegeben hat, dass er aber die Biquadratwurzel anstelle meiner Kubikwurzeln hat. Dann lässt sich allerdings eine notdürftige Übereinstimmung für eine längere Reihe von Jahren erzwingen, aber die schöne Übereinstimmung im ersten halben Jahr geht verloren. Ich könnte hierüber noch vieles andere hinzufügen, was aber mehr Zeit erfordern würde, als ich jetzt diesen Andeutungen widmen kann.\ .\ .\ .\ .
\clearpage\endgroup

%% ---- begin parts/varia_18_bremen_080_096.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{80}\NoSourceHead\HistoricalFoot{XII.}{10}
\pdfbookmark[0]{18. Schriftstücke zu den trigonometrischen Messungen im Bremischen.}{de-div-varia_18_bremen_080_096-0}\hypertarget{de-div-varia_18_bremen_080_096-0}{}\zlabel{de-div-varia_18_bremen_080_096-0}\begin{center}\textbf{18. Schriftstücke zu den trigonometrischen Messungen im Bremischen.}\end{center}
\begin{center}{\footnotesize Aus dem Staatsarchiv der freien Hansestadt Bremen.}\\[2pt]\rule{2em}{.4pt}\end{center}

\begin{center}[1.]\end{center}
\begin{center}Schreiben von W. \textsc{Olbers} an den Senat der Stadt Bremen\begingroup\GaussNewcommand{\thefootnote}{*}\footnotemark\GaussNewcommand{\thefootnote}{*)}\footnotetext{\{Verlesen in der Senatsversammlung am 15\textsuperscript{ten} Januar 1823. Beschlossen: an die Kommission für auswärtige Angelegenheiten, um unter Hinzuziehung des Herrn Senators J. \textsc{Gildemeister} diesen Gegenstand zu beraten und darüber zu berichten.\}}\endgroup.\end{center}

\noindent\hspace*{12em}\{Eure Magnifizenz\par
\noindent erlaubten und befahlen mir hochgeneig[te]st, Ihnen das, was ich Ihnen über eine wünschenswerte Verbindung der dänisch-hannoverschen Gradmessung mit der englisch-französischen mündlich vorzutragen die Ehre hatte, schriftlich einzureichen. Ich habe dies im beiliegenden Aufsatz versucht und muss nur gehorsamst um Nachsicht und Verzeihung bitten, wenn das Formale dabei gar nicht beachtet ist.

Mit der größten Verehrung

\noindent\hfill Eurer Magnifizenz\hspace*{1.5em}\par
\noindent V. G. d. 10\textsuperscript{t} Januar 1823.\hfill gehorsamster Diener\par
\noindent\hfill W. \textsc{Olbers}.\}\hspace*{2.5em}\par

\vspace{4\baselineskip}

\{Die von den Regierungen mehrerer Staaten angeordneten und zum Teil mit beträchtlichem Kostenaufwand ausgeführten Messungen zur genauen Bestimmung der Figur unserer Erde haben sich besonders in den letzten 30 Jahren sehr vervielfältigt und sind mit einer Schärfe und Sorgfalt ausgeführt
\clearpage\SourceLeaf{81}\HistoricalHead{74}{L}{VARIA.}
\noindent worden, die alles, was früher unter \textsc{Ludewig} dem 14\textsuperscript{ten} und 15\textsuperscript{ten} in Frankreich, England und Peru und später im Kirchenstaat, Oesterreich, Piemont, Pensilvanien usw. unternommen und geleistet wurde, weit übertrifft. Die große, von der französischen Nationalversammlung zur Bestimmung des Meters beschlossene und von Dünkirchen bis zur balearischen Insel Iviça ausgedehnte Gradmessung gab dazu den Impuls. England veranstaltete eine ähnliche Messung von der Insel Wight bis zu den schottischen Inseln. Die schon 1788 von französischen nnd englischen Kommissaren gemeinsam durch Dreiecke hergestellte Verbindung zwischen den Sternwarten von Paris und Greenwich schien noch nicht mit all der Sorgfalt und Genauigkeit ausgeführt zu sein, die die jetzt immer weiter vervollkommneten Instrumente gewähren können, und so ist in diesem Sommer gemeinsam von \textsc{Arago} und \textsc{Mudge} die gegenseitige Lage dieser beiden Sternwarten aufs Genaueste bestimmt worden. So hat man nun einen großen zusammenhängenden Bogen eines Meridians von Iviça im Mittelmeer bis Unst auf den schottischen Inseln gemessen, der mehr als \(22^0\) beträgt.

Doch gerade diese großen und genauen Messungen haben gelehrt, dass ein einzelner Meridianbogen, so groß seine Ausdehnung auch sein mag, noch nicht ausreicht, um die Figur der Erde vollständig kennenzulernen. Die Meridiane sind einander nicht völlig gleich und zeigen manche Unregelmäßigkeiten, die zum Teil vielleicht auch durch lokale Unterschiede in der Dichte der oberen Erdschichten verursacht sind. Es ist deshalb erforderlich, dass mehrere Meridianbögen gemessen werden, wenn man die nicht ganz regelmäßige Gestalt des Erdsphäroids genau genug bestimmen will. Dies hat den ruhmwürdigen König von Dänemark bewogen, eine mit den besten Instrumenten und Hilfsmitteln aufs Schärfste auszuführende Messung des Meridianbogens in seinen Staaten von Lauenburg bis Skagen in Jütland zu befehlen, die jetzt seit mehreren Jahren unablässig von Professor \textsc{Schumacher} betrieben wird. Um den Bogen noch weiter zu verlängern, schlug der dänische Monarch dem damaligen Prinzregenten, dem jetzigen König von Grossbrittanien und Hannover, vor, diese dänische Gradmessung auch auf hannoverscher Seite bis Thüringen fortzusetzen. S[ein]e Majestät hat darin eingewilligt, die nötigen Befehle nach Hannover gegeben, und seit zwei Jahren
\clearpage\SourceLeaf{82}\HistoricalHead{75}{R}{TRIGONOMETRISCHE MESSUNGEN IM BREMISCHEN.}\HistoricalFoot{}{10*}
\noindent ist Hofrat \textsc{Gauss} damit beschäftigt, den Bogen vom Inselsberg in Thüringen bis Lauenburg zu messen.

Auch der Kaiser von Russland ist diesem Beispiel gefolgt und hat eine Gradmessung von Liefland über den Finnischen Meerbusen hinweg durch Finland bis an Laplands Grenzen befohlen. Die Instrumente dazu sind schon angeschafft, die vorläufigen Rekognoszierungen durchgeführt, und im nächsten Jahr wird die Operation selbst beginnen.

So werden wir also bald die Krümmung mehrerer Meridianbögen unseres Erdsphäroids miteinander vergleichen können. Aber das ist noch nicht alles. An die zur Bestimmung des Meridianbogens gemessenen Dreiecke lassen sich leicht andere anschließen und so ein großes Land ganz mit genau bestimmten Dreiecken überziehen. Durch diese Dreiecke wird nicht nur die geographische Lage aller Dreieckspunkte gegen den Meridian, auf den sie sich beziehen, gegeben: sie dienen nicht nur zur unentbehrlichen Kontrolle und Anlehnung aller zu anderen Zwecken\SourceUncertain{,}{.} z. B. für ein Kataster, vorzunehmenden speziellen Messungen: sondern da durch sie auch die Länge eines Bogens des Parallelkreises bekannt wird, sind sie für die Bestimmung der Gestalt der Erde ebenso wichtig wie die Meridiangradmessung selbst. Ganz Frankreich und ganz Grossbrittanien sind schon mit solchen Dreiecken überzogen. An die französischen Dreiecke schließen sich diejenigen an, die Generalleutnant \textsc{von Krayenhof}[\textsc{f}] mit musterhafter Genauigkeit über die Niederlande, Holland und Ostfriesland bis an die Grenze des Herzogtums Oldenburg geführt hat. Die Preußen haben sich weiter südlich an die französischen Dreiecke angeschlossen und unter der Leitung des Generalleutnants \textsc{von Müffling} ihre Dreiecke vom Rhein bis nach Berlin geführt; wahrscheinlich werden sie diese noch bis an die Grenzen von Liefland und Curland fortsetzen. Churhessen wird sich an die hannoversche Gradmessung anschließen, und Professor \textsc{Gerling} aus Marburg wird ganz Hessen mit einem Dreiecksnetz bedecken. Auch in Oberitalien sind auf österreichischer Seite \textsc{Carlini}, auf sardinischer Seite \textsc{Plana} damit beschäftigt, eine Dreieckskette von der französischen Grenze bis zum Adriatischen Meerbusen zu ziehen. In wenigen Jahren dürfen wir also hoffen, den größten Teil von Europa, von den Pirenäen und Brest bis Petersburg, trianguliert zu sehen.

Unter den bisher unternommenen Gradmessungen scheint die dänisch-
\clearpage\SourceLeaf{83}\HistoricalHead{76}{L}{VARIA.}
\noindent hannoversche an Schärfe und Genauigkeit noch alles zu übertreffen\SourceUncertain{,}{.} was bisher bei ähnlichen Messungen geleistet wurde. Der größere und reichere Vorrat an ganz vorzüglichen, zum Teil neu erfundenen Instrumenten und das bewundernswürdige Genie\SourceUncertain{,}{.} der Scharfsinn, die Geschicklichkeit und Sorgfalt von Hofrat \textsc{Gauss} und Professor \textsc{Schumacher} scheinen dies zu verbürgen. Umso mehr wäre es zu wünschen\SourceUncertain{,}{.} dass diese Gradmessung unmittelbar mit der französisch-englischen in Verbindung gebracht würde. Dies kann am besten geschehen, wenn die holsteinischen und lüneburgischen, von \textsc{Schumacher} und \textsc{Gauss} gemessenen Dreiecke durch andere Dreiecke bis an die \textsc{Krayenhof}[\textsc{f}]schen geführt werden. \textsc{Krayenhof}[\textsc{f}]s östlichste Seite ist Stollham-Varel, schon diesseits der Jahde. \textsc{Gauss}' westlichste Seiten sind Hamburg-Wilsede und Wilsede-Falckenberg, sodass der Zwischenraum nicht mehr groß ist und diese Verbindung für sehr leicht gehalten werden könnte, wenn nicht ein ganz ebenes, von Wäldern durchzogenes Land, wie es das Herzogtum Bremen ist, zuweilen eigene, aber doch stets zu beseitigende Schwierigkeiten böte.

Die Verbindung der \textsc{Gauss}schen und \textsc{Krayenhof}[\textsc{f}]schen Dreiecke könnte vielleicht am bequemsten über Sandstädt und Neuenkirchen erfolgen: aber sie muss und wird über Bremen geschehen, um so Bremen und Oldenburg mit einzubeziehen.

Ob man in Hannover daran denkt\SourceUncertain{,}{.} die Verbindung mit den \textsc{Krayenhof}[\textsc{f}]schen Dreiecken schon jetzt vornehmen zu lassen, ist mir nicht bekannt. Es scheint, dass das Ministerium die Gradmessung nur auf ausdrücklichen Befehl des Königs veranstaltet hat, auf die es sich sonst, da es bei dem Zustand der Finanzen jede nicht dringende Ausgabe gern vermeidet, vielleicht nicht eingelassen hätte. Es könnte sein, dass man sich, eben aus diesem Prinzip einer sonst lobenswerten Sparsamkeit, damit begnügen wollte, nur streng den königlichen Befehl zu befolgen und weiter nichts auszuführen als das, was dieser ausdrücklich vorschreibt. Indessen würde man in Hannover das Aufschieben der für diese Verbindung nötigen Operationen bald bereuen. Geschehen muss sie doch einmal, über kurz oder lang: der Zustand der Wissenschaft erfordert sie zu gebieterisch. Auch wird Hannover bald die Notwendigkeit spüren, das ganze Königreich für ein Kataster mit einem Dreiecksnetz zu überziehen, von dem die für jene Verbindung erforderlichen Dreiecke einen großen und notwendigen Teil ausmachen. Jetzt ist alles für diese Ver-
\clearpage\SourceLeaf{84}\HistoricalHead{77}{R}{TRIGONOMETRISCHE MESSUNGEN IM BREMISCHEN.}
\noindent messungen einmal organisiert, alle erforderlichen Instrumente angeschafft und in der brauchbarsten Ordnung: jetzt wird sich also alles mit der Hälfte der Kosten, der Mühe und der Zeit ausführen lassen\SourceUncertain{,}{.} die man wird aufwenden müssen\SourceUncertain{,}{.} wenn man die Operation noch einige Jahre verschiebt.

Für die Stadt Bremen würde unmittelbar aus der Verbindung der \textsc{Gauss}ischen und \textsc{Krayenhof[f]}ischen Dreiecke nur der Nutzen entstehen, dass die geographische Lage der Stadt\SourceUncertain{,}{.} sowie ihre Höhe über dem Spiegel der Nordsee aufs Genaueste bestimmt würden. Ich muss gehorsamst anheimstellen, ob dieser besondere Nutzen für die Stadt\SourceUncertain{,}{.} verbunden mit der so oft rühmlichst bewiesenen Neigung eines hohen Senats, auch im Allgemeinen den Fortgang der Wissenschaften zu befördern\SourceUncertain{,}{.} ihn vielleicht veranlassen könnte, diese Anschließung der \textsc{Gauss}ischen Vermessung an die französische auch unter einigem Aufwand von Kosten zu bewirken. Sollte der hohe Senat dazu geneigt sein, so wäre wohl unmaßgeblich dem Geheimen Kabinettsrat \textsc{Hoppenstedt}, der über die Vermessungsangelegenheit beim Königlichen Ministerium referiert, privat zu eröffnen, dass man mit allem Interesse, das ein für die Wissenschaften so wichtiges Unternehmen einflößen könne, die von der hannoverschen Regierung veranstaltete Gradmessung verfolge, und da der hohe Senat überzeugt sei, dass eine Verbindung dieser Gradmessung mit der französisch-englischen durch ihre Anschließung an die \textsc{Krayenhof[f]}ischen Dreiecke sowohl für die Bestimmung der Gestalt der Erde als auch für die Geographie des nördlichen Deutschlands, ja des nördlichen Europa überhaupt, von größtem Nutzen sein werde, sei man von bremischer Seite gern bereit, wenn die hannoversche Regierung diese Verbindung ausführen lassen wolle, durch Stellung und Besoldung eines tüchtigen Gehilfen während der dazu nötigen Operationen diese zu befördern, zu erleichtern und zu beschleunigen. Mit Instrumenten sei man aber durchaus nicht versehen und müsse diese\SourceUncertain{,}{.} sowie die Instruktion des Gehilfen, von der Güte des H[errn] Hofrat \textsc{Gauss} erwarten, dem der Gehilfe natürlich ganz untergeordnet bliebe.

Höchstwahrscheinlich wird eine solche Eröffnung von bremischer Seite die hannoversche Regierung veranlassen, diese so wünschenswerte Anschließung schon jetzt im Fortgang des gegenwärtigen Vermessungsgeschäfts vornehmen zu lassen. Vielleicht wird sie das Angebot eines von bremischer Seite zu stellenden Gehilfen ablehnen; wenn sie es aber annimmt, so können die
\clearpage\SourceLeaf{85}\HistoricalHead{78}{L}{VARIA.}
\noindent Kosten nicht sehr bedeutend sein. Genau lassen sie sich nicht veranschlagen\SourceUncertain{,}{.} weil man nicht wissen kann, welche Schwierigkeiten das Gelände zwischen der Elbe und der Weser den Messungen vielleicht entgegensetzen mag; vermutlich werden sie aber noch unter 600 \Reichsthaler{} und ganz gewiss nicht über 1000 \Reichsthaler{} betragen.

\begin{flushright}\textsc{Wilh. Olbers}.]\end{flushright}

\bigskip\Needspace{13\baselineskip}
\begin{center}[2.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Hoppenstedt}.\quad Göttingen\SourceUncertain{,}{.} 5. Februar 1823.\end{center}
\noindent\hspace*{4em}Hochwohlgeborener Herr\\
\hspace*{4em}Hochzuverehrender Herr Geheimer Kabinettsrat.

Infolge Ihrer gütigen Aufforderung habe ich die Ehre, über den Gegenstand, den das hierbei zurückfolgende Schreiben des Herrn Doktor \textsc{Olbers} angeregt hat, Folgendes zu erwidern.

Herr Doktor \textsc{Olbers} hat vollkommen recht, wenn er der Verbindung der hannoverschen Gradmessung mit der Triangulierung des Generals \textsc{von Krayenhoff} eine große Wichtigkeit beimisst. Letztere Messungen knüpfen bei Dünkirchen unmittelbar an die französische Gradmessung an, die sich bekanntlich bis zu den Balearischen Inseln erstreckt und die ihrerseits wieder mit den wichtigen, vom verstorbenen General \textsc{Mudge} in England ausgeführten Messungen über den Kanal hinweg in Verbindung gebracht ist. Meine Triangulierung hingegen knüpft im Norden an die dänischen Messungen an, die demnächst bis Skagen an der Nordküste von Jütland und bis Copenhagen ausgedehnt werden sollen\SourceUncertain{,}{.} und im Süden an die preußischen und hessischen, wodurch eine Verbindung vom Rhein bis Schlesien bewirkt werden wird. --- Es springt ins Auge, dass eine Verbindung dieser beiden großen Messungssysteme von sehr großer Wichtigkeit sein muss, nicht bloß für die Geographie von Hannover und Norddeutschland, sondern, wie man wohl sagen kann, für die von Europa\SourceUncertain{,}{.} sowie im Hinblick auf die Gestalt der Erde. Die \textsc{Krayenhoff}schen Messungen sind übrigens durch den Druck bekannt gemacht, und ich habe mich selbst durch vielfache Prüfungen überzeugt, dass sie mit ganz vorzüglicher Sorgfalt ausgeführt sind.
\clearpage\SourceLeaf{86}\HistoricalHead{79}{R}{TRIGONOMETRISCHE MESSUNGEN IM BREMISCHEN.}
Die Verbindung meiner Dreiecke mit den \textsc{Krayenhoff}schen ließe sich übrigens auf mehr als einem Weg herstellen. --- Wird eine Reihe von Dreiecken über Bremen geführt, so würde der Anschluss in Ostfriesland geschehen; man könnte jedoch auch weiter südlich durch das Osnabrucksche ein Dreiecksnetz führen und den Anschluss bei Bentheim vollenden. --- An sich dürften beide Wege hinsichtlich der Schwierigkeiten der Ausführung ungefähr gleich stehen, soweit ich es bis jetzt beurteilen kann. --- Wenn jedoch zwischen beiden gewählt werden muss, dürfte doch der über Bremen den Vorzug verdienen. --- Denn ganz abgesehen davon, dass das großzügige Angebot des Senats der Stadt Bremen Berücksichtigung verdient, ist es auch an sich für die mathematische Geographie wünschenswert, dass Bremen und Lilienthal, wo so manche astronomischen Beobachtungen gemacht worden sind, mit in das Dreiecksnetz kommen, und zweitens wird auf diesem Weg auch die Verbindung mit der Nordsee und dadurch die Möglichkeit erreicht werden, alle meine relativen Höhenmessungen in absolute über der Meeresfläche umwandeln zu können, ein Vorteil, der beim südlicheren Weg verloren ginge. ---

Im Hinblick auf diesen vielfachen Nutzen erkläre ich mich gern bereit, die Arbeiten, die eine solche Erweiterung der unmittelbaren Gradmessungsoperationen erfordern würde, auf mich zu nehmen, wenn ich dazu höheren Ortes autorisiert werde. ---

Die Erfahrungen des vorigen Jahres haben hinlänglich bewiesen, wie sehr die Arbeiten durch die Vergrößerung der Zahl der Gehilfen gefördert worden sind. Ich würde daher bei einer Erweiterung des Plans beantragen, mir noch einen weiteren Gehilfen beizugeben, wenn mir das Angebot des bremischen Senats darin nicht schon zuvorgekommen wäre, vorausgesetzt, dass die hohe königlich hannoversche Regierung sich nicht etwa bewogen findet, es abzulehnen. Ich für meinen Teil hätte übrigens kein Bedenken, einen \textls[120]{von Herrn Doktor} \textsc{Olbers} \textls[120]{empfohlenen} Gehilfen gern anzunehmen, da ich dann von seiner Brauchbarkeit im Voraus überzeugt sein könnte. ---

Im Hinblick auf den Nutzen, den meine Messungen für die Geographie des Königreichs Hannover in mehr als einer Beziehung haben können, halte ich es für meine Pflicht, hier noch einen Umstand besonders zu erwähnen. ---

Beinahe alle meine bisherigen Dreieckspunkte liegen zu ebener Erde auf offenem Feld oder auf Bergspitzen und werden eigentlich durch aufgemauerte
\clearpage\SourceLeaf{87}\HistoricalHead{80}{L}{VARIA}
\noindent Steinpostamente gebildet, auf denen die Instrumente aufgestellt werden. Nur im Jahr 1821, gleich zu Anfang, habe ich zwei große Signaltürme errichtet, danach aber, als sich die hohe Brauchbarkeit der Heliotrope noch über meine Erwartung bewährte, niemals wieder, zum größten Gewinn für die Genauigkeit und Schnelligkeit der Operationen.

Allerdings ist diese Einrichtung doch mit einer großen Unannehmlichkeit verbunden. Trotz der von den jeweiligen Beamten erlassenen Drohungen und der für Anzeigen ausgelobten Belohnungen hat sich doch der rohe Mutwille fast an allen diesen Postamenten vergriffen und sie mehr oder weniger beschädigt, ja eines auf dem Hohenhagen ist ganz weggestohlen worden. Ich habe nun zwar nach Möglichkeit Vorkehrungen getroffen, um an den Punkten, an denen im bevorstehenden Sommer noch beobachtet werden muss, die genaue Identität der Stelle wiederherstellen zu können, und es ist wohl auch zu hoffen, dass dies in diesem Jahr noch bei \textls[120]{allen} Punkten möglich sein wird. Dass jedoch nicht \textls[120]{nach einigen Jahren} dieser oder jener Hauptdreieckspunkt so vollkommen zerstört sein könnte, dass die Anschließung neuer Messungen in Dreiecken erster Ordnung unmöglich würde, dürfte sich schwerlich verbürgen lassen. Aus diesem Grund dürfte es daher sehr ratsam sein, diejenigen Erweiterungen der Triangulierung\SourceUncertain{,}{.} die gewünscht werden, \textls[120]{baldmöglichst} vorzunehmen. ---

\indent In größter Verehrung habe ich die Ehre zu verbleiben\par
\noindent\hspace*{.45\textwidth}Euer Hochwohlgeboren\par
\noindent\hspace*{\parindent}Göttingen, den 5. Februar 1823.\hfill gehorsamster Diener\hspace*{1em}\par
\noindent\hfill C. F. \textsc{Gauss}.\hspace*{3.5em}\par

\bigskip\bigskip\Needspace{8\baselineskip}
\begin{center}[3.]\end{center}
\begin{center}An den Hohen Senat der freien Stadt Bremen.\end{center}
\begin{center}Bericht des Hofrats \textsc{Gauss}\\
über die im Jahr 1824 ausgeführten trigonometrischen Messungen.\end{center}
Der Hohe Senat der freien Stadt Bremen hat die im Jahr 1824 von mir unternommenen Messungen auf so großzügige und so vielfache Weise gefördert,
\clearpage\SourceLeaf{88}\HistoricalHead{81}{R}{TRIGONOMETRISCHE MESSUNGEN IM BREMISCHEN.}\HistoricalFoot{XII.}{11}
\noindent dass ich mich der Pflicht, einen Bericht über sie zu erstatten. nur mit dem Gefühl der lebhaftesten Dankbarkeit entledigen kann.

Die von mir in den Jahren 1821---1823 von der südlichen Grenze des Königreichs Hannover längs des Göttinger Meridians bis Hamburg ausgeführte Triangulierung, zunächst zur Fortsetzung der dänischen Gradmessung bestimmt, war an den südlichsten Punkten mit der preußischen und hessischen Vermessung\SourceUncertain{,}{.} und durch letztere mittelbar mit der darmstädtischen, bayerischen, württembergischen und österreichischen in Verbindung gebracht. Wenn erst alle diese Messungen vollendet sein werden, wird Eine Kette von Dreiecken von der Nordspitze Jütlands bis Italien, an die türkische Grenze und bis nach Russland hinein laufen.

Eine nicht minder kolossale Kette bilden die englischen und französischen Dreiecke, die von Schottland bis zu den Balearischen Inseln laufen, und mit ihnen sind bei Dünkirchen die holländischen verbunden, die sich bis über Ostfriesland erstrecken.

Zu Beginn des Jahres 1824 erhielt ich von Sr. K. Majestät den ehrenvollen Auftrag, mittels einer durch das Bremische zu führenden Dreieckskette die hannoverschen Dreiecke mit den \textsc{Krayenhof}[\textsc{f}]schen und dadurch jene beiden großen Dreieckssysteme miteinander zu verbinden.

Leichter als auf dem vorgeschriebenen Weg hätte sich die Verbindung ohne Zweifel weiter südlich, über das Osnabrückische und Bentheim, ausführen lassen, wo das Terrain solchen Operationen weit günstiger gewesen wäre. Der nördliche Weg bot dagegen andere, sehr wichtige Vorteile: die Verbindung mit dem Meer und dadurch die Verwandlung der relativen Höhenmessungen in absolute sowie die Anknüpfung Bremens, eines in den Annalen der Astronomie so wichtig gewordenen Punktes. Seitdem ist auch Helgoland ein astronomisch bemerkenswerter Platz geworden, und seine trigonometrische Anknüpfung ist wünschenswert geworden.

Die großen Schwierigkeiten auf dem nördlichen Weg entspringen teils aus der Beschaffenheit des Terrains, teils aus dem gewöhnlichen Zustand der Atmosphäre.

Das Land, flach und von Waldungen in allen Richtungen durchschnitten, bietet nur wenige als Dreieckspunkte brauchbare Plätze, sofern die Dreiecke von bedeutender Größe sein sollen, und die Tauglichkeit ist umso
\clearpage\SourceLeaf{89}\HistoricalHead{82}{L}{VARIA.}
\noindent schwerer zu erkennen, als sie nicht von der Beschaffenheit der Plätze an sich, sondern von ihren Verhältnissen zueinander abhängt. Die höheren Plätze sind öfters unbrauchbar, weil sie sich nicht untereinander verbinden lassen; dagegen erlauben zuweilen ganz unscheinbare Plätze Kombinationen, deren Möglichkeit man erst nach mühsamem Studium des Landes und langem vergeblichem Suchen zu erkennen das Glück hat. Die meisten Verbindungen findet man nicht offen vor, sie müssen erst durch Holzlichtungen erzwungen werden, und die möglichst schonende, präzise und schnelle Ausführung solcher Durchhaue hängt wiederum von einer bereits genauen Bekanntschaft mit dem Land ab.

Ganz besonders erschwert wird das Auffinden tauglicher Kombinationen durch die gewöhnlich dunstige Beschaffenheit der Atmosphäre, eine Folge des weit verbreiteten Moorbrennens. Man kann sich monatelang an einem Platz aufhalten, ohne auch nur ein einziges Mal die entfernten Gegenstände zu bemerken, die man bei ganz reiner Luft ohne viel Mühe erkennt.

Dieser Umstand stört gleichfalls die Ausführung der Messungen selbst, wenn auch, bei Verwendung heliotropischer Zielpunkte, nicht ganz in demselben Grad wie das Auffinden tauglicher Kombinationen. Wenn freilich, was nicht selten vorkommt, der Moorrauch so dicht ist, dass Gegenstände unsichtbar werden, die kaum eine Wegstunde entfernt sind, so muss natürlich alles Messen aufhören; dagegen dringt bei schwächeren Graden des Moordampfs das Licht der Heliotrope noch durch, wenn von den Hügeln oder Türmen, auf denen sie aufgestellt sind, längst nicht die geringste Spur mehr zu erkennen ist.

Das großzügige Angebot des Hohen Senats, mir einen besonderen Gehilfen beizugeben, musste mir daher doppelt willkommen sein, da ich wegen des erwähnten Umstands fast ausschließlich auf heliotropische Zielpunkte beschränkt war und die Arbeiten offenbar umso mehr gefördert werden, je mehr von den Plätzen, zwischen denen ich auf meiner jeweiligen Station Winkel zu messen hatte, gleichzeitig mit Heliotropen besetzt werden konnten. Die Lenkung des Heliotroplichts erfordert einen sorgfältigen, in der Handhabung des Instruments hinlänglich eingeübten Gehilfen; sie ist aber nur eine der den Gehilfen obliegenden Funktionen, und nicht weniger wichtig sind die Dienstleistungen bei den ersten Rekognoszierungen, beim Aufsuchen tauglicher Plätze, bei der Untersuchung der Hindernisse, die den Verbindungen im Weg stehen,
\clearpage\SourceLeaf{90}\HistoricalHead{83}{R}{TRIGONOMETRISCHE MESSUNGEN IM BREMISCHEN.}\HistoricalFoot{}{11*}
\noindent bei der Ausführung der Durchhaue usw.\ \ So wie hierzu mancherlei Eigenschaften erforderlich sind, Tätigkeit, Leichtigkeit, sich zu orientieren, scharfe Sinne, körperliche Gewandtheit\SourceUncertain{,}{.} z. B. beim Erklettern hoher Bäume u. dgl., so muss ich dem mir beigegebenen Gehilfen \textsc{Klüver} das Zeugnis ausstellen, dass er diese Eigenschaften in ausgezeichnetem Grad besitzt\SourceUncertain{,}{.} und sich bei den ihm aufgetragenen Geschäften sehr nützlich gemacht hat.

Die im Jahr 1823 zuerst von mir, danach in größerem Umfang von einem meiner Gehilfen und zuletzt im September von Herrn Senator \textsc{Gildemeister} und dem erwähnten Stud. \textsc{Klüver} in der Gegend von Bremen bis zu den Dreiecken der Gradmessung vorgenommenen Rekognoszierungen hatten eine Menge nützlicher Notizen geliefert, waren jedoch noch weit davon entfernt, einen bestimmten ausführbaren Plan für die neuen Dreiecke zu begründen.\ \ So viel war gewiss, dass diese entweder an die Seite Falkenberg-Wilsede oder an die Seite Wilsede-Hamburg oder an beide angelehnt werden mussten, und für die eine wie für die andere war durch die Plätze Elmhorst und Litberg ein erstes Dreieck ermittelt; inwiefern sich aber die anderen durch die Rekognoszierungen bekannt gewordenen Plätze mit jenen zu neuen Dreiecken verbinden lassen würden, blieb noch größtenteils unentschieden.

Dies war die Lage der Dinge, als ich am 20. Mai die Arbeiten auf dem Falkenberg eröffnete.\ \ Die Messungen an den schon eingerichteten Dreieckspunkten\SourceUncertain{,}{.} die Untersuchungen zur Ermittlung neuer Punkte und deren Instandsetzung wurden mit gleicher Tätigkeit und planvoll ineinandergreifend betrieben, und ungeachtet der Erschwerung durch den fast immerwährenden Moorrauch war schon gegen Ende Junius der Plan zu einem sehr schönen Dreiecksnetz bis nach Bremen ausfindig gemacht und waren die Plätze eingerichtet.\ \ Der Elmhorst schloss sich nämlich, wie schon gesagt, an den Falkenberg und Wilsede an, der Litberg an Hamburg, Wilsede und den Elmhorst, der Bullerberg an Wilsede und den Elmhorst, die Brüttendorfer Höhe an den Litberg, Wilsede und den Bullerberg, der Bottel an Wilsede, Brüttendorf und den Bullerberg, schließlich Bremen an Brüttendorf und den Bottel.\ \ Während sich dieser Plan nach und nach herausbildete, waren zugleich die Messungen selbst der Reihe nach an den vier Plätzen Falkenberg, Elmhorst, Bullerberg und Bottel bereits abgeschlossen.
\clearpage\SourceLeaf{91}\HistoricalHead{84}{L}{VARIA.}
Während ich dann mit den Messungen auf der Brüttendorfer Höhe beschäftigt war, ließ ich durch zwei meiner Gehilfen die Gegend von Bremervörde, Basdahl, Gnarrenburg, Hambergen bis zum Weiherberg untersuchen, aber alle Bemühungen, einen Platz zu finden, der mit dem Litberg und Brüttendorf oder mit Brüttendorf und Bremen zu einem neuen Dreieck verbunden werden könnte, blieben völlig fruchtlos. Da ich nun gegen Mitte des Julius die Messungen auf der Brüttendorfer Höhe in Bezug auf die in das Dreieckssystem aufgenommenen Punkte vollendet hatte, hielt ich es für das Beste, hier vorerst nicht länger zu verweilen, sondern sofort die Messungen in Bremen zu beginnen. Zugleich ließ ich eine Rekognoszierung im Hoyaischen vornehmen, in der Hoffnung, hier die Möglichkeit eines Fortschreitens auf der Südseite um Bremen herum ausfindig zu machen. Doch auch diese Versuche blieben durchaus ohne Erfolg, da das ganz flache, von Wald durchschnittene Land nirgends einen dominierenden Punkt bot.

Es hätte also jetzt um die weitere Fortsetzung sehr misslich gestanden, wenn ich nicht zum Glück auf dem Ansgariusturm eine unerwartete Beobachtung gemacht hätte, nämlich dass dort die Spitze des Turms von Zeven gerade noch sichtbar wird. Dieser Turm war 1823 und 1824 wiederholt von meinen Gehilfen besucht und für die Messungen für unbrauchbar erklärt worden, da nach keiner Seite hin etwas Entferntes sichtbar gewesen war. Jetzt aber stand fest, dass vom Turm von Zeven aus der Ansgariusturm gesehen werden könne, und eine sogleich wiederholte Untersuchung jenes Turms ergab dazu das nicht minder wichtige und unerwartete Resultat, dass auch der Wilseder Berg dort sichtbar war. Man täte unrecht, die frühere Nichtbeachtung dieser wichtigen Umstände einer Fahrlässigkeit der Gehilfen bei den Rekognoszierungen zuzuschreiben; der gewöhnlich dunstige Zustand der Atmosphäre erklärt sie hinlänglich.

Es ergab sich nun die Möglichkeit eines neuen Plans\SourceUncertain{,}{.} der in der beigefügten Karte mit stärkeren Linien eingezeichnet ist. Zeven ließ sich mit dem Bottel nicht verbinden (wegen zu hohen dazwischenliegenden Terrains), wohl aber mittels eines bedeutenden Durchhaus mit dem Steinberg, der seinerseits, gleichfalls mittels eines großen Durchhaus, mit Wilsede zu verknüpfen war. Die Richtung vom Steinberg nach Bremen war offen, und die von Zeven zum Litberg ließ sich mit geringer Mühe öffnen. Die Messungen, die
\clearpage\SourceLeaf{92}\HistoricalHead{85}{R}{TRIGONOMETRISCHE MESSUNGEN IM BREMISCHEN.}
\noindent sich auf die Plätze Bullerberg, Bottel und Brüttendorf beziehen, könnte man jetzt gewissermaßen als unnötig betrachten, zumindest hätte ich sie nicht gemacht, hätte die Möglichkeit des neuen Plans gleich anfangs ermittelt werden können\begingroup\GaussNewcommand{\thefootnote}{*}\footnotemark\GaussNewcommand{\thefootnote}{*)}\footnotetext{Indessen hätte ich selbst in diesem Fall die beiden großen und kostspieligen Durchhaue nicht \textls[120]{ausführen können}, ohne vorher durch anderweitige, wohl fast ebenso viel Zeit kostende Messungen die gegenseitige Lage der Plätze schon mit großer Genauigkeit ermittelt zu haben, und nicht \textls[120]{ausführen dürfen} und \textls[120]{wollen}, ohne vorher die anderen Möglichkeiten erschöpft zu haben.}\endgroup. Einmal gemacht, dürfen sie aber beim heutigen mathematischen Stand der höheren Geodäsie nicht unterdrückt werden, sondern müssen nach bestimmten Prinzipien dazu beitragen, die Genauigkeit der Endresultate zu vergrößern.

Nachdem alles in Bezug auf die beiden neuen Plätze in die Wege geleitet war, wurden erneute Rekognoszierungen zum weiteren Fortbauen auf der Seite Bremen-Zeven veranstaltet. Es fand sich ein geeigneter Punkt in Brillit und später ein zweiter auf dem hohen Rücken der Garlster Haide, die auf dieser Seite den Horizont von Bremen begrenzt und das unmittelbare Anknüpfen eines entfernteren Platzes unmöglich macht.

Während nun alle diese Punkte von Bremen aus eingeschnitten wurden, war die Jahreszeit so weit vorgerückt, dass ich höchstens noch hoffen konnte, die Messungen auf den sechs noch nicht besuchten Stationen, Garlsterhaide, Brillit, Zeven, Steinberg, Litberg und Wilsede, in diesem Jahr zu absolvieren. Ich durfte daher in Bremen die Ergebnisse neuer Rekognoszierungen, während derer die Messungen selbst hätten ruhen müssen, nicht abwarten, sondern begann, indem ich einem meiner Gehilfen eine vorläufige Bereisung des Oldenburgischen von Wildeshausen bis Langwarden auftrug, selbst am 22. August, die Messungen an den genannten sechs Plätzen der Reihe nach vorzunehmen. An den fünf ersten wurde ich auch noch leidlich, auf dem Wilseder Berg aber so wenig vom Wetter begünstigt, dass ich dort während eines dreiwöchigen Aufenthalts die nötigen Messungen nicht ganz zu meiner Zufriedenheit vollenden konnte und wegen des immer winterlicher werdenden Wetters die Messungen für dieses Jahr abschließen musste. In einer günstigeren Jahreszeit würde ein nochmaliger Aufenthalt von wenigen Tagen auf diesem Berg ausreichen, um das noch Fehlende zu ergänzen.
\clearpage\SourceLeaf{93}\HistoricalHead{86}{L}{VARIA.}
In dem Landstrich, der meine äußersten Dreieckspunkte noch von den \textsc{Krayenhof}[\textsc{f}]schen und vom Meer trennt, sind zwar ebenso große, wenn nicht größere Hindernisse vonseiten des Geländes und der Atmosphäre zu erwarten wie in demjenigen, der der Schauplatz der Messungen von 1824 gewesen ist; doch wird die genäherte Kenntnis der Lage vieler Punkte, die sich aus den zwar wenig genauen älteren oldenburgischen Vermessungen schöpfen lässt, das Auffinden geeigneter Dreieckspunkte, wo es solche gibt, bedeutend erleichtern. Einige wichtige Hinweise dazu haben mir meine eigenen Messungen bereits geliefert, namentlich die Sichtbarkeit der Türme von Bremerlehe und Varel auf der Garlster Haide. Sollten sich, was freilich noch ungewiss ist, jene beiden Plätze auch untereinander und Bremerlehe (mittels eines, wahrscheinlich bedeutenden, Durchhaus) mit Brillit verbinden lassen, so wären schon zwei neue schöne Dreiecke ausfindig gemacht und mit ihnen ein großer Schritt zur Vollendung getan. Ob die Hoffnung nicht zu kühn ist, Bremerlehe unmittelbar mit Neuwerk zu verbinden, ist noch unentschieden, aber die Ausführbarkeit des Dreiecks Neuwerk-Wangeroog-Helgoland ist gewiss\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Ebenso wie die des Dreiecks Helgoland-Neuwerk-Eiderstedt, dessen Messung aber nicht zu meinem Ressort gehören würde, sondern dem dänischen Astronomen überlassen bleiben müsste.}\endgroup. Auf alle Fälle darf ich mir schmeicheln, dass die größten Schwierigkeiten jetzt bereits überwunden sind und dass alles der wichtigen Unternehmung einen glücklichen Ausgang verspricht.

\begin{center}\rule{6em}{0.4pt}\end{center}

Zur Erläuterung dieses Berichts füge ich noch eine im Verhältnis von \(\frac{1}{100000}\) der natürlichen Größe gezeichnete Karte bei[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Das Original der Karte misst \SourceUncertain{85,5}{8?,5} \(\times\) 57 cm, es wurde zum Zweck der Reproduktion fotografisch verkleinert. Die im Original farbig gezeichneten Linien sind in der Reproduktion wie folgt wiedergegeben: die roten Linien durch \textemdash\,·\,\textemdash\,·\,\textemdash\,·\,\textemdash, die grünen vollen Linien durch \(+\,+\,+\,+\,+\,+\), die grünen punktierten Linien durch \(\triangleright\triangleright\triangleright\triangleright\triangleright\triangleright\). Die schwarzen Linien des Originals sind unverändert geblieben. Die Basis bei Lüneburg ist im Original durch eine rote Doppellinie bezeichnet. Die Ortsnamen wurden orthographisch getreu nach dem Original abgeschrieben.]}\endgroup], die die Messungen vom Jahr 1824 vollständig, ferner einen Teil meiner früheren und einen Teil der \textsc{Krayenhof}[\textsc{f}]schen und \textsc{Schumacher}schen Dreiecke darstellt. Die holländischen und dänischen Dreiecke sind rot, die hannoverschen schwarz gezeichnet, und zwar die vom Jahr 1824 mit vollen, die früheren mit punktierten Linien; die
\clearpage\SourceLeaf{94}\NoSourceHead
\begin{center}
\adjustbox{max width=\linewidth}{
}
\end{center}
\clearpage\SourceLeaf{96}\HistoricalHead{87}{R}{TRIGONOMETRISCHE MESSUNGEN IM BREMISCHEN.}
\noindent einfachsten Übergänge sind durch starke Linien, die anderen durch schwache dargestellt. Außerdem sind die projektierten Kombinationen grün dargestellt, wobei die durchgezogenen Linien offene Verbindungen anzeigen\SourceUncertain{,}{.} die punktierten solche, deren Ausführbarkeit noch ungewiss ist. Die sonst in die Karte eingetragenen Orte können dazu dienen\SourceUncertain{,}{.} sich von der Lage der Dreieckspunkte, deren Namen sonst großenteils unbekannt sein dürften, und von der Reichhaltigkeit der Ausbeute der Messungen für die Geographie des Königreichs einen Begriff zu machen, da die Lage aller dieser Orte durch Nebendreiecke, und bei den meisten von mir selbst, bestimmt ist.

\begin{flushright}C. F. \textsc{Gauss}.\qquad\end{flushright}

\indent Göttingen, den 17. Februar 1825.

\bigskip\bigskip
\begin{center}BEMERKUNGEN.\end{center}
{\small
Zum Vorstehenden vergleiche man außer dem Aufsatz von A. \textsc{Galle}, \textit{Über die geodätischen Arbeiten von Gauss} (Werke XI 2, Abh. I) auch den Briefwechsel zwischen \textsc{Gauss} und \textsc{Olbers} (W. \textsc{Olbers}, \textit{Sein Leben und seine Werke II, 1, 2}, insbesondere die Briefe von \textsc{Olbers} an \textsc{Gauss} vom 9. Juni 1822, 6. Februar und 5. April 1823, von \textsc{Gauss} an \textsc{Olbers} vom 24. Juli, 24. Oktober, 29. Dezember 1822, 6. Februar und 10. April 1823, sowie viele spätere Briefe.

In dem Brief vom 9. Juni 1822 regt \textsc{Olbers} zuerst die Verbindung der hannoverschen mit den \textsc{Krayenhoff}schen Dreiecken an, indem er sagt: »Aber .\ .\ .\ . wenn auch Ihre Gradmessung durch die \textsc{Müffling}schen Dreiecke schon im Süden mit der französischen zusammenhängt, so wäre es doch für die Geographie und in so vielfacher Hinsicht höchst interessant, wenn sich auch das nördliche Ende derselben an die \textsc{Krayenhoff}schen Dreiecke anschließen ließe. Vorläufig wollte ich also nur bitten, wenn es irgend \textls[120]{Zeit} und \textls[120]{Gelegenheit} erlaubt, von den Stationen Winsen, Falkenberg, Wilsede und Hamburg oder Steinbeck auch die noch sichtbaren entferntesten westlichen Punkte mitzubeobachten. Es würde dann darauf ankommen, wie nahe diese westlichen Punkte unserem Bremen kommen würden, und ob es möglich sei, von hier aus die Lücke durch einige Dreiecke auszufüllen.«

Die Verhandlungen wurden, außer durch den unter 1. abgedruckten Bericht von \textsc{Olbers} an den Bremer Senat, durch das in dem unter 2. abgedruckten Brief erwähnte Schreiben von \textsc{Olbers} an \textsc{Hoppenstedt} eingeleitet. \textsc{Hoppenstedt} erbat sich darauf \textsc{Gauss}' Ansicht, die dieser in dem unter 2. abgedruckten Brief erstattet, und schrieb daraufhin wiederum an \textsc{Olbers} (vgl. die Briefe von \textsc{Gauss} vom 6. Februar 1823 und von \textsc{Olbers} vom 5. April 1823).

Die unter 1. und 3. abgedruckten Schriftstücke befinden sich im Original im Staatsarchiv der Freien Hansestadt Bremen, das unter 2. abgedruckte ebendort in Abschrift. Eine erste Veröffentlichung ist durch Dr. C. H. W. \textsc{Finke} in den \textit{Bremer Nachrichten} vom 23. August 1924 erfolgt. Dank dem Entgegenkommen des Staatsarchivs konnten dem vorstehenden Abdruck die Handschriften zugrunde gelegt werden.

\begin{flushright}\textsc{Brendel}.\qquad\end{flushright}
}
\clearpage\endgroup

\GaussFitTablestrue%% the edition's file hook (FitTables)
%% ---- begin parts/varia_19_soldner_097_104.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{97}\NoSourceHead
\pdfbookmark[0]{19. Zwei Briefe von Gauss an Joh. Georg Soldner.}{de-div-varia_19_soldner_097_104-0}\hypertarget{de-div-varia_19_soldner_097_104-0}{}\zlabel{de-div-varia_19_soldner_097_104-0}\begin{center}\textbf{\large 19. Zwei Briefe von Gauss an Joh. Georg Soldner.}\end{center}
\begin{center}\small [\textsc{Franz Johann \SourceUncertain{Müller}{Muller}}, \textit{Johann Georg Soldner der Geodät,} München 1914,\\ S. 149--155. Handschriften im Landesvermessungsamt zu München.]\end{center}

\bigskip
\begin{center}[1.]\end{center}
\begin{center}\large Wohlgeborener Herr Steuerrat.\end{center}
Durch meine Messungen im vorigen Sommer ist die Verknüpfung meiner Dreiecke mit den \textsc{Schumacher}schen\SourceUncertain{,}{.} soweit diese zu meinem Ressort gehören, ganz vollendet, und nur auf einem oder ein paar dänischen Punkten werden die Messungen einiger dritter Winkel nochmals zu wiederholen sein. Dies wird aber keinen merklichen Einfluss mehr auf die Anknüpfung von Altona an meine Dreiecke haben können. Es trifft sich gerade, dass die kleine Sternwarte des Hrn. Prof[essor] \textsc{Schumacher} in Altona, die mit trefflichen Instrumenten ausgestattet ist, nur 15 Meter von dem Meridian der Göttinger Sternwarte entfernt liegt, nämlich von dem Meridiandurchschnitt, in dem die \textsc{Reichenbach}schen Instrumente aufgestellt sind. \textsc{Schumacher} hat nun bereits begonnen, seinen \textsc{Reichenbach}schen Meridiankreis zu gebrauchen, und seine bisherigen Beobachtungen ergeben eine Polhöhe, die \(5''\) kleiner ist als die durch meine Dreiecke aus der Polhöhe von Göttingen abgeleitete.

Obgleich \textsc{Schumachers} Messungen noch kein endgültiges Resultat liefern können, ist ihre Anzahl doch schon zu beträchtlich\SourceUncertain{,}{.} als dass man annehmen dürfte, die späteren Beobachtungen würden diesen Unterschied größtenteils beseitigen.

Bei meinen Rechnungen habe ich die von \textsc{Wahlbeck}[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{H. Joh. Walbeck}, \textit{De forma et magnitudine telluris, ex dimensis arcubus meridiani definiendis,} Aboae 1819, wieder abgedruckt mit einer Einleitung in der Zeitschrift f. Vermessungswesen 1893, Bd. 22. S. 426--434].}\endgroup] aus der Gesamtheit aller brauchbaren Gradmessungen abgeleiteten Dimensionen der Erde
\clearpage\SourceLeaf{98}\HistoricalHead{89}{R}{GAUSS AN SOLDNER.}\HistoricalFoot{XII.}{12}
\noindent zugrunde gelegt\SourceUncertain{,}{.} und Euer Wohlgeboren werden mir wohl glauben, wenn ich ohne viele Worte bloß versichere, dass im geodätischen und im rechnerischen Teil des Unternehmens nichts ist, was eine mit jenem Unterschied im Verhältnis stehende Wirkung hervorbringen könnte.

So hätten wir denn beim Gebrauch \textsc{Reichenbach}scher Meridiankreise in Deutschland ein ähnliches Phänomen wie diejenigen, die in neueren Zeiten so oft besprochen worden sind.

Altona liegt in einer ganz flachen Gegend, noch ziemlich weit vom Meer entfernt; \textls[120]{sehr} bedeutende Bergmassen finden sich auch in der Nähe von Göttingen nicht.

Von dem oben angeführten Resultat bitte ich vorerst noch \textls[120]{gar keinen} weiteren Gebrauch zu machen, da ich nicht weiß, ob dies Hrn. Prof. \textsc{Schumacher} nicht ungelegen sein könnte. Ich hätte auch Ihnen gegenüber eine noch unreife Mitteilung nicht erwähnt, wenn sich mir nicht durch diesen Umstand wieder mit großer Lebhaftigkeit der Wunsch aufgedrängt hätte\SourceUncertain{,}{.} dass auch \textls[120]{unsere} beiden Sternwarten Bogenhausen und Göttingen durch Dreiecke verbunden seien und diese dann auch nach denselben Prinzipien wie die anderen Dreiecke berechnet werden möchte[n].

Vielleicht ist der erste Wunsch im Grunde schon gewissermaßen erfüllt.

Ich habe nämlich im September und Oktober bei einem wiederholten Besuch mehrerer meiner Dreieckspunkte und unter Mitwirkung von \textsc{Gerling} die hannoverschen Dreiecke mit den kurhessischen verknüpft.

Um Ihnen eine anschauliche Vorstellung zu geben, lege ich eine Zeichnung des hessischen Dreiecksnetzes und seiner Verbindung mit dem meinigen hier bei[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Der Maßstab 1\,:\,1000\,000 ist der der \textsc{Gauss}schen Originalzeichnung; die Wiedergabe auf S. 90 entspricht der in der \textsc{Müller}schen Schrift und dürfte annähernd den Maßstab 1\,:\,1500\,000 haben.}\endgroup]. Von meinem Dreieckssystem habe ich nur den südlichsten Teil gezeichnet, da Sie das Übrige bis Hamburg (mit Ausnahme einiger noch in diesem Jahr hinzugekommener Punkte und Verbindungen) bereits aus \textsc{Schumachers} Astronomischen Nachrichten Nr. 24 I[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Astron. Nachr. Bd. I, Nr. 24, 1822, S. 441---444, Werke IX, S. 397---400.]}\endgroup] kennen.

Die hessischen Dreiecke sind zwar erst zum Teil wirklich ausgeführt, liefern aber doch schon hinreichende Materialien, um den Taufstein und Feld-
\clearpage\SourceLeaf{99}\HistoricalHead{90}{L}{VARIA.}

\noindent berg vorläufig an meine Dreiecke anzuschließen, vorbehaltlich weiterer Ausfeilung, wenn die Dreiecke erst vollständig gemessen sein werden.

Taufstein und Feldberg sind aber zwei bayerische Punkte in der Zeichnung, die Sie mir vor drei Jahren schickten[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vgl. \textsc{Soldners} Brief an \textsc{Gauss} vom 13. Mai 1821, abgedruckt in F. J. \textsc{Müllers} oben genannter Schrift, S. 131—134.]}\endgroup] mit der Bemerkung, dass Sie nicht wüssten, ob im damaligem Augenblick die Dreiecke schon wirklich gemessen seien oder nicht.

\begin{center}

\end{center}

Wahrscheinlich ist dies doch, da seitdem 3 Sommer vergangen sind, wenigstens jetzt geschehen.

Ich habe daher keinen dringenderen Wunsch, als die sämtlichen bay-
\clearpage\SourceLeaf{100}\HistoricalHead{91}{R}{GAUSS AN SOLDNER.}\HistoricalFoot{}{12*}
\noindent rischen Dreiecke, die von der N.-W. Landesgrenze bis Bogenhausen gehen, baldmöglichst mitgeteilt zu erhalten, und zwar sehr wohl auf die jeweiligen Zentren reduziert, aber im Übrigen unverändert und ohne Ausgleichung. Ich zweifle nicht, dass die liberale bayrische Regierung eine solche Mitteilung gern gutheißen wird, zumal ich weiß, dass Hr. Prof[essor] \textsc{Bohnenberger} in den Besitz derjenigen Dreiecke gesetzt worden ist, die München und Tübingen verbinden. Ich hoffe daher, dass eine ähnliche Gunst auch mir nicht abgeschlagen werden wird. Ich biete im Übrigen Gegenseitigkeit an.

Sollten Euer Wohlgeboren nicht selbst im Besitz der Dreiecke sein und sie mir auch nicht ohne allzu viel Mühe für Sie verschaffen können, so bitte ich Sie wenigstens um einen Hinweis, auf welchem Weg ich dazu gelangen kann. Am allerwünschenswertesten wäre es freilich, wenn die bayrische Regierung \textls[120]{bald} eine Veröffentlichung \textls[120]{sämtlicher} Dreiecke erster Ordnung anordnete und dadurch auch die anderen Staaten, in denen ähnliche Messungen mit guten Hilfsmitteln ausgeführt worden sind, zur Nachahmung anregte. Je mehr alle diese Messungen nach und nach miteinander verknüpft werden, desto mehr gehören sie dem ganzen gebildeten Europa, der Mitwelt und der Nachwelt an und sollten daher auch durch den Druck in dessen tatsächlichen Besitz gebracht werden.

Unsere Regierung ist nicht abgeneigt, die hannoverschen Dreiecke nach Westen fortsetzen zu lassen, wodurch sie sich an die \textsc{Krayenhoff}schen (bekanntlich \textls[120]{gedruckten}) und dadurch an die französischen und englischen anschließen werden. Die preußischen Messungen sind zwar durch \textsc{Tranchots} Dreiecke auch schon mit denen der franz[ösischen] Gradmessung verbunden, jedoch sind die \textsc{Tranchot}schen Dreiecke nicht veröffentlicht, für das Publikum also so gut wie gar nicht vorhanden, und Gen[eral] \textsc{von Müffling} besitzt sie selbst nur in einer unvollständigen Form (wie es scheint, nach \textsc{Delambres} widerwärtiger Methode auf die Sehnenwinkel reduziert und diese schon auf die Summe \(180^0\) ausgeglichen; in ähnlicher Form besitze ich einige von \textsc{Epailly} in Ostfriesland gemessene Dreiecke), wodurch sie jeden höheren wissenschaftlichen Wert verlieren. --- Bei den hessischen Messungen wird ein 12-z[ölliger] Theodolit von \textsc{Ertel}, dem meinigen ganz ähnlich, gebraucht. Bei unseren großen Verbindungsdreiecken wurde bloß Heliotroplicht verwendet.

Über manches andere behalte ich mir vor, mich ein anderes Mal mit
\clearpage\SourceLeaf{101}\HistoricalHead{92}{L}{VARIA.}
\noindent Ihnen zu unterhalten, und füge nur noch die Versicherung der großen Hochachtung bei, mit der ich verbleibe Ihr gehorsamer Diener

\indent Göttingen, den 12. November 1823.\hfill C. F. \textsc{Gauss}.

\bigskip\bigskip
\begin{center}[2.]\end{center}
\begin{flushright}Göttingen, den 21. Januar 1824.\end{flushright}
Euer Wohlgeboren gefällige vorläufige Mitteilungen[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Siehe \textsc{Soldners} Brief an \textsc{Gauss} vom 26. Dezember 1823, abgedruckt bei F. J. \textsc{Müller} a. a. O., S. 136---137.]}\endgroup], die bayrischen Messungen betreffend, waren mir sehr angenehm und haben schon mehrfache Vergleiche ermöglicht, die sehr befriedigend ausgefallen sind. Ich finde z. B. den Log[arithmus] der Seite Taufstein-Orb, aus der dänischen Basis durch die ganze Reihe meiner u[nd] durch die \textsc{Gerling}schen Dreiecke abgeleitet, in Toisen 4,2892383\SourceUncertain{,}{.} nach Ihnen 4,2892335. Unterschied 0,0000048. Ferner das Azimut des Feldbergs auf dem Taufstein\SourceUncertain{,}{.} aus der durch das P[assage]-I[nstrument] der Gött. Sternwarte erhaltenen Orientierung meiner Dreiecke abgeleitet, \(60^0\,35'\,7\overset{\prime\prime}{,}976\)\SourceUncertain{,}{.} nach Ihnen \(60^0\,35'\,1\overset{\prime\prime}{,}5\). Unterschied \(6\overset{\prime\prime}{,}476\). Ferner die geogr[aphische] Lage aus meinen Messungen, Göttingen \(=\) \(51^0\,31'\,48\overset{\prime\prime}{,}7\) gesetzt

\begin{center}\small
\begin{tabular}{@{}l@{\quad}r@{\,}r@{\,}r@{\quad}c@{\quad}r@{\,}r@{\,}r@{\quad}r@{}}
 & \multicolumn{3}{c}{\footnotesize Breite} & {\footnotesize Aus den bayr. Mess.} & \multicolumn{3}{c}{\footnotesize Länge v. Göttingen} & {\footnotesize also München von Göttingen}\\
Orberreisig & \(50^0\) & \(11'\) & \(25\overset{\prime\prime}{,}466\) & \(-1\overset{\prime\prime}{,}966\) & \(-0^0\) & \(33'\) & \(30\overset{\prime\prime}{,}979\) & \(+1^0\,37'\,51\overset{\prime\prime}{,}221\)\\
Taufstein & \(50\) & \(31\) & \(6{,}385\) & \(-\SourceUncertain{1{,}785}{1.785}\) & \(-0\) & \(42\) & \(16{,}788\) & \(51{,}212\)\\
Feldberg & \(50\) & \(13\) & \(59{,}997\) & \(-1{,}797\) & \(-1\) & \(29\) & \(9{,}241\) & \(51{,}459\)\\
Kreuzberg & \(50\) & \(22\) & \(17{,}071\) & --- & \(+0\) & \(2\) & \(14{,}943\) & ---\\
Mannheim & \(49\) & \(29\) & \(15{,}530\) & \(-2{,}090\) & \(-1\) & \(29\) & \(0{,}298\) & \(51{,}402.\)\\
\end{tabular}
\end{center}

Die sich auf Mannheim beziehenden Zahlen habe ich aus den mir seit meinem letzten Brief durch die Gefälligkeit des Hrn. \textsc{Eckhardt} vollständig mitgeteilten darmstädtischen Dreiecken abgeleitet\SourceUncertain{,}{.} die ich an die bloß aus den hessischen Messungen gefolgerte Lage des Feldbergs und Dünsberges, also ohne jede Mitwirkung der preußischen Messungen, angeknüpft habe. Diese Rechnung ergab zugleich den Logar[ithmus] der darmstädtischen Basis Darmstadt-Griesheim in Toisen, aus der dänischen Basis gefolgert, 3,5994562,
\clearpage\SourceLeaf{102}\HistoricalHead{93}{R}{GAUSS AN SOLDNER.}
\noindent während die unmittelbare Messung 3,5994560 ergab, Unt[erschied] \(=\) 0,0000002. Den Kreuzberg (Observatorium) hat \textsc{Gerling} vom Inselsberg und von der Milseburg aus geschnitten, wenn auch nur wenige Male, und darauf ist meine Rechnung gegründet\SourceUncertain{,}{.} deren Ergebnis ich zum beliebigen Vergleich mit dem bayrischen beigefügt habe.

Ich muss noch bemerken:

\noindent\hangindent=1.5em\hangafter=0\llap{1.\ }dass die Länge der dänischen Basis erst vorläufig angegeben ist, da die Me\SourceUncertain{ss}{s}stangen erst noch mit dem neuerdings aus Paris erhaltenen Toisen-Etalon verglichen werden sollten; auch ist sie noch nicht auf den Meereshorizont reduziert; letztere Reduktion wird jedoch nur klein sein und vermutlich den obigen Unterschied der Linie Taufstein-Orberreisig noch weiter vermindern.

\noindent\hangindent=1.5em\hangafter=0\llap{2.\ }Auch die Verbindung meines Dreieckssystems ist noch nicht vollkommen und wird es, wenn auf der dänischen Seite noch einige Winkel gemessen sind, noch mehr werden.

\noindent\hangindent=1.5em\hangafter=0\llap{3.\ }In den benutzten hessischen Dreiecken sind auch zum Teil erst 2 Winkel gemessen, namentlich sind die Stationen Meisner u[nd] Knill noch nicht besucht worden.

Sie sehen, dass\SourceUncertain{,}{.} wenn sämtliche Messungen erst vollendet sein werden, die bayrischen Messungen mit den nordischen in einen schönen Zusammenhang kommen. Die eigentliche Verbindungsseite ist Orb-Taufstein; der Feldberg ist eigentlich kein kurhessischer Standpunkt, sondern bisher nur von der Bergerwarte u[nd] dem Taufstein (nicht, wie in meiner Zeichnung unrichtig angegeben, vom Johannisberg) geschnitten worden und wird demnächst auch noch vom Dünsberg geschnitten werden. Es wäre zu wünschen, dass auch der Feldberg selbst noch zu einer Station gemacht und die Richtungen zum Dünsberg und Taufstein eingeschnitten würden. Vielleicht haben dies indessen die bayrischen Trigonometer bereits getan, obgleich der Dünsberg nicht zu ihrem System gehört, da letzterer Punkt durch ein Signal sichtbar gemacht wird.

Die Verknüpfung meiner Messungen mit den bayrischen macht nun mein Verlangen, bald in den Besitz der letzteren[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{In \textsc{Gauss}' Nachlass befindet sich ein autographiertes Heft \textit{Resultate des Hauptdreiecksnet\SourceUncertain{s}{z}es über das Königreich Bayern} mit den Messungsergebnissen, dabei ein Blatt mit einer Zeichnung von \textsc{Gauss}' Hand, überschrieben \textit{Würtembergsche Dreiecke und deren Verbindung mit den Bayrischen und Badischen.}}\endgroup] zu kommen, umso leb-
\clearpage\SourceLeaf{103}\HistoricalHead{94}{L}{VARIA.}
\noindent hafter, da ich gern sämtliche Messungen nach ein und derselben Methode und denselben Grundgrößen berechnen möchte. Sie machen mir Hoffnung darauf, und ich würde mich Ihnen dadurch sehr verpflichtet fühlen. Meinen letzten Brief, der die Gründe meines Wunsches noch ausführlicher enthält\SourceUncertain{,}{.} können Sie nach Belieben zu diesem Zweck vorlegen, da Prof[essor] \textsc{Schumacher} bloß wünscht, dass \textls[120]{öffentlich} nicht eher von dem Unterschied der berechneten und gemessenen Breiten die Rede sein möge, als bis er selbst Gelegenheit nimmt, davon zu reden.

Ich kenne den Umfang der bayrischen Messungen nicht genug, um beurteilen zu können, ob es von meiner Seite nicht zu unbescheiden wäre, um eine Abschrift der Winkel sämtlicher Hauptdreiecke zu bitten. In diesem Fall schränke ich meinen Wunsch jetzt nur auf die westliche Hälfte ein, wodurch mit meinen Messungen teils die astron[omischen] Punkte Bogenhausen, Darmstadt u[nd] Tübingen, teils sämtliche württembergischen Messungen in Verbindung kommen. Ich bitte \textls[120]{bloß} um die Winkel der \textls[120]{Haupt}dreiecke, wie sie wirklich gemessen sind, d.\ i. zwar auf Zentren reduziert, aber \textls[120]{nicht} ausgeglichen. Auch verlange ich \textls[120]{gar keine Rechnungen}. Endlich wiederhole ich mein Angebot, Ihnen alles, was Sie von meinen eigenen Messungen, die übrigens zu ihrer Zeit ausführlich veröffentlicht werden sollen, zu haben wünschen, mit Vergnügen mitzuteilen. Meinen Rechnungen liegen die von \textsc{Walbeck} berechneten Dimensionen des Erdsphäroids zugrunde.

Mit \textsc{Schumacher} habe ich die korrespondierenden Beobachtungen von etwa einem Dutzend Zenitsternen verabredet. Indessen ist das Wetter bisher sehr ungünstig gewesen, und da diese Sterne bald bei Tage kulminieren, so zweifle ich\SourceUncertain{,}{.} dass wir eine ausreichende Anzahl Beobachtungen erhalten werden. \textsc{Bessel} ist auch davon in Kenntnis gesetzt. In jenem Fall werden wir nachher eine neue Reihe vornehmen, und wenn Sie Neigung haben, auch an diesen Beobachtungen teilzunehmen, werde ich Ihnen das Verzeichnis demnächst zusenden. Zenitsterne beseitigen fast ganz die Zweifel, die sonst noch wegen Refraktion und Flexion bestehen können, und die Gleichzeitigkeit der Beobachtungen macht uns von den Ungewissheiten in der Aberration, dem Schwanken der Erdachse\SourceUncertain{,}{.} der Präzession u[nd] eigenen Bewegung sowie von der Befürchtung unabhängig, dass noch kleine unbekannte Anomalien vorhanden sein könnten.
\clearpage\SourceLeaf{104}\HistoricalHead{95}{R}{GAUSS AN SOLDNER.}
\noindent Ich bin daher neugierig auf die Resultate. Die Beobachtungen mit dem Zenitsektor in Göttingen und Altona sollen erst noch künftig gemacht werden.

Ich glaube schon in meinem vorigen Brief bemerkt zu haben, dass die hannoverschen, dänischen u[nd] kurhessischen Dreiecke mit ganz gleichen Instrumenten gemessen sind, d. h. mit 12\,zölligen \textsc{Ertel}schen Theodoliten; die preußischen Messungen waren mit einem 8\,zölligen sogenannten astronomischen Theodoliten gemacht. Bei meinen Winkelmessungen finde ich im Durchschnitt den \textls[120]{mittleren} Fehler bei \(n\) Repetitionen \(=\frac{3.''3}{\surd n}\) oder den sogenannten wahrscheinlichen Fehler \(=\frac{2.''2}{\surd n}\). Bei der kurhessischen ist er etwas größer. Über die dänischen habe ich in dieser Hinsicht noch keine Prüfungen angestellt.

Das Wetter ist seit einigen Wochen hier überaus ungünstig, und ich habe den Kometen erst ein paarmal gesehen (zuletzt nur für Augenblicke am 16. abends), aber bisher noch nicht beobachten können. Bei günstigerem Wetter würde er sonst jetzt recht gut im Meridian in der unteren Kulmination und bald einige Tage in beiden Kulminationen beobachtet werden können.

Ihrem freundschaftlichen Andenken empfehle ich mich gehorsamst
\begin{flushright}C. F. \textsc{Gauss}.\end{flushright}

\bigskip\bigskip
\begin{center}BEMERKUNG.\end{center}
{\small Im \textsc{Gauss}archiv befinden sich 10 Briefe von \textsc{Soldner} an \textsc{Gauss} aus den Jahren 1814---1823, die in der oben S. 88 genannten Schrift F. J. \textsc{Müller}s S. 112---137 abgedruckt sind. Aus ihnen geht hervor (siehe a. a. O. S. 115, 122, 131, 135), dass \textsc{Gauss} am 22. Dezember 1814, ferner vor dem 21. Januar 1820, vor dem 13. Mai 1821 und vor dem 26. Dezember 1823 Briefe an \textsc{Soldner} gerichtet hat. Von diesen vier Briefen ist nur der letzte (vom 12. November 1823 datierte) vorhanden; er wurde mit noch einem späteren um das Jahr 1914 unter den Akten des Katasterbüros in München aufgefunden. Den vorstehenden Abdruck dieser beiden Briefe von \textsc{Gauss} an \textsc{Soldner} hat O. \textsc{Perron} mit den jetzt im Landesvermessungsamt zu München befindlichen Handschriften kollationiert.\par
\begin{flushright}\textsc{Schlesinger}.\end{flushright}}

\begin{center}\rule{8em}{0.4pt}\end{center}
\clearpage\endgroup
\GaussFitTablesfalse
%% ---- begin parts/varia_20_spehr_105_116.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{105}\NoSourceHead
\pdfbookmark[0]{20. Sechs Briefe an Friedrich Wilhelm Spehr über die Braunschweigische Landesvermessung 1828—1832.}{de-div-varia_20_spehr_105_116-0}\hypertarget{de-div-varia_20_spehr_105_116-0}{}\zlabel{de-div-varia_20_spehr_105_116-0}\begin{center}\textbf{\Large 20.\ Sechs Briefe an Friedrich Wilhelm Spehr\\ über die Braunschweigische Landesvermessung 1828---1832.}\end{center}

\begin{center}\footnotesize\textbf{[Handschriften in der Landesbibliothek in Wolfenbüttel]}\\[-2pt]\rule{0.45\textwidth}{0.4pt}\end{center}

\begin{center}[1.]\end{center}

\noindent\hspace*{8em}Wohlgeborener Herr\\
\hspace*{8em}Hochgeehrter Herr Professor.

Auf Euer Wohlgeboren geehrte Zuschrift erwidere ich mit Vergnügen, dass ich Ihnen für Ihre Triangulierung des Herzogtums Braunschweig sehr gern aus den Resultaten meiner Gradmessungs-Triangulierungen sehr gern dasjenige mitteilen werde, was zu jenem Zweck nötig sein wird.

Einstweilen schicke ich Ihrem Wunsch zufolge die sich auf Lichtenberg beziehenden Zahlen.

\begin{list}{}{\leftmargin=2.4em\rightmargin=2.4em\itemsep=0pt\parsep=0pt\topsep=2pt}
\item[]\hspace*{2.4em}Ich finde: Azimut von Lichtenberg im Zentrum des Andreasturms in Braunschweig (vom wahren Meridian des Andreasturm an gezählt\ \dotfill\ \makebox[8em][l]{\(44^0\,35'\,54''\,51\),}
\item[]Entfernung\ \dotfill\ \makebox[8em][l]{11737,39 Toisen.}
\end{list}

Diese Zahlen beziehen sich auf den Dreieckspunkt Lichtenberg. Für das Zentrum der in einiger Entfernung (etwa 300 Schritt) östlich davon liegenden Turmruine ist

\begin{list}{}{\leftmargin=2.4em\rightmargin=2.4em\itemsep=0pt\parsep=0pt\topsep=2pt}
\item[]Azimut auf dem Andreasturm\ \dotfill\ \makebox[8em][l]{\(44^0\,16'\,37''\,8\),}
\item[]Abstand\ \dotfill\ \makebox[8em][l]{11656,8 Toisen.}
\end{list}

Alle meine Resultate sind in einer durchaus anderen Form, aus der die obigen Zahlen erst durch einige Rechnungen abgeleitet werden mussten, wozu ich nicht eher Zeit gefunden habe; daher die gewisse Verspätung dieser Antwort.

Ich füge vorerst noch folgende Bemerkungen hinzu. Ich habe auf braunschweigischem Gebiet zwei Hauptdreieckspunkte gehabt; der eine ist der oben angegebene Lichtenberg; er wird durch ein steinernes Postament bezeichnet,
\clearpage\SourceLeaf{106}\HistoricalHead{97}{R}{BRAUNSCHWEIGISCHE LANDESVERMESSUNG.}\HistoricalFoot{XII.}{13}
\noindent und befindet sich auf einem Berg\SourceUncertain{,}{.} der den Namen Cruxberg führt und ungefähr dieselbe Höhe haben dürfte wie der Teil des Gebirges, wo die Ruine liegt (die beiden Plätze waren 1822 gegenseitig nicht sichtbar wegen des Waldes dazwischen\SourceUncertain{,}{.} und es war nicht wichtig genug\SourceUncertain{,}{.} deshalb eine Öffnung durch den Wald zu machen). --- Der zweite Dreiecksp[un]kt war bei Ammensen auf dem östlichsten Teil des Hilsrückens, dort \textls[120]{Amtmannshay} genannt.

Hier war ein gut 30 Fuß hoher Signalturm errichtet, und der eigentliche Dreieckspunkt war gleichfalls durch ein steinernes Postament bezeichnet. Jener Signalturm ist vor ein paar Jahren (vermutlich, um das Holz u[nd] Eisen zu stehlen) zerstört worden, ebenso auch das Steinpostament. Doch habe ich im September d. J. durch einen der mir als Gehilfen beigegebenen Offiziere das Steinpostament neu aufrichten lassen, und die Identität des Platzes ist auf 1---2 Zoll festgestellt. Das Postament bei Lichtenberg stand wenigstens im vergangenen Sommer noch unbeschädigt, laut einem Brief des dortigen Reitenden Försters.

\begin{center}
\begin{tikzpicture}[line width=0.6pt,scale=0.9]
% cap with point
\draw (-0.35,2.0) -- (0,2.35) -- (0.35,2.0);
\draw (0,2.35) -- (0,2.45);
\draw (-0.12,2.2) -- (0.12,2.28);
% shaft
\draw (-0.35,2.0) rectangle (0.35,1.0);
\draw (-0.35,1.0) -- (0.35,1.0);
% hatching
\foreach \y in {1.15,1.3,1.45,1.6,1.75,1.9}
  \draw (-0.28,\y) -- (0.28,\y+0.1);
% struts
\draw (-0.35,1.0) -- (-1.0,-0.05);
\draw (-0.25,1.0) -- (-0.8,0.0);
\draw (0.35,1.0) -- (1.0,-0.05);
\draw (0.25,1.0) -- (0.8,0.0);
% ground with small arch
\draw (-1.4,-0.15) .. controls (-1.1,-0.05) and (-0.9,0.0) .. (-0.7,-0.1)
      .. controls (-0.5,-0.2) and (-0.3,0.0) .. (-0.08,0.0)
      -- (-0.08,0.12) arc (180:0:0.08) -- (0.08,0.0)
      .. controls (0.3,0.0) and (0.5,-0.2) .. (0.7,-0.05)
      .. controls (0.9,0.05) and (1.2,0.0) .. (1.45,0.05);
\end{tikzpicture}
\end{center}

Diese zwei Punkte sind mit äußerster Schärfe festgelegt; sie bilden die Seite von zwei Dreiecken, indem nämlich auf der einen Seite der Brockenhausturm, auf der anderen ein P[un]kt auf dem Deister damit verknüpft ist.

Außerdem ist noch eine Anzahl anderer Punkte im Braunschweigischen teils bestimmt, teils aus den vorhandenen Messungen bestimmbar, allerdings, da sie nur gleichsam gelegentlich bestimmt sind, mit ungleicher Genauigkeit. Der Andreasturm in Braunschweig, obgleich kein Hauptdreieckspunkt und auch kein Standpunkt für feinste Messungen, ist doch durch meine Schnitte vom Brocken, von Lichtenberg u[nd] vom Deister her beinahe mit derselben Schärfe bestimmt wie die Hauptdreieckspunkte\SourceUncertain{,}{.} also wahrscheinlich auf \textls[120]{einen Bruch[teil] eines Fußes} sicher. Die Genauigkeit von 1---2 Fuß dürfte auch mehreren Punkten zugeschrieben werden können, und viel ungenauer dürfte auch die Ruine Lichtenberg nicht sein. Auf etwa 5 Fuß genau werden sich recht viele Punkte ansetzen lassen, und wenn die Grenzen noch etwas weiter gesetzt werden, so dürften \textls[120]{fast alle} Türme im westlichen Teil der nördlichen Hälfte des Herzogtums, d. h. was westlich von den Straßen von Braunschweig nach Lutter am Bar[enberge] u[nd] Celle liegt, bestimmt oder bestimmbar sein. (Im südlichen Teil ist der neue Turm von Naensen mit großer Genauigkeit bestimmt.)
\clearpage\SourceLeaf{107}\HistoricalHead{98}{L}{VARIA.}
Ich möchte Ihnen hiernach anheimstellen\SourceUncertain{,}{.} ob Sie vielleicht veranlassen könnten, den betreffenden Kreisämtern noch eine ganz besondere Sorgfalt für die Erhaltung der beiden Hauptplätze bei Lichtenberg u[nd] Ammensen zur Pflicht zu machen, da Sie daran die allersichersten Anhaltspunkte finden. Für meine eigenen Messungen haben sie fortan nur ein untergeordnetes Interesse, für Sie selbst aber sind sie von großer Wichtigkeit.

Weitere Mitteilungen können vorerst noch anstehen, und dazu wird auch erforderlich sein, dass ich zunächst unterrichtet bin, in welchem Geist und mit welchen Mitteln Sie die Triangulierung auszuführen gedenken. \textls[120]{Astronomische} Beobachtungen können Sie ganz und gar entbehren, da ich Ihnen gern alles in dieser Hinsicht Nötige mitteilen werde, sogar mit viel größerer Genauigkeit, als sie anderswo als auf einer festen Sternwarte erreicht werden könnte. Doch bei den eigentlichen Hauptwinkelmessungen sollte nach meinem Urteil nichts gespart werden, um eine so große Genauigkeit zu erhalten\SourceUncertain{,}{.} dass die Messung \textls[120]{einen bleibenden Wert} erhält. In der Tat werden die Kosten dadurch vergleichsweise nicht so sehr erhöht, und es wäre ewig schade, wenn durch unzeitige Sparsamkeit die Messungen einen untergeordneten Charakter erhielten. Der Theodolit, mit dem ich alle meine Hauptwinkel gemessen habe, von \textsc{Reichenbach}, 12 Zoll im Durchmesser, gibt bei gehöriger Vorsicht die Winkel auf Teile der Sekunde, kostete nur 800 Gulden (leichtes Geld), und einige Abänderungen, die keinen wesentlichen Nachteil\SourceUncertain{,}{.} wohl aber wesentlichen Vorteil gewähren, würden sogar diesen Preis noch vermindern. Man richtet dafür mit einem guten Instrument in viel kürzerer Zeit dasselbe und mehr aus\SourceUncertain{,}{.} als mit einem schlechten in viel längerer oder nie.

Indem ich nochmals das Angebot meiner Bereitschaft, zur Vervollkommnung Ihrer Arbeit gern beizutragen\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Da zum Zweck der Detailaufnahme mehrerer Landesteile des Hannoverschen noch mehrere Messungen in der Nähe der Grenzen vorzunehmen sind, so könnten vielleicht sogar die beiderseitigen Messungen einander wechselseitig die Hand bieten, wenn nämlich beide mit gleicher Genauigkeit ausgeführt werden.}\endgroup{} wiederhole, verbleibe ich mit vollkommener Hochachtung

\smallskip
\noindent\hfill Euer Wohlgeboren\hspace*{8em}\par
\noindent\hspace*{\parindent}Göttingen, den 18. November 1828.\hfill ergebenster Diener\hspace*{1.5em}\par
\noindent\hfill C. F. \textsc{Gauss}.\hspace*{3em}
\clearpage\SourceLeaf{108}\HistoricalHead{99}{R}{BRAUNSCHWEIGISCHE LANDESVERMESSUNG.}\HistoricalFoot{}{13*}
\begin{center}[2.]\end{center}
\noindent\hspace*{9em}Wohlgeborener Herr\\
\hspace*{9em}Hochzuehrender Herr Professor.

Infolge des Verlangens der Vermessungskommission und der Wünsche, die Sie mir zu erkennen gegeben haben, habe ich gleich nach Ihrem Hiersein einen 12-zölligen Repetitionstheodoliten, ganz demjenigen ähnlich, mit dem ich selbst die Hauptwinkel bei meiner Triangulierung gemessen habe, beim mechanischen Institut von H[errn] \textsc{Ertel} in München bestellt. Da ich aus einer vor Kurzem von dort erhaltenen Antwort sehe, dass Sie jenes Instrument schon im Juli d. J. erwarten können (ebenso wie ich ein ähnliches, damals zugleich von mir bestelltes), so habe ich geglaubt, dass es Ihnen angenehm sein würde, diese Nachricht zu erhalten. H[err] \textsc{Ertel} meint, das Instrument schon gegen Ende Juni absenden zu können; allerdings pflegen solche Überschläge selten genau zuzutreffen.

Ich wiederhole bei dieser Gelegenheit nochmals, dass ich mit Vergnügen bereit bin, soweit es von mir abhängt, zur Erleichterung und Vervollkommnung Ihrer Messung beizutragen. Auch werden bei meinen eigenen Messungen noch mehrere Hauptstandpunkte in der Nähe der braunschweigischen Grenze vorkommen, die sich mit den Ihrigen verknüpfen lassen können.

Hochachtungsvoll verbleibe ich

\noindent\hspace*{18em}Euer Wohlgeboren

Göttingen, den 4. April 1829.\hfill ergebenster Diener\hspace*{1em}

\noindent\hfill C. F. \textsc{Gauss}.\hspace*{3em}

\bigskip\bigskip
\begin{center}[3.]\end{center}
\noindent\hspace*{9em}Wohlgeborener Herr\\
\hspace*{9em}Hochzuehrender Herr Professor.

Da Euer Wohlgeboren in Ihrem geehrten Schreiben den Wunsch äußern, \textsc{Krayenhoffs} Werk[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{C. R. \textsc{Th. von Krayenhoff}, \textit{Précis historique des opérations géodesiques et astronomiques faites en Hollande}, La Haye \SourceUncertain{1815}{1816}.]}\endgroup] zur Ansicht zu erhalten, und ich nicht weiß, ob die hiesige Bibliothek es besitzt, so steht Ihnen mein eigenes Exemplar
\clearpage\SourceLeaf{109}\HistoricalHead{100}{L}{VARIA.}
\noindent mit Vergnügen für einige Wochen zu Diensten, und ich übersende es hiermit. Vielleicht ist es Ihnen lieb, auf eine bemerkenswerte Stelle p. 17 sowie auf die hier und da beigeschriebenen Änderungen, die K. zur Ausgleichung angebracht hat u[nd] die aus dem Vergleich mit dem \textit{Tableau définitiv} zusammengelesen werden\SourceUncertain{,}{;} aufmerksam gemacht zu werden. Einige Abänderungen sind sehr stark, z. B. bei der Station Onstwedde\SourceUncertain{,}{-} p. 83.

In diesen Tagen habe ich aus München den schon im vorigen Jahr bestellten 8-zölligen Theodoliten erhalten, der sehr schön ausgefallen ist. Den später, zugleich mit Ihrem bestellten 12-zölligen verspricht \textsc{Ertel}, ebenso wie Ihren, Ende Juli fertigzustellen, falls er \textls[120]{mit der Optik nicht zu sehr aufgehalten werde}, d. h. falls er aus dem \textsc{Utzschneider}schen Institut die Gläser rechtzeitig genug erhält.

Gegenwärtig ist einer der unter meiner Leitung arbeitenden Offiziere im Hildesheimischen beschäftigt, wobei er auch einen oder ein paar Plätze auf braunschweigischem Gebiet für Winkelmessungen benötigt. Einer liegt auf dem Schildberg bei Seesen, wo er mit Erlaubnis des Eigentümers einen mäßigen Pfahl zur Bezeichnung des Platzes u[nd] zur Rückvisierung eingeschlagen hat. Er schrieb mir neulich, er habe erfahren, dass der dortige Bürgermeister \textsc{Dieterichs} dies für sehr anstößig gehalten habe u[n]d den Pfahl, der auf fremdem Gebiet errichtet sei, habe ausreißen lassen wollen, aber durch Zureden von Freunden des Offiziers noch davon abgehalten worden sei. Soviel ich weiß, ist dieser Pfahl seinerseits auch schon wieder von den anderen Stationen aus eingeschnitten; da es aber für Sie jedenfalls nützlich sein kann, dass dieser Platz, der sehr scharf bestimmt ist, erhalten bleibt, könnten Sie oder die Vermessungskommission wohl veranlassen, dass dieser Pfahl dem Schutz des dortigen Magistrats besonders empfohlen wird. Ein zweiter Platz wird vielleicht noch in der Gegend von Gandersheim zu besetzen sein.

Hoffentlich haben Sie Ihre frühere Idee, einen Hauptplatz auf dem Elm zu wählen, doch nicht aufgegeben. Er würde mit Lichtenberg u[nd] dem Brocken (wo mein Platz nahe am Zentrum des Turms und seine Lage gegen die Peripherie bestimmt ist) ein gutes Dreieck bilde[n], u[nd] wahrscheinlich würde er wiederum mit dem Brocken u[nd] einem Platz auf dem Schlossberg von Blankenburg ein schönes Dreieck bilden, dessen Winkel sich durch Heliotroplicht leicht messen lassen. In Huyseburg, fürchte ich, werden Sie
\clearpage\SourceLeaf{110}\HistoricalHead{101}{R}{BRAUNSCHWEIGISCHE LANDESVERMESSUNG.}
\noindent für die Aufstellung noch viel größere Schwierigkeit finden als auf dem Andreasturm in Braunschweig.

Der Platz bei Broizen ist mir wohlbekannt; ich habe dort schon a[nn]o 1803---1805 mit einem Sextanten die Winkel gemessen u[nd] kann Ihnen demnächst, wenn Sie mit dem Theodoliten eine reichere u[nd] genauere Ernte eingebracht haben, alle sichtbaren Punkte benennen, etwa mit Ausnahme der entfernteren auf der Ostseite.

Ich selbst werde den größten Teil des Sommers in Göttingen anwesend sein und vielleicht nur einmal Ende dieses oder im nächsten Monat einen Ausflug nach Westphalen für 10---14 Tage und im September einen etwas längeren machen.

\noindent\hspace*{\parindent}Hochachtungsvoll verbleibend\par
\noindent\hspace*{0.55\linewidth}Euer Wohlgeboren\par
\noindent\hspace*{\parindent}Göttingen, den 18. Juni 1829.\hfill ergebenster Diener\hspace*{1em}\par
\noindent\hfill C. F. \textsc{Gauss}.\hspace*{3em}\par

\bigskip
\begin{center}[4.]\end{center}
\noindent\hspace*{0.24\linewidth}Wohlgeborener Herr\par
\noindent\hspace*{0.24\linewidth}Hochzuverehrender Herr Professor.\par

Die Nachricht in Ihrem geehrten Schreiben vom bevorstehenden tatsächlichen Beginn der trigonometrischen Vermessung des Herzogtums Braunschweig habe ich mit umso lebhafterem Vergnügen erfahren, je mehr die obwaltenden Umstände die Ausführung jetzt zweifelhaft zu machen schienen; ich beglückwünsche Sie daher herzlich dazu.

Mein Dreieckspunkt auf dem Brocken war die Mitte des Turms auf dem Wirtshaus, oder richtiger die Mitte der Marmorplatte, die oben den Dorn der Wendeltreppe bedeckt. Ich habe damals die Radien von diesem Zentrum bis zu mehreren Punkten der äußeren Peripherie gemessen; unglücklicherweise ist das Blatt, das die Resultate darstellt, in diesem Augenblick verlegt --- das Suchen danach hat meine Antwort etwas verzögert --- ich bin indes gewiss, dass es noch vorhanden sein muss; jedenfalls lässt es sich aus den Originalabmessungen wiederherstellen, und ich werde es Ihnen in der Folge mitteilen. Übrigens beträgt diese Abweichung des Zentrums des Instruments vom Zentrum des Turms nur wenig über einen Zoll.
\clearpage\SourceLeaf{111}\HistoricalHead{102}{L}{VARIA.}
Es wird mir sehr erwünscht sein, vom Fortgang Ihrer Messung weitere Nachricht und von den gemessenen Winkeln Mitteilung zu erhalten. Ich lasse in diesem Jahr die Messungen \textls[120]{östlich} von meinen Gradmessungsdreiecken beginnen. In diesem Gebiet werden sich ohne Zweifel mehrere Punkte finden, die sich vorteilhaft mit Ihrem Elmplatz verbinden ließen, weshalb mir demnächst die baldige Kenntnis der Winkel, die diesen Platz bestimmen, erwünscht wäre. Ist dort ein Signal errichtet und von welcher Form?

Die Messungen des G[ene]rals v. \textsc{Müffling} beginnen in der Gegend von Coblenz, wo sie sich an \textsc{Tranchots} Dreiecke anschließen; wie weit sie sich in diesem Augenblick erstrecken, weiß ich nicht; ich besitze die Dreiecke bis Berlin. Der Brocken u[nd] der nördliche Domturm von Magdeburg sind die einzigen Punkte dieser Kette, die im Bereich Ihrer Messungen liegen.

Ich füge Ihnen hier die Azimute einiger Punkte, vom Brocken aus gesehen, bei; es sind eigentlich nicht die wahren Azimute, sondern die Winkel mit einer Parallele zum Göttinger Meridian:

\noindent\hspace*{\parindent}\begin{tabular}{@{}r@{}c@{\ }l@{}}
\(5^0\,10'\) & & Inselsberg Haus\\
18\phantom{.1}7 & & Struth (Kircht[urm] b[ei] Mühlhausen\SourceUncertain{)}{faint mark}\\
57.35 & & Hercules\\
63.15 & & Plesse\\
\begin{tabular}{@{}r@{}}97.\phantom{1}8\\97.11\end{tabular} & \(\left.\vphantom{\begin{tabular}{c}A\\A\end{tabular}}\right\}\) & \begin{tabular}{@{}l@{}}Doppelturm; damals für Gandersheim gehalten, ist aber nicht\\Gandersheim (Ihrer Aufmerksamkeit empfohlen). Vielleicht Gittelde?\end{tabular}\\
141.12 & & Sutmerturm b[ei] Goslar\\
145.58 & & Otfresen\\
147.15 & & Lichtenberg Dreieckspunkt\\
171.45 & & Heiningen\\
171.53 & & Wolfenbüttel Kircht[urm]\\
172.19 & & Braunschweig Andreas\\
172.26 & \(\left.\vphantom{\begin{tabular}{c}A\\A\end{tabular}}\right\}\) & \begin{tabular}{@{}l@{}}Sehr hell leuchtendes Objekt (Ihrer Aufmerksamkeit empfohlen)\\vielleicht Fenster eines Treibhauses\end{tabular}\\
176.53 & & Spitzer Turm\\
\begin{tabular}{@{}r@{}}235.13\\\(*\)235.14\end{tabular} & \(\left.\vphantom{\begin{tabular}{c}A\\A\end{tabular}}\right\}\) & Huyseburg\\
\begin{tabular}{@{}r@{}}241.42\\241.43\end{tabular} & \(\left.\vphantom{\begin{tabular}{c}A\\A\end{tabular}}\right\}\) & Magdeburg
\end{tabular}
\clearpage\SourceLeaf{112}\HistoricalHead{103}{R}{BRAUNSCHWEIGISCHE LANDESVERMESSUNG.}
\noindent\hspace*{2.5em}\begin{tabular}{@{}r@{\qquad}l@{}}
249.39 & Halberstadt\\
270.54 & Quedlinburg\\
\llap{\(\ast\)}278.53 & Hüttenrode\\
282.39 & Petersberg b[ei] Halle.
\end{tabular}

Ich bemerke noch, dass ich die beiden mit \(\ast\) bezeichneten Richtungen sehr genau mit den Hauptrichtungen verbunden oder, wie ich es nenne, sie in mein Messungssystem aufgenommen habe; ich würde Ihnen daher anheimstellen, dasselbe zu tun, um unsere Messungen desto besser vergleichbar zu machen. Meine Hauptrichtungen waren Inselsberg, Hohehagen, Hils u[nd] Lichtenberg, die alle vier durch Heliotroplicht sichtbar gemacht werden mussten. Falls Sie also nicht etwa auch den D[reiecks]p[un]kt Lichtenberg durch Heliotroplicht einschneiden, würde ohne Hinzuziehung von Huyseburg oder Hüttenrode ein Verknüpfungspunkt unserer Messungen fehlen, da ich Braunschweig nur mit einer geringen Anzahl von Repetitionen eingeschnitten habe. Um allen Irrtum zu vermeiden, bemerke ich noch, dass bei Huyseburg der mittlere der Türme oder der rechte Teil des Doppelturms gemeint ist.

\begin{center}
\begin{tikzpicture}[x=0.015cm,y=0.015cm,line width=0.7pt,line cap=round,line join=round]
% base of the building, top edge slightly wavy
\draw (22,60) -- (22,0) .. controls (100,3) and (180,-2) .. (250,2) -- (250,60);
\draw (22,60) .. controls (90,58) and (160,63) .. (250,60);
% short strokes left and right of the roof line
\draw (0,52) -- (22,60);
\draw (255,62) -- (270,45);
% the two pointed towers with the low block between them
\draw (32,60) -- (32,90) -- (40,125) -- (48,90) -- (48,60);
\draw (32,90) -- (48,90);
\draw (48,75) -- (67,75);
\draw (67,60) -- (67,90) -- (77,130) -- (87,90) -- (87,60);
\draw (67,90) -- (87,90);
% the cross above
\draw (77,180) -- (77,205);
\draw (72,199) -- (82,201);
% the domed tower
\draw (202,60) -- (202,95);
\draw (230,60) -- (230,95);
\draw (197,98) -- (237,98);
\draw (197,98) .. controls (198,118) and (236,118) .. (237,98);
\draw (217,116) -- (217,130);
\fill (217,130) circle (2);
% legend
\node[anchor=west,font=\footnotesize] at (320,95) {(aus dem Gedächtnis gezeichnet.)};
\end{tikzpicture}
\end{center}

Auch ich habe in den Jahren 1822---1825 einen sehr großen Spiegel mit mir geführt, dem ich durch ein höchst einfaches Verfahren mit größter Schärfe die erforderliche Richtung gab und der mir besonders bei sehr großen Entfernungen oder in den mit Moordampf erfüllten Gegenden oft gute Dienste geleistet hat. Sie werden nur sorgfältig darauf achten müssen, dass nicht nur vorher der Hilfsspiegel im Verhältnis zu den beiden mathematischen Bedingungen, denen seine Stellung genügen muss, genau berichtigt ist, sondern auch, dass diese Berichtigung beim Transport nicht wieder gestört wird. Vielleicht wäre es in dieser Beziehung vorteilhafter, wenn der große Spiegel von seinem Stellapparat ganz getrennt wäre oder wenigstens beim Einpacken davon getrennt würde.

\medskip
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\medskip

Ich muss noch einmal auf die Brockenmessungen zurückkommen. Hier sind noch die Azimute (so verstanden wie oben) von einigen Plätzen des
\clearpage\SourceLeaf{113}\HistoricalHead{104}{L}{VARIA.}
\noindent Leutnants \textsc{Hartmann} aus dem vorigen Jahr, an denen Pfähle errichtet sind, die Sie (sofern sie noch stehen, was doch wenigstens von einigen anzunehmen ist) mit dem kräftigen Fernrohr des \textsc{Ertel}schen Theodoliten unter günstigen Umständen wohl werden einschneiden können. Auf dem Festberg steht ohnehin Ihr eigenes Signal.

\smallskip
\noindent\hspace*{\parindent}\begin{tabular}{@{}l@{\,}l@{}}
\(150^0\,36'\) & \(\left\{\begin{tabular}{@{}l@{}}Hamberg bei Kniestedt (Platz nahe an der Braunschweigschen\\Grenze, der eine sehr reiche Aussicht beherrscht)\end{tabular}\right.\)
\end{tabular}

\smallskip
\noindent\hspace*{\parindent}\begin{tabular}{@{}l@{\quad}l@{}}
\begin{tabular}{@{}l@{}}181.\ \(9\tfrac{1}{2}\)\\181.43\end{tabular} & \(\left.\begin{tabular}{@{}l@{}}Festberg\\Vorberg\end{tabular}\right\}\) im Braunschweigischen\\[2pt]
167.26 & Harlysberg\\[2pt]
168.\ \ 9 & Platz am Hohen Wege bei Schladen\\[2pt]
148.\ \ 0 & Bärenkopf bei Liebenburg (äußerst reiche Aussicht).
\end{tabular}

Sehr hinderlich ist für die Messungen auf dem Brocken die Seltenheit windstiller Tage. Ich habe fast immer einen oder ein paar Schirme auf der Windseite aufgespannt halten lassen müssen.

Mit ausgezeichneter Hochachtung habe ich die Ehre zu verbleiben\par
\noindent\hspace*{.52\textwidth}Euer Wohlgeboren\par
\noindent\hspace*{\parindent}Göttingen, den 9. Juni 1830.\hfill gehorsamster Diener\hspace*{1em}\par
\noindent\hfill C. F. \textsc{Gauss}.\hspace*{3em}\par

\bigskip\bigskip
\begin{center}[5.]\end{center}
\noindent\hspace*{.3\textwidth}Wohlgeborener Herr\par
\noindent\hspace*{.3\textwidth}Hochzuehrender Herr Professor.\par

\smallskip
Eine fast unabsehbare Menge von Arbeiten hat mich in meiner gesamten Korrespondenz außerordentlich zurückgeworfen, und ich bin noch bei einer großen Anzahl von Briefen mit der Antwort im Rückstand. Entschuldigen Sie daher, dass ich auf Ihren freundlichen Brief so spät antworte.

Für die Mitteilung der von Ihnen gemessenen Winkel auf Lichtenberg und dem Festberg danke ich bestens. Ich finde, dass sie sehr gut zu den hiesigen passen, mit Ausnahme des Schnitts von Barwede auf dem Festberg, der um mehr als einen Grad unrichtig ist. Dies liegt jedoch natürlich nur an einer Verwechslung des Objekts, und es ist sogar nach den Untersuchungen, die mein Sohn in Barwede, wenn auch nur bei einem kurzen Aufenthalt und unter
\clearpage\SourceLeaf{114}\HistoricalHead{105}{R}{BRAUNSCHWEIGISCHE LANDESVERMESSUNG.}\HistoricalFoot{XII.}{14}
\noindent sehr ungünstigen Witterungsumständen angestellt hat, sehr wahrscheinlich geworden, dass Barwede und Festberg gar nicht gegenseitig sichtbar sind, sondern dass ein Gehölz bei Möhrse (unweit Fallersleben) dazwischen liegt. Im nächsten Jahr werden darüber genauere Nachforschungen angestellt werden; vorläufig ist der Platz von Bawerde aber schon sehr gut bestimmt.

Dann muss ich noch bemerken, dass bei den Schnitten auf dem Festberg, die mein Sohn auf Ihren Wunsch maß, zum Teil unrichtige Namen gebraucht sind. Ich kann die Verbesserung jetzt mit Zuversicht vornehmen, da die betreffenden Punkte bereits vor einem Jahr infolge der Messungen des H[errn] Leutnant \textsc{Hartmann} von mir ermittelt worden sind. Es ist nämlich

\noindent\hspace*{\parindent}

Was die Bestimmungsstücke der Seite Lichtenberg-Brocken betrifft, so bin ich unsicher, in welcher Form Sie diese wünschen. Ich gebe sie daher in doppelter, wie ich überhaupt die Berechnung der Gradmessungsdreiecke auf zwei ganz voneinander unabhängige Arten durchgeführt habe.

1) Der Logarithmus der Entfernung Lichtenberg-Brocken, wobei der Erdmeridian zu 40\,000\,000 Meter gerechnet und \textsc{Walbecks} Erddimensionen zugrunde gelegt sind (vgl. meine Breitenbest[immung] von Göttingen und Altona), ist
\[
4,6015606.
\]
\noindent%

\noindent Ferner ist für

\noindent\hspace*{\parindent}%

\noindent Dagegen

2) in meinem Verfahren, die Plätze der Punkte durch Koordinaten relativ zu Göttingen anzugeben, wofür freilich die vollständige Theorie eine eigene Abhandlung erfordert, sind die Koordinaten
\[
%
\]
\clearpage\SourceLeaf{115}\HistoricalHead{106}{L}{VARIA.}
Der Logarithmus der geradlinigen Entfernungen zwischen beiden Punkten in \textls[120]{dieser Projektion} ist aber 4,6015611;

ferner die Richtungswinkel \textls[120]{dieser geraden Linie} in der Projektion gegen den Göttinger Meridian bzw.\quad%

Endlich sind die beobachteten Richtungen, die sich also nicht auf diese gerade Linie selbst, sondern auf die ersten Elemente der Projektion der geodätischen Linie (oder auf die Tangenten an dieselben in der Zeichnung beziehen) bzw.\qquad\qquad\qquad%

\noindent da meine Projektionsart eine solche ist, bei der die Ähnlichkeit in den unendlich kleinen Teilen mit absoluter Schärfe erhalten bleibt. Die Formeln, nach denen die Reduktionen von letzteren auf erstere berechnet werden
\begin{center}diesmal\ %
\end{center}
\noindent stehen Ihnen auf Verlangen gern zur Verfügung, ebenso wie alles, was Sie nur von den Resultaten meiner Messungen zu haben wünschen.

%

\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .

Für heute muss ich schließen. Mein Sohn ist in diesem Augenblick noch hier, da er mir seit 6 Wochen bei der Verarbeitung der Lüneburgischen und Westfälischen Messungen (die eine ungeheure Masse bilden) geholfen hat, wird aber demnächst nach Hannover zurückreisen, vielleicht auch mit den mobilgemachten Truppen abrücken müssen. Er lässt sich Ihnen bestens empfehlen.

Mit wahrer Hochachtung verbleibe ich

\noindent\hspace*{.5\textwidth}Euer Wohlgeboren

\noindent\hspace*{\parindent}Göttingen, den 6. Dezember 1830.\hfill gehorsamster Diener\hspace*{2em}

\noindent\hfill C. F. \textsc{Gauss}.\hspace*{4em}

P.\,S. Ich brauche kaum zu bemerken, dass ich die Mitteilung Ihrer Schnitte (von Huyseburg, Regenstein, Olleberg usw.) mit größtem Dank anerkenne u[nd] mit allem, was Sie wünschen mögen, erwidern werde.
\clearpage\SourceLeaf{116}\HistoricalHead{107}{R}{BRAUNSCHWEIGISCHE LANDESVERMESSUNG.}\HistoricalFoot{}{14*}
\begin{center}[6.]\end{center}

\noindent\hspace*{8em}Wohlgeborener Herr\\
\hspace*{8em}Hochgeehrtester Herr Professor.

Mit Vergnügen erfülle ich Ihren Wunsch, indem ich Ihnen das mir zugesandte Blatt, ausgefüllt mit den Koordinaten, die aus meinen Messungen oder denen meiner Gehilfen abgeleitet sind, zurückgehen lasse. Die Unterschiede sind meistens klein, und ich habe nichts dagegen, in den meisten Fällen selbst den größeren Teil ihres Betrags auf meine Rechnung zu nehmen. Bei zwei Plätzen, Wolfelbüttel Schlossturm und Dungelbeck, sind die Differenzen dagegen größer; ich habe noch keine Zeit gehabt nachzusehen, auf welche Messungen meine Bestimmungen gegründet sind und ob die Schnitte vielleicht derart sind, dass eine solche Ungewissheit übrig bliebe. Abbenrode gehörte in eine solche Kategorie, da nur zwei Schnitte vorhanden waren, die einen \textls[120]{sehr} spitzen Winkel miteinander bilden; gleichwohl ist auch hier der Unterschied klein. Über zwei weitere Punkte habe ich noch etwas anzumerken: nämlich Duttenstedt stand ursprünglich in meinem Verzeichnis mit \(-90575{,}2\) \(-24625{,}7\), nachträglich ist aber korrigiert \(-90854{,}3\) \(-24139{,}6\); ferner habe ich für Königslutter \(-80083{,}2\) \(-59506{,}0\). Auch bei diesen beiden Punkten kann ich in diesem Augenblick die Ursache dieser Diskrepanz nicht untersuchen und habe die Koordinaten auf dem Blatt nicht mit eingetragen. In Königslutter gibt es, meine ich, mehrere Türme.

Mit Ungeduld sehe ich der freundlichst versprochenen Mitteilung Ihrer vollständigen Koordinaten[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{In \textsc{Gauss}' Nachlass befindet sich eine Abschrift des umfangreichen Ergebnisses »\textit{Des weiland Professor Dr. Spehrs geodätische Messungen im Herzogthume Braunschweig}«.]}\endgroup] entgegen, wodurch ohne Zweifel auch viele unserer Schnitte, über die sich nichts mit Wahrscheinlichkeit vermuten ließ, ihre Benennung erhalten werden. Sehr oft zeigt sich dann auf diese Weise, dass manche Punkte wirklich zweimal geschnitten worden sind, was man aber vorher keinen bestimmten Grund hatte anzunehmen.

Mit besonderer Hochachtung verbleibe ich stets

\noindent\hspace*{18em}Euer Wohlgeboren

Göttingen, den 17. Februar 1832.\hfill gehorsamster Diener\hspace*{1em}

\noindent\hfill C. F. \textsc{Gauss}.\hspace*{2em}
\clearpage\endgroup

%% ---- begin parts/varia_21_ocean_117.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{117}\NoSourceHead
\pdfbookmark[0]{21. Flächeninhalt des großen Ozeans und einiger Länder.}{de-div-varia_21_ocean_117-0}\hypertarget{de-div-varia_21_ocean_117-0}{}\zlabel{de-div-varia_21_ocean_117-0}\begin{center}{\large\textbf{21. Flächeninhalt des großen Ozeans und einiger Länder.}}\end{center}

\begin{center}[1.]\end{center}

\begin{center}{\small [Aus einer Besprechung des Werkes von E. A. W. v. \textsc{Zimmermann}, \textit{Australien und der Grosse Ocean}, Hamburg 1810, in \textsc{Bertuchs} Allgemeinen geographischen Ephemeriden, Bd. 35, S. 48\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Bei der Angabe des Oberflächeninhalts des großen Ozeans im Text des v. \textsc{Zimmermann}schen Buches S. 11 ist in einer Fußnote bemerkt, dass die Berechnung von \textsc{Gauss} ausgeführt worden ist. Auch das Manuskript zu seinem Werk, \textit{Frankreich und die Freistaaten von Nordamerika, Vergleichung beider Länder, ein Versuch}, Berlin 1795, ließ v. \textsc{Zimmermann} von \textsc{Gauss} durchsehen; denn in einem im Braunschweigischen Landes-Hauptarchiv befindlichen Originalbrief von \textsc{Gauss} an v. \textsc{Zimmermann} vom 19. Oktober 1795 macht \textsc{Gauss} auf eine Reihe von Irrtümern in den angegebenen statistischen Zahlen aufmerksam.]}\endgroup].}\end{center}

\{Der Verf[asser] sucht nun den großen Ozean . . . . . zu begrenzen, . . . . Dieses große Wasserbecken erstreckt sich demnach von . . . . bis . . . . . ., und beträgt nach den besten Karten, der Berechnung des Prof. \textsc{Gauss} zufolge, 2834000 geogr[aphische] \(\square\)Meilen, folglich über \SourceUncertain{\(\frac{1}{4}\)}{\(\frac{1}{3}\)} der ganzen Erdoberfläche, wenn man diese \textsc{Klügels} Berechnung zufolge \(=\) 8400165 annimmt.\}

\bigskip
\begin{center}[2.]\end{center}

\begin{center}{\small [E. A. W. v. \textsc{Zimmermann}, \textit{Australien und der Grosse Ocean}, Hamburg 1810.\\(Aus der Vorrede.)]}\end{center}

\{Um kein Werk zu liefern, das eines solchen Unternehmens gänzlich unwürdig wäre, bat ich einige vorzügliche Männer, mir hierbei die Hand zu bieten. Der Herr Professor \textsc{Gaus}[s], dessen Name jede weitere Anpreisung unnütz macht, übernahm aus langjähriger Freundschaft die Berechnung der Größe mehrerer der wichtigsten Länder Australiens nach einigen der neuesten Karten. Er schuf sich hierzu eigene Methoden, über die er gelegentlich etwas Bestimmtes bekanntmachen wird.\}

\begin{center}\rule{4cm}{0.4pt}\end{center}
\clearpage\endgroup

%% ---- begin parts/varia_22_hilfsmittel_118_119a.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{118}\NoSourceHead
\pdfbookmark[0]{22. Über ein neues Hilfsmittel für die magnetischen Beobachtungen.}{de-div-varia_22_hilfsmittel_118_119a-0}\hypertarget{de-div-varia_22_hilfsmittel_118_119a-0}{}\zlabel{de-div-varia_22_hilfsmittel_118_119a-0}\begin{center}{\large\textbf{22. Über ein neues Hilfsmittel für die magnetischen Beobachtungen.}}\end{center}
\begin{center}\rule{.55\textwidth}{.4pt}\end{center}
\begin{center}{\small Vorgetragen in der Sitzung der k. Sozietät am 19. Sept. 1837 [\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vgl. Werke V, S. 352---356.]}\endgroup].}\end{center}
\bigskip

Zur Feier der Georgia Augusta kommt unsere Sozietät, wie beim goldenen Fest der Mutter die Tochter erscheint, nicht, um in zierlicher Rede ihre Gefühle auszusprechen, sondern um die Freude des Hauses zu teilen und eine bescheidene Gabe zu überreichen. Wohl bringt nach heimischer Sitte die Tochter eine einfache, in nächtlichen Stunden gefertigte Arbeit ihrer Hände oder eine im eigenen Garten selbst gereifte Frucht. Aber die Gefühle der Tochter am Ehrentag der geliebten Mutter, der sie Dasein, Pflege und Gedeihen verdankt, die Gefühle dankbarer, freudiger Rührung, sind zu sehr eins mit ihrem Wesen, um der Worte zu bedürfen. Der Ehrentag der Mutter ist ja auch der Ehrentag der Tochter.

Indem mir die Ehre zuteilwird, in diesem festlichen Moment und vor einer so glänzenden Versammlung die erste Sitzung unserer Sozietät in den neuen Räumen in diesem Sinn mit einem Vortrag zu eröffnen, bin ich mir wohl bewusst, wie sehr ich dabei in mehr als einer Beziehung auf wohlwollende Nachsicht rechnen muss. Ein Vortrag aus dem Gebiet der strengen Wissenschaften, an sich schon wenig passend und jedenfalls unter meinen Händen nicht mit dem Schmuck der Rede bekleidet, kann im günstigsten Fall eine besondere Anteilnahme nur bei denen erregen, die mit ähnlichen Bestrebungen selbst näher vertraut sind. Umso dankbarer wird es anzuerkennen sein, wenn auch diejenigen, die diesen Wissenschaften ferner stehen, ihre ehrende Aufmerksamkeit einem Vortrag nicht versagen, von dem ich manche ihnen vielleicht trocken erscheinende Entwicklungen nicht gut trennen kann, ohne oberflächlich oder selbst unverständlich zu werden.
\clearpage\SourceLeaf{119}\HistoricalHead{110}{L}{VARIA.}
Der Gegenstand meines Vortrags ist ein neues Hilfsmittel für die magnetischen Beobachtungen.

[Von hier an ist der Wortlaut identisch mit dem der in Werke V, S. 357 ff. abgedruckten Abhandlung: \textit{Über ein neues, zunächst zur unmittelbaren Beobachtung der Veränderungen in der Intensität des horizontalen Theils des Erdmagnetismus bestimmtes Instrument.}]

\bigskip\bigskip
\begin{center}BEMERKUNG.\end{center}
{\small Die öffentliche Sitzung der Gesellschaft der Wissenschaften am 19. September 1837 fand zur Feier des hundertjährigen Bestehens der Universität Göttingen statt. E. \textsc{Schering} berichtet (Abhandlungen der Ges. d. Wiss. Bd. 34, 1887, Mathem. Classe, S. 1 ff., abgedruckt in \textsc{Scherings} Werken II, S. 234), \textsc{Gauss} habe den Vortrag in der öffentlichen Sitzung auf den ausdrücklichen Wunsch von \textsc{Alexander v. Humboldt} übernommen, der auch bei jener Sitzung anwesend war. Die vorstehend abgedruckten einleitenden Sätze des von \textsc{Gauss} gehaltenen Vortrags sind der im \textsc{Gauss}archiv (Abteilung D, Manuskripte gedruckter Abhandlungen) befindlichen Originalhandschrift entnommen.\par
\hfill\textsc{Schlesinger}.\hspace*{2em}\par}

\bigskip\bigskip
\begin{center}\rule[.5ex]{1em}{.4pt}\hspace{8em}\rule[.5ex]{.4em}{.4pt}\end{center}
\bigskip\bigskip
\clearpage\endgroup

%% ---- begin parts/varia_23_extrait_119b_123a.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{de-native-119b}{}\HistoricalHead{110}{L}{VARIA.}
\pdfbookmark[0]{23. Auszug aus einer Abhandlung, die eine neue Theorie der Anziehungen eines homogenen Körpers von elliptisch-sphäroidischer Gestalt enthält und die im 2. Band der Neuen Abhandlungen der Königlichen Gesellschaft zu Göttingen erscheinen wird.}{de-div-varia_23_extrait_119b_123a-0}\hypertarget{de-div-varia_23_extrait_119b_123a-0}{}\zlabel{de-div-varia_23_extrait_119b_123a-0}\noindent\textbf{23. Auszug aus einer Abhandlung, die eine neue Theorie der Anziehungen eines homogenen Körpers von elliptisch-sphäroidischer Gestalt enthält und die im 2. Band der Neuen Abhandlungen der Königlichen Gesellschaft zu Göttingen erscheinen wird.}

Ich beginne damit, drei allgemeine Sätze aufzustellen. Es sei \(\partial s\) ein Element der Oberfläche eines Körpers von beliebiger Gestalt; \(PQ\), \(PM\), \(PX\), \(PY\), \(PZ\) seien von diesem Element aus gezogene Geraden, die erste senkrecht zur Oberfläche und nach außen gerichtet, die zweite zum angezogenen Punkt \(M\). die dritte, vierte und fünfte parallel zu den Koordinatenachsen. Es sei \(r\) der Abstand des Punktes \(M\) vom Element \(\partial s\), ferner \(MQ\) der Winkel zwischen den Geraden \(PM\) und \(PQ\), \(QX\) der Winkel zwischen den Geraden \(PQ\) und \(PX\) und so fort, \(\pi\) das Verhältnis des Umfangs zum Durchmesser, \(X\) die Anziehung, die der ganze Körper auf den Punkt \(M\) parallel zur Koordinatenachse \(x\) ausübt. Man erhält

\medskip
\noindent\hspace*{\parindent}I.\hfill\(\displaystyle\int\frac{\partial s.\cos MQ}{rr}=-4\pi\quad\text{ou}=0\)\hfill\hbox{}
\clearpage\SourceLeaf{120}\HistoricalHead{111}{R}{ANZIEHUNG EINES SPHÄROIDISCHEN KÖRPERS.}
\noindent je nachdem, ob der Punkt \(M\) innerhalb oder außerhalb des Körpers liegt.

\medskip
\noindent\hspace*{1.5em}II.\hfill\(\displaystyle\int\frac{\partial s\,.\cos QX}{r}=X.\)\hfill\null

\smallskip
\noindent\hspace*{1.5em}III.\hfill\(\displaystyle\int\frac{\partial s\,.\cos MQ\,.\cos MX}{r}=-X.\)\hfill\null

\medskip
\noindent Die Integrale sind über die ganze Oberfläche des Körpers zu erstrecken. Ich lasse den Beweis dieser Sätze weg, der leicht zu finden ist.

Für ein elliptisches Sphäroid, dessen drei Hauptachsen \(A\), \(B\)\SourceUncertain{.}{,} \(C\) sind, genügen die Koordinaten \(x\), \(y\), \(z\) eines beliebigen Punktes der Oberfläche der Gleichung
\[
\frac{xx}{AA}+\frac{yy}{BB}+\frac{zz}{CC}=1.
\]
\noindent Bezeichnet man den Wurzelausdruck \(\surd\Bigl(\frac{xx}{A^4}+\frac{yy}{B^4}+\frac{zz}{C^4}\Bigr)\) mit \(\rho\), so findet man leicht
\[
\cos QX=\frac{x}{AA\rho},\quad\cos QY=\frac{y}{BB\rho},\quad\cos QZ=\frac{z}{CC\rho}.
\]
\noindent Ferner hat man, wenn \(a\), \(b\), \(c\) die Koordinaten des Punktes \(M\) sind,
\[
r=\sqrt{(a-x)^2+(b-y)^2+(c-z)^2},
\]
\noindent und
\[
\cos MX=\frac{a-x}{r},\quad\cos MY=\frac{b-y}{r},\quad\cos MZ=\frac{c-z}{r}.
\]
\noindent Schließlich
\[
\cos MQ=\frac{1}{\rho r}\left(\frac{(a-x)x}{AA}+\frac{(b-y)y}{BB}+\frac{(c-z)z}{CC}\right).
\]

Um \(\partial s\) auszudrücken, führen wir zwei Unbestimmte \(p\), \(q\) ein, sodass gilt
\[
\begin{aligned}
x&=A\cos p\\
y&=B\sin p\cos q\\
z&=C\sin p\sin q
\end{aligned}
\]
\noindent wobei, um die ganze Oberfläche zu umfassen, \(p\) von 0 bis \(180^0\) und \(q\) von 0 bis \(360^0\) laufen muss. Man findet nach bekannten Verfahren, dass man setzen muss
\[
\partial s=\partial p\,.\,\partial q\,.\,ABC\,.\,\rho\,.\sin p.
\]
\noindent Unsere drei Sätze liefern uns also

\medskip
\noindent\hspace*{1.5em}(1.)\hfill\(\displaystyle\int\!\!\int\frac{\partial p\,.\,\partial q\,.\sin p}{r^3}\left(\frac{(a-x)x}{AA}+\frac{(b-y)y}{BB}+\frac{(c-z)z}{CC}\right)=-\frac{4\pi}{ABC}\quad\text{ou}=0,\)\hfill\null
\clearpage\SourceLeaf{121}\HistoricalHead{112}{L}{VARIA.}
\noindent je nachdem, ob \(M\) innerhalb oder außerhalb des Ellipsoids liegt.
\[
\text{(2.)}\qquad\int\!\!\int\frac{\partial p\,.\,\partial q}{r}\cdot BC\,.\cos p\sin p=X
\]
\[
\text{(3.)}\qquad-\int\!\!\int\frac{\partial p\,.\,\partial q\,.\,ABC\,.\sin p}{r^{\SourceUncertain{3}{8}}}(a-x)\left(\frac{(a-x)x}{AA}+\frac{(b-y)y}{BB}+\frac{(c-z)z}{CC}\right)=X.
\]

Da die Integrale (2) und (3) mit den \SourceUncertain{bekannten}{connúes, connues} Methoden nicht erhalten werden können, gelange ich auf folgende Weise zu ihnen. Setzt man \(X=ABC\xi\), so haben wir
\[
\text{(4.)}\qquad\xi=\quad\int\!\!\int\frac{\partial p\,.\,\partial q\,.\cos p\,.\sin p}{Ar}
\]
\[
\text{(5.)}\qquad\xi=-\int\!\!\int\frac{\partial p\,.\,\partial q\,.\sin p}{r^3}(a-x)\left(\frac{(a-x)x}{AA}+\frac{(b-y)y}{BB}+\frac{(c-z)z}{CC}\right).
\]

Nun betrachte ich \(A\), \(B\), \(C\) als besondere Werte dreier Variablen \(\alpha\), \(\beta\), \(\gamma\), die untereinander durch die Bedingung verknüpft sind, dass \(\alpha\alpha-\beta\beta\), \(\alpha\alpha-\gamma\gamma\) konstante Größen sind. Aus Gleichung (4) schließt man leicht, dass \(\xi\) beständig abnimmt, wenn \(\alpha\) ins Unendliche wächst: Man hat also für unendliches \(\alpha\) \(\xi=0\). Ich differenziere Gleichung (4) nach den Variablen \(\alpha\), \(\beta\), \(\gamma\), woraus sich unter Verwendung der Charakteristik \(\delta\) ergibt
\begin{align*}
\alpha\delta\xi+\xi\delta\alpha&=-\int\!\!\int\frac{\partial p\,.\,\partial q\,.\cos p\,.\sin p\,.\,\delta r}{rr}\\
&=\delta\alpha\int\!\!\int\frac{\partial p\,.\,\partial q\,.\,x\sin p}{r^3}\left(\frac{(a-x)x}{\alpha\alpha}+\frac{(b-y)y}{\beta\beta}+\frac{(c-z)z}{\gamma\gamma}\right)
\end{align*}
\noindent oder, wenn man für \(\xi\) seinen aus Gleichung (5) entnommenen Wert einsetzt,
\[
\alpha\delta\xi=\delta\alpha\,.\int\!\!\int\frac{\partial p\,.\,\partial q\,.\,a\,.\sin p}{r^3}\left(\frac{(a-x)x}{\alpha\alpha}+\frac{(b-y)y}{\beta\beta}+\frac{(c-z)z}{\gamma\gamma}\right).
\]
\noindent Diese Gleichung liefert uns, mit Gleichung (1) verglichen,
\[
\text{(6.)}\qquad\qquad\qquad\qquad\delta\xi=-\frac{4a\pi\delta\alpha}{\alpha\alpha\beta\gamma},
\]
\noindent solange \(M\) innerhalb des Körpers liegt, und
\[
\text{(7.)}\qquad\qquad\qquad\qquad\delta\xi=0,
\]
\noindent solange \(M\) außerhalb des Körpers liegt. Gleichung (7) lehrt uns, dass \(\xi\) konstant bleibt, oder die Anziehung proportional zur Masse, für alle Sphäroide, deren Hauptellipsen dieselben Brennpunkte haben, sofern der Punkt
\clearpage\SourceLeaf{122}\HistoricalHead{113}{R}{ANZIEHUNG EINES SPHÄROIDISCHEN KÖRPERS.}\HistoricalFoot{XII.}{15}
\noindent \(M\) nicht zu einem inneren wird. Die Aufgabe der Anziehung eines Sphäroids auf einen beliebigen äußeren Punkt reduziert sich also auf die Bestimmung der Anziehung eines anderen Sphäroids, das mit denselben Brennpunkten beschrieben ist und durch den angezogenen Punkt geht. Um diese zu bestimmen, gehen wir zum anderen Fall über, in dem der angezogene Punkt innen liegt. Da \(\beta\beta=\alpha\alpha+BB-AA.\) \(\gamma\gamma=\alpha\alpha+CC-AA,\) ist, setzen wir diese Werte in Gleichung (6) ein, indem wir zugleich \(\tfrac{A}{\alpha}=t\) setzen. Daraus erhalten wir
\[
\delta\xi=\frac{4a\pi tt\delta t}{A^3\surd\Bigl\{\Bigl(1-\Bigl(1-\tfrac{BB}{AA}\Bigr)tt\Bigr)\Bigl(1-\Bigl(1-\tfrac{CC}{AA}\Bigr)tt\Bigr)\Bigr\}},
\]
\noindent oder, wenn man die Charakteristik \(\partial\) wieder einführt,
\[
\xi=\tfrac{4a\pi}{A^3}\int\frac{tt\partial t}{\surd\Bigl\{\Bigl(1-\Bigl(1-\tfrac{BB}{AA}\Bigr)tt\Bigr)\Bigl(1-\Bigl(1-\tfrac{CC}{BB}\Bigr)tt\Bigr)\Bigr\}},
\]
\noindent wobei das Integral so bestimmt ist, dass es für \(t=0\) verschwindet, und für das bestimmte Sphäroid bis \(t=1\) erstreckt wird. Man hat also
\[
\text{(8.)}\qquad\qquad \mathrm{X}=\tfrac{4a\pi BC}{AA}\int\frac{tt\partial t}{\surd\Bigl\{\Bigl(1-\Bigl(1-\tfrac{BB}{AA}\Bigr)tt\Bigr)\Bigl(1-\Bigl(1-\tfrac{CC}{AA}\Bigr)tt\Bigr)\Bigr\}}.
\]

Diese Gleichung gibt also die Anziehung für alle Punkte, die nicht äußere sind, und da sie bis zur Oberfläche selbst richtig sein muss, ist dass die Anziehung auf einen äußeren Punkt bereits auf die Anziehung auf einen Punkt der Oberfläche zurückgeführt ist, \textbf{die Aufgabe ist vollständig gelöst}\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Es ist überflüssig zu bemerken, dass sich die Anziehung parallel zu den beiden anderen Achsen unmittelbar ergibt, wenn man \(a\), \(A\) mit \(b\), \(B\) oder mit \(c\), \(C\) vertauscht.}\endgroup.

Gleichung (8) zeigt außerdem, dass für einen inneren Punkt die Anziehung aller \textbf{ähnlichen} und ähnlich gelegenen Sphäroide dieselbe ist. Denkt man sich also ein solches Sphäroid in Schichten zerlegt, deren äußere und innere Oberflächen ähnlich sind, so ist offensichtlich, dass alle Schichten außerhalb des angezogenen Punktes eine Anziehung gleich null hervorbringen, sodass nur die Anziehung des Kerns bleibt, dessen Oberfläche durch den angezogenen Punkt geht.

\medskip
\noindent\hspace*{\parindent}Göttingen, den 5. November 1812.\hfill\textsc{Ch. F. Gauss}.\hspace*{2em}
\clearpage\SourceLeaf{123}\HistoricalHead{114}{L}{VARIA.}
\begin{center}BEMERKUNG.\end{center}
Über die Entstehungsweise der vorstehend abgedruckten Notiz gibt der in Werke X, 1, S. \SourceUncertain{378}{376}, 379 wiedergegebene Brief von \textsc{Gauss} an \textsc{Laplace} vom 5. November 1812 Auskunft, in dem es in Bezug auf die der Gesellschaft der Wissenschaften vorzulegende Abhandlung über die Attraktion eines elliptischen Sphäroids (Werke V, S. 1 ff.) heißt: »Ich habe die Ehre, Ihnen hier einen Auszug dessen anzubieten, was für die genannte Aufgabe wesentlich ist . . .« Diesen Auszug hat \textsc{Laplace}, dem Wunsch von \textsc{Gauss} gemäß, den daran interessierten Mitgliedern des Französischen Instituts mitgeteilt (siehe das Antwortschreiben von \textsc{Laplace} vom 20. November 1812, Werke X, 1, S. 380, 381); das Manuskript ist später in der Besitz von M. \textsc{Chasles} übergegangen, der es dann J. \textsc{Bertrand} geschenkt hat. Dieser berichtet nämlich in seinem \textit{Éloge historique de Michel Chasles}, Paris 1892, Folgendes: . . . \textsc{Chasles} brachte mir im Austausch ein kostbares Autograph von \textsc{Gauss}. Es war die unveröffentlichte, für \textsc{Laplace} geschriebene Zusammenfassung der schönen Abhandlung über die Anziehung der Ellipsoide. Der Beweis ist auf die kleinstmögliche Zahl von Zeilen reduziert; es scheint, als habe \textsc{Gauss} im Voraus die so sehr bewunderte Abhandlung von \textsc{Chasles} über denselben Gegenstand an Einfachheit übertreffen wollen [\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{M. \textsc{Chasles}, \textit{Solution synthétique du problème de l'attraction des ellipsoides etc.}, Comptes rendus \textbf{6}, 1838, S. 902---915 auch \textsc{Liouville}s Journal de Mathém. \textbf{5}, 1840, S. 465---488.]}\endgroup]. Dieses kleine Meisterwerk, von seinem berühmten Verfasser mit einer Art Koketterie kalligraphiert, befindet sich heute in Stockholm unter den Papieren, die Frau \textsc{de Kowalewski} hinterlassen hat, die es bewundert hatte und der ich es geschenkt hatte«. Nach einer Mitteilung von G. \textsc{Mittag-Leffler} an den Unterzeichneten vom 8. Okt. 1917 hat \textsc{Sophie Kowalewski} das in Rede stehende Manuskript noch zu ihren Lebzeiten an \textsc{Mittag-Leffler} weitergegeben, der es in seiner Bibliothek zu Djursholm aufbewahrt und \SourceUncertain{die}{dle} Güte hatte, für das \textsc{Gauss}archiv eine fotografische Nachbildung davon anfertigen zu lassen. Diese Nachbildung ist dem vorstehenden, buchstabengetreuen Abdruck zugrunde gelegt worden.

\hfill\textsc{Schlesinger}.

\bigskip
\begin{center}\rule{5em}{.4pt}\end{center}
\bigskip\bigskip
\clearpage\endgroup

%% ---- begin parts/varia_24_benzenberg_123b_126a.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{de-native-123b}{}\HistoricalHead{114}{L}{VARIA.}
\pdfbookmark[0]{24. Zwei Briefe von Gauss an Joh. Friedr. Benzenberg.}{de-div-varia_24_benzenberg_123b_126a-0}\hypertarget{de-div-varia_24_benzenberg_123b_126a-0}{}\zlabel{de-div-varia_24_benzenberg_123b_126a-0}\begin{center}{\Large\textbf{24. Zwei Briefe von Gauss an Joh. Friedr. Benzenberg}}\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Vgl. hierzu die Anzeige von \textsc{Benzenberg}s Schrift »\textit{Über die Daltonsche Theorie}«, Göttingische Gelehrte Anzeigen, Dezember 1830, Werke V, S. 583---591.]}\endgroup{\Large\textbf{.}}\end{center}
\begin{center}\rule{16em}{.4pt}\\[2pt]
[Handschriften in der Stadtbibliothek zu Bremen.]\\[-4pt]
\rule{16em}{.4pt}\end{center}
\begin{center}[1.]\end{center}
\begin{center}{\textsc{Gauss} an \textsc{Benzenberg}.\quad Göttingen, 25. August 1830.}\end{center}
\begin{center}{Hochgeschätzter Herr Professor.}\end{center}
{Die von Ihnen gütigst übersandte Schrift habe ich erhalten und sage Ihnen meinen ergebensten Dank dafür. Ich habe die darin enthaltenen}
\clearpage\SourceLeaf{124}\HistoricalHead{115}{R}{GAUSS AN BENZENBERG.}\HistoricalFoot{}{15*}
\noindent Zusammenstellungen mit Vergnügen, wenn auch bisher nur sehr flüchtig, gelesen, auch wenn ich mich mit der \textsc{Dalton}schen Hypothese nicht anfreunden kann. Nach meiner Ansicht können barometrische Messungen von Berghöhen schwerlich etwas darüber entscheiden, weil die Rechnungskonstanten, die bei der Berechnung solcher Messungen zugrunde gelegt werden sollten, eben erst aus solchen Messungen selbst abgeleitet werden müssen (wenigstens halte ich die anderen Methoden durch Abwägen von Luft u[nd] Quecksilber nicht für der gleichen Genauigkeit fähig). Ich meine, die Erfahrung, dass wir Kanonenschüsse in bedeutenden Entfernungen \textls[120]{nicht} als 4 voneinander ganz getrennte Knalle hören, sei eine vollständige Widerlegung von \textsc{Daltons} Hypothese.

\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par

Ihrem Wunsch entsprechend habe ich mir von der hiesigen Universitätsbibliothek den Band des Journal de physique, in dem \textsc{d'Aubuissons} Messungen[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{J. F. \textsc{d'Aubuisson},. \textit{Mémoire sur la mésure des hauteurs à l'aide du baromètre}. Journal de physique, t. 70, janvier 1810, S. 434---475, t. 71, juin 1810, S. 1---42 ter.}\endgroup] stehen, für Sie auf 14 Tage ausgebeten und schicke ihn hiermit; bei der Rücksendung wollen Sie sich bitte nur der Adresse
\begin{center}\textls[120]{An die Königliche Sternwarte zu Göttingen}\end{center}
\noindent bedienen.

Ihren Unfall beklage ich mit herzlicher Anteilnahme. Auch mich würden Sie in den 9 Jahren, seit ich Sie mit Hrn. Prof. \textsc{Brandes} hier sah, wohl bedeutend verändert finden. Glücklich, bei wem nur die Gesetze der materiellen Welt das Altern beschleunigen.

Leben Sie wohl\hfill\textsc{Gauss}.\hspace*{2em}

Göttingen, den 25. August 1830.

Ich ersuche Sie, das Paket unfrankiert zurückzusenden, da es so sicherer ankommt.
\clearpage\SourceLeaf{125}\HistoricalHead{116}{L}{VARIA.}

\bigskip\Needspace{13\baselineskip}
\begin{center}[2.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Benzenberg}.\quad Göttingen, 27. Oktober 1830.\end{center}
\begin{center}Hochverehrter Herr Doktor.\end{center}
Ich war gerade im Begriff, Sie an die Rücksendung des Journal de physique zu erinnern, dessentwegen ich, da ich es nur für einige Wochen geliehen hatte, bereits gemahnt worden war, als ich das Paket erhielt.\quad .\ .\ .\ .\ .\ .\ .\ .

Den zweiten Band des J[ournal] d[e] ph[ysique] hatte ich nicht mitgeschickt, um das Paket nicht unnötigerweise zu vergrößern, da ich vermutete, dass nur der erste, die Tatsachen enthaltende Teil besonderes Interesse für Sie haben könne. Da Sie jedoch so großen Wert darauf zu legen scheinen, habe ich es Ihnen nicht abschlagen wollen, Ihnen jetzt auch diesen Teil zuzuschicken, muss Sie aber dringend ersuchen, ihn baldmöglichst wieder zurückzusenden.

Übrigens darf ich Ihnen nicht verschweigen, dass ich bei genauerer Prüfung Ihrer Schrift Ihre Berechnung der Barometerhöhen in \textsc{Daltons} Hypothese für unrichtig befunden habe und dass diese Hypothese, für deren Anhänger Sie den H[errn] Dr. \textsc{Olbers} zu Unrecht halten, weit davon entfernt, die barometrische Höhe des Monte Gregorio der von \textsc{d'Aubuisson} gemessenen trigonometrischen näherzubringen, sie sogar noch etwas weiter davon entfernt. Bei mäßigen Höhen ist der Unterschied in \textsc{Daltons} Hypothese gegenüber der gewöhnlichen Rechnung ganz unmerklich und würde bei einer Höhe von 400 Fuß nicht \(-\,0{,}9\) Fuß, sondern \(+\,0{,}01\) Fuß betragen. Sie brauchen es also in dieser Hinsicht nicht zu bereuen, Ihr Projekt mit dem Michaelisturm aufgegeben zu haben.

Ich bin so sehr mit Arbeiten überhäuft, dass ich mich jetzt auf diese Mitteilung beschränken muss, zumal da ich nicht weiß, ob Ihnen die ausführlichere Darlegung angenehm wäre. Sollten Sie eine solche jedoch wünschen und mir Ihren Wunsch bei der Rücksendung des Journal de physique zu erkennen geben, so bin ich dazu bereit, sobald ich Zeit finde, und zweifle nicht, Ihnen den Irrtum vollkommen evident zu machen.

\medskip
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\clearpage\SourceLeaf{126}\HistoricalHead{117}{R}{GAUSS AN BENZENBERG.\quad STEINHEIL AN GAUSS.}
\begin{center}BEMERKUNG.\end{center}
{\small Bei Gelegenheit der im Jahre 1924 durch Vermittlung des Oberbibliothekars H. \textsc{Schneider} (damals an der Landesbibliothek zu Wolfenbüttel) geführten Verhandlungen mit dem Bremer Staatsarchiv wegen der oben S. 73 ff. abgedruckten Handschriften wurden wir durch das Staatsarchiv darauf hingewiesen, dass sich auch im Besitz der Bremer Stadtbibliothek einige \textsc{Gauss}handschriften befinden. Es sind dies außer den beiden vorstehend abgedruckten beiden Briefen an \textsc{Benzenberg} noch ein Brief an Dr. \textsc{Christian Focke} \SourceUncertain{(}{}den Schwiegersohn von \textsc{Olbers}) vom 2. Juni 1831 und die Originalhandschrift der Abhandlung \textit{Summarische Übersicht der zur Bestimmung der Bahnen der beiden neuen Hauptplaneten angewandten Methoden} (Werke VI, S. 148 ff.); auf die letztgenannte Handschrift wird weiter unten noch zurückzukommen sein. Die Stadtbibliothek hat die Erlaubnis erteilt, dass von diesen Handschriften fotografische Nachbildungen für das \textsc{Gauss}archiv angefertigt werden; diese sind dem Abdruck der beiden Briefe zugrunde gelegt worden.\par}
\begin{flushright}{\small\textsc{Schlesinger}.}\end{flushright}

\bigskip\bigskip
\clearpage\endgroup

%% ---- begin parts/varia_25_steinheil_126b_147a.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{de-native-126b}{}\HistoricalHead{117}{R}{GAUSS AN BENZENBERG.\quad STEINHEIL AN GAUSS.}
\pdfbookmark[0]{25. Briefwechsel zwischen Gauss und Karl August v. Steinheil.}{de-div-varia_25_steinheil_126b_147a-0}\hypertarget{de-div-varia_25_steinheil_126b_147a-0}{}\zlabel{de-div-varia_25_steinheil_126b_147a-0}\begin{center}\textbf{25. Briefwechsel zwischen Gauss und Karl August v. Steinheil.}\end{center}
\begin{center}[1.]\end{center}
\begin{center}\textsc{Steinheil} an \textsc{Gauss}.\end{center}
\begin{flushright}\(\{\)München, den 3. Dezember 1835.\end{flushright}
\noindent\hspace*{12em}Ew. Hochwohlgeboren\par
\noindent beehre ich mich, beifolgend die Variationsbeobachtungen des letzten Haupttermins, wie wir sie hier anzustellen imstande waren, im Original zu übersenden.

Das Beobachtungslokal war der Saal des phys[ikalischen] Staatskabinetts von nahezu 50 Fuß Länge und \(40'\) Br[eite], im Gebäude der Kgl. Akademie gelegen. Die Erschütterungen, die vorbeifahrende Wagen in den Mauern hervorrufen, sind sehr bedeutend; doch haben sie bei der von Ew. Hochwohlgeboren gewählten Aufhängung der Nadel keinen sichtbaren Einfluss auf diese, weil sie in vertikaler Richtung wirken. Der Theodolit wurde so aufgestellt, dass er vom Fußboden getrennt ist. Auch bei ihm wirken die Erschütterungen senkrecht und ändern, wie sich aus den Beobachtungen ergab, das Azimut nicht. Der 4-pfündige Magnetstab wurde an einem Stahl-
\clearpage\SourceLeaf{127}\HistoricalHead{118}{L}{VARIA.}
\noindent draht von 15 Fuß Länge und \(0\overset{\prime\prime\prime}{,}0937\) Par[iser] Duod[ezimal]-Linien Dicke mittels der Schraubensuspension aufgehängt und bis auf wenige Minuten mit seiner mechanischen Achse horizontal gelegt, dann mit dem vor Luftzug schützenden Kasten umgeben. Die Skala, am Stativtisch des Theodoliten befestigt, ist \(7\overset{\mathrm{m}}{,}3745\) (Skalen-Meter) von der Spiegelebene entfernt. Mittels des Theodoliten ergab sich der Wert eines Skalenteils, d.\ i. eines Skalen-Millimeters, \(=13\overset{\prime\prime}{,}985\) Bogen. Die optische Kraft des Theodolitenfernrohrs war unter diesen Umständen zu gering, um noch bequem \({}^{1}\!/\!{}_{10}\) Skalenteil schätzen zu können. Deshalb wurde ein \textsc{Fraunhofer}sches Fernrohr von \(29'''\) Öffnung und 60-maliger Vergrößerung mit einer Theodolitenachse versehen und benutzt. Der Planspiegel der Nadel ist so vollkommen, dass das Skalenbild bei dieser starken Vergrößerung und bedeutenden Entfernung noch völlig scharf erscheint. Die Schwingungsdauer der Nadel betrug ohne aufgelegtes Gewicht, d.\ h. nur Schiffchen und Spiegel tragend, \(27\overset{\prime\prime}{,}49\). Der größeren Bequemlichkeit beim Notieren der Zeit wegen brachte ich durch Auflegen des Querstabs und kleiner Gewichte die Schwingungszeit auf \(29\overset{\prime\prime}{,}715\) m[ittlere] Zeitsekunden. Dann wurde von \(30''\) zu \(30''\) die Lage der Skala notiert. Zur Beruhigung der Nadel habe ich eine eigene Vorrichtung eingerichtet, die sich als sehr zweckmäßig bewährt hat. Ich befestigte nämlich einen 4-pfündigen Magnetstab mit einer hölzernen Klammer in seiner Mitte auf einer Achse, die parallel zur magnetischen Achse der Nadel liegt, so, dass sich der Magnetstab um diese Achse drehen lässt und dabei eine Ebene beschreibt, die zur Spiegelebene der Nadel parallel ist. Wird dieser Magnetstab vertikal gestellt, so wirkt er bekanntlich nicht auf die Nadel ein; er gewinnt aber umso größeren Einfluss, je mehr er nach beiden Seiten geneigt wird, bis er in horizontaler Lage sein Maximum erreicht. Man hat es daher völlig in der Hand, durch horizontale Lagen des Stabes großen Schwingungen rasch entgegenzuwirken, in dem Maße aber, in dem die Schwingungen kleiner werden, durch kleine Neigungen des Stabes auch nur kleine magnetische Gegenkräfte einzusetzen. Die Drehachse dieses Beruhigungsstabes liegt in der Kollimationsebene und ist am Stativtisch des Theodoliten befestigt, sodass der Beobachter, ohne mit dem Auge das Fernrohr zu verlassen, in jedem Augenblick beruhigen kann. --- Dass dies aber während der Beobachtungen nicht geschehen darf und auch nicht ge-
\clearpage\SourceLeaf{128}\HistoricalHead{119}{R}{STEINHEIL AN GAUSS.}
\noindent schah, versteht sich von selbst. Noch habe ich zu bemerken, dass der Theodolit \textls[120]{südlich} von der Nadel aufgestellt ist, die Mire aber nördlich und etwas höher steht. Zur Beleuchtung der Skala bei Tag benutzte ich einen Hohlspiegel aus Glas, der 2 Fuß Durchmesser hat\SourceUncertain{.}{,} und das Bild des nahe gelegenen Fensters auf die Skala bringt. Dennoch ist nachts durch 2 große \textsc{Argand}'sche Lampen die Beleuchtung noch angenehmer. Ganz nahe zur rechten Seite des Beobachters ist eine \textsc{Liebherr}'sche Halbsekunden-Uhr aufgestellt, deren Abfall sehr vernehmlich ist. So schien mir für Bequemlichkeit und Sicherheit gehörig gesorgt.

Ich forderte nun mehrere meiner Freunde und Fachleute zur Teilnahme an den Terminbeobachtungen auf, und sie folgten alle mit großer Bereitwilligkeit. Doch standen nur wenige Tage für Vorübungen zur Verfügung, und manche waren des Beobachtens überhaupt noch unkundig. Jedenfalls wird es in Zukunft besser gehen. \textsc{Siber} ist mein spezieller Kollege als Professor der Physik, zudem jetzt Prorektor der Universität; er konnte daher nicht wohl übergangen werden. \textsc{Pauli} ist Direktor der Polytechnischen Schule hier. \textsc{Lamont} ist, wie Ew. Hochwohlgeboren bekannt, Konservator der Sternwarte in Bogenhausen; \textsc{Schröder}, \textsc{Hierl}, \textsc{Zuccarini} sind Professoren an der hiesigen Hochschule. \textsc{Lippolt} ist mein Mechaniker, \textsc{Schleicher} mein Kabinettsdiener; diese beiden Letzteren mussten während der ganzen Beobachtungszeit für den Notfall oder wegen unvorhergesehener Ereignisse anwesend sein.

Wir alle sind recht neugierig, die gleichzeitigen Beobachtungen an anderen Orten zu sehen. Dürfte ich Ew. Hochwohlgeboren wohl bitten, mir durch Freund \textsc{Weber} einen Abdruck der Kurven, oder wenigstens der Göttinger Kurve, zukommen zu lassen?

Ich hoffe, in Kürze einen 2. magnetischen Apparat auf dem Observatorium des hohen Peissenberges aufgestellt zu haben, wo ebenfalls an den Terminbeobachtungen teilgenommen werden soll. Zu absoluten Bestimmungen werde ich wohl erst in einiger Zeit kommen, ebenso wie zu dem Versuch mit der autographischen Konstruktion der magn[etischen] Abweichungen.

Bald werde ich Ew. Hochwohlgeboren auch eine kleine optische Arbeit zusenden können, in der ich zeige, dass man die Kugelaberration und Farbenzerstreuung der Fernrohre durch 3 Linsen mit 2 \textls[120]{variablen Abständen} empirisch in aller Schärfe aufheben kann, wenn die Linsen nur nahezu
\clearpage\SourceLeaf{129}\HistoricalHead{120}{L}{VARIA.}
\noindent die von der analytischen Rechnung verlangten Krümmungshalbmesser haben. Für die Praxis — namentlich bei der Konstruktion großer Refraktoren — scheint dieser Gegenstand von einigem Belang. In wenigen Wochen wird das erste Fernrohr dieser Art vollendet sein. — Entschuldigen Ew. Hochwohlgeboren die Eile in diesen Mitteilungen.

Mit der Versicherung der unbegrenztesten Verehrung\par
\noindent\hspace*{16em}Ew. Hochwohlgeboren\par
\noindent\hspace*{22em}ergebenst gehorsamster\par
\noindent\hspace*{25em}\textsc{Steinheil}.\,\}

\bigskip\Needspace{13\baselineskip}
\begin{center}[2.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Steinheil}.\end{center}
\noindent\hspace*{7em}Hochwohlgeborener Herr\par
\noindent\hspace*{7em}Hochgeehrtester Herr Professor.

Für die gütige Mitteilung der dortigen magnetischen Beobachtungen sage ich Ihnen meinen verpflichtetsten Dank. Ich kann nicht leugnen, dass es mich ebenso sehr gewundert wie gefreut hat, dass schon dieser erste Versuch so vortrefflich ausgefallen ist, obgleich Ihre Mitarbeiter erst eine so kurze Anleitung erhalten hatten. Machen Sie doch sämtlichen Teilnehmern dafür mein dankbares, aufrichtiges Kompliment.

Nur eine geringfügige Kleinigkeit will ich erwähnen. Sie zählen die Skalenteile \SourceUncertain{als}{als'} Zentimeter, während wir hier, und ebenso die Beobachter an allen anderen Orten, die Gewohnheit angenommen haben, die Millimeter zu zählen. Ich vermute, dass Sie sich ebenso leicht an diese zweite Zählart oder Schreibart gewöhnen \SourceUncertain{werden,}{werden.} und für uns, die wir oft die Beobb. von vielen Orten nebeneinander vor uns haben, würde dadurch die freilich nur sehr unbedeutende und nur durch ihre hundertfache Wiederkehr etwas fühlbare Mühe des Überspringens aus einem Register in ein anderes (wie \textsc{Lichtenberg} so etwas einmal nannte) erspart.

Hr. \textsc{Meierstein} wird Ihnen die Abschrift des Auszugs aus den hiesigen Beobachtungen zugeschickt, und Sie werden daraus mit Vergnügen die außerordentliche Übereinstimmung ersehen haben. Nur sind die absoluten Größen
\clearpage\SourceLeaf{130}\HistoricalHead{121}{R}{GAUSS AN STEINHEIL.}\HistoricalFoot{XII.}{16}
\noindent in München meistens bedeutend kleiner, wie sich früher in ähnlichen Fällen auch immer schon gezeigt hat. Es scheint daher, dass die mysteriösen Ursachen solcher Phänomene größtenteils im hohen Norden ihren Sitz haben mögen. Wie interessant wird es sein, wenn in Zukunft die Beobachtungen in Upsala hinzukommen. Diesmal hatte unser Freund \textsc{Svanberg} seinen Apparat noch nicht aufstellen können, da erst einige bauliche Einrichtungen ausgeführt werden mussten. Hoffentlich werden diese fortan keine Verzögerung erleiden. Auch besteht Hoffnung, dass späterhin noch zwei andere nördliche Plätze hinzukommen werden, Helsingfors und Lund. — Für Hr. \textsc{Airy}, bisher in Cambridge\SourceUncertain{.}{,} künftig in Greenwich, habe ich unlängst einen Apparat bei Hr. \textsc{Meierstein} bestellen müssen, wie Ihnen dieser vielleicht selbst gemeldet haben wird.

Vom letzten Termin sind außer den Münchner Beobachtungen bisher nur noch die von Marburg und vom Haag (Obs. Dr. \textsc{Wenkbach}) eingegangen. Erstere sind vortrefflich, und die vom Haag lassen zwar noch manches zu wünschen übrig,, sind aber bei alledem, als erster Versuch und unter Berücksichtigung mehrerer nicht günstiger Umstände, schon sehr schätzenswert. Hr. \textsc{Wenkbach} hatte nur eine einpfündige Nadel, ein schwaches Fernrohr mit einem Menschenhaar im Fokus und, wie es scheint, keine Versicherungsmarke. Wegen des zweiten Umstandes sind immer nur ganze Skalenteile (Millimeter) ohne Bruch angesetzt, und der dritte Umstand scheint schuld zu sein\SourceUncertain{.}{,} dass, verglichen mit den anderen Orten, die Kurve für Haag sich allmählich immer mehr herabsenkt, einmal sogar unverkennbar plötzlich. Bei alledem ist die Übereinstimmung im Einzelnen zwischen allen vier Orten überraschend groß. Ich bin nicht abgeneigt, diesen Termin lithographieren zu lassen, besonders wenn noch interessante Beobachtungen von anderen Orten eingehen, namentlich Copenhagen, Leipzig, Freiberg, Mailand und Sicilien. Das wird also erst noch eine Zeit lang abgewartet werden müssen.

Elektromagnetische Versuche sind seit Ihrem Hiersein noch mehrere interessante vorgekommen. Die Induktionsstöße gingen, wenn der menschliche Körper, etwa mit angefeuchteten Händen, in den Stromkreis gebracht war, auch durch diesen, wie das Magnetometer zeigte, aber ohne eine merkliche Empfindung. Es ergab sich aber zugleich, dass der Hauptwiderstand (der den Strom schwächt) an der Oberhaut lag; denn die Stärke des Stroms war laut Anzeige des Magnetometers fast ebenso groß, wenn er von einer Hand zur
\clearpage\SourceLeaf{131}\HistoricalHead{122}{L}{VARIA.}
\noindent anderen durch den Körper gehen musste, als wenn er an einem Punkt einer Hand eintrat und an einem anderen Punkt derselben Hand wieder austrat. Daraus wurde geschlossen, dass der Strom viel stärker ausfallen würde, wenn Ein- und Austritt an solchen Teilen des Körpers geschähen, wo die Haut viel dünner ist. Dies bestätigte das Magnetometer wiederum vollkommen, zugleich aber war nun auch die Empfindung sehr merklich. Am Zahnfleisch, an der Zunge oder am Gaumen angebracht, sah man zugleich starke Blitze; an wundgelegten Stellen der Arme angebracht, war die Empfindung äußerst schmerzhaft. Die allerwichtigste Bemerkung aber scheint mir die zu sein, dass man, an beiden Lippen angebracht, auf das Bestimmteste die \textls[120]{Richtung} des Stroms unterscheidet, was bei vielen hundert Versuchen nie versagt hat. Immer empfindet man den Strom an \textls[120]{der} Lippe, wo der negative Strom eintritt, und zwar an dieser Lippe \textls[120]{allein} (etwa wie einen scharfen Wind), sofern der Strom eine mäßige Stärke hat; oder wenigstens ganz überwiegend vorherrschend, falls der Strom sehr stark wird\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup. Höchst merkwürdig ist noch, dass, während die Wirkung auf die Magnetnadel fast ganz die gleiche Größe behält, ob man die Rolle schnell oder langsam bewegt (wie dies der Theorie gemäß ist und von mir schon früher wiederholt öffentl[ich] ausgesprochen wurde), die physiologische Wirkung wesentlich von der Schnelligkeit der Handhabung abhängt, sodass man nach Belieben von völliger Unmerklichkeit bis zu unerträglicher Stärke steigen kann. Dadurch wird nun auch über das Verhalten der gewöhnlichen (Reibungs)elektrizität mehr Licht verbreitet. Wir haben über die elektromagnetische Wirkung der Letzteren auch viel experimentiert (bekanntlich hatte \textsc{Colladon}[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\endgroup] zuerst [diese] Wirkung gesehen, die jedoch anfangs vielfach bezweifelt, später aber auch von \textsc{Faraday}[\begingroup\GaussNewcommand{\thefootnote}{\dag)}\footnotemark\endgroup] bestätigt worden ist). Unsere Experimente gelangen vortrefflich,\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotetext{Man könnte diesen Umstand für die magnetische Telegrafie nutzen, sodass eine Depesche, anstatt in positiven u[nd] negativen Zuckungen \textls[120]{gesehen} zu werden, \textls[120]{erschmeckt} werden könnte[**)]. Mit geeigneten mechanischen Vorrichtungen könnte für ebendiesen telegrafischen Zweck auch eine auf der folgenden Seite angeführte neue Bemerkung genutzt werden.}\endgroup\begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Vgl. hierzu auch die Briefe von \textsc{Gauss} an \textsc{Olbers} vom 11. Nov. 1835, \textit{Briefwechsel usw.}, II. Abt. S. 627, und an \textsc{Schumacher} vom 13. Sept. \SourceUncertain{1835}{1836}, \textit{Briefwechsel usw.}, Bd. II, S. 417.]}\endgroup\begingroup\GaussNewcommand{\thefootnote}{[***)}\footnotetext{\textsc{Jean Daniel Colladon}, \textit{Déviation de l'aiguille aimantée par le courant d'une machine électrique ordinaire, et par l'électricité des nuages}, Annales de chimie et de physique t. XXXIII, 1826, S. 62---75.]}\endgroup\begingroup\GaussNewcommand{\thefootnote}{[\dag)}\footnotetext{M. \textsc{Faraday}, \textit{Experimental researches in electricity}, Series III, 1833, artt. 288---308; deutsch in \textit{Ostwalds Klassikern} Nr. 86, S. 11 ff.]}\endgroup
\clearpage\SourceLeaf{132}\HistoricalHead{123}{R}{GAUSS AN STEINHEIL.}\HistoricalFoot{}{16*}
\tolerance=9999\emergencystretch=6em
\noindent und die Reibungselektrizität geht (unter \textls[120]{gehöriger} \penalty0 \textls[120]{Vorsicht}) ebenso sicher durch unseren ganzen Stromkreis vom phys[ikalischen] Kab[inett] zur Sternwarte, und ebenso ohne merklichen oder erheblichen Verlust, wie ein hydrogalvanischer oder ein Induktionsstrom.

Seit einigen Wochen habe ich nun meinen Induktor abermals verstärken lassen (von 3537 Windungen auf etwa 6800)\SourceUncertain{,}{.} wodurch nun alles in noch helleres Licht tritt. Die physiologische Wirkung durch den Körper (von Hand zu Hand\SourceUncertain{,}{.} ohne Wundlegung, bloß mit einiger Befeuchtung\SourceUncertain{,}{.} ja bei Dr. \textsc{Goldschmidt} ohne jede Befeuchtung) ist nicht nur sehr merklich, sondern bei sehr schneller Bewegung fast unerträglich. Am interessantesten aber ist für mich gewesen, dass es mir seit einigen Tagen gelungen ist, \textls[120]{Funken} zu erzeugen\SourceUncertain{,}{.} indem eine sehr feine Nadelspitze einer Metallplatte gegenübersteht, in \textls[120]{fester} Distanz, was ich dem Gebrauch von Quecksilber vorziehe, sofern die Funken in demselben Saal hervorgebracht werden sollen, in dem die Induktionsbewegungen ausgeführt werden, weil dann durch diese das Quecksilber immer in einige Bewegung gerät. Daher gelingen die Versuche bei meiner Einrichtung, nachdem die Nadel einmal eingestellt ist\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup), danach jedes Mal unausbleiblich wieder (was beim Gebrauch des Quecksilbers nicht der Fall ist), bis etwa die Spitze der Nadel abgeschmolzen ist, was schon öfter vorgekommen ist. Der merkwürdigste Umstand bei diesen Versuchen aber ist, dass die Funken je nach der Richtung des Stroms eine verschiedene Farbe haben, nämlich: Wenn der positive Strom durch die Nadel zur Platte geht, ist der Funke gelb oder gelbgrün; geht hingegen der negative Strom aus der Nadel zur Platte, so ist der Funke violett. Unter Hunderten von Versuchen hat dies nicht ein einziges Mal versagt, wenn nur die Funken nicht allzu schwach ausfielen.
\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotetext{Die Entfernung der Spitze von der Platte muss \textls[120]{sehr} klein sein, vermutlich wenigstens unter \(\tfrac{1}{1000}\) Zoll. Ich bewirke sie mit einer feinen Schraube, die \(\tfrac{1}{8000}\) Zoll unmittelbar angibt, und hoffe, ihre Grenzen künftig schärfer bestimmen zu können. Ich habe oben schon bemerkt, dass diese Versuche erst aus den letzten Tagen stammen[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\endgroup].}\endgroup
\begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Diese Anmerkung ist im Original mit Bleistift geschrieben.]}\endgroup

Schließlich noch eine Kleinigkeit, die magnetischen Beob[achtungen] betreffend. In den Nebenterminen wird nämlich hier und anderswo von 3 zu 3 Minuten beobachtet, da gerade der Hauptzweck dieser Nebentermine ist, die
\tolerance=1000\emergencystretch=3em
\clearpage\SourceLeaf{133}\HistoricalHead{124}{L}{VARIA.}
\noindent Bewegungen in ihren kleinsten Details sorgfältig zu verfolgen. Ich bitte daher, es dort künftig ebenso zu halten und immer gerade für die Nebentermine die geübtesten Beobachter zu wählen.

Ich unterzeichne mit hochachtungsvoller freundschaftlicher Ergebenheit

\noindent\hspace*{\parindent}Göttingen, 20. Dezember 1835.\hfill\textsc{Gauss}.\hspace*{\parindent}

\medskip
N. S. Sollten Sie es für angemessen halten, vom Inhalt dieses Schreibens etwas der k. Akademie mitzuteilen, deren Mitglied zu sein ich die Ehre habe, so steht dies ganz bei Ihnen.

\bigskip\Needspace{13\baselineskip}
\begin{center}[3.]\end{center}
\begin{center}\textsc{Steinheil} an \textsc{Gauss}.\end{center}
\noindent\hfill\{München, den 10. Februar 1836.\hspace*{\parindent}\par
\noindent\hspace*{8\parindent}Hochwohlgeborener Herr!\par
\noindent\hspace*{8\parindent}Hochverehrtester Herr Hofrat!\par
Der Vorstand unserer Akademie, Geheimrat \textsc{von Schelling}, hat mich beauftragt, Ew. Hochwohlgeboren im Namen der Akademie den verbindlichsten Dank auszusprechen für die freundliche Mitteilung Ihrer so überaus interessanten und wichtigen Entdeckungen. Die math[ematisch-]physik[alische] Klasse hat sich durch Ihre Güte ebenso sehr geschmeichelt wie von wissenschaftlichem Interesse ergriffen gefühlt und erwartet mit wahrer Sehnsucht die letzten Apparate aus Göttingen, die es möglich machen werden, auch hier Ihre lehrreichen und fesselnden Versuche zu wiederholen.

Empfangen Ew. Hochwohlgeboren auch meinen ergebensten Dank für die Güte Ihrer Mitteilung und die Nachsicht, mit der unsere ersten Variationsbeob[achtungen] aufgenommen wurden, schließlich aber ganz besonders für die freundliche Überlassung der beiden großen Magnetstäbe, die hier glücklich angekommen sind und durch die Kraft, die sie besitzen, vielseitiges Erstaunen erregt haben.

Ew. Hochwohlgeboren werden die Verspätung der beiliegenden letzten Terminbeobachtungen gütigst entschuldigen. Eine Verzögerung bei der Ab-
\clearpage\SourceLeaf{134}\HistoricalHead{125}{R}{STEINHEIL AN GAUSS.}
\noindent schrift, die wir jedes Mal hier zurückbehalten, ist die Ursache dafür. Ich muss mich auch sehr entschuldigen wegen einiger Versehen, die vorgefallen sind. Es scheint, dass einige der Herren Teilnehmer zu sehr auf die früher erlangte Übung bauten und die Sache diesmal leichter nahmen, als sie zu nehmen ist. Hoffentlich kann dies in Zukunft vermieden werden.

Unter den neu hinzugekommenen Beobachtern habe ich Ew. Hochwohlgeboren die Studierenden \textsc{Mielach} und \textsc{Recht}, die sich bis zum nächsten Termin wohl noch besser einüben werden, sodann Herrn \textsc{Pohrt} zu nennen, welcher Letztere bei \textsc{Struve} in Dorpat Gehilfe an der Sternwarte war und nun hier ist, um sich in der prakt[ischen] Mechanik bei \textsc{Ertel} auszubilden. Dieser junge Mann scheint mir sehr fähig und mit den nötigen Eigenschaften eines Beobachters begabt. Deshalb habe ich ihm auch die Beobachtung der beiden Nebentermine anvertraut, und die Übereinstimmung der Beob[achtungen] untereinander scheint meine Wahl zu rechtfertigen. Ich habe beim Haupttermin die Uhr nahezu nach Göttinger Zeit gestellt, um einen etwaigen Versuch der Längendifferenzbestimmung aus beiden Beobachtungsreihen zu erleichtern. Auffallend scheint mir die Abweichung der hiesigen Kurve von der Göttinger zwischen \(0^{\mathrm{h}}\) und 2 Uhr. Wenn die übrigen Beobachtungsreihen hierüber keinen Aufschluss geben, so ist der Grund vielleicht bei uns zu suchen, da sich sehr nahe bei der Akademie eine bedeutende Eisenhandlung befindet, die besonders samstags ihre Speditionsgeschäfte abwickelt.

Einen galvanischen Telegrafen habe ich hier jetzt im Kleinen zustande gebracht, und er dient wenigstens zur Erläuterung der Sache, für die sich bereits hohe Herrschaften interessiert haben, sodass ich hoffe, meinen Plan wenigstens vorläufig zwischen hier und Augsburg mit dem Entstehen der neuen Eisenbahn auszuführen. Bei dieser Gelegenheit habe ich die Erfahrung gemacht, dass man den Magnetstab durch geeignete Anwendung des Kommutators \textls[120]{ungemein rasch} und beinahe ebenso gut wie mit dem 2\,ten Magnetstab beruhigen kann. In 5 bis 6 Sekunden bringe ich den Stab zum Stehen oder wenigstens zu Schwingungen, die nur einige Millimeter betragen. Ich lasse gegenwärtig in der Werkstatt des physikalischen Kabinetts (die ich allerhöchster Gnade verdanke) einen neuen Induktor ausführen, der durch \textls[120]{Rotation} zwischen Magnetstäben, wie ich erwarte, bedeutende galvanische
\clearpage\SourceLeaf{135}\HistoricalHead{126}{L}{VARIA.}
\noindent Ströme hervorbringen wird. Der Multiplikator ist um einen ringförmigen hohlen Körper gewickelt, dessen äußere und innere zylindrische Fläche an den feststehenden Magnetstäben vorbeigeht und so den Strom erregt, etwa wie die Figur zeigt:

\begin{center}

\end{center}

Die Achse des Multiplikators ist durchbrochen und zur Aufnahme der \textls[120]{Enden} bestimmt, die als drehende Achse in Quecksilbergefäße geleitet werden. Statt der 2 Magnetstäbe \textit{aa} kann ein ganzer Kranz von Stäben angebracht werden; ebenso statt der Stäbe \textit{bb}; auch kann eine 2te Multiplikatorrolle auf der Achse befestigt werden, die im entgegengesetzten Sinn umwickelt ist und also durch Drehung an den südlichen Polen der Stäbe einen Strom \textls[120]{derselben Richtung im Draht} hervorbringt. Jede Rolle kann leicht 50\,000 Windungen erhalten und dann noch in der Sekunde etwa 20 Umdrehungen machen. Wenn also das magnetische Magazin groß ist, muss die Wirkung exorbitant werden. ---

Das Fernrohr mit veränderlichen Abständen der Objektivlinsen, von dem ich Ew. Hochwohlgeboren das letzte Mal sprach, ist gegenwärtig ausgeführt. Bei 28 Zoll Länge verträgt es 37 Linien Öffnung --- selbst bei 150 mal[iger] Vergr[ößerung] --- vollkommen gut. Das Bild ist besonders in der Nähe der Achse so vollkommen scharf und achromatisch, dass es einen Vergleich mit einem vorzüglichen \textsc{Fraunhofer} von 42 Zoll Brennweite rühmlich besteht. Doch ist das Gesichtsfeld kleiner als bei \textsc{Fraunhofer}. Die Farbenzerstreuung außerhalb der Achse ist durch das Okular behoben.

Entschuldigen Ew. Hochwohlgeboren, dass ich Ihre kostbare Zeit so
\clearpage\SourceLeaf{136}\HistoricalHead{127}{R}{GAUSS AN STEINHEIL.}
\noindent lange in Anspruch genommen habe. Mit der Versicherung der unbegrenztesten Hochachtung

\hspace*{\fill}Ew. Hochwohlgeboren\hspace*{8em}\par
\hfill ergebenst gehorsamster\hspace*{1em}\par
\hfill\textsc{Steinheil}.\SourceUncertain{]}{\}}\hspace*{4em}\par

\bigskip
\begin{center}[4.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Steinheil}.\end{center}
Ich kann unseren \textsc{Weber} nicht nach München reisen lassen, ohne ihm einige Zeilen an Sie, mein hochgeschätzter Freund, mitzugeben. Zuallererst meinen verbindlichsten Dank für Ihr letztes freundliches Schreiben und für die Mitteilung der Münchner Beobachtungen vom Januartermin, deren Ausbeute alles übertrifft, was früher vorgekommen ist. Wie herrlich die Beobachtungen von sieben Orten, Haag, Göttingen, Marburg, Leipzig, München, Mailand und Catania harmonieren, wird Ihnen \textsc{Weber} ausführlicher sagen. Einmal (30. Jan. nachm. \(1^{\mathrm{h}}\)) gibt es in München ein zwar nicht sehr beträchtliches, aber doch hinlänglich ausgeprägtes Absinken, das sich an den anderen Orten nicht findet, und man möchte wirklich, Ihrer Vermutung gemäß, geneigt sein, darin den Einfluss der Wegschaffung einer bedeutenden Eisenmasse aus der Nachbarschaft des Beobachtungslokals zu erkennen.

Mit großem Interesse habe ich von der sinnreichen, von Ihnen angegebenen Vorrichtung gelesen, die Induktion durch eine schnelle Rotationsbewegung kräftig hervortreten zu lassen, und ich erwarte das Resultat der Versuche mit desto größerem Verlangen, weil es zu einer Prüfung der Richtigkeit meiner Theorie dienen kann. Ist nämlich meine Theorie richtig, so müssen (sofern Sie nicht noch eine wesentliche Abänderung anbringen) die in den den Magnetpolen nächsten Drähten hervorgebrachten galvanischen Strömungen durch die in den gleichzeitig auf der anderen Seite liegenden Drähten hervorgebrachten entgegengesetzten Strömungen \textls[120]{vollkommen} kompensiert oder aufgehoben werden, also schlechterdings \textls[120]{gar keine Wirkungen erfolgen}[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Am Rand steht die Bemerkung:] Verzeihung für die ungeschickte Einschachtelungskonstruktion, in Eile.}\endgroup]. Jedenfalls hat die Idee etwas sehr Bestechendes. Sollte sie sich aber als noch mehr als bestechend erweisen, d. h. sollte wirklich eine erhebliche Wirkung erfolgen, so würde mir dies
\clearpage\SourceLeaf{137}\HistoricalHead{128}{L}{VARIA.}
\noindent höchst wichtig sein, und ich bitte dann, mich baldmöglichst von einem solchen Erfolg zu benachrichtigen, besonders womöglich mit allen quantitativen Verhältnissen erläutert. Meine Theorie ist mir allerdings wert, aber unendlich viel mehr: die \textls[120]{Wahrheit}.

Ganz besonders gespannt bin ich aber auf die Ergebnisse Ihrer höchst interessanten Versuche mit einer abgeänderten Einrichtung der achromatischen Fernrohre, und ich hoffe, dass unser \textsc{Weber} mir bei seiner Rückkehr recht viel davon berichten wird.

Da Sie, wie ich von Hrn. Doktor \textsc{Goldschmidt} erfahre, so freundlich sind, auch auf meine unbedeutenden Drucksachen Wert zu legen, so bitte ich Sie, das 1808 gedruckte und nicht in den Buchhandel gelangte Programm[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textit{Methodum peculiarem elevationem poli determinandi explicat simulque praelectiones suas proximo semestri habendas indicat} D. \textsc{Carolus Fridericus Gauss}. Gottingae, MDCCCVIII, Werke VI, S. 37—49.]}\endgroup], dessen Inhalt freilich höchst unbedeutend ist, in dem aus jenem Anlass noch herausgesuchten Exemplar freundlichst anzunehmen.

\noindent\hspace*{\parindent}Mich Ihrem freundschaftlichen Andenken\par
\noindent\hspace*{\parindent}Göttingen, d. 16. März 1836.\hfill bestens empfehlend\hspace*{1.5em}\par
\noindent\hfill\textsc{Gauss}.\hspace*{5em}\par

\bigskip
\begin{center}[5.]\end{center}
\begin{center}\textsc{Steinheil} an \textsc{Gauss}.\end{center}
\begin{flushright}\SourceUncertain{\{}{[}München, den 5. April 1836.\hspace*{1.5em}\end{flushright}
\noindent\hspace*{8em}Hochwohlgeborener Herr!\par
\noindent\hspace*{8em}Hochverehrtester Herr Hofrat!\par
Empfangen Ew. Hochwohlgeboren vor allem meinen innigsten Dank für Ihr gütiges Schreiben, das mir Freund \textsc{Weber} bei seiner Ankunft überbrachte, sowie für das schöne und seltene Geschenk, mit dem Ew. Hochwohlgeboren mich erfreut haben. Dass die Induktion ohne Kommutation \textls[120]{nicht} gehen würde, hat die Theorie vollkommen richtig vorausgesagt. Ich erhielt \textls[120]{keine Spur} von galvanischem Strom, selbst dann nicht, wenn bei 50 Umdrehungen in einer Sekunde der Induktor in entgegengesetzten Richtungen während mehrerer Minuten auf das Galvanometer wirkte. Wenn also die Theorie von Ew. Hochwohlgeboren noch einer weiteren Bestätigung bedurft hätte, so wäre sie aus diesem Versuch auf glänzende Weise hervorgegangen. Jedenfalls aber
\clearpage\SourceLeaf{138}\HistoricalHead{129}{R}{STEINHEIL AN GAUSS.}\HistoricalFoot{XII.}{17}
\noindent habe ich um Entschuldigung zu bitten, dass ich Ew. Hochwohlgeboren einen so unreifen und falsch durchdachten Gegenstand vorgelegt habe. Die März-Termine, die ich die Ehre habe, Ew. Hochwohlgeboren beiliegend in Abschrift zu übersenden, sind weniger interessant ausgefallen als die vorhergehenden. In der Tat bietet der Anblick der 7 gleichzeitig beobachteten Kurven, die auch bis in die kleinsten Details große Ähnlichkeit und Analogie besitzen, ein höchst anziehendes und überraschendes Resultat. Gewiss tritt durch dieses Beispiel das Bedürfnis noch klarer hervor, diesen ganzen Reichtum von Ergebnissen in \textls[120]{einer} Zeitschrift an die Öffentlichkeit zu bringen, und ich habe daher mit ganz besonderem Interesse den schönen Vorschlag, für messende Physik eine eigene Zeitschrift zu gründen, mit Freund \textsc{Weber} besprochen und in Erwägung gezogen. Es braucht wohl kaum erwähnt zu werden, wie sehr ehrenvoll es für uns Süddeutsche wäre, wenn sich ein solches literarisches Band mit dem gelehrten Norden knüpfen würde. Auch haben wir vom Vorstand der hiesigen Akademie nicht nur die Bekundung des größten Interesses vernommen, sondern auch die Zusicherung materieller Unterstützung erhalten, falls sie nötig werden sollte. Glauben Ew. Hochwohlgeboren wohl, dass der Titel »Beiträge zur messenden Physik, herausgegeben von Mitgliedern der Kgl. Hannöverschen und Kgl. Bayerschen Akademie der Wissenschaften« geeignet wäre? Dürften wir Ew. Hochwohlgeboren um Ihre gütige Ansicht hierüber bitten?

Die Absendung der Terminbeobachtungen hat sich um einige Tage verzögert, weil \textsc{Weber} noch eine absolute Intensitätsmessung und vorläufige Deklinationsbestimmung für München beifügen wollte. Beide sind in der Räumlichkeit angestellt, in der die Variationsbeobachtungen gemacht werden. Wir hoffen, später mit dem größeren Appar[at]e zuverlässigere Resultate zu erlangen.

Die Abänderung in der Form der Terminbeobachtungen --- dass nämlich nur die Mittel angeführt sind --- und dann, dass sie für die Nebentermine von Minute zu Minute bestimmt wurden, hat Freund \textsc{Weber} veranlasst, und daher toute auch die Verantwortung übernommen.

\indent Mit der Versicherung der unbegrenztesten Hochachtung\par
\noindent\hspace*{.45\textwidth}Ew. Hochwohlgeboren\par
\begin{flushright}ergebenst gehorsamster\\[2pt]
\textsc{Steinheil}.\}\end{flushright}
\clearpage\SourceLeaf{139}\HistoricalHead{130}{L}{VERSCHIEDENES.}

\bigskip
\begin{center}[6.]\end{center}
\begin{center}\textsc{Steinheil} an \textsc{Gauss}.\end{center}
\noindent\hspace*{11em}\{Hochwohlgeborener Herr!\\
\hspace*{12em}Hochverehrtester Herr Hofrat!

Gestern haben wir mit dem Verlegen der Drähte des galvanischen Telegrafen nach Bogenhausen begonnen. Wir können durch die ganze Stadt, d. h. etwa 6000 Fuß lang, unterirdische Wasserkanäle benutzen und werden von da aus die Drähte durchgehend unter die Erde legen. Ich habe Eisendraht gewählt, ihn ausglühen und mit Leinöl abbrennen lassen, wodurch er einen Überzug bekommt, der ihn wenigstens einige Jahre vor Oxidation schützen wird. Da der ganze Versuch einem größeren Unternehmen dieser Art bloß als lehrreiches Beispiel vorangehen soll, so scheint die hierdurch erreichte Verminderung der Ausgaben zweckdienlich.

Bei dieser Gelegenheit hat sich eine Erscheinung gezeigt, die mir so überraschend war, dass ich glaube, sie Ew. Hochwohlgeboren gleich zu Beginn mitteilen zu müssen, und die der eigentliche Anlass dieses Schreibens ist.

Ich ließ die Arbeiter vor dem Weggehen die Kette schließen, um durch Induktionsstöße zu erkennen, ob alle Verbindungen ordnungsgemäß ausgeführt sind und wie groß der Kraftverlust sei. Da bemerkte ich, dass die Skala des Galvanometers im Mittel um 10 Skalenteile anders steht, wenn die Kette in, als wenn sie außer der Verbindung war. Beim Vertauschen der Multiplikatordrähte erhielt auch diese Abweichung das entgegengesetzte Vorzeichen. Als ich der Ursache dieses galvanischen Stromes nachforschte, der notwendig aus dem neu gelegten Teil der Kette kommen musste, fiel mir die Nähe eines Blitzableiterdrahtes zu den Drähten der Kette auf.

Der Abstand betrug für den einen Draht nur etwa 4 Zoll. Um zu untersuchen, ob die bemerkte Ablenkung von dieser Nachbarschaft herrühre, verband ich beide Drähte metallisch. Im selben Augenblick erhielt das Galvanometer eine so rasche Ablenkung, dass die Zahlen nicht mehr erkannt wurden und die Skala nicht mehr ins Gesichtsfeld zurückkehrte. Ich untersuchte den Blitzableiter (aus vielfach gewundenem Messingdraht) in Bezug auf
\clearpage\SourceLeaf{140}\HistoricalHead{131}{R}{STEINHEIL AN GAUSS.}\HistoricalFoot{}{17*}
\noindent Elektrizität mittels des sehr empfindlichen \textsc{Bohnenberger}schen Elektroskops. Allein es zeigte sich auch bei Anwendung des Kondensators kaum die leiseste Spur von Elektrizität. Solches wäre zu erwarten gewesen, da sich im Osten Gewitterwolken zeigten. Beim Wechseln der Kette verschwand die Skala im entgegengesetzten Sinne. Ich vermutete thermomagnetische Wirkungen; aber auch diese bestätigten sich bis \textls[120]{jetzt} nicht.

Dieselben Erscheinungen zeigten sich auch heute Morgen, nachdem die Kette von den Arbeitern zur Weiterführung \textls[120]{geöffnet} worden war. Um die Ablenkung messbar zu machen, sah ich mich genötigt, dem Galvanometer einen Magneten so nahe zu bringen, dass die Schwingungszeit der Nadel des Galvanometers, die früher \(32''\) betrug, nun auf \(14''\) herunterging. Dabei betrug die Ablenkung für den Polwechsel des Multiplikators etwa 800 Skalenteile. Der Draht, der aus der Erde kommt, entspricht dem der Zinkplatte, der Draht vom Blitzableiter dem der Kupferplatte einer galvanischen Batterie. Der Blitzableiterdraht, mit dem die Verbindung hergestellt ist, ist einer von sechs, die vom Blitzableiter selbst zur Erde führen; sobald der Draht, der zur Erde führt, gelöst und ebenfalls mit dem Blitzableiter verbunden wird, hört die Ablenkung auf.

Den ganzen Tag über habe ich die Erscheinungen beobachtet und ganz ähnliche momentane Störungen wahrgenommen wie bei den Terminbeobachtungen. Nur waren die Ablenkungen weit größer (ungeachtet des vorgelegten Magneten), ja manche fast momentane Stöße von 30 Skalenteilen und darüber.

Woher rührt diese, wie es scheint, konstante Quelle so starker galvanischer Ströme bei nicht geschlossener Kette? Mir ist keine Beobachtung dieser Art bekannt, und ich wünschte mir sehr, recht bald von Ew. Hochwohlgeboren Belehrung über diese die Aufmerksamkeit besonders reizende Erscheinung. Noch dürfte angeführt werden, was diesen Strom als galvanisch kennzeichnet: dass er durch eine Wasserschicht von weniger als \({}^{1}\!/_{100}\) Linie Dicke fast gänzlich unterbrochen wurde.

Ich werde dieses Phänomen natürlich weiter modif[iz]ieren und alles numerisch zu bestimmen suchen. Auf das Urteil von Ew. Hochwohlgeboren hierüber bin ich äußerst gespannt.

Entschuldigen Ew. Hochwohlgeboren, dass ich, um Zeit für diese Beob-
\clearpage\SourceLeaf{141}\HistoricalHead{132}{L}{VERSCHIEDENES.}
\noindent achtungen zu gewinnen, heute dieselbe Hand wie bei den Helligkeitsmessungen für diese Mitteilung benutze.

Mit der Versicherung der unbegrenztesten Hochachtung verbleibe ich

\noindent\hspace*{.45\linewidth}Ew. Hochwohlgeboren

\noindent\hfill gehorsamst ergebener

\noindent\hspace*{\parindent}München, den 18. Juni 1836.\hfill\textsc{Steinheil}.\}

\bigskip\Needspace{13\baselineskip}
\begin{center}[7.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Steinheil}.\end{center}
Für die freundliche Mitteilung Ihrer interessanten Beobachtung betreffend die Wirkung des mit Ihrem Multiplikator in Verbindung gebrachten Blitzableiters habe ich Ihnen, mein hochgeschätzter Freund, noch meinen verbindlichsten Dank abzustatten. Es wäre schon früher geschehen\SourceUncertain{.}{,} ohne die Hoffnung, Ihnen den Erfolg von ähnlichen, längst beabsichtigten Versuchen über die atmosphärische Elektrizität mitteilen zu können, deren Durchführung jedoch bisher immer noch durch mancherlei andere Geschäfte verhindert wurde. Vielleicht kann jedoch in Kürze etwas dieser Art vorgenommen werden. Einstweilen wäre es mir sehr interessant, teils über den weiteren Erfolg Ihrer Versuche, teils über verschiedene damit zusammenhängende Umstände Näheres zu erfahren, z. B. von wie vielen Spitzen die Luftelektrizität in die Ableitung geführt wird, wie hoch über der Erde, ob das Dach selbst mit Metall gedeckt ist, ob \textls[120]{mehrere} Ableitungen an verschiedenen Stellen in die Erde geführt sind u. dgl.[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vgl. den weiter unten folgenden \textbf{\textit{Anhang}} [a.] S. 136.]}\endgroup].

Unser Haupttermin ist vollständig wahrgenommen worden. Am Sonnabend war der Verlauf fast ganz regelmäßig, aber nach Mitternacht traten stärkere Anomalien ein u[nd] am Sonntagvormittag wurden recht schroffe beobachtet, besonders ein schnelles Steigen von \(21^{\mathrm{h}}\,20'\) bis \(21^{\mathrm{h}}\,35'\) und ein noch stärkeres Fallen von da bis \(21^{\mathrm{h}}\,45'\), die sich vielleicht sogar zu genäherten Längenbestimmungen qualifizieren werden. Sehr verlangt es mich diesmal nach den Upsaler Beob[achtungen], wo vermutlich das erste Mal der Haupttermin beobachtet worden sein wird. Die Nebentermine zum Mai hatte \textsc{Svanberg} (wie \textsc{Schumacher} mir schrieb) schon beobachtet, aber vermutlich, weil darin gar nichts Besonderes vorge-
\clearpage\SourceLeaf{142}\HistoricalHead{133}{R}{GAUSS AN STEINHEIL.}
\noindent kommen war, die Einsendung nicht für der Mühe wert gehalten. Vielleicht haben Sie die Anzeige und Aufforderung des H[errn] v. \textsc{Humboldt} in der Preussischen Staatszeitung No. 209 gelesen, nämlich dass ein Franzose (dessen Namen ich vergessen habe) in Reikiavik auf Island die magnetische Variation 8 Tage lang von 15 Min[uten] zu 15 Minuten mit einem \textsc{Gambey}schen Instrument beobachten wolle, vom 10.~August---18.~August, u[nd] dass H[err] v. \textsc{H[umboldt]} die Besitzer magnetischer Apparate an anderen Orten auffordert, dabei ein paar Tage mitzuwirken. Schwerlich wird irgendjemand sich entschließen, während dieser ganzen Zeit auf die gleiche Weise wie jener Franzose zu beobachten. Und wenn dagegen einige aus unserem Verein nur zeitweise und ohne weitere Verabredung Aufzeichnungen machen wollten, so würde dies, scheint mir, ziemlich ohne jeden Nutzen sein. Durch ein verabredetes Zusammenwirken mehrerer Mitglieder unseres Vereins könnte dagegen allerdings etwas Nützliches erreicht werden, namentlich die Notwendigkeit enger Beobachtungszeiten (die freilich \textls[120]{für uns} längst erwiesen ist) auch dem Unkundigen noch einleuchtender zu machen.

Wir haben daher hier beschlossen, noch einen Haupttermin extra abzuhalten, und zwar im Übrigen genau in derselben Art, wie wir es sonst tun (von \(5'\) zu \(5'\)), und während 24 Stunden. Da hier bloß Angehörige der Universität beobachten, die sich an den anderen Wochentagen schwerer zusammenbringen lassen, so bleiben wir auch hierin bei unserer gewohnten Einrichtung, am Sonnabendmittag anzufangen, zumal da auch in Leipzig (wo gerade jene Einrichtung zuerst gewünscht worden war) u[nd] München, wahrscheinlich auch an anderen Orten, diese Tage die leichteste Ausführung gestatten werden. Nach diesen Prämissen bliebe also gar keine weitere Wahl. Der Tag müsste gerade zwei Wochen nach unserem eben beendeten Haupttermin fallen, nämlich von \Saturn{}, dem 13.~August, bis \Sun{}, dem 14.~August.

Ich lade Sie, mein wertester Freund, nun ein, auch in München die Beob[achtungen] einzuleiten, und bitte nur, in dem unwahrscheinlichen Fall, dass es \textls[120]{nicht angeht}, dort teilzunehmen, uns bald Nachricht zu geben. Wir werden dieselbe Aufforderung und Bitte nach Leipzig gelangen lassen und, falls wir auch nur von einem Ort guter korrespondierender Beob[achtungen] gewiss sind, die Beobachtungen unfehlbar machen. Hoffentlich wird es aber an beiden geschehen, ja vermutlich sogar an mehreren; wenigstens wird \textsc{Weber} auch nach Haag
\clearpage\SourceLeaf{143}\HistoricalHead{134}{L}{VARIA.}
\noindent u[nd] Upsala die Aufforderung gelangen lassen. In Marburg wird wohl nicht beobachtet werden können, da Prof. \textsc{Gerling} diesen Sommer von dort abwesend ist. Ob diesem Extra-Haupttermin auch noch \PlanetMars{} u[nd] \PlanetMercury{} am 16. und 17. August abends Nebentermine beigefügt werden, habe ich vergessen, mit \textsc{Weber} zu besprechen, und will diesen Brief nicht gern einen Posttag aufhalten. Ich vermute, dass \textsc{Goldschmidt} es gern tun wird, und Sie mögen es also damit nach Gefallen halten. Von der einen Seite sind, meine ich, 24 Stunden ausreichend, das Beabsichtigte ins gehörige Licht zu setzen, von der anderen ist am Ende auch zwei oder 4 Stunden Arbeit kein so großes Objekt, dass man so etwas nicht allenfalls auch aufs Ungewisse wagen könnte. Vielleicht ist es am zweckmäßigsten, die Nebentermine noch nachzunehmen, in dem Fall, dass unglücklicherweise 13.—\SourceUncertain{14}{11}. Aug. gar keine erheblichen Anomalien vorgekommen sein sollten, im entgegengesetzten Fall es aber dabei bewenden zu lassen[\begingroup\GaussNewcommand{\thefootnote}{\SourceUncertain{*)}{*}}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vgl. den Anhang [d.] und [e.], S. 137, 138.]}\endgroup].

Für das mir durch Freund \textsc{Weber} übergebene Exemplar Ihrer schönen photometrischen Preisschrift[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{C. A. \textsc{Steinheil}, \textit{Elemente der Helligkeitsmessungen am Sternenhimmel}, Abhandlungen der mathem.-physikal. Classe der kön. bayr. Academie der Wissenschaften, Bd. 2, 1837, S. 1—140; vgl. auch \textsc{Gauss} Werke XI, 1, S. 168—170.]}\endgroup] habe ich Ihnen noch meinen verbindlichsten Dank nachzuholen.

Dass in \textsc{Humboldts} Brief an den Herzog v. \textsc{Sussex} unsere Termine ganz unrichtig angegeben sind, ein Irrtum, der auch in \textsc{Brewsters} Übersetzung jenes Briefes übergegangen ist, brauche ich Ihnen nicht zu sagen. Zu \textsc{Schumachers} Astronomischen Nachrichten habe ich, obwohl für alle Teilnehmer überflüssig)\SourceUncertain{,}{.} ein paar Worte zur Berichtigung beigetragen[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{Vgl. den Anhang [b.] und [c.], S. 136, 137.]}\endgroup].

Stets mit bekannter freundschaftlicher Gesinnung

\noindent\hspace*{\parindent}Göttingen, den 1. August 1836.\hfill\begin{tabular}[b]{c}Ihr ergebenster\\ C. F. \textsc{Gauss}.\end{tabular}\hspace*{1.5em}

\medskip
Den Extrakt der hiesigen Terminbeob[achtungen] werden Sie demnächst erhalten.

Darf ich um gütige Zustellung der Einlage bitten?
\clearpage\SourceLeaf{144}\HistoricalHead{135}{R}{GAUSS AN STEINHEIL.}
\begin{center}[8.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Steinheil}.\end{center}
Für die gütige Mitteilung der Münchner Beobachtungen vom letzten magnetischen Termin statte ich Ihnen, mein hochgeschätztester Freund, den verbindlichsten Dank ab. Von Neuem bestätigt sich die schöne Übereinstimmung auch der Intensitätsbewegungen zwischen Göttingen\SourceUncertain{,}{.} München und Leipzig, und starke Bewegungen sind in diesem Termin nirgends vorgekommen. --- Dagegen scheinen die von \textsc{Weber} in London angeordneten (ohne seine Teilnahme aber --- \textls[120]{nach} seiner Abreise --- ausgeführten) Intensitätsbeobachtungen gänzlich missraten zu sein.

Von Ihrer schönen Entdeckung, das starke galvanische Leitungsvermögen der Erde betreffend, hatte ich schon durch die Zeitungen etwas erfahren und daraufhin selbst einen Versuch im Kleinen gemacht --- soweit in dem Augenblick mein Drahtvorrat reichte ---, d.~i. auf etwa 500 Fuß Entfernung, mit gleichem Erfolg wie Sie. Die Sache steht mit der Theorie völlig im Einklang, und man braucht dem Erdreich nur ein kleineres Leitungsvermögen beizulegen, als Wasser hat, um die Erscheinung zu erklären, obwohl Letzteres schon mehrere hunderttausendmal kleiner ist als das Leitungsvermögen der Metalle. Gleichermaßen ist es der Theorie gemäß, dass, wenn von dem in der Erde zwischen \(A\) und \(B\) gehenden Strom durch zwei andere \(ab\) etwas abgefangen wird, und zwar so,

\medskip
\noindent\begin{minipage}[c]{.40\textwidth}
\begin{tikzpicture}[x=1cm,y=1cm]
\draw[thick] (0,0.6) -- (0,2) -- (4.6,2) -- (4.6,0.5);
\draw[thick] (0.55,1.0) -- (0.55,1.75);
\draw[thick] (0.85,1.0) -- (0.85,1.75);
\draw[thick,dashed] (0,2.05) .. controls (0.3,2.9) and (0.8,3.0) .. (1.4,3.0) -- (3.6,3.0) .. controls (4.1,3.0) and (4.5,2.6) .. (4.6,2.05);
\draw[densely dotted] (0.55,2.05) .. controls (0.6,2.35) and (0.8,2.35) .. (0.85,2.05);
\node[font=\sffamily] at (0.55,0.75) {a};
\node[font=\sffamily] at (0.85,0.75) {b};
\node[font=\sffamily] at (0,0.3) {A};
\node[font=\sffamily] at (4.6,0.2) {B};
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[c]{.58\textwidth}
\begin{tabular}{@{}r@{\ }l@{\ }p{.66\linewidth}@{}}
dass & 1) & \(AB\) eine sehr große Entfernung\\
 & 2) & \(ab\) eine gegebene kleine\\
 & 3) & \(ab\) viel näher bei \(A\) als bei \(B\) eingesetzt werde\\
 & 4) & und so, dass \(AabB\) nahezu in einer Richtung (oder wenigstens \(Aab\))
\end{tabular}
\end{minipage}
\medskip

\noindent der partielle Strom, unter sonst gleichen Umständen, dem Quadrat der Entfernung des \(ab\) von \(A\) umgekehrt proportional sein muss. Doch kann man, scheint mir, bei diesen Versuchen schon wegen der Ungleichheit des Terrains in Bezug auf Feuchtigkeit nicht viel Übereinstimmung erwarten, und die Übereinstimmung würde ohne Zweifel viel größer werden, wenn \(Aab\) etwa in einem See, nicht \textls[120]{gar} zu nahe am Ufer, eingesetzt würde.
\clearpage\SourceLeaf{145}\HistoricalHead{136}{L}{VARIA.}
Übrigens haben meine kleinen Versuche noch etwas anderes gelehrt, was mir sehr interessant scheint, nämlich dass, wenn Platten aus \textls[120]{ungleichem} Metall an den beiden Enden eingesetzt werden, ein kräftiger hydrogalvanischer Strom entsteht. Es ist doch überraschend, dass an die Stelle eines \textonehalf\ Linie dicken, mit gesäuertem Wasser getränktem Tuchlappens eine 500 Fuß dicke Erdschicht treten kann, mit, wenn auch nicht gleich großem, so doch ganz ähnlichem Erfolg. Ich zweifle nicht, dass Sie bei Ihren viel größeren Entfernungen ebenfalls das Gleiche finden werden. Da Freund \textsc{Weber} soeben wieder zurückgekommen ist, so hoffe ich, dass auch wir die Versuche hier bald in etwas größerem Maßstab und mit lehrreichen Abänderungen werden machen können.

\noindent\hfill Stets mit aufrichtiger Hochschätzung\hspace*{1em}\par
\noindent\hspace*{4em}Göttingen, den 28. August 1838.\hfill und Freundschaft\hspace*{5em}\par
\noindent\hfill C. F. \textsc{Gauss}.\hspace*{7em}\par

\bigskip\bigskip
\begin{center}\textls[200]{Anhang zu} [7.]\end{center}
\begin{center}\rule{.75\linewidth}{.4pt}\\[-1pt]
{\footnotesize Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher}, III, Altona 1861, S. 73, 106.}\\[-4pt]
\rule{.6\linewidth}{.4pt}\end{center}
\begin{center}[a.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}\SourceUncertain{,}{.} Göttingen, den 24. Juni 1836.\end{center}
\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\ .\ .\ . \textsc{Steinheil} führt jetzt (als Probeversuch für eine künftig weiter auszudehnende magnetische Telegrafie) eine Drahtleitung von München nach Bogenhausen, bei welcher Gelegenheit er schon eine interessante Bemerkung gemacht hat --- meiner Vermutung nach in der atmosphärischen Elektrizität begründet, die sich also an Magnetom\SourceUncertain{ê}{e}tern außerordentlich stark sichtbar machen lässt.\ .\ .\ .\ .\ .\ .\ .

\bigskip
\begin{center}[b.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}, Göttingen, den 31. Juli 1836.\end{center}
\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ . Dabei fällt mir noch eine der Unrichtigkeiten des \textsc{Humboldt}schen Aufsatzes ein, die ich freilich schon damals bemerkte, deren Berichtigung ich aber nicht der Mühe wert hielt, weil ich glaubte, dass jeder der
\clearpage\SourceLeaf{146}\HistoricalHead{137}{R}{GAUSS AN SCHUMACHER.}\HistoricalFoot{XII.}{18}
\noindent Teilnehmer sie sogleich von selbst erkennen würde. Da der Irrtum jedoch jetzt weiter verbreitet wird, überlasse ich es Ihnen, ob Sie, gleichviel ob in Ihrem oder in meinem Namen, die auf der anderen Seite stehende Berichtigung abdrucken lassen wollen, in dieser oder in irgendeiner anderen Fassung, was ich ganz Ihnen selbst überlasse. . . . . . .

P.\,S. Da ich \textsc{Brewsters} Journal nicht im Haus habe und vor Absendung des Briefes nicht nachsehen kann, bemerke ich, dass ich nicht ganz sicher bin, ob der eigentliche Titel \textit{Philosophical Journal} oder \textit{Philosophical magazine} lautet. Sie werden dies gegebenenfalls leicht verbessern können. Es ist eines der allerneuesten Hefte, ich glaube etwa Nr. 50 oder 51 oder 52.

\bigskip\Needspace{8\baselineskip}
\begin{center}[c.]\end{center}
\begin{center}\large\textls[120]{Berichtigung.}\end{center}
\begin{center}\small\rule{.7\textwidth}{.2pt}\\[2pt]Astronomische Nachrichten, XIV. Band, Altona 1837, Nr. 316, Spalte 53, 54.\\[-2pt]\rule{.7\textwidth}{.2pt}\end{center}
Infolge der seit November 1834 getroffenen Verabredung fallen die Termine für die gemeinschaftlichen Beobachtungen der magnetischen Variation immer auf den letzten Sonnabend (von Mittag Göttinger M. Z. bis zum folgenden Mittag) in jedem \textls[120]{ungeraden Monat} des Jahres, wie auch in den A[stronomischen] N[achrichten] Nr. 276 angezeigt ist. Unter ungeraden Monaten sind aber der erste, dritte, fünfte, siebte, neunte und elfte zu verstehen, und \textls[120]{nicht} wie in dem Aufsatz von Herrn \textsc{von Humboldt} (A.\,N. Nr. 306) die Monate, die eine ungerade Anzahl von Tagen enthalten. Diese Berichtigung ist vielleicht nicht überflüssig, da das Missverständnis des Herrn \textsc{von Humboldt} auch in die englische Übersetzung übergegangen ist, die im Philosophical Magazine, Juli 1836, von jenem Aufsatz gegeben ist.

\hfill\textsc{Gauss}.\hspace*{2em}

\bigskip
\begin{center}\small\rule{.75\textwidth}{.4pt}\\[2pt][Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher}, III, Altona 1861, S. 407, 112.]\\[-2pt]\rule{.75\textwidth}{.4pt}\end{center}
\Needspace{6\baselineskip}
\begin{center}[d.]\end{center}
\begin{center}\textsc{Schumacher} an \textsc{Gauss}. Altona, den 5. August 1836.\end{center}
\{. . . . . . Unser König hat es mit Recht nicht gut aufgenommen, dass Herr v. \textsc{Humboldt} und die Franzosen, ohne vorher anzufragen, ein magnetisches
\clearpage\SourceLeaf{147}\HistoricalHead{138}{L}{VARIA.}
\noindent Observatorium auf Island etabliert haben. So viel er auch für die Wissenschaften tut, hätte dies doch wohl einer vorherigen Bitte bedurft, und eigentlich hätte man ihn ersuchen sollen, es selbst zu tun. . . . . .\SourceUncertain{\}}{]}

\bigskip\Needspace{13\baselineskip}
\begin{center}[e.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}, Göttingen, den 17. August 1836.\end{center}
\noindent\hspace*{\parindent}. . . . . . Auf \textsc{Humboldts} Bitte um Mitwirkung bei den isländischen Beob[achtungen] habe ich einen Extratermin veranstaltet, der von heute Mittag bis morgen Mittag abgehalten wird; es nehmen daran auch Auswärtige teil (vermutlich 5). Ich habe eben \(10'\) lang in der Sternwarte beobachtet, aber nur kleine Bewegungen gefunden. Hoffentlich gibt es abends u[nd] nachts mehr. . . . .

\bigskip\bigskip
\begin{center}\small BEMERKUNGEN.\end{center}
{\small Von dem vorstehend wiedergegebenen Briefwechsel zwischen \textsc{Gauss} und \textsc{Carl August v. Steinheil} (1832—1849 ord. Professor der Physik und Mathematik an der Universität München, später Ministerialrat im bayr. Handelsministerium, Begründer der optisch-astronomischen Werkstatt \textsc{C. A. Steinheil Söhne}) sind die Briefe 1., \SourceUncertain{3.,}{3..} 5., 6. \textsc{Steinheils} an \textsc{Gauss} nach den im \textsc{Gauss}archiv befindlichen Handschriften, die Briefe 2., 4., 7., 8. von \textsc{Gauss} an \textsc{Steinheil} nach (durch \textsc{Schering} beglaubigten) Abschriften abgedruckt worden; jedoch war der gegenwärtige Inhaber der Firma \textsc{Steinheil}, Professor Dr. \textsc{Rudolf Steinheil} in München, so gütig, den Abdruck der vier Briefe von \textsc{Gauss} mit den im Besitz der Firma befindlichen Originalhandschriften zu kollationieren.

Der Franzose, dessen Namen \textsc{Gauss} vergessen hatte (oben S. 133), war V. \textsc{Ch. Lottin}, Astronom der Korvette »la Recherche«, von dem es in der Nr. 209 der »Allgemeinen Preussischen Staatszeitung« ausdrücklich heißt, dass er die von \textsc{Gauss} erwähnten Versuche in Reikiavik gemacht habe.

\hfill\textsc{Schlesinger}.\par}

\bigskip\bigskip\bigskip\Needspace{8\baselineskip}
\clearpage\endgroup

%% ---- begin parts/varia_26_hansteen_147b_153.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{de-native-147b}{}\HistoricalHead{138}{L}{VARIA.}
\pdfbookmark[0]{26. Ein Brief von Gauss an Christopher Hansteen.}{de-div-varia_26_hansteen_147b_153-0}\hypertarget{de-div-varia_26_hansteen_147b_153-0}{}\zlabel{de-div-varia_26_hansteen_147b_153-0}\begin{center}\large\textbf{26.\quad Ein Brief von Gauss an Christopher Hansteen.}\end{center}
\begin{flushright}Göttingen, den 29. Mai 1832.\end{flushright}
\begin{center}Sehr geehrter Herr Professor.\end{center}
Ihr freundliches Schreiben vom 14. April hat mir viel Freude gemacht. Schon seit vielen Jahren habe ich an den Erscheinungen des Erdmagnetismus
\clearpage\SourceLeaf{148}\HistoricalHead{139}{R}{GAUSS AN CHRISTOPHER HANSTEEN.}\HistoricalFoot{}{18*}
\noindent ein lebhaftes Interesse genommen, doch seit dem vorigen Winter ist dieses Interesse durch mancherlei zufällige Umstände wieder besonders angeregt und vergrößert worden, wozu ich vor allem auch die freundliche Bereitwilligkeit rechne, mit der mir mein trefflicher Kollege \textsc{Weber} das Anstellen eigener Versuche erleichtert hat. Umso wertvoller ist es mir nun, mit Ihnen in Verbindung zu treten, dem dieser Zweig der Naturkunde so ungemein viel verdankt und der mit allen Tatsachen vertrauter ist als irgendein anderer.

Es scheint mir nicht, dass die \textsc{Oerstedt}sche Entdeckung und deren weitere Entwicklungen uns berechtigen, noch weniger zwingen, von der Voraussetzung abzugehen, dass die Erscheinungen des Erdmagnetismus zur Hauptursache Anziehungen und Abstoßungen haben, die von (sehr unregelmäßig verteilten) magnetisch polarisierten Molekülen des festen Erdkörpers ausgehen und deren Intensitäten in Bezug auf jedes Molekül dem Quadrat der Entfernung umgekehrt proportional sind. Meiner Meinung nach bestätigt sich dieses Gesetz überall auf das Schönste\SourceUncertain{,}{.} und in seiner Art ebenso gut wie das Gesetz der Gravitation in den astronomischen Phänomenen.

Wie unregelmäßig nun auch jene Moleküle verteilt sein mögen, so weist doch die Analyse gewisse Bedingungen oder Relationen nach, die zwischen den magnetischen Erscheinungen auf der Erdoberfläche stattfinden müssen, allein schon infolge der Voraussetzung, dass jene Phänomene nur die Gesamtwirkung von elementaren Anziehungen u[nd] Abstoßungen nach obigem Gesetz sind. Ich werde weiterhin eine der schönsten dieser Relationen anführen, die in den Tatsachen nachzuweisen von ungemein großem Interesse sein würde.

Meine Absicht geht nun dahin, die magnetischen Erscheinungen auf der Erdoberfläche bloß von jenem Gesichtspunkt aus auf- u[nd] sozusagen in eine einzige Formel zusammenzufassen, die freilich, um sich allen solchen Anomalien anzuschließen, die nicht bloß örtlich, d. h. auf eine kleine Fläche beschränkt sind, viele Glieder wird enthalten müssen, ungefähr so, wie die Mondtafeln aus einer großen Anzahl von Gleichungen bestehen. Eine Hypothese von zwei oder vier Polen, die ich nach dem Obigen nicht für angemessen halten kann\SourceUncertain{,}{.} wird also ausgeschlossen; aber das ganze Unternehmen wird auf streng geregelte Art durchzuführen sein, sobald nur die Tatsachen in einer dafür bequemen Form vorliegen. Dies muss aber, zu \textls[120]{diesem Zweck}, die Form der drei partiellen
\clearpage\SourceLeaf{149}\HistoricalHead{140}{L}{VARIA.}
\noindent Kräfte (gegen Nadir, Nord- u[nd] Westpunkt jedes Orts\SourceUncertain{)}{,} sein, wie ich bereits in meinem Brief an \textsc{Schumacher}[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vom 3. Mai 1832, im Auszug wiedergegeben Werke XI, 1. S. 73 ff., wo auch (bis S. 115) noch andere, aus derselben und späterer Zeit stammende Briefstellen über Erdmagnetismus zusammengestellt sind; man \SourceUncertain{vergleiche}{vergleiohe} auch die dort gegebenen Literaturnachweise.]}\endgroup] angegeben habe. Eine graphische Darstellung ist zwar an sich nicht notwendig, aber man wird doch schwerlich ohne eine solche \textls[120]{das} erhalten können, was nötig ist, um die Rechnung ausführbar zu machen. Um diese Rechnung zu führen, benötige ich nämlich jene drei Elemente für eine bedeutende Anzahl \textls[120]{regelmäßig} auf der Erde verteilter Punkte, und zwar so, dass sie sich in mehrere Systeme ordnen, z. B. 1) alle Punkte im Äquator in gleichen Intervallen, z. B. von \(30^0\) zu \(30^0\) Längendifferenz, 2) ähnliche Punkte für eine Anzahl anderer Parallelkreise, wenigstens von \(30^0\) zu \(30^0\), also \(30^0\), \(60^0\) nördl[ich] u[nd] südlich. Insofern \(60^0\) südlich bis jetzt wohl noch zu dürftig ausfallen wird, ist zu wünschen, dass diejenigen Parallelkreise, für die man die erforderlichen Zahlen ermittelt, etwas enger als \(30^0\) liegen. --- Freilich wird noch viel daran fehlen, für alle solchen Punkte die erforderlichen Daten zuverlässig anzugeben. Immerhin mag dabei aber \textls[120]{vorerst} einiges nach dem sonst erkennbaren Verlauf der Linien ergänzt werden. Übrigens bemerke ich, dass der Besitz der Daten für die auf diese Weise regelmäßig verteilten Punkte an sich nicht unumgänglich notwendig ist\SourceUncertain{,}{.} sondern dass es, \textls[120]{theoretisch} betrachtet, möglich ist, die Eliminationen aus einer großen Zahl beliebig liegender Punkte zu führen; doch die Arbeit würde dann 100-mal größer sein, und ich würde davon absehen. Man hat vorerst nur auf jene Art gleichsam die erste Annäherung zu machen; die spätere Ansfeilung wird sich lediglich auf die einzelnen, unmittelbar durch Beob[achtungen] bekannten Punkte stützen müssen.

Sehr zu wünschen wäre nun freilich, dass Sie selbst eine solche Darstellung, wenn nicht von allen 3 Kräften, so doch von einer einzigen vornähmen. Kann dies aber für jetzt nicht geschehen, so könnte ich vielleicht einen Versuch dazu auf anderem Weg machen lassen, wenn nur die zuverlässigen Grunddaten vorlägen. Dann können Sie sich also die Berechnung der 3 partiellen Kräfte ersparen, und ich hätte dann nur um Mitteilung der Grunddaten zu bitten. Dabei brauche ich kaum zu bemerken, dass es zu \textls[120]{diesem} Zweck wenig Wert hat, aus irgendeinem vergleichsweise kleinen Teil der
\clearpage\SourceLeaf{150}\HistoricalHead{141}{R}{GAUSS AN CHRISTOPHER HANSTEEN.}
\noindent Erdoberfläche \textls[120]{sehr} viele Angaben zu haben; für ganz Europa werden z. B. drei oder vier recht zuverlässige ausreichen.

Vielleicht spricht Sie noch mehr als jene drei graphischen Darstellungen eine vierte, auf einem anderen Prinzip beruhende an, die ich mir schon lange gewünscht habe und die mit einer oben angedeuteten Relation zusammenhängt, nämlich eine Darstellung einer Anzahl von Linien auf der Erdoberfläche, die in jedem Punkt den magnetischen Meridian senkrecht durchschneiden (also ein spezieller Fall von loxodromischen Linien, die sich auf den magnetischen Meridian beziehen). Es lässt sich nämlich a priori (unter der oben angeführten Voraussetzung, dass der Erdmagnetismus das Aggregat von unendlich vielen partiellen Wirkungen ist, die von Punkt zu Punkt gehen und deren Intensität nach ein und demselben Gesetz von der Entfernung abhängt, selbst wenn dies nicht das umgekehrte der Quadrate wäre) beweisen:

1) dass jede solche Linie \textls[120]{genau} in sich selbst zurückkehren muss,

2) dass in einer (streng genommen unendlich schmalen) Zone zwischen zwei solchen Linien die Intensität des horizontalen Magnetismus der Breite der Zone umgekehrt proportional ist, z. B. verhält sich die Intensität zwischen \(A\) u[nd] \(B\) (am genauesten, wenn die Breite der Zone \(AB\) nicht unbeträchtlich ist, in der Mitte) zu der zwischen \(C\) und \(D\) wie \(\frac{1}{AB}:\frac{1}{CD}\).

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm]
\draw[line width=1pt] (0,0.52) -- (0.8,0.5);
\draw[line width=1pt] (1.0,0.5) .. controls (3,0.55) and (5,1.0) .. (6.6,1.25);
\draw[line width=1pt] (0,0.25) .. controls (2,0.18) and (4,0.25) .. (6.9,0.3);
\draw[line width=0.8pt] (1.5,0.5) -- (1.5,0.21);
\draw[line width=0.6pt] (1.44,0.4) -- (1.56,0.3) (1.44,0.3) -- (1.56,0.4);
\draw[line width=0.8pt] (5.95,1.16) -- (5.95,0.28);
\draw[line width=0.6pt] (5.89,0.78) -- (6.01,0.66) (5.89,0.66) -- (6.01,0.78);
\node at (1.5,0.82) {\textsf{A}};
\node at (1.5,-0.08) {\textsf{B}};
\node at (5.95,1.5) {\textsf{C}};
\node at (5.95,0.0) {\textsf{D}};
\end{tikzpicture}
\end{center}

Es wäre höchst interessant, dies in den Tatsachen nachzuweisen, und ich möchte glauben, dass man wenigstens genügend viele Daten müsste zusammenbringen können, um große Stücke solcher Linien zu ziehen. Ich brauche nicht daran zu erinnern, dass, wenn die Zeichnung nach Mercators (oder auch einer anderen, in den kleinsten Teilen ähnlichen) Darstellung angefertigt wird, diese Linien mit den Erdparallelen überall solche Winkel bilden, die der Deklination gleich sind.

So viel für heute über die theoretischen Ansichten. Über meine eigenen praktischen Versuche könnte ich einen sehr langen Brief oder vielmehr schon ein kleines Buch schreiben; da ich aber mit meinen Einrichtungen noch nicht ganz fertig bin, sehe ich alle meine bisherigen Versuche erst als vorläufige an. Inzwischen denke ich, jene Einrichtungen \textls[120]{bald} hinläng-
\clearpage\SourceLeaf{151}\HistoricalHead{142}{L}{VARIA.}
\noindent lich vollkommen zu haben, und werde Ihnen dann ausführliche Mitteilungen machen. Vorläufig heute nur noch ein paar Worte über die absolute Intensität.

Ich habe es damit auf alle verschiedenen Arten versucht und finde die Benutzung des Gleichgewichtszustandes vorteilhafter als die der Schwingungen, obwohl auch letztere nicht unbrauchbar sind. \textls[120]{Eine} Art, den Gleichgewichtszustand\vadjust{\smallskip\centerline{\begin{tikzpicture}[x=1cm,y=1cm]\draw[thick] (0,0) rectangle (7,2.6);\draw[thick,rounded corners=0.5cm] (0.3,0.25) rectangle (1.6,2.35);\foreach \a in {60,75,90,105,120} \draw (0.95,1.0)++(\a:1.0) -- ++(\a:0.2);\foreach \a in {240,255,270,285,300} \draw (0.95,1.6)++(\a:1.0) -- ++(\a:0.2);\draw[thick,-latex] (0.95,0.55) -- (0.95,2.2);\fill (0.95,1.52) -- (1.03,1.4) -- (0.95,1.28) -- (0.87,1.4) -- cycle;\draw[thick] (4.5,1.35) rectangle (6.1,1.5);\node at (4.5,1.0) {\sffamily\bfseries N};\node at (6.1,1.0) {\sffamily\bfseries S};\end{tikzpicture}}\smallskip} zu benutzen, war, eine bewegliche Nadel (über einem Gradbogen spielend) mit dem einwirkenden Stab auf ein und demselben Brett zu haben, letzteren so zu legen, dass er rechtwinklig zu demjenigen Radius des Gradbogens liegt, mit dem die Richtung der Nadel zusammenfiel, \textls[120]{ehe} der Stab hingelegt war, und dann das Ganze zu drehen, bis die Nadel wieder auf denselben Punkt kommt. Die Drehung des Bretts muss gemessen werden, und man findet leicht Mittel, dies auf \(1'\) genau zu tun. Offenbar muss auch kein Gradbogen, sondern nur ein Index vorhanden sein. Man verdoppelt die Genauigkeit, wenn man den Stab in zwei entgegengesetzten Lagen auflegt (\(N\) u[nd] \(S\) vertauscht), wobei man sich dann um die Stellung des Bretts, bei der die Nadel ohne Hinzuziehung des Stabs mit dem Index zusammenfällt, gar nicht zu kümmern braucht; man vervierfacht die Genauigkeit, wenn man statt eines einzigen Stabes zwei verwendet:
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm]
\node at (0,1.3) {\small 1.};
\node at (-1.9,0) {\(N\)};\node at (-0.5,0) {\(S\)};\node at (0.5,0) {\(N\)};\node at (1.9,0) {\(S\)};
\draw[dashed] (-1.7,0.2) -- (-0.7,0.2);\draw[dashed] (0.7,0.2) -- (1.7,0.2);
\draw[dashed] (0,-0.15) -- (0,0.55);\draw[-latex] (0,0.55) -- (0,0.9);
\draw (2.57,-0.35) -- (2.57,1.5);\draw (2.63,-0.35) -- (2.63,1.5);
\begin{scope}[xshift=5.2cm]
\node at (0,1.3) {\small 2.};
\node at (-1.9,0) {\(S\)};\node at (-0.5,0) {\(N\)};\node at (0.5,0) {\(S\)};\node at (1.9,0) {\(N\)};
\draw[dashed] (-1.7,0.2) -- (-0.7,0.2);\draw[dashed] (0.7,0.2) -- (1.7,0.2);
\draw[dashed] (0,-0.05) -- (0,0.55);\draw[-latex] (0,0.55) -- (0,0.9);
\end{scope}
\end{tikzpicture}
\end{center}
\noindent und man \textls[120]{versechsfacht} sie, wenn man vier Stäbe verwendet:
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm]
\node at (0,2.4) {\small 1.};
\node at (-0.9,1.6) {\(S\)};\node at (0.9,1.6) {\(N\)};\draw[dashed] (-0.7,1.6) -- (0.7,1.6);
\node at (-2.1,0) {\(N\)};\node at (-0.6,0) {\(S\)};\node at (0.6,0) {\(N\)};\node at (2.1,0) {\(S\)};
\draw[dashed] (-1.9,0.2) -- (-0.8,0.2);\draw[dashed] (0.8,0.2) -- (1.9,0.2);
\draw (0,-0.3) -- (0,0.4);\draw[-latex] (0,0.4) -- (0,0.85);
\node at (-0.9,-1.2) {\(S\)};\node at (0.9,-1.2) {\(N\)};\draw (-0.7,-1.2) -- (0.7,-1.2);
\draw (2.77,-1.5) -- (2.77,2.6);\draw (2.83,-1.5) -- (2.83,2.6);
\begin{scope}[xshift=5.6cm]
\node at (0,2.4) {\small 2.};
\node at (-0.9,1.6) {\(N\)};\node at (0.9,1.6) {\(S\)};\draw[dashed] (-0.7,1.6) -- (0.7,1.6);
\node at (-2.1,0) {\(S\)};\node at (-0.6,0) {\(N\)};\node at (0.6,0) {\(S\)};\node at (2.1,0) {\(N\)};
\draw[dashed] (-1.9,0.2) -- (-0.8,0.2);\draw[dashed] (0.8,0.2) -- (1.9,0.2);
\draw[dashed] (0,-0.3) -- (0,0.15);\draw[-latex] (0,0.45) -- (0,0.85);
\node at (-0.9,-1.2) {\(N\)};\node at (0.9,-1.2) {\(S\)};\draw (-0.7,-1.2) -- (0.7,-1.2);
\end{scope}
\end{tikzpicture}
\end{center}
\noindent in gleichen Entfernungen wirkt nämlich ein südlich oder nördlich liegender Stab nur halb so viel wie ein im Osten oder Westen liegender.

Die Versuche wurden in verschiedenen Entfernungen gemacht, die aber immer
\clearpage\SourceLeaf{152}\HistoricalHead{143}{R}{GAUSS AN CHRISTOPHER HANSTEEN.}
\noindent ein bedeutendes Vielfaches der Längen der Nadel u[nd] der Stäbe sein müssen und bei denen die Wirkung\SourceUncertain{,}{.} ganz wie es sich gehört\SourceUncertain{,}{.} dem Kubus der Entfernung umgekehrt proportional wird.

Inzwischen habe ich die Sache jetzt etwas anders eingerichtet. Da meine Versuche bisher aber nur vorläufige sind, behalte ich mir eine nähere Mitteilung für einen späteren Brief vor. Doch liefern auch diese vorläufigen Versuche ein Resultat\SourceUncertain{,}{.} das ich schon als sehr angenähert betrachte\SourceUncertain{,}{.} nämlich Intensität des horizontalen Erdmagnetismus in Göttingen \(=\frac{1}{55}\), wenn man 1 Milligramm, 1 Millimeter und die Schwere in Göttingen als Einheit nimmt. Ich habe Grund zu glauben, dass der Nenner 55 kaum um mehr als eine Einheit unsicher ist zwei Versuche mit ganz verschiedenen Nadeln ergaben, der eine 54, der andere 56\begingroup\GaussNewcommand{\thefootnote}{*}\footnotemark\GaussNewcommand{\thefootnote}{*)}\footnotetext{Eine große Menge anderer vorläufiger Versuche mit weniger vollkommenen Einrichtungen und Nadeln von den allerungleichsten Abmessungen wichen immer nur um wenige Einheiten ab.}\endgroup, auch sind noch nicht alle kleinen Korrektionen, z. B. wegen der Torsion des Fadens, mit in die Rechnung einbezogen, obwohl ich die Elemente dafür habe; denn wie gesagt werden diese Versuche, die bei einer wenig soliden Aufstellung nur zur Befriedigung meiner ersten Neugier gemacht wurden, künftig ganz verworfen, und ich hoffe zuversichtlich, dann eine \textls[120]{viel} größere Genauigkeit zu erreichen. Von H[errn] \textsc{Riessers}[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Gemeint ist wohl \textsc{Peter Riess}, siehe \textsc{L. Moser} und \textsc{P. Riess}, \textit{Über die Messung der Intensität des tellurischen Magnetismus}, \textsc{Poggendorffs} Annalen 18, 1830, S. 226.]}\endgroup] Zahlen in Berlin weicht dies himmelweit ab, und H[errn] \textsc{Ermanns}[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{\textsc{Paul Erman}, \textit{Über die magnetischen Verhältnisse der Gegend von Berlin}, Abhandlungen der k. Akademie d. Wiss. zu Berlin für 1828, 1831, S. 97 ff.]}\endgroup] Zahl ergibt, auf meine Einheiten reduziert, einen Nenner, der fast um die Hälfte größer ist.

Den Tadel, der in den Göttingischen Anzeigen gegen die Zulässigkeit Ihrer Näherung erhoben wurde, finde ich unpassend (der Verf[asser] jener Re[zension] ist leicht zu erkennen). Dagegen möchte ich aber die Zulässigkeit Ihrer Voraussetzung über die Verteilung des Magnetismus in der Nadel (\(\varphi x=xx\)) bestreiten. \textsc{Coulombs} Versuche ergeben eine Art logarithmischer Linien. Ich glaube jedoch nicht, dass man in allen Nadeln dieselbe Verteilung annehmen darf, auch wenn man sie auf gleiche Art gestrichen hat, und
\clearpage\SourceLeaf{153}\HistoricalHead{144}{L}{VARIA.}
\noindent halte es für unumgänglich notwendig, jedes Verfahren von der Kenntnis der Verteilung so weit wie möglich unabhängig zu machen. Damit ist übrigens auch von selbst die Richtigkeit Ihrer Bemerkung über \textsc{Biots} Verfahren, aus \textsc{Coulombs} Versuchen das Gesetz \(\frac{1}{rr}\) abzuleiten, anerkannt.

Ich wüsste gern, wo die Originalangabe Ihrer Bestimmung der thermometrischen Korrektion, die verschiedentlich, z. B. von \textsc{Quetelet}, verwendet wird und die ich nicht habe auffinden können, steht[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Siehe \textsc{Chr. Hansteen}, \textit{Über Beobachtungen der magnetischen Intensität bei Berücksichtigung der Temperatur, sowie über den Einfluss des Nordlichtes auf die Magnetnadel,} \textsc{Poggendorffs} Annalen 9, 1827, S. 161.]}\endgroup]. Ich habe mir vorgenommen, künftig auch hierüber Versuche anzustellen, was ich mir eben für den Winter aufspare, wenn man sich leichter große Temperaturunterschiede verschaffen kann. Ich werde dann immer mindestens zwei Nadeln gleichzeitig schwingen lassen, die eine in einem warmen, die andere in einem kalten Raum, und sie danach vertauschen. Nur so, scheint mir, kann man die stündlichen Variationen (die bei meinen Versuchen ganz unabhängig von Temperaturänderungen aufs Deutlichste hervortreten) vom Einfluss der Temperatur trennen.

Es würde mich sehr freuen, von Ihnen die am Anfang dieses Briefes angekündigten Mitteilungen zu erhalten. Ich möchte Ihnen aber zugleich anheimstellen, ob es nicht gut wäre, von Zeit zu Zeit, etwa alle 5 oder 10 Jahre, gleichsam neue Ausgaben der Tafeln herauszugeben, die wie in Ihrem Werk den Stand unserer Kenntnisse über die zuverlässigsten Bestimmungen der 3 magnetischen Elemente darlegen, ungefähr so, wie jedes Jahr in der Conn[aissance] des T[ems] ein Verzeichnis der geographischen Positionen gegeben wird.

Ich schließe mit dem Ausdruck meiner aufrichtigsten Hochachtung und Ergebenheit
\begin{flushright}C. F. \textsc{Gauss}.\qquad\end{flushright}
\clearpage\endgroup

%% ---- begin parts/varia_27_harding_154a.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{154}\HistoricalHead{145}{R}{GAUSS AN HARDING UND AN J. G. REPSOLD.}\HistoricalFoot{XII.}{19}
\pdfbookmark[0]{27. Gauss an Carl Ludwig Harding.}{de-div-varia_27_harding_154a-0}\hypertarget{de-div-varia_27_harding_154a-0}{}\zlabel{de-div-varia_27_harding_154a-0}\begin{center}\textbf{27. Gauss an Carl Ludwig Harding.}\end{center}
\begin{flushright}Braunschweig, 28. November 1806.\end{flushright}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent Wie groß setzen Sie die \textls[120]{Deklination} der Magnetnadel in Göttingen an? Können Sie mir nicht die Deklinationen für diejenigen Orte nachweisen, für die H[err] \textsc{von Humboldt} im Nov[emberheft] der M[onatlichen] C[orrespondenz] die Inklinationen angibt? Oder auch für einige von denen, für die \textsc{Humboldt} im IV. Band der A[llgemeinen] G[eographischen] E[phemeriden] die Inklination angab? Deklination und Inklination \textls[120]{zugleich} für eine beträchtliche Anzahl von Orten an sehr verschiedenen Punkten der Erde, z. B. am Kap, in Batavia, in Südamerika, im Südmeer\SourceUncertain{,}{.} in Nordamerika und Egypten wären für mich von ungemein großem Wert. Ich wünschte, dass jemand aus den vielen in der neuesten Zeit unternommenen Reisen Beobachtungen dieser Art in einem eigenen Werk sammelte. Ich glaube, in diesem Feld werden sich noch höchst interessante Resultate ziehen lassen, die bisher noch ganz im Dunkeln liegen. Sobald die Göttinger Bibliothek die kleine, von \textsc{Humboldt} angekündigte Schrift erhält, werden Sie mich durch eine Mitteilung der darin enthaltenen numerischen Resultate sehr verpflichten.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .

\begin{center}\rule{2em}{0.4pt}\end{center}
\bigskip
\clearpage\endgroup

%% ---- begin parts/varia_28_repsold_154b_157.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{de-native-154b}{}\HistoricalHead{145}{R}{GAUSS AN HARDING UND AN J. G. REPSOLD.}
\pdfbookmark[0]{28. Zwei Briefe von Gauss an Johann Georg Repsold in Hamburg.}{de-div-varia_28_repsold_154b_157-0}\hypertarget{de-div-varia_28_repsold_154b_157-0}{}\zlabel{de-div-varia_28_repsold_154b_157-0}\begin{center}\textbf{28. Zwei Briefe von Gauss an Johann Georg Repsold in Hamburg}\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vgl. die Briefstellen \textsc{Gauss} an \textsc{Schumacher} Werke XI, 1, S. 145—149.]}\endgroup.\end{center}
\begin{center}[1.]\end{center}
\begin{flushright}Braunschweig, den 30. Sept. 1807.\end{flushright}
\indent Auf Veranlassung eines Schreibens Ihres Herrn Onkels[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Cand. theol. G. C. \textsc{Böhmer}, ein Bruder von \textsc{Repsolds} Mutter, der mit \textsc{Gauss} bekannt war. Vgl. \textsc{Joh. A. Repsold}, \textit{Vermehrte Nachrichten über die Familie Repsold u.\,s.\,w.} 2. Ausgabe, Hamburg, 1915.]}\endgroup] habe ich den \textsc{Klügel}schen Aufsatz über die Dimensionen eines Doppelobjektivs in \textsc{Hindenburgs} Archiv[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{G. S. \textsc{Klügel}, \textit{Angabe eines Doppelobjectivs, das von aller Zerstreuung der Strahlen frey ist,} Archiv der r. u. a. Mathematik, 6. Heft, 1797, S. 141—161.}\endgroup] durchgesehen: Diesen Zweig der Mathematik habe ich
\clearpage\SourceLeaf{155}\HistoricalHead{146}{L}{VARIA.}
\noindent zwar bisher noch zu keiner Hauptbeschäftigung gemacht, und mancherlei Arbeiten, die meine Zeit jetzt beschränken, verbieten mir, in diesem Augenblick tief in diesen Gegenstand einzudringen, dennoch glaube ich, Ihre Fragen, mein teuerster Herr \textsc{Repsold}, ziemlich befriedigend beantworten zu können.

\textls[120]{Erstens}: Wenn die Dicke des vorhandenen Glases für die von \textsc{Klügel} vorgeschriebenen Dimensionen nicht ausreicht, so kann man allenfalls die Linsen entsprechend dünner schleifen\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Wovon freilich die natürliche Folge ist, dass die Konvexlinse eine verhältnismäßig kleinere Öffnung erhält.}\endgroup{} und im Übrigen die Dimensionen der Krümmungen beibehalten. \textsc{Klügel} erklärt selbst S. 154, dass dadurch kein sehr bedeutender Fehler entstehen könne. Um aber nichts zu wünschen übrig zu lassen, habe ich für dünnere Linsen die Dimensionen eines Objektivs berechnet, von dem ich versichern kann, dass es völlig so gut ist wie das von \textsc{Klügel} angegebene und \textls[120]{unter der Voraussetzung, dass die Zerstreuungskräfte der beiden Glasarten den S. 151 angegebenen Daten entsprechen}, sowohl die Abweichung wegen der Farben als auch die wegen der Gestalt vollkommen aufhebt.

\medskip
\noindent\hspace*{1.5em}\begin{tabular}{@{}p{24em}@{\quad}r@{\ }l@{}}
Brennweite der Doppelobjektivs von der hinteren Fläche & & \\
\hspace*{6em}an gerechnet \hfill .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ . & 31938 & Teile\\
Brennweite des Konvexglases \hfill .\ .\ .\ .\ .\ .\ .\ .\ .\ . & 9962 & \\
Brennweite des Konkavglases \hfill .\ .\ .\ .\ .\ .\ .\ .\ .\ . & & \\
Halbmesser der Vorderfläche beim Konvexglas \hfill .\ .\ .\ . & 6943 & \\
\hspace*{11em}Hinterfläche \hfill .\ .\ .\ .\ .\ .\ .\ .\ .\ . & 22712 & \\
Halbmesser der Vorderfläche beim Konkavglas \hfill .\ .\ .\ . & 14938 & \\
\hspace*{11em}Hinterfläche \hfill .\ .\ .\ .\ .\ .\ .\ .\ .\ . & 18709 & \\
Dicke des Konvexglases \hfill .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ . & 100 & \\
Ganze Öffnung des Konvexglases \hfill .\ .\ .\ .\ .\ .\ .\ .\ . & 2055 & \\
Dicke des Konkavglases (in der Achse) \hfill .\ .\ .\ .\ .\ .\ . & 35 & \\
Abstand der inneren Flächen der beiden Gläser \hfill .\ .\ .\ . & 80 & \\
\end{tabular}
\medskip

Der Theorie nach muss dieses Glas bei 8 Fuß Brennweite eine wirkliche Öffnung von 5½ Zoll vollkommen vertragen. Schlimm ist nur, dass man schwerlich darauf rechnen kann, dass die Zerstreuungskräfte der beiden Glasarten vollkommen mit den vorausgesetzten Zahlen übereinstimmen, und dass
\clearpage\SourceLeaf{156}\HistoricalHead{147}{R}{GAUSS AN J. G. REPSOLD.}\HistoricalFoot{}{19*}
\noindent man andererseits die vorgeschriebenen Krümmungen in der Praxis nie aufs \textls[120]{allerschärfste} wird ausführen können. Gerade dieser Umstand aber gibt die Antwort

\indent auf Ihre \textls[120]{zweite} Frage. An sich ist es allerdings keineswegs notwendig, dass die beiden Gläser durch einen Zwischenraum getrennt sind. Die Absicht aber, weshalb bei der Rechnung einer gelassen ist, geht dahin, einigen Spielraum zu gewinnen, sodass man durch Verringerung oder Vergrößerung des Abstands dem durch Probieren nachhelfen kann, was an der Beschaffenheit der Glasarten und an der Ausführung der verlangten Krümmungen etwa noch fehlen mag. Die Engländer leisten dieses Nachhelfen nicht durch Verschieben der Gläser, sondern dadurch, dass sie aus einer sehr großen Menge von Linsen diejenige aussuchen, die die beste Wirkung hat. Könnten Sie mir einerseits die Brechungs- und Zerstreuungsverhältnisse Ihrer Glasarten haarscharf angeben und zweitens sicher sein, die vorgeschriebenen Krümmungen ebenso haarscharf auszuführen, so wäre es ein Leichtes, die Dimensionen für das beste Objektiv, bei dem die Linsen sich berühren, anzugeben. Allein bei den kleinen, doch immer unvermeidlichen Unvollkommenheiten ist es für den, der nicht unter Hunderten von Linsen aussuchen kann, notwendig, sich gleichsam den Rücken freizuhalten, um wenigstens durch eine kleine Verschiebung der beiden Linsen das Verfehlte wieder einzubringen zu suchen. Ob übrigens nach Hrn. \textsc{Klügels} Vorschriften schon ein Glas ausgeführt worden ist, weiß ich nicht; ich glaube aber gewiss, dass man durch zweckmäßige Benutzung der Theorie vor der \textls[120]{bloßen} Empirie einen sicheren Vorsprung erhalten können müsste.

\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent Mit ausgezeichne[te]r Achtung und mit vielen Empfehlungen an Ihren Herrn Onkel verbleibe ich
\begin{flushright}Ihr ergebenster\\ C. F. \textsc{Gauss}.\end{flushright}

\bigskip
\begin{center}[2.]\end{center}
\begin{flushright}Göttingen, den 2. September 1809.\end{flushright}
Mit großem Vergnügen höre ich heute von Hrn. Dr. \textsc{Schumacher}, dass Sie, wertester Freund, mir bald über die Brechungs- und Zerstreuungsver-
\clearpage\SourceLeaf{157}\HistoricalHead{148}{L}{VARIA.}
\noindent hältnisse der beiden Glasarten die Resultate Ihrer eigenen Versuche mitteilen wollen. Schon die mitgeteilten Dimensionen der zwei Fernrohre sind mir wertvoll, obwohl sie noch nicht ausreichend oder nicht durchgehend genau genug sind, um die Verhältnisse daraus rückwärts abzuleiten. Ich habe soeben aus der mitgeteilten Brennweite des Kronglases beim größeren Fernrohr (21 Zoll), die ohne Zweifel für die \textls[120]{mittleren} Strahlen gilt?, das entsprechende Brechungsverhältnis abgeleitet und finde wie 1 : 1,4918, was doch wohl etwas zu wenig ist. Allein eine kleine Änderung der Brennweite ändert hier schon viel, und das Verhältnis würde schon merklich größer ausfallen, wenn, wie ich vermute, jene Brennnweite etwa einen halben Zoll kleiner wäre. Es wäre also schon von Wert, wenn Sie sowohl die Brennweite des Konvexglases für sich (die 21 Zoll) als auch die Brennweite des ganzen Objektivs (61 Zoll) nicht in runden Zoll, sondern in Teilen von Zoll bestimmen wollten und allenfalls nach \textsc{Jeaurats}[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{E. S. \textsc{Jeaurat}, \textit{Détermination de la réfraction et de la dispersion des rayons dans le crown-glass et le verre de Venise et dans le flint-glass ou cristal blanc d'Angleterre etc.,} Histoire de l'Académie royal des sciences, Paris 1770, S. 461 ff.]}\endgroup] Manier zugleich für beide Fälle untersuchten, was sich ergibt, wenn Sie nahe an der Stelle des Bildes durch ein vorgehaltenes rotes und ein violettes Blendglas die übrigen Strahlen abtrennen. Dann werde ich mit Vergnügen untersuchen, inwiefern bei der daraus folgenden Beschaffenheit der Gläser das Objektivglas etwa noch vollkommener eingerichtet werden könnte und zweitens, wie es zu berechnen ist, damit das Konkavglas die kleinstmögliche Dicke erhält. Sicherer wäre es freilich, an Ihrem eigenen Glasvorrat zuerst Versuche zu machen, weil doch vielleicht ein kleiner Unterschied bestehen könnte. Die Brennweiten bitte ich immer so anzugeben, wie sie von der \textls[120]{nächsten} Glasfläche aus gemessen werden.

\medskip
\noindent .\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\par
\medskip
\noindent\hspace*{4em}Mit größter Achtung und Ergebenheit\par
\noindent\hspace*{.62\textwidth}Ihr\par
\noindent\hfill gehorsamster Diener\hspace*{2em}\par
\noindent\hfill C. F. \textsc{Gauss}.\hspace*{5em}\par

\bigskip
\begin{center}\rule{.3\textwidth}{.4pt}\end{center}
\clearpage\endgroup

%% ---- begin parts/varia_29_kellner_158_160a.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{158}\HistoricalHead{149}{R}{ÜBER KELLNERS OKULAR.}
\pdfbookmark[0]{29. Urteil über Kellners orthoskopisches Okular.}{de-div-varia_29_kellner_158_160a-0}\hypertarget{de-div-varia_29_kellner_158_160a-0}{}\zlabel{de-div-varia_29_kellner_158_160a-0}\begin{center}\textbf{\large 29. Urteil über Kellners orthoskopisches Okular.}\end{center}

\begin{center}[1.]\end{center}
\begin{center}\rule{.75\textwidth}{.4pt}\\[2pt]
{\small [Handschriftliche Bemerkung von \textsc{Gauss} auf dem Brief von \textsc{Carl Kellner},\\ Wetzlar, den 14. Januar 1850.]}\\[-2pt]
\rule{.75\textwidth}{.4pt}\end{center}
\begin{center}Am \textsc{Merz}schen Fernrohr ist dieses Okular bei der Stellung 79 anzubringen.\\ Gesichtsfeld \(27'\,30''\).\end{center}

\bigskip
\begin{center}[2.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, den 22. Februar 1850.\end{center}
\begin{center}{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher}, VI, Altona 1865, S. 67. 68.]}\\[-2pt]
\rule{.75\textwidth}{.4pt}\end{center}
\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ Wegen \textsc{Kellners} Okular haben Sie mir nicht geantwortet[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Siehe den Brief von \textsc{Gauss} an \textsc{Schumacher} vom 5. Februar 1850, \textit{Briefwechsel} VI, S. 59; vgl. auch ebenda SS. 73, 80---83.]}\endgroup]. Ich habe eines, das recht gute Dienste leistet; am \textsc{Merz}schen Fernrohr 96-mal vergrößert. Das Gesichtsfeld hat 27\textonehalf{} Min[uten] Durchmesser und ist ziemlich in der ganzen Ausdehnung gleich deutlich. Das \textsc{Merz}sche Okular von dieser Vergrößerung hat nur 18 Min. 25 Sek. Durchmesser. Wahrscheinlich wird letzteres bei einem 1\textonehalf-mal weiteren Gesichtsfeld gegen den Rand zu merklich undeutlicher werden.

\bigskip
\begin{center}[3.]\end{center}
\begin{center}\textsc{Carl Kellner} an \textsc{Gauss}.\quad Wetzlar, den 12. März 1850.\end{center}
\noindent\hspace*{\parindent}\{.\ .\ .\ .\ .\ Wie Ihnen bekannt sein wird, erscheint in Giessen ein \textit{Jahresbericht über die Fortschritte der Chemie}, \textit{Physik usw.} Der Professer der Mathematik dort, Dr. [\textsc{Friedrich Georg Carl}] \textsc{Zamminer}, der auch die Optik vorträgt, interessiert sich sehr für meine Arbeiten und will als Mitarbeiter des obigen Jahresberichts mein Okular darin anführen. Weil aber in dieser Sache nur das Urteil großer Astronomen Gewicht hat, so würde ich
\clearpage\SourceLeaf{159}\HistoricalHead{150}{L}{VARIA.}
\noindent Ihnen zum größten Dank verpflichtet sein, wenn Sie mir Ihr Urteil, soweit Sie es bis jetzt gefällt haben, gütigst mitteilen wollten. . . . . .\}

\bigskip\Needspace{8\baselineskip}
\begin{center}[4.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Kellner}.\quad Göttingen, zwischen dem 14. und 17. März 1850.\end{center}
\begin{center}\small [Jahresbericht über die Fortschritte der .\,.\,. Chemie, Physik, Mineralogie und Geologie .\,.\,.\\ herausgegeben von \textsc{Justus Liebig} und \textsc{Hermann Kopp}. Für 1849. Giessen 1850. S. 134.]\end{center}
\noindent\hspace*{\parindent}. \ . . . Das Okular vergrößert, an das \textsc{Merz}sche Fernrohr angebracht, 96\,mal und steht daher in dieser Beziehung ganz einem der vorhandenen \textsc{Merz}schen Okulare gleich. In der Deutlichkeit und Farblosigkeit des Bildes habe ich keine entschiedene Ungleichheit bemerken können. Aber Ihr Okular hat ein Gesichtsfeld von \(27'\,36''\) Durchmesser, das \textsc{Merz}sche nur \(18'\,25''\). Es ist mithin die Fläche des Gesichtsfeldes bei Ihrem Okular mehr als doppelt so groß wie unter gleicher Vergrößerung bei dem \textsc{Merz}schen. Die Deutlichkeit des Sehens ist bei Ihrem Okular bis zum Rand des Gesichtsfeldes, wenn nicht ganz, so doch gewiss fast gleich gut. . . . . .

\bigskip\Needspace{8\baselineskip}
\begin{center}[5.]\end{center}
\begin{center}\textsc{Carl Kellner} an \textsc{Gauss}.\quad Wetzlar den 19. März 1850.\end{center}
\noindent\hspace*{\parindent}\{. . . . . Aus Ihrem mir sehr werten Brief, mit dem ich dieser Tage beehrt wurde, habe ich mit Freude ersehen, dass Sie mit den Leistungen des orthosk[opischen] Okulars wohl zufrieden sind. . . . Ihrem schwerwiegenden Rat zufolge hätte ich besser getan, wenn ich die Berechnung meiner Okulare offen vorgelegt hätte. . . . .

Die gewünschte Quittung folgt einliegend.\}

\bigskip\Needspace{8\baselineskip}
\begin{center}[6.]\end{center}
\begin{center}\textsc{Carl Kellner} an \textsc{Gauss}.\quad Wetzlar, den 13. Mai 1850.\end{center}
\noindent\hspace*{\parindent}\{. . . . . Indem ich den richtigen Empfang der acht Taler ergebenst anzeige, versäume ich nicht, . . . nochmals meinen innigsten Dank abzustatten. . . . und
\clearpage\SourceLeaf{160}\HistoricalHead{151}{R}{DAS GAUSSSCHE OBJEKTIV.}
\noindent ich erfülle mit Vergnügen Ihren Wunsch, Ihnen Aufschluss über das Zusammenleimen der Linse zu geben.\ .\ .\ .\ .\}

\bigskip\bigskip
\begin{center}BEMERKUNG.\end{center}
{\small Über das in Rede stehende Okular vgl. \textit{Das orthoscopische Ocular usw., eine verbesserte Construction der Objectivgläser, nebst Anleitung zu richtiger Beurtheilung und Behandlung optischer Instrumente} von C. \textsc{Kellner}, Optiker in Wetzlar; mit einem Anhang von M. \textsc{Hensoldt} .\ .\ ., Braunschweig 1849. --- Im \textsc{Gauss}archiv befinden sich die oben erwähnten vier Briefe \textsc{Kellners} an \textsc{Gauss}. --- Die Handschriften der Briefe von \textsc{Gauss} an \textsc{Kellner} haben sich trotz dankenswerter Bemühungen des Chefs der Firma E. \textsc{Leitz} in Wetzlar --- der Nachfolgerin C. \textsc{Kellners} --- weder bei der Firma noch bei den Nachkommen \textsc{Kellners} auffinden lassen; wir mussten uns daher damit begnügen, den bereits veröffentlichten Auszug [4.] und einige Stellen der Briefe von \textsc{Kellner}, in denen von dem Inhalt der \textsc{Gauss}schen Briefe die Rede ist, wiederzugeben.\hfill\textsc{Schlesinger}.\par}

\bigskip
\begin{center}\rule{.15\textwidth}{.4pt}\end{center}
\bigskip\bigskip
\clearpage\endgroup

%% ---- begin parts/varia_30_steinheil_objektiv_160b_161.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{de-native-160b}{}\HistoricalHead{151}{R}{DAS GAUSSSCHE OBJEKTIV.}
\pdfbookmark[0]{30. Schreiben des Herrn Ministerialrats v. Steinheil an den Herausgeber [der Astronomischen Nachrichten].}{de-div-varia_30_steinheil_objektiv_160b_161-0}\hypertarget{de-div-varia_30_steinheil_objektiv_160b_161-0}{}\zlabel{de-div-varia_30_steinheil_objektiv_160b_161-0}\begin{center}\textbf{\large 30. Schreiben des Herrn Ministerialrats v. Steinheil\\ an den Herausgeber [der Astronomischen Nachrichten].}\end{center}
\begin{center}\rule{.42\textwidth}{.4pt}\\[2pt]
{\small Astronomische Nachrichten, Bd. 53, 1860, Spalte 305.}\\[-2pt]
\rule{.42\textwidth}{.4pt}\end{center}

\begingroup\GaussNewcommand{\thefootnote}{*)}%
\{Das neue (nahezu \textsc{Gauss}ische\footnotemark) Objektiv \(\genfrac{}{}{0pt}{}{36'''}{46''}\) ist fertig und verglichen. Es ist entschieden achromatischer und schärfer als irgendein \textsc{Fraunhofer}. Auch das Gesichtsfeld ist wenigstens ebenso gut wie bei \textsc{Fraunhofers} Konstruktion. Die sekundären Farben scheinen mir dünner, durchsichtiger. Ein künstlicher Stern (Sonnenreflex auf Stahlkugel \(9'''\) Durchm[esser] und \(60'\) Abstand) erscheint auf schwärzerem Grund, umgeben von ganz feinen Lichtringchen. Es erträgt gut eine 300-malige Vergrößerung. Ich habe das Sonnenbild durch ein Prisma zerlegt und das Bild sukzessive in allen Farben auf der Stahlkugel reflektiert. Zum deutlichsten Sehen ist keine Okularverstellung erforderlich (eine Verstellung von \(0\overset{\prime\prime\prime}{,}02\) ist bemerkbar). Ebenso behauptet das Okular seine Stellung, wenn man bis auf 1 Zoll Öffnung diaphragmiert und exzentrisch bis zum Rand des Objektivs mit der freien Öffnung fortwirkt. Es sind daher
\footnotetext{S. \textsc{Bohnenbergers} Zeitschr. f. Astron. 4. Bd. XXX, p. 345---351 [vgl. Werke V, S. 504.]}\endgroup
\clearpage\SourceLeaf{161}\HistoricalHead{152}{L}{VARIA.}
\noindent Farben erster Ordnung und Kugelgestalt streng gehoben. Eine ringförmige Objektivöffnung erträgt es ebenso wenig wie der \textsc{Fraunhofer}. Offenbar ist Beugung des zerlegten Lichtes die Ursache. Die Erscheinung verdient aber noch besonders untersucht zu werden.

Ich konnte es mir nicht versagen, Ihnen vorläufig diese Notiz zu geben, da es mir eine überaus große Freude macht, eine Arbeit von \textsc{Gauss}, die bisher nicht verstanden und verkannt war, zur vollen Geltung zu bringen, woran ich nach dem vorliegenden Erfolg nicht mehr zweifeln kann.

Dieser erste Versuch zeigt, dass man das \textsc{Gauss}ische Objektiv ohne Abweichung für die Zwischenstrahlen (\SourceUncertain{\(\frac{3}{4}\)}{\(\frac{3}{4}\) or \(\frac{3}{8}\) or \(\frac{7}{8}\)} der Öffnung herstellen kann. Da nun hier der mittlere und der farbige Strahl über die ganze Öffnung beisammen liegen\SourceUncertain{,}{.} die Zwischenabweichung aber auch noch gehoben werden könnte, wenn sie viel größer wäre, so bin ich der festen Meinung, dass es gelingen wird, das neue Objektiv mit weit größerer Öffnung als das \textsc{Fraunhofer}sche herzustellen, und ich habe deshalb ein zweites in Arbeit, das 54 Linien Öffnung und nur 48 Zoll Brennweite bekommt. Gelingt auch dieses, dann ist für die Dioptrik viel gewonnen. Dann werden wir alle großen Objektive so konstruieren müssen, auch schon wegen der Durchbiegung in verschiedenen Lagen, die hier wegen der starken Krümmung (\(g'={}^{1}\!/_{10}\) Brennweite) fast ganz unschädlich wird.

Ergänzend zu meiner letzten Mitteilung über Reflexe habe ich noch beizufügen, dass eine Glaskugel ein Okular bildet, das \textls[120]{ganz frei} ist von Reflexen. Natürlich sind dabei aber die anderen Bedingungen nicht erfüllt. Indessen zeigt die Kugel als Okular in der Mitte des Gesichtsfeldes sehr scharf, sodass sie besonders bei starken Vergrößerungen und für das Filarmikrometer gewiss mit Vorteil angewendet werden kann.

\noindent\hspace*{\parindent}München, 1860 Mai 20.\hfill C. A. \textsc{Steinheil}.\}
\clearpage\endgroup

%% ---- begin parts/varia_31_repsold_normalpfunde_162_164.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{162}\HistoricalHead{153}{R}{GAUSS AN A. UND G. REPSOLD.}\HistoricalFoot{XII.}{20}
\vspace*{3\baselineskip}
\pdfbookmark[0]{31. Ein Brief von Gauss an Adolf und Georg Repsold in Hamburg.}{de-div-varia_31_repsold_normalpfunde_162_164-0}\hypertarget{de-div-varia_31_repsold_normalpfunde_162_164-0}{}\zlabel{de-div-varia_31_repsold_normalpfunde_162_164-0}\begin{center}\textbf{31. Ein Brief von Gauss an Adolf und Georg Repsold in Hamburg.}\end{center}
\begin{flushright}Göttingen, den 23. September 1836.\end{flushright}
\noindent\hspace*{8em}Euer Wohlgeboren\par
beeile ich mich anzuzeigen, dass das Hannoversche Pfund des Herrn Etatsrat \textsc{Schumacher}, das Sie in dessen Auftrag hierher geschickt haben, wohlbehalten angekommen ist. Da unter allen meinen Gabeln, von denen ich eine ziemliche Anzahl habe, keine für den Hals dieses Gewichts weit genug war und Hr. \textsc{Meierstein} von einer Reise, auf der er sich befindet, erst in ein paar Tagen zurückkommen wird, habe ich einstweilen nur einen einzigen Wägungsversuch gemacht, wobei ich das Gewicht mit Handschuhen aufsetzte. Nach diesem vorläufigen Versuch war dieses Gewicht etwa 3 Milligramm leichter als dasjenige preußische Pfund, das ich aus Berlin erhalten habe. Da jedoch nach Hrn. Etatsrat \textsc{Schumachers} Angabe das spezifische Gewicht jenes Pfundes bedeutend geringer ist als das des letzteren nach meiner eigenen Abwägung im Wasser, und jenes nach einem Überschlag in der Luft etwa \(2\frac{1}{2}\) Milligramm mehr verlieren muss als letzteres, so würde (soweit man aus einer einmaligen, nicht unter günstigen Umständen gemachten Abwägung schließen darf\SourceUncertain{,}{)} das wahre (im Vakuum gedachte) Gewicht des von Ihnen verfertigten Pfundes kaum um \(\frac{1}{2}\) Milligramm vom wahren Gewicht des aus Berlin erhaltenen abweichen. Ich bin in der Tat neugierig zu erfahren, nach was für einem Standard Sie jenes Pfund dargestellt und wie Sie es haben justieren können, ohne dass an dem so überaus eleganten Kunstwerk eine Spur davon zu erkennen ist.

Was dann die von Ihnen schon vor einigen Monaten übersandte Waage betrifft, so habe ich es zwar höchst dankbar anerkannt, dass Ihre überaus große Güte es mir überließ, ob ich sie käuflich oder leihweise annehmen wollte, und ich hätte Ihnen allerdings meinen Dank dafür sogleich selbst bezeugen sollen. Dass ich zunächst erst Hrn. Etatsrat \textsc{Schumacher} damit beauftragte, wollen Sie gütigst mit der Verlegenheit entschuldigen, die daraus entstand, dass ich damals außerstande war, wegen jener Alternative eine bestimmte
\clearpage\SourceLeaf{163}\HistoricalHead{154}{L}{VARIA.}
\noindent Erklärung abzugeben. Das Geschäft, bei dem ich die Waage brauche (in gar keinem Zusammenhang mit meiner Stelle als Professor oder Direktor der Sternwarte), und die Fonds, aus denen die Kosten bestritten werden müssen, unterstehen einem ganz anderen Ministerium, mit dem ich sogar nicht einmal direkt, sondern nur durch Vermittlung einer Kommission kommuniziere. Da ich nun aber einerseits Ihre große Güte nicht missbrauchen wollte und mir andererseits auch \textls[120]{einige} (ich weiß freilich noch nicht, ob begründete?) Hoffnung mache, dass nach Vollendung des Geschäfts die Waage der Sternwarte geschenkt werden könnte, die nur eine (ohne Vergleich schlechtere) von \textsc{Rumpf} besitzt, so habe ich mir die Autorisation erwirkt\SourceUncertain{,}{.} Ihre Waage käuflich zu behalten, und bitte in dieser Hinsicht, dass Sie mir den Preis unter Beifügung der Kosten für die zwei Halbkilogramme, die Sie durch Vermittlung des Hrn. Etatsrat \textsc{Schumacher} für mich anzufertigen die Güte haben, melden oder durch Hrn. Et[ats]r[at] \textsc{Sch[umacher]} demnächst anzeigen lassen.

Übrigens wird Ihnen Herr Etatsrat \textsc{Schumacher} gemeldet haben, dass diese Waage nach meinen bisherigen Versuchen eine Genauigkeit liefert, mit der ich auch völlig zufrieden sein kann, obgleich ich es mir natürlich gern gefallen lassen will, wenn Sie die Waage demnächst gegen eine andere umtauschen wollen. Bloß zeigt sich auf dem Achatplättchen auf dem hinteren Teil unter der Schneide ein schwacher Strich, vermutlich dadurch entstanden, dass beim Transport der hintere Teil der Schneide aufgesessen hat. Ob die Harmonie der Wägungen, mit der ich, wie gesagt, auch jetzt völlig zufrieden sein kann, ohne diesen Strich noch größer wäre, wage ich nicht zu entscheiden.

\parshape 9 0pt \linewidth 0pt \linewidth 2.1cm \dimexpr\linewidth-2.1cm\relax 2.1cm \dimexpr\linewidth-2.1cm\relax 2.1cm \dimexpr\linewidth-2.1cm\relax 2.1cm \dimexpr\linewidth-2.1cm\relax 2.1cm \dimexpr\linewidth-2.1cm\relax 2.1cm \dimexpr\linewidth-2.1cm\relax 0pt \linewidth
\indent\begin{tikzpicture}[overlay,line width=0.9pt]\begin{scope}[shift={(0.49cm-\parindent,-2*\baselineskip-0.15cm)}]\draw (0.305,-2.03) -- (0,-1.29) -- (0,0) -- (0.85,0) -- (0.85,-0.44) -- (0.19,-0.44) -- (0.19,-1.26) -- (0.70,-2.07) arc[start angle=40,end angle=-226,radius=0.26] -- cycle;\draw (0.50,-2.24) circle (0.10);\node at (1.12,-2.28) {\large A};\end{scope}\end{tikzpicture}%
Bei einer neuen Waage würde ich nur bei einer einzigen Kleinigkeit eine Änderung wünschen, nämlich dass das Ohr \(A\) in dem hakenförmigen Teil, in dem mittels eines \(S\) jede Waagschale hängt, eine \textls[120]{scharfe Kante} hätte, während diese Kanten jetzt abgerundet sind. Früher hatte ich zwar auch den Wunsch, dass die Arme des Waagebalkens eine feine Einteilung hätten, um ein Laufgewichtchen anbringen zu können, dessen Moment sich dadurch scharf evaluieren ließe; allein ich lege gegenwärtig darauf eben keinen Wert mehr, nachdem ich mich durch Erfahrung überzeugt habe, dass ich mir durch Golddraht, von dem 37
\clearpage\SourceLeaf{164}\HistoricalHead{155}{R}{GAUSS AN A. UND G. REPSOLD.}\HistoricalFoot{}{20*}
\noindent engl[ische] Fuß ein Gramm wiegen, \textls[120]{kleine} Gewichtchen mit größter Leichtigkeit und Zuverlässigkeit verschaffen kann.

Mit großer Hochachtung habe ich die Ehre zu verbleiben

\begin{flushright}Euer Wohlgeboren\\ergebenster Diener\\C. F. \textsc{Gauss}.\end{flushright}

\bigskip
\begin{center}{\small BEMERKUNG.}\end{center}
{\small Der vorstehend (Nrn. 24---31) abgedruckten Auswahl von noch nicht veröffentlichten, physikalisch interessanten Teilen des Briefwechsels von \textsc{Gauss} reihen sich noch an: die im II. Bande der \textit{Correspondance de H. C. Örsted avec divers savants} publiée par M. C. \textsc{Harding}, Copenhague 1920, auf S. 347---353 wiedergegebenen Briefe von \textsc{Gauss} an \textsc{Örsted} vom 10. November 1834, 21. Januar 1835 und 6. Juli 1837, deren Handschriften in der Universitätsbibliothek zu Kopenhagen aufbewahrt werden, sowie die ebenda auf S. 623---631 abgedruckten Briefe von \textsc{Örsted} an \textsc{Gauss} vom 3. November und 23. Dezember 1834, 31. Januar, 17. April und 14. Juli 1835 sowie vom 2. Februar 1837, deren Handschriften sich im \textsc{Gauss}archiv befinden.\par}
\begin{flushright}{\small\textsc{Schlesinger}.}\end{flushright}

\vspace{6\baselineskip}
\begin{center}\rule{.35\textwidth}{.4pt}\end{center}
\clearpage\endgroup

%% ---- begin parts/varia_32_theoria_motus_165_172a.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{165}\NoSourceHead
\pdfbookmark[0]{32. Deutscher Entwurf der Einleitung zur Theoria motus corporum coelestium.}{de-div-varia_32_theoria_motus_165_172a-0}\hypertarget{de-div-varia_32_theoria_motus_165_172a-0}{}\zlabel{de-div-varia_32_theoria_motus_165_172a-0}\begin{center}\textbf{32. Deutscher Entwurf der Einleitung zur Theoria motus corporum coelestium.}\end{center}
\begin{center}\textls[120]{Einleitung.}\end{center}
Nachdem \textsc{Kepler} die Gesetze entdeckt hatte, nach denen sich die Planeten um die Sonne bewegen, wusste sein fruchtbares Genie sich auch Mittel zu schaffen, um die Elemente der Bahnen der einzelnen Planeten zu bestimmen. \textsc{Tycho Brahe} hatte die Beobachtungskunst zu einer bis dahin unbekannten Vollkommenheit gebracht; er hatte alle Planeten eine lange Reihe von Jahren hindurch sorgfältig und anhaltend beobachtet, und aus diesem reichen Schatz von Erfahrungen brauchte \textsc{Kepler} nur auszuwählen, was sein Scharfsinn für seine jeweilige Absicht am zweckmäßigsten fand, wobei ihm überdies die sehr genaue Kenntnis, die man von den mittleren Bewegungen der Planeten mittels der Beobachtungen der Alten bereits hatte, ungemein zustattenkam.

So wie in den folgenden Zeiten die Beobachtuugen immer zahlreicher und immer vollkommener wurden, ließen sich die Planetenbahnen auch immer schärfer bestimmen. Diejenigen Astronomen, die sich nach \textsc{Kepler} damit beschäftigten, hatten dieselben oder noch größere Vorteile zur Verfügung. Sie brauchten nicht völlig unbekannte Elemente von Anfang an zu ermitteln, sondern nur schon ziemlich genau bekannte Elemente schärfer zu bestimmen, und zwar mit Hilfe von Beobachtungen, die sie so auswählen konnten, wie es ihnen am bequemsten war.

\textsc{Newton} entdeckte das Prinzip der allgemeinen Schwere, aus dem a priori folgte, dass die Bewegungen \textls[120]{aller} Himmelskörper, sofern sie nur unter dem Einfluss der Sonne stehen, mit geringen Modifikationen den \textsc{Kepler}schen Gesetzen unterworfen sein müssen. \textsc{Kepler} hatte gefunden, dass die Bahnen der Planeten Ellipsen sind, dass die Sonne in einem Brennpunkt
\clearpage\SourceLeaf{166}\HistoricalHead{157}{R}{EINLEITUNG ZUR THEORIA MOTUS.}
\noindent derselben steht, dass die von einem Planeten um die Sonne beschriebenen Flächenräume im Verhältnis der Zeiten stehen, und schließlich, dass sich die Quadrate der Umlaufzeiten in verschiedenen Ellipsen wie die Kuben der halben großen Achsen der Bahnen verhalten. Nach dem Prinzip der allgemeinen Schwere müssen alle Weltkörper, durch den Einfluss der Sonne gelenkt, überhaupt Kegelschnitte beschreiben, die nur unter den Umständen, in denen sich die Planeten befinden, Ellipsen werden, unter anderen Umständen dagegen ebenso gut Parabeln oder Hyperbeln werden können; dass die Sonne sich jedes Mal in einem Brennpunkt des Kegelschnitts befindet; dass die Flächenräume, die ein und derselbe Weltkörper in verschiedenen Zeiten um die Sonne beschreibt, diesen Zeiten proportional sind; und schließlich, dass sich die Flächenräume, die verschiedene Weltkörper in gleichen Zeiten um die Sonne beschreiben, wie die Quadratwurzeln aus den halben Parametern ihrer Bahnen verhalten: Dieses letztere Gesetz, das sich auch auf Parabeln und Hyperbeln anwenden lässt, bei denen von Umlaufzeit nicht die Rede sein kann, ist für Ellipsen mit dem zuletzt genannten \textsc{Kepler}schen identisch. Jetzt war der Leitfaden gefunden, an den man sich bei der Untersuchung der bis dahin unerklärlichen Bewegungen der \textls[120]{Kometen} zu halten hatte. Bei allen Kometen, von denen man hinreichende Beobachtungen hatte, fand man nach angestellter Prüfung, dass man nur vorauszusetzen brauchte, ihre Bahnen seien \textls[120]{Parabeln}, um ihre beobachteten, oft sehr bizarren Bewegungen in vollkommener Übereinstimmung mit den \textsc{Kepler}schen Gesetzen zu finden. Dadurch wurde \textsc{Newtons} großen Entdeckungen die Krone aufgesetzt; die aus dem Prinzip der allgemeinen Schwere abgeleiteten Lehren erhielten die schönste Bestätigung. Nach den gleichen ewigen Gesetzen sah man die Planeten in ihren Ellipsen und die Kometen in ihren Parabeln um die Sonne laufen, und die bisher so widerspenstigen Erscheinungen der letzteren schmiegten sich unterwürfig dem Kalkül.

Die Bestimmung der parabolischen Bahnen der Kometen aus ihren beobachteten Erscheinungen war nun hauptsächlich deshalb bei weiten schwerer als die Berechnung der Planetenbahnen, weil jene nur eine kurze Zeit sichtbar sind und man die Beobachtungen nicht wie bei den Planeten nach Belieben auswählen kann, sondern sie so nehmen muss, wie es die Lage desjenigen Stücks ihrer Bahnen, in dem sie sichtbar gewesen sind, gegen die gleichzeitigen Örter der Erde und andere zufällige Umstände gerade
\clearpage\SourceLeaf{167}\HistoricalHead{158}{L}{VARIA.}
\noindent mit sich bringen. \textsc{Newton} selbst, der erste Geometer seines Jahrhunderts, erkannte die Schwierigkeit dieses Problems an und wusste sie zu überwinden. Viele Geometer haben sich seit \textsc{Newton} mit eben diesem Problem mit mehr oder weniger Glück beschäftigt, und gegenwärtig ist seine Lösung zu einem verhältnismäßigen Grad von Leichtigkeit gebracht, der nicht viel zu wünschen übrig lässt.

Indessen darf bei dieser Aufgabe ein Umstand nicht übersehen werden, der viel dazu beiträgt, sie einfacher und leichter zu machen, nämlich der, dass ein Element (die halbe große Achse, die unendlich groß ist) schon als bekannt angesehen wird. Alle möglichen Parabeln unterscheiden sich, abgesehen von ihrer Lage, bloß durch den verschieden[en] Abstand des Brennpunkts vom Scheitel; unter Kegelschnitten überhaupt findet dagegen eine unendlich größere Mannigfaltigkeit statt. Man war zwar nicht berechtigt zu behaupten, dass die Bahnen der Kometen im strengsten Sinn wirklich Parabeln sind; im Gegenteil hatte man allen Grund, dies für höchst unwahrscheinlich zu halten. Allein man wusste, dass die Erscheinungen eines Weltkörpers, der sich in einer Ellipse oder Hyperbel mit einer im Verhältnis zum Parameter sehr langen großen Achse bewegt, in der Nähe des Perihels wenig von den Erscheinungen verschieden sind, die die Bewegung in einer Parabel mit demselben Abstand des Brennpunkts vom Scheitel darbietet, und umso genauer damit übereinstimmen, je länger jene große Achse ist. Wenn man also fand, wie es tatsächlich bei fast allen Kometen der Fall war, dass sich zwischen den Erscheinungen, wie man sie unter der Voraussetzung einer parabolischen Bahn berechnet hatte, und den beobachteten eben keine größeren Unterschiede zeigten, als man aus den unvermeidlichen und bei Kometen ohnehin gewöhnlich ziemlich beträchtlichen Fehlern der Beobachtungen erklären konnte, so schloss man mit Recht, dass die vorhandenen Hilfsmittel durchaus nicht ausreichten, um zu entscheiden, ob und inwiefern die Bahn von einer Parabel verschieden sei, und begnügte sich demnach mit der gefundenen Parabel. Der \textsc{Halley}sche Komet bildet davon eine Ausnahme. Durch seine zu oft wiederholten Malen beobachtete Wiederkehr in die Sonnennähe war man zur Kenntnis seiner Umlaufzeit gelangt; die Berechnung der elliptischen Elemente bereitete nun aber, da die halbe große Achse bereits bekannt war, im Grunde wenig mehr Schwierigkeit als die Berechnung von parabolischen Elementen.
\clearpage\SourceLeaf{168}\HistoricalHead{159}{R}{EINLEITUNG ZUR THEORIA MOTUS.}
\noindent Man hat freilich auch bei einigen anderen Kometen, deren Sichtbarkeit von etwas längerer Dauer als gewöhnlich gewesen war, aus den Beobachtungen zu bestimmen versucht, inwiefern die Bahn von einer Parabel abwiche. Doch lag den zu diesem Zweck ersonnenen und angewandten Methoden immer die Voraussetzung zugrunde, dass diese Abweichung nicht sehr beträchtlich sei, weshalb man bei diesen Versuchen die schon vorher berechnete Parabel und die dadurch erlangte, schon ziemlich genaue Kenntnis von den übrigen Bestimmungsstücken der Bahn benutzen konnte. Überdies muss man noch hinzufügen, dass eigentlich alle diese Versuche noch bei keinem einzigen Kometen (man müsste denn den von 1770 ausnehmen) etwas Entschiedenes gelehrt haben.

Sobald man den 1781 entdeckten Uranus als Planeten erkannt hatte, berechnete man seine Bahn zuerst unter der Voraussetzung, dass sie ein Kreis sei. Dies führt auf sehr leichte und einfache Rechnungen. Glücklicherweise ist die Bahn dieses Planeten tatsächlich nicht sehr exzentrisch; man konnte daher die aus dieser Hypothese gefolgerten Resultate immerhin schon als eine brauchbare Annäherung bei der später berechneten elliptischen Bahn benutzen. Außerdem waren hier die sehr langsame Bewegung des Planeten und die sehr geringe Neigung seiner Bahn gegen die Ekliptik in mehr als einer Hinsicht günstige Umstände. Sie erleichterten nicht nur die Rechnung sehr und gestatteten die Anwendung von Methoden, die man in anderen Fällen nicht hätte anwenden können; zusammen mit dem ziemlich hellen Licht dieses Planeten schützten sie auch vor der Besorgnis, durch seine Unsichtbarkeit von einem Jahr zum anderen seine Spur zu verlieren, weshalb man mit der Berechnung der elliptischen Elemente füglich warten konnte, bis ein Vorrat von Beobachtungen vorhanden war, aus dem man für diese Rechnung solche auswählen konnte, die die größte Bequemlichkeit boten.

Man sieht, dass in allen Fällen, in denen man die Bahnen von Himmelskörpern berechnete, Umstände vorlagen, die die Anwendung von speziellen Methoden begünstigten: vornehmlich der Umstand, dass man durch hypothetische Voraussetzungen immer schon zu einer genäherten Kenntnis einiger Elemente hatte gelangen können, bevor man die Berechnung einer elliptischen Bahn unternahm. Daher scheint es gekommen zu sein, dass dem allgemeinen Problem
\clearpage\SourceLeaf{169}\HistoricalHead{160}{L}{VARIA.}
\begin{list}{}{\setlength{\leftmargin}{2.5em}\setlength{\rightmargin}{0pt}\setlength{\topsep}{.3\baselineskip}}\item[]\itshape\hspace*{2.5em}Die wahre Bahn eines Weltkörpers ohne weitere hypothetische Voraussetzungen als die, dass er sich nach den Keplerschen Gesetzen um die Sonne bewegt, unmittelbar aus Beobachtungen zu bestimmen, die einen zu kurzen Zeitraum umfassen, als dass man aus ihnen solche auswählen könnte, die \textls[120]{spezielle} Vorteile bieten (z. B. lauter Oppositionen)\end{list}
\noindent bis zum Ende des vorigen Jahrhunderts überhaupt keine ernsthafte Bearbeitung gewidmet worden ist, so viel Anziehendes es auch schon von analytischer Seite hat. In der Tat hielt man es bis dahin für unmöglich, dies durch eine kurze Reihe von Beobachtungen zu erreichen\SourceUncertain{,}{.} eine freilich ganz falsche Meinung, da man jetzt weiß, dass bei der Vollkommenheit unserer heutigen praktischen Astronomie die Beobachtungen eines Himmelskörpers während eines Zeitraums von wenigen Wochen, in dem er einen heliozentrischen Bogen von wenigen Graden beschrieben hat, hinreichend sein können\SourceUncertain{,}{.} eine genäherte Kenntnis aller Bestimmungsstücke seiner Bahn ohne irgendeine hypothetische Voraussetzung zu geben.

Es war im Sommer 1801\SourceUncertain{,}{.} als ich auf die ersten Grundideen zu der im vorliegenden Werk vorgetragenen Lösung des genannten Problems kam, und zwar bei Gelegenheit einer ganz anderen Beschäftigung. Nicht selten lässt man in einem solchen Fall Ideenverbindungen, die, näher ins Auge gefasst, reich an wichtigen Folgen sein könnten, ungenutzt vorbeigehen, um nicht von einer interessanten Untersuchung zu weit abgelenkt zu werden. Auch jene Grundideen hätten vielleicht ein solches Schicksal gehabt, wären sie nicht ganz zufällig in einen Zeitpunkt gefallen\SourceUncertain{,}{.} der für ihre Erhaltung nicht günstiger hätte sein können. Gerade um diese Zeit gelangten nämlich die ersten genaueren Nachrichten über den von \textsc{Piazzi} am 1. Januar 1801 entdeckten neuen Planeten an die Öffentlichkeit. Noch niemals war in der Astronomie ein Fall eingetreten, in dem das Bedürfnis nach einer von allen Hypothesen unabhängigen Methode, die Bahn eines Planeten aus einer kurzen Reihe von Beobachtungen mit größtmöglicher Genauigkeit zu bestimmen, so spürbar und so dringend gewesen wäre wie damals, als nach einer beträchtlichen Zwischenzeit die Wiederauffindung und weitere Erhaltung eines äußerst kleinen, nur durch gute Fernrohre sichtbaren Planetenatoms allein von einer schon sehr genäherten Kenntnis seiner Bahn abhing. Keinen entscheidenderen Prüfstein für die Wichtigkeit und praktische Brauchbarkeit meiner Ideen konnte ich folglich finden, als wenn ich
\clearpage\SourceLeaf{170}\HistoricalHead{161}{R}{EINLEITUNG ZUR THEORIA MOTUS.}\HistoricalFoot{XII.}{21}
\noindent davon eine Anwendung auf die Bestimmung der Bahn der Ceres machte, die in den wenigen Wochen ihrer ersten Sichtbarkeit eine nur drei Grad betragende geozentrische Bewegung gezeigt hatte und nun ein Jahr danach in einer ganz anderen Himmelsgegend gesucht werden musste. Diese erste Anwendung der Methode wurde im Oktober 1801 gemacht, und die Ceres wurde in der ersten klaren Nacht, in der man sie mithilfe der daraus abgeleiteten Resultate suchte, wiedergefunden\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Am 7. Dezember 1801 durch H[err]n \textsc{von Zach}.}\endgroup. Ein zweiter, ein dritter und ein vierter neuer Planet haben nicht lange darauf Gelegenheit gegeben, die allgemeine Brauchbarkeit der Methode erneut zu bewähren.

Bald nach der Wiederauffindung der Ceres wurde ich von mehreren geschätzten Astronomen aufgefordert, die von mir verwendeten Methoden öffentlich bekannt zu machen; allein teils mancherlei andere Abhaltungen, teils der Wunsch, diesen Gegenstand ausführlich zu behandeln, teils endlich die Hoffnung, dass die fortgesetzte Beschäftigung mit diesen Arbeiten Gelegenheit geben würde, die verschiedenen Teile der Methode zu einem höheren Grad von Vollkommenheit, Allgemeinheit und Leichtigkeit zu bringen, sind die Gründe dafür, dass ich dem Wunsch dieser Freunde erst jetzt nachkomme. Ich schmeichle mir, dass man keinen Grund haben wird, mit dieser Verspätung unzufrieden zu sein. Ich habe in dieser Zwischenzeit nach und nach so vieles an meinen zuerst verwendeten Methoden abgeändert, so manches hinzugefügt und für manche Teile ganz neue Wege eingeschlagen, dass sich zwischen der Art, wie ich anfangs die Planetenbahnen tatsächlich berechnete, und der im vorliegenden Werk vorgetragenen nur noch geringe Ähnlichkeit finden würde. Obgleich es nun freilich nicht in meinem Plan lag, von allen diesen meinen Untersuchungen einen vollständigen Bericht zu geben, so habe ich doch geglaubt, auch manche meiner früheren, später durch andere ersetzten Methoden nicht ganz unterdrücken zu müssen, zumal wenn sie die Lösung besonders interessanter Aufgaben betrafen. Vielmehr habe ich neben den eigentlich leichtesten und brauchbarsten Lösungsmethoden des genannten Hauptproblems von allem, was ich bei meiner nun schon ziemlich langen Beschäftigung mit den Rechnungen zur Bewegung der Himmelskörper bemerkenswert und praktisch bewährt gefunden habe, hier zusammen-
\clearpage\SourceLeaf{171}\HistoricalHead{162}{L}{VARIA.}
\noindent gestellt. Jedoch habe ich hierbei das mir Eigentümliche stets ausführlicher behandelt und das schon Bekannte nur insofern berührt, als es zur Vollständigkeit des Ganzen notwendig war.

Auf diese Weise zerfällt dieses Werk von selbst in zwei Abteilungen. Die \textls[120]{erste} ist dazu bestimmt, alle die interessantesten und brauchbarsten Beziehungen zwischen den verschiedenen Größen zu untersuchen, die sich auf die Bewegung der Himmelskörper um die Sonne nach [den] \textsc{Kepler}schen Gesetzen beziehen. Diese Untersuchungen geben unter anderem auch Anlass zu mehreren eigentümlichen Verfahren, die geozentrischen Erscheinungen aus den Elementen abzuleiten. Diese Erscheinungen sind das Resultat einer kunstvoll verwickelten Kombination der Elemente, und man muss sich daher erst eine vertraute Kenntnis aller einzelnen Verflechtungen in diesem Gewebe erwerben, ehe man hoffen darf, die einzelnen Fäden wieder zu entwirren und das Ganze glücklich in seine ursprünglichen Bestandteile zu zerlegen. In der \textls[120]{zweiten} Abteilung wird es dann umso leichter, dieses umgekehrte Problem zu lösen, nämlich die Elemente aus den Erscheinungen abzuleiten, da der größte Teil der hierzu erforderlichen einzelnen Operationen bereits aus dem ersten Teil bekannt ist und es hauptsächlich nur darauf ankommt, sie zu sammeln, zu ordnen und zu einem Ganzen zu verbinden.

Ich habe die meisten Aufgaben mit Beispielen versehen, und zwar, wo es möglich war, mit solchen, die wirklichen Fällen entnommen sind. Dies wird hoffentlich dazu dienen, die praktische Brauchbarkeit der Lösungen zu bewähren und anschaulicher zu machen und durch die größere Leichtigkeit, mit der sich auch weniger Geübte mit dem Ganzen vertraut machen können, die Zahl der Freunde dieser Berechnungen zu vermehren, die einen der vornehmsten und schönsten Teile der theorischen Astronomie ausmachen.

\bigskip\bigskip
\begin{center}BEMERKUNGEN.\end{center}
{\small Im Herbst 1806 begann \textsc{Gauss} mit der Ausarbeitung seiner »\textit{Theorie der Bewegung der Himmelskörper nach den Keplerschen Gesetzen}«, und etwa im April 1807 war das Werk in deutscher Sprache vollendet (vgl. die Briefe an \textsc{Olbers} vom 29. September 1806 und vom 28. April 1807); einen Verleger für das Werk hatte er noch nicht. \textsc{Olbers} wandte sich in dieser Sache an den Buchhändler \textsc{Perthes} in Hamburg, der zuerst ablehnte, sich dann aber zur Herausgabe des Werkes in \textls[120]{lateinischer} Sprache bereit erklärte (vgl. die Briefe von \textsc{Olbers} an \textsc{Gauss} vom 21./22. April und vom 6./7. Mai 1807). \textsc{Gauss} wurde}
\clearpage\SourceLeaf{172}\HistoricalHead{163}{R}{ZUSATZ ZUR »SUMMARISCHEN ÜBERSICHT«.}\HistoricalFoot{}{21*}
\noindent mit \textsc{Perthes} einig und begann \SourceUncertain{sogleich}{sogle[ink blot]h} mit der Übersetzung (vgl. den Brief an \textsc{Olbers} vom 26. Mai 1807). Im November 1807 begann der Druck (vgl. den Brief an \textsc{Olbers} vom 29. Oktober 1807), der allerdings nur langsam vonstattenging und erst im Juni 1809 vollendet wurde (vgl. den Brief an \textsc{Olbers} vom 27. Juni 1809).

Von der ursprünglichen Handschrift in deutscher Sprache ist nur noch die \textit{Einleitung} vorhanden, die vorstehend abgedruckt ist.

\begin{flushright}\textsc{Brendel}.\end{flushright}

\begin{center}\rule{12em}{0.4pt}\end{center}

\bigskip
\clearpage\endgroup

%% ---- begin parts/varia_33_zusatz_summarische_uebersicht_172b_174a.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{de-native-172b}{}\HistoricalHead{163}{R}{ZUSATZ ZUR »SUMMARISCHEN ÜBERSICHT«.}
\pdfbookmark[0]{33. Zusatz zu der Abhandlung „Summarische Übersicht der zur Bestimmung der Bahnen der beiden neuen Hauptplaneten angewandten Methoden“.}{de-div-varia_33_zusatz_summarische_uebersicht_172b_174a-0}\hypertarget{de-div-varia_33_zusatz_summarische_uebersicht_172b_174a-0}{}\zlabel{de-div-varia_33_zusatz_summarische_uebersicht_172b_174a-0}\begin{center}{\large\bfseries 33. Zusatz zu der Abhandlung „Summarische Übersicht der zur Bestimmung der Bahnen der beiden neuen Hauptplaneten angewandten Methoden“\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Siehe Werke VI, S. 148 ff.}\endgroup.}\end{center}

\begin{center}Beilagen.\end{center}

Verschiedene zur theoretischen Astronomie gehörige Formeln, die bisher nicht bekannt zu sein scheinen.

\begin{center}\rule{5em}{0.4pt}\end{center}

Reduktion der Länge in der Bahn \(=v\) auf die Länge in der Ekliptik \(=\lambda\). Neigung der Bahn \(=i\), Knoten \(=\AscNode\), Breite \(=\beta\).
\[
\begin{aligned}
\sin(v-\lambda) &= \mathrm{tg}\,\tfrac{1}{2}i\,.\,\mathrm{tg}\,\beta\,.\,\cos(v-\AscNode)\\
&= \mathrm{tg}\,\tfrac{1}{2}i\,.\,\sin\beta\,.\,\cos(\lambda-\AscNode).
\end{aligned}
\]
Herr \textsc{Schubert} sucht in seiner \textit{Astronomie}[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{\textsc{Fr. Th. Schubert}, \textit{Theoretische Astronomie}, St. Petersburg und Riga 1798, II. Teil, § 80.]}\endgroup] die \textls[120]{Tangente} der Reduktion, die er durch eine Reihe ausdrücken muss.

\begin{center}\rule{5em}{0.4pt}\end{center}

Für die größte Mittelpunktsgleichung ist Folgendes eine sehr bequeme Näherung, solange die Exzentr[izität] nicht allzu groß ist.

\noindent\hspace*{6em}Exzentrizität \(=\sin\varphi\)\par
\noindent\hspace*{6em}Größte Mittelpunktsgleichung \(=\varphi+e+\tfrac{3}{8}(\varphi-e)\)[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{***)}\footnotetext{Die Handschrift hat, wohl infolge eines Schreibfehlers: \(\varphi+e+\tfrac{3}{8}(\varphi+e)\), vgl. Werke VII, S. 291.]}\endgroup]\par
\noindent\(e\) wird in Sekunden ausgedrückt, d. h. mit 206\,265 multipliziert.

\begin{center}\rule{8em}{0.4pt}\end{center}

Um aus der mittleren Anomalie die wahre \(=A\) zu finden, bediene ich mich stets der indirekten Methode, die ich ungleich bequemer finde
\clearpage\SourceLeaf{173}\HistoricalHead{164}{L}{VARIA.}
\noindent als irgendeine andere. Zumal wenn man viele Örter berechnet, kann man den Unterschied der exzentrischen Anomalie \(=E\) von der mittl[eren] immer auf 1 oder ein paar Sekunden im Voraus wissen. Die gewöhnl[ichen] Formeln wären hier[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Die Anomalien sind vom Aphel gezählt.]}\endgroup]
\[
\begin{aligned}
E&=m-e\sin E\\
\mathrm{tg}\,\text{½}\,A&=\mathrm{tg}\,\text{½}\,E\,.\sqrt{\frac{1-e}{1+e}}=\mathrm{tg}\,\text{½}\,E\,.\,\mathrm{tg}\,(45-\text{½}\,\varphi)\\
r&=\frac{k}{1-e\cos A}\,.
\end{aligned}
\]
\noindent Ich habe die folgenden vorgezogen, teils weil sie bei gleich genau geführter Rechnung schärfer sind oder, um gleiche Schärfe zu erhalten, weniger Genauigkeit in der Rechnung erfordern, teils weil sie bequemer scheinen und wegen der leichten Kontrolle eher vor Rechenfehlern schützen:
\[
\begin{gathered}
E=m-e\sin E,\qquad\frac{r}{a}=1+e\cos E\\
\sin\text{½}\,(E-A)=\frac{\sin E\,.\,\sin\text{½}\,\varphi}{\sqrt{\dfrac{r}{a}}}.
\end{gathered}
\]
Zur Kontrolle dient
\[
\frac{\sin E}{\dfrac{a}{r}}=\frac{\sin A}{\cos\varphi}.
\]
Oben kommt die umgekehrte Aufgabe vor, wo aber \(r\) schon bekannt ist; dort lauten die Formeln so
\[
\sin\text{½}\,(E-A)=\sin A\,.\,\sin\text{½}\,\varphi\,.\sqrt{\frac{r}{k}}\,.
\]
\noindent\hspace*{\parindent}Zur Kontrolle:\qquad\(\begin{aligned}[t]\sin A\cdot\frac{r}{k}&=\frac{\sin E}{\cos\varphi},\\ m&=E+e\sin E.\end{aligned}\)

\bigskip
\begin{center}BEMERKUNGEN.\end{center}
{\small Wie bereits S. 117 bemerkt worden ist, befindet sich im Besitz der Stadtbibliothek zu Bremen eine Handschrift des Aufsatzes »\textit{Summarische Übersicht der zur Bestimmung der beiden neuen Hauptplaneten angewandten Methoden}«, der in der »Monatlichen Correspondenz zur Beförderung der Erd- und Himmelskunde«, September 1809 (Werke VI, S. 148) abgedruckt ist.\par}
\clearpage\SourceLeaf{174}\HistoricalHead{165}{R}{ZUSATZ ZUR »SUMMARISCHEN ÜBERSICHT«.}
\SourceUncertain{Über}{Uber} die Entstehung und das Schicksal dieser Handschrift geben die folgenden Briefstellen Aufschluss: \textsc{Gauss} an \textsc{Olbers} am 6. August 1802: »Ich habe daher einige Stunden darauf verwendet, einen ganz summarischen Abriss derselben zu Papier zu bringen. Sie finden indessen darin alles Wesentliche; was bei der Entwicklung der Rechnung fehlt, werden Sie leicht ergänzen, und was ich sonst noch bei meinen Rechnungen Eigentümliches habe, ist von geringerer Bedeutung. Ich habe, um Sie noch in Rehburg zu treffen, so sehr geeilt, dass ich mir nicht die Zeit genommen habe, es nochmals ins Reine zu schreiben. Sie verzeihen es um des Grundes der Eile willen, dass ich Ihnen also ein bloßes Brouillon schicke, das ich mir künftig einmal, wenn ich an eine ausführliche Bearbeitung denken kann, zurückerbitten werde.« \textsc{Olbers} an \textsc{Gauss} am 2. November 1805: Hier erhalten Sie den vortrefflichen kleinen Aufsatz über die Bestimmung der Planetenbahnen, für den ich nochmals recht herzlich danke, zurück. Zwar hat Herr \textsc{Bessel} ihn für mich abgeschrieben, aber als ein Andenken von Ihrer Hand möchte ich ihn doch gerne, wenn Sie ihn gar nicht mehr brauchen, zurückhaben.« Den Abdruck in der Monatlichen Correspondenz begleitet der Herausgeber, v. \textsc{Lindenau}, mit den Worten: »Als ich vor einiger Zeit die persönliche Bekanntschaft des Hrn. Prof. \textsc{Gauss} zu machen zu Glück hatte, sah ich unter dessen Papieren den hier folgenden, schon vor mehreren Jahren entworfenen und noch nirgends bekannt gemachten Aufsatz, der die frühere Methode des Verfassers zur Bestimmung der Planetenbahnen enthält.«

Die Bremer Handschrift, die uns von dem Direktor der Bremer Stadtbibliothek, Dr. \textsc{Knittermeyer}, freundlichst zur Verfügung gestellt wurde, trägt den Vermerk: »am 21. Februar 1840 durch Herrn Dr. med. \textsc{Wilhelm Olbers} der Bibliothek geschenkt. Nach dessen Erklärung eigenhändig verfertigtes Manuskript des Verfassers Professor \textsc{Gauss}, und Geschenk desselben an Herrn Dr. \textsc{Olbers}. E. \textsc{Meyer}, Bibliothekar.« Ein Vergleich der Handschriften in Verbindung mit den angeführten Briefstellen lässt aber keinen Zweifel, dass es sich hier nicht um die Originalhandschrift von \textsc{Gauss}, sondern um die \textsc{Bessel}sche Abschrift handelt, umso mehr als das Schriftstück sehr sorgfältig und sauber geschrieben ist und keineswegs als ein »bloßes Brouillon« bezeichnet werden kann. Dieses Letztere dürfte vielmehr in den Händen v. \textsc{Lindenaus} geblieben sein. Man vergleiche auch den Aufsatz über \textsc{Gauss}' astronomische Arbeiten, Band XI, 2. Die oben abgedruckten »Beilagen« befinden sich am Schluss der Bremer Handschrift und werden hier zum ersten Mal veröffentlicht.

\hfill\textsc{Brendel}.

\bigskip
\begin{center}\rule{.25\textwidth}{.4pt}\end{center}
\vspace{3\baselineskip}
\clearpage\endgroup

%% ---- begin parts/varia_34_bertrand_174b_176a.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{de-native-174b}{}\HistoricalHead{165}{R}{ZUSATZ ZUR »SUMMARISCHEN ÜBERSICHT«.}
\pdfbookmark[0]{34. Über einen Brief von Gauss an J. Bertrand, betreffend eine Stelle in der Theoria Motus.}{de-div-varia_34_bertrand_174b_176a-0}\hypertarget{de-div-varia_34_bertrand_174b_176a-0}{}\zlabel{de-div-varia_34_bertrand_174b_176a-0}\begin{center}{\Large\bfseries 34.\enspace Über einen Brief von Gauss an J. Bertrand, betreffend eine Stelle\\ in der Theoria Motus.}\end{center}

\begin{center}\rule{.7\textwidth}{.4pt}\\[2pt]
[Comptes rendus de l'Académie des Sciences, Band 40, p. 1082, Paris 1855.\\
Brief von Herrn J. \textsc{Bertrand}.]\\[-2pt]
\rule{.7\textwidth}{.4pt}\end{center}

{\large \{Herr \textsc{Valson}, Professor am Lyzeum in Marseille, hat soeben der Akademie eine interessante Abhandlung zur Beurteilung vorgelegt, über einen Ausnahmefall, den die Methode aufweist, mit deren Hilfe Herr \textsc{Gauss} die Bahn eines}
\clearpage\SourceLeaf{175}\HistoricalHead{166}{L}{VARIA.}
\noindent Planeten bestimmt[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Ein Auszug der Abhandlung von \textsc{Valson}: \textit{Examen de la méthode de M. Gauss pour la détermination des orbites planétaires} .\ .\ .\ .\ .\ . findet sich im gleichen Band der Comptes rendus, p. 1023.]}\endgroup]. Ich hatte diesen Ausnahmefall in einer Vorlesung am Collège de France angegeben, indem ich meine Hörer auf die Stelle der \textit{Theoria motus}, auf die Herr \textsc{Valson} anspielt, als einen bedauerlichen Makel in einem so vollkommenen Werk hinwies.

Da ich kurz darauf Gelegenheit hatte, an Herrn \textsc{Gauss} zu schreiben, glaubte ich, ihm die Zweifel vorlegen zu dürfen, die mir an der Richtigkeit des Paragraphen 160 seines Buches gekommen waren. Der berühmte Mathematiker hatte die Güte, auf meinen Einwand mit einem Brief vom 22. Januar 1855 zu antworten. Ich glaube, der Akademie eine Stelle aus diesem Brief mitteilen zu sollen, der vielleicht der letzte ist, den \textsc{Gauss} geschrieben hat.\}

».\ .\ .\ .\ . Sie erwähnen Bedenken wegen eines Ausnahmefalls in der \textit{Theoria motus corporum coelestium}, in dem die in diesem Werk dargelegten Methoden nicht mehr anwendbar sind. Ich spreche[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Werke VII, S. 217].}\endgroup] von dem Fall, in dem eine Bahn aus drei geozentrischen Orten bestimmt werden soll, deren dritter mit dem ersten zusammenfällt. Wie konnten Sie mir die absurde Vorstellung unterstellen, dass in diesem Fall die Bahn \textls[120]{an sich} unbestimmt würde? An der angeführten Stelle ist nur von der Lösung der Aufgabe die Rede: \textls[120]{eine erste Näherung zu finden}, und es ist sonnenklar, dass in diesem Fall die allgemeine Methode nichts liefert; aber es ist darum nicht weniger wahr, dass die \textls[120]{Daten} die Bahn nicht unbestimmt lassen würden, und die Aufgabe, sie zu bestimmen, wäre für die Theorie von großem Interesse, wenn auch vielleicht von ziemlich geringem für die Praxis; zumindest vermute ich, dass es im Allgemeinen zwei wenig voneinander verschiedene Lösungen gibt, die von den unvermeidlichen Fehlern der Beobachtungen enorm beeinflusst sind.

Ich erhielt Ihren Brief zu einer Zeit, als mein Gesundheitszustand sehr kränklich war, was mich dazu brachte, die Antwort von Woche zu Woche aufzuschieben; aber meine Hoffnungen auf eine baldige Genesung haben sich nicht erfüllt; im Gegenteil, da sich meine Gesundheit mehr und mehr verschlechtert, glaubte ich, nicht länger zögern zu dürfen, mich von einer völlig ungerechten Anschuldigung zu reinigen.«

\{Man sieht an diesen letzten Zeilen, welche Bedeutung Herr \textsc{Gauss} dem beimaß, nicht einmal eines leichten Fehlers verdächtigt zu werden, der sich zudem auf einen
\clearpage\SourceLeaf{176}\HistoricalHead{167}{R}{GAUSS AN BERTRAND.\quad GAUSS AN STRUVE.}
\noindent nebensächlichen Punkt seines Werkes bezog. Diese Sorge ist bei einem so herausragenden Mann keineswegs überraschend. Herr \textsc{Gauss} zeichnete sich nämlich unter den Mathematikern ersten Ranges durch die Sorgfalt aus, mit der er stets nur lange durchdachte Werke der Öffentlichkeit übergab. Obwohl man also weiß, dass Versehen im Einzelnen der Bewunderung, die sein seltenes Genie einflößte, keinen Abbruch getan hätten, begreift man doch, dass er darauf bedacht war, zu dem Verdienst, so viele unsterbliche Arbeiten geschaffen zu haben, das viel geringere, wenn auch sehr seltene Verdienst hinzuzufügen, sich niemals geirrt zu haben.\}

\bigskip\bigskip
\begin{center}BEMERKUNG.\end{center}
\begingroup\small
In einem »Paris 2 mai 1877« datierten Brief schreibt J. \textsc{Bertrand} an E. \textsc{Schering}: »Ich selbst habe drei Briefe von C. F. \textsc{Gauss} erhalten, aber zwei davon sind beim Brand während der Kommune 1871 verbrannt, zusammen mit einem an \textsc{Arago} gerichteten Brief, der sich in meinen Händen befand. Einer der drei an mich gerichteten Briefe befindet sich in den Händen von Herrn \textsc{Chasles}, dem ich ihn gegeben habe, aber er hat ihn noch nicht wiedergefunden, und im Alter von 84 Jahren lässt ihn sein Gedächtnis oft im Stich. Sobald er ihn wiedergefunden hat, werde ich mich beeilen, Ihnen eine Abschrift davon zu schicken. Einer der Briefe, die \textsc{Gauss} mir zu schreiben die Ehre erwiesen hat, ging seinem Tod nur um wenige Wochen voraus und bezog sich auf ein Versehen, das ich in der \textit{theoria motus corporum coelestium} bemerkt zu haben glaubte und gegen das er energisch protestiert. Ich habe ihn in die comptes rendus de l'académie des sciences Band 40, 1855 aufgenommen und dabei nur weggelassen, was sich nicht auf die Wissenschaft bezog.«

Hieraus geht mit ziemlicher Sicherheit hervor, dass die Handschrift des Briefes, den \textsc{Gauss} am 22. Januar 1855 an \textsc{Bertrand} gerichtet hatte, zu denen gehört, die beim Brand im Jahr 1871 vernichtet worden sind. Dies wird auch in einer Mitteilung des Sohnes von J. \textsc{Bertrand}, Colonel J. \textsc{Bertrand}, an N. E. \textsc{Nörlund} vom 12. Juli 1927 als sehr wahrscheinlich bezeichnet.

\begin{flushright}\textsc{Brendel}.\quad \textsc{Schlesinger}.\hspace*{2em}\end{flushright}
\par\endgroup

\bigskip
\begin{center}\rule{6em}{0.3pt}\end{center}
\bigskip\bigskip
\clearpage\endgroup

%% ---- begin parts/varia_35_struve_176b_178.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{de-native-176b}{}\HistoricalHead{167}{R}{GAUSS AN BERTRAND.\quad GAUSS AN STRUVE.}
\pdfbookmark[0]{35. Ein Brief von Gauss an W. v. Struve.}{de-div-varia_35_struve_176b_178-0}\hypertarget{de-div-varia_35_struve_176b_178-0}{}\zlabel{de-div-varia_35_struve_176b_178-0}\begin{center}\textbf{\large 35.\quad Ein Brief von Gauss an W. v. Struve.}\end{center}
\begin{flushright}Göttingen, 2. März 1820.\hspace*{2em}\end{flushright}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent Der nächste Zweck meines heutigen Schreibens ist, Sie zur Teilnahme an gewissen Mondbeobachtungen einzuladen, die ich mit den Herren \textsc{En[c]ke}, \textsc{Nicolai} und \textsc{Soldner} verabredet habe und die auch bereits seit einiger Zeit im Gange sind. Wir vergleichen die Rektaszension des Mondes mit verab-
\clearpage\SourceLeaf{177}\HistoricalHead{168}{L}{VARIA.}
\noindent redeten nahestehenden Sternen, um die Längendifferenzen unserer Sternwarten hierdurch zu bestimmen. Obgleich die Bestimmung von einem Tag derjenigen, die durch eine gut beobachtete Sternbedeckung erhalten wird, an Genauigkeit nicht ganz gleichkommt, so hat doch dagegen jenes Verfahren wiederum mehrere bedeutende Vorzüge vor dem anderen: die Unabhängigkeit von nicht ganz ins Reine gebrachten Rechnungselementen und von den doch an vielen Stellen sehr beträchtlichen Ungleichheiten des Mondrandes, und die Leichtigkeit, mit der man im Besitz eines guten Mittagsfernrohrs in kurzer Zeit nach jenem Verfahren eine große Menge von Bestimmungen erhalten kann. Bisher haben wir uns fast ganz auf den ersten Mondrand beschränkt, in den Sommermonaten werden wir aber auch einige Nächte nach dem Vollmond hinzunehmen. Um Ihr Vertrauen in diese Methode zu gewinnen, teile ich Ihnen von den bisher berechneten Unterschieden die zwischen Göttingen und Mannheim und die zwischen Göttingen und Bogenhausen mit:
\begin{center}
Längenunterschied\\[2pt]
\begin{tabular}{rlrcr@{\hspace{4em}}lrcr}
\multicolumn{5}{c}{Göttingen-Mannheim} & \multicolumn{4}{c}{Bogenhausen-Göttingen}\\
1819 & Sept. & 28 & . . . . & \(353\overset{\prime\prime}{,}5\) & Sept. & 28 & . . . . & \(399\overset{\prime\prime}{,}2\)\\
 & Oct. & 1 & . . . . & 357,1 & Oct. & 1 & . . . . & 403,7\\
 & & 2 & . . . . & 354,0 & & 2 & . . . . & 406,7\\
1820 & Jan. & 22 & . . . . & 355,4 & Jan. & 21 & . . . . & 404,9\\
 & & 23 & . . . . & 347,9 & & 23 & . . . . & 406,1\\
 & & 24 & . . . . & 354,0 & & 24 & . . . . & 401,7\\
 & & 25 & . . . . & 351,2 & & 25 & . . . . & 406,7\\
 & Febr. & 22 & . . . . & 357,2 & & 26 & . . . . & 400,8\\\cline{6-9}
 & & 23 & . . . . & 354,1 & \multicolumn{2}{r}{Mittel} & . . . . & 403,7\\\cline{2-5}
 & \multicolumn{2}{r}{Mittel} & . . . . & 353,5 & & & & \\
\end{tabular}
\end{center}
\noindent Sie sehen, dass bei Mannheim der größte Unterschied vom Mittel nur \(5\overset{\prime\prime}{,}6\) und bei Bogenhausen nur \(4\overset{\prime\prime}{,}5\) beträgt; jener setzt einen Unterschied der in Göttingen und Mannheim beobachteten Aszensionaldifferenzen, wenn sie auf einen Zeitpunkt reduziert wären, von \(3''\) Bogen voraus, sodass jeder Beobachter sich nur um \(0\overset{\prime\prime}{,}75\) in Bogen bei Mond und Sternen in entgegengesetztem Sinn geirrt zu haben braucht, um dies zu erklären.

Ich schicke Ihnen beiliegend das Verzeichnis der von Herrn \textsc{Nicolai} für die Monate März und April ausgewählten Sterne und hoffe, dass es früh
\clearpage\SourceLeaf{178}\HistoricalHead{169}{R}{GAUSS AN STRUVE.}\HistoricalFoot{XII.}{22}
\noindent genug in Dorp[a]t ankommen wird, dass Sie, wenn Sie überhaupt Lust dazu haben, auch noch die ersteren, wenigstens zum Teil, werden beobachten können. Auch \textsc{Bessel} schicke ich dieses Verzeichnis. Für May und Junius wird demnächst auch H[er]r \textsc{En}[c]\textsc{ke} die Sterne auswählen. H[er]r \textsc{Nicolai} hat bisher die Arbeit der Berechnung der angestellten Beobachtungen übernommen, und Sie können künftig die Ihrigen an ihn oder an mich oder H[er]rn \textsc{En}[c]\textsc{ke} einsenden. Das Verzeichnis ist übrigens selbsterklärend; die Zahlen der ersten Spalte enthalten die ungefähre AR. des ersten Mondrandes für Göttingen; bei Ihnen wird sie ein paar Zeitminuten kleiner sein. Vielleicht setzen wir ein ähnliches Verzeichnis für alle Monate des Jahres 1821 in das nächste astronomische Jahrbuch, um die Mühe des häufigen Abschreibens zu ersparen und vielleicht noch einige andere Astronomen zur Teilnahme zu veranlassen. Bei der Einsendung Ihrer Beobachtungen können Sie die Reduktionen, die von der Stellung des Instruments u[nd] dem Gang der Uhr abhängen, selbst vornehmen, sodass nur die \textls[120]{Unterschiede} der wahren Kulminationszeiten nach wahrer Sternzeit angegeben werden; Sie werden aber gebeten, bei jedem Stern u[nd] beim Mond die Anzahl der Fäden anzugeben; beim Mond selbst werden Sie, sofern es irgend möglich ist, versuchen, keinen Faden zu verfehlen, weil die Reduktion der einzelnen Fäden sonst leicht eine gewisse Unsicherheit behält, da die dazu nötigen Elemente mit der Genauigkeit, wie sie hierzu erforderlich sind, nicht ohne einige Weitläufigkeit erhalten werden können.

\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .

\begin{flushright}
Hochachtungsvoll\hspace*{9em}\\
Ihr ganz ergebenster\hspace*{1em}\\
C. F. \textsc{Gauss}.\hspace*{3em}
\end{flushright}

\begin{center}\rule{8em}{.4pt}\end{center}
\clearpage\endgroup

%% ---- begin parts/varia_36_chronometer_179_181a.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{179}\HistoricalHead{170}{L}{VARIA.}
\pdfbookmark[0]{36. Prüfung eines von dem Uhrmacher Herrn I. C. Hanneke in Bremerlehe angefertigten Chronometers.}{de-div-varia_36_chronometer_179_181a-0}\hypertarget{de-div-varia_36_chronometer_179_181a-0}{}\zlabel{de-div-varia_36_chronometer_179_181a-0}\begin{center}\textbf{\large 36. Prüfung eines von dem Uhrmacher Herrn I. C. Hanneke in Bremerlehe angefertigten Chronometers.}\end{center}
\begin{center}\rule{.6\textwidth}{.4pt}\\[2pt]
{\small [Mittheilungen des Gewerbe-Vereins für das Königreich Hannover,\\ Jahrgang 1844—1845, Hannover 1845, S. 63.]}\\[-2pt]
\rule{.6\textwidth}{.4pt}\end{center}

\{Dieses Chronometer, das oben in der Rubrik »Angelegenheiten des Vereins« erwähnt wurde, ist von H[er]rn Hofrat \textsc{Gauss} in Göttingen auf seinen Gang untersucht worden, der darüber folgenden Bericht erstattete:\}

Ich beehre mich, beiliegend das mit den nötigen Erläuterungen versehene Register über den Gang des von \textsc{Hanneke} in Bremerlehe angefertigten Chronometers zu übersenden. Da die Vergleichungen einen Zeitraum von fast zweieinhalb Monaten umfassen, scheint es nicht nötig, sie noch länger fortzusetzen.

Es ergibt sich daraus, dass der Gang des Chronometers unmittelbar nach seiner Ankunft fast genau mittlere Zeit hielt, sich aber fortwährend, solange es in \textls[120]{geheiztem} Raum aufbewahrt wurde, beschleunigte, so dass die Uhr zuletzt täglich 8 bis 9 Sekunden gewann. In \textls[120]{nicht geheiztem} Raum zeigte sich der Gang sofort um ein paar Sekunden langsamer und wurde dann täglich langsamer, so dass er am Schluss ungefähr wieder auf den ursprünglichen, der mittleren Zeit entsprechenden Gang zurückgekommen war.

Es ist also zwar nicht zu verkennen, dass das Chronometer während dieser Zeit nicht geleistet hat, was Chronometer von \textls[120]{erster} Güte von den ersten Künstlern wie \textsc{Kessels}, \textsc{Dent} u. a. leisten, die aber bekanntlich auch einen etwa dreimal so hohen Preis haben wie den, welchen \textsc{Hanneke} für sein Chronometer angesetzt hat; allein die \textls[120]{Allmählichkeit} der Veränderungen des Ganges lässt einerseits vermuten, dass daran nicht so sehr das Werk als eine äußere Ursache, und wahrscheinlich hauptsächlich das Öl, schuld ist; andererseits aber ist ein Chronometer, das solche doch immer geringe und ohne Sprünge ganz allmählich eintretende Veränderungen des Ganges zeigt, für die meisten Anwendungen fast ebenso brauchbar wie ein noch vollkommeneres, selbst für die nautischen Anwendungen, wenn nur die eigentlich chronometrischen Längenbestimmungen nach größeren Zeitintervallen ausgenommen werden.

Es wäre daher dem tüchtigen Künstler wohl eine Ermutigung zu wünschen.
\clearpage\SourceLeaf{180}\HistoricalHead{171}{R}{PRÜFUNG EINES CHRONOMETERS.}\HistoricalFoot{}{22\textsuperscript{*}}
\providecommand{\TableBetween}[1]{\raisebox{-.5\normalbaselineskip}[0pt][0pt]{#1}}
\begin{center}{\large Register über Stand und täglichen Gang eines Chronometers von \textsc{Hanneke}.}\end{center}
\begin{center}\small
\begin{tabular}{lr|r@{\ }r|r@{\hspace{\tabcolsep}\vrule width 1.2pt\hspace{\tabcolsep}}lr|r@{\ }r|r}
\hline\hline
\multicolumn{2}{c|}{\begin{tabular}{@{}c@{}}{\scriptsize 1844}\\[6pt] Mittag\end{tabular}} & \multicolumn{2}{c|}{\begin{tabular}{@{}c@{}}Stand gegen\\ mittlere\\ Göttinger\\ Zeit\end{tabular}} & \begin{tabular}{@{}c@{}}Täglicher\\[6pt] Gang\end{tabular} & \multicolumn{2}{c|}{\begin{tabular}{@{}c@{}}{\scriptsize 1844}\\[6pt] Mittag\end{tabular}} & \multicolumn{2}{c|}{\begin{tabular}{@{}c@{}}Stand gegen\\ mittlere\\ Göttinger\\ Zeit\end{tabular}} & \begin{tabular}{@{}c@{}}Täglicher\\[6pt] Gang\end{tabular}\\
\hline\hline
Januar & 12 & $-9'$ & $11\overset{\prime\prime}{.}2$ & \TableBetween{$+0''5$} & Februar & 17 & $-6'$ & $52\overset{\prime\prime}{.}9$ & \TableBetween{$+6''5$}\\
 & 13 & 9 & 10.7 & \TableBetween{0.0} & & 18 & 6 & 46.4 & \TableBetween{6.0}\\
 & 14 & 9 & 10.7 & \TableBetween{0.8} & & 19 & 6 & 40.4 & \TableBetween{6.2}\\
 & 15 & 9 & 9.9 & \TableBetween{0.7} & & 20 & 6 & 34.2 & \TableBetween{6.4}\\
 & 16 & 9 & 9.2 & \TableBetween{0.9} & & 21 & 6 & 27.8 & \TableBetween{7.7}\\
 & 17 & 9 & 8.3 & \TableBetween{2.3} & & 22 & 6 & 20.1 & \TableBetween{6.6}\\
 & 18 & 9 & 6.0 & \TableBetween{3.3} & & 23 & 6 & 13.5 & \TableBetween{7.0}\\
 & 19 & 9 & 2.7 & \TableBetween{3.0} & & 24 & 6 & 6.5 & \TableBetween{8.3}\\
 & 20 & 8 & 59.7 & \TableBetween{3.1} & & 25 & 5 & 58.2 & \TableBetween{7.2}\\
 & 21 & 8 & 56.6 & \TableBetween{3.6} & & 26 & 5 & 51.0 & \TableBetween{7.3}\\
 & 22 & 8 & 53.0 & \TableBetween{3.7} & & 27 & 5 & 43.7 & \TableBetween{5.9}\\
 & 23 & 8 & 49.3 & \TableBetween{3.8} & & 28 & 5 & 37.8 & \TableBetween{6.4}\\
 & 24 & 8 & 45.5 & \TableBetween{3.8} & & 29 & 5 & 31.4 & \TableBetween{7.4}\\
 & 25 & 8 & 41.7 & \TableBetween{3.9} & März & 1 & 5 & 24.0 & \TableBetween{6.3}\\
 & 26 & 8 & 37.8 & \TableBetween{4.1} & & 2 & 5 & 17.7 & \TableBetween{7.4}\\
 & 27 & 8 & 33.7 & \TableBetween{4.1} & & 3 & 5 & 10.3 & \TableBetween{7.5}\\
 & 28 & 8 & 29.6 & \TableBetween{4.2} & & 4 & 5 & 2.8 & \TableBetween{7.7}\\
 & 29 & 8 & 25.4 & \TableBetween{4.4} & & 5 & 4 & 55.1 & \TableBetween{7.6}\\
 & 30 & 8 & 21.0 & \TableBetween{4.4} & & 6 & 4 & 47.5 & \TableBetween{7.5}\\
 & 31 & 8 & 16.6 & \TableBetween{4.4} & & 7 & 4 & 40.0 & \TableBetween{7.7}\\
Februar & 1 & 8 & 12.2 & \TableBetween{4.6} & & 8 & 4 & 32.3 & \TableBetween{8.2}\\
 & 2 & 8 & 7.6 & \TableBetween{4.9} & & 9 & 4 & 24.1 & \TableBetween{8.9}\\
 & 3 & 8 & 2.7 & \TableBetween{4.9} & & 10 & 4 & 15.2 & \TableBetween{8.4}\\
 & 4 & 7 & 57.8 & \TableBetween{4.7} & & 11 & 4 & 6.8 & \TableBetween{8.0}\\
 & 5 & 7 & 53.1 & \TableBetween{4.9} & & 12 & 3 & 58.8 & \TableBetween{8.2}\\
 & 6 & 7 & 48.2 & \TableBetween{4.3} & & 13 & 3 & 50.6 & \TableBetween{5.5}\\
 & 7 & 7 & 43.9 & \TableBetween{4.9} & & 14 & 3 & 45.1 & \TableBetween{4.7}\\
 & 8 & 7 & 39.0 & \TableBetween{5.1} & & 15 & 3 & 40.4 & \TableBetween{4.5}\\
 & 9 & 7 & 33.9 & \TableBetween{5.3} & & 16 & 3 & 35.9 & \TableBetween{3.8}\\
 & 10 & 7 & 28.6 & \TableBetween{4.8} & & 17 & 3 & 32.1 & \TableBetween{3.6}\\
 & 11 & 7 & 23.8 & \TableBetween{4.9} & & 18 & 3 & 28.5 & \TableBetween{3.3}\\
 & 12 & 7 & 18.9 & \TableBetween{5.2} & & 19 & 3 & 25.2 & \TableBetween{2.6}\\
 & 13 & 7 & 13.7 & \TableBetween{4.8} & & 20 & 3 & 22.6 & \TableBetween{2.3}\\
 & 14 & 7 & 8.9 & \TableBetween{5.5} & & 21 & 3 & 20.3 & \TableBetween{1.3}\\
 & 15 & 7 & 3.4 & \TableBetween{4.9} & & 22 & 3 & 19.0 & \TableBetween{0.0}\\
 & 16 & 6 & 58.5 & \TableBetween{5.6} & & 23 & 3 & 19.0 & \TableBetween{0.5}\\
 & 17 & 6 & 52.9 & & & 24 & 3 & 18.5 & \\
\end{tabular}
\end{center}
\clearpage\SourceLeaf{181}\HistoricalHead{172}{L}{VARIA.}
Bemerkungen.\quad Das Chronometer wurde jeden Tag zweimal, nämlich vormittags um 9 Uhr und nachmittags um 3 Uhr, verglichen: Das Mittel aus beiden Vergleichungen ist in der vorstehenden Tafel als der Stand am Mittag angesetzt. Das Minuszeichen (\(-\)) beim Stand bedeutet, dass das Chronometer während des ganzen Zeitraums gegenüber der mittleren Zeit der Sternwarte \textls[120]{zurück} war; das Pluszeichen (\(+\)) beim Gang hingegen, dass es \textls[120]{schneller} ging als nach mittlerer Zeit.

Während der ersten zwei Monate, oder genauer bis zum Mittag des 13. März, wurde das Chronometer in einem geheizten Zimmer aufbewahrt, und die Temperatur an dem Platz, wo es stand, wird immer nahe auf \(15^0\) Reaumur zu schätzen sein, mit Ausnahme der späteren Nachtstunden, in denen sie einige Grade tiefer gesunken sein mag. In eine tiefere Temperatur kam das Chronometer nur während der wenigen Minuten, in denen es zur Vergleichung mit der Hauptuhr der Sternwarte in diese gebracht wurde.

Vom 13. März an blieb das Chronometer hingegen ununterbrochen in der Sternwarte, wo sich die Temperatur während des betreffenden Zeitraums (bis 24. März) immer sehr nahe auf \(3^0\) gehalten hat.

Aufgezogen wurde das Chronometer jeden Tag zur gleichen Stunde.

\bigskip
\begin{center}\rule{.22\textwidth}{.4pt}\end{center}
\bigskip\bigskip\Needspace{13\baselineskip}
\clearpage\endgroup

%% ---- begin parts/varia_37_dangos_181b_185.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{de-native-181b}{}\HistoricalHead{172}{L}{VARIA.}
\pdfbookmark[0]{37. Über den d'Angosschen Kometen.}{de-div-varia_37_dangos_181b_185-0}\hypertarget{de-div-varia_37_dangos_181b_185-0}{}\zlabel{de-div-varia_37_dangos_181b_185-0}\begin{center}{\large\textbf{37.\quad Über den d'Angosschen Kometen.}}\end{center}
\begin{center}[1.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}, Göttingen den 30. Mai 1846.\end{center}
\begin{center}\rule{.75\textwidth}{.4pt}\\[1pt]
{\footnotesize Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher}, V, Altona 1863, S. 163, 159.}\\[-4pt]
\rule{.75\textwidth}{.4pt}\end{center}
\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\ .\ Seit langer Zeit habe ich vielfach erfahren, dass bei brieflichen Diskussionen über Streitfragen selten etwas anderes herauskommt als der Verdruss, Zeit und Mühe verschwendet zu haben.\ .\ .\ .\ .\ .\ Eine mir unvergessliche Ausnahme machte unser \textsc{Olbers}, mit dem ich sehr oft solche kleinen Scharmützel gehabt habe, die jedes Mal (ausgenommen den Fall von \textsc{Dangos} Betrug, den
\clearpage\SourceLeaf{182}\HistoricalHead{173}{R}{ÜBER DEN D'ANGOSSCHEN KOMETEN.}
\noindent\textsc{Olbers} als durch \textsc{Encke} \textls[120]{erwiesen} ansah, ich nur als auf einen gewissen Grad von Wahrscheinlichkeit gebracht, \textls[120]{weit} entfernt von Gewissheit\ .\ .\ .\ .\ .) auf befriedigende Weise zum Ziel kamen.\ .\ .\ .\ .\ .

\bigskip\Needspace{13\baselineskip}
\begin{center}[2.]\end{center}
\begin{center}\rule{.6\textwidth}{.3pt}\\[2pt]{\small Astronomische Nachrichten, Bd. 66, 1866, Nr. 1574, Spalte 219---222.}\\[-4pt]\rule{.6\textwidth}{.3pt}\end{center}
\begin{center}\textls[120]{Schreiben von Herrn C.} \textsc{Behrmann} \textls[120]{an den Herausgeber.}\end{center}
\{In N. 1555 der Astron. Nachrichten[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Astronomische Nachrichten, Bd. 65, herausgegeben von C. A. F. \textsc{Peters}, 1865, Spalte 288---296.]}\endgroup] findet sich ein Aufsatz über den zweiten Kometen von 1784 von Herrn Prof. \textsc{d'Arrest}. In einer Anmerkung[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{a. a. O. Spalte 295, 296.]}\endgroup] erwähnen Sie die \textsc{Gauss}sche Ansicht, wie er sich in einem Brief an \textsc{Schumacher}[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{Siehe die vorstehend unter 1. abgedruckte Briefstelle.]}\endgroup] in dieser Sache geäußert hat. Es wird Ihnen und den Lesern der Astronomischen Nachrichten vielleicht angenehm sein, im folgenden kleinen Aufsatz etwas Näheres über die \textsc{Gauss}sche Ansicht zu erfahren. Diese Schrift stammt aus dem letzten Jahrzehnt seines Lebens und scheint ganz für den Druck oder für eine sonstige Mitteilung fertig zu sein; irgendein unbekannter Umstand muss ihn von der Veröffentlichung abgehalten haben. Ich teile Ihnen das Manuskript hier wörtlich mit:\}

\begin{center}\textbf{Über den Dangosschen Kometen.}\end{center}
In von \textsc{Zachs} Correspondance Astronomique T. 4 p. 456\,ff. hat \textsc{Encke} gezeigt[\begingroup\GaussNewcommand{\thefootnote}{\textdagger)}\footnotemark\GaussNewcommand{\thefootnote}{[\textdagger)}\footnotetext{\textit{Imposture astronomique grossière du Chevalier D'Angos.} Dévoilée par J. F. \textsc{Encke} à Gotha. Correspondance astronomique, géographique, hydrographique et statistique du \textsc{Baron de Zach}, vol. IV, 1820, S. 456---469, Notes S. 470---474. Der Teil des \textsc{Encke}schen Aufsatzes, der einen Brief von \textsc{Olbers} wiedergibt, ist abgedruckt in \textsc{Olbers} \textit{Werken} Bd. I, 1894, S. 185---189. Vgl. auch ebenda, S. 189, 190.]}\endgroup], dass, um \textsc{Dangos} angebliche Beobachtungen mit dessen parabolischen Elementen in Übereinstimmung zu bringen, ein allgemeiner Rechenfehler vorausgesetzt werden müsse, der alle Distanzen des Kometen von der Sonne zehnfach vergrößert habe.

\textsc{Encke} führt zugleich seine vergeblichen Versuche an, die Beobachtungen durch eine parabolische, elliptische oder hyperbolische Bahn zu erklären, und zieht daraus den Schluss, dass die Beobachtungen gar nicht gemacht, sondern
\clearpage\SourceLeaf{183}\HistoricalHead{174}{L}{VARIA.}
\noindent die Positionen nur nach willkürlich angenommenen Elementen berechnet und, zum Unglück des Fälschers, unrichtig berechnet worden seien.

Infolge dieser Diskussion hat \textsc{Olbers} in seinem 18.. gedruckten Kometenverzeichnis[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textit{Astronomische Abhandlungen} herausg. von \textsc{Schumacher} I, 1823, S. 50.]}\endgroup] den in Rede stehenden Kometen als eine schändliche Erdichtung des Ritters \textsc{d'Angos} bezeichnet, welcher Ausdruck auch wörtlich in \textsc{Galles} Kometentafel von 1847 übernommen ist.

Ich gestehe, dass mir durch das, was von \textsc{Enckes} Untersuchung \textls[120]{vorliegt}, eine solche vernichtende Brandmarkung eines längst verstorbenen Astronomen nie hinreichend gerechtfertigt erschienen ist. Immerhin mag durch jene, zumal in Verbindung mit anderen aus \textsc{d'Angos} Persönlichkeit geschöpften Umständen, ein solches Urteil auf einen überaus hohen Grad von Wahrscheinlichkeit gebracht sein. Aber um es mit so schneidender Entschiedenheit aussprechen zu können, musste doch die absolute Unmöglichkeit, die bekannt gemachten Beobachtungen durch eine wirkliche Bahn bei richtiger Rechnung zu erklären, erst in ein \textls[120]{viel} helleres Licht gerückt sein, als es durch \textsc{Enckes} Aufsatz geschehen ist.

Dass \textsc{d'Angos} Elemente dies nicht leisten, kann als gewiss betrachtet werden, und \textsc{Enckes} Nachweis eines Rechenfehlers darf gar nicht bezweifelt werden. Aber \textls[120]{das} ist gar kein Beweis für eine Erdichtung, sondern nur ein Indiz. Denn in der Tat, wie oft hat man wahre Fakten durch falsche Hypothesen erklärt. Weist man in einer solchen Erklärung einen wesentlichen Fehlschluss nach, so folgt daraus zunächst nur die Verwerflichkeit der Hypothese\SourceUncertain{,}{.} und noch nicht die der Tatsachen selbst. Um diese für erdichtet erklären zu können, muss erst ihre Unverträglichkeit mit feststehenden Wahrheiten nachgewiesen werden.

Alles, was \textsc{Encke} von seinen in dieser Absicht geführten Rechnungen mitteilt, besteht nur in der Andeutung von 5 verschiedenen von ihm berechneten Bahnen, wobei er für die Distanz von der Erde am 15. April die Werte 0,42, \SourceUncertain{0,25}{0.25}, 0,15, 0,051, 0,0013 nacheinander annimmt und dazu solche korrespondierenden Distanzen für den 29. April bestimmt, dass der an die Positionen dieser beiden Tage sich anschließende Kegelschnitt die Länge des 22. April darstellt; die Abweichungen in der Breite werden in diesen 5 Bahnen 16, 14, 13, 12, \(2\tfrac{1}{2}\) Minuten. Die beiden ersten Bahnen sind Hyperbeln, die drei
\clearpage\SourceLeaf{184}\HistoricalHead{175}{R}{ÜBER DEN D'ANGOSSCHEN KOMETEN.}
\noindent letzten Ellipsen. Dass eine Bahn mit so großer Annäherung an die Erde wie die letzte unzulässig ist, mag durch das, was \textsc{Encke} darüber beibringt, als hinreichend erwiesen erscheinen. Wenn er aber sagt, »dass aus jener Übersicht hervorgehe, dass mit Vergrößerung der Distanz auch der Fehler in der Breite zunehme«, so ist doch klar, dass dieser Schluss nur so weit gültig ist, wie die Versuche reichen, und man bleibt ganz im Ungewissen, ob nicht bei weiterer Vergrößerung der Distanz jener Breitenfehler wieder abnehmen und vielleicht bei irgendeiner Distanz auf 0 kommen könnte.

Um hierüber bessere Einsicht zu erlangen, habe ich Herrn \textsc{Gould} veranlasst, eine unabhängige Bahnbestimmung nach der allgemeinen Methode zu versuchen. Seine auf die Beobachtungen vom 10., 16., 22. April gegründete Rechnung führte zu der Hauptgleichung:
\[
(9.9616862)\sin z^4=\sin(z+19^0\,37'\,39''12)
\]
\noindent welche nur die beiden reellen Lösungen zulässt:
\[
\begin{aligned}
z&=159^0\,35'\,51''646\\
z&=340\quad 57\quad 57{,}288
\end{aligned}
\]
\noindent beide unbrauchbar, da \(\delta'=100^0\,35'\,16''21\).

Die Größe \(\frac{\sin z^4}{\sin(z+19^0\,37'\,39''1)}\) hat einen Maximalwert bei \(z=97^0\,12'\,31''\), dessen Logarithmus \(=0{,}03\).

Es fehlt demnach nicht viel daran, dass hier noch eine oder zwei reelle Wurzeln auftreten, die eben der großen Annäherung an die Erde entsprechen würden.

Was die Hypothese \textls[120]{großer} Distanzen betrifft, so dient Folgendes dazu, sie ins Licht zu setzen. Bei solchen müsste die geozentrische Bahn gegen den hel[iozentrisch]en Ort der Erde konkav sein; sie ist aber den Beobachtungen zufolge konvex. Der größte Kreis durch die Orte vom 10. und 22. April trifft die Ekliptik in \(270^0\,33'\,58''\) mit Neigung \(42^0\,56'\,23''\). Die Breite in diesem größten Kreis bei Länge \(296^0\,48'\,41''\) wird \(30^0\,36'\,56''\), also Fehler \(-5'\,5''\).

Ein größter Kreis durch die Orte vom 10. April und 1. Mai trifft die Ekliptik in \(270^0\,57'\,24''21\) mit Neigung \(43^0\,4'\,32''57\), log tang \(\ldots\) 9,9708064. Für die Längen der übrigen Tage werden die korrespondierenden Breiten in diesem größten Kreis:
\clearpage\SourceLeaf{185}\HistoricalHead{176}{L}{VARIA.}
\begin{center}
$
$
\end{center}
Der Ort der Erde war (nach Herrn \textsc{Gould}):
\begin{center}
$%
$
\end{center}
\noindent woraus also ersichtlich ist, dass die Konvexität der geozentrischen Bahn dem heliozentrischen Ort der Erde zugekehrt war.

Nimmt man an, die Bahn sei geradlinig in unendlicher Entfernung, die die Längen vom 10., 22., 31., darstellt, so ist Perihel:
\begin{center}April 18,65700, in Arg. der Breite \(43^0\,24'\,44''\).\end{center}
\noindent Für eine andere Zeit: \(\mathrm{tang}\,v=[8{,}64187]\,(t-18{,}65700)\).
\begin{center}
$%
$
\end{center}
Göttingen, 1866 Febr. 10.
\begin{flushright}C. \textsc{Behrmann}.\end{flushright}
\begin{center}\rule{12em}{0.4pt}\end{center}
\clearpage\endgroup

%% ---- begin parts/varia_38_antrittsvorlesung_186_208.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{186}\HistoricalHead{177}{R}{ASTRONOMISCHE ANTRITTSVORLESUNG.}\HistoricalFoot{XII.}{23}
\pdfbookmark[0]{38. Astronomische Antrittsvorlesung.}{de-div-varia_38_antrittsvorlesung_186_208-0}\hypertarget{de-div-varia_38_antrittsvorlesung_186_208-0}{}\zlabel{de-div-varia_38_antrittsvorlesung_186_208-0}\begin{center}\textbf{38. Astronomische Antrittsvorlesung.}\end{center}
Es wird nicht unzweckmäßig sein, --- wenn ich gleich bei Eröffnung dieser Vorlesungen den Gesichtspunkt erkläre, unter dem ich sie betrachte\SourceUncertain{.}{,} damit Sie im Voraus wissen, was Sie davon zu erwarten haben. Die Kenntnisse, deren Gesamtheit die Astronomie ausmacht, sind der Ertrag von mehr als 2000jährigen Arbeiten über einen der allerreichhaltigsten Gegenstände des menschlichen Wissens, wobei die ersten Köpfe aller Zeiten alle Ressourcen des Genies und des Fleißes aufgeboten haben: Selten oder nie hat man in diesem großen Unternehmen \textls[120]{Rückschritte} gemacht; sogar die dunklen Jahrhunderte des Mittelalters, in denen die Wissenschaften immerhin bei den Arabern einen Zufluchtsort fanden, waren für das Fortschreiten der Astronomie nicht ganz verloren, und besonders in den beiden letzten Jahrhunderten, in denen so vieles zusammenkam, um die Riesenschritte der Wissenschaft zu beschleunigen, ist sie zu einer solchen Höhe gestiegen, dass es kaum noch einem einzigen Menschen möglich ist, sie in ihrem ganzen Umfang zu meistern. Es versteht sich also von selbst, dass wir in den wenigen Stunden, die wir in diesen Vorlesungen der Astronomie widmen, nicht dasjenige \textls[120]{erschöpfen} können, wofür kaum ein Menschenleben ausreicht; dass wir nicht darauf ausgehen können, das \textls[120]{ganze} große Gebiet der Astronomie in allen Einzelheiten aufs Vollständigste und Genaueste kennenzulernen; dass Sie nicht erwarten können, nach dem Hören dieser Vorlesungen, und selbst wenn Ihnen kein Wort davon entginge, nun über \textls[120]{alles}, was der menschliche Geist zutage gefördert hat, völlig im Bilde zu sein. Überdies gründen sich gerade die feineren Untersuchungen auf so viele und so tiefe Vorkenntnisse der reinen Mathematik, die ich wohl noch nicht durchweg bei Ihnen voraussetzen dürfte, und schließlich ist es auch nicht Ihr Zweck, sich geradezu zu eigentlichen Astronomen von Beruf auszubilden, was begreiflicherweise auch hier ebenso wenig oder vielmehr noch weniger als bei anderen Wissenschaften durch Vorlesungen geschehen kann. --- Lassen Sie uns also die \textls[120]{Absichten}, die man beim Hören astronomischer Vorlesungen haben kann, etwas näher ins Auge fassen. Ich stelle mir vor, dass man in dieser Hinsicht vor allem \textls[120]{drei} Klassen von Zuhörern
\clearpage\SourceLeaf{187}\HistoricalHead{178}{L}{VARIA.}
\noindent unterscheiden kann. Einige wünschen, von den allgemein interessantesten Wahrheiten der Astronomie eine deutliche Einsicht zu erhalten, weil es eines gebildeten Menschen unwürdig ist, darin ganz fremd zu sein, und weil diese Wahrheiten für eine sehr natürliche Wissbegierde einen so hohen Reiz haben; es fehlt ihnen aber zu sehr an tieferen mathematischen Vorkenntnissen, als dass sie in das Innere der Untersuchungen eindringen könnten, und sie sind daher zufrieden, von solchen Nachforschungen, deren Einzelheiten ihnen unzugänglich sind, nur die Hauptergebnisse zu kennen und eine Vorstellung davon zu erhalten, \textls[120]{wie} sie gefunden werden konnten. Die Forderungen und Wünsche dieser Klasse, die man die Klasse der th[eoretischen] Dilett[anten] nennen könnte, werden hauptsächlich auf eine recht klare und ausführliche Behandlung der elementaren Gegenstände und auf die Auswahl solcher Wahrheiten und Lehren gerichtet sein, die interessant sind, ohne schwer zu sein, sowie auf das Weglassen von allem, was ihnen unverständlich und also unnütz wäre. Zu einer zweiten Klasse rechne ich diejenigen, die sich nicht bloß auf das theoretische Wissen des allgemein Interessantesten beschränken, sondern sich zugleich auf eine gewisse praktische Tätigkeit vorbereiten wollen, ohne deshalb eigentliche praktische Astronomen werden oder die tiefsten Geheimnisse der Theorie ergründen zu wollen. Dies wären die praktischen Dilettanten. Unter praktischer Tätigkeit verstehe ich hier nicht das bloße träge Betrachten der auffälligsten Gegenstände des Himmels, wie des Mondes und seiner Flecken, der Planeten, der Sonne, der Nebelsterne u.\ dgl.\ durch Fernrohre, denn dies wäre eher noch die Sache des \textls[120]{bloß} theoretischen Dilettanten, da dazu weiter keine besonderen Kenntnisse oder Fertigkeiten gehören, sondern ich verstehe darunter die Beschäftigung mit solchen Beobachtungen, die zu einem bestimmten Zweck führen und die selbst für den Astronomen ihren Wert, und manchmal einen großen Wert, haben können, wozu also wenigstens gehört, dass man imstande ist, genaue Zeitbestimmungen zu machen, die Polhöhe zu bestimmen, genaue Mittagslinien zu ziehen, wohl auch Planeten- und Kometenörter zu beobachten u.\ dgl., ferner, dass man es im astronomischen Kalkül so weit gebracht hat, dass man die angestellten Beobachtungen selbst berechnen und Ergebnisse daraus ziehen kann. Wer sich zu dieser Klasse zählt, wird nun schon tiefer eindringen und über viel mehr Gegenstände gründlich belehrt sein wollen: Die meisten
\clearpage\SourceLeaf{188}\HistoricalHead{179}{R}{ASTRONOMISCHE ANTRITTSVORLESUNG.}\HistoricalFoot{}{23*}
\noindent Teile der sphärischen Astronomie werden ihm unentbehrlich sein, wenn er bei seinen Beschäftigungen nicht bloß mechanisch vorgehen, sondern auch die Gründe seiner Operationen richtig verstehen will. Er wird zugleich wünschen, die brauchbarsten astronomischen Instrumente, ihre Einrichtung und Handhabung nicht bloß theoretisch, sondern auch praktisch kennenzulernen: Es muss ihm also Gelegenheit gegeben werden, selbst Hand anzulegen, selbst zu beobachten und aus der Beobachtung durch den Kalkül Ergebnisse zu ziehen. Um sich aber auch \textls[120]{Fertigkeit} in solchen praktischen Beschäftigungen zu erwerben, ist freilich die Zeit eines Kollegs, das alle Hauptteile der Astronomie umfassen soll, viel zu kurz, und begreiflicherweise kann jene nur nach und nach durch fortgesetzte Übung erlangt werden. Zur dritten Klasse schließlich werden diejenigen zu rechnen sein, die sich bei ihrem Studium der Astronomie selbst keine Schranken setzen und sich also nicht scheuen, sich alle nötigen Hilfskenntnisse zu erwerben, um von allen Teilen der Astronomie eine möglichst gründliche und vollständige Kenntnis zu erhalten. Nach dem, was ich gleich zu Anfang erklärt habe, wird dies nur durch beharrlich fortgesetztes eigenes Studium geschehen können und nicht durch bloße Vorlesungen. Der mündliche Unterricht soll bloß als Wegweiser bei den ersten Schritten dienen, soll verhüten, dass sich anfangs irrige Ansichten festsetzen und dass man falsche und unzweckmäßige Wege einschlägt, soll Gelegenheit geben, das mathematische Vorstellungsvermögen und das \textls[120]{eigene} Nachdenken zu üben, mit einem Wort, der mündliche Unterricht soll bis dorthin führen, von wo aus man durch eigenes Studium weiter fortschreiten kann. Über einen \textls[120]{gewissen} Punkt hinaus ist in den mathematischen Wissenschaften der mündliche Unterricht nicht bloß überflüssig, sondern sogar schädlich: Man darf nicht vom Anfang bis zum Ende seiner Bahn einen Hofmeister nötig haben, sondern muss mit der Zeit selbst mündig werden; gewiss ist es hundertmal mehr wert, wenn man eine Schwierigkeit durch eigene Anstrengung löst, als wenn man immer und immer wieder fremder Zurechtweisung bedarf, ebenso wie die gelungenen Ergebnisse des eigenen Nachdenkens immer hundertmal mehr wert sind als alle geborgte fremde Weisheit. Freilich darf man sich andererseits auch nicht zu früh der Notwendigkeit mündlicher Belehrung enthoben glauben: Solange man beim Studium von Schriften, die nicht notorisch fehlerhaft, dunkel und undeutlich geschrieben sind, noch
\clearpage\SourceLeaf{189}\HistoricalHead{180}{L}{VARIA.}
\noindent oft anstößt und Schwierigkeiten findet, die man nicht selbst beheben kann, ist die mündliche Belehrung immer noch unentbehrlich.

Der Lehrer der Astronomie, der bloß Zuhörer aus \textls[120]{einer} dieser Klassen mit ganz gleichen Vorkenntnissen und gleichen Absichten hat, wird nun leicht die Auswahl der Gegenstände ihren Wünschen und Bedürfnissen gemäß treffen und den Vortrag danach einrichten können. Indessen lassen sich zwischen jenen Klassen noch vielerlei Abstufungen denken, und bei einem gemischten, wenn auch nicht zahlreichen Auditorium wird nicht bei allen eine völlige Gleichheit in Vorkenntnissen und Übung vorauszusetzen sein. Der Lehrer, der ohnehin darüber nicht genau unterrichtet sein kann, wird also versuchen müssen, nach Möglichkeit allen gerecht zu werden, aber eben deswegen muss auch jeder einzelne Zuhörer einsichtig genug sein, nicht zu verlangen, dass der Vortrag bloß nach \textls[120]{seinen} individuellen Wünschen eingerichtet wird. Der Geübtere muss es sich gefallen lassen, dass öfter auch Gegenstände ausführlich entwickelt werden, die er vielleicht schon nach einigen Hinweisen erfasst oder schon weiß; der weniger Geübte darf nicht verlangen, dass schlechterdings alle Untersuchungen ausgeschlossen werden, die über seine Zwecke hinausgehen, oder dass diejenigen nur oberflächlich behandelt werden, für die ihm die Vorkenntnisse fehlen[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Der hier endende, mit den Worten »Der Lehrer der Astronomie« beginnende Absatz ist in der Handschrift mit der Bemerkung »fällt weg« versehen.]}\endgroup].

Dies, m[eine] H[erren], sind meine Ansichten über den Vortrag der Astronomie überhaupt, und ich werde den meinigen so anzuordnen versuchen, wie es mir nach dem, was ich von Ihren Absichten und Vorkenntnissen weiß, am zweckmäßigsten erscheint. Sie haben alle in den mathematischen Vorkenntnissen schon einen guten Grund gelegt, und ich werde es daher nicht nötig haben, weder bei den leichteren Gegenständen allzu ausführlich noch bei den schwierigeren allzu ängstlich zu sein und dabei bei oberflächlichem Halbwissen stehen zu bleiben. Bei unserer beschränkten Zeit werden freilich viele Untersuchungen nur summarisch vorgenommen werden können; in solchen Fällen werde ich Sie stets mit den besten Schriften bekannt machen und diejenigen, die ich in meiner eigenen Sammlung habe, selbst vorlegen, damit Sie sich, wenn Sie Zeit und Lust haben, künftig selbst weiter unterrichten können. Sollte ich hier und da Sätze voraussetzen müssen, die Ihnen nicht allen be-
\clearpage\SourceLeaf{190}\HistoricalHead{181}{R}{ASTRONOMISCHE ANTRITTSVORLESUNG.}
\noindent kannt oder geläufig wären, oder sollte Ihnen sonst in meinem Vortrag etwas dunkel und unverständlich geblieben sein, so rechne ich darauf, dass Sie es mir mitteilen, und ich werde es mir stets zum Vergnügen machen, Ihnen die nötigen Erläuterungen zu geben.

Zunächst ist diese Vorlesung eigentlich freilich nur der \textls[120]{theoretischen} Astronomie gewidmet; indessen sollen Sie die Erscheinungen des Himmels doch nicht bloß vom Hörensagen, sondern durch eigene Anschauung kennenlernen; auch würde selbst die theoretische Einsicht ohne einige Bekanntschaft mit der Einrichtung u[nd] Theorie derjenigen Messwerkzeuge mangelhaft bleiben, die nach dem heutigen Zustand der Astronomie die brauchbarsten sind, und da Ihre Anzahl so klein ist, so wird es füglich angehen. dass Sie sich durch eigenes Handanlegen mit dem Gebrauch der Instrumente noch besser vertraut machen. Um sich aber für die eigentliche Praxis auszubilden, ist, wie Sie begreifen, die Zeit in diesem Kolleg viel zu kurz, und dazu bedarf es notwendig einer länger fortgesetzten Übung.

Ich habe bisher von den Zwecken gesprochen, die man durch astronomische Vorlesungen überhaupt und durch die gegenwärtige insbesondere zu erreichen erwarten kann; hieran schließt sich nun ganz natürlich die Frage, welches die zweckmäßigste Ordnung ist, in der die verschiedenen Hauptteile der Astronomie vorgetragen werden können. Um dies zu entscheiden, werden wir also mit den Fragen beginnen müssen: Was \textls[120]{ist} die Astronomie überhaupt, und welches sind die verschiedenen Hauptteile der Astronomie?

\begin{center}--\end{center}

Der Gegenstand der \textls[120]{Astronomie} oder \textls[120]{Sternkunde} sind sämtliche Weltkörper, insofern \textls[120]{wir} eine wissenschaftliche Kenntnis von ihnen haben. Die Definition wäre zu vermessen, wenn wir unbedingt sagen wollten, \textls[120]{alle} Weltkörper seien der Gegenstand der Astronomie, denn es ist nicht bloß möglich, sondern höchst wahrscheinlich, dass es manche Weltkörper von ganz eigener Art geben kann, deren Existenz uns gänzlich unbekannt bleibt. Nach dem heutigen Zustand der Wissenschaft beschäftigt sie sich also mit der Sonne, mit den 10 Hauptplaneten, zu denen auch unsere Erde selbst, insofern sie den übrigen Hauptplaneten ganz ähnlich ist, als der 11. hinzukommt, dem Mond, den Monden oder Trabanten der anderen Planeten, den Saturnringen, den Kometen, den Fixsternen und Nebelflecken. Von allen diesen
\clearpage\SourceLeaf{191}\HistoricalHead{182}{L}{VARIA.}
\noindent Weltkörpern gehört nun aber eigentlich nur das in die Astronomie, was wir wirklich \textls[120]{wissen}, was auf zuverlässige Beobachtung gegründet, durch reiflich durchdachtes Räsonnement und strengen Kalkül daraus gefolgert und durch vollkommene, niemals gestörte Übereinstimmung unwiderlegbar bestätigt ist. Nicht aber schlecht begründete Vermutungen, müßige Träume und aus der Luft gegriffene Hypothesen. Über die natürliche Beschaffenheit der Weltkörper wissen wir aber im Grunde nur sehr wenig, und die Astronomie als exakte Wissenschaft kann daher von den Vermutungen darüber nur wenige aufnehmen, und nur solche, die mit großer Vorsicht den Regeln der Analogie gemäß gebildet sind. Das \textls[120]{Meinen} hört in der Astronomie erst da auf, und das eigentliche Wissen fängt erst bei den Gegenständen an, die einer mathematischen Behandlung fähig sind: und das sind die Größe und Gestalt der H[immels-]K[örper], ihre Entfernungen, ihre gegenseitigen Lagen und ganz \textls[120]{vorzüglich} die Veränderungen in den gegenseitigen Lagen oder, mit anderen Worten, die \textls[120]{Bewegungen}. In der Tat ist die Untersuchung der Bewegung der H[immels-]K[örper], verglichen mit dem, was wir sonst von ihnen wissen, von so überwiegendem Umfang, dass einige Schriftsteller dadurch veranlasst worden sind, die Astronomie schlechthin als die Wissenschaft von der Bewegung der H[immels-]K[örper] zu definieren, nach dem Grundsatz: Die Benennung richtet sich nach dem Überwiegenden. Diese Definition ist nun freilich für unsere heutige Astronomie zu eng, bei der Astronomie der Alten war dies indessen weniger der Fall, da wir unsere Kenntnisse von der Größe und Gestalt der W[elt-]K[örper] nur der Erfindung der Fernrohre verdanken, die den Alten unbekannt waren. Die Alten mussten sich also bloß auf die Bewegung der W[elt-]K[örper] und die Erforschung ihre Gesetze beschränken, weshalb auch der Name Astronomie sehr passend gewählt war. Der Name Sternkunde ist ebenfalls sehr gut gewählt, insofern das Wort Sterne in weiterer Bedeutung genommen wird und alle H[immels-]K[örper] darunter verstanden werden. Der deutsche Sprachgebrauch ist hier etwas unbestimmt; im engeren Sinne gebraucht man Stern sonst nur für Fixstern, und dann pflegt man für den allgemeineren Begriff das Wort Gestirn zu verwenden; indessen ist der Sprachgebrauch auch hierin schwankend, und manche verstehen unter Gestirn die Gesamtheit hinreichend nahe beieinanderstehender Fixsterne oder das, was man sonst ein Sternbild nennt\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Französisch: astre, étoile; lateinisch: sidus, stella.}\endgroup.
\clearpage\SourceLeaf{192}\HistoricalHead{183}{R}{ASTRONOMISCHE ANTRITTSVORLESUNG.}
Insofern nun die Bewegungen der H[immels-]K[örper] der Hauptgegenstand der Astronomie sind, ist klar, dass diese Wissenschaft uns auf folgende 3 Fragen die Antwort geben muss:
\begin{list}{}{\setlength{\leftmargin}{3.2em}\setlength{\labelwidth}{1.4em}\setlength{\labelsep}{.5em}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}\setlength{\topsep}{0pt}}
\item[1.] Welches sind die Bewegungen der Himmelskörper, und nach welchen Gesetzen erfolgen sie,
\item[2.] Welches sind die Ursachen dieser Bewegungen, und wie sind sie es;
\item[3.] Welche Erscheinungen haben diese Bewegungen zur Folge.
\end{list}
Wenn es bloß die Absicht wäre, die Lehren der Astronomie oder die Antwort, die sie auf diese 3 Fragen gibt, zu \textls[120]{wissen}, so wäre es am zweckmäßigsten, diese drei Fragen entweder in derselben Ordnung, in der ich sie aufgestellt habe, vorzunehmen oder auch statt mit dem ersten mit dem 2\textsuperscript{ten} Teil anzufangen, nämlich von dem Prinzip der allgemeinen Schwere (das eben die Antwort auf die zweite Frage ist) auszugehen, zu zeigen, welche Bewegungen hieraus notwendig folgen müssen, und schließlich zu untersuchen, welche Phänomene diese Bewegungen \textls[120]{uns} darbieten müssen, insofern wir sie von einem selbst bewegten Standort aus betrachten. Diese Ordnung, die man die synthetische nennen könnte, ist auch tatsächlich von verschiedenen Schriftstellern gewählt worden; indessen ist es aus zwei Gründen nicht ratsam, sie beim ersten Unterricht zu befolgen. \textls[120]{Erstens}, weil dann gerade bei den ersten Schritten schon sehr feine mathematische Kenntnisse nötig sind, noch mehr aber \textls[120]{zweitens} deswegen, weil man auf diesem Weg nicht sieht, auf welche Art man zu den Kenntnissen gelangt ist, und also auch von ihrer Wahrheit keine recht vollständige und lebendige Überzeugung erhält. Zur Erreichung \textls[120]{dieses} Zwecks wird es vorteilhafter sein, ein gerade umgekehrtes, also analytisches Verfahren zu befolgen: Man wird also 1) von den Phänomenen der scheinbaren Bewegungen ausgehen, und zwar von solchen, die das Resultat der einfachsten Beobachtung sind, ohne sich durch eine zu skrupulöse und detaillierte Erschöpfung aller etwaigen kleinen Anomalien oder Modifikationen zu zerstreuen; hierauf 2) durch eine sorgfältige Zergliederung dieser scheinbaren Bewegungen die wahren Bewegungen und ihre Gesetze entwickeln, durch deren genaue Kenntnis man dann imstande sein wird, die vorher nur in unvollkommenen Umrissen bekannten scheinbaren Bewegungen vollständiger und schärfer zu bestimmen und also durch stets fortgesetzten Vergleich der Theorie mit der beobachteten Erscheinung jene (die Theorie) zu prüfen,
\clearpage\SourceLeaf{193}\HistoricalHead{184}{L}{VARIA.}
\noindent immer neu zu bestätigen und so auf den Gipfel der Gewissheit zu bringen; schließlich 3) wird man durch die Betrachtung der Gesetze, die allen Bewegungen der H[immels-]K[örper] zugrunde liegen, auf die Spur des großen Prinzips geleitet werden, aus dem jene alle wie aus einer einzigen Quelle stammen; man wird sich zu dem allgemeinen Gravitationsprinzip erheben und darin den Ursprung nicht nur aller Bewegungsgesetze, sondern auch der kleineren Anomalien und Störungen erkennen, die die Beobachtung vorher wohl ahnen ließen, die aber so lange ein Rätsel bleiben mussten, wie man ihre Quelle nicht kannte.

Das ist eine gedrängte Darstellung des zu befolgenden Gangs, der so weit wie möglich derselbe sein wird, auf dem die Lehren der Astronomie entweder wirklich gefunden worden sind oder auf dem sie hätten gefunden werden können, wenn man jedes Mal den kürzesten und geradesten Weg eingeschlagen hätte: Ein solches Verfahren ist natürlich am lehrreichsten und zugleich am angenehmsten, da man dabei stets wenigstens etwas Ähnliches wie das Gefühl der ersten Entdecker haben wird, während das synthetische Verfahren, bei dem man den Faden der Entdeckung ganz verliert und von der Menge und Größe der Wahrheiten gleichsam erdrückt wird, etwas Demütigendes haben muss. Durch die Darstellung, die ich soeben gegeben habe, werden nun auch die Grenzen der 3 Hauptteile der Astronomie sichtbar. Die Phänomene der scheinbaren Bewegungen der Himmelskörper oder der Veränderungen in der relativen Lage der Himmelskörper gegenüber der Erde entstehen aus der Kombination der absoluten Bewegungen der H[immels-]K[örper] mit den Bewegungen der Erde. Diese Letzteren sind aber, wie wir im Folgenden sehen werden, oder vielmehr, wie Sie bereits wissen, zweifach, nämlich eine tägliche Umdrehung um ihre Achse (Rotation) und eine fortschreitende jährliche um die Sonne. Diejenigen Phänomene nun\SourceUncertain{,}{.} die bloß in der täglichen Umdrehung der Erde um ihre Achse ihren Grund haben und die wegen der Schnelligkeit ihres Entstehens und Vergehens auch dem ungeübtesten Beobachter zuerst in die Augen fallen, sind Gegenstand der \textls[120]{sphärischen} Astronomie. Dort werden also der Aufgang und Untergang der Gestirne betrachtet, ihre verschiedenen scheinbaren Bewegungen in Bezug auf den Horizont und den Meridian und die Umstände, von denen diese Bewegungen abhängen oder durch die sie modifiziert werden. Zu diesen Umständen gehören also die Polhöhe
\clearpage\SourceLeaf{194}\HistoricalHead{185}{R}{ASTRONOMISCHE ANTRITTSVORLESUNG.}\HistoricalFoot{XII.}{24}
\noindent des Ortes, das Allgemeine über die Gestalt der Erde, die Parallaxe, die Refraktion, die Lage der Himmelskörper zueinander und zu gewissen Ebenen, etwa dem Äquator, folglich ihre Rektaszension und Deklination, Länge und Breite, schließlich die Anwendung jener scheinbaren Bewegungen zur Messung der Zeit.

Von denjenigen Erscheinungen der H[immels-]K[örper], die in der jährlichen Bewegung der Erde um die \(\odot\) und in der eigenen Bewegung der W[elt-]K[örper] selbst ihren Grund haben, nimmt die sphärische Astronomie nur ganz im Allgemeinen einige auf, ohne die ihre eigentümlichen Lehren nicht gut verständlich wären, wie z. B. das Allgemeine über die jährliche scheinbare Bewegung der Sonne. Die nähere Erörterung dieser Erscheinungen hingegen überlässt sie dem 2\textsuperscript{ten} Teil der Astronomie, der \textls[120]{theoretischen} Astronomie, weil deren eigentümliche Aufgabe, nämlich die Ermittlung der wahren Bew[egungen] der H[immels-]K[örper] selbst, mit der Betrachtung der Erscheinungen, auf die sich jene gründen muss, allzu eng verwoben ist. Der dritte Teil schließlich, die physische Astronomie, zeigt, wie die a posteriori aus den Erscheinungen abgeleiteten Gesetze der Bewegungen allesamt nur die Folgen Einer großen, allgemein verbreiteten und überall auf gleiche Art wirkenden Naturkraft sind. Indem sie sich nicht darauf einlässt[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{In der Handschrift steht \textls[120]{einzulassen}.]}\endgroup], die Ursache dieser Kraft weiter erklären zu wollen, sondern bloß ihr Dasein als durch die Erscheinung unwiderleglich bewiesen annimmt, ist es ihre Aufgabe, die \textls[120]{Wirkungen} derselben mit Hilfe der feinsten Analysis zu entwickeln: zuerst die Bewegung der H[immels-]K[örper] in Kegelschnitten nach den \textsc{Kepler}schen, in der theoretischen Astronomie gefundenen Gesetzen als die notwendige Wirkung der wechselseitigen Anziehung 2\textsuperscript{er} Weltkörper aufzuzeigen, sodann die Störungen in jenen Bewegungen zu bestimmen, die eine Folge der wechselseitigen Anziehung \textls[120]{mehrerer} W[elt-]K[örper] sind, also die Perturbationen der Hauptplaneten untereinander, die allmähliche Vorrückung ihrer Bahnen, die Ungleichheiten in der Bewegung des Mondes, schließlich auch die Gestalt der Weltkörper, deren Teile sich nach den Gesetzen der wechselseitigen Anziehung in einen Zustand des Gleichgewichts gesetzt haben, [sowie] die Störungen der Rotation durch Veränderung der Lage der Ro-
\clearpage\SourceLeaf{195}\HistoricalHead{186}{L}{VARIA.}
\noindent tationsachse zu entwickeln. Diese Untersuchungen sind der Triumph des menschlichen Verstandes, doch gehören sie zu den schwierigsten der Astronomie, erfordern die Anwendung der feinsten Kunstgriffe der Analysis und sind von solchem Umfang, dass uns in unserem Kolleg schwerlich Zeit bleiben wird, in ihr Inneres einzudringen.

Erlauben Sie mir nun noch, zu den gegebenen Erklärungen einige Anmerkungen hinzuzufügen. Zuerst muss ich ein paar Worte über den Ausdruck \textit{scheinbar} sagen. Nach dem gewöhnlichen deutschen Sprachgebrauch haftet diesem Wort der Nebenbegriff des \textls[120]{Irrtums} an: Man denkt bei scheinbar immer an Schein, an Täuschung; das Scheinbare denkt man sich also immer als im \textls[120]{Widerspruch} zum Wahren. Wer diesen Begriff mit dem Wort verbindet, muss sich billigerweise wundern, wenn die Astronomen die sphärische Astr[onomie] als die Lehre von den scheinbaren Bewegungen und die theoretische als die Lehre von den wahren Bewegungen definieren; er wird natürlich fragen, ob es denn durchaus notwendig sei, sich den Weg zur Wahrheit durch den Irrtum zu bahnen, und mehr noch, ob es notwendig sei, sogar eine ganze \textls[120]{Hauptabteilung} bloß dazu zu widmen, den Irrtum zu lehren. Doch dieses Rätsel löst sich sogleich durch die Bemerkung auf, dass die Astronomen mit dem Wort scheinbar den Nebenbegriff des Irrtums \textls[120]{nicht} verbinden; für \textls[120]{sie} ist das Scheinbare an einem Phänomen das, was unmittelbar durch die Sinne wahrgenommen wird, \textls[120]{ohne} Einmischung eines Urteils, während man im gewöhnlichen Sprachgebrauch darunter das versteht, was die Sinne wahrnehmen, \textls[120]{mit} Einmischung eines Urteils, und zwar eines irrigen Urteils: Der Astronom gebraucht das Wort in \textls[120]{seinem} Sinn, weil die Sprache kein besseres hat. Die ausländischen Sprachen, die lateinische, französische, englische, italienische, sind hierin glücklicher, da den Wörtern \textls[120]{apparens} usw. der Nebenbegriff des Falschen nicht anhaftet. Ist demnach z. B. von scheinbarer Bewegung die Rede, so wird damit nicht gesagt, zumindest liegt es nicht in den Worten, dass die Bewegung nur Schein, nur eingebildet ist, sondern dass die Sinne eine Bewegung, d. h. \textls[120]{hier bloß} eine Veränderung der Lage gegenüber unserer Erde, wahrnehmen; lediglich diese einfache Tatsache wird bezeichnet, ohne hier zu entscheiden, ob diese Erscheinung von wirklicher absoluter Bewegung des Gegenstandes oder von Bewegung der Erde oder von Bewegung beider herrührt; insofern ist also hier von
\clearpage\SourceLeaf{196}\HistoricalHead{187}{R}{ASTRONOMISCHE ANTRITTSVORLESUNG.}\HistoricalFoot{}{24*}
\noindent Irrtum oder falschem Schein nicht die Rede, denn die \textls[120]{Sinne} urteilen nie falsch, sondern überhaupt nicht. Um also das Ergebnis dieser Bemerkung kurz zusammenzufassen: In der Astr[onomie] versteht man unter scheinbar das, was erscheint, und so, wie es \textls[120]{erscheint}, im gew[öhnlichen] Leben hingegen das, was bloß zu sein \SourceUncertain{\textls[120]{scheint}}{scheint}.

Eine zweite Bemerkung betrifft die Grenzlinie zwischen der sphärischen und der theoretischen Astronomie überhaupt. Es ist zwar nicht zu leugnen, dass ganz \textls[120]{scharfe} Grenzen zwischen den verschiedenen Abteilungen einer Wissenschaft nicht immer möglich sind, und selbst wenn es möglich wäre, ganz scharfe Grenzen wirklich zu ziehen und genau zu bestimmen, wo diese Wahrheit in die eine und jene in eine andere Abteilung zu setzen ist, so wäre es doch zumindest in einer rationalen Wissenschaft, in der immer ein Satz auf den anderen gegründet werden muss, nicht immer durchführbar, solche Grenzlinien aufs Strengste zu respektieren und in einer vorhergehenden Abteilung durchaus nichts zu berühren, was eigentlich erst in eine spätere gehört. Aus diesem Grund wäre es also eine Art Mikrologie, wenn man es mit diesen Abteilungen allzu genau nehmen wollte: Wenn indessen viele Schriftsteller auch in Hauptpunkten nicht konsequent und ihrer eigenen Definition nicht treu bleiben, so verdient dies wohl, dass man die Aufmerksamkeit einige Augenblicke darauf richtet, zumal da durch derartige Betrachtungen die Begriffe selbst noch mehr erhellt und geordnet werden. Eine solche Inkonsequenz finde ich nun bei fast allen Schriftstellern in den Erklärungen der sphärischen und der theoretischen Astronomie. Jene definieren sie nämlich als die Lehre von den scheinbaren Bewegungen, diese als die Lehre von den wahren Bewegungen. Da nun die wahren, d.\ h. absoluten Bewegungen durchaus kein Gegenstand der Beob[achtungen] sind, sondern bloß durch \textls[120]{Schlüsse} aus den scheinbaren Bewegungen, die \textls[120]{allein} die Erfahrung liefert, abgeleitet werden müssen, so muss man nach jener Definition natürlich schließen, dass die sphärische Astronomie der wissenschaftlich geordnete Inbegriff \textls[120]{all} dessen sei, was die Beobachtungen über die scheinbaren Bewegungen darbieten, dass sie sozusagen den Stoff liefere, den hinterher die theoretische Astronomie als bloß rationale Wissenschaft verarbeitet, um daraus die Kenntnis der wahren Bewegungen abzuleiten. Wenn Sie nun aber hinterher nachsehen, \textls[120]{was} alle Schriftsteller in der sphä-
\clearpage\SourceLeaf{197}\HistoricalHead{188}{L}{VARIA.}
\noindent rischen Astronomie vortragen, so werden Sie finden, dass jene Voraussetzung keineswegs zutrifft. Allerdings beschäftigt sich die sph[ärische] A[stronomie] mit scheinbaren Bewegungen und \textls[120]{bloß} mit sch[einbaren] Bew[egungen], aber keineswegs umfasst sie vollständig das \textls[120]{ganze} Gebiet der sch[einbaren] Bew[egungen]; diejenigen, \textls[120]{die} sie betrachtet, sind zwar allerdings die am meisten ins Auge fallenden (nämlich die, die mit der scheinbaren täglichen Bewegung zusammenhängen), aber im Grunde doch nur die allereinfachsten; um die viel verwickelteren und eben deswegen viel bemerkenswerteren sch[einbaren] Bew[egungen] hingegen, die von der eigenen Bewegung der H[immels-]K[örper] und von der jährlichen Bewegung der \SignEarth{} abhängen, wie z. B. das scheinbare Vor- und Rückwärtsgehen und Stillstehen der Planeten, die bizarren scheinbaren Bewegungen der Kometen, die feineren Phänomene in den sch[einbaren] B[ewegungen] des \SignMoon{} und der \SignSun, kümmert sie sich entweder überhaupt nicht, oder sie entlehnt davon nur einige allgemeine Ergebnisse, ohne die ihre eigentümlichen Lehren unvollständig wären. Alle jene scheinbaren Bewegungen kommen erst in der theoretischen Astronomie vor, aber nicht etwa als deren abgesonderte erste Abteilung (denn sonst würde ja nichts hindern, sie der Definition zufolge mit in die sphärische Astronomie aufzunehmen), sondern in enger Verbindung mit den daraus abgeleiteten wahren Bewegungen, sodass die theoretische Astr[onomie] also halb Erfahrungswissenschaft, halb rationale Wissenschaft ist.

Durch diese Bemerkung wird die Erklärung, die \textls[120]{ich} vorhin von den drei Hauptabschnitten der Astr[onomie] gegeben habe, besser ins Licht gesetzt[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Die Handschrift hat »setzen«.]}\endgroup]; ich füge nun noch eine dritte Bemerkung hinzu, über den Ausdruck \textls[120]{physische Astronomie}. Nach meiner vorhin gegebenen Darstellung verstehen wir darunter die Entwicklung der wahren Bewegungen als Folgen des Prinzips der allgemeinen Schwere, und diesen Begriff verbinden alle besseren Schriftsteller mit jenem Ausdruck: Indes findet man, dass einige Schriftsteller --- freilich nur solche, für die \textls[120]{jene} phys[ische] Astron[omie] eine terra incognita ist --- das Wort phys[ische] Astron[omie] in einem ganz und gar anderen Sinn gebrauchen und darunter das wenige, was wir über die physikalische Beschaffenheit der Weltkörper selbst, ihre Oberfläche, Atmosphäre, über die Sonnen-
\clearpage\SourceLeaf{198}\HistoricalHead{189}{R}{ASTRONOMISCHE ANTRITTSVORLESUNG.}
\noindent flecken usw., das wenige, sage ich, was wir über diese Gegenstände wissen, und das viele, was darüber vermutet und geträumt, erdichtet und gefaselt worden ist, verstehen. Es ist immer gut, diesen Solözismus zu kennen\SourceUncertain{,}{.} weil sonst leicht lächerliche Missverständnisse entstehen können.

Ich schließe diese Darlegung über die 3 Hauptteile der Astr[onomie] mit einem nicht übel gewählten Gleichnis von \textsc{Schubert} (Pop[uläre] Ast[ronomie, Teil I], p. 152)[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{In \textsc{Friedrich Theodor Schubert}, \textit{Populäre Astronomie}, erster Teil, Hamburg, bei \textsc{Perthes} \& \textsc{Besser} 1804 (neue preiswerte Ausgabe 1834) S. 152 heißt es: »Die Himmelssphäre mit den unzähligen Bewegungen, die in ihrem Innern ausgeführt werden und sich uns nur an ihrer Oberfläche zeigen, ist die große Uhr des Universums, eine aus unzähligen Rädern zusammengesetzte Maschine, die in der Tat die einzige vollkommen gleichförmige Bewegung darbietet, mit der wir die Zeit genau messen können: Sie ist der große Regulator, nach dem alle von Menschenhand gefertigten Uhren geprüft und berichtigt werden müssen. Die Oberfläche der Sphäre ist das Zifferblatt, die scheinbaren oder sphärischen Bewegungen sind die Zeiger, die durch ihren Umlauf Sekunden, Minuten, Stunden und Jahrtausende anzeigen; die wahren Bewegungen, die im Inneren dieser Maschine vorgehen, sind das Räderwerk, dessen einfachste und zweckmäßigste Anordnung zur Erkenntnis des wahren Weltsystems führt; die physische Kraft schließlich, die alle diese Räder treibt und dadurch den Zeiger in Bewegung setzt, ist die Schwere, das Pendel oder die Federkraft der Uhr. Die sphärische Astronomie betrachtet bloß das Zifferblatt und den Gang der Zeiger und lehrt, wie jede wahre Zeit dadurch angegeben wird; die theoretische nimmt die Uhr auseinander, um die Zusammensetzung ihres Räderwerks zu untersuchen; die physische Astronomie findet schließlich die erste, alles in Bewegung setzende Kraft der Schwere. Dieser Vergleich scheint am deutlichsten zu zeigen, in welcher Ordnung der Mechanismus des Weltbaus studiert werden muss. Wer den Bau einer Uhr untersuchen will, beginnt mit dem Zifferblatt und der Bewegung der Zeiger, betrachtet dann die Räder, die den Zeigern am nächsten sind oder mit ihnen in unmittelbarer Verbindung stehen, und geht nach und nach zu den entfernteren Rädern über, bis er schließlich durch diese analytische Methode zu dem letzten Rad kommt, das unmittelbar vom Pendel in Bewegung gesetzt wird.«]}\endgroup]. Dieses Gleichnis ist allerdings ganz glücklich gewählt, doch darf man freilich bei der Ähnlichkeit zwischen der großen H[immels]uhr und unseren Werkzeugen nicht zu sehr ins Einzelne gehen, sonst zeigt sich auch hier, dass jeder Vergleich hinkt. Wir können, wenn ich mich in \textsc{Schuberts} Metapher ausdrücken darf, die große Weltenuhr und ihre einzelnen Räder \textls[120]{nicht} auseinandernehmen wie unsere Taschenuhren, sondern wenn das Zifferblatt einmal die scheinbare Bewegung darstellen soll, so ist dieses das Einzige, was wir besehen dürfen und woraus allein wir durch scharfsinnige Kombinationen auf die Beschaffenheit der Räder \textls[120]{schließen} können. Soll ich nun das Gleichnis weiter fortsetzen, so ist nach dem, was ich vorhin erklärt habe, die sphärische Astronomie nicht so sehr die Kenntnis des ganzen Zifferblattes als vielmehr die Kenntnis von \textls[120]{einem}
\clearpage\SourceLeaf{199}\HistoricalHead{190}{L}{VARIA.}
\noindent der Zeiger, der am schnellsten und regelmäßigsten umläuft und als erster in die Sinne fällt; die Betrachtung der kleineren und versteckteren Zeiger, deren Bewegung weit kunstvoller ist, gehört in die theoretische Astronomie, wo sie gleichsam den Schlüssel zur Enträtselung des Inneren liefern muss.

Sie erinnern sich, dass ich für den zweckmäßigsten Vortrag der Teile der Astr[onomie] diejenige Ordnung erklärt habe, in der die Wahrheiten entweder gefunden worden sind oder doch hätten gefunden werden können, indem immer das Vorhergehende zur Begründung des Folgenden dienen muss. Eine solche Ordnung werden auch wir nach Möglichkeit befolgen. Abweichungen davon werden wir uns freilich oft erlauben müssen, besonders im Praktischen; denn da ich wünsche, Sie mit den vornehmsten und merkwürdigsten Himmelserscheinungen durch eigene Anschauung bekannt zu machen, und diese sich nicht nach Belieben dort herbeirufen lassen, wo man sie im Vortrag braucht, so müssen wir die Gelegenheit wahrnehmen, wo wir sie finden; gibt es z.\,B. an den Jupitertrabanten etwas zu beobachten, so werden wir nicht damit warten, bis wir in der Astr[onomie] selbst bis dahin gekommen sind, weil um diese Zeit der \jupiter{} vielleicht gar nicht mehr sichtbar sein könnte. Solche Abweichungen werden indes nichts zu bedeuten haben, da Ihnen die Hauptlehren der Astr[onomie] ohnehin nicht ganz fremd sein werden.

Verschiedene Verfasser astronomischer Systeme und Lehrbücher haben ihren Schriften einen kurzen Auszug aus denjenigen mathematischen Hilfskenntnissen vorangestellt, die sie beim Vortrag der Astr[onomie] selbst voraussetzen, natürlich bloße abgerissene Sätze ohne System, Zusammenhang und Beweis. Ich bezweifle, dass ein solches Verfahren besonderen Nutzen haben kann; denn wer mit diesen Hilfsmitteln schon vertraut ist, für den ist eine solche magere Darstellung überflüssig, und wer mit den Hilfswissenschaften noch ganz unbekannt ist, für den ist sie doch unzulänglich. Ich werde also ein solches Verfahren nicht nachahmen. Nur von diesen und jenen Formeln, die etwa häufig gebraucht werden und die dem Gedächtnis vielleicht noch nicht geläufig sind, kann es vielleicht gut sein, eine gedrängte Zusammenstellung zu machen, damit man sie immer dort, wo man sie braucht, gleich zur Hand hat; immer wird aber vorausgesetzt, dass man die Theorie, auf der sie beruhen, schon erfasst hat: Ich werde daher vielleicht zu gegebener Zeit in der sph[ärischen] Astr[onomie], wo solche Fälle am häufigsten vorkommen,
\clearpage\SourceLeaf{200}\HistoricalHead{191}{R}{ASTRONOMISCHE ANTRITTSVORLESUNG.}
\noindent Ihnen eine solche erleichternde Übersicht über die Fundamentalformeln der sph[ärischen] Astr[onomie] mitteilen. Hinsichtlich anderer Hilfskenntnisse würde uns ein solches Verfahren freilich zu weit von unserem Hauptgegenstand wegführen; ich werde aber alles weniger Bekannte, was ich etwa entlehnen muss, so vortragen, wie es sich meines Erachtens am leichtesten und natürlichsten an die Ihnen geläufigen Vorkenntnisse anschließt. Hier zu Beginn mag es genügen, die nötigen Hilfskenntnisse nur summarisch aufzuzählen. Dass man in einer Wissenschaft\SourceUncertain{,}{.} in der stündlich gerechnet oder gemessen wird, die elementare Arithmetik und Geometrie und Fertigkeit im numerischen Kalkül gar nicht entbehren kann, springt von selbst ins Auge. Die Inschrift, die ein alter Philosoph über den Eingang seines Hörsaals setzte, \GreekText{Μητις αγεωμετρητος εισιτω} lässt sich mit noch viel größerem Recht auf die Astronomie anwenden. Aber auch ohne die ebene und sphärische Trigonometrie, besonders die letztere, ziemliche Fertigkeit im trigonometrischen und analytischen Kalkül und mancherlei Kenntnisse der höheren Geometrie kann man in dieser Wissenschaft nicht weit kommen. Die \textls[120]{tieferen} und \textls[120]{feineren} Untersuchungen, besonders der phys[ischen] Ast[ronomie], setzen freilich noch weit mehr voraus und sind daher nur denen zugänglich, die in das Heiligtum der Analysis eingedrungen sind. Bei solchen Untersuchungen aber tief ins Detail zu gehen, dafür wird in \textls[120]{unserem} Kolleg natürlich ohnehin nicht der Ort sein. Ebenso nötig sind Kenntnisse in den optischen Wissenschaften, wenn man Einsicht in die Beobachtungsmethoden und noch mehr, wenn man praktische Fertigkeiten darin erwerben will. Mit der Dynamik muss man völlig vertraut sein, um in der physischen Astronomie vorankommen zu können.

In den Prolegomena einer jeden Wissenschaft ist es so üblich, dass man sich auch mit der Frage beschäftigt hat: Wozu nützt die Wissenschaft? Es ist kein gutes Zeichen für den Geist der Zeit, wenn man eine solche Frage oft und immer wieder aufwerfen hört. Es drückt sich darin teils ein unseliges Missverhältnis zwischen den notwendigen oder für notwendig gehaltenen Bedürfnissen des Lebens und den Ressourcen, ihnen Genüge zu tun, aus: Es ist ein stillschweigendes Eingeständnis eines wahrlich nicht ehrenvollen Grades von Abhängigkeit von jenen Bedürfnissen, wenn man \textls[120]{alles} auf unsere physischen Bedürfnisse beziehen zu müssen glaubt, wenn man für die
\clearpage\SourceLeaf{201}\HistoricalHead{192}{L}{VERMISCHTES.}
\noindent Beschäftigung mit einer Wissenschaft gleichsam eine Rechtfertigung verlangt und nicht begreifen kann, dass es Leute gibt, die studieren, \textls[120]{bloß} weil das Studieren selbst für sie ebenfalls ein Bedürfnis ist. Aber nicht bloß unsere Armut dokumentiert eine solche Art zu urteilen, sondern zugleich eine kleinliche, engherzige und träge Denkungsart, eine Neigung, den Lohn jeder Kraftäußerung immer ängstlich zu kalkulieren, eine Kälte und eine Gefühllosigkeit gegenüber dem Großen und dem, was den Menschen ehrt. Man kann es sich leider nicht verhehlen, dass man eine solche Denkungsart in unserem Zeitalter sehr verbreitet findet, und es ist wohl völlig gewiss, dass gerade diese Denkart mit dem Unglück, das in letzter Zeit so viele Staaten getroffen hat, in einem sehr engen Zusammenhang steht; verstehen Sie mich recht, ich spreche nicht [von] dem so häufigen Mangel an Sinn für die Wissenschaften an sich, sondern von der Quelle, aus der er fließt, von der Tendenz, überall zuerst nach dem Vorteil zu fragen und alles auf physisches Wohlsein zu beziehen, von der Gleichgültigkeit gegenüber großen Ideen, von der Abneigung gegen Kraftanstrengung bloß aus reiner Begeisterung für eine Sache an sich: Ich meine, dass solche Charakterzüge, wenn sie sehr vorherrschen, bei den Katastrophen, die wir erlebt haben, stark den Ausschlag gegeben haben können. Es gibt Wissenschaften, die bei einer solchen Denkungsart gar nicht gedeihen können, zu deren Studium man durch die Betrachtung des Nutzens im gewöhnlichen Sinne, durch die Aussicht auf Vorteile für die physische Existenz nicht ermuntert wird, zu denen man bloß durch eine reine, uneigennützige Freude am Studium selbst hingezogen werden muss. Die Astronomie gehört zwar nicht eigentlich zu diesen Wissenschaften; man vergisst es wohl zuweilen, aber es springt doch beim geringsten Nachdenken sogleich ins Auge, dass die menschliche Gesellschaft in einem kläglichen Zustand wäre, wenn es gar keine Astronomie gäbe und nie gegeben hätte: Allein ich behaupte, dass die wahre, echte Wärme für die Wissenschaft nicht durch \textls[120]{solche} Betrachtungen hervorgebracht wird. Die glücklichen großen Geister, die die Astronomie ebenso wie die anderen schöneren Teile der Mathematik geschaffen und erweitert haben, wurden gewiss nicht durch die Aussicht auf künftigen Nutzen angefeuert: Sie suchten die Wahrheit um ihrer selbst willen und fanden im Gelingen ihrer \SourceUncertain{Anstrengungen}{Anctrengungen} allein schon ihren Lohn und ihr Glück. Ich kann nicht umhin,
\clearpage\SourceLeaf{202}\HistoricalHead{193}{R}{ASTRONOMISCHE ANTRITTSVORLESUNG.}\HistoricalFoot{XII.}{25}
\noindent Sie hier an \textsc{Archimedes} zu erinnern, den seine Zeitgenossen meist nur wegen seiner kunstvollen Maschinen, wegen deren zauberhaft scheinender Wirkungen bewunderten, der aber auf all dies im Vergleich mit seinen herrlichen Entdeckungen auf dem Feld der reinen Mathematik, die an und für sich nach dem gewöhnlichen Sprachgebrauch wenigstens \textls[120]{damals} meistens gar keinen sichtbaren Nutzen hatten, so geringen Wert legte, dass er uns über jene nichts aufgezeichnet hat, während er diese in seinen unsterblichen Werken mit Liebe entwickelt hat. Sie kennen gewiss alle das schöne Gedicht von \textsc{Schiller} [\textit{Archimedes und der Schüler}]. Lassen Sie uns auch die erhabene Astronomie am liebsten unter diesem schöneren Gesichtspunkt betrachten. Welches edlere Gemüt hat nicht schon früh beim Anblick des gestirnten Himmels den lebhaften Wunsch empfunden, mit diesem herrlichen Schauspiel näher bekannt zu werden, seine wunderbaren Phänomene und womöglich selbst seine verborgenen Geheimnisse zu ergründen, soweit es wenigstens sein individueller Beruf und seine Verhältnisse gestatten: Wer hat nicht beim Lesen der schönen \textsc{Ovid}schen Verse [P. \textsc{Ovidii Nasonis} \textit{Fastorum} lib. I, 297 squ.]
\begin{list}{}{\setlength{\leftmargin}{8em}\setlength{\topsep}{.3\baselineskip}}\item[]\begin{otherlanguage}{latin}Glückliche Seelen, denen es als Ersten ein Anliegen war, dies zu erkennen\\
und zu den himmlischen Wohnungen emporzusteigen!\\
Glaubhaft ist, dass sie gleichermaßen über die Laster wie über die Stätten\\
der Menschen ihr Haupt höher erhoben haben.\\
Nicht Venus und Wein haben die erhabenen Herzen gebrochen,\\
{[}noch die Pflicht des Forums oder die Mühe des Kriegsdienstes.\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Dieser Pentameter fehlt in der \textsc{Gauss}schen Handschrift.]}\endgroup]\\
Noch hat leichtfertiger Ehrgeiz und mit Schminke übertünchter Ruhm\\
oder der Hunger nach großen Reichtümern sie verlockt.\\
Sie haben die fernen Gestirne unseren Augen nähergerückt\\
und den Äther ihrem Geist unterworfen.\end{otherlanguage}\end{list}
\noindent von ganzem Herzen eingestimmt?

Dieser erhabene Genuss, den dieses Studium der Astr[onomie] gewährt, die eigentümliche Befriedigung, welche die Beschäftigung mit den ernsten Wissenschaften gibt und die sich nicht beschreiben, sondern nur empfinden lässt, sofern man überhaupt den Sinn dafür hat, das wohltuende Abwenden von der
\clearpage\SourceLeaf{203}\HistoricalHead{194}{L}{VERMISCHTES.}
\noindent manchmal nicht erfreulichen Außenwelt durch stille, keine Leidenschaften erregende Kontemplation, schließlich die Größe und Erhabenheit der Gegenstände selbst, die unsere Weltansicht erweitert und so vieles, was uns in dem feindseligen Treiben auf unserem unruhigen Planeten groß und wichtig dünkt. klein erscheinen lässt, und, warum sollten wir es nicht bekennen, die Beruhigung, in der wunderbaren Anordnung des Weltbaus immer die Spuren einer ewigen Weisheit wiederzufinden, die unsere Kurzsichtigkeit gerade bei jenem feindseligen Treiben wohl manchmal aus den Augen zu verlieren glaubt: Dies sind nach meinem Gefühl die würdigen Antworten auf die Frage: Wozu nützt das Studium der Astronomie? Die Sonnen sind, um mich eines schönen Wortes unseres unvergleichlichen \textsc{Jean Paul} zu bedienen, zu etwas Höherem da, als bloß als Schrittzähler und Wegweiser für zurückkehrende Pfefferflotten zu dienen, und die Bestimmung der Musen ist eine höhere als die. bloß Mägde unserer Bedürfnisse zu sein.

Wenn diese Seite des Wertes der Astronomie, von der ich sie Ihnen soeben vorgestellt habe, auch die schönere ist, wenn auch diese allein schon die Astronomie zu einem würdigen Gegenstand unseres Studiums macht, so wollen wir darum doch auch ihre anderen Seiten nicht übergehen, wo sie sich auch hinsichtlich ihres Einflusses auf das Wohl des physischen Menschen auf sehr glänzende Art zeigt. Manche dieser wohltätigen Einflüsse haben wir freilich ganz zu schätzen \textls[120]{verlernt}, gerade dadurch, dass wir sie schon zu lange und ständig genießen, weil wir selten Veranlassung haben, uns in die Lage derer zu versetzen, die sie entbehren müssen. Dazu rechne ich vor allem die Befreiung von dem schimpflichen und ängstigenden Aberglauben, den die Unwissenheit so leicht erzeugt. Was für alberne Vorurteile haben nicht manche alte Nationen, und haben nicht noch jetzt unkultivierte neuere, von Sonnen- und Mondfinsternissen?

Wie manches Mal haben Schlauköpfe solche Vorurteile benutzt, um die davon Befangenen hinters Licht zu führen? Wie oft haben nicht Kometen, deren Erscheinen den Astronomen so willkommen ist, die Nichtunterrichteten in Angst und Schrecken versetzt. Ja, selbst in unseren Zeiten geben solche ungewöhnlichen Erscheinungen dem aufmerksamen Beobachter noch oft Gelegenheit zu bemerken, wie sehr viel noch an der allgemeinen Verbreitung des Lichts der Wissenschaften fehlt, was für unsinnige Vorstellungen der große
\clearpage\SourceLeaf{204}\HistoricalHead{195}{R}{ASTRONOMISCHE ANTRITTSVORLESUNG.}\HistoricalFoot{}{25*}
\noindent Haufen und selbst solche, die sich zu den Gelehrten zählen, davon haben, und wie leicht es wäre, noch heute einen solchen panischen Schrecken zu verbreiten, wie ihn \textsc{Lalande} unschuldigerweise im Jahre 1773 in Paris erregte. ---

Erinnern wir uns also immer dankbar, dass nur die Aufklärungen des Astronomen es sind\SourceUncertain{,}{.} die uns so schimpflichen und unwürdigen Besorgnissen entreißen können.

Ein \textls[120]{zweiter} Nutzen, den uns die Astr[onomie] täglich leistet und den wir eben deswegen hinnehmen, ohne ihn sonderlich zu schätzen, ist die Bestimmung der Zeit. \textls[120]{Wir} brauchen uns, um einen Tag der längst verflossenen Vergangenheit oder der fernsten Zukunft aufs Unzweideutigste zu bezeichnen, nur auf unseren jedermann bekannten Kalender zu beziehen. \textls[120]{Wir} können, wenn uns daran liegt, mit Leichtigkeit erfahren oder bestimmen, ob an einem solchen Tag Vollmond oder Neumond usw. gewesen ist oder sein wird: Wir kennen es nun einmal nicht anders, aber \textls[120]{schaden} kann es nicht, wenn wir uns einmal daran erinnern, dass die Völker des Altertums\SourceUncertain{,}{.} bevor die astronomischen Kenntnisse so weit ausgebildet waren, es nicht so gut hatten wie wir. Die meisten Nationen des Altertums, die vielleicht gerade deshalb besonderen Wert darauf legten, das Erscheinen der \MoonSign-Gestalten vorauszubestimmen, weil es ihnen schwerer fiel als uns, hatten \MoonSign-Monate angenommen und mussten also, da 12 \MoonSign-Monate für ein Sonnenjahr zu kurz\SourceUncertain{,}{.} und 13 zu lang sind, bald Jahre von 12, bald von 13 Monaten verwenden; dadurch wurde ihre Zeitrechnung sehr konfus und willkürlich, und in Griechenland, wo \textsc{Meton} schließlich durch die Erfindung seiner 19-jährigen Periode das schwankende Jahr festlegte, wurde [er] als ein Mann gepriesen, der sich um ganz Griechenland höchst verdient gemacht hatte. Noch viel verworrener ging es bei den Römern zu. Diese Nation, deren Größe im Erobern und im Zugrunderichten der neben ihr bestehenden Sta[a]ten bestand, die aber für die Wissenschaften wenig oder nichts getan hat, befand sich viele Jahrhunderte lang hinsichtlich astronomischer Kenntnisse in der krassesten Unwissenheit. \textsc{Romulus} gab seinen Bürgern ein Jahr von 10 Monaten oder von 300 Tagen: Eine solche Unwissenheit ist sogar bei einer größtenteils aus Räubern zusammengesetzten Menschenmasse kaum begreiflich; \textsc{Numa} wurde als ein Weiser verehrt, weil er 2 Monate hinzufügte und dem Jahr eine Länge von 354 oder 355 Tagen gab, wodurch es ein vollkommenes \MoonSign-Jahr wurde: Dass das Jahr auch so noch viel zu kurz
\clearpage\SourceLeaf{205}\HistoricalHead{196}{L}{VARIA.}
\noindent war, musste freilich bald durch das Vorrücken der Jahreszeiten sichtbar werden; man musste, um diesem Missstand abzuhelfen, von Zeit zu Zeit [Monate] einschalten; aber ganz charakteristisch für dieses nur im Krieg und als Bürger große, aber alle feinere Kultur verachtende Volk ist es, dass es sich über 700 Jahre lang mit dieser höchst konfusen Jahresrechnung begnügte und das Einschalten der Monate dem Gutdünken seiner Priester überließ. Wir wissen aus der Geschichte, dass diese ihre Schaltmonate oftmals für Geld feilboten; Amtspersonen, die gern noch etwas länger im Amt bleiben wollten, ließen sich von ihnen einen Monat einschalten, sofern nicht etwa die neuen Kandidaten durch größeren Einfluss oder mehr Geld das Gegenteil bewirkten. Erst \textsc{Julius Cäsar} machte diesem Unwesen ein Ende, aber mit fremder Hilfe: Ein Ägypter, \textsc{Sosigenes}, musste ihm einen verbesserten Kalender angeben, den wir noch unter \textls[120]{seinem} Namen als den julianischen kennen.

Aber nicht bloß die große Einteilung der Zeit in Jahre, auch die kleinere Einteilung des Tages in Stunden verdanken wir allein der Astronomie. Die Alten hatten keine Uhren wie wir, sie hatten bloß höchst unvollkommene Wasseruhren. In Rom gab es eine solche Wasseruhr auf dem Markt, wohin man einen Sklaven schickte, wenn man wissen wollte, welche Stunde es sei. Erst als die Sonnenuhren bekannt wurden, konnte man in die für das bürgerliche Leben so notwendigen und wichtigen Zeiteinteilungen eine etwas größere Genauigkeit bringen.

In Rom wurden diese etwa um 300 J. v. Chr. durch \textsc{Papirius Cursor} bekannt, in Griechenland hatte man sie 250 Jahre früher. Noch zu Zeiten des \textsc{Plautus} muss die allgemeine Verbreitung der Sonnenuhren ziemlich neu gewesen sein, wie man aus dem Fragment eines seiner Lustspiele sieht, in dem sich ein Parasit auf sehr possierliche Art darüber beklagt ([J. F.] \textsc{Montucla}, [\textit{Histoire des Mathématiques}, nouvelle édition. an VII] I, p. 718)[\begingroup\GaussNewcommand{\thefootnote}{*}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{Montucla} zitiert a. a. O. das Fragment \textit{Boeotia} des \textsc{Plautus}, wo es heißt:\par\hspace*{11em}\begin{tabular}[t]{@{}l@{}}Die Götter mögen den verderben, der als Erster die Stunden erfand,\\ und der als Erster hier eine Sonnenuhr aufstellte,\\ der mir Armem den Tag stückweise zerhackt hat!\\ Denn als ich ein Knabe war, war der Bauch die Sonnenuhr,\\ bei Weitem die beste und genaueste von all diesen.\\ Wann immer er dich mahnte, aßest du, außer wenn nichts da war;\\ jetzt wird selbst, was da ist, nicht gegessen, wenn es der Sonne nicht beliebt.\end{tabular}}\endgroup]. Dass die
\clearpage\SourceLeaf{206}\HistoricalHead{197}{R}{ASTRONOMISCHE ANTRITTSVORLESUNG.}
\noindent Theorie der Sonnenuhren oder die Gnomonik eine rein astronomische Wissenschaft ist, liegt in der Natur der Sache. Wir sind nun freilich durch die Erfindung der Pendeluhren im Besitz der Mittel zu einer viel genaueren Zeitbestimmung, doch kann begreiflicherweise das Stellen und Berichtigen dieser Uhren immer wieder nur durch Sonnenuhren oder durch andere astronomische Beobachtungen geschehen.

Auch für die historische Chronologie ist die Astronomie von großer Bedeutung. Die alten Geschichtsschreiber sind in ihrer Zeitrechnung so nachlässig, und außerdem ist die Anzahl der verschiedenen Zeitrechnungen bei den verschiedenen Völkern so groß, dass es nicht möglich wäre\SourceUncertain{,}{.} Licht hineinzubringen, wenn nicht zugleich manche Himmelsereignisse, besonders Finsternisse, angeführt würden, nach denen wir noch heute zurückrechnen können und so feste Punkte erhalten, an die sich Ereignisse anreihen. Wir müssten auf diese Hilfe ganz verzichten, wenn es nicht schon im Altertum Astronomen gegeben hätte, die solche Phänomene aufzeichneten, und wenn unsere heutige Astronomie nicht so vollkommen wäre\SourceUncertain{,}{.} dass wir mit ihr mehrere Jahrtausende zurückrechnen können.

Noch 2 der allerwichtigsten Anwendungen stehen aus, nämlich die Anwendung auf die Geographie und auf die Schifffahrt. Die Kenntnis von der Gestalt und Größe der Erde verdanken wir allein der Astronomie. Dass wir jetzt von so vielen Ländern so genaue Karten besitzen, haben wir bloß der Vervollkomnung der Astronomie und der Beobachtungsmethoden sowie der Leichtigkeit, mit der wir jetzt Längen- und Breitenbestimmungen vornehmen, zu verdanken. Man braucht nur einen Blick auf die älteren Karten zu werfen, die zu einer Zeit angefertigt wurden, als die Beobachtungsmethoden noch nicht so vollkommen waren, um die Verzerrung und Entstellung ganzer Länder und ihre ganz unrichtig dargestellten Größenverhältnisse sogleich zu bemerken. Nicht einmal eine kleine Spezialkarte, deren Entwurf sich etwa auf eine geometrische oder trigonometrische Vermessung gründet, kann man ohne astronomische Kenntnisse, ohne das Ziehen einer genauen Mittagslinie, richtig orientieren. Von großen Reichen wie zum Beispiel dem russischen, deren trigonometrische Vermessung unerschwingliche Summen kosten würde, erhält man\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{\begin{center}So ist denn die Stadt schon ganz voll von Sonnenuhren:\\ Der größere Teil des Volkes schleicht, vom Hunger ausgedörrt, umher.\end{center}\noindent Der vorstehende Text nach T. \textsc{Macci Plauti} \textit{Comoediae,} rec. \textsc{Lindsay}, t. II, Oxonii, s. d. a.]}\endgroup
\clearpage\SourceLeaf{207}\HistoricalHead{198}{L}{VARIA.}
\noindent durch zahlreiche astronomisch-geographische Bestimmungen mit geringen Kosten in kurzer Zeit brauchbare Karten, auf die man ohne jene ganz hätte verzichten müssen.

Und nun schließlich: Was wäre die Schifffahrt ohne Astronomie? Der Kompass und die Logleine sind schätzbare Hilfsmittel, aber auf weiten Seereisen sehr unzureichende. Die Sterne sind es, die den Seefahrer durch das Meer von einem Erdteil zum anderen leiten, und zwar stets sicher leiten. Wie sehr die Schifffahrt der Hilfe der Astronomie bedarf, und zwar der feinsten Astronomie, kann man schon aus den hohen Preisen schließen, die die erste seefahrende Nation der Welt, die Briten, auf die Verbesserung der Methode zur Ermittlung der Länge auf See ausgesetzt haben. Und jetzt sind diese Methoden denn auch zu einem solchen Grad von Vollkommenheit gebracht, dass wenig zu wünschen und fast nichts zu hoffen übrig bleibt. Die Mondtafeln, die Sternverzeichnisse, die Messinstrumente haben eine Stufe der Genauigkeit erreicht, die das Nonplusultra zu sein scheint, sofern nicht in Zukunft noch ganz neue Mittel entdeckt werden, von denen wir jetzt noch gar keine Vorstellung, gar keine Ahnung haben. Der wohlunterichtete Seefahrer fährt, auf seinen Sextanten, auf seine Schiffsuhr, auf seine Ephemeriden vertrauend, fast ebenso sicher den geraden Weg über das Meer wie der Fuhrmann auf seiner Chaussee; wir haben Beispiele dafür, dass Schiffe die ganze Erde umsegelt, unterwegs an mehr als einer Küste planmäßig ihre Geschäfte abgewickelt haben und in weniger als einem Jahr in den europäischen Hafen zurückgekehrt sind. Vergleichen Sie damit das unsichere Herumtappen bei älteren Seereisen, die Verzögerungen, Gefahren und das Unglück, denen sie so oft bloß aus Unkenntnis ihres eigentlichen Weges ausgesetzt waren, und die tragikomischen Abenteuer, die man noch heute öfters von schlecht unterrichteten Seefahrern hört, so werden Sie lebhaft fühlen, dass alle Staaten, die nicht ganz von Seehandel und Schifffahrt abgeschnitten sind, allen Grund haben, die Fortschritte der Astronomie auch unter diesem Gesichtspunkt ihrer Aufmerksamkeit und ihrer Unterstützung sehr würdig finden [zu] müssen.

\bigskip\bigskip
\begin{center}BEMERKUNGEN.\end{center}
{\small Die Handschrift des vorstehend abgedruckten Aufsatzes besteht aus 36 eng beschriebenen Kleinoktavseiten und gehört zu den im Besitz der Nachkommen des ältesten Sohnes von \textsc{Gauss}, \textsc{Joseph}, befindlichen}
\clearpage\SourceLeaf{208}\HistoricalHead{199}{R}{ASTRONOMISCHE ANTRITTSVORLESUNG.}
\noindent Familienpapieren, die (wie z. B. auch das \textit{Tagebuch}, vgl. Werke X, 1, S. \SourceUncertain{485}{465}) gemäß der Verfügung von \textsc{Carl Gauss} (dem am 22. Januar 1927 in Hameln verstorbenen Sohn von \textsc{Joseph} G.) dauerhaft im \textsc{Gauss}archiv aufbewahrt werden. In der Handschrift folgen auf den oben wiedergegebenen Text noch Literaturangaben und einige Stichworte zur sphärischen Astronomie, deren Abdruck unterblieben ist.

In Nr. 35 der Vierteljahrsschrift der Naturforschenden Gesellschaft in Zürich vom Jahre 1890 (S. 236 ff.) berichtet \textsc{Rudolf Wolf} über ein Kollegheft, das \textsc{Peter Merian} aus Basel im Sommer 1815 nach einer Vorlesung von \textsc{Gauss} über die \textit{Elemente der Astronomie} nachgeschrieben hat. Der Geologe \textsc{Bernhard Studer} sei im Jahre 1816 mit \textsc{Merian} in Göttingen bekannt geworden und habe sich mit \textsc{Merians} Erlaubnis eine Abschrift des Kollegheftes angefertigt, die nach einer letztwilligen Verfügung \textsc{Studers} in der historischen Sammlung der Züricher Sternwarte aufbewahrt wird. Die von \textsc{Wolf} a.\,a.\,O. abgedruckten Stellen aus dem Heft decken sich \textls[120]{inhaltlich} zum Teil mit der vorstehend abgedruckten Handschrift. Man darf wohl annehmen, dass \textsc{Gauss} diese für seine erste astronomische Vorlesung angefertigt und auch später bei seinen Vorlesungen über allgemeine Astronomie benutzt hat, woraus sich die Bezeichnung des Aufsatzes als »Antrittsvorlesung« rechtfertigen dürfte.

Nach den Ankündigungen der Vorlesungen in den Gött. Gelehrten Anzeigen hat \textsc{Gauss} für das Sommersemester 1808, in dem er wohl zum ersten Mal las, kurzweg \textit{Astronomie} als einzige Vorlesung angekündigt und im oben erwähnten Sommer 1815 \textit{Theoretische Astronomie}, ferner \textit{Art und Weise, die Bewegungen der Kometen zu berechnen} und \textit{Praktische Astronomie, privatissime}. Der Titel keiner dieser Vorlesungen deckt sich genau mit dem des \textsc{Merian}schen Kollegheftes; doch ist anzunehmen, dass dieses sich auf die \textit{Theoretische Astronomie} bezieht.

In Bezug auf das Zitat aus \textsc{Jean Paul} (oben S. 194\,\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Es heißt in \textsc{Jean Pauls} \textit{Hesperus}, zu Anfang des 13. \textit{Hundposttages} (Sämmtl. Werke VII, Berlin 1926, S. 237): ».\ .\ .\ Diese Menschen .\ .\ .\ ehren .\ .\ .\ in der erhabenen Astronomie nur die Verwandlung der Sonnen in Schrittzähler und Wegweiser für Pfefferflotten .\ .\ .«.}\endgroup) ist es von Interesse, dass \textsc{Charles de Villers} (der von 1811 bis 1814 Professor in Göttingen war) in einem Brief an \textsc{Jean Paul} vom 2. Januar 1813, dessen Handschrift sich in der Preußischen Staatsbibliothek befindet, schreibt: »Unter Ihren wärmsten Anbetern hier ist auch der Himmel- und Zahl- und Sideral-Mann, Prof. \textsc{Gauss}, zu zählen. Der stille, sanfte, geistreiche \textsc{Gauss} liest und liebt Sie beinahe so leidenschaftlich wie ich; --- diese gemeinschaftliche Neigung hat gegenseitige Neigung zwischen uns gestiftet, und ich habe Ihnen den Freund zu verdanken, mit dem ich vielleicht sonst wenig Berührungspunkte gehabt hätte.« --- Wir verdanken diese Briefstelle einer freundlichen Mitteilung von \textsc{Eduard Berend} in Berlin.

\begin{flushright}\textsc{Brendel}.\quad \textsc{Schlesinger}.\qquad\end{flushright}

\begin{center}\rule{8em}{0.4pt}\end{center}
\clearpage\endgroup

%% ---- begin parts/varia_39_encke_209_210a.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{209}\NoSourceHead
\pdfbookmark[0]{39. Gauss an Encke.}{de-div-varia_39_encke_209_210a-0}\hypertarget{de-div-varia_39_encke_209_210a-0}{}\zlabel{de-div-varia_39_encke_209_210a-0}\begin{center}\textbf{39.\quad Gauss an Encke.}\end{center}
\begin{flushright}Göttingen, 25. Februar 1819.\end{flushright}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
Ich beschäftige mich jetzt mit Untersuchungen aus der Wahrscheinlichkeitsrechnung, durch die die sogenannte Methode der kleinsten Quadrate auf eine neue Art begründet wird\SourceUncertain{.}{,} unabhängig vom Gesetz der Fehler und von der Voraussetzung einer großen Zahl der Beobachtungen. Auf Ersterem beruhte meine Begründung in der \textit{Th}[\textit{eoria}] \textit{M}[\textit{otus}] \textit{C}[\textit{orporum}] \textit{C}[\textit{oelestium}], auf dem anderen die \textsc{Laplace}sche. Außerdem werde ich einige Untersuchungen weiter ausführen oder spezieller behandeln, da ich bemerkt habe, dass die Methode der kl[einsten] Quadrate häufig auf eine Art angewandt wird, die ihrem eigentlichen Geist nicht ganz gemäß ist. Die Berichtigung eines bis jetzt ganz allgemeinen Irrtums will ich hier besonders anführen. Ich habe in der Z[eitschrift] f[ür] A[stronomie\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Zeitschrift für Astronomie herausg. von B. \textsc{von Lindenau} und J. G. F. \textsc{Bohnenberger}, Bd. I, 1816, S. 185; Werke IV, S. 109 ff.]}\endgroup] gezeigt, wie man aus \(n\) tatsächlich begangenen Beobachtungsfehlern \(\varepsilon\), \(\varepsilon'\), \(\varepsilon''\), \(\varepsilon'''\) \dots\ den wahrscheinlichen (\textsc{Littrow} nennt ihn unpassend den wahrscheinlichsten) Beobachtungsfehler ableiten kann, der \(=0{,}67\sqrt{\frac{\varepsilon\varepsilon+\varepsilon'\varepsilon'+\varepsilon''\varepsilon''+\text{etc.}}{n}}\) wird. Das ist richtig, wenn \(\varepsilon\), \(\varepsilon'\) usw. die tatsächlichen Beobachtungsfehler sind. Ich habe in meinem Beispiel als solche die Differenzen der jeweiligen Beob[achtungen] vom \textls[120]{dem Mittel} angenommen, und bei einer so großen Anzahl von Beob[achtungen] hat das auch weiter nichts zu bedeuten. Aber streng ist es nicht. Nach der strengen Theorie muss man, wenn \(\varepsilon\), \(\varepsilon'\), \(\varepsilon''\) usw. nicht die Beobachtungsfehler bedeuten, sondern die Differenzen zwischen den beobachteten Größen und denjenigen, die aus den nach der M[ethode] d[er] kl[einsten] Q[uadrate] bestimmten Werten der unbekannten Größen berechnet werden, nicht durch \(n\), sondern durch \(n-m\) divi-
\clearpage\SourceLeaf{210}\HistoricalHead{201}{R}{GAUSS AN ENCKE.}\HistoricalFoot{XII.}{26}
\noindent dieren, wenn \(n\) die Anzahl der Beobachtungen und \(m\) die Anzahl der unbekannten Größen bedeutet. Dieses Resultat ist ebenso praktisch wichtig, wie es elegant ist. Man sieht, dass, wenn \(m\) gegenüber \(n\) beträchtlich ist, durch das unrichtige Verfahren \textls[120]{sehr} unrichtige Resultate entstehen. So sind die wahrscheinlichen Fehler der Resultate bei Ihrem Kometen von 1812 jetzt im Verhältnis von \(\surd 2:\surd 5\) zu vergrößern. Übrigens ist dieses Resultat meiner Untersuchung, wenn nur eine kleine Modifikation im Ausdruck angebracht wird, auch vom Fehlergesetz unabhängig. Die Bestimmung der Genauigkeit, die dem wahrscheinlichen Fehler selbst beizulegen ist, ist es jedoch nicht; das ist auch eine nicht ganz leichte Aufgabe. Sehr bemerkenswert aber ist\SourceUncertain{.}{,} dass, wenn die Formel \(e^{-hhxx}\) angenommen wird, jene Bestimmung des wahrscheinlichen Beobachtungsfehlers genau ebenso zuverlässig ist\SourceUncertain{.}{,} als wäre sie auf \(n-m\) tatsächlich bekannte Beobachtungsfehler gegründet. Sie sehen daraus zugleich, dass diese Zuverlässigkeit bei Ihrem Kometen aus den 5 Normalörtern nur sehr gering wird. --- So sind unter anderem auch die wahrscheinlichen Fehler der \textsc{Bessel}schen Beobachtungen hinsichtlich der einzelnen Fadenantritte, die \textsc{Littrow} bestimmt hat, im Verhältnis von \(\surd 2:\surd 3\) zu vergrößern.

\vspace{5\baselineskip}\Needspace{12\baselineskip}
\clearpage\endgroup

%% ---- begin parts/varia_40_fries_210b_215a.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{de-native-210b}{}\HistoricalHead{201}{R}{GAUSS AN ENCKE.}
\pdfbookmark[0]{40. Zwei Briefe an Jakob Friedrich Fries.}{de-div-varia_40_fries_210b_215a-0}\hypertarget{de-div-varia_40_fries_210b_215a-0}{}\zlabel{de-div-varia_40_fries_210b_215a-0}\begin{center}{\large\textbf{40. Zwei Briefe an Jakob Friedrich Fries.}}\end{center}
\begin{center}[1.]\end{center}
\begin{center}\textsc{Wilhelm Weber} an \textsc{Fries}.\quad Göttingen, 12. Februar 1841.\end{center}
\noindent\hspace*{12em}\{Verehrter Freund,

Ihren gütigen Brief vom 28\textsuperscript{ten} v. M. habe ich sogleich Herrn Hofrat \textsc{Gauss} mitgeteilt, der die Güte hatte, sich über die Fragen, die Sie darin wegen der Wahrscheinlichkeitsrechnung vorlegen, ausführlich mündlich zu äußern. Ich werde versuchen, seine Meinung so gut ich kann wiederzugeben.

Er gab Ihnen gleich von Anfang an darin recht, dass in den Anwendungen der Wahrscheinlichkeitsrechnung sehr gefehlt werden könne, wenn man nur auf die Zahlen baut, welche wiederholte Beobachtungen liefern, und nicht
\clearpage\SourceLeaf{211}\HistoricalHead{202}{L}{VARIA.}
\noindent jeder anderen Kenntnis, die man sich von der Natur der Sache und deren Verhältnissen verschaffen kann, ihr Recht widerfahren lässt, so schwer dies oft auch sei. In dieser Hinsicht könne nicht genug Vorsicht empfohlen werden. Die französischen Mathematiker hätten diese Vorsicht wohl nicht immer genug beachtet; \textsc{Gauss} hat diese Vorsicht bei allen Anwendungen\SourceUncertain{,}{.} die er gemacht hat, nie aus dem Auge gelassen und hat beim Vortrag immer vorausgeschickt: Die Wahrscheinlichkeitsrechnung habe den Zweck, nur in solchen Fällen eine bestimmte Auskunft zu geben, in denen man außer den Beoachtungszahlen nichts weiter von der Sache \textls[120]{wisse} oder berücksichtigen \textls[120]{wolle}.

\textsc{Gauss} erwähnte einen Fall, in dem \textsc{Laplace} aus Mangel an jener Vorsicht einen Fehler begangen hat, der von niemandem bemerkt worden zu sein scheint. \textsc{Laplace} sucht nämlich die Wahrscheinlichkeit einer Ursache zu bestimmen, welche die Ebenen der Kometenbahnen den Ebenen der Planetenbahnen genähert habe. Er zählt die Kometen, deren Bahnen mit der Erdbahn einen Winkel zwischen \(0^0\) und \(45^0\) und zwischen \(45^0\) und \(90^0\) bilden, findet ihre Zahl nahezu gleich und schließt daraus, dass wahrscheinlich keine solche Ursache stattgefunden habe. \textsc{Laplace} hat dabei außer Acht gelassen, dass\SourceUncertain{,}{.} wenn jede Lage der Bahn gleiche Wahrscheinlichkeit besäße, die Wahrscheinlichkeit, dass eine Bahn mit der Erdbahn einen Winkel von \(0^0\) bis \(45^0\) bilde, viel kleiner ist als die eines Winkels von \(45^0\) bis \(90^0\). Zieht man nämlich vom Mittelpunkt einer Kugel senkrecht zur Kometenbahn eine gerade Linie nach der einen oder anderen Seite, je nachdem die Bahn vorwärts oder rückwärts durchlaufen wird, und nennt den Schnittpunkt mit der Kugelfläche den Pol der Bahn, so würde, wenn man diese Fläche in gleiche Teile teilt, der Pol in jedem Teil mit gleicher Wahrscheinlichkeit vermutet werden. Nun ist aber der Teil vom Pol der Erdbahn bis zu \(45^0\) Abstand nicht dem Teil von \(45^0\) bis \(90^0\) Abstand gleich, sondern es muss \(60^0\) statt \(45^0\) gesetzt werden, um beide Teile gleich zu machen. Berücksicht man dieses geometrische Gesetz, so muss man das Gegenteil schließen von dem, was \textsc{Laplace}.

\medskip
In allen Fällen, die Sie als solche anführen, in denen die Wahrscheinlichkeitsrechnung keine Anwendung finde, stimmt \textsc{Gauss} Ihnen im Wesentlichen zu und führt den Grund immer darauf zurück, dass Kenntnisse vorhanden sind, die in den der Rechnung zugrunde zu legenden Beobachtungszahlen
\clearpage\SourceLeaf{212}\HistoricalHead{203}{R}{WILHELM WEBER AN FRIES.}\HistoricalFoot{}{26*}
\noindent nicht enthalten sind: z. B. wenn es sich bei Leibrenten um eine bestimmte Person handelt, von deren Konstitution und Lebensart wir im Vergleich zur Mehrzahl der Menschen eine gewisse Vorstellung haben.

Der hohe Wert der Wahrscheinlichkeitsrechnung besteht aber darin, dass sie gerade in den Fällen, in denen gar keine anderen Kenntnisse vorliegen, die uns leiten können, irgendeine Richtschnur an die Hand gibt: z. B. bei der Einrichtung einer Leibrentenanstalt.

Ebenso kann die Wahrscheinlichkeitsrechnung dem Gesetzgeber eine Richtschnur für die Bestimmung der Zahl der Zeugen und der Richter geben, auch wenn sie für den einzelnen Fall nichts lehrt. Sie gibt eine Richtschnur für Wetten, in welchem Verhältnis die wahren und unwahren Nachrichten in einem Zeitungsblatt zueinander stehen werden, wenn Zählungen aus längerer Zeit vorliegen. Sobald es sich aber um einen bestimmten Fall handelt, so gilt von Zeugen dasselbe wie von einer Zeitungsnachricht, die wir vor Augen haben und von der wir viel mehr wissen, als was jene Zählungen enthalten.

Eine Angabe kann durch Vermehrung der Beobachtungen, denen aus subjektiven Gründen gleiches Vertrauen geschenkt wird, der Wahrheit immer näher gebracht werden, d. h. demjenigen Wert, der nach der angewandten Beobachtungsweise ohne Beobachtungsfehler erhalten werden würde. Ist aber die Beobachtungsweise irrig, was aus objektiven Gründen, z. B. nach den dabei in Betracht kommenden Naturgesetzen, zu beurteilen ist, so geht ein konstanter Fehler durch alle Beobachtungen, der durch Wiederholung der Beobachtung nicht herauszubringen ist.

Bei der Wiederkehr des Sonnenaufgangs kommt nicht bloß die wiederholte Erfahrung in Betracht, sondern weit mehr noch die Kenntnis der Gesetze, die bewirkt, dass diese und ähnliche Fälle in der Natur ganz anders beurteilt werden müssen als die wiederkehrenden Erscheinungen in der organischen Natur, wo man von solchen Gesetzen nichts weiß. Dort folgt aus dem Ausbleiben einer erwarteten Erscheinung, dass man ein in der Natur wirkendes Element übersehen hat: Wir würden also die Wahrscheinlichkeit eines solchen Übersehens vorher zu schätzen haben. Ganz anders verhält es sich z. B. mit der Verbindung der Tiere, aus der junge Tiere hervorgehen, man weiß nicht wie. Hier hält man sich bloß an die wiederholte Beobachtung des Faktums, und die Wahrscheinlichkeit wächst mit der Wiederholung.
\clearpage\SourceLeaf{213}\HistoricalHead{204}{L}{VARIA.}
\noindent Der Erfahrene unterscheidet hier Wahrscheinlichkeiten, wo der Unerfahrene keinen Unterschied macht. Dort hält aber bloß der ungebildete Mann, der nichts von Gesetzen weiß, die künftige Wiederkehr der Sonne bloß wegen der bisherigen Erfahrung für wahrscheinlich.

\textsc{Gauss} hätte wohl selbst einige Zeilen beigelegt, wenn er etwas zu sagen gehabt hätte, dessen Ausdruck, um nichts an Präzision zu verlieren, schwieriger gewesen wäre. Er lässt Sie vielmals grüßen. Eine Anzeige hat ihn mit Ihrer \textit{Geschichte der Philosophie}[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{J. \textsc{Fr. Fries}, \textit{Geschichte der Philosophie}, 2 Bände, Heidelberg 1837—40.]}\endgroup] bekannt gemacht, wodurch er sehr begierig geworden ist, sie näher kennenzulernen, vor allem was die Verirrungen des menschlichen Geistes betreffe, die in neuerer Zeit vorgekommen sind.

Mit der Bitte, mich Ihrer Frau Gemahlin gütigst zu empfehlen, verbleibe ich\par\noindent\hspace*{.55\textwidth}Ihr\par
\noindent\hspace*{.58\textwidth}ganz ergebener\par
\begin{flushright}\textsc{Wilhelm Weber}.\}\end{flushright}

\bigskip\Needspace{13\baselineskip}
\begin{center}[2.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Fries}.\quad Göttingen, 11. Mai 1841.\end{center}
\noindent\hspace*{.24\textwidth}Verehrtester Herr Hofrat\par
\indent Für die gewogene Übersendung Ihrer \textit{Geschichte der Philosophie} und das gütige Schreiben, mit dem Sie dieselbe begleitet haben, bin ich Ihnen noch meinen herzlichsten Dank schuldig. Ich habe von jeher große Vorliebe für philosophische Spekulation gehabt und freue mich nun umso mehr, in Ihnen einen zuverlässigen Führer bei dem Studium der Schicksale der Wissenschaft von den ältesten bis auf die neuesten Zeiten zu haben, da ich bei eigener Lektüre der Schriften mancher Philosophen nicht immer die gewünschte Befriedigung gefunden habe. Namentlich haben die Schriften mehrerer \textls[120]{viel}genannter (vielleicht besser, \textls[120]{so}genannter) Philosophen. die seit \textsc{Kant} aufgetreten sind, mich mitunter an das Sieb des Bockmelkers[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Vgl. die Briefstelle \textsc{Gauss} an \textsc{Schumacher} vom 21. April 1836, Werke X\,1, S. 467, wo \textsc{Gauss} davon spricht, »was die Römer hircum mulcere nannten«, und die zugehörige \textit{Bemerkung}, ebenda S. 468. — Zu der ganzen Briefstelle 2. vgl. \textsc{Gauss} an \textsc{Schumacher} vom 1. Dezember 1844, S. 62, 63 dieses Bandes.]}\endgroup] erinnert, oder, um anstatt des antiken ein modernes Bild zu gebrauchen, an \textsc{Münchhausens}
\clearpage\SourceLeaf{214}\HistoricalHead{205}{R}{GAUSS AN FRIES.}
\noindent Zopf, an dem er sich selbst aus dem Wasser zog. Der Dilettant würde nicht wagen, vor dem Meister ein solches Bekenntnis abzulegen, wäre es ihm nicht so vorgekommen, als ob dieser nicht viel anders über jene Verdienste urteilte. Ich habe oft bedauert, nicht mit Ihnen an einem Ort zu leben, um aus der mündlichen Unterhaltung mit Ihnen über philosophische Gegenstände ebenso viel Vergnügen wie Belehrung schöpfen zu können.

Da Sie auch die Astronomie von Ihren Beschäftigungen nicht ausschließen, so hat folgende Notiz für Sie einiges Interesse. Vor mehr als 50 Jahren glaubte \textsc{Herschel}, wiederholt einen brennenden Vulkan auf dem Mond gesehen zu haben; in Deutschland wollte man aber nicht recht daran glauben. Die interessanteste Beobachtung dieser Art ist die, welche \textsc{Olbers} am 5. Februar 1821 gemacht hat; aus einem Bericht darüber in einem Brief an mich habe ich damals einen Auszug in den Göttingischen Gelehrten Anzeigen (1821, S. 449) gegeben[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Werke VI, S. 436.]}\endgroup]; \textsc{Olbers} hält das Phänomen für reflektiertes Erdlicht von einer sehr glatten Felswand, vielleicht im Aristarch oder in dessen Nähe. \textsc{Kater} hatte dasselbe Phänomen beobachtet (Philosophical Transactions F. 1821, part I) und nennt es sogar geradezu einen Mondvulkan. Ist \textsc{Olbers}' Erklärung (woran wohl nicht zu zweifeln ist) die richtige, so hat man Grund, bei ähnlichen Librationsverhältnissen die Wiederkehr einer ähnlichen Erscheinung zu erwarten. Ich finde nun nach einem flüchtig gemachten Überschlag, dass die Librationsverhältnisse am Abend des 24. Mai d. J. und noch etwas mehr die vom 20. Junius denen vom 5. Februar 1821 ziemlich nahekommen. Es versteht sich von selbst, dass man auch schon einen Tag früher achtgeben mag, zumal da \textsc{Kater} schon am 4. Februar 1821 beobachtet hatte; seine Beschreibung weicht übrigens etwas von der des Dr. O[\textsc{lbers}] ab, und am 5., als er selbst verhindert war und sein Fernrohr einigen Freunden überlassen hatte, scheint das Phänomen in London auch nicht ganz so ausgeprägt gewesen zu sein wie in Bremen. Vielleicht lassen Sie sich durch diese Notiz anregen, wenn das Wetter in Jena günstig ist, mit einem Fernrohr nach der immer seltenen Erscheinung Ausschau zu halten.

\noindent\hspace*{\parindent}Mich Ihrem freundlichen Andenken\par
\noindent\hspace*{.3\linewidth}in hochachtungsvoller Ergebenheit empfehlend\par
\noindent\hspace*{\parindent}Göttingen, 11 Mai 1841.\hfill C. F. \textsc{Gauss}.
\clearpage\SourceLeaf{215}\HistoricalHead{206}{L}{VARIA.}
\begin{center}BEMERKUNGEN.\end{center}
Der Brief [1.] ist die Antwort auf eine Anfrage, die J. \textsc{Fr. Fries} durch Vermittlung von W. \textsc{Weber} an \textsc{Gauss} richtete, als er mit den Vorarbeiten zu seinem \textit{Versuch einer Kritik der Wahrscheinlichkeitsrechnung,} Braunschweig 1842, beschäftigt war. Die Briefe [1.] und [2.] sind bereits von \textsc{Leonard Nelson} veröffentlicht in den \textit{Abhandlungen der Fries'schen Schule,} Neue Folge, Heft III, \SourceUncertain{Gottingen}{Göttingen} 1906, S. 434—439. Ebendort ist noch ein früherer Brief von \textsc{Gauss} an \textsc{Fries} abgedruckt, in dem \textsc{Gauss} seinen Dank für die Übersendung von \textsc{Fries}' 1822 in Heidelberg erschienenem Werk \textit{\SourceUncertain{Mathematisehe}{Mathematische} Naturphilosophie} ausspricht. Auf \textsc{Gauss}' Urteil über dieses Werk bezieht sich eine Äußerung von M. J. \textsc{Schleiden} in dem Aufsatz \textit{Über den Materialismus in der neueren deutschen Naturwissenschaft,} Leipzig 1863, wo man auf S. 43 Folgendes liest: »Als ich (1830—1834) in Göttingen studierte, kam einer der gediegeneren Studenten zu \textsc{Gauss}, sah auf dessen Tisch das genannte Werk und sagte .\ .\ .\ .\ Aber Herr Professor, geben Sie sich denn auch mit dem konfusen philosophischen Zeug ab? Worauf sich \textsc{Gauss} sehr ernst mit den Worten an den Fragenden wandte: Junger Mann, wenn Sie es in Ihrem Triennium dahin bringen, dass Sie dieses Buch würdigen und verstehen \SourceUncertain{konnen}{können}, so haben Sie Ihre Zeit bei Weitem besser angewendet als die meisten Ihrer Kommilitonen.« Vgl. auch L. \textsc{Koenigsberger}, \textit{Zur Erinnerung an Jacob Friedrich Fries,} Sitzungsberichte der Heidelberger Akademie der Wissenschaften, Mathem.-naturw. Klasse, Jahrgang 1911, \SourceUncertain{9}{0}. Abhandlung, S. 11 und 27.

Die Handschriften der Briefe [1.] und [2.] befinden sich im Nachlass von \textsc{Fries}; sie waren uns nicht zugänglich.

\begin{flushright}\textsc{Schlesinger}.\end{flushright}

\vspace{3\baselineskip}
\clearpage\endgroup

%% ---- begin parts/varia_41_hellwig_215b_226.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{de-native-215b}{}\HistoricalHead{206}{L}{VARIA.}
\pdfbookmark[0]{41. Ein Brief von Gauss an Joh. Chr. Ludwig Hellwig.}{de-div-varia_41_hellwig_215b_226-0}\hypertarget{de-div-varia_41_hellwig_215b_226-0}{}\zlabel{de-div-varia_41_hellwig_215b_226-0}\begin{center}{\large\bfseries 41. Ein Brief von Gauss an Joh. Chr. Ludwig Hellwig.}\end{center}
\begin{center}[1.]\end{center}
{\large
\noindent\hspace*{2em}\{Aus\par
\noindent\hspace*{2.5em}J. \SourceUncertain{H.}{II.} \textsc{Uflakkers} \textit{Exempelbuch für Anfänger und Liebhaber der Algebra}\par}
{\small
\noindent\hspace*{.28\textwidth}erste Auflage 1793; zweite Auflage 1799;\par
\noindent\hangindent=.31\textwidth\hspace*{.28\textwidth}dritte Auflage, nach dem Tod des Verfassers, des Pastors \textsc{Uflakker} in Ohrum im Hildesheimschen, herausgegeben von \textsc{Joh. Chr. Ludwig Hellwig}, Prof. der Mathematik und der Naturgeschichte am Collegium Carolinum und am Catharinen-Gymnasium zu Braunschweig, 1804.\par
\noindent\hspace*{.28\textwidth}In der Schulbuchhandlung.\par}
{\large
\noindent Aufgabe 250 [Seite 88 der dritten Auflage].

Ein Fleischer hat für 100 Taler [100] Schafe von dreierlei Sorte gekauft. Ein Stück von der mittleren Sorte kostet 24 Gr. 7 Pf. mehr als eines von der kleinen, und die größeren kosten alle 2 Thlr. 21 Gr. weniger als die mittleren. Wie viele Stück hat er von jeder Sorte gekauft, und wie teuer jedes Stück?\par}
\clearpage\SourceLeaf{216}\HistoricalHead{207}{R}{GAUSS AN HELLWIG.}
Antwort: Er kann unter anderem gekauft haben:

\begingroup\GaussNewcommand{\thefootnote}{*)}
\begin{center}\begin{tabular}{@{}r@{\ \ }l@{\ \ }l@{\ \ }r@{\ }l@{\ \ }r@{\ }l@{\ \ }l@{\ \ }r@{\ }l@{\ \ }r@{\ }l@{}}
33 & große & zu & 1 & Thlr. & 12 & Gr., & macht & 44 & Thlr. & & \\
43 & mittlere & zu & 1 & Thlr. & 3 & Gr., & macht & 46 & Thlr. & 21 & Gr. \\
24 & kleinere & zu & 14 & Gr. & 1 & Pf., & macht & 9 & Thlr. & 15 & Gr.\,[\footnotemark] \\ \hline
100 & Schafe & \multicolumn{6}{c}{.\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .} & 100 & Thlr.\SourceUncertain{]}{\}} & & \\
\end{tabular}\end{center}
\GaussNewcommand{\thefootnote}{[*)}\footnotetext{1 Thlr. \(=\) 36 Gr.; 1 Gr. \(=\) 8 Pf.]}\endgroup

\bigskip\Needspace{13\baselineskip}
\begin{center}[2.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Hellwig}.\quad Braunschweig, 28. Juli 1800.\end{center}
Den folgenden Bemerkungen über die \textsc{Uflacker}sche Aufgabe muss ich sogleich die Entschuldigung vorausschicken, dass ich sie in großer Eile niederschreibe, teils um Ihrem Wunsch, verehrungswürdigster Herr Professor, sogleich nachzukommen, teils weil ich selbst in diesen Tagen sehr unter Zeitdruck stehe, da nächsten Dienstag von meinen \textit{Disquisitiones} eine Korrektur kommt, der ich bei der Rücksendung für einen Bogen neues M[anu]s[kri]pt beifügen muss, über einen Gegenstand, der erst nachträglich hinzugekommen und daher in meiner ersten Ausarbeitung des Werkes noch nicht enthalten ist. --- Dies zur Entschuldigung, wenn Sie im Folgenden hin und wieder etwas von derjenigen Ordnung und Klarheit vermissen, die man von ausgearbeiteten Aufsätzen verlangt, was indessen hier ohne Belang sein wird, da Sie selbst darüber gearbeitet haben.\ \ Die folgenden Bemerkungen sollen alles enthalten, was ich bei dem Problem gedacht habe, als H[err] \textsc{Hildesheimer} es mir zeigte (wenn mir nicht vielleicht irgendein damals gebrauchter, weniger bedeutender Kunstgriff entfallen ist), und in gewisser Hinsicht noch mehr, nnd es würde mich sehr freuen, wenn Sie darunter etwas finden, das Sie Ihrer Aufmerksamkeit nicht ganz für unwert halten.

\bigskip\bigskip
Ich glaube, und auch Sie scheinen dieser Meinung zu sein, dass man eine unbestimmte Aufgabe, \textls[120]{die nur eine endliche Anzahl von Lösungen zulässt}, als gelöst ansehen kann, wenn man entweder aus einer einzigen der vorgeschriebenen \textls[120]{Bedingungen} oder aus der geschickten Kombi-
\clearpage\SourceLeaf{217}\HistoricalHead{208}{L}{VARIA.}
\noindent nation mehrerer, Grenzen für jede der unbekannten Größen hergeleitet hat, zwischen denen sie notwendig enthalten sein müssen, oder durch irgendein Mittel die Anzahl der anzustellenden Versuche auf eine \textls[120]{endliche} Anzahl reduziert hat. Alles, was man außerdem tun kann, dient nicht so sehr zur Lösung des Problems, sondern nur zu seiner besseren Lösung oder zur Verkürzung der Lösung, und eines der zweckmäßigsten Hilfsmittel ist es in solchen Fällen, wenn man von den anzustellenden Versuchen sogleich einen Teil als untauglich ausschließen kann.

Die einfachste Darstellung der Aufgabe, wenn man sie von dem Nichtmathematischen entkleidet hat, scheint mir diese zu sein: »Man sucht \textls[120]{zwei} ganze positive Zahlen \(x\) und \(y\), die den folgenden drei Bedingungen Genüge tun:

I. \(x+y<100\) oder \(100-x-y\) eine positive Zahl \(=z\) (eine \textls[120]{ganze} Zahl wird \(z\) von selbst, wenn \(x\) u[nd] \(y\) es sind).

II. Der Wert von \(\frac{29544-398y}{x+2y}\) soll gleichfalls eine ganze positive Zahl werden \(=m\) (Preis eines Stückes von \(x\)).

III. Der Wert von \(\frac{y(m+199)-744}{z}\) gleichfalls ganz u[nd] positiv \(=A\)\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Es kommt mir so vor, als ob die Art, wie Sie nach Ihren Worten diese Bedingung berücksichtigt haben, doch noch nicht ausreichend wäre; denn wenn auch \(z\), ebenso wie \(x\), \(y\), \(m\), ganze Werte bekommt, so kann doch sehr wohl \(A\) ein Bruch werden; nach der Gewohnheit der Rechenmeister scheint aber doch stillschweigend bei der Aufgabe vorausgesetzt zu werden, dass auch die Preise jedes einzelnen Stücks keinen Bruch enthalten; wollte man sich davon entbinden, \(A\) zu einer ganzen Zahl zu machen, so hätte man dasselbe Recht bei \(m\), u[nd] dann ließe sich die ganze Lösung mit ein paar Worten abtun.}\endgroup{} Preis \textls[120]{eines} Stückes von \(z\)).

Ich behalte absichtlich für alle Größen die von Ihnen gebrauchten Buchstaben bei. Diese drei Bedingungen erschöpfen das Problem ganz und enthalten auch nichts Überflüssiges; jede Lösung der Aufgabe muss den Bedingungen Genüge tun, und umgekehrt geben alle mit diesen Bedingungen übereinstimmenden Werte von \(x\) u[nd] \(y\) eine brauchbare Lösung der Aufgabe.

\bigskip
Gewissermaßen enthält nun schon die erste Bedingung die Lösung;
\clearpage\SourceLeaf{218}\HistoricalHead{209}{R}{GAUSS AN HELLWIG.}\HistoricalFoot{XII.}{27}
\noindent da nämlich die Summe der ganzen positiven Größen \(x\) u[nd] \(y\) kleiner als 100 sein soll, so wird schon dadurch die Anzahl aller Werte von \(x\) und \(y\) auf eine endliche Anzahl beschränkt; man könnte also dem \(x\) der Reihe nach alle Werte von 1 bis 98 inklus[ive] beilegen und für jeden derselben \(y\) nach und nach die Werte \(1,\ 2\ldots\) bis \(99-x\) inkl[usive] geben, jede dieser Kombinationen (deren Anzahl \(=4851\)) mit den zwei übrigen Bedingungen vergleichen, diejenigen, die mit einer derselben oder beiden nicht übereinstimmen, aussch[l]ießen, so würden die übrig bleibenden die vollständige Lösung geben.

Diese Lösungsart wird schon um ein Beträchtliches abgekürzt durch die aus II. folgende Bemerkung, dass \(y<\frac{\SourceUncertain{29541}{29544}}{398}<74\,\frac{46}{199}\)\SourceUncertain{,}{.} also höchstens \(=74\) ist; legte man also der Reihe nach dem \(y\) die Werte \(1\ldots 74\), dem \(x\) aber, für jeden Wert von \(y\), diese \(1,\ 2,\ 3\ldots 99-y\) bei, so würde die Anzahl der anzustellenden Versuche auf 4551 gebracht. --- Allein man sieht leicht, dass es nicht nötig ist, bei einem bestimmten Wert von \(y\) dem \(x\) alle Werte zwischen jenen Grenzen beizulegen und sie mit den Bedingungen II., III. zu vergleichen; nach II. muss \(x+2y\) ein Faktor von \(29544-398y\) werden; ferner muss \(x+2y>2y\) und \(<x+2y+z\) d.~i. \(<100+y\) sein, woraus man dann schließt, dass, wenn man alle Faktoren von \(29544-398y\), die zwischen den Grenzen \(2y\) und \(100+y\) liegen (exklus[ive]), der Reihe nach \(=x+2y\) setzt und daraus \(x\) bestimmt, man alle Werte von \(x\) und \(y\), die den beiden ersten Bedingungen Genüge leisten, vollständig bekommen wird. Dies ist das Verfahren, das ich Ihnen als das kürzeste angegeben habe, wenn bloß die Bedingungen I., II. erfüllt werden sollen. Alle Lösungen der Aufgabe lassen sich dann daraus ableiten, wenn man allein diejenigen Werte von \(x\) u[nd] \(y\) zurückbehält, die auch der dritten Bedingung Genüge tun. --- Übrigens lassen sich diejenigen Werte von \(x\) u[nd] \(y\), die bloß I., II. erfüllen, auch durch folgende Methoden finden, und ich glaube behaupten zu können, dass sich keine Methode ersinnen lässt (immer unter Absehung von der dritten Bedingung), die nicht mit einer derselben im \textls[120]{Wesentlichen} übereinstimmte.

\bigskip
\begin{center}\textls[120]{Zweite Methode.}\end{center}

Man setze \(x\) der Reihe nach \(=1,\ 2,\ 3\ldots 98\); für jeden bestimmten \(\left\{\begin{array}{@{}l@{}}\text{\small geraden}\\\text{\small ungeraden}\end{array}\right\}\) Wert von \(x\) sammle man alle diejenigen \(\left\{\begin{array}{@{}l@{}}\text{\small geraden}\\\text{\small ungeraden}\end{array}\right\}\) beziehungsweise Fak-
\clearpage\SourceLeaf{219}\HistoricalHead{210}{L}{VARIA.}
\noindent toren der Zahl \(29544+199x\), die zwischen den Grenzen \(x+1\) und \(x+149\) exklus[ive] liegen, und setze dieselben \(=x+2y\) und bestimme daraus \(y\).

\begin{center}\textls[120]{Dritte Methode.}\end{center}
Man setze \(z\) der Reihe nach \(=1,\ 2,\ 3\ldots98\); für jeden bestimmten Wert von \(z\) sammle man alle Faktoren der Zahl \(69344-398z\), die zwischen \(100-z\) und \(75-z\) exkl[usive] liegen, wenn \(z<25\); oder zwischen \(100-z\) und \(100-2z\), wenn \(z>25\) (für \(z=25\) sind jene Grenzen diesen gleichwertig); setze dieselbe[n] \(=t\) und bestimme daraus \(x\) und \(y\) mittels der Gleichungen \(x=200-t-2z\), \(y=t+z-100\). Alle diese drei Methoden stimmen im Wesentl[ichen] überein; verschieden davon ist die

\begin{center}\textls[120]{Vierte Methode.}\end{center}
Man lege der Größe \(t\) nach und nach die Werte \(3,\ 4,\ 5\ldots173\) bei; für jeden \(\left\{\begin{smallmatrix}\text{geraden}\\\text{ungeraden}\end{smallmatrix}\right\}\) Wert von \(t\) bestimme man, wenn es möglich ist, einen \(\left\{\begin{smallmatrix}\text{geraden}\\\text{ungeraden}\end{smallmatrix}\right\}\) von \(x\) so, dass \(29544+199x\) durch \(t\) teilbar wird\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Dieses Problem gehört in die \textls[120]{Höhere Arithmetik} und ist eines der \textls[120]{leichtesten} darin; auch hat man das, worauf die Auflösung beruht, schon im vorigen Jahrhundert gewusst. Es kommt auch, wenn auch in anderen Ausdrücken, in meinen \textit{Disquis}[\textit{itione}]\textit{s} vor. Hier würde es zu weitläufig sein, mehr davon zu sagen.}\endgroup{} und \(x\) zwischen den Grenzen
\[
\left\{\begin{array}{c@{\quad}c@{\quad}r}
0 & \text{und} & t-1\\
0 & \text{und} & 199-t\\
t-149 & \text{und} & 199-t
\end{array}\right\}
\]
\noindent exklusive liegt, je nachdem die einen oder die anderen Grenzen am \textls[120]{engsten} sind, d. h. je nachdem \(t\)
\[
\left\{\begin{array}{l@{\quad}r@{\quad}c@{\quad}r}
\text{zwischen} & 3 & \text{und} & 100\\
\text{zwischen} & 100 & \text{und} & 149\\
\text{zwischen} & 149 & \text{und} & 174
\end{array}\right\}.
\]
\noindent Aus \(x\) und \(t\) folgt dann \(y\) mittels der Gleichung \(y={}^{1}\!/\!{}_{2}(t-x)\). Diejenigen Werte von \(t\), bei denen eine solche Bestimmung von \(x\) nicht möglich ist, werden verworfen.

\begin{center}\textls[120]{Fünfte Methode.}\end{center}
Man setze wie vorher nach und nach \(t=3,\ 4,\ 5\ldots173\); man bestimme, wenn es möglich ist, für jedes \(t\) ein \(y\) so, dass \(29544-398y\) durch \(t\) teilbar wird
\clearpage\SourceLeaf{220}\HistoricalHead{211}{R}{GAUSS AN HELLWIG.}\HistoricalFoot{}{27*}
\noindent und \(y\) zwischen den Grenzen
\[
\left\{\begin{array}{ccl}
0 & \text{und} & \tfrac{1}{2}t\\
t-100 & \text{und} & \tfrac{1}{2}t\\
t-100 & \text{und} & 75
\end{array}\right\}
\]
\noindent liegt, je nachdem die ersten, zweiten oder dritten die engsten sind, oder je nachdem \(t\) zwischen
\[
\left\{\begin{array}{rcl}
3 & \text{und} & 100\\
100 & \text{und} & 150\\
150 & \text{und} & 173
\end{array}\right\};
\]
\noindent \(x\) bestimmt sich dann durch die Gleichung \(x=t-2y\).

\begin{center}\textls[120]{Sechste Methode.}\end{center}
Man setze wie vorher \(t\) nach und nach \(=3,\ 4\ \ldots\ 173\); für jeden bestimmten Wert von \(t\) bestimme man \(z\) nach Möglichkeit so, dass \(69344-398z\) durch \(t\) teilbar wird und \(z\) zwischen den Grenzen
\[
\left\{\begin{array}{ccl}
100-t & \text{und} & 100-\tfrac{1}{2}t\\
0 & \text{und} & 100-\tfrac{1}{2}t\\
0 & \text{und} & 175-t
\end{array}\right\}\ \text{liegt, je nachdem $t$ zwischen}\ \left\{\begin{array}{rcl}
3 & \text{und} & 100\\
100 & \text{und} & 150\\
150 & \text{und} & 173
\end{array}\right\};
\]
\noindent \(x\) u[nd] \(y\) folgen aus \(t\) u[nd] \(z\) durch die bei der dritten Methode angegebenen Gleichungen.

\bigskip
Diese drei letzten Methoden stimmen wiederum untereinander völlig überein; a priori ist klar, dass alle sechs notwendig ganz dieselben Resultate liefern müssen; die drei letzten könnte man für \textls[120]{direkter} halten als die ersten, weil dabei kein Aufsuchen von Faktoren nötig ist; auch bieten sie den Vorteil, dass man aus ihnen mit Sicherheit schließen kann, dass die Anzahl aller Auflösungen (die die Bedingung I., II. erfüllen) gewiss nicht größer als 171 sein kann, weil aus Prinzipien der Höheren Arithmetik folgt, dass für ein bestimmtes \(t\) entweder nur ein \(x\) oder gar keines gefunden werden kann, das die Eigenschaften in der 4\textsuperscript{ten} Auflös[un]g hat. Weil es viele \(t\) gibt, für die kein solches \(x\) gefunden werden kann, ist die Anzahl beträchtlich kleiner. Hier sind alle Auflösungen (ihre Anzahl ist 100)
\clearpage\SourceLeaf{221}\HistoricalHead{212}{L}{VARIA.}
\noindent{\small\setlength{\tabcolsep}{4pt}
}

\bigskip
Es scheint auffallend, dass die Anzahl gerade hundert ist; doch ist dies \textls[120]{gewiss} ein bloßer Zufall.

Dies wäre also die vollständige Auflösung der zwei mir von Ihnen vorgelegten Gleichungen. Von allen diesen 100[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Die Handschrift hat hier versehentlich 98 statt 100.]}\endgroup] Auflösungen sind aber nur diejenigen als Auflösungen der \textsc{Uflakker}schen Aufgabe anzusehen, die zugleich der dritten Bedingung gemäß sind. Diese will ich also etwas näher betrachten.

\bigskip
Wenn man in den Wert von \(A\) den von \(m\) substituiert, so wird
\[
A=\frac{199xy-744x+28056y}{z(x+2y)};
\]
\noindent setze ich \(x+2y=t\), so wird \(x=200-t-2z\), \(y=t+z-100\); daraus nach
\clearpage\SourceLeaf{222}\HistoricalHead{213}{R}{GAUSS AN HELLWIG.}
\noindent den entsprechenden Substitutionen
\[
\mathrm{A}=\frac{-199tt-597tz-398zz+88500t+109144z-6934400}{tz}.
\]
\noindent Der Wert dieses Bruches muss also eine ganze Zahl sein. Dies ist nun gerade diejenige Seite der Aufgabe, an der sie mit wichtigeren Untersuchungen in Verbindung steht. Es folgt sofort daraus, dass der Zähler des Bruchs sowohl durch \(t\) als auch durch \(z\) teilbar sein muss: Es muss also auch der Zähler, wenn man die Teile, die \(z\) enthalten, weglässt, noch durch \(z\) teilbar sein, also
\[
199tt-88500t+6934400=N
\]
\noindent durch \(z\) theibar. Nun wird
\[
199N=(199t-44250)^2-578116900;
\]
\noindent dies muss also durch \(z\) und daher auch durch jeden Teiler von \(z\) teilbar sein. Hieraus lassen sich nach Prinzipien der Höheren Arithmetik\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Eine nähere Entwicklung dieser Ableitung wäre hier ohne die größte Weitläufigkeit kaum möglich, da dieser Abschnitt der Höheren Arithmetik seine eigentümlichen Gründe hat. Ich habe ihm in meinen \textit{Disquis}[\textit{itione}]\textit{s} ein eigenes Kapitel [vierter Abschnitt] gewidmet, das die quadratischen Reste der Zahlen oder die Teiler solcher Ausdrücke \(xx-a\) betrifft. Es ist einer der interessantesten Teile dieser Wissenschaft.}\endgroup{} folgende wichtige Folgerungen ableiten, die mir vornehmlich dazu gedient haben, die dem jungen \textsc{Hildesheimer} mitgeteilten Auflösungen zu finden:

1) Ist \(z\) gerade, so muss auch \(t\) gerade sein.

2) Ist \(z\) durch 3 teilbar, so darf \(t\) nicht durch 3 teilbar sein.

3) Wäre \(z\) durch 5 teilbar, so müsste es auch \(t\) sein; da nun aber (s. 6\textsuperscript{te} Auflösung) \(69344-398z\) durch \(t\) teilbar ist, so wäre es auch durch 5 teilbar, was, wie man leicht sieht, nicht möglich ist. \textls[120]{Daraus folgt also, dass} \(z\) \textls[120]{nicht durch 5 teilbar sein darf.}

4) Ist \(z\) durch 7 teilbar, so muss entweder \(t+2\) oder \(t+3\) durch 7 teilbar sein.

5) Ist \(z\) durch 9 teilbar, so muss es auch entweder \(t+2\) oder \(t+4\) sein.

6) Ist \(z\) durch 4 teilbar, so muss es \(t\) auch sein.

7) Ist \(z\) durch 11 teilbar, so muss es auch entweder \(t\) oder \(t+6\) sein.

8) Ist \(z\) durch 13 teilbar, so muss es entweder \(t+2\) oder \(t+12\) auch sein.
\clearpage\SourceLeaf{223}\HistoricalHead{214}{L}{VARIA.}
Auf diese Art kann man für jeden Teiler von $z$ (die H[öhere] A[rithmetik] lehrt, dass man nur auf solche Teiler zu sehen braucht, die Primzahlen oder Potenzen von Primzahlen sind) die Bedingung finden, unter der
\[
(199t-44250)^2-578116900
\]
\noindent durch $z$ teilbar sein kann, und so diejenigen Werte[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Die Handschrift hat »denjenigen Werthen«.]}\endgroup] von $t$ u[nd] $z$, die diesen Bedingungen nicht gemäß sind, sofort übergehen. --- So bleiben z. B. von den obigen 100 Auflösungen nur folgende 39[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Die Handschrift hat 40 statt 39.]}\endgroup] übrig, wenn man diejenigen, die einer der vorhergehenden 8 Bedingungen nicht gemäß sind, weglässt:

\begin{center}

\end{center}

\noindent Ich entwickle noch einige Bedingungen für solche Teiler von $z$, die hier mehrmals vorkommen:

\begin{center}
%
\end{center}

\noindent Ferner zeigt die H[öhere] Arithmetik, dass $z$ nicht durch 73 teilbar sein kann; lässt man die Lösungen weg, die demnach wegfallen, so bleiben
\clearpage\SourceLeaf{224}\HistoricalHead{215}{R}{GAUSS AN HELLWIG.}
\noindent die folgenden 29:
\begin{center}
%
\end{center}

Es ist nicht der Mühe wert, noch andere Bedingungen wie vorher aufzusuchen, sondern am bequemsten, diese 29 Lösungen der Reihe nach daraufhin zu prüfen, ob sie ein ganzes \(A\) ergeben. Lässt man dann diejenigen weg, bei denen \(A\) ein Bruch wird, so bleiben die folgenden 11 Lösungen, deren Bedeutung durch das erste Schema dargestellt wird:
\begin{center}
%
\end{center}

Welche von diesen elf Lösungen, die das ganze Problem erschöpfen, unter den zehn fehlt, die ich H[errn] \textsc{Hildesheimer} gegeben habe, weiß ich nicht, da ich keine Abschrift behalten habe.

Übrigens war ich, als ich das Problem zum ersten Mal löste, einen etwas anderen Weg gegangen. Ich hatte damit angefangen, eine weit größere Anzahl solcher Bedingungen zu entwickeln, wie ich oben einige angegeben habe; dann gab ich dem \(z\) nach und nach alle Werte von 1---98, ausgenommen diejenigen, die einer der Bedingungen nicht entsprachen (z. B. die durch 5 teilbaren Zahlen, die Zahl 73 und noch einige andere]; für jedes dieser \(z\) untersuchte ich sofort (nach der dritten
\clearpage\SourceLeaf{225}\HistoricalHead{216}{L}{VARIA.}
\noindent Methode oben), ob es ein \(t\) gebe, das sowohl den bei jener Methode angegebenen Bedingungen als auch den speziellen Bedingungen, die aus den Primteilern von \(z\) folgten\SourceUncertain{,}{.} entspreche; bei denen dies der Fall war, berechnete ich \(A\), das dann in den meisten Fällen schon von selbst eine ganze Zahl wurde. Dass ich damals nur 10 Lösungen fand, muss auf einem Versehen beruht haben.

Eine nähere Erwähnung meines Verfahrens wird also schwerlich in Ihren Plan passen. Vielleicht wäre es am zweckmäßigsten, eine der ersten drei Methoden zu erklären; die daraus entspringenden 100 Lösungen entweder selbst aufzuführen (freilich in einer anderen Ordnung, wie die gewählte Methode sie ergäbe), oder nur ihre Anzahl mit einem Wort anzugeben und dann hinzuzufügen, dass sich aus ihrem Zusammenhalten mit der dritten Bedingung ergebe, dass von jenen 100 nur die 11, die selbst hinzuzufügen vielleicht nicht unpassend wäre, vollständige Lösungen der Aufgabe sei[e]n.

Verzeihen Sie gütigst, dass diese Blätter so schlecht und mit vielen Änderungen geschrieben sind; ich habe wegen der großen Eile alles gleich hinschreiben müssen, ohne vorher einen Entwurf machen zu können. Ich verbleibe mit vollkommenster Verehrung

\noindent\hspace*{.46\textwidth}Ihr

\noindent\hspace*{.43\textwidth}ganz gehorsamster Fr[eund] u[nd] Diener

\noindent\hspace*{.6\textwidth}C. F. \textsc{Gauss}.

\medskip
\noindent\hspace*{\parindent}Br[aunschweig] 28 Jul. 1800.

\bigskip\bigskip
\begin{center}BEMERKUNG.\end{center}
{\small
Die Handschrift des vorstehend abgedruckten Briefes befindet sich im Besitz der Treptow-Sternwarte zu Berlin und besteht aus 9 eng beschriebenen Quartseiten. Auf dem Umschlag lautet die Anschrift: »Sr. Wohlgeboren Hrn. Professor \textsc{Hellwig}, gehorsamst«. Eine mit freundlicher Genehmigung der Direktion der Treptow-Sternwarte angefertigte fotografische Nachbildung der Handschrift befindet sich im \textsc{Gauss}archiv; sie liegt dem vorstehenden Abdruck zugrunde. In dem von \textsc{Hellwig} verfassten, aber anonym erschienenen Werk

\smallskip
{\leftskip=3em\noindent\textit{Allgemeine und besondere Auflösungen der in Uflakkers algebraischem Exempelbuche vorkommenden Aufgaben, denen noch andere beygefügt worden.} Braunschweig bei \textsc{Carl Reichard} 1801.\par}

\smallskip
\noindent liest man auf S. 183 in Bezug auf die hier behandelte Aufgabe aus \textsc{Uflakker} Folgendes:\par}
\clearpage\SourceLeaf{226}\HistoricalHead{217}{R}{GAUSS AN HELLWIG.}\HistoricalFoot{XII.}{28}
\noindent\hspace*{\parindent}»[Aufgabe] 280.\par
\noindent\hspace*{\parindent}Es sei die Anzahl der kleineren Sorte \(=x\); ein Stück koste \(m\) Pfennige, also alle \(mx\).\par
\noindent\hspace*{4em}die Anzahl der mittleren[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{In dem Buch steht hier noch einmal »kleinern«.]}\endgroup] Sorte \(=y\); ein Stück koste \(m+199\) Pf., also alle \((m+199)y\).\par
\noindent\hspace*{4em}die Anzahl der größeren Sorte \(=z\); alle kosten \((m+199)y-744\) Pf.\par
\begin{flushright}Daher ein Stück \(\dfrac{(m+199)y-744}{z}\).\hspace*{8em}\end{flushright}
\noindent\hspace*{\parindent}Nach der Aufgabe ist ferner \(x+y+z=100\)\hfill I.\hspace*{6em}\par
\noindent\hspace*{4em}und \(mx+(my+199y)+(my+199y-744)=28\,800\)\hfill II.\hspace*{6em}\par
\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\noindent Bei allen Hilfsmitteln, deren man sich bei der Anwendung dieser Methode auf die vorliegende Aufgabe bedienen kann, schien dem Herausgeber dieser Lösungen der Weg, den er hiernach gehen sollte, doch zu lästig. Er legte sie daher Herrn D[oktor] \textsc{Gauss} vor, dem die feinsten Kunstgriffe der Analysis in so hohem Maße zu Gebote stehen, wovon er in einem bald erscheinenden Werk der Welt die schönsten Beweise vorlegen wird. Er hatte die Güte, mir sechs Methoden mitzuteilen. Die bereits angegebene war von der zweiten und dritten Methode nicht wesentlich verschieden; die vierte, fünfte und sechste Methode stimmen wiederum im Wesentlichen überein. Da sie aber die Grundlagen der höheren Arithmetik voraussetzen, wird man von selbst einsehen, dass hier nicht der Ort sei, sie vorzubringen.\ .\ .\ .\ .\ [Es folgen die oben, S. 215 von \textsc{Gauss} angegebenen 11 Lösungen], von denen nur die Ergebnisse aus [der] VII. in \textsc{Uflakkers} \textit{Algebraischem Exempelbuche} angegeben worden sind.«

\begin{flushright}\textsc{Schlesinger}.\end{flushright}
\clearpage\endgroup

%% ---- begin parts/varia_42_preisaufgaben_227_236.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{227}\NoSourceHead
\pdfbookmark[0]{42. Preisaufgaben.}{de-div-varia_42_preisaufgaben_227_236-0}\hypertarget{de-div-varia_42_preisaufgaben_227_236-0}{}\zlabel{de-div-varia_42_preisaufgaben_227_236-0}\begin{center}{\large\textbf{42. Preisaufgaben.}}\end{center}
\begin{center}\textls[120]{A. Für die Philosophische Fakultät.}\end{center}
\noindent\hrulefill\par
\begin{center}\small[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher}, Bd. IV, S. 53, 67; Bd. VI, S. 17.]\end{center}
\noindent\hrulefill\par
\begin{center}[1.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen 25. Januar 1842.\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent Der Anlass, der mich auf die Aufgabe den geom[etrischen] Ort betreffend[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Siehe die Briefe \textsc{Gauss} an \textsc{Schumacher} vom 29. Dezember 1841, \textsc{Schumacher} an \textsc{Gauss} vom 3. Januar 1842, \textsc{Gauss} an \textsc{Schumacher} vom 6. Januar 1842, Werke VIII, S. 292—294.]}\endgroup] führte, war der Umstand, dass bald an mir die Reihe sein wird, Preisfragen für unsere Studierenden seitens der philos. Fakultät vorzuschlagen; jetzt zum 3\textsuperscript{ten} Male. Ich liebe es nicht, historische Aufgaben zu stellen, sondern möchte lieber die eigene Tätigkeit beschäftigen. Unter diesem Gesichtspunkt waren meine Aufgaben von 1829 u[nd] 1834[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Vgl. weiter unten. Dass \textsc{Gauss}, der am \SourceUncertain{9}{9 or 0}. Juli 1807 zum Professor der Astronomie ernannt worden war, in den ersten 20 Jahren seiner Tätigkeit keinen Anteil an den Geschäften der Fakultät nehmen, also auch keine Preisaufgaben stellen konnte (vgl. in dem Brief an \textsc{Bessel} vom 10. Februar 1811, \textit{Briefwechsel}, S. 136 »Ich selbst bin nicht in der Fakultät, habe also keine Stimme . .«), lag daran, dass er erst am 3. November 1828 zum wirklichen Mitglied der Fakultät ernannt worden ist.]}\endgroup] gestellt, die bzw. \textsc{Goldschmidt} u[nd] \textsc{Deahna} gewonnen haben. Ich dachte an die in Rede stehende Aufgabe, ohne zu wissen, ob sie schon anderweitig behandelt worden sei; allein, da ich hinterher fand, dass es \textls[120]{möglich} ist, sie auf einer oder ein paar Seiten erschöpfend abzuhandeln, so eignet sie sich nicht für jenen Zweck. Können Sie mir einige geeignete Fragen vorschlagen, so werden Sie mich verpflichten; es wird gerade nichts Verwerfliches sein, wenn dieselben schon einmal in Kopenhagen aufgegeben worden wären, da solche Schriften doch nicht an die Öffentlichkeit kommen.\quad .\ .\ .\ .
\clearpage\SourceLeaf{228}\HistoricalHead{219}{R}{PREISAUFGABEN, FAKULTÄT.}\HistoricalFoot{}{28*}
\begin{center}[2.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 8. April 1842.\end{center}
\noindent\hspace*{\parindent}. . . . Bei den Preisfragen für unsere Studenten ist es fast ausschließlich Sitte, historische Aufgaben zu stellen; ich glaube, die beiden 1829 u[nd] 1834 von mir gestellten, bei denen es umgekehrt nur darum ging, einige Selbsttätigkeit zu zeigen, sind vielleicht die einzigen Ausnahmen gewesen. Die letztere Art hat allerdings die Unannehmlichkeit, dass man nicht immer sicher ist, ob die Aufgabe nicht irgendwo gedruckt schon gelöst ist oder während der Zeit öffentlich gelöst wird. Eine ganz hübsche Aufgabe ist mir noch eingefallen, ich bitte aber, falls Sie sie etwa Herrn \textsc{Clausen} mitteilen, ihn zugleich aus obigem Grund zu ersuchen, sie, falls sie hier als Preisaufgabe gestellt würde, nicht \textls[120]{öffentlich} zu behandeln. Man soll ein sphärisches rechtwinkliges ungleichschenkliges \SourceUncertain{[}{}Dreieck] angeben, dessen übrige 5 Stücke alle rationale Sinus und Kosinus haben, nach einer Methode, die auch fähig ist, unendlich viele solche \(\Delta\Delta\) zu liefern. Eine \SourceUncertain{\textls[120]{ganz}}{ganz} allgemeine, \textls[120]{alle} möglichen Beantwortungen direkt liefernde Methode wird schwerlich zu erreichen sein[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vgl. weiter unten 1842, Mai 23, 1).]}\endgroup].

Übrigens muss der Vorschlagende immer \textls[120]{mehrere} Aufgaben vorschlagen, in der Regel wenigstens 3, aus denen die übrigen Mitglieder der Fakultät eine auswählen. . . .

\bigskip
\begin{center}[3.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 17. April 1849.\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent P.\,S. Können Sie mir nicht ein oder einige Themen vorschlagen, die sich für Preisfragen für Studenten eignen? Es ist wieder die Reihe an mir, demnächst solche vorzulegen, und diejenigen, die mir bisher eingefallen sind, lassen wenig Aussicht, dass sie eine genügende Beantwortung finden würden. Die letzte von mir aufgegebene Frage war die das Pentagon betreffende, für deren Beantwortung \textsc{Wichmann} den Preis erhielt[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Vgl. weiter unten 1842, Mai 23, 2).]}\endgroup].
\clearpage\SourceLeaf{229}\HistoricalHead{220}{L}{VARIA.}
\begin{center}[4.]\end{center}
\begin{center}{\large\textls[120]{Von \textsc{Gauss} vorgeschlagene Preisaufgaben.}}\end{center}
\begin{center}\rule{.4\textwidth}{.4pt}\\[2pt]{\small [Ein Zettel in R Personalia.]}\\[-2pt]\rule{.4\textwidth}{.4pt}\end{center}

\noindent\hspace*{6\parindent}\underline{\textls[120]{1830,} Mai 6.}

\indent 1. Es soll ein allgemeines Kriterium für die Zerlegbarkeit des Differentialtrinoms
\[
p\,dx^2+2q\,dx\,dy+r\,dy^2
\]
\noindent in zwei Faktoren, von denen jeder ein vollständiges Differential ist, hergeleitet werden.

\indent 2. Gewählt.

\hspace*{2\parindent}[Es soll unter den Linien, die zwei gegebene Punkte verbinden, diejenige bestimmt werden, die, um eine gegebene Achse gedreht, die kleinste Fläche erzeugt\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Nach Vol. 113, 1830, der Akten der Philosophischen Fakultät zu Göttingen, vgl. Göttingische Gelehrte Anzeigen 1830, 106. Stück, 8. Juli, S. 1051. Den Preis erhielt C. W. B. \textsc{Goldschmidt}; die Preisschrift \textit{Determinatio superficiei minimae} etc. wurde 1831 in Göttingen gedruckt.]}\endgroup.]

\indent 3. Es soll die Beschaffenheit der Kurve dargelegt werden, bei der der Krümmungsradius überall der Länge der Kurve umgekehrt proportional ist.

\indent 4. Es sollen die Fortschritte und der gegenwärtige Stand unserer Kenntnisse über die periodisch veränderlichen Sterne beschrieben werden, unter Hinzufügung eigener Beobachtungen derjenigen unter ihnen, die in neuerer Zeit etwa vernachlässigt worden sind, soweit diese mit bloßem Auge angestellt werden können.

\indent 5. Es soll mit strengen und eleganten Methoden die Gleichheit bewiesen werden, die besteht zwischen der unendlichen Reihe
\[
1+\left(\frac{1}{2}\right)^3x+\left(\frac{1\,.\,3}{2\,.\,4}\right)^3xx+\left(\frac{1\,.\,3\,.\,5}{2\,.\,4\,.\,6}\right)^3x^3+\left(\frac{1\,.\,3\,.\,5\,.\,7}{2\,.\,4\,.\,6\,.\,8}\right)^3x^4+\text{etc.}
\]
\noindent und dem Quadrat der unendlichen Reihe
\[
1+\left(\frac{1}{4}\right)^2x+\left(\frac{1\,.\,5}{4\,.\,8}\right)^2xx+\left(\frac{1\,.\,5\,.\,9}{4\,.\,8\,.\,12}\right)^2x^3+\left(\frac{1\,.\,5\,.\,9\,.\,13}{4\,.\,8\,.\,12\,.\,16}\right)^2x^4+\text{etc.\,[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\endgroup].}
\]
\begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Vgl. Werke X, 1, S. 273, Fußnote; im art. 9. einer aus der Scheda Ac (1799) abgedruckten Abhandlung, Werke X, 1, S. 191---193, gibt \textsc{Gauss} zwei verschiedene Beweise für die in Rede stehende Reihenidentität.]}\endgroup

\noindent\hspace*{6\parindent}\underline{\textls[120]{1834,} Mai 21.}

\indent 1. Gewählt.

\hspace*{2\parindent}[Es sollen die Trägheitsmomente jedes einzelnen der fünf regulären Körper in Bezug auf eine beliebige durch den Mittelpunkt gehende Achse ermittelt werden\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{Nach Vol. 117, 1833/34 der Fakultätsakten, vgl. Gött. Gel. Anz. 1834, 106. St., 3. Juli, S. 1054. Den Preis erhielt H. W. F. \textsc{Deahna}; die Preisarbeit \textit{Momenta inertiae} etc. wurde 1835 in Göttingen gedruckt.]}\endgroup.]
\clearpage\SourceLeaf{230}\HistoricalHead{221}{R}{PREISAUFGABEN\SourceUncertain{,}{.} FAKULTÄT.}
2. Es sollen die verschiedenen Methoden dargestellt werden, das \textsc{Kepler}sche Problem zu lösen, vor allem durch unendliche Reihen, und der Grad der Konvergenz, den diese bieten, soll auf ein genaues Maß zurückgeführt werden[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vgl. Werke X\,1, S. 445 Fußnote \(\dagger\)).]}\endgroup].

3. Dieselbe wie oben [1830,] 3.

\medskip
\noindent\hspace*{3\parindent}\underline{1842, Mai 23.}
\medskip

1. Es sollen Methoden gelehrt werden, beliebig viele rechtwinklige sphärische Dreiecke zu finden, deren Seiten und Winkel rationale Sinus und Kosinus haben.

2 Es sollen die bemerkenswertesten Eigenschaften entwickelt werden, die sowohl das sphärische Fünfeck, dessen fünf Diagonalen jede für sich einem Quadranten gleich sind, als auch dessen Zentralprojektion auf eine Ebene aufweist[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Wurde gewählt, Vol. 125 für 1841/42 der Fakultätsakten, vgl. Gött. Gel. Anz. 1843, 113. St., 17. Juli, S. 1123; im gedruckten Text heißt es: Es sollten die bemerkenswertesten Eigenschaften des sphärischen Fünfecks, dessen einzelne Diagonalen einem Quadranten gleich sind, und seiner Projektionen auf eine Ebene, sowohl der zentralen als auch der stereographischen, entwickelt werden. Den Preis erhielt M. L. G. \textsc{Wichmann}; die Preisarbeit \textit{Proprietates maxime insignes} etc. wurde 1843 in Göttingen gedruckt. Zu dem Thema vgl. Werke III, S. 481---490 und VIII, S. 106.]}\endgroup].

3. (Gleich mit 1830, 4, jetzt so formuliert:)

\hspace*{\parindent}Es sollen aus den Quellen die Fortschritte und der gegenwärtige Stand unserer Kenntnisse über die periodisch veränderlichen Sterne dargestellt werden.

\medskip
\noindent\hspace*{3\parindent}\underline{1849, Mai 6.}
\medskip

1. Es sollen die Wurzeln algebraischer Gleichungen, die aus je drei Gliedern bestehen, nämlich derjenigen, die von der Form
\[
x^{m+n}+ax^{m}+b=0,
\]
\noindent sind, in unendliche Reihen entwickelt werden, und zwar so, dass sich eine Methode zur Auffindung \textls[120]{aller} Wurzeln solcher Gleichungen ergibt, die Reihen stets konvergent sind und nach einem durchsichtigen Gesetz fortschreiten[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{Gewählt, Vol. 132, 1848/49 der Fakultätsakten, vgl. Nachrichten von der Georg-August-Universität etc. 1849, Nr. 5, Mai 28, S. 67. Den Preis erhielt J. G. \textsc{Westphal}; die Preisarbeit \textit{Evolutio radicum} etc. wurde 1850 in Göttingen gedruckt.]}\endgroup].

2. wie 1, 1830.

3. Man lege das Wesen der wichtigsten bisher vorgeschlagenen Methoden zur Bestimmung der Bahnen der Doppelsterne um den gemeinsamen Schwerpunkt dar und füge eine knappe Übersicht über die Elemente hinzu, die sich bis jetzt daraus ergeben haben.
\clearpage\SourceLeaf{231}\HistoricalHead{222}{L}{VERSCHIEDENES.}
\bigskip
\begin{center}\large\textbf{B.\ \textls[150]{Für die Gesellschaft der Wissenschaften.}}\end{center}
\begin{center}\rule{.36\textwidth}{.4pt}\\[2pt]{\small\textbf{[Mehrere Zettel in R Personalia.]}}\\[-4pt]\rule{.36\textwidth}{.4pt}\end{center}
\begin{center}[1.]\end{center}
\begin{center}\large Vorschläge von 1819 Okt[ober 7.\end{center}
1) Unsere Kenntnis der Lage des Sonnenäquators und der Rotationsperiode der Sonne hat seit geraumer Zeit keine neue Berichtigung erhalten. Obgleich der Umstand, dass manche Sonnenflecken ihren wirklichen Platz auf der Sonnenoberfläche und ihre Gestalt ändern, der Genauigkeit solcher Bestimmungen gewisse Grenzen setzt, so scheint es doch, dass jetzt, bei der Vervollkommnung der Instrumente und der Rechenmethoden, zuverlässigere Resultate oder wenigstens bestimmtere Aufklärungen über jene Veränderungen zu erreichen sind. Die königl. Sozietät stellt daher als Preisfrage:
\par\begingroup\leftskip=5.5em\noindent Eine auf neue, hinlänglich genaue und zahlreiche Beobachtungen von Sonnenflecken gegründete und dem gegenwärtigen Zustand des mathematischen Kalküls angemessene Bestimmung der Lage des Äquators und der Rotationszeit der Sonne.\par\endgroup
\medskip
2) Die mathematische Theorie der Abweichung des Lots von der senkrechten Lage, wenn das Gewicht nur zum Teil in eine in ein Gefäß eingeschlossene Flüssigkeit eingetaucht ist.
\medskip

3) Eine Hauptbedingung beim Entwerfen der Karten ist, dass das Bild \textls[120]{in den kleinsten Teilen} der abgebildeten Fläche ähnlich sei. Bei der Darstellung von Teilen der Kugelfläche auf einer Ebene genügen bekanntlich die stereographische und die Mercatorsche Projektion dieser Bedingung, auch ist \textls[120]{für diesen Fall} die allgemeine Lösung, welche diese beiden Projektionsarten mit einschließt, längst bekannt. Die königl. Sozietät wünscht diese Aufgabe zur höchsten Allgemeinheit gebracht zu sehen, indem sie verlangt:
\par\begingroup\leftskip=5.5em\noindent die allgemeine Lösung der Aufgabe, eine gegebene Fläche auf einer anderen gegebenen Fläche so abzubilden, dass die Abbildung dem Abgebildeten in den kleinsten Teilen ähnlich sei, sodass\par\endgroup
\clearpage\SourceLeaf{232}\HistoricalHead{223}{R}{PREISAUFGABEN, GES. D. WISSENSCH.}
\noindent\hangindent=2.4em\hangafter=0 jede Art, dieser Bedingung zu genügen\SourceUncertain{,}{.} in der Lösung enthalten sei[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vgl. den Brief von \textsc{Gauss} an \textsc{Schumacher} vom 5. Juli 1816, Werke VIII, S. 370 (auch IX, S. 345). Die Bemerkung von \textsc{Gauss}] »Bei der hiesigen [Sozietät] kommt die Reihe des Aufgebens [von Preisfragen] nur alle 12 Jahre an mich« [bestätigt sich; er hat 1819, 1831, 1843 und 1854 Aufgaben gestellt. Eine Lösung der Aufgabe 3) enthält die Kopenhagener Preisschrift von \textsc{Gauss}, Werke IV, S. 189—216.]}\endgroup].

\noindent\hspace*{1.2em}4) Gewählt.\quad [Siehe Werke XI\,1, S. 405.]

\bigskip\Needspace{13\baselineskip}
\begin{center}[2.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Olbers}.\quad Göttingen, 31. Januar 1829.\end{center}
\begin{center}\rule{.65\textwidth}{.4pt}\\[2pt]{\small [W. \textsc{Olbers}, \textit{Sein Leben und seine Werke}, Bd. II, 2, S. 516—520.]}\\[-2pt]\rule{.65\textwidth}{.4pt}\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Die der nachfolgend wiedergegebenen Stelle unmittelbar vorangehenden Teile dieses Briefes sind in Werke XI, 1, S. 20—22 abgedruckt.]}\endgroup]\,Die im November v[origen] J[ahres] von der hiesigen Sozietät aufgegebene Preisfrage[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{Siehe Göttingische Gelehrte Anzeigen 189. Stück vom 24. November 1828, S. 1886—7; der dort befindliche Text der »Preisfrage für den November 1829 von der mathematischen Klasse« stimmt wörtlich mit dem in Werke XI, 1, S. 168 abgedruckten Wortlaut der für November 1831 gestellten Aufgabe überein.]}\endgroup] ist von \textsc{Harding}. Allerdings war er an der Reihe; allein so wie er sich seit seiner Aufnahme in die Sozietät nie als Mitglied geriert hat, so war er auch, sooft sonst die Reihe, Preisfragen vorzuschlagen, an ihm gewesen wäre, von dieser Zumutung frei geblieben. Diesmal aber bestand \textsc{Blumenbach} darauf, und da H[\textsc{arding}] sich dadurch in große Verlegenheit versetzt sah u[nd] mich dringend bat, ihm Fragen anzugeben, so habe ich ihm bloß solche an die Hand geben können, die von seinen eigenen Beschäftigungen nicht zu weit entfernt zu liegen schienen. Auch gebührt ihm das Verdienst der Einkleidung ganz allein. Es ist mir jetzt lieb, dass es so gekommen ist; wäre es wieder mir zugeschoben worden, so hätte ich unter anderen gerade die Fragen, die die Kapillarwirkung betreffen, mit vorgeschlagen, für deren eigene Bearbeitung ich nun freie Hand behalten habe. Die Reihe des Aufgebens wird nun erst 1831 an mich kommen, wenn ich nicht früher dorthin abberufen werde, wo höhere Fragen gelöst werden.

\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\clearpage\SourceLeaf{233}\HistoricalHead{224}{L}{VERSCHIEDENES.}
\begin{center}[3.]\end{center}
[Der Text der Aufgabe, auf deren Beantwortung für den November 1831 der »Hauptpreis« gesetzt war, und das Urteil über die beiden eingegangenen Bewerbungsschriften ist in Werke XI,\,1, S. 168—170 abgedruckt.]

\bigskip\Needspace{13\baselineskip}
\begin{center}[4.]\end{center}
\begin{center}\textsc{Gauss} an W. v. \textsc{Struve} (Pulkowa).\quad Göttingen, 14. August 1843.\end{center}
\noindent\hspace*{9em}Hochverehrter Freund,\par
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
Der Umstand, dass Sie von einer Anzahl junger, rüstiger, unterrichteter und geschickter Astronomen umgeben sind, veranlasst mich, Ihnen gegenüber vertraulich noch einen Gegenstand zu berühren. Die Preisfragen, welche die gelehrten Gesellschaften aufgeben, besonders aus den exakten Wissenschaften, finden nicht oft eine genügende Beantwortung, häufig gar keine. Auch bei unserer Sozietät ist dies oft der Fall gewesen[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{In der Handschrift steht »gegeben«.]}\endgroup]. Die Preise sind in der Tat nicht erheblich genug, als dass \textls[120]{sie} zur Unternehmung einer viel Arbeit kostenden Untersuchung besonders anreizen könnten, zu der man sich nicht schon \textls[120]{vorher}, ehe sie als Preisfrage gestellt war, hingezogen fühlte. Wo aber eine solche spezielle Neigung zu einer bestimmten Untersuchung schon vorher vorhanden ist, kann wohl eine Preisaufgabe den Ausschlag geben.

Es würde mir sehr angenehm sein, wenn auf diese Weise die von der mathem[atischen] Klasse der hiesigen Sozietät in Kürze zu stellende Preisfrage irgendeine für die Astronomie wichtige Arbeit fördern könnte. Sollten Sie mir also einen oder einige passende Gegenstände vorschlagen können, bei denen Sie Grund zu der Annahme hätten, dass einer Ihrer jüngeren Astronomen geneigt wäre, sie mit Liebe zu bearbeiten, so würde ich solche bei den Vorschlägen, die der Sozietät demnächst zu machen sind, mit Vergnügen berücksichtigen. Es versteht sich von selbst, dass Sie mir bloß die Themen nennen, nicht aber die Astronomen, von denen Sie vermuten, dass sie sich darauf einlassen würden. Doch möchte ich wünschen, Ihre etwaigen Hinweise \textls[120]{bald} zu erhalten.\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .
\clearpage\SourceLeaf{234}\HistoricalHead{225}{R}{PREISAUFGABEN, GES. D. WISSENSCH.}\HistoricalFoot{XII.}{29}
Genehmigen Sie den Ausdruck der unwandelbaren freundschaftlichen Ergebenheit

\indent Göttingen, 14. August 1843.\hfill Ihres C. F. \textsc{Gauss}.\hspace*{2em}

\bigskip\bigskip
\begin{center}[5.]\end{center}

\indent\hspace*{4em}November 1843.

1) Die Lehre vom Gleichgewicht und von den schwingenden Bewegungen schwimmender Körper sind zwar von Geometern ersten Ranges so ausgebildet, dass in mathematischer Hinsicht wenig zu wünschen übrig bleibt; aber die feineren theoretischen Untersuchungen sind bisher für die Anwendung wenig fruchtbar gewesen. Zur Herstellung einer engeren Verbindung zwischen Theorie und Praxis wären zunächst Methoden wünschenswert, nach denen für die einfachen Oszillationen schwimmender Körper von kleinen und großen Dimensionen die Dauer und die Weite der Schwingungen durch Versuche mit einer ähnlichen Schärfe bestimmt werden könnten, wie sie für andere Arten von Schwingungen erreichbar ist. Die königl. Sozietät stellt daher als Gegenstand einer Preisfrage die Angabe dazu dienlicher Methoden, den Nachweis ihrer Brauchbarkeit durch angemessen sorgfältige und zahlreiche Versuche, namentlich auch an Schiffen in stillem Wasser, verbunden mit der Entwicklung der Art, wie solche Versuche zur genaueren Bestimmung derjenigen Umstände benutzt werden können, von denen die Stabilität schwimmender Körper abhängt.

2) Unter den Methoden, den genäherten Wert eines einfachen Integrals zwischen gegebenen Grenzwerten der Veränderlichen zu bestimmen, oder, was dasselbe ist, eine krummlinige Figur zu quadrieren, zeichnen sich durch Bequemlichkeit und Schärfe besonders zwei aus: die mittels der sogenannten \textsc{Cotes}schen Quadraturkoeffizienten und die ihr verwandte, im dritten Band der Commentationes recentiores der königl. Sozietät entwickelte[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textit{Methodus nova integralium valores per approximationem inveniendi,} Werke IV, S. 163---196.]}\endgroup]. Es wird verlangt, für die genäherte Bestimmung \textls[120]{doppelter} Integrale, oder für die Kubatur, Methoden anzugeben, welche jenen analog sind[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Anscheinend wurde keine dieser beiden Aufgaben gewählt.]}\endgroup].
\clearpage\SourceLeaf{235}\HistoricalHead{226}{L}{VERSCHIEDENES.}
\begin{center}[6.]\end{center}
\noindent\hspace*{4\parindent}[Für November 1855.]

[1)] Obgleich wir über den Einfluss der Temperatur auf die Elastizität fester Körper einige auf Schallschwingungen beruhende Versuche besitzen, so bleibt hier doch ein weites Feld für die Forschungen übrig. Die königl. Sozietät wünscht daher, dass dieser Gegenstand auch auf anderen Wegen sorgfältig bearbeitet werde, namentlich bei festen Körpern im Zustand der Biegung und der Torsion durch Methoden, welche die Veränderungen der Elastizitätskoeffizienten bei veränderten Temperaturen mit großer Schärfe erkennen lassen. Die Versuche sollen nicht über den Zust\(\llcorner\)and\(\lrcorner\) der vollk\(\llcorner\)ommenen\(\lrcorner\) Elastiz\(\llcorner\)ität\(\lrcorner\) hinausgehen, allein sie müssen zahlreich und mannigfaltig genug sein, dass über das gleichmäßige Fortschreiten der Werte des Elastizitätskoeffizienten mit der Temperatur und über den Grad der Zuverlässigkeit der Resultate mit Bestimmtheit geurteilt werden könne. Endlich wird gewünscht, dass außer den einer vollkommenen Elastizität fähigen Metallen auch das Glas den geeigneten Versuchen unterworfen werde.

[2)] Die königl. Soz[ietät] wünscht neue Versuche über die Menge des von ebenen, gut polierten Flächen fester Körper und von der Oberfläche flüssiger zurückgeworfenen Lichts, desgleichen über die Menge des durch durchsichtige Körper hindurchgehenden Lichts. Die Versuche haben sich auf unpolarisiertes Licht zu beschränken; es wird aber erwartet, dass sie mit derjenigen Sorgfalt und in so großer Mannigfaltigkeit (hinsichtlich der verschiedenen anzuwendenden Körper) und zahlreicher Wiederholung angestellt werden, wie sie gegenwärtig von allen Versuchen über quantitative, zu einem Abschluss zu bringende Verhältnisse gefordert werden.

\bigskip\bigskip
\begin{center}BEMERKUNGEN.\end{center}
{\small
Von den beiden vorstehenden Aufgaben, die \textsc{Gauss} für 1855 vorgeschlagen hatte, wurde die erste gewählt; siehe Nachrichten von der Georg-August-Universität und der königl. Gesellschaft der Wissenschaften zu Göttingen, 1854, Nr. 14, S. 207, wo der deutsche Text der Aufgabe, vom obigen etwas abweichend, wie folgt lautet:

Für die nächsten Jahre sind von der Königlichen Gesellschaft der Wissenschaften folgende Preisfragen bestimmt:

\begin{center}Für den November 1855 von der mathematischen Klasse:\end{center}
\begin{list}{}{\leftmargin=2.5em\rightmargin=0pt\itemindent=2.5em\topsep=0pt}\item[]
Obgleich wir über den Einfluss der Temperatur auf die Elastizität fester Körper einige auf Schallschwingungen beruhende Versuche besitzen, so bleibt hier doch noch ein weites Feld für die Forschung
\end{list}
}
\clearpage\SourceLeaf{236}\HistoricalHead{227}{R}{PREISAUFGABEN, GES. D. WISSENSCH.}\HistoricalFoot{}{29*}
\begin{quote}
\noindent übrig. Die Königliche Sozietät wünscht daher, dass dieser Gegenstand auch auf anderen Wegen sorgfältig bearbeitet werde, namentlich bei festen Körpern im Zustand der Biegung und der Torsion, durch Anwendung von Methoden, welche die Veränderungen der Elastizität bei veränderten Temperaturen mit großer Schärfe erkennen lassen. Die Versuche dürfen nicht über die Grenzen der Elastizität hinausgehen, müssen aber zahlreich und mannigfaltig genug sein, um über das gleichmäßige Fortschreiten der Werte des Elastizitätskoeffizienten mit der Temperatur und über den Grad der in den Resultaten erreichten Zuverlässigkeit ein bestimmtes Urteil zu begründen. Es wird gewünscht, dass außer den einer vollkommenen Elastizität fähigen Metallen auch das Glas den geeigneten Versuchen unterzogen werde.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\end{quote}

Die Preisaufgabe wurde gelöst von A. \textsc{Th. Kupffer}, dessen mit dem Preis gekrönte Arbeit unter dem Titel: \textit{Über den Einfluss der Wärme auf die elastische Kraft der festen Körper und insbesondere der Metalle} (lu le 3 déc. 1852) in den Mémoires de l'Académie de St. Pétersbourg, Sciences math. et phys. 6. Sér. t. VI, 1857, S. 399---494 erschienen ist. \textsc{Kupffer} hatte schon früher über diesen Gegenstand gearbeitet. So befindet sich eine Note \textit{Recherches expérimentales relatives à l'élasticité des métaux} par A. T. \textsc{Kupffer} (lu le 1 déc. 1848) aus dem t. VII, No. 19 des Bulletin de la Classe physico-mathém. der Petersburger Akademie im Nachlass von \textsc{Gauss}, und dieser Note sind 13 von \textsc{Gauss}' Hand geschriebene Kleinoktavseiten »Notate zu der Preisschrift« beigelegt; auf der 14. Seite heißt es:
\begin{quote}
\large\noindent »\textsc{Kupf[f]ers} Endresultat: Die Nachwirkung nimmt immer mit der Temperaturerhöhung zu; nach vorübergehender Erhitzung findet sich die Nachwirkung gewöhnlich vermindert, wenn die Glühhitze nicht erreicht ist; sonst bei wenigen Metallen vermehrt«.
\end{quote}
\noindent Man vgl. auch den in Werke XI, 1, S. 48 abgedruckten Brief von \textsc{Gauss} an \textsc{Olbers}.

\begin{flushright}\textsc{Schlesinger}.\end{flushright}
\clearpage\endgroup

%% ---- begin parts/varia_43_I_bessel_237.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{237}\NoSourceHead
\pdfbookmark[0]{43. Nachträge zu den gedruckten Briefwechseln.}{de-div-varia_43_I_bessel_237-0}\hypertarget{de-div-varia_43_I_bessel_237-0}{}\zlabel{de-div-varia_43_I_bessel_237-0}\begin{center}\textbf{\large 43.\ \ Nachträge zu den gedruckten Briefwechseln.}\end{center}
\pdfbookmark[0]{I. Zum Briefwechsel Gauss-Bessel.}{de-div-varia_43_I_bessel_237-1}\hypertarget{de-div-varia_43_I_bessel_237-1}{}\zlabel{de-div-varia_43_I_bessel_237-1}\begin{center}\textbf{I.\ \ Zum Briefwechsel Gauss-Bessel.}\end{center}
\begin{center}\textsc{Gauss} an \textsc{Bessel}.\quad Göttingen, 28. Oktober 1843.\end{center}
\indent\hspace*{2em}\textbf{Nr. 188a.}

. . . . . \textsc{Goldschmidt} hat eine ziemliche Anzahl Uranusrektaszensionen vor u[nd] nach der letzten \Opposition{} beobachtet, die von den mir von \textsc{Rümcker} mitgeteilten, alle in demselben Sinn, durchschnittlich um \(0^{\prime\prime}20\) in Zeit abweichen. Da \textsc{Rümcker}, soviel ich weiß, einige Gehilfen hat, wäre es möglich, dass in Hamburg \Uranus{} und \({}^{*}{}_{*}{}^{*}\)[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Die Zeichen bedeuten: Uranus und die Anschlusssterne.]}\endgroup] von \textls[120]{verschiedenen} Beobachtern beobachtet worden wären, woraus sich die Sache am leichtesten erklären ließe. Ich werde deswegen zwar Erkundigungen einziehen, wäre Ihnen jedoch dankbar, wenn Sie mir freundlicherweise auch die vielleicht in Königsberg gemachten Uranusbeobachtungen mitteilen würden. . . . . . .

Bei der Durchsicht der \textsc{Goldschmidt}schen Beobachtungen finde ich, dass unter den Sternen für die Zeitbestimmung zwei sind, die immer in demselben Sinn von den anderen abweichen, nämlich Sirius und Castor, bei denen die Beobachtung immer \textls[120]{größere} Rektaszensionen ergibt als \textsc{Enckes} \textit{Jahrbuch}. Werden Sie uns nicht auch bald mit einer neuen Ausgabe der Rektaszensionen der Fundamentalsterne beschenken?\hfill Der Ihrige\hspace*{2em}

\hspace*{\parindent}Göttingen, den 28. Oktober 1843.\hfill C. F. \textsc{Gauss}.

\bigskip
\begin{center}\small BEMERKUNG.\end{center}
{\small Die vorstehend wiedergegebene Briefstelle stammt aus einer Handschrift, die Ende Mai 1927 von einer Berliner Auktionsfirma als »Briefausschnitt« angezeigt und von einem Privatsammler erworben wurde. Dieser, H. v. \textsc{Socher} in Berlin, hatte die Freundlichkeit, dem \textsc{Gauss}archiv eine fotografische Nachbildung der Handschrift zu überlassen. --- Der Brief, aus dem dieses Bruchstück stammt, fehlt in der von der Preuss. Akademie der Wissenschaften veranstalteten Ausgabe des \textit{Briefwechsel zwischen Gauss und Bessel} (Berlin 1880) auf S. 559, wo er zwischen den Nummern 188 und 189 seinen Platz haben müsste.\par}
\hfill{\small\textsc{Schlesinger}.}

\begin{center}\rule{8em}{0.4pt}\end{center}
\clearpage\endgroup

%% ---- begin parts/varia_43_II_bolyai_238_242.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{238}\NoSourceHead
\pdfbookmark[0]{II. Zum Briefwechsel Gauss-Wolfgang Bolyai.}{de-div-varia_43_II_bolyai_238_242-0}\hypertarget{de-div-varia_43_II_bolyai_238_242-0}{}\zlabel{de-div-varia_43_II_bolyai_238_242-0}\begin{center}\textbf{II. Zum Briefwechsel Gauss-Wolfgang Bolyai.}\end{center}

\begin{center}[1.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Bolyai}.\quad Göttingen, 18. Juli 1798.\end{center}

\hspace*{3.5em}Nr. II\,a.

Deinen Äußerungen nach scheinst Du die physikalische Gesellschaft für etwas Ordenartiges zu halten, für eine Sache, mit der nichts zu tun zu haben Du Dich bei Deiner Immatrikulation verpflichtet hast. Obgleich ich von dieser Gesellschaft weder Gutes noch Böses weiß, bin ich doch überzeugt, dass das nicht der Fall ist und dass Du sie ohne Bedenken besuchen kannst. Ich weiß, das \textsc{Fulda} (von dem ich einige Male bei Dir mit \textsc{Eichhorn} sprach) und der nicht bloß ein Mensch von gutem Kopf u[nd] vielen Kenntnissen, sondern auch von gutem Herzen war, Mitglied derselben war; auch ist, glaube ich, der \textsc{Persoon} darin. Der einzige Grund, weswegen Du Bedenken tragen könntest, wäre also, dass es Dich vielleicht an Zeit u[nd] Geld mehr kosten würde, als die Sache wert wäre, denn ich muss freilich gestehen, dass ich glaube, dass die Physik von allen Wissenschaften gerade die ist, die von einer solchen Verbindung junger Leute am wenigsten gewinnen könne. Indes können Geldausgaben, wenn es überhaupt welche gibt, woran ich zweifle, da für die Versamml[un]g kein besonderer Saal gemietet ist, höchstens sehr unerheblich sein, und der Zeitaufwand gleichfalls, da Du als \textls[120]{außerordentliches} Mitglied nicht verpflichtet sein wirst, an \textls[120]{jeder} Zusammenkunft teilzunehmen oder zu bestimmten Zeiten Aufsätze mit beizutragen. Ich sollte denken, dass Du dort wenigstens manche literarische Neuigkeit erfahren könntest, u[nd] ich rate also, gleich der heutigen Zusammenkunft beizuwohnen.

Wenn du kannst, so sei um 2 Uhr zu Hause. Ich habe eben einen Brief von \textsc{Zimmermann} u[nd] zugleich einen Korrekturbogen, weswegen ich auch
\clearpage\SourceLeaf{239}\HistoricalHead{230}{L}{VARIA.}
\noindent noch in die Bibliothek muss, u[nd] einen Brief, den ich an \textsc{Kaestner} abgeben soll. Ich habe daher von heute Nachmittag höchstens eine halbe Stunde zu meiner Verfügung. Den \textit{Telemac} habe ich nicht.

\noindent\hfill\textsc{Gauss}.\hspace*{2em}

\bigskip\Needspace{13\baselineskip}
\begin{center}[2.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Bolyai}.\quad Göttingen, ohne Datum.\end{center}
\noindent\hspace*{4em}Nr. IIb.
\begin{center}Lieber \textsc{Bolyai}\end{center}
Ich machte den dummen Streich, das Kuvert zu öffnen, ehe ich wusste, was ich damit machen sollte. Ich lege also ein anderes Kuvert mit der verlangten Aufschrift bei, in das du den Brief legen kannst.

\noindent\hfill\textsc{Gauss}.\hspace*{2em}

P. S. Das Kuvert, das ich machen wollte. ist zu klein ausgefallen, ich schicke dir gleich ein anderes, weil ich deine Antwort nicht zu lange aufhalten will.

\bigskip\Needspace{13\baselineskip}
\begin{center}[3.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Bolyai}.\quad Braunschweig, 11. März 1799.\end{center}
\noindent\hspace*{4em}Nr. VIIIa.

Was \textsc{Stoikowitsch} Dir von \textsc{Negenborn} gesagt hat, ist nur halb wahr, nämlich:

1) Schickt \textsc{Negenborn} keine Mumme[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Eine Art Bier, das in Braunschweig gebraut wird.]}\endgroup] weg, ohne vorher die Bezahlung bekommen zu haben.

2) Kann er nicht immer versprechen, sie binnen 8 Tagen nach G[öttingen] zu liefern, sondern es kann zuweilen länger als 14 Tage dauern.

Das ist gerade der gegenwärtige Fall. Es fährt nur \textls[120]{ein} Fuhrmann regelmäßig nach Göttingen, und dieser war gerade an dem Tag von hier abgefahren, als ich \textsc{Negenborn} deinen Brief übergab.

Wie man in dem Haus, in dem der Fuhrmann einkehrt, sagt, soll er künf-
\clearpage\SourceLeaf{240}\HistoricalHead{231}{R}{GAUSS AN BOLYAI.}
\noindent tigen Sonntag, d[en] 17-ten wiederkommen u[nd] den 19-ten wieder abfahren; allein ich weiß aus eigener Erfahr[un]g, dass man sich auf dergleichen Angaben niemals verlassen kann. Da es also sein könnte, dass du die Mumme erst nach Ostern bekommen könntest, so weiß ich nicht, ob es dann nicht schon zu spät sein würde.

Du wirst also am besten tun (wenn Du überhaupt dann noch welche haben willst), wenn Du Dich selbst dort nach dem Fuhrmann erkundigst (er heißt \textsc{Salge}, aus Steinlage u[nd] wohnt in \textsc{Michaelis}' Haus gegenüber der Jacobi-Kirche, nicht weit von der Post, oder wenn er da nicht wohnen sollte\SourceUncertain{.}{,} wirst Du doch in diesem Haus seine Unterkunft leicht erfahren können\SourceUncertain{)}{]}, wenn er wieder von Cassel zurückkommt, und selbst mit ihm sprichst (das musst Du aber gleich tun, wenn Du diesen Brief bekommst, nämlich diesen Dienstag). Wenn er Dir dann verspricht, früh genug für dich von Braunsch[weig] nach Gött[ingen] zurückzukommen, u[nd Du] die Mumme hab[en] willst, so gibt es drei Wege:

1) Du gibst das Geld dem Fuhrman \textsc{Salge} im Voraus.

2) Du machst mit \textsc{Salge} aus, dass er hier bezahlt u[nd] Du ihm bei Überliefer[un]g das Geld wiedergibst, oder

3) Du schreibst mir, dass \textls[120]{ich} es hier bezahlen soll.

Übrigens beträgt das Geld für Mumme u[nd] Fass 2 Taler 2 gg (zwei Taler, zwei Gutegroschen), außerdem muss[t] Du noch die Fracht beza[h]len, die auch wohl einen halben Taler oder einen Guld[en] betragen könnte. --- (Es mit der Post zu schicken, ist aus mehrer[n] Gründen nicht tunlich, das Porto würde vielleicht auf über 2 T. kommen u[nd] Du riskiertest in ungleich höherem Grad, dass das Fass verunglückte).

Grüße mein[e] Bekannten.\hfill G.\hspace*{2em}

In großer Eile.

\bigskip\Needspace{8\baselineskip}
\begin{center}[4.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Bolyai}.\quad Braunschweig, 5. April 1799.\end{center}
\indent\hspace*{4em}Nr. IX\,a.\hfill Braunschweig, d[en] 5-ten April 1799.\hspace*{2em}

Ich bitte dich, gleich nach Empfang dieses zu dem Kaufmann \textsc{Knieriem} in Göttingen zu gehen, ihm \textls[120]{zwanzig Gute Groschen} auszuzahlen und ihm
\clearpage\SourceLeaf{241}\HistoricalHead{232}{L}{VARIA.}
\noindent zu sagen, dass er dafür \textls[120]{mit der nächsten fahrenden Post} (also am Sonntag) an den H[er]r[n] Hofrat v. \textsc{Zimmermann} hier die \textls[120]{Farbe zum Reinigen des Leders nebst zugehöriger Bürste} zu schicken. Ich brauche Dir bloß zu sagen, dass Du dadurch dem Hofrat Z[\textsc{immermann}] und eben damit auch mir einen sehr großen Gefallen tust; er würde das Geld gleich selbst schicken, wenn reitende Posten Geld annähmen, und wartete er bis zur nächsten fahrenden, so bekäme er die Farbe 8 Tage später.

Die 20 gg. wird dir \textsc{Ide}, der schon nächste Woche zurückreist, wieder mitbringen. Ich würde Dir jetzt mehr schreiben, wenn nicht die Post gleich abginge u[nd] ich hoffte, Dich Deinem Versprechen gemäß recht bald zu sehen.\hfill\textsc{Gauss}.\hspace*{2em}

Empfiehl mich bei \textsc{Seyffer} u[nd] danke ihm in meinem Namen für die Bekanntschaft des H[er]r[n] \textsc{Lieb}.

\bigskip\bigskip
\begin{small}
\begin{center}BEMERKUNGEN.\end{center}
\textsc{Wolfgang Bolyai} schreibt in einem an W. \textsc{Sartorius von Waltershausen} am 13. Juli 1855 gerichteten Brief (siehe \textit{Briefwechsel zwischen C. F. Gauss und Wolfgang Bolyai}, herausgegeben von \textsc{Franz Schmidt} und \textsc{Paul Stäckel}, Leipzig 1899, S. 147—155) in Bezug auf die Briefe, die er (\textsc{Bolyai}) von \textsc{Gauss} empfangen hatte (a. a. O., S. 153), Folgendes:
\begin{list}{}{\leftmargin=2.5em\rightmargin=0pt\listparindent=4em\itemindent=4em\parsep=0pt}
\item[] »Das hiermit Geschickte ist:

\noindent.\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .

5. Seine Briefe; ausgenommen die, die bloß kommissionell sind und nichts Interessantes enthalten, und einen interessanten [vom 6. März 1832], den ich damals meinem Sohn [\textsc{Johann Bolyai}] gegeben habe, der jetzt zur Sauerbrunnenkur abwesend ist. . . . Den Brief gab ich damals meinem Sohn . . . . weil er zugleich die Rezension seines Werkes enthielt, das ich als eine \textit{Appendix} des ersten Bandes meines \textit{Tentamen}\,[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\footnotetext{Das \textit{Tentamen juventutem studiosam in elementa matheseos . . . . introducendi} erschien anonym zuerst 1832, dann in zweiter Ausgabe 1897—1904; eine Auswahl in deutscher Übersetzung gibt P. \textsc{Stäckel} im II. Teil seines Werks über die beiden \textsc{Bolyai} (Leipzig 1913), dort findet sich auch eine zum großen Teil von \textsc{Johann Bolyai} selbst stammende deutsche Fassung seiner im Text erwähnten \textit{Appendix scientiam spatii absolute veram exhibens}.}\endgroup] drucken ließ.«
\end{list}
\noindent Und in dem Brief an denselben Empfänger vom 26. August 1855 schreibt W. \textsc{Bolyai} (a. a. O. S. 158):
\begin{list}{}{\leftmargin=2.5em\rightmargin=0pt\listparindent=0pt\itemindent=-1em\parsep=0pt}
\item[] »Mein Sohn (vom Bad zurückgekommen) hat den Brief [vom 6. März 1832] abgeschrieben, und die Kopie schicke ich hiermit — der Brief von ungefähr 1802 oder 1803 könnte in obiger Hinsicht\,[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\footnotetext{Es handelt sich um die Geschichte der Entdeckung der Methode der kleinsten Quadrate (vgl. Werke VIII, S. 136—141 und X, 1, S. 373—374 und 380).}\endgroup] Auskunft geben, aber er ist neben vielem anderen bei dem barbarischen Einsturz [1848] verbrannt, kaum habe ich das Übrige retten können.«
\end{list}
\end{small}
\clearpage\SourceLeaf{242}\HistoricalHead{233}{R}{GAUSS AN BOLYAI.}\HistoricalFoot{XII.}{30}
Die von \textsc{Bolyai} zurückbehaltenen »kommissionellen« Briefe und auch die Urschrift des Briefes vom 6. März 1832 haben sich im Nachlass des 1905 verstorbenen Professors am reformierten Kollegium zu Klausenburg (Siebenbürgen) \textsc{Samuel Szabó} gefunden, der sie wahrscheinlich nach dem Tod von \textsc{Johann Bolyai} (1860) in Verwahrung genommen hatte. Sie wurden von \textsc{Peter Szabó} (dem Sohn \textsc{Samuels}) zuerst im 25. Band des »Mathematikai es Természettudományi Értesitö« (Budapest 1907, S. 326---338) und dann im 25. Band der »Mathematischen und Naturwissenschaftlichen Berichte aus Ungarn« \SourceUncertain{1909}{1908}, S. 226---240 veröffentlicht; eine fotografische Nachbildung des Briefes vom 6. März 1832 liegt diesen Veröffentlichungen bei. Im Band VIII der Werke ist S. 220---224 der auf die \textit{Appendix} bezügliche Teil des letztgenannten Briefes nach der von \textsc{Johann Bolyai} 1855 angefertigten Abschrift (die auch dem Abdruck im \textit{Briefwechsel} zugrunde lag) wiedergegeben; der Vergleich mit der Urschrift ergibt als einzige bemerkenswerte Abweichung, dass es S. 223 von Bd. VIII im »VII. Lehrsatz« heißen muss »Der Flächeninhalt eines Dreiecks \textit{Z}«. In den \textit{Bemerkungen} \textsc{Stackels}, a. a. O. S. 225, wäre also der vorletzte Absatz zu berichtigen, auch muss es dort im dritten Absatz (Zeile 10 des Textes) statt »Maros-Vásárhely« heißen »Hermannstadt«.

Die Stellen, an denen die wiederaufgefundenen Briefe in den \textit{Briefwechsel} einzureihen wären, sind die folgenden: 1. und wahrscheinlich auch 2. hinter S. 4, zwischen den Briefen II. und III.; 3. hinter S. 17, zwischen den Briefen VIII. und IX.; 4. hinter S. 18, zwischen den Briefen IX. und X. --- Die Datierung des Briefes [1.] ergibt sich aus der (bei \textsc{Peter Szabó} a. a. O., S. 232 abgedruckten) Einladung der Physikalischen Gesellschaft an W. \textsc{Bolyai}, in der es heißt: »Die nächste Versammlung ist kommenden Mittwoch, d. 18. Jul.«.

Die Handschriften hat P. \textsc{Szabó} im Jahr 1909 dem \textsc{Gauss}archiv geschenkt, sodass dieses jetzt den gesamten Briefwechsel zwischen \textsc{Gauss} und W. \textsc{Bolyai} --- mit Ausnahme des 1848 vernichteten Briefes von \textsc{Gauss} (siehe oben) --- besitzt.

\begin{flushright}\textsc{Schlesinger}.\end{flushright}

\vspace{6\baselineskip}
\begin{center}\rule{8em}{0.4pt}\end{center}
\clearpage\endgroup

%% ---- begin parts/varia_43_III_olbers_243_264.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{243}\NoSourceHead
\pdfbookmark[0]{III. Zum Briefwechsel Gauss-Olbers.}{de-div-varia_43_III_olbers_243_264-0}\hypertarget{de-div-varia_43_III_olbers_243_264-0}{}\zlabel{de-div-varia_43_III_olbers_243_264-0}\begin{center}\textbf{III. Zum Briefwechsel Gauss-Olbers.}\end{center}
\begin{center}[1.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Olbers}.\quad Göttingen\SourceUncertain{,}{.} 12. März 1811.\end{center}
\begin{center}{\cyrillicfont\bfseries [ЖУРНАЛ ЧИСТОГО И ПРИКЛАДНОГО ЗНАНИЯ, ОТДЕЛ ФИЗИКО-МАТЕМАТИЧЕСКИХ И ТЕХНИЧЕСКИХ НАУК, ТОМ \GaussLatin{I}-ВЫПУСК \GaussLatin{I},}\\{\small\bfseries Odessa 1921, S. 3, 4.]}\end{center}
\bigskip
\noindent\hspace*{4\parindent}Nr. 239a.\hfill Göttingen, d. 12. März 1811.

Ich bin Ihnen, mein teuerster und verehrtester Freund, noch für Ihre zwei letzten lieben Briefe und für Ihr Memoire über die Kometen den verbindlichsten Dank schuldig, und ich kann die Gelegenheit der Abreise Ihres H[er]rn Sohnes nicht vorbeigehen lassen\SourceUncertain{,}{.} ohne mich in Ihr freundschaftliches Andenken zurückzurufen. Welchen lebhaften Anteil ich an dem Ereignis, das das Schicksal von Br[emen] bestimmt hat, genommen habe, brauche ich Ihnen nicht zu sagen: Ich habe selbst gesehen, wie glücklich Sie sich in Ihrer bisherigen Verfassung fühlten, und kann mir lebhaft denken, mit welchen Empfindungen Sie diese Katastrophe erleben. Möchte der wunderbare Lauf der Weltbegebenheiten in Zukunft von anderen Seiten Ersatz dafür bieten können.

Von meinen Untersuchungen über die Störungen der Pallas werden Sie in unseren gel[ehrten] Anz[eigen\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textbf{Siehe Werke VI, S. 61---64, 322---324.]}}\endgroup] und im Januarheft der M[onatlichen] C[orrespondenz\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{\textbf{Siehe Werke VI, S. 325, \textsc{Gauss} an \textsc{von Lindenau}.]}}\endgroup] gelesen haben. Mit der allgemeinen Theorie habe ich einen kleinen Anfang gemacht; aber es ist abschreckend, wie wenig dies noch gegenüber dem Ganzen ist. Sehr fleißig bin ich freilich noch nicht daran gewesen; aber wenn ich \textls[120]{nur ebenso} fortführe und mich dann dem angefangenen Plan nach ausdehnte, so
\clearpage\SourceLeaf{244}\HistoricalHead{235}{R}{GAUSS AN \SourceUncertain{OLBERS}{ÒLBERS}.}\HistoricalFoot{}{30*}
\noindent würden leicht zwei Jahre bis zur Vollendung erforderlich sein können. Vielleicht ließe sich aber in der Folge, wenn sich die Resultate erst besser überblicken lassen, vieles streichen. Auf alle Fälle denke ich meine Arbeit so weit fortzuführen, dass ich die allgemeine Theorie der Störungen der mittleren Bewegung aufstellen und eben dadurch dann die wirkliche mittlere Bewegung mit großer Schärfe angeben, also vielleicht entscheiden kann, ob sie größer oder kleiner ist als die der Ceres. Meine Methode hat, wie ich Ihnen schon gesagt habe, das Besondere, dass man nicht gut einzelne Resultate (über Säkularänderungen z. B.) geben kann, ohne die ganze Theorie oder doch einen großen Teil davon entwickelt zu haben: Ich kann ungefähr ein Drittel davon als vollendet ansehen, ehe ich es dahin bringe, die mittlere Bewegung angeben zu können. Aber \textls[120]{gewiss} bin ich, auf dem gewählten Weg alle nur irgend merklichen Gleichungen, die von der ersten Potenz der störenden Masse abhängen, zu erhalten: Ich fürchte aber, dass auch die Quadrate derselben, wenigstens beim \Jupiter, noch beträchtliche Gleichungen ergäben, die schwer zu finden sein werden. 4\,000\,000 Ziffern dürften wohl geschrieben werden müssen, ehe die Arbeit vollendet ist.

Haben sie die Bedeckung von \(\alpha\) Tauri am 1. März beobachtet? Ich nur den Austritt, aber die Bedeckung von o Leonis am 7. März vollständig[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Werke XI, 1, S. 272.]}\endgroup].
\begin{center}
\begin{tabular}{@{}l l r r r r c l@{}}
1811 & März & 1 & \(9^{\mathrm{h}}\) & \(47'\) & \(16\overset{\prime\prime}{,}4\) & M.\,Z. & Austritt \(\alpha\) Tauri\\
 & & 7 & 11 & 42 & 43,8 & .\ \ . & Eintritt o Leonis\\
 & & » & 12 & 52 & 58,2 & .\ \ . & Austritt .\ .\ .\ .\ .
\end{tabular}
\end{center}

Die Connaissance des tems 1812 ist mir noch nicht zu Gesicht gekommen. Haben Sie sie schon? Wie ich höre, soll Hr. \textsc{Delambre} meine \textit{Theoria} darin angegriffen haben.

Ich habe in diesem Winter ein paar geschickte und fleißige junge Leute zu Zuhörern gehabt, besonders einen Hamburger namens \textsc{Gerling}, den ich gern der Astronomie erhalten sehen möchte. Ein \textsc{Bessel} ist er freilich nicht, die sind selten, aber ein geschickter und brauchbarer Mann kann er werden.

Die Notwendigkeit, zur Zeitbestimmung oft korrespondierende Sonnenhöhen zu nehmen, hat mich schon vor längerer Zeit zur Berechnung einer besonderen Hilfstafel veranlasst, da die gewöhnlichen Tafeln mit doppelten
\clearpage\SourceLeaf{245}\HistoricalHead{236}{L}{VARIA.}
\noindent Eingängen sehr beschwerlich sind. H[er]rn \textsc{von Zachs} Tafeln gefallen mir nicht; seine beiden Hilfswinkel, die gar keine Bedeutung haben, sind ganz ohne Not herangezogen. Nach meiner Tafel rechnet man sehr bequem, wenn man eine Ephemeride für das Jahr hat\ \ Ich habe sie jetzt durch H[er]rn \textsc{Gerling} ausführlicher neu berechnen lassen und an H[er]rn \textsc{von Lindenau} geschickt. Letzteren erwarte ich in Kürze hier zu einem Besuch. Er wird mir ein Stativ für den Sextanten mitbringen, das ich im Winter habe anfertigen lassen.

Von der Pal[l]as und Ceres habe ich ganz gute Beob[achtungen]. Für die \Opposition{} [der] Vesta hat H[er]r \textsc{von Lindenau} auch schon beobachtet, wie er schreibt, aber die Juno nicht finden können.

Mit \textsc{Bessels} Promotion geht es doch vielleicht noch nach Wunsch.

Leben Sie wohl, teurer \textsc{Olbers}, und erfreuen Sie bald wieder mit einem Brief
\begin{flushright}Ihren C. F. G.\hspace*{2em}\end{flushright}

\bigskip\Needspace{13\baselineskip}
\begin{center}[2.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Olbers}.\quad Göttingen, 20. März 1812.\end{center}
\noindent\hspace*{3em}Nr. 256a.\hfill Göttingen März 20, 1812.\par
\indent Ich kann Ihren Sohn, \SourceUncertain{teuerster}{theuerstar} Freund, nicht abreisen lassen, ohne Ihnen meine Teilnahme an Ihrer Freude \SourceUncertain{auszudrücken,}{auszudrücken.} die Ihnen seine Rückkehr und seine vielseitige Ausbildung bereiten muss: Allgemein wird hier der Weggang dieses liebenswürdigen Jünglings bedauert werden. Ihnen danke ich zugleich für Ihren letzten gütigen Brief, mit dem Sie mir eine große Freude gemacht haben. Da Sie unsere gel[ehrten] Anz[eigen] noch immer nicht erhalten, so schicke ich Ihnen hier ein paar Blätter \SourceUncertain{davon,}{davon.} zugleich einen Abdruck der Abhandlung über die Pallas[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textit{Disquisitio de elementis ellipticis Palladis} etc., Werke VI, S. 1---24.]}\endgroup], die ich Ihnen bei Ihrem zu flüchtigen Hiersein zu überreichen bloß vergessen haben muss: Ich hatte in der Tat geglaubt, sie Ihnen damals gegeben zu haben, und sehe erst aus der Anführung des Auszuges in der M[onatlichen] C[orrespondenz], dass dies nicht der Fall gewesen ist. Die Abhandlung über die transz[endenten] Funktionen[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{\textit{Disquisitiones generales circa seriem} etc., Werke III, S. 123---162.]}\endgroup] ist noch nicht abge-
\clearpage\SourceLeaf{246}\HistoricalHead{237}{R}{GAUSS AN OLBERS.}
\noindent druckt: Die Tafel für \(\log\Pi z\) und für \(\Psi z\) ist mit größter Sorgfalt berechnet, jene auf 20 Dezimalen von mir\SourceUncertain{,}{.} diese auf 18 Dezimalen von H[er]rn \textsc{Nicolai} unter meiner Leitung, und beide gehen, nicht wie in den gel[ehrten] Anz[eigen\,\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Werke III, S. 197—202; dort ist S. 202 der im weiteren Brieftext beanstandete Druckfehler berichtigt.]}\endgroup] durch einen Druckfehler steht, von \(z=1\) bis \(z=2\)\SourceUncertain{,}{.} sondern von \(z=0\) bis \(z=1\). Die Rechnungen waren größtenteils schon vollendet, als ich durch einen Brief von unserem \textsc{Bessel} erfuhr, dass auch er eine ähnliche Tafel für \(\log\frac{\Pi z}{\sqrt{\pi}}\) berechnet habe, obwohl nur auf 10 Dezimalen; die größere Ausdehnung der meinigen und der Wunsch, zugleich H[er]rn \textsc{Nicolais} Tafel abdrucken zu lassen, bestimmten mich, unsere Tafeln nicht zu unterdrücken. Sobald der Druck vollendet ist, werde ich bei erster Gelegenheit das Vergnügen haben, Ihnen ein Exemplar zu übersenden.

Seit der Vollendung dieser Arbeit habe ich mich wieder an die Störungen der Pallas gemacht und darin bereits große Fortschritte getan. Ich habe Ihnen bereits gemeldet, dass ich vor einem halben Jahr zwei Elemente, nämlich Neigung und Knotenlänge, erledigt und dafür zusammen etwa 80 Gleichungen[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Vgl. Werke VII, S. 518—524.]}\endgroup] gefunden hatte: Seitdem habe ich wieder zwei Elemente vollendet, die mittlere Distanz und die Exzentrizität\SourceUncertain{,}{.} und bin mit dem Ergebnis zufrieden; für jene habe ich 60, für diese 70 Gleichungen[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\endgroup]\SourceUncertain{,}{.} ohne die Säkulargleichung der letzteren, die sehr beträchtlich ist und in einer jährlichen Abnahme des Winkels \(\varphi\) von \(11\overset{\prime\prime}{,}13\) besteht. Besonders die Untersuchungen über die mittlere Distanz haben mir schon einige sehr merkwürdige Resultate geliefert. Ich finde den mittleren Wert \(\log\cdot\cdot=0{,}4426282\). Ich halte es also 1) für entschieden, dass die mittlere Bewegung der Pallas langsamer ist als die der Ceres. Zweitens wird eine große Gleichung von etwa \(50'\) stattfinden, die von \(5\Jupiter-2\Pallas\) abhängt und deren Periode etwa 82 Jahre beträgt[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\endgroup]. Drittens ist die 7-fache mittlere Bewegung der Pallas der 18-fachen des Jupiter fast genau gleich. Es muss daher also \textls[120]{entweder} eine ungeheure Gleichung, von \(7\Pallas-18\Jupiter\) abhängig, entstehen, \textls[120]{oder} beide werden vollkommen gleich sein[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{Vgl. Werke VII, S. 421 und 557.]}\endgroup]. Ich halte das Letztere für \textls[120]{viel} wahrscheinlicher (ungefähr so, wie man ähnliche Phänomene an der Rotation des Mondes und an den Jupiterstrabanten
\clearpage\SourceLeaf{247}\HistoricalHead{238}{L}{VARIA.}
\noindent hat); doch entscheiden werde ich darüber erst dann können, wenn meine Arbeit noch einmal mit verbesserten Elementen in doppelter Ausdehnung ausgeführt ist. Dies Letztere ist übrigens durchaus unerlässlich, und ich werde daher meine bisherige Arbeit, die in 2 Monaten vollendet sein wird, wenn ich dabei bleiben kann (um noch die Länge des Perihels und die Epoche hinzuzufügen, welche Elemente noch weit mehr Arbeit machen als die 4 bisher bearbeiteten Elemente), nicht an das Institut schicken; ob ich mich aber zu jener Wiederholung in doppelter Ausdehnung werde entschließen können, weiß ich noch nicht, eine solche Arbeit[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Diese zweite Rechnung der Pallasstörungen hat \textsc{Gauss} tatsächlich ausgeführt; sie ist aus dem Nachlass Werke VII, S. 529—561 veröffentlicht.]}\endgroup] ist in der Tat ein großes Opfer, für das der ausgelobte Preis kein Ersatz[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Über den Pariser Preis vgl. Werke VII, S. 413, 415, 416, 419—420, 426, 427 (!), 433.]}\endgroup] ist und zu dem man nur durch das Interesse an der Sache selbst ermuntert werden kann. Die Hilfe, die ich bei diesen Rechnungen von den H[e]rr[e]n \textsc{Nicolai}, \textsc{Gerling} und \textsc{Harding} haben kann, macht verhältnismäßig doch nur einen \textls[120]{sehr} kleinen Teil des Ganzen aus: Ich habe diese Herren dazu gebraucht\SourceUncertain{,}{.} die numerischen Werte der Störungen der 2 genannten Elemente für die 7 bisher beobachteten Oppositionen zu berechnen, und sie damit fast 14 Tage beschäftigt; hätte ich die von mir selbst gemachten Rechnungen unter sie verteilen wollen, so hätte bloß für die mehrfach genannten Elemente jeder von ihnen einige Monate benötigt. Den geschicktesten, H[er]rn \textsc{Nicolai}\SourceUncertain{,}{.} entbehre ich auch jetzt ganz, da er für 6 Wochen verreist ist, ebenso wie auch H[er]r \textsc{Wachter}, der sonst auch etwas helfen könnte; es bleibt mir also, da \textsc{Harding} so unsicher rechnet, dass ich doch selbst alles nachrechnen und 10 p[ro] C[ent] korrigieren muss, und ich ihn also zu Rechnungen, deren Teile nicht ganz unabhängig voneinander sind, gar nicht gebrauchen kann, nur H[er]r \textsc{Gerling}, der zwar gut rechnet und willig ist, dem ich aber doch nur von Zeit zu Zeit solche mechanischen, an sich nicht instruktiven Rechnungen zumuten kann. Hätte ich ein Büro von einem Dutzend solcher junger Leute wie \textsc{Gerling} und \textsc{Nicolai}, über deren Zeit ich ganz verfügen könnte, so würde ich mich anheischig machen, sämtliche Störungsgleichungen der Pallas durch Jupiter, deren Zahl nahezu 400 betragen wird, binnen eines Vierteljahres zu liefern.

Der geringe Unterschied zwischen der mittleren Bewegung der \Pallas{} und \Ceres{}
\clearpage\SourceLeaf{248}\HistoricalHead{239}{R}{GAUSS AN OLBERS.}
\noindent wird in den Bewegungen beider Planeten eine Störung hervorbringen, deren Periode etwa 2000 Jahre betragen wird; theoretisch betrachtet wird man, wenn ihre Werte durch Beobachtungen nach 2000 Jahren ermittelt werden können, daraus die Massen der Pallas und Ceres bestimmen können; ob dies aber praktisch möglich sein wird, lasse ich noch dahingestellt, denn wenn die Massen dieser Planeten etwa nur \(\frac{1}{1000000}\) so groß wären wie die des \Jupiter, so würden die Gleichungen \textls[120]{vielleicht} kaum 1\(''\) betragen können\SourceUncertain{,}{.} doch, wie gesagt, ich müsste erst etwas genauere Überschläge machen, um darüber mit mehr Bestimmtheit sprechen zu können.

An unserer Sternwarte wird jetzt wieder gebaut, die Mauern stehen beinahe und die Einschnitte sind fertig; der Architekt denkt allmählich an die Kuppel. Hier ist er nun in einer Verlegenheit, in der ich Sie, teuerster Freund, um Ihren gütigen Rat bitte. Er weiß nämlich noch nicht, auf welche Weise der Verschluss des Spalts in dem Drehdach am zweckmäßigsten zu bewerkstelligen sein wird. Ich habe an einen Schieber gedacht, der\vadjust{\medskip\noindent\begin{tikzpicture}[x=0.75cm,y=0.75cm,line width=0.5pt]
\draw (0.45,0) -- (0.45,2.45);
\draw (0.68,0) -- (0.68,2.35) -- (0.45,2.35);
\draw (4.55,0) -- (4.55,2.45);
\draw (4.32,0) -- (4.32,2.35) -- (4.55,2.35);
\draw (0.45,2.45) arc[start angle=180,end angle=0,x radius=2.05,y radius=1.27];
\draw (0.68,2.45) arc[start angle=180,end angle=0,x radius=1.82,y radius=1.10];
\draw[line width=2.2pt] (0.40,2.35) -- (0.45,2.45) arc[start angle=180,end angle=97,x radius=2.05,y radius=1.27];
\draw[->,>=stealth] (2.75,3.82) to[bend left=3] (3.45,3.78);
\end{tikzpicture}\medskip} sich seiner Länge nach bewegte. Wahrscheinlich haben Sie die Einrichtungen, die in dieser Hinsicht auf den Pariser Sternwarten bestehen, sowie die ganze Art\SourceUncertain{,}{.} die Kuppel zu drehen, besichtigt, und Sie verpflichten uns daher sehr, wenn Sie uns Ihren Rat darüber mitteilen. Die Kuppel soll nicht halbkugelförmig werden, um wegen der Größe des Durchmessers (den ich gern um ein Drittel kleiner gewünscht hätte, wenn nicht schon die ganze ursprüngliche Anlage des Fundaments auf eine so große Kuppel berechnet gewesen wäre) das Gewicht wenigstens etwas zu vermindern. Sollte also meine Idee hinsichtlich der Klappe ausführbar sein, so dürfte der Bogen der Kuppel nicht elliptisch sein, sondern müsste ein Kreissegment sein.

Noch einmal auf die Pallas zurückzukommen: Ich bin äußerst begierig zu sehen, wie die Ephemeride dieses Jahr übereinstimmen wird, bisher hat aber das unerträglich schlechte Wetter die Aufsuchung noch nicht erlaubt. Sollten Sie bald einmal vom Wetter besser begünstigt werden und eine Viertelstunde darauf verwenden wollen, so würden Sie mich durch baldige Mitteilung der Beobachtung sehr verpflichten. Ich \textls[120]{hoffe}, dass die Ephemeride nicht viel mehr als eine Minute abweichen kann.
\clearpage\SourceLeaf{249}\HistoricalHead{240}{L}{VARIA.}
Ich habe das Vergnügen, Ihnen noch einen Abdruck der \textsc{Wachter}schen Tafel für die Sonnenkoordinaten zu übersenden, da Sie das Januarheft der M[onatlichen] C[orrespondenz] ja erst später erhalten. Ich hoffe\SourceUncertain{.}{,} dass Ihnen ihr Gebrauch Vergnügen bereiten wird.

Sie hatten einmal die Güte, mir Ihre Abhandlung \textit{de Mutationibus Oculi Internis} zu schenken, leider aber bin ich durch den seitdem verstorbenen Professor \textsc{Heyer} in Braunschweig darum gekommen. Sollten Sie noch ein Exemplar davon übrig haben, das Sie mir bei Gelegenheit einmal schicken könnten, so wäre ich Ihnen sehr verpflichtet.

Leben Sie wohl, mein teuerster Freund, und erfreuen Sie bald wieder mit einem Brief\hfill Ihren treu ergebensten\hspace*{1.5em}\par
\noindent\hfill C. F. \textsc{Gauss}.\hspace*{4.5em}\par

\medskip
P. S. Soeben habe ich mit den Störungen der Länge des Perihels begonnen, und zwar zunächst die Säkularbewegung berechnet. Ich finde sie sehr klein, und zwar (siderisch) jährlich \(=-2\overset{\prime\prime}{,}096\) in der Bahn, oder \(-8\overset{\prime\prime}{,}22\) nach gewöhnlicher Art dargestellt. So kann man also jetzt schon mit ziemlicher Genauigkeit berechnen, wie viel sich die kleinste Distanz der Ceresbahn von der Pallasbahn jährlich ändert, ob sie zu- oder abnimmt. Ich sehe soeben mit Erstaunen\SourceUncertain{.}{,} wie enorm \textsc{Carlinis}, wahrscheinlich nach \textsc{Laplace}s Methoden berechnete, Säkularänderungen\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{M[onatliche] C[orrespondenz], XVI, [1812, S.] 549.}\endgroup{} von den meinigen abweichen. Ob er falsch gerechnet hat oder ob die Schuld an der Methode liegt --- was sehr wohl sein könnte ---, kann ich nicht entscheiden: Aber für meine Resultate, wenigstens in Bezug auf Knoten, Neigung und Exzentrizität, kann ich einstehen.

\begin{center}
\begin{tabular}{l@{\quad}l@{\qquad\qquad}l}
 & \hspace*{1em}\textsc{Gauss} & \textsc{Carlini}\\
Neigung & \(+\phantom{0}4\overset{\prime\prime}{,}98\) & \(+\phantom{0}0{,}81\)\\
Knoten & \(-35{,}23\) & \(-57{,}2\)\\
\(\varphi\) & \(-11\overset{\prime\prime}{,}13\) & \(-\phantom{0}1\overset{\prime\prime}{,}4\)\\
Perihel\ \raisebox{-.5\baselineskip}[0pt][0pt]{\(\left\{\vphantom{\begin{array}{l}0\\0\end{array}}\right.\)} & \(-\phantom{0}2{,}10\) & \(+56{,}1\)\\
 & \(-\phantom{0}8{,}22.\) & \\
\end{tabular}
\end{center}
\clearpage\SourceLeaf{250}\HistoricalHead{241}{R}{GAUSS AN OLBERS.}\HistoricalFoot{XII.}{31}
\begin{center}[3.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Olbers}.\quad Göttingen, 31 März 1812.\end{center}

Nr. 258a.

Recht vielen Dank, teuerster \textsc{Olbers}, für Ihren gütigen Brief vom 28. Ich \SourceUncertain{freue}{fieue} mich über die Aufmerksamkeit, die Sie meiner \textit{Disqu}[\textit{isitio}] \textit{de el}[\textit{ementis}] \textit{P}[\textit{alladis}] geschenkt haben, und danke Ihnen für die Mitteilung Ihrer Methode, die Gleichungen aufzulösen. Es ist mir sehr klar, dass Sie bei deren Anwendung schneller zum Ziel kommen, aber, mein allerteuerster Freund, es ist mir nicht so klar, dass durch dieses Verfahren der Bedingung der kleinsten Summe der Quadrate Genüge geleistet wird. Nehme ich nur zwei Gleichungen und eine unbekannte Größe
\[
n+ap=0,\quad n'+a'p=0,
\]
\noindent\makebox[.4\textwidth][l]{so gibt mein Verfahren}\(p=-\frac{an+a'n'}{aa+a'a'}\),\par
\noindent\makebox[.4\textwidth][l]{das Ihrige}\(p=-\frac{a'n+an'}{2aa'}\)\,.\par
\noindent Also letzteres, wenn die Größen \(a\), \(a'\) sehr ungleich sind und beiden Gleichungen nicht genau Genüge geleistet werden kann, ein sehr verschiedenes Resultat von dem ersteren. Ich gestehe Ihnen, dass ich, da Sie selbst sagen, »\textls[120]{es sei klar, dass durch Ihr Verfahren jener Bedingung Genüge geschehe}«, fürchte, letzteres nicht recht verstanden zu haben, und bitte daher angelegentlichst um Belehrung hierüber, da auch ich fast täglich Gelegenheit habe, jene Methode anzuwenden, und es mir also sehr erwünscht wäre, an die Stelle meines Verfahrens ein noch kürzeres setzen zu können.

Mit der Säkularbewegung des Perihels der Pallas verhält es sich so:

\begingroup\GaussNewcommand{\thefootnote}{*)}%
\par\medskip\noindent
\begin{tikzpicture}[x=0.9cm,y=0.9cm,font=\sffamily\bfseries\small]
\path (0.2,0.3) (15.5,-1.9);
\draw (0.95,-0.10) -- (3.95,-1.68);
\node at (0.95,-0.10) {$\ast$};
\node[anchor=west] at (1.05,0.05) {Fester\ Punkt};
\node[rotate=-28] at (1.80,-0.92) {Ekliptik};
\draw (2.40,-0.85) -- (10.65,-0.85);
\node at (2.45,-0.60) {\AscNode};
\draw[dashed] (3.20,-1.28) -- (9.35,-1.28);
\node at (3.05,-1.55) {\AscNode$'$};
\draw[densely dotted] (5.90,-0.85) -- (5.90,-1.28);
\node at (5.90,-0.62) {Q};
\node at (6.60,-0.62) {P};
\fill (6.60,-0.85) circle (0.03);
\node at (5.95,-1.58) {P$'$};
\draw[-latex,line width=1.5pt] (9.90,-0.88) -- (11.60,-0.88);
\node[align=center,font=\normalfont] at (13.9,-0.65) {Bewegungsrichtung\\nach der Folge\\der Zeichen\footnotemark.};
\end{tikzpicture}%
\footnotetext{Die Figur sollte für die wirkliche Pallas eigentlich so gezeichnet sein:\par\noindent
\begin{tikzpicture}[x=0.9cm,y=0.9cm,font=\sffamily\bfseries\small]
\path (0.2,0.3) (15.5,-1.4);
\draw (2.90,0.15) -- (4.70,-1.40);
\draw[dashed] (2.55,-0.35) -- (11.30,-0.35);
\draw (2.40,-0.90) -- (11.50,-0.90);
\fill (11.50,-0.90) circle (0.04);
\draw (3.42,-0.38) .. controls (3.48,-0.55) and (3.60,-0.58) .. (3.68,-0.66) .. controls (3.80,-0.76) and (3.92,-0.80) .. (4.02,-0.90);
\draw[-latex] (9.57,-0.90) -- (9.57,-0.37);
\node at (3.62,-0.05) {\AscNode$'$};
\node at (9.57,-0.05) {A$'$};
\node[anchor=east] at (2.42,-0.85) {35$''$};
\node at (3.95,-1.20) {\AscNode};
\node at (9.57,-1.20) {Q};
\node at (10.50,-1.18) {4$''$8};
\node at (11.50,-1.18) {A};
\node[anchor=west,font=\normalfont] at (11.95,-1.18) {(Aphel).};
\end{tikzpicture}}%
\endgroup
\clearpage\SourceLeaf{251}\HistoricalHead{242}{L}{VERMISCHTES.}
\noindent Man betrachtet zuerst die Ebene der Pallasbahn für sich und stellt sie durch einen größten Kreis \(\AscNode P\) . . dar. Ist das Perihel jetzt in \(P\), kommt die Ebene nach einem Jahr in die Lage der punktierten Linie, ist das Perihel dann in \(P'\) und \(P'Q\) senkrecht auf \(\AscNode P\), so nenne ich \(PQ\) das absolute Rückwärtsgehen des Perihels, welches \(=-4\overset{\prime\prime}{,}787\) ist. Allein die gewöhnliche Art, die Lage des Perihels anzugeben, geschieht durch die Beziehung auf die Ekliptik, also durch den Ausdruck \(\ast\AscNode+\AscNode P\), und nach einem Jahr durch \(\ast\AscNode'+\AscNode'P'\). Nun ist, wenn \(\AscNode\AscNode'=\partial\AscNode\) gesetzt wird, \(\AscNode'P'=\AscNode Q-\cos i\,.\,\partial\AscNode\), also die Änderung der Länge des Perihels in einem Jahr
\[
=-4\overset{\prime\prime}{,}787+(1-\cos i)\,\partial\AscNode,
\]
\noindent also, weil
\[
\begin{aligned}
\partial\AscNode&=-35\overset{\prime\prime}{,}227\\
1-\cos i&=\phantom{-3}0,1768,
\end{aligned}
\]
\noindent\begin{tabular}{@{}l@{\ \ }l@{}}
jährliche Bewegung des Perih. \textls[120]{sider.} & \(=-4\overset{\prime\prime}{,}787-6\overset{\prime\prime}{,}228=-11\overset{\prime\prime}{,}015\)\\
und die tropische Bewegung & \(=+39\overset{\prime\prime}{,}1.\)
\end{tabular}

Seit meinem letzten Brief habe ich die Rechnungen mit großer Anstrengung fortgesetzt und das Perihel ganz erledigt, ich habe 85 Gleichungen, die über \(1''\) gehen, die größte ist \(785''\)[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vgl. Werke VII, S. 520.]}\endgroup]. Außerdem habe ich auch schon die Störungen der Epoche ungefähr zur Hälfte vollendet, wofür ich etwa 120---130 Gleichungen erhalten werde, die sich aber in etwa 66 werden verschmelzen lassen,
\begin{center}
\begin{tabular}{@{}l@{\ \ }l@{\ \ }r@{}}
also dann & Neigung & 41\\
 & Knoten & 41\\
 & große Achse & 60\\
 & Exzentrizit[ät] & 71\\
 & Perihel & 85\\
 & Epoche & 66\\\cline{3-3}
 & & 364
\end{tabular}
\end{center}
\noindent Ich habe aber in den Vorbereitungen (die übrigens der größere Teil der Arbeit waren u[nd] mich ungefähr ½ Jahr beschäftigten) meinen Zuschnitt nur so gemacht, dass ich diejenigen Gleichungen nicht mit Genauigkeit berechnen
\clearpage\SourceLeaf{252}\HistoricalHead{243}{R}{GAUSS AN OLBERS.}\HistoricalFoot{}{31\textsuperscript{*}}
\noindent kann, die von der mehr als 11fachen \Jupiter{}-Länge abhängen, und doch sind von solchen Gleichungen, die von der 11fachen \Jupiter{}-Länge abhängen\SourceUncertain{.}{,} beim Perihel noch 5 gewesen, u[nd] bei \AscNode{} und Neigung war ich nur bis zur 8fachen \Jupiter{}-Länge fortgeschritten. Ich bin daher gewiss, dass bei einer vollständigeren Rechnung die Anzahl aller Gleichungen über 400 gehen wird, selbst wenn man beim Perihel diejenigen unterdrückt, die unter \(2''\) sind --- (zwischen \(1''\) und \(3''\) hatte ich 27). Binnen 8 Tagen hoffe ich nun so weit zu sein, dass ich allenfalls auf 100 Jahre voraus oder zurück\SourceUncertain{,}{.} einen Pallasort auf ein paar Minuten genau berechnen könnte. Die einzelnen Gleichungen werden sich freilich bei einer zweiten Rechnung nach verbesserten Elementen zum Teil noch bedeutend ändern, und die Störungen von \Saturn{} und \Mars{} mögen auch nicht ganz unbedeutend sein. Die große von \(5\Jupiter-2\Pallas\) abhängende Gleichung, deren Periode 83 Jahre beträgt, steigt auf \(56'\), und ich bin jetzt beinahe so gut wie gewiss, dass \(18\Jupiter\) und \(7\Pallas\) \textls[120]{genau} gleich sind. Mir scheint dies eine der merkwürdigsten\SourceUncertain{,}{.} in unserem Sonnensystem seit einiger Zeit gemachten Entdeckungen zu sein, \textls[120]{die ich aber noch} \textbf{ganz} \textls[120]{für sich zu behalten bitte}. Meine Rechnungen geben mir[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vgl. Werke VII, S. 604.]}\endgroup]
\begin{center}\begin{tabular}{l@{\qquad}l}
mittl.\ tägl.\ sid.\ Bew.\ \Pallas & \SourceUncertain{\(769''20208\)}{\(769\overset{\prime\prime}{,}20208\)}\\
\ 7fach\ .\ .\ .\ .\ .\ . & 5384,41455\\
18\,\Jupiter\ \ .\ .\ .\ .\ .\ . & 5384,39227.
\end{tabular}\end{center}
\noindent sie könnten 100-mal stärker voneinander abweichen, und doch würde sich durch die Einwirkung [von] \Jupiter{} die \textls[120]{vollkommene} \textbf{mittlere} Gleichheit von selbst herstellen müssen, wenn mein Überschlag richtig ist. Mit Ungeduld erwarte ich daher das Wiedererscheinen der \Pallas{} in diesem Jahr, um die mittlere Bewegung aus den Beobachtungen noch schärfer zu bestimmen.

Worin besteht denn \textsc{Bessels} Entdeckung? Ich weiß davon kein Wort. Ich sehe aus \textsc{Piazzis} Katalog[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{G. \textsc{Piazzi}, \textit{Praecipuarum stellarum inerrantium positiones mediae, ineunte seculo} XIX; \textit{ex observationibus habitis in specula panorm. ab} 1791 \textit{ad} 1802. Panormi 1803.]}\endgroup], dass 61 Cygni von \textsc{Flamsteed} um \(10'\) anders als von P[\textsc{iazzi}] angesetzt ist: haben also die \textsc{Bradley}schen Beobachtungen vielleicht gezeigt, dass dies kein Fehler, sondern Folge einer starken Eigenbewegung ist? Doch hierin kann die Entdeckung wohl nicht bestehen, wenigstens nicht allein, da man ja auch schon andere Sterne von starker Eigenbewegung
\clearpage\SourceLeaf{253}\HistoricalHead{244}{L}{VERMISCHTES.}
\noindent hat, wie eben \textsc{Bessel} dies, soviel ich weiß, von mehr als einem Stern in der Cassiopea aus \textsc{Bradleys} Beobachtungen geschlossen hat. Ich bitte Sie also sehr, teuerster Freund, mir recht bald etwas mehr darüber mitzuteilen.

Um noch einmal auf die Pallas zu kommen: Meine Bemerkung wird in der Folge dazu dienen können, die Einrichtung der Tafeln sehr abzukürzen, denn alle Gleichungen, die vom \Jupiter{} herrühren, werden Perioden haben, die ganzzahlige Bruchteile von 83 Jahren sind, und man kann daher für jedes Element sämtliche Gleichungen durch eine einzige Tafel darstellen, zu der noch eine säkul[are] Variation kommen muss. Ist diese Tafel einmal da (wozu aber eine vieljährige Arbeit nötig sein wird, wenn eine Person sie herstellen soll), so kann man auf mehrere 1000 Jahre die Pallasörter (abgesehen von den \Saturn{}- und \Mars{}-Störungen) fast ebenso schnell berechnen wie nach rein elliptischen Elementen. Aber welch eine mehr als herkulische Arbeit, erst dahin zu gelangen![\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vgl. Werke VII, S. 565 ff.]}\endgroup]

Den Kometen habe ich seit dem 2. Febr[uar] nicht wieder gesehen. Im März war es einmal heiter, aber ich war nicht imstande, an dem Platz, den ihm die Ephemeride anwies, oder in der Nähe eine Spur des Kometen wahrzunehmen.

Zu meiner Abhandlung \textit{de elem}[\textit{entis}] \textit{ell}[\textit{ipticis}] \textit{P}[\textit{alladis}] hatte ich noch etwa ein halbes Dutzend Druckfehler bemerkt, die ich H[er]rn v. \textsc{Lindenau} mitteilte: Er hat aber unterlassen, sie in der M[onatlichen] C[orrespondenz] eigens anzuzeigen, und nur in seinem Auszug davon Gebrauch gemacht. Falls sich also in diesen nicht neue Druckfehler eingeschlichen haben, so wird dessen Vergleich mit der Abhandlung hinsichtlich der Formeln zur Verbesserung der letzteren dienen können.

Leben Sie recht wohl, teuerster \textsc{Olbers}, und erfreuen Sie doch recht bald wieder mit einigen Zeilen\hfill Ihren ganz eigenen\hspace*{4em}
\begin{flushright}C. F. G.\hspace*{1em}\end{flushright}

\medskip
P.\,S. Soeben sehe ich noch in \textsc{Piazzis} Katalog, dass 61 Cygni ein Doppelstern ist. Hat vielleicht \textsc{Bradley} den Nebenstern mitbeobachtet\SourceUncertain{,}{.} und ist dieser mit fortgerückt? Also \textsc{Herschels} Hypothese, dass mehrere Fixsterne zusammengehören können, bestätigt? Habe ich richtig geraten? Dann wäre ich sehr neugierig auf die relative Bewegung des Comes gegenüber 61. Ich warte
\clearpage\SourceLeaf{254}\HistoricalHead{245}{R}{GAUSS AN OLBERS.}
\noindent mit Verlangen auf nähere Nachricht und werde, da in 19 Jahren die Eigenbewegung von 61 sehr merklich sein muss, sobald es klar wird, nachsehen, ob die Sterne jetzt ebenso zueinander stehen wie \textit{Hist. Cel.}\,[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{Jos. Jérôme de Lalande}, \textit{Histoire céleste française, contenant les observations faites par plusieurs astronomes français,} Paris 1801.]}\endgroup] p. 14. Schade, dass \textsc{Piazzi}, der nicht mit \textit{Hist. Cel.} übereinzustimmen scheint, das Jahr seiner Beobachtungen nicht vermerkt hat. In Eile.

Hat \textsc{Bessel} vielleicht auch eine jährliche Parallaxe von 61 gefunden?

Mein armer \textsc{Gerling} ist jetzt in großer Verlegenheit, dass er mit zur Nationalgarde eingezogen werden könnte. Wenn ihm doch davon geholfen werden könnte!

\bigskip\Needspace{13\baselineskip}
\begin{center}[4.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Olbers}, Göttingen 20. April 1812.\end{center}
\noindent\hspace*{4em}Nr. 259\,a.

Mit der lebhaftesten Anteilnahme habe ich durch H[er]rn \textsc{von Lindenau} die Nachricht erhalten, dass Sie, mein allerteuerster Freund, zum Mitglied des französischen Gesetzgebungskorps ernannt worden sind; empfangen Sie dazu meinen herzlichen Glückwunsch. Aus einem Brief Ihres H[er]rn Sohnes an \textsc{Harding} schließe ich, dass Sie schon in diesem Sommer dadurch zu einer Reise nach Paris veranlasst werden: Richten Sie es dann doch ja so ein, dass Sie Ihre Rückreise über Göttingen nehmen und sich einige Zeit bei uns aufhalten. Erfüllen Sie mir doch ja diesen sehnlichen Wunsch, lieber \textsc{Olbers}! Erlauben es dann meine Amtsgeschäfte, so begleite ich Sie bis Bremen.

Für die Mitteilung Ihrer Pallasbeobachtung danke ich sehr. Auch ich hatte sie am 4. April aufgefunden, aber erst am 9. und auch nur unvollständig beobachtet. Sind Sie um die Zeit der Opposition noch in Bremen, so verpflichten Sie mich sehr, wenn Sie bei Gelegenheit einige Beobachtungen machen: Mit festen Instrumenten wird sie, wie ich wegen ihres schwachen Lichts fürchte, dieses Jahr schwerlich beobachtet werden, und für unseren Standort steht sie in den kurzen Sommernächten zu hoch.

Es ist mir eben nicht wahrscheinlich, dass außer der Pallas auch die anderen neuen Planeten hinsichtlich ihrer mittleren Bewegung ein rationales
\clearpage\SourceLeaf{255}\HistoricalHead{246}{L}{VARIA.}
\noindent Verhältnis zur Jupiterbewegung haben. Bei der Ceres wird die von \(7\Ceres-18\Jupiter\) abhängige Gleichung schwerlich \textls[120]{eine} Sekunde betragen; \textls[120]{vielleicht} gibt es bei der Juno etwas Ähnliches, dass \(7\Juno=19\Jupiter\), aber wahrscheinlich ist es nicht, und es müsste erst eine Arbeit von einem Jahr ausgeführt werden, um darüber etwas zu entscheiden. Vielleicht übernimmt der junge \textsc{Nicolai} unter meiner Aufsicht die Störungen der Juno durch Jupiter.

\textls[120]{Einen kleinen} Anfang, d.\,h. eine Arbeit von 15 Tagen, täglich etwa 8 Stunden, habe ich mit der zweiten Störungsrechnung[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vgl. Werke VII, S. 529 ff.]}\endgroup] gemacht, aber jetzt, wo ich wieder Vorlesungen halten muss, werde ich sie liegen lassen müssen. Ich müsste alle anderen Arbeiten liegen lassen, wenn sie in einem Jahr vollendet werden sollte; so werden vielleicht 2 oder 3 Jahre darüber vergehen, oder sie bleibt ganz liegen und ich mache nur die Methode bekannt. An meiner Vorlesung über die Reihe [\(F(\alpha,\beta,\gamma,x)\)] wird jetzt gedruckt.

Auf Ihre Bemerkungen über die Methode der kleinsten Quadrate muss ich noch Folgendes erwidern. Sie nehmen drei Bestimmungen, durch gleich gute Beobachtungen, von ein und derselben Größe an:
\[
\begin{aligned}
x&=n\\
2x&=n'\\
3x&=n''.
\end{aligned}
\]
\noindent Es fragt sich nun: Soll man
\[
x=\frac{n+n'+n''}{6}\quad\text{oder}\quad x=\frac{n+2n'+3n''}{15}
\]
\noindent setzen? Es ist klar, dass die Genauigkeit der drei Werte \(n\), \(\tfrac{1}{2}n'\), \(\tfrac{1}{3}n''\) im Verhältnis der Zahlen 1, 2, 3 steht, aber, mein teuerster Freund, ich sehe nicht ein, worauf Sie die Folgerung stützen, dass man wirklich den wahrscheinlich\textls[120]{sten} Wert erhalte, wenn man jene Werte mit diesen Zahlen multipliziert und die Summe der Produkte durch deren Summe dividiert. Sie nehmen dies stillschweigend \textls[120]{gleichsam als Axiom} an, aber als ein solches leuchtet es mir nicht ein, sondern mir scheint, um zu entscheiden, welcher Wert wirklich der wahrscheinlichste sei, müsse man tiefer in die Theorie der Wahrscheinlichkeit der Ursachen aus den Ereignissen eindringen und dann auch notwendig das Gesetz der Wahrscheinlichkeit der größeren und kleineren
\clearpage\SourceLeaf{256}\HistoricalHead{247}{R}{GAUSS AN OLBERS.}
\noindent Fehler kennen. Aber in concreto werden wir ein solches mathematisch genau richtiges Gesetz nie kennen; und wenn meine Theorie im III. Abschnitt des II. Buches der \textit{Th}[\textit{eoria}] \textit{M}[\textit{otus}\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vgl. Werke VII, S. 238, wo die im Text weiter unten folgende richtige Formel angegeben ist.]}\endgroup] richtig ist, so kann die Vorschrift

»Wenn mehrere Werte einer Größe, \(N\), \(N'\), \(N''\) etc. die relative Genauigkeit \(\alpha\), \(\alpha'\), \(\alpha''\) etc. haben, so ist der wahrscheinlichste Wert
\[
\frac{\alpha N+\alpha'N'+\alpha''N''+\text{etc.}}{\alpha+\alpha'+\alpha''+\text{etc.}}\text{«}
\]
\noindent nicht bestehen, sondern steht mit sich selbst im Widerspruch. Denn lässt man sie, wie ich es getan habe, für \(\alpha=\alpha'=\alpha''\) etc. gelten, so setzt man eben dadurch ein solches Gesetz der Wahrscheinlichkeit der Fehler an, woraus allgemein der wahrscheinlichste Wert im obigen Fall
\[
\frac{\alpha\alpha N+\alpha'\alpha'N'+\alpha''\alpha''N''+\text{etc.}}{\alpha\alpha+\alpha'\alpha'+\alpha''\alpha''\ [+\text{etc.}]}\quad\text{\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\endgroup}
\]
\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotetext{Nimmt man ein anderes Gesetz für die Wahrscheinlichkeit der Fehler an, so ergeben sich auch andere Resultate, aber kein Gesetz kann die Formel
\[
\frac{\alpha N+\alpha'N'+\alpha''N''\,[+\text{etc.}]}{\alpha+\alpha'+\alpha''\,[+\text{etc.}]}
\]
\noindent geben.}\endgroup
\noindent folgt.

Wollen wir die Frage nicht so streng von der Seite der Wahrscheinlichkeit betrachten, sondern fragen nur nach der Zweckmäßigkeit, so zeigt vielleicht folgende Betrachtung, dass es auch nicht so zweckmäßig ist, im Allgemeinen die Regel zu geben \(\frac{\alpha N+\alpha'N'+\cdots}{\alpha+\alpha'+\cdots}\) wie die \(\frac{\alpha\alpha N+\alpha'\alpha'N'+\cdots}{\alpha\alpha+\alpha'\alpha'+\cdots}\). Nehmen wir an, man habe drei Bestimmungen der Algolperiode \(N\), \(N'\), \(N''\), die erste aus 10 Intervallen, die zweite und dritte jede aus einem Intervall. (Ich setze noch voraus, dass sie getrennt und unabhängig voneinander beobachtet werden, z. B. an 3 verschiedenen Orten gemacht, deren Längenunterschied ganz unbekannt sei, denn sonst müssten sie auf eine andere Art in Rechnung gezogen werden.) Soll man nun
\[
\frac{10N+N'+N''}{12}\quad\text{oder}\quad\frac{100N+N'+N''}{102}
\]
\noindent nehmen? Mir scheint klar, dass man sich bei der ersten Formel in auffallendem Grad der Gefahr aussetzt, den Wert \(N\), anstatt ihn zu ver-
\clearpage\SourceLeaf{257}\HistoricalHead{248}{L}{VARIA.}
\noindent bessern, zu verderben. Ist z. B. bei \(N'\) und \(N''\) ein Fehler von \(15'\) noch möglich und allenfalls noch etwas mehr, so ist bei \(N\) der Fehler von \(1\text{½}'\) gerade ebenso leicht möglich, und man muss dann befürchten, dass
\[
\frac{10N+N'+N''}{12}
\]
\noindent vielleicht doch um \(3\text{¾}'\) unrichtig wäre. So scheint sich also, auch ohne tiefer in die Wahrscheinlichkeitsrechnung einzudringen, die Multiplikation mit Koeffizienten in größerem Verhältnis als dem der relativen Genauigkeit rechtfertigen zu lassen, obwohl man, wie mir scheint, ohne jene nicht weit kommt. \textsc{Laplace} hat zu dieser Theorie neulich den schönen Zusatz gemacht\SourceUncertain{,}{.} dass, \textls[120]{wenn die Anzahl der Beobachtungen sehr groß ist}\SourceUncertain{.}{,} das Resultat, das die Methode der kleinsten Quadrate liefert, das wahrscheinlichste ist, das Gesetz der Wahrscheinlichkeit der Fehler sei, welches es wolle.

Den \textsc{Christian Mayer}[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{Christian Mayer}, \textit{Gründliche Vertheidigung neuer Beobachtungen von Fixsterntrabanten} usw. Mannheim 1779, vgl. den Brief Nr. 258 \textsc{Olbers} an \textsc{Gauss} vom 29. März 1812.]}\endgroup] werde ich in der \textsc{Beckmann}schen Auktion für Sie kaufen.

Unser \textsc{Gerling} wird vielleicht in unserem Königreich eine Anstellung als Lehrer der Mathematik an einem Lyzeum erhalten.

Leben Sie wohl, mein teuerster Freund, und erfreuen Sie bald wieder mit einigen Zeilen\hfill Ihren ganz eigenen\hspace*{3em}\par
\noindent\hfill C. F. G.\hspace*{2em}\par
Göttingen, 20 April 1812.

Über Ihr Patchen will meine Frau noch ein paar Worte beifügen.

\medskip
\noindent[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Von hier an Handschrift von Frau \textsc{Gauss}.]}\endgroup]\,Recht dankbar bin ich meinem Mann, dass er für mich in diesem Brief etwas Raum ließ, um Ihnen selbst meinen herzlichen Glückwunsch zu Ihrer Ernennung --- als Mitglied des Gesetzgebungskorps --- zu sagen. Ich darf es Ihnen aber nicht verhehlen, dass eigenes Interesse diese Freude noch sehr vermehrt hat, denn ich schmeichle mir mit der angenehmen Hoffnung, dass uns Ihre dadurch veranlasste Reise nach Paris das Glück verschafft, Sie diesen Sommer für einige Tage bei uns zu sehen; und glauben Sie mir, dass die Erfüllung dieses Wunsches uns einen höchst glücklichen Sommer bereiten würde. Ich sage Ihnen daher auch nichts über Ihr kleines Patenkind, Sie
\clearpage\SourceLeaf{258}\HistoricalHead{249}{R}{GAUSS AN OLBERS.}\HistoricalFoot{XII.}{32}
\noindent müssen selbst kommen und sehen, dass es ein kleines liebes Wesen ist, das mit seinen schönen blauen Augen alles für sich einnimmt. Wüssten Sie nun nicht schon durch \textsc{Gauss}, wer sich erdreistet hat, Ihnen durch diese Zeilen einige Augenblicke zu rauben, dann sollten Sie raten, und schwerlich würden Sie der großen \textsc{Minna} diese Kühnheit zutrauen.

\bigskip\Needspace{13\baselineskip}
\begin{center}[5.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Olbers}.\quad Göttingen, 25. Mai 1812.\end{center}
\indent Nr. 260a.\par
Indem ich Ihnen, teuerster Freund, für Ihren soeben erhaltenen Brief vom 12 Mai verbindlichst danke, eile ich, mit der heutigen bald abgehenden Post, Ihrem Wunsch gemäß, ein paar Stücke von der Ephemeride der Pallas und Juno abzuschreiben. Ceres lasse ich weg, weil doch ohne Zweifel \textsc{Bodes} Jahrbuch für 1812 oder [die\SourceUncertain{]}{] or ,} Mailänder Ephemeriden in Paris sein werden \SourceUncertain{(}{( or no sign}wie kommt es, dass das Jahrbuch für 1814 oder die Mon[atliche] Corr[espondenz] 1811 nicht in Paris ist?), und Vesta, weil die Ephemeride erst mit dem 16. Juli anfängt und die \Opposition{} erst gegen Ende Oktober eintritt.

\begin{center}
\begin{tabular}{@{}l r @{\qquad} r@{\ \ }r @{\quad} r@{\ \ }r l @{\qquad} r@{\ \ }r @{\quad} r@{\ \ }r l@{}}
\multicolumn{2}{@{}l}{Mittern. in G.} & \multicolumn{5}{c}{\textls[120]{Pallas}} & \multicolumn{5}{c@{}}{\textls[120]{Juno}}\\
Mai & 29 & \(264^0\) & \(43'\) & \(24^0\) & \(35'\) & Nord. & \(283^0\) & \(27'\) & \(5^0\) & \(1'\) & Südl.\\
Juni & 2 & 263 & 54 & 24 & 50 & & 282 & 54 & 4 & 51 & \\
 & 6 & 263 & 4 & 25 & 1 & & 282 & 17 & 4 & 43 & \\
 & 10 & 262 & 13 & 25 & 6 & & 281 & 36 & 4 & 37 & \\
\cline{1-11}
 & 14 & 261 & 22 & 25 & 6 & & 280 & 50 & 4 & 32 & \\
 & 18 & 260 & 31 & 25 & 2 & & 280 & 2 & 4 & 30 & \\
 & 22 & 259 & 41 & 24 & 52 & & 279 & 12 & 4 & 30 & \\
 & 26 & 258 & 54 & 24 & 38 & & 278 & 20 & 4 & 33 & \\
\cline{1-11}
 & 30 & 258 & 10 & 24 & 20 & & 277 & 27 & 4 & 38 & \\
Jul. & 4 & 257 & 28 & 23 & 57 & & 276 & 34 & 4 & 45 & \\
 & 8 & 256 & 50 & 23 & 31 & & 275 & 41 & 4 & 54 & \\
 & 12 & 256 & 17 & 23 & 0 & & 274 & 50 & 5 & 6 & \\
\end{tabular}
\end{center}

\noindent\Pallas\ \Opposition{} von Herrn \textsc{Nicolai} im vorigen Jahr berechnet\par
\noindent\begin{tabular}{@{\hspace{2.5em}}l r@{\ \ }r l@{}}
1812 Jun. 10. \(3^{\mathrm{u}}\,27'\,35''\) M.\,Z. Göttingen & \(259^0\) & \(28'\,51''\) & Länge,\\
 & 48 & \(16\ \ 36\) & Geoz. Breite\\
\end{tabular}
\clearpage\SourceLeaf{259}\HistoricalHead{250}{L}{VARIA.}
\noindent Die Pallas habe ich dreimal beobachtet und mit \textsc{Piazzi}schen Sternen verglichen. Die Elemente geben die AR am 2. und 4. Mai um \(53''\) zu groß, die Deklination nach einer Beob[achtung] \(5''\) zu klein, nach der anderen, weniger zuverlässigen einige Sekunden zu groß. Juno habe ich erst einmal gesucht, konnte aber nichts tun, als ein paar Dutzend Sterne bis zur 11. u[nd] 12. Größe in ein kleines Kärtchen einzutragen, und seitdem ist es noch nicht wieder heiter gewesen, daher weiß ich gar nicht, wie viel die Ephemeride fehlt. Ich zweifle auch\SourceUncertain{,}{.} dass man sie dieses Jahr mit festen Instrumenten wird sehen können. Nach der Ceres habe ich mich noch gar nicht umgesehen\SourceUncertain{,}{.} wünsche aber sehr, dass \textsc{Bouvard} sie auch beobachten möge.

Dass Sie mir so wenig Hoffnung geben, hier einen etwas längeren Aufenthalt zu machen, schlägt mich sehr nieder\SourceUncertain{,}{.} umso mehr, da die Möglichkeit, Sie nach Bremen zu begleiten, wegfallen wird, wenn Ihre Rückreise außerhalb unserer Ferienzeit fällt. Wenigstens vor Anfang September würden mir zwei Vorlesungen, die ich diesen Sommer zu lesen habe, keine Entfernung erlauben.

In diesen Pfingstferien bin ich an den Pallasstörungen sehr tätig gewesen, obgleich 8 Tage immer nur ein Tropfen im Ozean sind. Nach einem Überschlag werden die Störungen durch Jupiter, insofern sie nur von der ersten Potenz der störenden Masse abhängen (aber dann alle diese in einer Vollständigkeit, die ich absolut nennen kann), bei meiner Art zu rechnen, wo mehr als die Hälfte im Kopf geschieht, etwa 1 Million Zahlen zu schreiben erfordern (wenn der Vergleich mit sämtlichen 8 Oppositionen durch meine Schüler ausgeführt und also abgerechnet werden kann --- leider verliere ich aber meinen \textsc{Gerling} bald, der als Lehrer der Mathematik ans Lyzeum in Cassel kommt), davon sind bis jetzt etwas über 100\,000 geschrieben. --- Die Differenz der Elemente in diesem Jahr von \(50''\) schreibe ich hauptsächlich den noch vernachlässigten Wirkungen des Saturn u[nd] Mars zu. Erstere werde ich auch berechnen[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vgl. den folgenden Brief und Werke VII, S. 578 ff.]}\endgroup], da sie nicht \({}^{1}/_{10}\) so viel Arbeit kosten wie die vom \jupiter, aber zu den vom \mars{} herrührenden, die \textls[120]{sehr viel} Arbeit machen und doch, weil die \mars{} Masse unbekannt ist, noch wenig lehren\SourceUncertain{,}{.} habe ich keine Lust[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Diese von \textsc{Gauss} doch unternommene, allerdings unvollendete Arbeit siehe Werke VII, S. 587 ff.]}\endgroup]; das mögen nachher andere tun. Ich glaube\SourceUncertain{,}{.} die neuen Planeten und besonders Vesta werden uns in Zukunft die beste Auskunft über die \mars{} Masse geben.
\clearpage\SourceLeaf{260}\HistoricalHead{251}{R}{GAUSS AN OLBERS.}\HistoricalFoot{}{32*}
Meine Vorlesung über die transz[endenten] Funktionen ist schon seit einiger Zeit abgedruckt\SourceUncertain{,}{.} ich möchte sehr gern den Pariser Geometern Exemplare davon schicken, wenn ich nur Gelegenheit finde. Die Tafel für
\[
\log\Pi x\ \ (\Pi x=1\,.\,2\,.\,3\,.\,.\,.\,.\,x)\ \ \text{auf 20 Dezimalen und für}\ \ \frac{d\Pi x}{\Pi x\,.\,dx}
\]
\noindent auf 18 Dezimalen ist, glaube ich, eine verdienstvolle Arbeit. Der zweite Teil der Abhandlung, den auszuarbeiten ich aber vorerst keine Zeit habe, wird noch mehr interessante Wahrheiten über diese Gegenstände enthalten.

Es ist höchste Zeit zu schließen. Empfehlen Sie mich den dortigen Geometern und Astronomen angelegentlichst und denken Sie auch in Paris zuweilen\par
\noindent\hspace*{\fill}an Ihren ganz eigenen\hspace*{5em}\par
\indent Göttingen, den 25 Mai 1812.\hfill C. F. \textsc{Gauss}.\hspace*{2em}

\bigskip\Needspace{13\baselineskip}
\begin{center}[6.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Olbers}.\quad Göttingen, 6.---11. September 1812.\end{center}
\indent Nr. 263a.

Recht herzlichen Dank, teuerster Freund, für Ihre beiden gütigen Briefe, von denen ich den letzteren vom 18. Jul[i] erst heute erhalten habe. H[er]r \textsc{Palm} hat sich gegen seine Absicht einen Monat in Frankfurt aufgehalten. Verzeihen Sie, dass ich nicht früher geantwortet habe; die Ursache war lediglich, dass ich nach Ihrem ersten Brief (der, um von Paris bis Göttingen zu kommen, 18 Tage gebraucht hatte) es für unwahrscheinlich halten musste, dass meine Antwort Sie noch in Paris antreffen würde. Seitdem wurde hier mehrmals versichert, dass Sie demnächst zurückkommen würden, ja einmal hatte \textsc{Harding} schon die Nachricht, dass Sie bereits wieder in Bremen angekommen seien. So erwartete ich also mit jedem Posttag einen Brief von Ihnen selbst aus Bremen und unterließ das Schreiben. Für die Pallasbeobachtungen sage ich Ihnen und H[er]rn \textsc{Burckhardt} recht herzlichen Dank. Eine kleine Notiz über die Resultate [Werke VI, S. 357] finden Sie beiliegend. Juno habe ich selbst 4mal beobachtet; es ist kein Wunder, dass sie sonst nirgends beobachtet worden ist, sie hatte nur die 11. Größe und stand in einer sehr sternreichen Gegend. Die Resultate werde ich demnächst H[er]rn \textsc{von Lindenau} schicken; die letzten Elemente weichen um \({}^{1}\!/\!{}_{2}\) Min[ute] ab.
\clearpage\SourceLeaf{261}\HistoricalHead{252}{L}{VARIA.}
\textsc{Laplace} bitte ich vorläufig für das schöne Geschenk des \textit{Traité des probabilités} meinen besten Dank zu sagen; den ersten Band habe ich noch nicht, erwarte ihn aber nebst anderen Büchern von \SourceUncertain{H[er]rn}{H er]rn} \textsc{von Lindenau}, der seit wenigen Tagen wieder in Gotha ist.

Mit dem größten Vergnügen höre ich von H[er]rn \textsc{Palm}, dass Sie Ihre Rückreise doch über Göttingen machen werden. Ich denke doch, dass Sie es mir nicht abschlagen werden, wenigstens einige Tage bei mir zuzubringen.

Ihre Gründe aus der Wahrscheinlichkeitsrechnung, dass bei der großen Neigung der Pallasbahn außerordentliche Umstände mitgewirkt haben müssen, scheinen mir in der Tat auch von großem Gewicht. Ich habe, da jetzt die Säkularänderungen der \Ceres{} u[nd] \Pallas-Bahn bekannt sind, vor einigen Tagen die Radien der \Ceres{} u[nd] \Pallas{} in der gemeinsamen Knotenlinie und ihre Säkularänderungen durch einen sehr geschickten Schüler von mir, H[er]rn \textsc{En}[c]\textsc{ke}, berechnen lassen; er findet

\begin{center}
\begin{tabular}{@{}c@{\ \ }c@{\ \ }c@{\ }l@{\qquad}l@{\qquad}l@{}}
 & & & 808 & 1808 & 3475\\[3pt]
$\left.\begin{tabular}{@{}c@{}}\AscNode{} der \Pallas{} bahn auf der\\ \Ceres{} bahn\end{tabular}\right\}$ & \SourceUncertain{R[ad.]}{R ad.]} V[ect.] der & \begin{tabular}{@{}r@{}}\Pallas\\ \Ceres\end{tabular} & \begin{tabular}{@{}l@{}}2,37780\\ 2,67612\end{tabular} & \begin{tabular}{@{}l@{}}2,40346\\ 2,59569\end{tabular} & \begin{tabular}{@{}l@{}}2,49163\\ 2,57987\end{tabular}\\[12pt]
$\left.\begin{tabular}{@{}c@{}}\DescNode{} der \Pallas{} bahn auf der\\ \Ceres{} bahn\end{tabular}\right\}$ & R[ad.] \SourceUncertain{V[ect.]}{V[ect.;} der & \begin{tabular}{@{}r@{}}\Pallas\\ \Ceres\end{tabular} & \begin{tabular}{@{}l@{}}2,70322\\ 2,82294\end{tabular} & \begin{tabular}{@{}l@{}}2,84945\\ 2,92427\end{tabular} & \begin{tabular}{@{}l@{}}2,95743\\ 2,95374\end{tabular}
\end{tabular}
\end{center}

\noindent Hiernach würden sich also die (mittleren) Bahnen im \DescNode{} etwa im Jahre 3397 wirklich schneiden: Der Zeitpunkt des Zerspringens nach Ihrer Hypothese müsste demnach gewiss schon vor ein paar Myriaden von Jahren stattgefunden haben, denn ein paar tausend Jahre hindurch müssen die \textls[120]{jetzigen} Säkularänderungen doch wenigstens als Näherungen gelten können. ---

An den Störungen der Pallas durch \SourceUncertain{\Jupiter}{\Jupiter.} habe ich diesen Sommer viel gearbeitet; kann ich im nächsten Winter ebenfalls Zeit darauf verwenden, so denke ich im Frühjahr 1813 fertig zu werden. Ich mache mir oft über die schöne Zeit, die ich mit diesen mechanischen Rechnungen töte, Vorwürfe, aber ich bin schon zu weit vorangekommen, um sie ganz liegen zu lassen. \textsc{Nicolai} soll inzwischen die Störungen durch \Saturn{} berechnen, aber die durch \Mars{} werden noch beträchtlicher u[nd] weit mühsamer zu berechnen sein als die durch \Saturn; die mögen dann andere nachholen. Sie wissen, dass ich die Elemente als variabel behandle; für den \AscNode, der jetzt zu meiner völligen Zufriedenheit abgetan ist,
\clearpage\SourceLeaf{262}\HistoricalHead{253}{R}{GAUSS AN OLBERS.}
\noindent habe ich 103 Gleichungen, die über \SourceUncertain{\(0''1\)}{\(0\overset{\prime\prime}{,}1\)} gehen; alle Elemente werden etwa 800---1000 Gleichungen liefern. Die numerische Berechnung aller Gleichungen für alle 8 Oppositionen ist für einen einzelnen Menschen eine Arbeit von 2 Monaten. Ich bin übrigens überzeugt, dass keine andere Methode die 1000 Gleichungen so vollständig u[nd] so scharf in so kurzer Zeit (von 1 Jahr) geben kann wie die meine.

Die Beobachtung des H[er]rn \textsc{Schübler} in Stuttgardt wäre sehr interessant, obwohl ich mit Ihnen noch geneigt sein möchte, ihre Zuverlässigkeit zu bezweifeln. Ich bin überaus gespannt auf Ihre Erklärung durch 4 magnetische Pole der Erde. Zu meiner großen Beschämung muss ich indes bekennen, dass ich selbst nicht einsehe, wie man durch Zusammensetzung zweier Nadeln (vorausgesetzt, dass sie eine einzige gerade Linie bilden) jede Deklination hervorbringen kann; ich begreife wohl, dass eine solche Nadel weniger magnetische Intensität haben, also langsamere Schwingungen machen muss, aber woher eine andere Inklination oder Deklination folgen müsse, ist mir nicht recht klar. Da Sie jetzt an der Quelle unserer bewährtesten Kenntnisse von der Richtung der Magnetnadel sind, würden Sie mich \textls[120]{unendlich} verpflichten, wenn Sie mir eine Anzahl vollständiger und recht zuverlässiger, \textls[120]{ungefähr} gleichzeitiger Bestimmungen an sehr weit voneinander entfernten Punkten der Erde durch H[er]rn v. \textsc{Humboldt} oder \textsc{Biot} verschaffen könnten, wäre es auch nur ein halbes Dutzend. Aber Vollständigkeit (Dekl[ination] u[nd] Inklination zugleich) ist die Hauptsache. Ich habe einige besondere Ideen über diesen Gegenstand, die ich auf diese Weise gern prüfen möchte, aber das Zusammensuchen würde mich erst sehr viel Arbeit kosten. Wird denn die schon so lange versprochene Arbeit von \textsc{Biot} über diesen Gegenstand nicht bald erscheinen, oder ist sie vielleicht schon erschienen?

Wenn Sie sich gelegentlich einmal nach der Bewegung u[nd] hauptsächlich nach dem \textls[120]{Verschluss} der Drehdächer auf den Sternwarten in Paris umsehen wollen, erweisen Sie uns damit einen sehr großen Gefallen.

Über den Kometen, den H[er]r \textsc{Bouvard} entdeckt haben soll, weiß ich noch nichts Näheres; wir haben hier einige Nächte im Luchs herumgesucht, ohne etwas zu finden.

\noindent\hspace*{3\parindent}\underline{Vom 11. Sept.}

Durch einen Zufall war die Absendung des Vorstehenden nach Paris
\clearpage\SourceLeaf{263}\HistoricalHead{254}{L}{VARIA.}
\noindent einige Tage verschoben worden, was mir jetzt sehr lieb ist, nachdem ich Ihren Brief aus Bremen soeben erhalten habe. Meinen herzlichen Glückwunsch zu Ihrer Rückkehr. Dass Sie nicht über Göttingen haben zurückreisen können, bedaure ich jetzt umso mehr, da ich \textsc{Lindenau}, der auch seit Kurzem von seiner Reise zurück ist und mich sehr nachdrücklich zu einem Besuch nach Gotha eingeladen hatte, bereits vor Empfang Ihres Briefes zugesagt hatte und also diesmal wieder Ihre gütige Erlaubnis, Sie in Bremen zu besuchen, nicht nutzen kann. Gibt es nächste Ostern keine dringenden Verhinderungen, so behalte ich mir diesen Besuch für die Frühlingsferien vor, die dann glücklicherweise schon in eine angenehme Jahreszeit fallen.

Am 8. Sept[ember] habe ich auch, nachdem ich durch \textsc{Lindenau} von der Bewegung des Kometen etwas Näheres erfahren hatte, diesen zum ersten Mal beobachtet. Indes ist diese Beobachtung noch nicht reduziert, was notwendigerweise unter Berücksichtigung der Refraktion geschehen muss. Ungefähr war
\[
\text{Sept. 8.}\qquad 15^{\mathrm{h}}\,40'\qquad\text{AR.}\ \ 128^0\,13'\qquad\text{D.}\ +14^0\,55'.
\]
\noindent Ich werde die Beobachtungen wohl meistens anderen überlassen, da er zu einer gar zu unbequemen Zeit sichtbar ist, zumal für einen Astronomen, der nicht in seiner Sternwarte selbst wohnt. Eine einzige Beobachtung kostet mich einen ganzen Tag, da ich in Abwesenheit meiner geübtesten Schüler alle Reduktionen selbst machen muss.

Das Blatt von den G[öttinger] G[elehrten] Anzeigen[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Werke VI, S. 356---357.]}\endgroup] lege ich zwar noch bei, es wird Ihnen aber jetzt überflüssig sein, da eine ausführlichere Nachricht bereits im August-Heft der M[onatlichen] C[orrespondenz\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Werke VI, S. 354---356.]}\endgroup] abgedruckt ist. H[er]r Dr. \textsc{Gerling}, dessen Probeschrift über die bei uns ringförmige \(\odot\)finsternis von 1820 jetzt abgedruckt ist[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{\textsc{Chr. L. Gerling}, \textit{Methodi proiectionis orthographicae usum ad calculos parallacticos facilitandos explicavit}\ .\ .\ ., Göttingen, 1812.]}\endgroup], kommt als Lehrer der Mathematik an das Lyceum zu Cassel und wird diese Stelle zu Michaelis antreten.

Ich muss eilig schließen, da der König noch heute Morgen hier ankommt. Leben Sie wohl, verehrtester, teuerster Freund, und erfreuen Sie bald wieder mit einem Brief\hfill Ihren ganz eigenen\hspace*{4em}\par
\noindent\hfill C. F. \textsc{Gauss}.\hspace*{1em}
\clearpage\SourceLeaf{264}\HistoricalHead{255}{R}{GAUSS AN OLBERS.}
\begin{center}BEMERKUNG.\end{center}
Die Handschrift des vorstehend unter [1.] abgedruckten Briefes wurde im Jahre 1921 durch D. \textsc{Grawe} und seinen Assistenten A. A. \textsc{Karamischew} in einem Buche der Bibliothek der Kiewer Sternwarte aufgefunden. Den Kern dieser Bibliothek bildet eine Sammlung von Büchern, die aus dem Nachlass von \textsc{Olbers} stammen und von den Erben an die Sternwarte zu Kiew verkauft worden sind. \textsc{Grawe} hat den Brief in dem in Odessa erscheinenden \textit{Journal \SourceUncertain{für}{fur} reine und angewandte Wissenschaft, Abteilung \SourceUncertain{für}{fur} die physikalischen, mathematischen und technischen Wissenschaften}, Band I, Heft 1, 1921, S. 3, 4 zuerst veröffentlicht. --- Die Handschriften der Briefe [2.] bis [6.] wurden im Mai 1925 durch Frau Professor \textsc{Sattler} geb. \textsc{Focke}, eine Ururenkelin von \textsc{Olbers}, in einer bis dahin verschlossen gewesenen kleinen Brieftasche unter Familienpapieren aufgefunden und durch Vermittlung von Dr. H. \textsc{Schneider} (damals Direktor der Landesbibliothek zu Wolfenbüttel) von Frau \textsc{Sattler} der Universitätsbibliothek zu Göttingen geschenkt. --- In der \textsc{Schilling-Kramer}schen Ausgabe des Briefwechsels \textsc{Gauss-Olbers} (W. \textsc{Olbers}, \textit{Sein Leben und seine Werke}, Band II, 1, 2 fehlen die vorstehenden 6 Briefe im Bande II, 1 an folgenden Stellen\SourceUncertain{:}{·} 1. auf S. 466 zwischen den Nrn. 239 und 240; 2. auf S. 496 zwischen den Nrn. 256 und 257\SourceUncertain{,}{;} 3. auf S. 500 zwischen den Nrn. 258 und 259\SourceUncertain{,}{;} 4. auf S. 502 zwischen den Nrn. 259 und 260; 5. auf S. 504 zwischen den Nrn. 260 und 261; 6. auf S. 510 zwischen den Nrn. 263 und 264.

Die Mitteilungen über \textsc{Gauss}' Berechnung der Störungen der Pallas in den vorstehenden Briefen befinden sich in voller Übereinstimmung mit den aus dem Nachlass im VII. Band der Werke ausführlich zusammengestellten Rechnungen und Ergebnissen. Im besonderen bestätigt sich, nach dem Briefe vom 31. März 1812 (S. \SourceUncertain{213}{218}), die in Band VII (S. 604) abgedruckte Überschlagsrechnung über das rationale Verhältnis der mittleren Bewegungen von Jupiter und Pallas, über die weitere Untersuchungen von \textsc{Gauss} nicht vorliegen.

\begin{flushright}\textsc{Brendel}, \textsc{Schlesinger}.\end{flushright}
\clearpage\endgroup

%% ---- begin parts/varia_43_IV_schumacher_265_317.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{265}\NoSourceHead
\pdfbookmark[0]{IV. Zum Briefwechsel Gauss-Schumacher.}{de-div-varia_43_IV_schumacher_265_317-0}\hypertarget{de-div-varia_43_IV_schumacher_265_317-0}{}\zlabel{de-div-varia_43_IV_schumacher_265_317-0}\begin{center}\textbf{IV. Zum Briefwechsel Gauss-Schumacher.}\end{center}

\bigskip
\begin{center}[1.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 3. November 1823.\end{center}

\indent Nr. 189\,a.\par
Nur mit zwei Worten zeige ich Ihnen heute nochmals an\SourceUncertain{,}{.} teuerster Freund, dass ich unter dem heutigen Datum einen Wechsel auf \(4^{\mathrm{m}}\)/M.\,Gold a vista zahlbar an die Order des H[er]rn Archivrats G. \textsc{Kestner} in Hannover\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{ein Sohn von Werthers Lotte.}\endgroup{} zahlbar ausgestellt habe\SourceUncertain{,}{.} und bitte nochmals um Entschuldigung, dass ich Ihnen dadurch bis zum Empfang des Geldes für die Medaille einen kleinen Vorschuss zugemutet habe.

\noindent\hspace*{\fill}Ganz der Ihre\hspace*{3em}\par
\noindent\hspace*{\parindent}Göttingen 3. Nov. 1823.\hfill C. F. \textsc{Gauss}.\par

\bigskip\bigskip
\begin{center}[2.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 23. Dezember 1824.\end{center}

\indent Nr. 228\,a.\par
Seit langer Zeit habe ich keine so betrübliche Überraschung erlebt wie vorgestern Abend durch den jungen \textsc{Klausen}. Er wurde mir als ein Fremder angemeldet, der mich allein zu sprechen verlange. Er teilte mir mit, er sei von Ihnen entlassen worden, wisse gar nicht\SourceUncertain{,}{.} was er anfangen solle, und sei nach Göttingen gekommen, um meinen Rat einzuholen. Meine erste Frage betraf natürlich die Ursache seiner Entlassung; er gestand dann, dass er das Unglück gehabt habe, das \textsc{Fortin}sche Barometer zu zerbrechen. Doch so empfindlich dieser Verlust für Sie auch sein muss, so war ich doch überzeugt, dass
\clearpage\SourceLeaf{266}\HistoricalHead{257}{R}{GAUSS AN SCHUMACHER.}\HistoricalFoot{XII.}{33}
\noindent dies unmöglich die einzige Ursache sein konnte, und drängte ihn also, mir vollkommen aufrichtig und vollständig alles zu sagen\SourceUncertain{,}{.} da ich sonst gar keinen Rat geben könne. Er gestand dann ein paar Vorfälle mit Prof. \textsc{Hansteen}, die freilich verrieten, dass er wohl oft seine Stellung vergessen und Ihnen bei seinem gänzlichen Mangel an Weltgewandtheit und Lebensart wohl manche harte Geduldsprobe auferlegt haben mag. Im Übrigen aber, meinte er, sei er sich nicht bewusst, jemals etwas Schlechtes getan zu haben. Von Ihren Verdiensten um ihn sprach er dagegen mit dankbarer Rührung.

Da ich gar keine Möglichkeit sah, wie er auf längere Dauer hier seinen Lebensunterhalt hätte finden können, schien es mir nicht ratsam zu veranlassen\SourceUncertain{,}{.} dass er so lange hier bliebe, bis auf einen Brief an Sie eine Antwort eintreffen könnte. Als ich aber diesen Punkt auch nur zu berühren begann, erklärte er, dass dies gar nicht seine Absicht sei\SourceUncertain{,}{.} vielmehr wolle er auf der Stelle wieder zurück; es sei sein sehnlichster Wunsch, nur Ihre Gewogenheit wiederzugewinnen, und er habe mich in seiner Ratlosigkeit nur um meine Fürsprache bitten wollen.

Nachdem ich diese Umstände überlegt hatte, sagte ich ihm, dass ich, wenn seine Erzählung aufrichtig gewesen sei, hoffe, sein Fall werde nicht unwiderruflich verloren sein, und dass ich ihm verspreche, meine Bitte mit der seinen zu vereinigen. Zugleich aber schärfte ich ihm auf das Nachdrücklichste ein, dass er gewiss nicht \textls[120]{auf die Dauer} auf die Erneuerung Ihres Wohlwollens rechnen könne, wenn er sich in Zukunft nicht zusammennähme und über sich wachte, jenes immer zu verdienen u[nd] seine Stellung nie aus den Augen zu verlieren. Dies hat er mir denn auch gelobt, wobei er selbst bemerkte, wie sehr er fühle, dass schon die Dankbarkeit ihn dazu verpflichte, und er ist abgereist u[nd] wird sich wohl bald nach Eingang dieses Briefes bei Ihnen vorstellen, um sein Urteil zu empfangen. Ich habe Ihnen alles erzählt, was ich selbst weiß. Da ich ihn in Apensen und hier nur so kurze Zeit gesehen habe, kann ich natürlich nicht so \textls[120]{gründlich} über ihn urteilen wie Sie selbst, doch vielleicht insofern unbefangener, als \textls[120]{Sie} wohl oft unter seinem Mangel an Bildung zu leiden hatten und ich nicht. \textls[120]{Mir} schien er ein argloses, ungebildetes Naturkind zu sein, auch hat er \textls[120]{mir gar keine} Spur von Arroganz und Dünkel gezeigt. Dass er ausgezeichnete Talente hat, darüber sind wir beide einig. Ob er damit Charakter[-]\textls[120]{Energie} verbindet, werden Sie am besten wissen.
\clearpage\SourceLeaf{267}\HistoricalHead{258}{L}{VARIA.}
Lieber \textsc{Schumacher}! Sie haben sich seiner bisher wahrhaft väterlich angenommen; ist es also möglich, so lassen Sie ihn nicht sinken. Ohne Ihren Beistand dürften seine Anlagen für die Wissenschaft wohl ganz verloren gehen.

Indessen, wenn Sie ihn, wie ich hoffe, auch jetzt wieder annehmen, bin ich doch in Sorge, was künftig einmal aus ihm werden soll. Die Geschichte mit dem Barometer, die vielleicht nicht die einzige ist, lässt mich fürchten, dass es ihm an Geschick für \textls[120]{praktische} Astronomie fehlt. Diese aber u[nd] der Lehrberuf sind ja jetzt in Europa fast das Einzige, womit ein Mathematiker, der keine eigenen Mittel hat, seinen Lebensunterhalt sichern kann. Sie wissen, wie unsere Akademien jetzt beschaffen sind, u[nd] nur wenn er etwas \textls[120]{ganz} Hervorragendes leistete, bestünde einige Hoffnung, dass er einmal in einer Akademie eine Versorgung findet, und \textls[120]{selbst} dann ist 99 gegen 1 zu wetten, dass das nicht glückt. Ob er nun einmal ein Professorenamt bekleiden kann, weiß ich nicht; Sie werden dies besser beurteilen können. Fürchten Sie aber, dass er sich auch dazu nicht eignet, so weiß ich nicht, ob er nicht am besten täte, irgendeinen anderen Beruf zu wählen, z. B. als Militär oder sonst, und dann seine Muße nach Belieben der Mathematik widmete. In der Tat, wenn man nun einmal einen Brotberuf daneben nötig hat, so ist es ziemlich einerlei, welcher es ist, ob man Anfängern das Abc der Wissenschaften vorträgt oder Schuhe macht. Die Frage bleibt eigentlich nur, bei welcher Arbeit man die meiste und sorgenfreieste Zeit übrig behält.

Nur das eine will ich noch hinzufügen\SourceUncertain{.}{,} dass, wenn Züchtigung Besserung hervorbringen kann, die 2 oder 3 für ihn gewiss sehr harten Wochen ihm für immer eine Lektion sein werden.

Um heute die Post nicht zu verpassen, muss ich schließen und kann nur noch weniges hinzufügen. Meinen letzten Brief haben Sie hoffentlich erhalten. Ihre Kinder haben, hoffe ich, damals die Masern glücklich überstanden. Jetzt ist mein 2. Sohn davon befallen, u[nd] es steht zu erwarten, dass auch meine beiden jüngsten Kinder sie bekommen. Am meisten beunruhigt mich der Umstand, dass auch meine Frau sie noch nicht gehabt hat.

Es ist nun entschieden, dass ich nicht nach Berlin gehe. Mehr davon ein andermal

\medskip\noindent\hspace*{.45\linewidth}von Ihrem stets treu ergebenen\par
\indent Göttingen, den 23. Dezember 1824.\hfill C. F. G.\hspace*{2em}
\clearpage\SourceLeaf{268}\HistoricalHead{259}{R}{GAUSS AN SCHUMACHER.}\HistoricalFoot{}{33*}
\begin{center}[3.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Varrel\SourceUncertain{,}{.} 23 Jun[i] 1825.\end{center}
\noindent\hspace*{4em}Nr.\ 253\,a.\par
Zu meinem Verdruss bemerke ich erst jetzt\SourceUncertain{,}{.} mein teuerster Freund, dass ich Ihnen die Richtung von Neuwerk nach Langwarden ganz unrichtig angegeben habe. Ich hatte die Azimute in Bezug auf eine Parallele zum Göttinger Meridian angesetzt:

\noindent\hspace*{6em}\begin{tabular}{@{}r@{.}l@{\quad}l}
159&6 & Langwarden\\
191&3 & Eiderstedt\\
263&50 & Marne\\
351&48 & Bremerlehe
\end{tabular}\par
\noindent und Ihnen daraus die Richtungen vermutlich in folgender Form angegeben:

\noindent\hspace*{6em}\begin{tabular}{@{}r@{.}l@{\quad}l@{\hspace{8em}}l}
\multicolumn{1}{r@{\phantom{.}}}{0} & & Langwarden & \\
31&57 & Eiderstedt & immer von der linken\\
104&44 & Marne & zur rechten zählend\\
192&42 & Bremerlehe. &
\end{tabular}\par
\noindent Allein das Azimut von Langwarden ist versehentlich ganz unrichtig, und [es] soll[t]e das Komplement zu \(180^0\) stehen, also

\noindent\hspace*{6em}\begin{tabular}{@{}r@{.}l@{\quad}l}
20&54 & Langwarden\\
191&3 & Eiderstedt\\
263&50 & Marne\\
351&48 & Bremerlehe.
\end{tabular}\par
\noindent Also, von Langwarden aus gezählt, \textls[120]{sollte es sein}:

\noindent\hspace*{6em}\begin{tabular}{@{}r@{.}l@{\quad}l}
\multicolumn{1}{r@{\phantom{.}}}{0} & & Langwarden\\
170&9 & Eiderstedt\\
242&56 & Marne\\
330&54 & Bremerlehe.
\end{tabular}\par
Das Wetter ist hier für mich erstaunlich ungünstig; in den 3 Tagen seit meinem letzten Brief habe ich für die Hauptwinkel nicht das Allergeringste machen können. Vor dem 27. kann ich also nicht in Langwarden sein, und dann auch nur in dem Fall, dass das Wetter von jetzt an gut wird. Die Nächte sind oft hell und die Vormittage, an denen aber nichts Gescheites zu sehen ist, die Nachmittage aber fast beständig trübe.
\clearpage\SourceLeaf{269}\HistoricalHead{260}{L}{VARIA.}
\indent Mit meinem Befinden noch wenig besser. Dass es Ihnen besser gehe, wünscht herzlich\hfill\hbox to .36\textwidth{Ihr ganz eigener\hfill}\par
\noindent\hfill C. F. G.\hspace*{2em}\par

\bigskip\bigskip
\begin{center}[4.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Ohne Datum\SourceUncertain{,}{.} etwa 20. Januar 1830.\end{center}
\indent Nr. 374a.\par
Anliegend übersende ich Ihnen, mein teuerster Freund, denn auch das Blatt, das mir \textsc{Tychsen} über die Inschrift auf dem Armband zugestellt hat. Es ist ganz unnötig, das Armband selbst zu sehen\SourceUncertain{,}{.} da Ihre Versicherung, dass die Kopie mit Genauigkeit gemacht ist, ausreicht. Ich weiß hier in Göttingen keinen anderen Orientalisten, von dem eine Entzif[f]erung erwartet werden konnte.

Recht sehr danke ich für die freundliche Übersendung der Cambridge-Probleme und des Mikroskops[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vgl. \textsc{Schumacher} an \textsc{Gauss} vom 30. Dezember 1829 und 5. Januar 1830, Werke XI, 1, S. 53, 54; es handelte \SourceUncertain{sioh}{sich} um ein Mikroskop zur Sichtbarmachung der \textsc{Brown}schen Molekularbewegungen.]}\endgroup]. Bis jetzt habe ich mit Letzterem keinen ordentlichen Versuch anstellen können, da ich teils in der letzten Zeit sehr mit Geschäften überhäuft gewesen bin, teils das Wetter immer sehr trübe gewesen ist. Dem letzteren Umstand schreibe ich es zu, dass ich bei einem Versuch (an dem Tag, an dem ich es empfing u[nd] an dem es sich auch schon etwas der Dämmerung näherte) keine Bewegung der Teilchen bemerken konnte. Beim ersten kräftigen Tageslicht will ich aber den Versuch wiederholen.

Es ist mir sehr lieb, dass Sie Ihre Messungen bis an den Sund ausdehnen wollen. Damit wir uns hinsichtlich Ihrer Fragen zu meiner Methode verstehen, muss ich bemerken, dass ich meine Hauptdreiecke auf zwei untereinander ganz und gar verschiedene Arten berechnet habe, die mir beide eigentümlich sind, die eine wenigstens hinsichtlich der Rechenmethoden, die andere auch ihrem ganzen Wesen nach. Es geht nämlich um die Frage, wie man die eigentlichen Resultate der Messungen darstellen soll, d. h. durch welche zwei Größen man den Platz jedes vorkommenden Punktes ausdrücken soll. Es ließe sich hier eine große Vielfalt von Arten angeben, die \textls[120]{alle} ihren besonderen Wert haben, sodass für einen Zweck diese,
\clearpage\SourceLeaf{270}\HistoricalHead{261}{R}{GAUSS AN SCHUMACHER.}
\noindent für einen anderen eine andere vorteilhafter sein kann. Die zwei Arten, die ich bei meinen Dreiecken vollständig durchgeführt habe, sind

\indent\phantom{I}I) Darstellung jedes Punktes durch seine Länge und Breite,

\indent II) Darstellung jedes Punktes durch zwei Zahlen \(x\), \(y\), die als Koordinaten in der Ebene aufgetragen\SourceUncertain{,}{.} eine in den kleinsten Teilen dem Original ähnliche Figur ergeben. — Diese letztere Bedingung lässt sich bekanntlich auf unendlich viele Arten erfüllen. Für meine Zwecke war es am angemessensten, die Willkür so festzulegen, dass ein gegebener Meridian 1) durch eine gerade Linie und 2) auf seiner ganzen Länge in demselben Maßstab dargestellt werden soll. Unter anderen Umständen hätte ich eine andere Lösung gewählt.

Was nun \textls[120]{Sie} betrifft, so hängt die Frage\SourceUncertain{,}{.} ob es für Sie vorteilhafter ist, I und II zu wählen (falls Sie nämlich nicht beide anwenden wollen)\SourceUncertain{,}{.} davon ab,

{\leftskip=2.5em\hangindent=2.5em\hangafter=1\noindent ob Sie es \textls[120]{bloß mit den Hauptdreieckspunkten zu tun haben} und jedenfalls von allen diesen Punkten Länge und Breite haben wollen\SourceUncertain{.}{,}\par}

{\leftskip=2.5em\hangindent=2.5em\hangafter=1\noindent oder ob sie es bloß mit den Hauptdreieckspunkten zu tun haben\SourceUncertain{,}{.} aber bloß Längen und Breiten eines Teils davon ein Interesse haben, z. B. der letzten,\par}

{\leftskip=2.5em\hangindent=2.5em\hangafter=1\noindent oder ob sie es auch noch mit manchen anderen Punkten zu tun haben\SourceUncertain{,}{.} an deren Länge und Breite Ihnen gar nichts gelegen ist.\par}

Im ersten Fall wäre die Methode I allein anzuraten, und es wäre töricht, Nr. II anzuwenden.

Im zweiten Fall wird es ziemlich gleichgültig sein, welche von beiden Sie wählen, und im dritten wird die Methode II umso entschiedener den Vorzug haben, je größer die Anzahl der Punkte ist, an deren Länge und Breite Ihnen nichts gelegen ist.

Die Behandlung der Messungen nach der Methode II ist fast ebenso leicht, als ob alles wirklich in einer einzigen Ebene läge, sofern jene sich nicht allzu weit vom Fundamental[-]Meridian nach Osten oder Westen erstrecken. Wird der Göttingen-Altonaer Meridian gewählt, so liegt Copenhagen noch nicht zu weit östlich (circa 166\,000 Meter) (meine westlichsten, Bentheim usw.,
\clearpage\SourceLeaf{271}\HistoricalHead{262}{L}{VARIA.}
\noindent liegen weiter, ohne dass die Rechnung aufgehört hätte, bequem zu sein\SourceUncertain{)}{]}. Die Modifikationen beruhen auf sehr einfachen Formeln, die ich Ihnen demnächst gern mitteilen werde. Ebenso ist auch die Berechnung der Länge u[nd] Breite eines Ortes und des Winkels, den dessen wirklicher Meridian mit der Abszissenlinie bildet, aus den Koordinaten sowie die Berechnung der wirklichen Länge einer Dreiecksseite (die in der Darstellung unvermeidlich immer umso mehr vergrößert wird, je mehr man sich vom Grundmeridian entfernt) nach meinen Methoden ganz leicht, sobald man die erforderlichen Hilfstafeln\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{die bloß von der Abplattung abhängen, d. h. nicht auch von der absoluten Größe des Erdsphäroids.}\endgroup{} konstruiert hat. Ich habe solche für \textsc{Walbecks} Abplattung zu meinem Gebrauch berechnet und berechnen lassen, werde sie aber mit der Zeit für \textsc{Schmidts} neueste Abplattung umarbeiten.

Ebenso gehören auch zu meiner Methode I einige Hilfstafeln, für die das eben Gesagte gilt. Allein ich muss zugleich bemerken, dass diese Hilfstafeln in ihrem Umfang nur insofern nötig sind, als man geodätische Messungen von \textls[120]{meinem} Gesichtspunkt aus betrachtet. Ich sehe nämlich als Idealziel an, dass die gegenseitige Lage so genau dargestellt werden soll, wie es heutzutage der Stand der Kunst nur erlaubt\SourceUncertain{,}{.} insofern ist aber bei Länge und Breite die Rücksicht auf diejenige Genauigkeit\SourceUncertain{,}{.} die man durch astronomische Beobachtung erreichen kann, eine völlige Verschiebung des Gesichtspunktes und gibt einen ganz falschen Maßstab. Der Astronom ist zufrieden, wenn er Breite auf \(1''\), höchstens \SourceUncertain{\(0''5\)}{\(0\overset{\prime\prime}{,}5\)}, Länge auf \(3''\)---\(5''\) bestimmen kann; weiter reichen seine Mittel nicht. Das wäre aber beim Geodäten eine Barbarei. Mein Prinzip ist: Wenn Längen und Breiten zur Darstellung der Plätze gewählt sind, so müssen diese so scharf berechnet werden\SourceUncertain{.}{,} dass man aus ihnen rückwärts die Messungen wenigstens ebenso genau wieder berechnen könnte, wie sie angestellt worden sind. Also z. B. aus Länge und Breite \(\lambda\), \(\beta\)\SourceUncertain{;}{:} \(\lambda'\), \(\beta'\); \(\lambda''\), \(\beta''\) von drei Plätzen, etwa so weit voneinander entfernt, wie die kleineren Seiten in großen Dreieckssystemen zu sein pflegen, soll man rückwärts wieder die Winkel des Dreiecks wenigstens auf eine halbe oder Viertelsekunde genau berechnen können. Zu \textls[120]{diesem} Zweck aber müssen Längen und Breiten wenigstens auf 3 bis 4 Dezimalen genau mit Sicherheit berechnet werden können:
\clearpage\SourceLeaf{272}\HistoricalHead{263}{R}{GAUSS AN SCHUMACHER.}
\noindent wenigstens erfordert die Würde der Theorie\SourceUncertain{,}{.} dass die Mittel dazu vorhanden sind (und nach Möglichkeit mit \textls[120]{Leichtigkeit} angewandt werden können). Das leisten meine Methoden\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{D. h. der \textls[120]{Gebrauch} ist immer leicht, aber die echte \textls[120]{Ableitung} der Formeln beruht großenteils auf sehr subtilen Untersuchungen.}\endgroup; wer sich aber mit einer Dezimale in Länge und Breite begnügen will\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{oder mit einer Genauigkeit, nicht viel größer als die der sonst üblichen Methoden.}\endgroup, wird aller oder der meisten solcher Hilfstafeln ganz entbehren können.

Besitzt man die Resultate in der Form II, so ist die Projektionsart einer Karte natürlich keine Frage mehr\SourceUncertain{;}{:} man hat die Daten unmittelbar und braucht nur etwa noch die Koordinaten von einem Dutzend Kreuzungspunkten des Längen- und Breitennetzes zu haben, die sich leicht berechnen lassen (wieder mit Hilfstafeln, wenn es sehr scharf sein soll). Hat man aber die Resultate in der Form I, so wird man eine beliebige Projektion wählen; im \textls[120]{Allgemeinen} ist die stereographische jeder anderen vorzuziehen\SourceUncertain{;}{:} aber bei einer \textls[120]{kleinen} Fläche werden sich \textls[120]{alle} Projektionen, die homöomör sind (in den kleinsten Teilen ähnlich), auf dem Papier gar nicht voneinander unterscheiden.

\begin{flushright}Stets und ganz\hspace*{7em}\\
der Ihrige\hspace*{1em}\\
C. F. G.\hspace*{1.6em}\end{flushright}

P.S. Noch eine Anfrage: Vor einigen Tagen war einer namens \textsc{Dunker} aus Hamburg bei mir u[nd] berief sich auf eine Empfehlung, die Sie mir seinetwegen geschrieben hätten. Ich erinnere mich an keine solche. Was hat es mit diesem \textsc{Dunker} auf sich?

\bigskip\bigskip\Needspace{10\baselineskip}
\begin{center}[5.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 3. September 1830.\end{center}
\noindent\hspace*{4em}Nr. 383a.
\begin{center}Teuerster \textsc{Schumacher}.\end{center}
Ich eile, Ihnen mitzuteilen, dass der Aufenthalt meines Sohnes entdeckt ist. Er ist in Nienburg. Er ist nicht ganz so tief gesunken, wie Sie viel-
\clearpage\SourceLeaf{273}\HistoricalHead{264}{L}{VARIA.}
\noindent leicht aus meinem Brief schließen konnten: allein seine Existenz in Europa ist verscherzt; eine gründliche Besserung ist nur möglich, wenn er in einem fremden Erdteil ohne den Rückhalt der Hoffnung, dass ich mich seiner weiter annehmen werde, bloß auf sein eigenes Betragen angewiesen ist.

Ich bin im Begriff, ihn selbst nach Bremen zu bringen, als dem nächsten Ort, wo ich auf eine baldige Überfahrt nach Nordamerika, gleichviel nach welchem Ort, für ihn hoffen kann. Ich wäre vielleicht gleich mit ihm nach Hamburg gegangen, wo solche Gelegenheiten ohne Zweifel noch häufiger sind, wenn ich nicht befürchtet hätte, dass Sie vielleicht gar nicht mehr dort oder in der Notwendigkeit sein könnten, bald abzureisen, und ohne Ihre kräftige Mitwirkung und Ihren Rat wäre ich in Hamburg ganz verlassen gewesen. Immer aber bitte ich Sie, vorsorglich für den Fall, dass in Bremen Gelegenheiten dieser Art allzu selten sein sollten, sich in Hamburg nach dem Erforderlichen umzuhören. Sehr wichtig wäre mir, sofern ich eine Auswahl hätte, auch die Persönlichkeit des Kapitäns oder der sonstigen Schiffsgesellschaft --- doch wozu das Einzelne! Sie versetzen sich vielleicht in meine Lage und die bestehenden Bedürfnisse hinein. Wenn Sie mir schreiben, so adressieren Sie an \textsc{Olbers}.

Mit zerrissenem Herzen\par
\noindent\hfill der Ihrige\hspace*{3em}\par
\indent den 3. September 1830.\hfill G.\hspace*{1.5em}\par

\bigskip\Needspace{13\baselineskip}
\begin{center}[6.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 6. Mai 1836.\end{center}
\noindent\hspace*{3\parindent}Nr\textperiodcentered\ 533\,a.\par
Von Herrn \textsc{Peters} habe ich heute, mein teuerster Freund, die magnetischen Probebeobachtungen erhalten.

Ich sehe, dass diese darin bestehen: dass immer sechsmal von \(20''\) zu \(20''\) der Stand aufgezeichnet, dann aus allen das Mittel genommen und als der für das Mittel der Zeiten gültige Stand betrachtet worden ist.

Weitere, zur Sache nötige Erklärungen sind nicht beigefügt.

Dieses Verfahren ist aber schlechthin unzulässig.

1) Das Beobachten von \(20''\) zu \(20''\) ist nur dann erlaubt, wenn \textls[120]{wirklich}
\clearpage\SourceLeaf{274}\HistoricalHead{265}{R}{GAUSS AN SCHUMACHER.}\HistoricalFoot{XII.}{34}
\noindent\textls[120]{die Schwingungsdauer} der Nadel \(20''\) oder nur um einige Zehntel einer Sekunde davon verschieden ist.

Die Schwingungsdauer hat aber H[err] \textsc{Peters} gar nicht mitgeteilt.

Früher war sie, wie ich mich erinnere, \textls[120]{viel} kleiner, und es ist nicht wahrscheinlich, dass sie so stark zugenommen hat. Auch finde ich bei näherer Diskussion der Beob[achtungen] genug innere Gründe, um es durchaus nicht für glaubhaft zu halten, das \(20''\) die Schwingungsdauer ist.

Das Aufzeichnen in Intervallen, die von der Schwingungsdauer \textls[120]{erheblich} verschieden sind, liefert aber Resultate, die schlechterdings unbrauchbar sind.

Mit der wenigstens ziemlich scharfen Bestimmung der Schwingungsdauer muss, ehe irgendetwas anderes geschehen kann, der \textls[120]{Anfang} gemacht werden. Es versteht sich von selbst, dass man zu diesem Zweck die Nadel \textls[120]{große} Schwingungen machen lassen und die Vorübergänge vor einem nahe bei der Mitte des Bogens liegenden Teilstrich beobachten muss. Die Behandlung ist dann folgende: Wären solche Vorübergänge z. B.

\begin{center}
\begin{tabular}{@{}l@{\quad}l@{\qquad}l@{\qquad}r@{}}
\(a\) & steigend & \multicolumn{2}{l}{so würde\SourceUncertain{,}{.} Beobachtung als absolut genau betrachtet,}\\[2pt]
\(b\) & fallend & \(\tfrac{1}{2}\,(a+b)\) & \\[2pt]
\(a'\) & steigend & \(\tfrac{1}{2}\,(b+a'\) & in arithmetischer Progession\\[2pt]
\(b'\) & fallend & \(\tfrac{1}{2}\,(a'+b'\) & fortgehen, deren Differenz die\\[2pt]
\(a''\) & steigend & \(\tfrac{1}{2}\,(b'+a''\) & verlangte Schwingungsdauer ist.\\[2pt]
\multicolumn{2}{c}{etc.} & \hspace*{1.5em}etc. & \\
\end{tabular}
\end{center}

\noindent Aus dem ersten halben Dutzend sucht man aber nur den genäherten Wert\SourceUncertain{.}{,} überlässt dann die Nadel sich selbst, geht nach \(\tfrac{1}{4}\) oder \(\tfrac{1}{2}\) Stunde wieder hin, macht ähnliche Aufzeichnungen, deren Resultate man dann leicht an die ersten \textls[120]{anknüpfen}, d. h. beurteilen kann, \textls[120]{wie viele} Schwingungen dazwischen gewesen sind, woraus sich dann die Dauer einer Schwingung schärfer ergibt.

Ist \(\theta\) die Schwingungsdauer oder vielmehr die nächste runde Zahl an Sekunden oder \textls[120]{Uhrschlägen} (wenn man nicht an einer Sekundenuhr beobachtet), so sind zu den Terminbeob[achtungen], die zur Bestimmung des Standes
\clearpage\SourceLeaf{275}\HistoricalHead{266}{L}{VARIA.}
\noindent für die Zeit \(T\) dieneu sollen, die Aufzeichnungen in den Momenten
\begin{center}
\begin{tabular}{l|c|cl}
\(T-\tfrac{5}{2}\theta\) & \multicolumn{1}{c}{} & \(\alpha\) & \\
\(T-\tfrac{3}{2}\theta\) & \multicolumn{1}{c}{anzustellen,} & \(\beta\) & \\
\(T-\tfrac{1}{2}\theta\) & \multicolumn{1}{c}{} & \(\gamma\) & \\
\(T+\tfrac{1}{2}\theta\) & \raisebox{.6\baselineskip}[0pt][0pt]{deren Skalen-} & \(\delta\) & \raisebox{.6\baselineskip}[0pt][0pt]{\qquad bezeichnen will.}\\
\(T+\tfrac{3}{2}\theta\) & teile ich mit & \(\varepsilon\) & \\
\(T+\tfrac{5}{2}\theta\) & & \(\zeta\) &
\end{tabular}
\end{center}

2) Müssen aber auch diese Aufzeichnungen selbst anders behandelt werden. Man setzt nämlich
\[
\begin{array}{l@{\;=\;}l}
\tfrac{1}{2}(\alpha+\beta) & p\\
\tfrac{1}{2}(\beta+\gamma) & q\\
\tfrac{1}{2}(\gamma+\delta) & r\\
\tfrac{1}{2}(\delta+\varepsilon) & s\\
\tfrac{1}{2}(\varepsilon+\zeta) & t
\end{array}
\qquad\qquad
\begin{array}{c}
\text{und hat dann das Endresultat}\\[6pt]
=\dfrac{p+q+r+s+t}{5}\,.
\end{array}
\]
\noindent Die partiellen Mittel \(p\), \(q\), \(r\), \(s\), \(t\) dürfen, außerordentliche Fälle ausgenommen, voneinander nicht mehr als einige Zehntel differieren\SourceUncertain{,}{.} sonst hat man schlecht beobachtet.

Wenn ich die eingesandten Beob[achtungen] auf diese Art behandle, so zeigen sich zuweilen enorme Differenzen, z. B. von \(10^{\mathrm{h}}\,15'\,43''\ .\ .\ .\ 10^{\mathrm{h}}\,17'\,23''\)
\[
\begin{array}{rl@{\qquad\qquad}rl}
441.0 & =\alpha & & \\
 & & 459.0 & =p\\
477.0 & =\beta & & \\
 & & 459.25 & =q\\
441.5 & =\gamma & & \\
 & & 458.15 & =r\\
474.8 & =\delta & & \\
 & & 465.05 & =s\\
455.3 & =\varepsilon & & \\
 & & 467.15 & =t\text{[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup]}\\
479.0 & =\zeta & &
\end{array}
\]
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{In der Handschrift ist die Zahl für \(\varepsilon\) in 435.3, die für \(s\) in 455.05 und die für \(t\) in 457.65 mit Bleistift korrigiert und an den Rand\SourceUncertain{,}{.} ebenfalls mit Bleistift, eine zusammenfassende Klammer mit der Zahl 457.82 geschrieben. Diese Bleistiftzahlen scheinen von \textsc{Schumacher}s Hand herzurühren.]}\endgroup
Man kann bei so ungeheuren Differenzen wie hier zwischen \(r\) und \(t\) (falls nicht grobe Schreibfehler gemacht worden sind) kaum zweifeln\SourceUncertain{,}{.} dass \(20''\) nicht die richtige Schwingungsdauer gewesen ist.
\clearpage\SourceLeaf{276}\HistoricalHead{267}{R}{GAUSS AN SCHUMACHER.}\HistoricalFoot{}{34*}
Sehen Sie, wie die nahezu gleichzeitigen Beobachtungen für den fraglichen Moment hier harmonieren. Ich sage \textls[120]{nahezu} gleichzeitigen Beobachtungen, insofern der \textls[120]{Stand} der Uhr \(-\,1'\,27''\,96\ .\ .\ .\ 1'\,21''\,32\) [war], was ich so verstehe, dass die Uhr zu wenig angezeigt hat.

\begin{center}Göttingen für \(10^{\mathrm{h}}\,18\).\end{center}
\[
\left.\begin{aligned}
p&=651.50\\
q&=651.35\\
r&=651.15\\
s&=651.25\\
t&=651.25
\end{aligned}\right\}\ \text{Mittel }651.30
\]

Eine Abschrift aller hiesigen Resultate anfertigen zu lassen, wäre diesmal ganz unnötig\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Ich lege doch noch die eben von Dr. \textsc{Goldschmidt} erhaltene Abschrift des Extrakts bei.}\endgroup, da die dortigen Beob[achtungen], wenn eine falsche Schwingungsdauer zugrunde liegt, als nicht vorhanden angesehen werden müssen\SourceUncertain{,}{.} da sich gar nichts daraus schließen lässt.

Es ist schließlich auch dafür zu sorgen, dass die Nadel keine so sehr großen Schwingungen macht wie in dem angeführten Beispiel. 36 Skalenteile liegen \textls[120]{weit} über dem Erlaubten. Kommen durch Zufälle größere Schwingungen in die Nadel, so muss solc heerst mit einem Hilfsstab beruhigt werden. Dies ist aber allerdings eine Kunst, die gelernt sein will und sich nicht in einem kurzen Brief entwickeln lässt. Ich brauche dazu bei meinen mündlichen Vorträgen immer ein paar Stunden.\hfill Stets der Ihrige\hspace*{4em}

Göttingen, den 6. Mai 1836.\hfill C. F. \textsc{Gauss}.

\begin{center}Äußerst eilig.\end{center}

\bigskip\bigskip
\begin{center}[7.]\end{center}
\begin{center}\textsc{Schumacher} an \textsc{Gauss}.\quad Altona, 22. September 1836.\end{center}

\hspace*{2\parindent}Zu Nr. 564, {\small [Briefwechsel, Band III, S. 123, Nachschrift.]}

\{\textsc{Rümcker} schickt mir eben ein hübsches Problem, das ich nicht kannte. Ist es sonst schon bekannt?
\clearpage\SourceLeaf{277}\HistoricalHead{268}{L}{VARIA.}
Es ist eine Ellipse und in ihrer Ebene ein Punkt außerhalb gegeben. Aus dem Punkt Tangenten an die Ellipse zu ziehen, ohne einen Zirkel zu gebrauchen

\noindent\begin{minipage}[c]{0.39\textwidth}\centering
\begin{tikzpicture}[x=0.0085cm,y=-0.0085cm,line width=0.6pt,font=\sffamily\small]
\draw (309,708) ellipse [x radius=269,y radius=153];
\draw (78,910)--(300,370)--(205,950);
\draw (300,370)--(440,940);
\draw (300,370)--(553,885);
\draw (220,567)--(220,857);
\draw (119,815)--(269,560);
\draw (345,555)--(515,808);
\draw (396,565)--(415,840);
\draw (22,648)--(598,633);
\node at (328,362) {A};
\node at (203,545) {b};
\node at (283,538) {c};
\node at (320,535) {d};
\node at (405,540) {e};
\node at (40,623) {F};
\node at (568,603) {G};
\node at (210,686) {f};
\node at (413,684) {g};
\node at (96,826) {b'};
\node at (537,810) {e'};
\node at (233,880) {c'};
\node at (401,873) {d'};
\node at (100,915) {B};
\node at (226,940) {C};
\node at (458,920) {D};
\node at (563,868) {E};
\end{tikzpicture}
\end{minipage}\hfill\begin{minipage}[c]{0.58\textwidth}
\noindent \(A\) sei der Punkt; man ziehe 4 beliebige, die Ellipse schneidende Linien durch den Punkt \(A\)
\begin{center}\(AB\), \(AC\), \(AD\), \(AE\),\end{center}
\noindent verbinde dann die Punkte \(b\,c'-b'c-d\,e'-d'e\) mit Linien, die sich in \(f\), \(g\) schneiden. Eine durch \(f\), \(g\) gezogene Linie schneidet die Ellipse in den gesuchten Berührungspunkten \(F\), \(G\). Ich möchte glauben, dass es von ihm selbst wäre; denn offenbar hat er eine Linie zu viel gezogen und kann mit 3 Linien durch \(A\), welche die Ellipse schneiden, auskommen.\}
\end{minipage}

\bigskip\Needspace{13\baselineskip}
\begin{center}[8.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen 28. September 1836.\end{center}
\indent\qquad Nr.\ 564\,a.

Für die Mitteilung des hübschen \textsc{Rümcker}schen Satzes danke ich ergebenst; ich erinnere mich nicht, ihn sonst irgendwo gelesen zu haben.

Sie bemerken mit Recht, dass \textsc{R[ümcker]} zu viele Linien zieht und dass man statt mit 4 Linien mit dreien auskomme.

\noindent\begin{minipage}[c]{0.38\textwidth}\centering
\begin{tikzpicture}[x=0.0085cm,y=-0.0085cm,line width=0.6pt,font=\sffamily\small]
\draw[rotate around={-22:(465,250)}] (465,250) ellipse [x radius=135,y radius=70];
\draw (350,80)--(402,337);
\draw (350,80)--(518,315);
\draw (65,400)--(430,195);
\draw (65,400)--(518,315);
\draw (381,223)--(518,315);
\draw (430,195)--(402,337);
\draw[dashed] (65,400)--(590,175);
\node at (355,50) {P};
\node at (50,425) {p};
\node at (353,205) {A};
\node at (437,168) {B};
\node at (402,365) {a};
\node at (540,340) {b};
\node at (433,285) {Q};
\node at (338,283) {o};
\node at (600,155) {O};
\end{tikzpicture}
\end{minipage}\hfill\begin{minipage}[c]{0.6\textwidth}
\indent Ich bemerke dazu noch, dass auch das noch zu viel ist und dass man mit zweien auskommt. Sind diese \(PAa\) und \(PBb\), ferner \(p\) der Schnittpunkt von \(AB\) und \(ab\), \(Q\) der Schnittpunkt von \(Ab\) und \(Ba\), so sind \(o\), \(O\) (die Schnittpunkte der Ellipse mit \(PQ\)) die gesuchten Punkte.

\indent\qquad Mit herzlichen Grüßen
\end{minipage}

\noindent\hspace*{\parindent}Göttingen 28. September 1836.\hfill G.\hspace*{2em}
\clearpage\SourceLeaf{278}\HistoricalHead{269}{R}{SCHUMACHER AN GAUSS.}
\begin{center}[9.]\end{center}
\begin{center}\textsc{Schumacher} an \textsc{Gauss}.\quad Altona, 5. Januar 1838.\end{center}
\indent Zu Nr. 603, {\small [Briefwechsel, Band III, S. 191 am Anfang ist einzufügen\SourceUncertain{],}{]:}}

\{Ich war gerade beim Empfang Ihres letzten Briefes, mein teuerster Freund, im Begriff, einen Brief an Herrn v. \textsc{Humboldt} zu senden, mit dem ich jetzt wegen einer unangenehmen Streitsache in Korrespondenz stehe, habe den Brief aber nach reiferer Überlegung verworfen und neu geschrieben. Dies hat meine Antwort an Sie verzögert. Die Streitsache betrifft \textsc{Bessel} und \textsc{Encke}. Der Letztere hat sein Verhalten gegenüber dem Ersteren seit einiger Zeit auf auffallende Weise verändert. Sie wissen, dass er seine Anstellung in Berlin hauptsächlich \textsc{Bessel} verdankt. Er verdankt ihm noch mehr, denn ich war bei meiner vorletzten Anwesenheit in Berlin selbst bei einer Unterredung zugegen, in der \textsc{Bessel} den damaligen Plan, \textsc{Argelander} gemeinsam mit \textsc{Encke} an der Berliner Sternwarte anzustellen (den einen für Beob[achtungen], den anderen für Rechnungen), aufs Heftigste bekämpfte und darauf drang, dass \textsc{Encke} \textls[120]{allein} die Direktion haben müsse. Ungeachtet dessen behauptet \textsc{Encke}, \textsc{Bessel} habe \textsc{Argelander} an der Berliner Sternwarte unterbringen wollen, er wolle ihn (\textsc{Encke}) unterdrücken, behandle ihn mit Überlegenheit usw. Da Sie \textsc{Bessel} kennen, werden Sie leicht einsehen, dass \textsc{Encke} sich irrt. Überlegenheit ist allerdings auf \textsc{Bessels} Seite, aber die Sucht, sie spüren zu lassen, hat \textsc{Bessel} gewiss nicht. Der eigentliche Grund mag wohl darin liegen, dass \textsc{Bessel} die \textls[120]{Notwendigkeit} eines Fluidums im Weltraum (Herr v. \textsc{Humboldt} nennt dieses Fluidum sehr treffend \textsc{Enckes} Lebens-Fluidum nicht anerkennt und die Erscheinungen auch aus anderen Gründen erklären zu können glaubt, ungefähr so, wie Sie mir einmal sagten, \textsc{Dangos} Kometenbeob[achtungen] ließen sich gegen \textsc{Enckes} Behauptung, dass er sich in der Kennziffer eines Logarithmus geirrt habe, verteidigen[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vgl. oben Nr. 37, S. 172ff.]}\endgroup]. Bisher blieben die Äußerungen dieser Verstimmung nur in Privatbriefen und Privatmitteilungen, jetzt hat \textsc{Encke} aber im Jahrbuch für 1839[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Astronomisches Jahrbuch für 1839, Berlin 1837, S. 269.]}\endgroup] \textsc{Bessel} öffentlich angegriffen und behauptet, eine ihm von \textsc{Bessel} mitgeteilte Erklärung des Mangels an Festigkeit der \textsc{Repsold}schen Passageinstrumente (dieser Mangel an Festigkeit lag nicht in
\clearpage\SourceLeaf{279}\HistoricalHead{270}{L}{VARIA.}
\noindent dem Instrument, sondern in der Art, wie \textsc{Bessel} es aufstellte, und verschwand, als er sein früheres Verfahren änderte) scheine ihm \textls[120]{inneren Widerspruch} zu enthalten, ohne dabei \textsc{Bessels} Erklärung zugleich mit der Anklage bekanntzumachen. \textsc{Bessel} konnte zu einer solchen Beschuldigung nicht schweigen und hat mir einen Aufsatz für die astron[omischen] Nachrichten gesandt, der jene Erklärung enthält und ein paar nicht gerade verbindliche Schlussworte für \textsc{Encke} hat.

Herr v. \textsc{Humboldt} und ich haben uns alle Mühe gegeben, \textsc{Encke} zu einer Erklärung zu bewegen, dass er sich geirrt habe, aber bisher, und wohl auch für immer, ohne Erfolg, obwohl es scheint, dass er einsieht, dass in \textsc{B[essels]} Erklärung kein Widerspruch lag, und so wird \textsc{Bessels} Aufsatz denn wohl gedruckt[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{F. W. \textsc{Bessel}, \textit{Eine Bemerkung über die Aufstellungsart beweglicher Instrumente,} Astronomische Nachrichten Bd. 15, 1838, Nr. 344, Spalte 121---126.]}\endgroup]. Das ist der Gegenstand meiner jetzigen Korrespondenz mit Herrn v. \textsc{Humboldt}. Er schreibt mir, dass er sich stundenlang mit \textsc{Encke} Mühe gegeben habe, aber\par
\noindent\hspace*{\parindent}»der räsonierte\SourceUncertain{,}{.} halb philosophische Ingrimm sei der unbezwingbarste«.\}

\bigskip\Needspace{8\baselineskip}
\begin{center}[10.]\end{center}
\begin{center}\textsc{Schumacher} an \textsc{Gauss}.\quad Altona, 8. Januar 1838.\end{center}
\noindent\hspace*{3\parindent}Zu Nr. 605, {\small [Briefwechsel, Band III, S. 195, vor dem letzten Absatz ist einzufügen:]}\par
\indent\{.\ .\ .\ .\ \textsc{Bessels} Brief enthält noch einen anderen Punkt, über den ich mir eine vertrauliche Antwort erbitte. Ich schrieb Ihnen in meinem vorigen Brief von der Spannung zwischen ihm und \textsc{Encke}. Er meldet mir in diesem, er habe Beweise, dass \textsc{Encke} verstümmelte Äußerungen aus seinen früheren Gesprächen mit ihm benutzt habe, um ihm in Berlin Feinde zu machen, und er glaube auch, dass er dasselbe bei Ihnen getan habe, vorzugsweise in Bezug auf Ihre magnetischen Einrichtungen, denen er anfangs, weil er sie zu wenig kannte, nicht die verdiente Wichtigkeit beigemessen habe. Alles Übrige, was er damals darüber gesagt haben könne, sei natürlich nur von der Art gewesen, dass er es \textls[120]{in seinem Zusammenhang} in Ihrer Gegenwart hätte sagen können, es sei aber sehr leicht möglich, dass einzelne Äußerungen, aus
\clearpage\SourceLeaf{280}\HistoricalHead{271}{R}{SCHUMACHER AN GAUSS.}
\noindent dem Zusammenhang gerissen, einen ganz anderen Charakter anzunehmen scheinen. Nun vermute ich, dass \textsc{Bessel}, durch irgendeinen Berliner Korrespondenten gereizt, sich irrt und \textsc{Encke} Unrecht tut, und gerade für den Fall, dass meine Vermutung richtig ist, bitte ich Sie, meine Ansicht zu bestätigen. Ich bin dann imstande, \textsc{Bessel} zu versichern, dass \textsc{Encke} unschuldig sei, und so wenigstens \textls[120]{einen} Stein des Anstoßes wegzuräumen. Hat \textsc{Bessel} dagegen recht, so erwarte ich weder, dass Sie mir Ihnen im Vertrauen gemachte Äußerungen mitteilen sollten, noch würde mir eine solche Mitteilung von Nutzen sein, da ich, weit davon entfernt, das Feuer zu schüren, nichts mehr wünsche, als es löschen zu können.\}

\bigskip\Needspace{13\baselineskip}
\begin{center}[11.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 15. Januar 1838.\end{center}
\indent Zu Nr. 608, {\small [Briefwechsel, Band III, S. 198, vor dem vorletzten Absatz ist einzufügen.]}\par
\indent Wenn ich nicht im Irrtum bin, so ist in E[\textsc{nckes}] Briefen an mich seit vielen Jahren nicht einmal B[\textsc{essels}] Name vorgekommen, wenigstens kann ich mit Gewissheit sagen, dass er mir gegenüber nie Privatgespräche erwähnt, noch weniger entstellt hat, wozu er gewiss ganz unfähig ist. Es wundert mich, dass B[\textsc{essel}] solchen Klatschereien sein Ohr leiht.

\bigskip\Needspace{13\baselineskip}
\begin{center}[12.]\end{center}
\begin{center}\textsc{Schumacher} an \textsc{Gauss}.\quad Altona, 28. März 1838.\end{center}
\indent Nr. 609a.\par
\indent \{Ich habe Sie, mein teuerster Freund, um Ihre Entscheidung zu bitten, der man die Sache schiedsrichterlich überlassen hat.

Der unglückliche Streit zwischen \textsc{Encke} und \textsc{Bessel} hätte mich fast mit dem Letzteren entzweit, obwohl sich niemand mehr Mühe gegeben hat als ich, wenigstens den öffentlichen Ausbruch zu verhüten. \textsc{Bessel} meint, ich hätte \textsc{Enckes} Aufsatz[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{J. F. \textsc{Encke}, \textit{Über einige Äusserungen von Bessel} usw., Astronomische Nachrichten, Bd. 15, 1838, Nr. 346, Spalte 173---178.]}\endgroup] gar nicht aufnehmen sollen. \textsc{Encke} habe \textls[120]{ihn} angegriffen (im Berl[iner] Jahrbuch), nicht \textls[120]{er} \textsc{Encke}. Er habe sich gegen den An-
\clearpage\SourceLeaf{281}\HistoricalHead{272}{L}{VARIA.}
\noindent griff verteidigt, und damit hätte ich die Sache als abgeschlossen betrachten und \textsc{Enckes} weitere Erklärungen zurückweisen sollen. Ich antwortete ihm, dass ich es als die einfachste Forderung der Gerechtigkeit betrachte, demjenigen, gegen den in meinem Journal etwas gesagt worden ist (und das war gegen \textsc{Encke} von \textsc{Bessel} geschehen), auch in \textls[120]{demselben} Journal einen Platz zur Antwort einzuräumen, und dass es in dieser Hinsicht einerlei sei, wer den Streit angefangen habe. Übrigens hätte ich als Redakteur gern manche Änderungen an \textsc{Enckes} Aufsatz vorgenommen, dessen Fassung ich keineswegs billige, wenn \textsc{Encke} nicht ausdrücklich und dringend einen unveränderten Abdruck verlangt habe. Meine Gründe haben ihn freilich nicht davon überzeugt, dass \textsc{Enckes} Aufsatz überhaupt hätte gedruckt werden sollen, aber doch so viel bewirkt, dass er es mir nicht zur Last legt\SourceUncertain{,}{.} beim Abdruck \textls[120]{meiner} Überzeugung gefolgt zu sein.

Wenn somit dieser Streitpunkt als beseitigt zu betrachten ist, so bleibt noch ein anderer übrig, über den wir noch verschiedener Meinung sind. \textsc{Bessel} glaubt, er könne es nicht mit seiner Ehre vereinbaren, in einem Journal, in dem gerade »auf seine Ehre niederträchtige Angriffe geführt seien«, künftig wieder seine Arbeiten zu veröffentlichen. Ich habe ihm darauf geantwortet, dass ich allerdings Grund zu einem solchen Entschluss sähe, wenn der Herausgeber direkt oder indirekt an diesen Angriffen teilgenommen habe, nicht aber, wenn er, statt dies zu tun, alles, was in seiner Macht stand, getan habe, um den Angriff zu verhüten (\textsc{Humboldt} wurde von mir sogar dazu aufgefordert, bemühte sich aber vergebens), und nur die Aufnahme nicht verweigert habe, weil er es als unerlässliche Pflicht betrachtete, sie zu gestatten. Man kann dagegen freilich sagen, dass das Publikum diese Umstände nicht kennt und dass es also \textsc{Bessels} Ehre erfordert, die Sache nicht so, wie sie ist\SourceUncertain{,}{.} sondern so, wie man sie allgemein aufnimmt, zu betrachten; indessen scheint mir auch dieser Einwand nicht haltbar. Wir sind also übereingekommen, die Sache Ihrer und \textsc{Olbers}' Entscheidung anheimzustellen, um die ich Sie bitte, nachdem ich Ihnen den Sachverhalt so getreu und unparteiisch, wie ich kann, dargelegt habe. Wenn Ihre Antwort so abgefasst wäre, dass ich Sie \textsc{Bessel} im Original zusenden könnte, wäre es mir umso lieber. Ich muss noch bekennen, dass \textsc{Bessel} in seinem Rückzug ein Opfer sieht, weil er dadurch der Mittel beraubt wird, seine Arbeiten bekanntzumachen, und dass ich diesen Ent-
\clearpage\SourceLeaf{282}\HistoricalHead{273}{R}{GAUSS AN SCHUMACHER.}\HistoricalFoot{XII.}{35}
\noindent schluss als einen Schaden betrachtete, den die astronomischen Nachrichten erleiden, und der Meinung bin, dass er immer noch Mittel genug habe, um seine Arbeiten in die Welt zu bringen.

\textsc{Hansen} wurde durch den Lauf der Eilpostwagen daran gehindert, nach Göttingen zu kommen, und hat Ihnen \textsc{Kessels} Antwort mit der Post zugesandt\SourceUncertain{,}{.} was in der Tat nicht der Mühe wert war. Es ist nichts als ein Scherz, den man vielleicht bei Gelegenheit mitteilt, der sich aber für keine eigene Versendung eignet. Die Zeitungen berichten, dass \textsc{Ewald} in Tübingen angestellt sei; ich bin aber so gewohnt, darin nur Unwahrheiten zu lesen\SourceUncertain{,}{.} dass ich auch diesmal keine besondere Rücksicht darauf genommen habe.

\begin{flushright}Von Herzen Ihr\hspace*{6em}\end{flushright}
\noindent\hspace*{\parindent}Altona 1838, März 28.\hfill\textsc{Schumacher}.\SourceUncertain{]}{\textbar}

\bigskip\Needspace{13\baselineskip}
\begin{center}[13.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen 30. März 1838.\end{center}
\noindent\hspace*{4em}Nr. 609b.

Ich kann Ihnen, mein teuerster Freund, in der bewussten Sache keinen für B[\textsc{essel}] zum Vorzeigen bestimmten Brief schreiben. In meinem Namen können Sie ihm bloß mitteilen, dass ich mich in einem Zeitpunkt, in dem für mich selbst so wichtige Lebensfragen, Lebensfragen vielleicht im buchstäblichen Sinn, auf dem Spiel stehen, leider allzu weit von dem ruhigen Gemütszustand entfernt fühle, um ein Schiedsrichteramt zu übernehmen, dass ich aber nichts herzlicher wünsche, als dass er uns anderen die gewohnte Mitteilung seiner stets willkommenen Arbeiten nicht entziehen möge.

Ihnen selbst aber will ich, wenn auch natürlich nur im engsten Vertrauen, nicht zögern, meine Ansicht mitzuteilen.

Zuerst muss ich bekennen, dass ich die Zeilen in \textsc{En[c]kes} Jahrbuch 1839[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Siehe die Fußnote **) auf S. 269.]}\endgroup], die \textsc{Bessel} als einen Angriff betrachtet, seinerzeit gelesen habe, ohne \textls[120]{im Mindesten} etwas Arges dabei zu denken. Ich hatte sie rein und gänzlich vergessen, als ich später durch Ihre Briefe, die die Empfindlichkeit \textsc{Bessels} darüber erwähnten, wieder darauf gelenkt wurde. Ich habe aber auch dann
\clearpage\SourceLeaf{283}\HistoricalHead{274}{L}{VERMISCHTES.}
\noindent durchaus nichts Beleidigendes darin gefunden, sondern nur \textls[120]{insofern} Unpassendes, als es für keinen Menschen ein \textls[120]{Interesse} haben konnte, zu lesen. dass \textsc{Bessel} in einem Brief an \textsc{E[ncke]} etwas behauptet habe, worin \textsc{E[ncke]} einen inneren Widerspruch finde und worüber man das Nähere nicht kannte. Der richtige Gang der Sache wäre damals also der gewesen, dass \textsc{B[essel]} ganz \textls[120]{ruhig und ohne alle Anzüglichkeit} lediglich die Frage selbst abgehandelt und es den Astronomen überlassen hätte, auf wessen Seite das Recht sei. Das hat aber \textsc{B[essel]} \textls[120]{nicht} getan, sondern am Schluss seines Aufsatzes[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Siehe die Fußnote *) auf S. 270.]}\endgroup{} in einem \textls[120]{Ton} gesprochen, den er sich vielleicht in seinem Verkehr mit seinen Untergebenen \textls[120]{angewöhnt} hat und dessen Ungebührlichkeit gegenüber einem Mann wie \textsc{En[c]ke} er nicht genug fühlt, den ich mir aber gegenüber niemandem, der selbst weit unter \textsc{En[c]ke} stünde, erlauben würde. Ich wünschte, Sie hätten sich entschieden geweigert, jenen Aufsatz \textls[120]{in dieser Form} aufzunehmen; nachdem es aber einmal geschehen war, haben Sie meiner Meinung nach \textls[120]{nur} getan, was Ihre Pflicht war, indem Sie auch \textsc{En[c]kes} Antwort aufnahmen[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Siehe die Fußnote *) auf S. 271.]}\endgroup]. Wollen Sie mir die freie Äußerung meiner Meinung nicht übelnehmen, so füge ich hinzu, dass, \textls[120]{wenn} Sie jetzt einen neuen Artikel von \textsc{B[essel]} in dieser beklagenswerten Sache aufnähmen, Sie auch \textsc{E[ncke]} das letzte Wort nicht werden verweigern \textls[120]{dürfen}.

Zweierlei will ich dabei noch bemerken

1) \textsc{En[c]ke} hat mir bis zu dieser Stunde auch nicht eine Zeile diese Sache betreffend geschrieben; ja, auch früher enthalten seine Briefe nicht eine Zeile, aus der ich auch nur hätte ahnen können, dass er in einem anderen als dem freundschaftlichsten Verhältnis zu \textsc{B[essel]} stehe.

2) Die Äußerung von \textsc{E[ncke]} über die jetzt so häufigen Lobhudeleien sind mir selbst aus der Seele geschrieben. Natürlich sage ich dies nicht in Bezug auf \textsc{Repsold}, den ich nach allem, was ich von ihm weiß, für einen ganz vortrefflichen Künstler halte (wenn ich auch gerade die Einrichtung an den Fußplatten des Passageinstruments, die zu dem jetzigen Streit Anlass gegeben hat, nicht sonderlich billigen möchte) --- sondern hauptsächlich auf \textls[120]{literarische} Lobhudeleien. Mir scheint, dass \textsc{B[essel]} davon durchaus nicht freizusprechen ist. \textbf{Unter uns} z. B. scheint mir die Arbeit von \textsc{Argelander}
\clearpage\SourceLeaf{284}\HistoricalHead{275}{R}{SCHUMACHER AN GAUSS.}\HistoricalFoot{}{35*}
\noindent über die eigene Bew[egung] der Sterne mit einer unverantwortlichen Nachlässigkeit gemacht worden zu sein. Sie wissen vielleicht, dass ich selbst schon vor 16 Jahren manche Rechnung über diesen Gegenstand angestellt habe, auf die ich jetzt, eben durch \textsc{Argelanders} Buch\,[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{Fr. Argelander}, \textit{Über die eigene Bewegung des Sonnensystems, hergeleitet aus den eigenen Bewegungen der Sterne}, Mémoires présentés à l'Académie de St. Pétersbourg par divers savants, St. Petersburg 1837, 45\,p. Vgl. den Brief von \textsc{Gauss} an \textsc{Argelander} vom 16. Februar 1838, Werke XI,\,1, S. 433---437 und die zugehörige Bemerkung von O. \textsc{Birck}, ebenda, S. 501.]}\endgroup] veranlasst\SourceUncertain{,}{.} zurückgekommen bin. Bei dieser Gelegenheit finde ich, dass die Tabelle S. 33---38 von Rechenfehlern wimmelt. Auf Verlangen steht Ihnen ein Auszug zu beliebiger eigener Prüfung zur Verfügung. Da jedoch A[\textsc{rgelander}] selbst an den ungebührlichen Lobhudeleien, die \textsc{Struve} und \textsc{Bessel} über ihn ausgegossen haben\SourceUncertain{,}{.} ganz unschuldig ist, so werde ich, falls ich demnächst meine eigene Arbeit bekannt mache, ihn das gewiss nicht entgelten lassen, sondern die Sache auf die schonendste Art berühren.

Die Nachricht von E[\textsc{wald}] ist zwar \textls[120]{bis jetzt} nicht buchstäblich wahr; aber wenn nicht ein Deus ex machina dazwischenkommt\SourceUncertain{,}{.} habe ich doch wenig oder keine Hoffnung mehr, meine T[ochter] hier zu behalten. Verliere ich dann auch meinen geliebten W[\textsc{eber}] --- für dessen Erhaltung die Verhältnisse wieder komplizierter u[nd] schwieriger als je geworden sind, --- so sehe ich hier einer höchst trostlosen Zukunft entgegen.

\begin{flushright}Ewig der Ihrige\qquad\qquad\end{flushright}
\noindent\hspace*{4\parindent}Göttingen, den 30. März 1838.\hfill C. F. G.\qquad\par

\bigskip\bigskip\Needspace{8\baselineskip}
\begin{center}[14.]\end{center}
\begin{center}\textsc{Schumacher} an \textsc{Gauss}.\quad Altona, 5. April 1838.\end{center}
\noindent\hspace*{4\parindent}Nr. 609\,c.

\{Ich danke Ihnen, mein teuerster Freund, für Ihren letzten Brief, aus dem ich das, was die Sache betrifft, \textsc{Bessel} mitteilen werde. Da Sie sich darin bloß mit dem Gesichtspunkt beschäftigen, unter dem ein Leser der astron[omischen] Nachrichten das Ausbleiben von \textsc{Bessels} Aufsätzen betrachten würde,
\clearpage\SourceLeaf{285}\HistoricalHead{276}{L}{VERMISCHTES.}
\begin{quote}
\noindent (»dass ich aber nichts herzlicher wünsche, als dass er \textls[120]{uns anderen} die gewohnte Mitteilung seiner stets willkommenen Arbeiten nicht entziehen möge«)
\end{quote}
\noindent so wird er wahrscheinlich daraus schließen, Sie hätten den Punkt, ob es mit seiner Ehre vereinbar sei, noch seine Beiträge zu liefern, — und dies ist der eigentliche Kernpunkt der Frage, — absichtlich nicht berührt, weil sie es selbst bezweifelten. Er kann sich freilich sagen, dass Sie unmöglich etwas herzlich wünschen können, wodurch er bloßgestellt würde, ich weiß aber nicht, ob er diesen Einwand nicht auch durch irgendeine Spitzfindigkeit wegerklären kann. Was mich betrifft, so will ich ruhig den Erfolg abwarten. Ich kann weiter nichts tun, als ihm offen, wie es sich gegenüber einem Freund gebührt, meine Meinung zu sagen, nämlich, dass ich seine Ehre dabei auch nicht im Geringsten für kompromittiert halte, und dann ruhig den Erfolg abzuwarten. Seine Briefe sind übrigens seit einiger Zeit mit einer so krankhaften Reizbarkeit geschrieben\SourceUncertain{,}{.} dass ich ernstlich um seine Gesundheit fürchte. Wie es damit steht, werde ich bald aus eigener Anschauung beurteilen können. Er ist schon in Berlin, und ich reise am 14. dorthin ab (leider kann ich nicht früher), um mit ihm die letzten Operationen zur Ausgleichung unseres Fußmaßes durchzuführen. Wenn ich in 14 Tagen alles beenden kann, so würde ich sehr gern über Göttingen zurückreisen. Muss ich aber länger in Berlin bleiben, so sehe ich keine Möglichkeit\SourceUncertain{,}{.} meinen Wunsch auszuführen. Ich soll nämlich noch vor der Reise des Königs nach Jütland (Anfang Juni) nach Kopenhagen und ihm dort allerlei die Messungen und das Maßsystem Betreffendes vortragen und seine Entscheidungen einholen.

Wenn Sie den ganzen Zusammenhang der Sache zwischen \textsc{Encke} und \textsc{Bessel} kennten, so würden Sie den Schluss seines Aufsatzes wahrscheinlich nicht so unerklärlich finden wie jetzt; allein diese Darlegung ist für einen Brief zu weitläufig, und ich muss sie mir, wenn Sie sonst Interesse daran finden, bis zu der Zeit vorbehalten, in der ich die Freude habe, Sie zu sehen; nur zu dem, was mich selbst betrifft, erlaube ich mir ein paar Bemerkungen.

\textsc{Bessels} Antwort hatte zuerst einen noch heftigeren Schluss als den, der gedruckt ist. Ich bewog ihn, diesen zu ändern. So entstand nach einiger Korrespondenz der abgedruckte. Als ich hier keine weitere Aussicht sah, etwas zu ändern, bat ich \textsc{Bessel}, alles zu unterdrücken, wenn \textsc{Encke} in ein paar
\clearpage\SourceLeaf{286}\HistoricalHead{277}{R}{SCHUMACHER AN GAUSS.}
\noindent Worten erkläre, er habe sich geirrt, wenn er früher in \textsc{Bessels} Erklärung einen inneren Widerspruch zu sehen geglaubt habe. Nun wandte sich auf meine Bitte \textsc{Humboldt} an \textsc{Encke} und tat sein Möglichstes, ihn zu einer Erklärung zu bewegen, die den öffentlichen Ausbruch des Streits unterdrückt hätte und die er unbedenklich abgeben konnte, da, mag \textsc{Bessels} Erklärung richtig oder unrichtig sein, in ihr selbst \textls[120]{kein innerer Widerspruch} ist. Ich meine, jeder soll, wo er sich geirrt hat, auch den Mut haben, es zu sagen.

\textsc{Encke} lehnte aber alles ab; er wünsche, sagte er, nach \textsc{Humboldts} Brief im Gegenteil, dass \textsc{Bessels} Antwort gedruckt werde. Was \textsc{Bessel} sage, sei ihm einerlei usw. usw.

Sie sehen, mein teuerster Freund, dass ich, nachdem alle meine Mühe, den Skandal zu unterdrücken, vergeblich war, nichts tun konnte, als das zu erlauben, was zu verhindern nicht in meiner Macht stand. \textsc{Bessels} zweite Antwort finden Sie im nächsten Stück[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Siehe Astronomische Nachrichten Bd. 15, 1838, Nr. 349, Spalte 231, 232.]}\endgroup]. Ich habe auch bei dieser wieder korrespondiert, um ihr eine ruhigere Fassung zu geben, und diesmal mit mehr Glück. Mir scheint, dass \textsc{Encke} nichts darauf zu erwidern hat, und in dieser Überzeugung habe ich ihn gebeten, dies, wenn er dennoch etwas sagen wolle, in seinem Jahrbuch zu tun. \textsc{Bessel} sagt darin weiter nichts als: \textsc{Encke} halte es für seine (\textsc{Bessels}) Pflicht, sich über seine Arbeit zu erklären; er erkläre also hiermit, dass er die Berliner Pendelbeob[achtungen] für eine seiner besten Arbeiten halte. Er selbst halte es aber für seine Pflicht, auf keine weiteren Angriffe des Herrn Professors zu antworten. Ich glaube, Sie werden mir recht geben, wenn ich die Sache damit für die Astronomischen Nachrichten als abgeschlossen betrachte. Übrigens wäre dies nach der ursprünglichen Fassung ganz anders ausgefallen. Im Original stand »\textls[120]{des würdigen Herrn Professors}«.

Sollten Sie, mein teuerster Freund, mir nach Berlin schreiben, so bitte ich, dies unter dem Umschlag des Geheimrats W. \textsc{Beer}, Heilige Geiststraße, zu tun. Ich weiß noch nicht recht, wo ich wohnen werde.

\begin{flushright}Von ganzem Herzen Ihr\hspace*{6em}\end{flushright}
\noindent\hspace*{\parindent}Altona 1838, April 5.\hfill\textsc{Schumacher}.\SourceUncertain{]}{\}}
\clearpage\SourceLeaf{287}\HistoricalHead{278}{L}{VARIA.}
\begin{center}[15.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen 18. April 1838.\end{center}
\noindent\hspace*{2\parindent}Zu Nr. 611, {\small [Briefwechsel, Band III, S. 200, nach dem ersten Absatz ist einzufügen:]}\par
\indent Ich möchte Sie vertraulich um einen Dienst bitten. Ich weiß nicht, ob Sie den dortigen Prof[essor \textsc{Heinrich Wilhelm}] \textsc{Dove} bereits kennen. Aber jedenfalls wird es Ihnen nicht schwerfallen, in Erfahrung zu bringen, teils was seine Persönlichkeit betrifft, teils ob er wohl auf \textsc{Webers} hiesige Stelle reflektiert oder sie gegebenenfalls annehmen würde, oder aber ob er sich vielleicht im Grunde nur deshalb auf eine Verhandlung einlassen würde, um sich dadurch in Berlin selbst Vorteile zu verschaffen. Ich muss aber ausdrücklich hinzufügen, dass Ihr etwaiges Auf-den-Busch-Klopfen in dieser Hinsicht keinen Anschein von Absichtlichkeit haben dürfte, und noch viel weniger dürften Sie sich anmerken lassen, dass \textls[120]{ich} Sie dazu veranlasst habe. Ich würde Ihnen diese Bitte in der Tat gar nicht stellen, wenn ich nicht überzeugt wäre, dass Sie die zuletzt genannten Teile derselben buchstäblich erfüllen und natürlich also auch in Ihren etwaigen Erkundigungen nicht weiter gehen, als damit verträglich ist. Zugleich muss ich aber noch \textls[120]{die} Bitte hinzufügen, dass Sie hieraus vorerst \textls[120]{gar keine} Schlüsse ziehen, da diejenigen, die Ihnen am nächsten zu liegen scheinen könnten, vielleicht gerade ganz falsch sein möchten.

Weniger leicht dürfte es wohl sein, dass Sie mir auch ganz ähnliche Nachrichten in Bezug auf den Professor [\textsc{Ludwig Friedrich}] \textsc{Kämtz} in Halle mitbringen könnten. Ich erwähne es aber, da Sie doch vielleicht zufällig in B[erlin] einige Gelegenheit dazu finden. Übrigens steht dieser Wunsch ganz unter denselben Einschränkungen wie der erste.

Die näheren Erklärungen dazu, die sich nicht recht für den gegenwärtigen Brief eignen, behalte ich mir mündlich vor.

\bigskip
\begin{center}[16.]\end{center}
\begin{center}\textsc{Schumacher} an \textsc{Gauss}.\quad Altona, 25. August 1838.\end{center}
\noindent\hspace*{2\parindent}Nr. 613a.\par
\indent\{Ich muss noch einmal, mein teuerster Freund, auf eine alte Sache zurückkommen. Im vorigen Jahr ist mit \textsc{Cotta} geregelt worden, dass er für die
\clearpage\SourceLeaf{288}\HistoricalHead{279}{R}{GAUSS AN SCHUMACHER.}
\noindent Aufsätze im Jahrbuch von 1838 an ein Honorar von 10 Talern pro Bogen bezahlt. Dabei hat er mich jetzt ersucht, Sie zu fragen, oder eigentlich zu bitten, ob Sie nicht erlauben würden, dass er Ihnen dieses Honorar auch für Ihren Aufsatz im Jahrbuch 1836 [\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textbf{\textit{Erdmagnetismus und Magnetometer}}, Jahrbuch für 1836 herausgegeben von \textsc{Schumacher}, Stuttgart und Tübingen 1836; Werke V, S. 315—344.]}\endgroup] bezahlt, der bekanntlich nicht bloß der chronologischen Reihenfolge nach der erste von allen in den Jahrbüchern gedruckten Aufsätzen ist. Da Sie von mir keine Erstattung annehmen wollten, oder richtiger gesagt kein Zeichen des Wunsches, Erstattung leisten zu können, so könnte dies gegen \textsc{Cottas} Bitte zu sprechen scheinen; ich hoffe aber, dass Sie einen Buchhändler, den das Gewissen plagt, nicht gleich von vornherein durch eine abschlägige Antwort in seinen guten Vorsätzen stören werden.

Gibt es gar keine Hoffnung, dass Sie Ihren alten Freund, der nun schon mehrere Male bei Ihnen gewesen ist, auch einmal besuchen? Wäre es namentlich nicht möglich, dass Sie die Herbstferien dazu nutzen und dass wir beide am 11. Oktober einen Abstecher nach Bremen machen, um vielleicht den letzten Geburtstag unseres vortrefflichen \textsc{Olbers} bei ihm zu feiern?

\begin{flushright}Ihr\hspace*{4em}\end{flushright}
\noindent\hspace*{\parindent}Altona 1838, August 25.\hfill\textsc{Schumacher}.\SourceUncertain{]}{\}}

\bigskip\Needspace{13\baselineskip}
\begin{center}[17.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 28. August 1838.\end{center}
\noindent\hspace*{3\parindent}Nr. 613b.

Ihrer freundlichen Einladung zu einem Besuch bei Ihnen, mein teuerster Freund, kann ich in den bevorstehenden Ferien nicht folgen, da mich während dieser Zeit meine Tochter aus Tübingen mit einem Besuch erfreuen wird.

Der Ausarbeitung des Aufsatzes in Ihrem Jahrbuch hatte ich mich, wie Sie wissen, nur aus Gefälligkeit Ihnen gegenüber unterzogen. Als Antwort an H[errn] \textsc{Cotta} wird es wohl am angemessensten sein, wenn Sie ihm erwidern, dass Sie nicht glauben, mir das in Rede stehende Honorar anbieten zu können.

\begin{flushright}Stets der Ihrige\hspace*{2em}\end{flushright}
\noindent\hspace*{\parindent}Göttingen 28. August 1838.\hfill C. F. \textsc{Gauss}.
\clearpage\SourceLeaf{289}\HistoricalHead{280}{L}{VARIA.}
\begin{center}[18.]\end{center}
\begin{center}\textsc{Schumacher} an \textsc{Gauss}.\quad Altona, 2. September 1838.\end{center}
\indent Zu Nr. 614, {\small [Briefwechsel, Band III, S. 203, am Anfang ist einzufügen:]}\par
\{Ihr letzter Brief, mein teuerster Freund, ist so kurz, dass ich fast befürchte, Sie haben es Ihrem alten und treuen Freund übelgenommen, dass er Ihnen \textsc{Cottas} Angebot überhaupt mitgeteilt hat. Ich hätte es gewiss nicht getan, wenn ich diesen Ausgang hätte voraussehen können. Mir schien die Tatsache, dass ein Buchhändler ein Honorar anbietet, wo er nicht dazu verpflichtet ist, doch der Erwähnung wert zu sein. Ich weiß sehr wohl, dass das Angebotene als solches nicht einmal als eine grobe Näherung angesehen werden kann, aber ich hoffte, Sie würden nur auf die Bedingungen der Aufgabe sehen, wie sie nun einmal festgesetzt sind. Auf jeden Fall bitte ich Sie herzlich um Verzeihung, wenn ich Ihnen, gewiss nicht mit Absicht, einen verdrießlichen Augenblick bereitet habe, und füge noch die Bitte hinzu, mir zu erlauben, an \textsc{Cotta}, der wohl auch keine schlimme Absicht gehabt hat\SourceUncertain{,}{.} nichts weiter zu schreiben, als dass Sie den Aufsatz nur für Ihren Freund geschrieben hätten und sein Angebot nicht annehmen könnten.

Meine Bitte in Bezug auf Ihren Besuch nehme ich sogleich zurück, wenn Sie Ihre Frau Tochter erwarten\SourceUncertain{,}{.} aber ich behalte mir vor, darauf zurückkommen zu dürfen.

\bigskip\bigskip
\begin{center}[19.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 7. März 1839.\end{center}
\indent Nr. 630 a.\par
Ihren Auftrag an Herrn Dr. \textsc{Peters}, mein teuerster Freund, kann ich nicht ausrichten. Ich wundere mich, dass er Ihnen im vorigen Sommer, als er von Flensburg nach Göttingen zurückkehrte, sein mit Herrn \textsc{Sartorius} eingegangenes Engagement nicht angezeigt hat. Sie sind (wenn ich mich recht erinnere, im September v. J.) nach Italien abgereist. Wo sie sich in diesem Augenblick befinden, kann ich nicht sagen; im Dezember v[origen] Jahres hat mir H[er]r \textsc{Sartorius} aus Catania geschrieben. Seitdem sind meines Wissens auch sonst keine Briefe von ihm hier angekommen.
\clearpage\SourceLeaf{290}\HistoricalHead{281}{R}{GAUSS AN SCHUMACHER.}\HistoricalFoot{XII.}{36}
Sie erwähnen meinen letzten Brief und die darin enthaltene Bitte nicht; hoffentlich ist er Ihnen richtig zugegangen.

\begin{flushright}Stets der Ihrige\hspace*{4em}\end{flushright}
\noindent\hspace*{\parindent}Göttingen 7. März 1839.\hfill C. F. \textsc{Gauss}.

\bigskip\Needspace{13\baselineskip}
\begin{center}[20.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 13. April 1840.\end{center}
\noindent\hspace*{\parindent}Nr. 691\,a.

Mit großem Bedauern habe ich aus Ihrem letzten Brief, mein teuerster Freund\SourceUncertain{,}{.} die Zurücknahme der früheren Zusage, dass H[er]r \textsc{Repsold} das Inklinatorium vor Ende Juni liefern werde\SourceUncertain{,}{.} entnommen. Ich habe Ihnen schon früher den einzig zulässigen Gesichtspunkt angegeben\SourceUncertain{,}{.} dass ich im laufenden Rechnungsjahr eine außerordentliche Summe für Anschaffungen verwenden könne; in einem Brief lässt sich nicht näher auseinandersetzen, dass ich dies nur nutzen, aber, ohne mich in eine falsche Stellung zu bringen, keinerlei Modifikationen \textls[120]{erbitten} kann. Das Höchste, was ich auf mich nehmen könnte, wäre, die Einreichung meiner Rechnung um \SourceUncertain{1}{4} Wochen zu verzögern. Könnte also H[er]r \textsc{Repsold} mit Gewissheit oder mit an Gewissheit grenzender Wahrscheinlichkeit versprechen, bis dahin das Inklinatorium abzuliefern, so würde ich gern an der Bestellung festhalten. Im entgegengesetzten Fall würde ich es zwar sehr gern sehen, wenn H[er]r \textsc{Repsold} ein Inklinatorium in Angriff nimmt, aber als \textls[120]{bestimmt für mich bestellt} könnte es nicht angesehen werden\SourceUncertain{,}{.} weil ich später nicht mit Gewissheit über bestimmte Mittel zu verfügen habe. Jedenfalls aber müsste ich auch im ersten Fall eine Erklärung haben, weil ich sonst, um die Gelegenheit nicht \textls[120]{ganz} ungenutzt zu lassen, doch bald an die eine oder andere sonstige Anschaffung denken müsste.

Unter den von \textsc{Boguslawsky} geschickten Instrumenten ist vermutlich auch ein s[o]g[enanntes] Verticalforce Magnetometer gewesen. Haben Sie es wohl näher angesehen u[nd] können Sie mir nicht eine nähere Beschreibung geben? Ich hatte \textsc{Sabine} schon vor 3 Monaten in einem durch Ihre Hände gegangenen Brief um eine solche Beschreibung und um Angabe der Leistungen, die die bisherigen Erfahrungen ergeben haben, gebeten, aber bis heute noch keine Antwort erhalten.
\clearpage\SourceLeaf{291}\HistoricalHead{282}{L}{VARIA.}
Für die Porzellantafeln werde ich Ihnen, wenn Sie sie selbst gar nicht brauchen, sehr dankbar sein. Größere, als ich schon eine habe, sind mir ganz recht. Es will mir übrigens scheinen, als ob, nachdem ich Letztere vielleicht ein Dutzend Mal vollgeschrieben habe, das Wegwischen immer schwerer würde und als ob ich immer stärker reiben müsste als anfangs. Sollte sich vielleicht der Graphit bei längerem Gebrauch gleichsam mehr einfressen? Oder liegt es an dem Schwamm, mit dem ich abreibe, obwohl ich ihn jedes Mal sorgfältig wieder auswasche? \textls[120]{Mit} gehörig starkem Reiben bringe ich übrigens aber doch die ursprüngliche Weiße vollkommen wieder hervor.

Das Verlangen des H[errn] \textsc{Struve} will ich zwar nicht unbedingt abweisen, jedenfalls aber muss mir Zeit gegönnt werden. Ich lebe in dieser Zeit in großer Bekümmernis wegen der Krankheit meiner Tochter, die schon einige Wochen bettlägerig ist, und bin daher und aus mancherlei anderen Gründen jetzt nicht aufgelegt, einem Maler zu sitzen. Der hiesige Professor \textsc{Osterley} gilt als einer der ausgezeichnetsten Maler unserer Zeit und gibt sich wohl auch mit Porträtmalen ab. Nach einigen Aussagen soll er auch \textls[120]{gut} treffen --- nach anderen nicht immer. Ich selbst habe keine Porträts von ihm gesehen. Vermutlich verlangt er sehr hohe Preise, wonach ich mich gelegentlich erkundigen werde. Seine historischen Stücke werden immer mit Hunderten von Louisdor bezahlt. Wird auch ein Rahmen verlangt, u[nd] was für einer?\hfill Stets der Ihrige\hspace*{3em}\par
\indent Göttingen, 13. April 1840.\hfill C. F. \textsc{Gauss}.\hspace*{1em}

\bigskip
P.\,S. Durch die Bearbeitung der trigonometrischen Messungen, die \textsc{Müller} im vorigen Jahr im Bremischen gemacht hat und mit der ich jetzt beschäftigt bin, habe ich die Lagen der 5 ersten Punkte der Hamburger Telegrafenlinie bestimmen können (1. bei Cuxhafen, Leuchtturm; 2. Otterndorf; 3. Fahlberg N.\,O. der Wingst; 4. Bülteberg-Johannisberg-Loomühlen; 5. Östl. unweit Stade, auf oder nahe dem Schwarzenberg). Nr. 6, der vermutlich unweit Wedel liegt, ist bloß einseitig von Stade aus geschnitten. Besitzen Sie vielleicht Schnitte vom rechten Elbufer her für diesen 6\,ten Telegrafen, so bitte ich um die Mitteilung.
\clearpage\SourceLeaf{292}\HistoricalHead{283}{R}{GAUSS AN SCHUMACHER.}\HistoricalFoot{}{36*}
\begin{center}[21.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 20. Juni 1840.\end{center}
Nr. 697\,a.

Beiliegend, mein teuerster Freund, schicke ich Ihnen den \textsc{Clausen}schen Aufsatz zurück. Ich habe ihn mit Vergnügen gelesen, wenngleich er seinem \textls[120]{wesentlichen} Gehalt nach nur eine analytische Einkleidung desjenigen Prinzips ist, das ich im letzten (24.) Artikel meiner Schrift von 1799 in \textls[120]{geometrischer} Form angedeutet habe, so wie ich auch dort (Ende des 23. Art.) bemerkt habe, dass der Nerv davon eigentlich mit dem \textsc{d'Alembert}schen Prinzip zusammenfällt. Indessen macht die Wendung, die H[err] \textsc{Clausen} ihm gegeben hat, ihn zweifellos der Aufnahme in die A[stronomischen] N[achrichten] vollkommen würdig. Ganz befriedigend und der Strenge der Alten genügend ist die Ausführung übrigens nicht, da allein daraus, dass eine Größe [sich] unaufhörlich in demselben Sinn ändert, z. B. wie bei \textsc{Clausen} eine reelle negative, die immer noch weiter (absolut) abnehmen kann, noch nicht evident ist, dass sie jeden auf dem Weg liegenden Wert wirklich erreichen kann, in \textsc{Clausens} Fall also den Wert 0 erreichen. Ich habe diesen Umstand in den letzten Zeilen jener Schrift selbst angemerkt, ebenso zugleich, dass er sich allerdings beheben lässt, aber gerade weil dies im \textls[120]{Geist der Strenge der Alten}, nicht ohne einige Umständlichkeit geschehen kann, habe ich später dieses Verfahren nicht selbst ausgeführt[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Bis hierher ist der Brief schon in Werke X, 1, S. 108 abgedruckt.]}\endgroup]. Sehr nett ist, was Sie in Ihrem Brief über den Bruch der \textsc{Bernoulli}schen Zahlen anführen; nehmen Sie diesen Artikel doch ja (versteht sich, mit gehöriger Begründung) auf.

Ihrem Rat gemäß habe ich \textsc{Robinson} aufgetragen, das Inklinatorium an H[er]r[n] \textsc{Repsold} zu adressieren, und ich bitte Sie also, diesen in meinem Namen um freundliche Besorgung des Weiteren zu bitten.

Das Überlegen der zweckmäßigsten Art, die Inklinationsbeobachtungen zu nutzen, hat mich zu einigen Wünschen veranlasst, die vermutlich an dem \textsc{Robinson}schen \textls[120]{nicht} erfüllt sein werden; es wäre mir aber lieb, wenn H[er]r \textsc{Repsold} sie an dem seinigen berücksichtigte, falls es noch Zeit ist.

Erstens wünsche ich, dass die Teilungszahlen von 0 bis \(360^0\) fortlaufen und \textls[120]{nicht} zweimal, vorwärts und rückwärts, von 0 bis \(90^0\), wie vermutlich
\clearpage\SourceLeaf{293}\HistoricalHead{284}{L}{VARIA.}
\noindent sonst bei allen Inklinatorien üblich ist. Jenes dient zu größerer Bequemlichkeit, wenn man sich nicht damit begnügt, immer nur aus korrespondierenden Zahlen das Mittel zu nehmen (wie man es allgemein getan hat)\SourceUncertain{,}{.} sondern wenn man im Geist der neueren Beobachtungskunst verlangt, dass \textls[120]{alle} Zahlen \textls[120]{einzeln} berücksichtigt werden und ihnen ihr Recht widerfährt, und dann ist es natürlich bequem, wenn die einzelnen Quadranten sich von selbst unterscheiden, ohne dass man es nötig hat, dies durch Umwege zu tun.

Zweitens, ganz aus demselben Grund, wünsche ich\SourceUncertain{,}{.} dass an jeder Nadel sowohl die eine Spitze von der anderen als auch der eine Zapfen von dem anderen unterschieden werden u[nd] danach also das Protokoll in dieser Beziehung ohne Zweideutigkeit geführt werden kann. Natürlich ist es nicht nötig, diese Unterscheidung an den Spitzen und Zapfen selbst zu haben\SourceUncertain{,}{.} sondern z. B. irgendein kenntliches Merkmal auf \textls[120]{einer Seitenfläche} der Nadel reicht aus, also z. B. ein feines Pünktchen, wodurch zugleich die eine Spitze von der anderen und der eine Zapfen von dem anderen unterschieden wird.

\begin{center}
\begin{tikzpicture}[line width=.8pt]
\draw (0,0) .. controls (1,.32) and (2.1,.32) .. (3.1,.02) -- (2.95,-.04) .. controls (2,-.32) and (1,-.32) .. (0,0);
\draw (1.55,0) circle (.045);
\node[align=center,font=\scriptsize] at (1.55,-.75) {(oder ein sehr\\schwacher Feilstrich)};
\end{tikzpicture}
\end{center}

Bietet zufällig eine Nadel schon irgendein solches Merkmal, z. B. ein bläuliches Fleckchen, das sich nicht zugleich symmetrisch auf den drei übrigen Halbflächen befindet, so ist natürlich alles Weitere unnötig. Aber \textls[120]{da sein muss} etwas. Ein Tinten- oder Farbpünktchen dürfte wohl nicht gut verwendet werden können, weil es sich beim Ummagnetisieren abreiben könnte.

Dass Ihre Reise nach Copenhagen zu Ihrer Zufriedenheit ausgefallen ist, hat mir große Freude gemacht.

\begin{flushright}Stets der Ihrige\hspace*{3em}\end{flushright}
\noindent\hspace*{\parindent}Göttingen 20. Junius 1840.\hfill C. F. \textsc{Gauss}.\hspace*{1em}

\medskip
Sollte übrigens H[er]r \textsc{Repsold} die Zahlen bereits auf eine andere Art graviert haben, so ist auch nicht so viel daran gelegen, und dann mag es bleiben, wie es einmal ist.

Von H[er]r[n] \textsc{Merz} habe ich einen Kometensucher erhalten und zugleich eine 15-malige Vergrößerung, die gar nicht zu gebrauchen ist. Sie muss auf einer falschen Berechnung beruhen, denn \SourceUncertain{sie}{s ie (faint)} gibt gar kein Bild. Nehme ich auch das Kollektivglas heraus (was doch wohl eigentlich nicht die beabsichtigte Art sein kann\SourceUncertain{,}{.} mit der Vergrößerung zu \SourceUncertain{wechseln}{w.chseln (broken)}), so fehlt auch
\clearpage\SourceLeaf{294}\HistoricalHead{285}{R}{SCHUMACHER AN GAUSS.}
\noindent bei völligem Einschieben der Okularröhre noch \textls[120]{sehr viel} daran, dass auch nur ein ganz weitsichtiges Auge deutlich sehen könnte, noch viel mehr also für ein kurzsichtiges. Es ist unbegreiflich, wie H[er]r \textsc{Merz} so etwas absenden kann. Auch bei der schwachen Vergrößerung ist für ein kurzsichtiges Auge die Einschiebbarkeit bei Tag \textls[120]{kaum} ausreichend und noch weniger bei Nacht, wo ich bedeutend kurzsichtiger bin als bei Tag. \textls[120]{Diesem} Fehler, den ich übrigens auch früher bei \textsc{Fraunhofer}schen \SourceUncertain{K[ometen-Suchern}{K[ometen-]Suchern} wohl angetroffen habe, wird sich indessen leicht abhelfen lassen, wenn ein wenig von der Hülse, in der sich die Okularröhre schiebt, abgenommen wird.

\bigskip\Needspace{13\baselineskip}
\begin{center}[22\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Die Briefstellen bzw. Briefe 22. bis 32. beziehen sich auf eine Polemik zwischen W. \textsc{Weber} und J. \textsc{Lamont}. Sie sind, wie so vieles mehr Persönliche, in dem gedruckten Briefwechsel weggelassen. Vgl. auch die Anmerkung hinter der Nr. 32.]}\endgroup.]\end{center}
\begin{center}\textsc{Schumacher} an \textsc{Gauss}.\quad Altona, 26. September 1842.\end{center}
\indent Zu Nr. 789, {\small \SourceUncertain{[}{(}Briefwechsel Band IV, S. 90, vor der Unterschrift ist einzufügen}

\SourceUncertain{\{}{]}Ich habe Ihnen noch über einen anderen Punkt ganz im Vertrauen zu schreiben. \textsc{Weber} und ich fanden es während seiner Anwesenheit hier angemessen, dass \textsc{Lamonts} Anmaßungen und falsche Behauptungen etwas näher beleuchtet würden. Demzufolge schrieb \textsc{Weber} einen Aufsatz für die A[stronomischen] N[achrichten]. Dieser Aufsatz kommt mir nun, je länger ich ihn betrachte, nicht klar und bestimmt genug, ich möchte fast sagen, etwas schwach vor, sodass ich ihn auf meine eigene Autorität allein nicht abzudrucken wage. Unglücklicherweise bin ich mit dem Magnetischen zu wenig vertraut, um ihn ganz umarbeiten zu können, was schon an einigen Stellen mit \textsc{Webers} Einwilligung geschehen ist und wodurch er vielleicht, was den Stil betrifft, etwas gewinnen könnte. Erlauben Sie, dass ich ihn Ihnen zur Durchsicht sende, und wollen Sie mir dann sagen, ob ich ihn so drucken kann? Unser vortrefflicher Freund darf von meiner Bitte, die eigentlich nur sein Bestes zum Grund hat, nichts wissen. Es muss ihm selbst im Grunde angenehm sein, wenn ein Aufsatz, über dessen einzelne Stellen er schikaniert\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{Ich meine das Schikanieren nur insoweit, als man vielleicht, weil \textsc{Weber} nicht bestimmt genug gesprochen hat, seinen Worten einen anderen Sinn, als den er ihnen gibt, beilegen könnte. Dass das, was er sagen \textls[120]{will}, richtig sei, bezweifle ich nicht.}\endgroup{} werden könnte, nicht gedruckt
\clearpage\SourceLeaf{295}\HistoricalHead{286}{L}{VARIA.}
\noindent wird, und ebenso ist nichts wünschenswerter, als dass er gedruckt werde, wenn gegen den Aufsatz nichts einzuwenden ist, aber dennoch könnte er vielleicht meine Besorgnisse übelnehmen.\}

\bigskip\Needspace{13\baselineskip}
\begin{center}[23.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 12. Oktober 1842.\end{center}
\indent Nr. 790a.

Ich habe Ihnen, mein teuerster Freund, noch meinen besten Dank abzustatten für die gefälligen Mitteilungen über W[\textsc{eber}]. Ich habe übrigens über die Angelegenheit nichts weiter gehört, und es wird also vermutlich wohl alles nur auf einem Missverständnis beruhen. Dagegen hat H[er]r \textsc{Littrow} mich mit einem Brief beehrt, worin er sehr weitläufig seine Klagen über \textsc{Kreill} und \textsc{Ettingshausen} ausschüttet, ohne mir den Zweck, warum er \textls[120]{mir} diese Mitteilungen macht, klarzustellen. Er nimmt darin auch Bezug auf die vor mehr als einem Jahr erfolgte Ernennung des H[errn] \textsc{Kreill} zum Korrespondenten der hiesigen Sozietät, die in der Tat mit jener Angelegenheit in gar keiner Verbindung steht, da ich \textls[120]{erst} durch Sie im August d. J. etwas von \textsc{Kreills} u[nd] \textsc{Littrows} Bewerbung um die Stelle an der Wiener Sternwarte etwas erfahren habe. Jene Ernennung war weiter nichts als eine Anerkennung des von K[\textsc{reill}] bewiesenen rühmlichen \textls[120]{Eifers} für magnetische Beobachtungen.

Was Sie mir von W[\textsc{eber}]s Aufsatz schreiben, setzt mich einigermaßen in Verlegenheit. Aus einem dreifachen Grund kann ich mir die Zusendung desselben hierher wenigstens jetzt nicht wünschen.

1) weil etwas Verletzendes für W[\textsc{eber}] darin liegt nach meinem Gefühl, das dadurch nicht beruhigt wird, dass W[\textsc{eber}] ja nichts davon wisse.

2) weil es durchaus gegen meine Grundsätze ist, mich auf irgendeine Polemik einzulassen, die mehr oder weniger meine eigenen Arbeiten berührt; ich muss also auch eine solche Mitwisserschaft vermeiden, die mich in die Lage versetzen könnte, selbst Abänderungen aus meiner eigenen Feder mit beimischen zu müssen, die mich also zu einem Teilnehmer machen würden.

3) weil es mir gegenwärtig durchaus an der Zeit fehlt, die für eine solche
\clearpage\SourceLeaf{296}\HistoricalHead{287}{R}{GAUSS AN SCHUMACHER.}
\noindent eventuelle Umarbeitung nötig sein würde, ja auch nur an der\SourceUncertain{,}{.} um die \textsc{Lamont}schen Sachen vollständig lesen zu können.

Ich dächte übrigens, dass der Abdruck wohl jedenfalls keine besondere Eile hat und dass, wenn Sie den Aufsatz nicht ganz zurücklegen, doch wenigstens eben nichts daran liegt, ob er ein paar Monate früher oder später gedruckt wird.

Für alles, was Sie zur Beschleunigung der Ablieferung des Prismenkreises tun, werde ich Ihnen sehr dankbar sein.

Unter herzlichen Wünschen für Ihr Wohlbefinden

\smallskip
\noindent\hfill stets\hspace*{9em}\par
\noindent\hspace*{\parindent}Göttingen 12. Oktober 1842.\hfill Der Ihrige\hspace*{5em}\par
\noindent\hfill C. F. \textsc{Gauss}.\hspace*{1em}\par

\bigskip\Needspace{13\baselineskip}
\begin{center}[24.]\end{center}
\begin{center}\textsc{Schumacher} an \textsc{Gauss}.\quad Altona, 4. Dezember 1842.\end{center}
\noindent\hspace*{2\parindent}Zu Nr. 798, {\small [Briefwechsel, Band IV, S. 101, vor der Unterschrift ist einzufügen\SourceUncertain{:}{}]}

\{Ich habe in dieser Zeit \textsc{Webers} Aufsatz noch einmal durchgelesen, und es scheint mir, dass bei genauerer Durchsicht meine früheren Bedenken mehr und mehr verschwinden. Dies würde beweisen, dass der Aufsatz für einen Laien nicht gleich die Deutlichkeit hat, die man bei fortgesetzter Überlegung wirklich darin findet. Da nun der Aufsatz eigentlich nicht für Laien geschrieben ist, so sehe ich nicht, dass etwas seiner Publikation entgegenstünde, und gedenke ihn, wenn Sie nichts dagegen haben, drucken zu lassen. Am besten wäre es immer, dass Sie ihn vorher sähen, aber da Sie dies nicht wünschen und es mir jetzt nicht absolut notwendig scheint, kann er, meine ich, auch so gedruckt werden. Indessen soll er liegen bleiben, bis ich \textls[120]{Ihre} Meinung weiß.\}

\bigskip\Needspace{13\baselineskip}
\begin{center}[25.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 11. Dezember 1842.\end{center}
\noindent\hspace*{2\parindent}Zu Nr. 800, {\small [Briefwechsel, Band IV, S. 103, Zeile 3 ff. ist einzufügen:]}

1) Ob Sie \textsc{Webers} Aufsatz gegen \textsc{Lamont} abdrucken oder nicht abdrucken lassen wollen, muss ich ganz Ihrem eigenen Ermessen überlassen. \textsc{Weber}
\clearpage\SourceLeaf{297}\HistoricalHead{288}{L}{VARIA.}
\noindent selbst hat diesen Aufsatz mir gegenüber nie erwähnt, es scheint aber, dass er mit \textsc{Goldschmidt} davon gesprochen hat, und aus einigen Äußerungen des Letzteren schließe ich, dass \textsc{Weber} selbst glaubt, damit eine \textls[120]{scharfe} Zurechtweisung des p. \textsc{Lamont} gegeben zu haben, womit eine frühere Äußerung von Ihnen im Widerspruch zu stehen \textls[120]{scheint}; ich sage scheint, denn \textsc{Weber} ist eine so milde Natur, dass er selbst wohl schon glauben kann, mit Schärfe gerichtet zu haben, da wo andere nur unverdiente Schonung erkennen[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Die folgenden, im gedruckten Briefwechsel mit 1) 2) bezeichneten Absätze tragen in der Handschrift die Bezeichnungen 2) 3).]}\endgroup].

\bigskip\Needspace{13\baselineskip}
\begin{center}[26.]\end{center}
\begin{center}\textsc{Schumacher} an \textsc{Gauss}.\quad Altona, 14. Dezember 1842.\end{center}
\begin{center}Zu Nr. 801, {\small [Briefwechsel, Band IV, S. 105, vor der Unterschrift ist einzufügen:]}\end{center}
\{\textsc{Webers} Aufsatz soll, nachdem ich Ihre Ansicht darüber kenne, gedruckt werden. \textls[120]{Zu viel} hat er gewiss nicht gesagt.\}

\bigskip\Needspace{13\baselineskip}
\begin{center}[27.]\end{center}
\begin{center}\textsc{Schumacher} an \textsc{Gauss}.\quad Altona, 28. Dezember 1842.\end{center}
\begin{center}Zu Nr. 803, {\small [Briefwechsel, Band IV, S. 108, nach der Anrede ist einzufügen:]}\end{center}
\{Ich sende Ihnen sogleich einen Abdruck des \textsc{Weber}schen Aufsatzes und bekenne Ihnen dabei, dass mir jetzt, da ich ihn \textls[120]{gedruckt} sehe, alles zu weich und zu unbestimmt vorkommt. Er macht fast den Eindruck, als ob W[\textsc{eber}] seiner Sache nicht sicher sei, und man muss W[\textsc{eber}] kennen, um zu wissen, dass das ein ganz falscher Eindruck ist. Woher es kommen mag, dass man oft dasselbe, wenn es gedruckt ist, anders liest als vorher, da es geschrieben war, weiß ich nicht.

Ich leide seit einer Woche an Unterleibsbeschwerden (die freilich auch auf mein jetziges Urteil über W[\textsc{ebers}] Aufsatz Einfluss haben können) . . .\}
\clearpage\SourceLeaf{298}\HistoricalHead{289}{R}{SCHUMACHER AN GAUSS.}\HistoricalFoot{XII.}{37}
\begin{center}[28.]\end{center}
\begin{center}\textsc{Schumacher} an \textsc{Gauss}.\quad Altona, 29. Dezember 1843.\end{center}
\hspace*{3em}Zu Nr. 804, {\small [Briefwechsel, Band IV, S. 109---110 ist einzufügen\SourceUncertain{:]}{]}}

\hspace*{1.5em}{\small [Am Anfang, Seite 109]} \{Mein teuerster Freund,

Ihr Brief vom 27. kam heute, nachdem ich gestern den mit \textsc{Webers} Aufsatz abgesandt hatte.

\hspace*{1.5em}{\small [Am Schluss, Seite 110 oben]}

Ich hatte \textsc{Weber} die Stelle aus \textsc{Herschels} Astronomie, auf die er sich bezieht, angegeben, aber es scheint mir, dass er sie nicht mit gehöriger Deutlichkeit benutzt hat. \textsc{Herschel} erzählt, dass er auf die Idee gekommen sei, die Schwerkraft, (statt Pendel zu gebrauchen\SourceUncertain{)}{) or no sign} an verschiedenen Stellen der Erde, durch die größere oder geringere Ausdehnung einer mit einem konstanten Gewicht belasteten Spiralfeder zu messen, dass er aber diese Idee wegen der Unvollkommenheiten der Federn und des Einflusses der Temperatur auf ihre Elastizität aufgegeben habe. Dasselbe sagen freilich die von \textsc{Weber} angeführten Worte \textsc{Herschels}, aber die Einleitung ist mir nicht natürlich und deutlich genug.\}

\bigskip\Needspace{13\baselineskip}
\begin{center}[29.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 23. Januar 1843.\end{center}
\hspace*{3em}Zu Nr. 805, {\small [Briefwechsel, Band IV, S. 111, 112, vor der Unterschrift ist einzufügen}

\textsc{Webers} Aufsatz habe ich doch schärfer gefunden, als ich nach Ihren Äußerungen erwartet hatte. Ich meine, es heißt \textls[120]{scharf}, wenn ich jemandem sage, er habe vergessen, das Blatt umzuwenden, wie einst \textsc{Zach} dem \textsc{Delambre} sagte (oder war es umgekehrt?), und ziemlich Ähnliches sagt doch \textsc{Weber} dem \textsc{Lamont}. Sobald durch eine solche Stelle der Tonschlüssel des Stücks angezeigt ist, findet man in dem Ganzen eine leicht verschleierte und darum desto wirksamere Ironie. Die von mir oben erwähnte Stelle ist jedenfalls schärfer als alles, was ich vor fast 30 Jahren in einer Rezension der C[onnaissance] des temps (G. G. A. 1815, S. 392[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Werke VI, S. 581 ff., siehe insbesondere S. 585, 586.]}\endgroup] über eine Hypothese von \textsc{Arago} gesagt
\clearpage\SourceLeaf{299}\HistoricalHead{290}{L}{VARIA.}
\noindent habe und was dieser jetzt noch \SourceUncertain{(Comptes rendus Nro.\ 21)}{[Comptes rendus Nro.\ 21]} als Strenge bezeichnet.

\bigskip\Needspace{13\baselineskip}
\begin{center}[30.]\end{center}
\begin{center}\textsc{Schumacher} an \textsc{Gauss}.\quad Altona, 8. Februar 1843.\end{center}
Zu Nr. 808, {\small [Briefwechsel, Band IV, S. 118. Der weggelassene Text des Briefes lautet:]}

\{Ich sende Ihnen, mein teuerster Freund, einen Brief von \textsc{Lamont}, den ich natürlich \textls[120]{nicht} abdrucken werde, und meine Antwort (die ich mir mit dem Brief zurückerbitte), um zu erfahren, ob Sie sie billigen.

Einmal habe ich bei \textsc{Lamonts} Brief gelächelt, nämlich da, wo er sagt, er wolle keine Terminbeob[achtungen] mehr machen. Er sieht voraus, dass man sie nicht beachten würde. Sie können, wenn Sie es passend finden, beide Aktenstücke \textsc{Weber} zeigen.\}

\bigskip\Needspace{13\baselineskip}
\begin{center}[31.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 13. Februar 1843.\end{center}
Zu Nr. 810. {\small [Briefwechsel, Band IV, S. 119, nach der Überschrift ist einzufügen:]}

Ich schicke Ihnen anbei den \textsc{Lamont}schen Aufsatz u[nd] Ihre Antwort zurück, die ich Ihrem Wunsch zufolge \textsc{Weber} mitgeteilt habe: Er billigt dieselbe vollkommen, u[nd] es versteht sich so wohl von selbst, dass ich in demselben Fall bin.

Aus \textsc{Lamonts} Erklärung, er wolle \textls[120]{fortan} keine Terminbeobachtungen mehr machen, habe ich erst erfahren oder geschlossen, dass er bisher welche gemacht habe. Hätte er solche früher hierhergeschickt, so hätte sich daraus durch Vergleich mit den Beob[achtungen] von anderen Orten schon erkennen lassen, ob seine Instrumente Vertrauen und wie viel verdienen oder nicht.

Sollte er Ihnen später neue, gegen \textsc{Webers} Aufsatz gerichtete Artikel schicken, die Sie nicht sofort als weiterer Beachtung unwert erkennen, so wird es wohl, um \textsc{Webers} Urteil und gegebenenfalls Replik einzufordern, das Kürzeste sein, wenn Sie es ihm direkt nach Leipzig schicken, wohin er nun in Kürze abreisen wird.
\clearpage\SourceLeaf{300}\HistoricalHead{291}{R}{SCHUMACHER AN GAUSS.}\HistoricalFoot{}{37*}
\begin{center}[32.]\end{center}
\begin{center}\textsc{Schumacher} an \textsc{Gauss}.\quad Altona, 15. Mai 1843.\end{center}

Zu Nr. 834, {\small \SourceUncertain{[}{(}Briefwechsel, Band IV, S. 150, vor der Unterschrift ist einzufügen:}

\{Ich weiß nicht, ob ich Ihnen gemeldet habe, dass dieser Herr mich unmittelbar auf meine Antwort an \textsc{Lamont} mit einem ziemlich unartigen Brief beehrt hat, in dem er mir Parteilichkeit vorwirft und erklärt, nichts an seiner Entgegnung gegen \textsc{Weber} ändern zu wollen. Ich habe, ohne ein Wort zu antworten, alles zu den Akten gelegt und werde nun wohl bald in irgendeinem Journal mit \textls[120]{etwas} Kot beworfen werden. Ich sage \textls[120]{etwas}, denn \textsc{Weber} wird wohl das meiste abbekommen. Man hat ein dänisches Sprichwort: Wenn es auf den Priester regnet, so tröpfelt es auf den Küster (Naar det regner paa Prästen, saa dropper det paa Degnen), das aber nur gebraucht wird, wenn es Geld regnet, und das ich also eigentlich gegen den Geist der Sprache auf den etwaigen Kotregen \textsc{Lamonts} anwende.\}

\bigskip\bigskip
\begin{OtherRights}{Clemens Schaefer}\relax% 7 lines by Clemens Schaefer are left out of this deposit (their rights are not ours)
\end{OtherRights}
\clearpage\SourceLeaf{301}\HistoricalHead{292}{L}{VARIA.}
\begin{OtherRights}{Clemens Schaefer}\relax% 2 lines by Clemens Schaefer are left out of this deposit (their rights are not ours)
\end{OtherRights}

\bigskip\Needspace{13\baselineskip}
\begin{center}[33.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, den 1. April 1843.\end{center}
\noindent\hspace*{\parindent}\textbf{Nr. 822\,a.}

Die in meinem letzten Brief an Sie, mein teuerster Freund, vorkommende Abschätzung der Genauigkeit von Elementen, soweit sie von größeren oder kleineren Zwischenzeiten abhängt, bedarf einer kleinen Berichtigung, die freilich im vorliegenden Fall ganz unbedeutenden Einfluss hat. Zwei Systeme von Elementen, aus gleich zuverlässigen Beobachtungen, das eine mit \(\alpha\) und \(\beta\) Tagen Zwischenzeit, das andere mit den Zwischenzeiten \(\alpha'\) und \(\beta'\) Tage, haben, wenn die Zwischenzeiten überhaupt nur kurz sind, eine Genauigkeit, die man den Größen
\[
\frac{\alpha\beta(\alpha+\beta)}{\sqrt{\alpha\alpha+\alpha\beta+\beta\beta}}\quad\text{und}\quad\frac{\alpha'\beta'(\alpha'+\beta')}{\sqrt{\alpha'\alpha'+\alpha'\beta'+\beta'\beta'}}
\]
\noindent proportional setzen kann, also im vorliegenden Fall von 1\,;\,1 und 5\,;\,3 Tagen den Größen \(\dfrac{2}{\sqrt{3}}\) und \(\dfrac{120}{7}\), oder sie verhalten sich wie \(1:15\sqrt{\dfrac{48}{49}}\). Hätten also die von mir gebrauchten Schätzungen gerade \(\dfrac{1}{15\sqrt{\dfrac{48}{49}}}\) so viel Genauigkeit wie die von \textsc{Galle} angewandten, so würde die Zuverlässigkeit der Resultate gleich sein. Was man sonst Gewicht nennt, ist bekanntlich dem Quadrat der Genauigkeit proportional. Wenn also auch die \textsc{Galle}schen Beobachtungen \textls[120]{viel} mehr als 15-mal so viel Genauigkeit haben mögen wie die von mir gebrauchten Schätzungen, so scheint doch durch einen solchen Überschlag ein Zweifel an der Zuverlässigkeit der \textsc{Galle}schen Elemente naheliegend zu werden; die ganze Frage ist freilich insofern eine sehr müßige,
\clearpage\SourceLeaf{302}\HistoricalHead{293}{R}{GAUSS AN SCHUMACHER.}
\noindent als sehr bald hinlänglich zuverlässige Bestimmungen vorliegen werden, vermutlich von Herrn \textsc{Galle} selbst schon gemacht sind.

Bei den von Ihnen mitgeteilten \textsc{Galle}schen Elementen vermisse ich noch die Angabe, in welcher Ortszeit der Durchgang durch die Sonnennähe angesetzt ist. Bei denjenigen Rechnungen, die ich damit angestellt habe, habe ich angenommen, dass Berliner Zeit gemeint ist.

\begin{center}\small [Der hier folgende Teil des Briefes ist Werke VI, S. 191---193 und VII, S. 371---373 abgedruckt.]\end{center}

Ich habe geglaubt, dass diese Mitteilung Ihnen, mein teuerster Freund, lieb sein werde, und habe nichts dagegen, wenn Sie dieselbe in die A[stronomischen] N[achrichten] aufnehmen wollen (nicht aber das, was ich über die etwaige Unzuverlässigkeit der \textsc{Galle}schen Elemente gesagt habe, weil diese Diskussion, wie schon bemerkt, jetzt nur eine müßige wäre). Ich behalte mir vor, Ihnen ein andermal eine kleine Abkürzung mitzuteilen, die ich bei der \textls[120]{ersten} Berechnung einer Kometenbahn mit Vorteil gebrauche. Dazu gehört eine kleine Hilfstafel [\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vgl. Werke VII, S. 331 und die \textit{Bemerkungen}, ebenda S. 374.]}\endgroup], die ich für meinen privaten Gebrauch vor langer Zeit berechnet habe, und zwar auf sieben Dezimalstellen, obwohl sie für jenen Zweck nur auf 5 nötig ist. Da aber in der Tafel, \textls[120]{wie ich Sie habe}, die 7\,te Zif[f]er um mehr als eine halbe Einheit schwankend sein kann und ich auch in Kleinigkeiten gern eine Vollendung erreiche, werde ich sie in sonst müßigen Stunden erst so neu berechnen, dass überall die letzte Zif[f]er, d.~i. die 7\,te, wirklich auf eine halbe Einheit zuverlässig wird, und sie Ihnen demnächst mitteilen.

\begin{flushright}Stets der Ihrige\hspace*{4em}\end{flushright}
\noindent\hspace*{\parindent}Göttingen, 1. April 1843.\hfill C. F. \textsc{Gauss}.\hspace*{1em}

\medskip
N. S. Sollte \textsc{Galles} Sonnennähe-Abstand wirklich wenigstens der Wahrheit nahekommen, so möchte man glauben, dass durch die große Hitze in der Sonnennähe der größte Teil des Kerns in den Schweif hinein verflüchtigt ist, und daraus die Winzigkeit des Kopfes erklären, der auf einem Raum von einer Anzahl von Quadratminuten schwerlich so viel Licht hat wie ein Stern 8\,ter Größe. Wäre dies aber der Fall, so würde ich mich gerade nicht sehr wundern, wenn sich die Bewegung des Kopfes gar nicht mit den \textsc{Kepler}schen Gesetzen vereinigen ließe. In dieser Beziehung könnte also der
\clearpage\SourceLeaf{303}\HistoricalHead{294}{L}{VARIA.}
\noindent Komet vielleicht besonders interessant werden; hoffentlich werden wir wenigstens aus der südlichen Hemisphäre, vom Kap, von der Insel Helena oder aus Brasilien oder Neuseeland u[nd] Vandiemensland eine lange Reihe von Beobachtungen erhalten.

\bigskip\Needspace{13\baselineskip}
\begin{center}[34.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 2. Januar 1844[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Dieser Brief ist abgedruckt in den Astronom. Nachrichten, Bd. 21, 1844, Nr. 494, Spalte 221---222.]}\endgroup].\end{center}
\noindent\hspace*{4em}Nr. 265\,a.

\noindent\hspace*{2em}{\small[Der Anfang dieses Briefes ist abgedruckt in Werke XI, 1, S. 279.]}

Da die von H[er]rn \textsc{Petersen} unternommenen Versuche, die Bewegung mit einer parabolischen Bahn zu vereinigen, kein genügendes Resultat ergeben hatten, veranlasste ich Herrn Dr. \textsc{Goldschmidt}, eine von \SourceUncertain{[}{}jeder] Hypothese unabhängige Bahn zu berechnen. Er hat die Beobachtungen vom 24. November, 1. Dez[ember], 9. Dez[ember] zugrunde gelegt und folgende \textls[120]{elliptische} Elemente erhalten

\medskip
\noindent Epoche der m[ittleren] Länge 1843 Dezember 2,11876 m[ittlere] Berliner Zeit\\
\hspace*{\fill}\(58^0\,31'\,39''\) (scheinb. Äquin.)\hspace*{3.2em}
\begin{center}
\begin{tabular}{@{}l@{\qquad}r@{}}
mittlere tägliche Bewegung & \(535''7079\)\\
Perihel & \(52^0\,32'\,55''\)\\
Exzentrizitätswinkel & \(31^0\,29'\,39''\)\\
log der halben großen Achse & 0,5473857\\
Knoten & \(208^0\,21'\,20''\)\\
Neigung & \(10^0\,58'\,58''\)\\
\multicolumn{2}{@{}l@{}}{\hspace*{3em}Bewegung rechtläufig.}
\end{tabular}
\end{center}

Wenn diese auf eine so kurze Zwischenzeit von 15 Tagen gegründeten Elemente schon als eine Annäherung gelten dürfen, so kommt die Bahn dieses Kometen der kreisförmigen viel näher als die irgendeines anderen bekannten, und mit sehr lichtstarken Fernrohren wird man ihn vielleicht in allen oder den meisten Oppositionen beobachten können. Die Vergleichung der Elemente mit den bisherigen Beobachtungen steht nach H[er]rn Dr. \textsc{Goldschmidts} Rechnung so
\clearpage\SourceLeaf{304}\HistoricalHead{295}{R}{GAUSS AN SCHUMACHER.}
\begin{center}Abweichung der Rechnung\\
\(+\) wenn die Rechnung zu groß angibt.\end{center}
\begin{center}
\begin{tabular}{r@{\ }l@{\ }r@{\qquad}r@{\ }r@{\qquad}r@{\ }r@{\qquad}c@{\quad}l}
 & & & \multicolumn{2}{c}{AR} & \multicolumn{2}{c}{Dekl.} & \multicolumn{2}{l}{Beobachtungsort}\\[2pt]
1843 & Nov. & 24 & \(-\) & \(0\overset{\prime\prime}{.}4\) & \(-\) & \(4\overset{\prime\prime}{.}4\) & Paris & \\
 & & 26 & \(-\) & \(21.4\) & \SourceUncertain{\(+\)}{\(+\) or \(-\)} & \(6.8\) & --- & \\
 & & 27 & \(-\) & \(13.6\) & \(+\) & \(7.3\) & --- & \\
 & & 28 & \(-\) & \(12.4\) & \(-\) & \(11.8\) & & \\
 & & 29 & \(+\) & \(3.7\) & \(+\) & \(1.1\) & & \\
 & Dez. & 1 & \(+\) & \(3.6\) & \(+\) & \(5.6\) & Altona & \\
 & & 2 & \(+\) & \(0.3\) & \(-\) & \(5.5\) & Paris & \\
 & & 4 & \(+\) & \(5.4\) & \SourceUncertain{\(-\)}{\(-\) or \(+\)} & \(0.2\) & Altona & \\
 & & 9 & \(-\) & \(9.6\) & \(-\) & \(4.9\) & --- & \\
 & & --- & \(-\) & \(5.1\) & \(-\) & \(10.2\) & --- & (Merid. Beob.)\\
 & & 10 & \(-\) & \(13.5\) & \(-\) & \(20.1\) & --- & \\
 & & --- & \(-\) & \(9.3\) & & \(24.8\) & & (M. B.)\\
 & & 11 & \(-\) & \(33.3\) & \(-\) & \(30.9\) & Paris & \\
 & & --- & \(-\) & \(14.0\) & \(-\) & \(24.7\) & Altona & \\
 & & --- & \(-\) & \(14.4\) & \(-\) & \(22.4\) & --- & (M. B)\\
 & & 12 & \(-\) & \(25.8\) & \(-\) & \(38.4\) & Paris & \\
 & & 13 & \(-\) & \(7.3\) & \(-\) & \(27.0\) & Altona & \\
 & & --- & \(-\) & \(23.1\) & \(-\) & \(22.8\) & Göttingen. & \\
\end{tabular}
\end{center}
Seit dem 13. Dezember ist es bis heute hier beständig trübe gewesen.
\begin{flushright}Stets der Ihrige\hspace*{3em}\\
C. F. G.\end{flushright}
Jetzt eben, \(5^{\mathrm{h}}\) N[ach] M[ittag], schneit es.

\bigskip\Needspace{13\baselineskip}
\begin{center}[35.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 1. Juni 1844.\end{center}
\indent Nr. 906a.

Beiliegend übersende ich Ihnen, mein teuerster Freund, die hiesigen Beobachtungen der gestrigen Mondfinsternis[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Diese Beobachtungen sind in Werke VI, S. 466 abgedruckt.]}\endgroup], die durch einen ununterbrochen
\clearpage\SourceLeaf{305}\HistoricalHead{296}{L}{VARIA.}
\noindent heiteren Himmel begünstigt wurden. Ich beobachtete mit dem 6-füßigen \textsc{Merz}, Dr. \textsc{Goldschmidt} mit [dem] 10-f[üßigen] \textsc{Herschel}.

Die sehr knappe Zeit erlaubt mir heute nichts weiter hinzuzufügen, als dass durch ein Versehen bei den Austritten Aristarch vor Keppler geschrieben ist, welchen Fehler gegen die chronologische Ordnung Sie, wenn Sie es der Mühe wert halten, beim Abdruck freundlicherweise verbessern wollen[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Ist auch in Werke VI, S. 466 verbessert.]}\endgroup\ .

\noindent\hfill Stets der Ihrige\hspace*{8em}\par
\noindent\hspace*{\parindent}Göttingen, 1. Junius 1844.\hfill C. F. \textsc{Gauss}.

\bigskip
\begin{center}[36.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen\SourceUncertain{,}{.} 28. Juli \SourceUncertain{1844}{1814}[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Abgedruckt in Astronomische Nachrichten, Bd. 22, 1844, Nr. 512, Spalte 115, 116; in Werke VI, S. 467 nur erwähnt.]}\endgroup].\end{center}
\noindent\hspace*{4em}Nr. 915a.

Da die mir bisher bekannt gewordenen Elemente des jetzt sichtbaren Kometen alle nur auf \textls[120]{sehr} kurze Zwischenzeiten gegründet sind\SourceUncertain{,}{.} so habe ich Herrn Doktor \textsc{Goldschmidt} aufgefordert, seinerseits ebenfalls die Berechnung der parabolischen Elemente auszuführen; er hat dazu die Pariser Beobachtungen vom 7., die Hamburger vom 16. und die meine vom 23. Julius zugrunde gelegt und folgende Elemente gefunden

\begin{center}
\begin{tabular}{@{}l@{\qquad}r@{\ \ }r@{\ \ }r@{\ \ }l@{}}
Durchgang durch die Sonnennähe & \multicolumn{4}{l}{1844, Okt. 17,3537 m. Berliner Zeit}\\
Aufsteigender Knoten & \(31^0\) & \(45'\) & \(13''\) & \\
Neigung der Bahn & 48 & 38 & 23 & \\
Länge der Sonnennähe & 180 & 17 & 50 & \\
Logarithmus des Abstandes in der & & & & \\
\hspace*{5em}Sonnennähe & \multicolumn{3}{r}{9,9309242} & \\
Bewegung & \multicolumn{4}{l}{rückläufig.}\\
\end{tabular}
\end{center}

Diese Elemente, die die erste und die letzte Beobachtung genau darstellen, weichen von der Berliner Beobachtung vom 11., von der Hamburger vom 16. und der Hamburger vom 17. ab, in Rektaszension um \(+7''\), \(+24''\), \(+15''\), in der Deklination um \(-6''\), \(-1''\), \(+1''\).

Eine kleine, nach diesen Elementen berechnete, hier beiliegende Ephe-
\clearpage\SourceLeaf{306}\HistoricalHead{297}{R}{GAUSS AN SCHUMACHER.}\HistoricalFoot{XII.}{38}
\noindent meride wird, obwohl zur Auffindung unnötig, doch zu einiger Erleichterung der Vorbereitungen für die jeweiligen Beobachtungen dienen können. Die Lichtstärke nimmt fortwährend zu und beträgt am 1. September \(=1{,}72\), wenn sie für den Tag der Entdeckung \(=1\) gesetzt wird.

\begin{flushright}Stets der Ihrige\hspace*{4em}\\ C. F. \textsc{Gauss}.\end{flushright}
\noindent\hspace*{\parindent}eilig.

\bigskip\Needspace{13\baselineskip}
\begin{center}37.\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 8. August 1844.\end{center}
\noindent\hspace*{\parindent}Nr. 915 b.\par
\noindent{\small [Der Anfang dieses Briefes ist abgedruckt in Werke VI, S. 467.}\par
\indent Von ihnen, mein teuerster Freund, habe ich seit Ihrem Brief vom 21. Julius keine Nachricht, auch sonst ist nichts über den Kometen zu meiner Kenntnis gelangt.

Von den A[stronomischen] N[achrichten] ist mir in diesen Tagen Nro. 510 zugegangen, aber Nro. 509 habe ich noch nicht erhalten.

\begin{flushright}Stets der Ihrige\hspace*{4em}\end{flushright}
\noindent\hspace*{\parindent}Göttingen, 8. August 1844.\hfill C. F. \textsc{Gauss}.

\bigskip\Needspace{13\baselineskip}
\begin{center}38.\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 10. August 1844.\end{center}
\noindent\hspace*{\parindent}Nr. 915c.\par
\noindent{\small [Der Text dieses Briefes ist abgedruckt in Werke VI, S. 467.]}\par
\begin{flushright}Stets der Ihrige\hspace*{4em}\end{flushright}
\noindent\hspace*{\parindent}Göttingen, 10. August 1844.\hfill C. F. \textsc{Gauss}.

\medskip
Ich bin mir nicht ganz sicher, ob ich in meinem letzten Brief das \textls[120]{Zeichen} der Differenz von \textsc{Goldschmidts} Elementen für August 7 richtig angegeben habe. Die Rechnung ergab, ebenso wie gestern, die AR größer, die Deklination kleiner als die Beobachtung.
\clearpage\SourceLeaf{307}\HistoricalHead{298}{L}{VARIA.}
\begin{center}[39.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 18. August 1844.\end{center}

Nr. 918a.

In der Hoffnung, dass Sie, mein teuerster Freund, jetzt vollkommen wiederhergestellt sind, schicke ich Ihnen

{\small[Der weitere Text dieses Briefes ist abgedruckt in Werke VI, S. 467—468.]\par}

\hfill Stets der Ihrige\hspace*{3em}\par
Göttingen, 18. August 1844.\hfill C. F. \textsc{Gauss}.\par

A[stronomische] N[achrichten] Nro. 509 habe ich jetzt erhalten, auch bereits 511. Spätere fremde Beobachtungen als die darin enthaltenen habe ich noch keine gesehen (\textls[120]{woran}\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{d. h. daran, ob ich fremde einige Wochen früher oder später zu sehen bekomme.}\endgroup\ mir übrigens auch nicht viel gelegen ist).

\bigskip
\begin{center}[40.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen\SourceUncertain{,}{.} 1. September 1844.\end{center}

Nr. 918b.

{\small[Abgesehen von der Unterschrift gedruckt in Werke VI, S. 468.]\par}

\bigskip
\begin{center}[41.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 3. September 184\SourceUncertain{4}{1}.\end{center}

Nr. 918c.

{\small[Unter Weglassung weniger Wörter abgedruckt in Werke VI, S. 468—469.]\par}

\bigskip
\begin{center}[42.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 6. September 1844.\end{center}

Nr. 919a.

{\small[Der Anfang dieses Briefes ist abgedruckt in Werke VI, S. 469.]\par}

In meinem letzten Brief habe ich erwähnt, dass die seit 50 Jahren gemachten Beobachtungen von P[\textsc{iazzi}] 13,194 und P[\textsc{iazzi}] 13,208[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{In dem Brief vom 3. September 1844, Werke VI, S. 468, 469, sind die in Rede stehenden beiden Sterne mit XIII, 194 und 208 bezeichnet; das bedeutet: Stern Nr. 194 bzw. Nr. 208 in 13\textsuperscript{h} Rektaszension.]}\endgroup] den Rekt-
\clearpage\SourceLeaf{308}\HistoricalHead{299}{R}{GAUSS AN SCHUMACHER.}\HistoricalFoot{}{38*}
\noindent aszensionsunterschied immer wachsend erscheinen lassen; erinnere ich mich aber recht, so habe ich hinzugesetzt, dass die jährliche Präzession des ersten um ein paar Hundertstel einer Sekunde größer ist als die des zweiten. Dies ist zwar ganz richtig\SourceUncertain{;}{:} es hätte aber wohl, um augenblickliche Missdeutung zu verhüten, gesagt werden sollen, ein paar Hundertstel einer \textls[120]{Bogensekunde}, da der Rektaszensionsunterschied der Sterne selbst\SourceUncertain{,}{.} wenn ich nicht irre\SourceUncertain{,}{.} in Zeitsekunden angesetzt war. Es ist aber auch möglich\SourceUncertain{,}{.} dass in meinem Brief schon ein paar Hundertstel einer \textls[120]{Bogen}sekunde gestanden hat[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Ist tatsächlich der Fall; siehe Werke VI, S. 469, Zeile 2.]}\endgroup]. --- Wahrscheinlich wird es nun mit den Kometenbeobachtungen demnächst vorbei sein.

\begin{flushright}Stets der Ihrige\hspace*{8em}\end{flushright}
\noindent\hspace*{\parindent}Göttingen, 6. September 1844.\hfill C. F. \textsc{Gauss}.\hspace*{1.5em}\par

\bigskip\Needspace{13\baselineskip}
\begin{center}[43.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 15. August 1847.\end{center}
\noindent\hspace*{\parindent}Nr. 1171 a.\par
Das Herrn \textsc{Meierstein} für Sie, mein teuerster Freund\SourceUncertain{.}{,} mitgegebene Paket werden Sie wohl schon erhalten haben oder ungefähr gleichzeitig mit diesem Brief erhalten. Ich erinnere mich nicht mit Gewissheit, ob ich Ihnen in dem jenem Paket beigefügten Brief[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Vom 13. August 1847, Briefwechsel Bd. V, S. 340---342.]}\endgroup] meine erste Neptunbeobachtung schon mitgeteilt habe, und will sie deshalb hier zusammen mit den beiden folgenden aufführen.

{\small [Die Beobachtungen sind abgedruckt in Werke VI, S. 472.]\par}

\textsc{Goldschmidt} ist von seiner Badereise noch nicht zurück, auch habe ich seit langer Zeit keine Nachricht von ihm.

\begin{flushright}Stets der Ihrige\hspace*{6em}\end{flushright}
\noindent\hspace*{\parindent}Göttingen, 1847 Aug. 15.\hfill \textsc{Gauss}.\hspace*{1.5em}
\clearpage\SourceLeaf{309}\HistoricalHead{300}{L}{VARIA.}
\bigskip\Needspace{13\baselineskip}
\begin{center}44.\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 20. Januar \SourceUncertain{1848}{1818}.\end{center}
\hspace*{\parindent}Nr. 1222a.

Mit vielem Dank schicke ich Ihnen, mein teuerster Freund, die Briefe von \textsc{Olde} u[nd] \textsc{Busch} zurück. Es wäre früher geschehen, wenn ich nicht gehofft hätte, eine neue Beobachtung der Flora beifügen zu können, welche Hoffnung durch die[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Die Handschrift hat »das«.]}\endgroup] um die Zeit jedes Mal schlechte Witterung vereitelt worden ist. Einige spätere Beob[achtungen] von \textsc{Rümcker} geben die Abweichung der \textsc{Goldschmidt}schen Elemente
\begin{center}\begin{tabular}{@{}l@{\quad}r@{\qquad}l@{\qquad\qquad}l@{}}
1848 Jan. & 6 & \(+24''\) & \(-3''5\)\\
 & 7 & \(+25.1\) & \(-1.7\)\\
 & 8 & \(+21.1\) & \(+2.3\)
\end{tabular}\end{center}

Wie ich dabei zugleich erfahre, sind in Bonn die Beob[achtungen] eingestellt worden, weil man den Planeten nicht hatte finden können; ich bedaure daher, dass die schon vor längerer Zeit an Sie eingesandte \textsc{Goldschmidt}sche Ephemeride (sowie seine Elemente) noch nicht gedruckt ist.

Auf den Ausgang der Querelen in Pulkowa bin ich neugierig. Dass in Bez[ug] auf Königsberg \textsc{Jacobi} gegen den von \textsc{En[c]ke} ausgegangenen Vorschlag ist, wundert mich nicht, da jener nach allem, was Sie mir früher mitgeteilt haben, \textsc{E[ncke]} gegenüber wenig freundlich gesinnt ist. \textsc{Galle} empfiehlt sich vielleicht auch durch ein gewandtes gesellschaftliches Benehmen, wenigstens ist mir so, als hätte ich gelesen, er werde immer zu den Soireen der Prinzessin von Preußen eingeladen, welche letztere bekanntlich auch die Stifterin der öffentlichen Wintervorlesungen in der Singakademie über diverse Themen ist.

Die hiermit zurückkommende Note des p. \textsc{de Gasparis} könnten Sie, glaube ich, auch dann ungedruckt lassen, wenn sie Ihnen bloß handschriftlich zugeschickt worden wäre.
\begin{flushright}Stets der Ihrige\hspace*{3em}\end{flushright}
\noindent\hspace*{\parindent}Göttingen, den 20. Januar 1848.\hfill C. F. \textsc{Gauss}.\hspace*{1em}
\clearpage\SourceLeaf{310}\HistoricalHead{301}{R}{GAUSS AN SCHUMACHER.}
\begin{center}[45.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 31. Oktober 1848[\begingroup\GaussNewcommand{\thefootnote}{*}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Mit einigen anderen Briefen, die sich \textsc{Schumacher} im Herbst 1848 von den bedeutendsten Astronomen hatte schreiben lassen, um den Fortbestand der durch die politischen Umwälzungen in ihrer Existenz bedrohten Altonaer Sternwarte sichern zu helfen, wurde auch dieser Brief von \textsc{Gauss} in einer sehr kleinen Anzahl von Exemplaren gedruckt und an geeignete Persönlichkeiten verschickt.]}\endgroup].\end{center}
\indent Nr. 1239a.\par
Ich danke Ihnen, mein verehrter Freund, für die gütige Übersendung des Zirkulars mit der Entdeckung des Kometen durch H[er]rn Dr. \textsc{Petersen}, dem seine oft bewährte Wachsamkeit zur Ehre gereicht. Prof. \textsc{Goldschmidt} hat zwei Nächte vergeblich danach Ausschau gehalten, da der Himmel in der betreffenden Gegend bedeckt blieb.

Es ist lange her, dass ich von Ihrem Befinden und Ergehen ohne Nachricht bin. Während des Kriegsgetümmels und solange bei Ihnen alles auf der Spitze stand, habe ich immer mit Unruhe an Sie denken müssen, wobei jedoch das ununterbrochene Forterscheinen Ihrer Astronomischen Nachrichten, ausgestattet mit so reichem Inhalt wie je in der friedlichsten Zeit, mich in guter Hoffnung erhielt. Jetzt, wo dort wieder ein geordneter Zustand eintritt, geleitet von Männern, die, wie mir von mehreren gut unterrichteten Personen berichtet wird, allgemeine Hochachtung genießen, gebe ich mich gern dem zuversichtlichen Vertrauen hin, dass auch Sie, Ihre Anstalt und Ihre für die ganze astronomische Welt so wichtige oder, wie ich füglich sagen kann, unentbehrliche Wirksamkeit sich der Früchte der geregelten Zustände und desselben Schutzes wie unter der dänischen Regierung erfreuen werden.

Mehrere dänische Monarchen haben, wenn man auch einige Jahrhunderte zurückgeht, durch ihr Verhalten gegenüber den astronomischen Bestrebungen Plätze in den Annalen dieser Wissenschaft erhalten, und man kann sich nicht enthalten, eine hervorstechende Parallele zu ziehen. König \textsc{Friedrich} 2 [1558—1588] förderte \textsc{Tychos} Arbeiten in so großartigem Stil, wie es niemals vorher oder nachher geschehen ist; sein Nachfolger \textsc{Christian} 4 [1588—1648], oder vielmehr sein Minister, dessen Namen \textsc{Lalande} an eine Schandsäule heftete, ließ es sich angelegen sein, jene Schöpfung zu zertrümmern. Der flüchtige Astronom fand zuerst gastliche Aufnahme und Unterstützung
\clearpage\SourceLeaf{311}\HistoricalHead{302}{L}{VARIA.}
\noindent seiner Arbeiten in Ihrem engeren Vaterland Holstein, und bald danach \SourceUncertain{(}{.}gerade jetzt genau vor einem Vierteljahrtausend) wurde er mit offenen Armen vom Haupt des Deutschen Reichs, Kaiser \textsc{Rudolf} 2 [1576---1611\SourceUncertain{]}{\textasciigrave} aufgenommen. Ein Kontrast, der lange, sehr lange den Dänen als ein Gegenstand der Beschämung und uns Deutschen als ein Gegenstand des Stolzes gedient hat; und wenn man auch wohl auf die allgemeine niedrige Kulturstufe des damaligen Zeitalters --- verglichen mit unserer jetzigen (wahren oder vermeintlichen) Höhe hingewiesen hat, so wird dadurch doch\SourceUncertain{.}{,} so viel an der dänischen Schuld weggenommen wird, eben unserem Triumph zugelegt. König \textsc{Friedrich} 6 [1808---1839] hat die Scharte auf eine edle Art ausgewetzt. Er gründete in Deutschland und durch einen deutschen Astronomen eine Anstalt, die \textls[120]{ohne Luxus}, aber auf solider Basis, wie ein Zentralpunkt und ein Bindemittel für alle astronomischen Arbeiten auf der ganzen Erde, seit etwa 30 Jahren eine so wohltätige Wirksamkeit ausgeübt hat, und der Nachfolger \textsc{Christian} 8 [1839---1848] hat die Pflege der Anstalt nicht geschmälert. Unmöglich kann jetzt eine rein deutsche Verwaltung eine solche Zierde des Landes sinken lassen, solange Sie noch ihr Träger sein können!

Dass \textsc{Ewald} hier wieder eingesetzt ist, werden Sie schon seit längerer Zeit aus öffentlichen Nachrichten wissen; über \textsc{Weber} hat wohl auch Ähnliches verlautet, noch \textls[120]{ehe} es eigentlich feststand: Jetzt ist aber seine Wiedereinsetzung \textls[120]{vollkommen} festgestellt, und Ostern 1849 wird er hier wieder eintreten.

\textsc{Bessels} Briefe an mich werde ich bis zu der Zeit, wo Sie sie nötig haben, zusammensuchen und behalte mir dann das Weitere vor.

Möchte ich doch bald recht erfreuliche Nachrichten über Ihr Befinden erhalten\hfill Ihr stets treu ergebenster\hspace*{4.5em}\par
\indent Göttingen 31. Oktober 1848.\hfill C. F. \textsc{Gauss}.\hspace*{1em}

\bigskip\Needspace{8\baselineskip}
\begin{center}[46.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 8. Mai 1850.\end{center}
\noindent\hspace*{3em}Nr. 1283\,a.
\begin{center}Mein teuerster Freund.\end{center}
In dem mir gütigst mitgeteilten Brief des Herrn Prof. \textsc{Peters}, den ich soeben erhalten habe und anbei zurückschicke\SourceUncertain{.}{,} äußert dieser, es sei ihm
\clearpage\SourceLeaf{312}\HistoricalHead{303}{R}{GAUSS AN SCHUMACHER.}
\noindent anfangs nicht klar gewesen, warum ich den Unterschied zwischen (1) dem Azimut des größten Kreises, der bei konformer Übertragung der Ellipse auf die Kugel zwei Punkte \(A\,B\) verbindet, und (2) dem des ersten Element[s] an \(A\) von der Übertragung der geodätischen Linie suche, da doch eigentlich anstatt (2) des letzteren die (3) Neigung der Ebene, die durch die Vertikallinie des Beobachtungsplatzes und den beobachteten Punkt geht, gegen die Meridianebene des Beobachtungsplatzes das Geltende sei, [und] erklärt sich dies am Ende so, dass er meint, ich habe die Ungleichheit von (2) und (3) ihrer Kleinheit wegen vernachlässigt.

Hierin ist Herr Prof. \textsc{Peters} ganz im Irrtum.

Ich habe bei meinen eigenen Dreiecken (Seitenanzahl \(=75\)) diesen Unterschied \textls[120]{nicht} vernachlässigt, sondern durchgehend aufs Sorgfältigste berechnet. Allerdings wäre es der Mühe nicht wert gewesen, denn die größte deswegen anzubringende Reduktion betrug bei der Seite (Hohehagen-Inselsberg) nur \(0''00750\). Wenn ich nicht irre, hat auch \textsc{Bessel} irgendwo in den A[stronomischen] N[achrichten] diesen Unterschied erwähnt und Formeln dafür gegeben; ich habe gerade keine Zeit, danach zu suchen, und weiß daher nicht, ob seine Formeln mit den meinigen übereinstimmen.

Es gibt aber außer dieser Reduktion noch eine andere, theoretisch ebenso notwendige, die, soviel ich mich erinnere, \textsc{Bessel} nicht erwähnt hat und die zwar auch nur sehr klein bleibt, aber doch [bei] meinen Dreiecken fast auf das 6\,fache jenes Maximums steigt. Die größten Werte in meinem System sind

\medskip
\begin{center}
\begin{tabular}{@{}llllll@{}}
Standpunkt & Hils & Zielpunkt & Lichtenberg & Reduktion & \(+0''01700\)\\
 & Hils & & Brocken & & \(-0,01815\)\\
 & Hohehagen & & Inselsberg & & \(-0,03690\)\\
 & Hohehagen & & Brocken & & \(+0,04230\)\\
\end{tabular}
\end{center}
\medskip

\textls[120]{Diese} Reduktion hängt von der \textls[120]{Höhe} des Zielpunkts über derjenigen Fläche[\begingroup\GaussNewcommand{\thefootnote}{*}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Am Rand steht: Niveauschicht.]}\endgroup] ab, auf die man sich alle Punkte projiziert denkt (an sich gleichgültig; ich nehme die Meeresfläche). Da nämlich die Vertikallinien zweier Punkte, z. B. Hils u[nd] Lichtenberg, nach unten verlängert nicht zusammenstoßen (was nur dann stattfindet, wenn beide Plätze entweder [in]
\clearpage\SourceLeaf{313}\HistoricalHead{304}{L}{VARIA.}
\noindent demselben Meridian oder in demselben Parallel liegen\SourceUncertain{.}{,} so erscheinen dem Auge in Hils die verschiedenen Punkte derjenigen Geraden, die in Lichtenberg eine dortige\SourceUncertain{;}{,} Vertikale bildet, nicht in demselben Azimut; daher die Reduktion.

Die Formeln für \textls[120]{beide} Reduktionen setze ich nicht her\SourceUncertain{.}{,} da H[er]r Prof. \textsc{Peters} sie sich leicht selbst entwickeln kann.

Dass aber der Unterschied zwischen \SourceUncertain{2)}{(2)} und (3) in meiner Abhandl[ung\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textit{Untersuchungen über Gegenstände der höhern Geodaesie,} Werke IV, S. 259 ff.]}\endgroup] nicht erwähnt ist, hat seinen Grund nicht darin, dass ich ihn vernachlässige, sondern darin, dass eine Erwähnung \textls[120]{gar nicht} dorthin gehörte. H[er]r \textsc{Peters} hätte ebenso gut Anstoß daran nehmen können, dass ich das etwaige Zentrieren nicht erwähnte. Ich sehe jene beiden Reduktionen (\textls[120]{falls} man sie nicht ihrer Kleinheit wegen ignorieren will) ebenso wie das Zentrieren als notwendige vorgängige Vorbereitungen an, die schon gemacht sein müssen, ehe man die Winkel als fertig betrachten darf. In meiner Abhandlung sollte gelehrt werden, was mit den fertigen Winkeln (worunter ich eben die Winkel zwischen den ersten Elementen der geodätischen Linien verstehe\SourceUncertain{)}{,} weiter geschehen soll, nicht aber, was vorher geschehen sein muss. Dies wäre dem Geist der Abhandlung ebenso fremd gewesen, als wenn man bei der Lösung einer Aufgabe der sphärischen oder theoretischen Astronomie immer erst lehren wollte, wie man gemessene Zenitdistanzen von der Refraktion befreien müsse.

So viel für heute, nur in großer Eile
\par\noindent\hspace*{\fill}Stets der Ihrige\hspace*{6em}
\par\indent Göttingen 8. Mai 1850.\hfill C. F. \textsc{Gauss}.\hspace*{1em}

\medskip
Nach dem Kometen habe ich mich wegen des immer bedeckten Himmels noch nicht umsehen können.

\bigskip\Needspace{13\baselineskip}
\begin{center}[47.]\end{center}
\begin{center}\textsc{Schumacher} an C. A. F. \textsc{Peters}.\quad Altona, 6. Juni 1850.\end{center}
\noindent\hspace*{3\parindent}Nr. 1289a.

\{\textsc{Gauss} scheint, mein bester Herr Professor, mit Ihren Bemerkungen nicht ganz zufrieden. In einer Antwort, die ich erst heute (Juni 5) erhalten habe, bemerkt er, Sie würden wahrscheinlich keine Antwort erwarten, denn
\clearpage\SourceLeaf{314}\HistoricalHead{305}{R}{SCHUMACHER AN PETERS.}\HistoricalFoot{XII.}{39}
\noindent die Frage liefe ungefähr darauf hinaus, warum man sich gerade mit einem und nicht mit einem anderen Gegenstand beschäftige? Er fährt fort:\}

»Es scheint mir am natürlichsten, davon auszugehen, dass bei einer großen Messung ein System von Dreiecken gebildet ist, das man auf allerlei Wegen weiter behandeln kann. Das vor aller künstlichen Behandlung als schon vorhanden gedachte Dreieck kann, wenn es auf der Fläche des Sphäroids liegen soll, kein anderes sein als das der kürzesten Linien; wenigstens wird jede andere Art etwas ganz Willkürliches enthalten müssen.

\noindent\begin{minipage}[t]{.68\textwidth}\setlength{\parindent}{1.2em}\indent Dass man in \(A\) unmittelbar nur den diedrischen Winkel zwischen den beiden Vertikalebenen misst, in denen einerseits \(A\) und \(B\), andererseits \(A\) und \(C\) liegen, ist bekannt; aber es ist zugleich klar, dass so kein \textls[120]{Dreieck entsteht}\begingroup\GaussNewcommand{\thempfootnote}{*)}\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup, denn die Vertikalebene in \(A\), in der \(B\) liegt, und die Vertikalebene in \(B\), in der \(A\) liegt, sind nicht dieselben, sondern schneiden\end{minipage}\hfill\begin{minipage}[t]{.28\textwidth}\vspace{0pt}\centering\begin{tikzpicture}[scale=.95]
\draw[line width=1pt] (0,0) to[bend left=10] (1.3,1.65) to[bend left=14] (3.25,-1.13) to[bend left=16] (0,0);
\node[left] at (0,-.15) {\sffamily A};
\node[above] at (1.3,1.75) {\sffamily B};
\node[below right] at (3.2,-1.1) {\sffamily C};
\end{tikzpicture}\end{minipage}
\noindent die Ellipsoidfläche in zwei \textls[120]{verschiedenen} elliptischen Bögen. Ohne die geodätischen Linien als Seiten des ursprünglichen Dreiecks zu nehmen, würde die ganze Untersuchung gleichsam ihre Reinlichkeit\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\endgroup{} verlieren.\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotetext{\{Sie könnten vielleicht antworten: „eben weil kein Dreieck entsteht, will ich lieber Punkte behandeln“.\}}\GaussNewcommand{\thefootnote}{**)}\footnotetext{\{Dies ist für das, was G[\textsc{auss}] meint, ein glücklich gewählter Ausdruck. Ein Wort steht statt einer langen Umschreibung.\}}\endgroup

Nur insofern kann ich die Äußerung von Herrn \textsc{Peters} verstehen, als er auf dem Sphäroid selbst gar keine Dreiecke dulden will, sondern nur Systeme von Punkten. Erst nachdem man von diesen eine konforme Darstellung auf die Kugelfläche übertragen hat, sollen die so dargestellten Punkte durch größte Kreisbögen zu Dreiecken verbunden werden. Dass mir meine ganze Auffassung besser gefällt, ist Geschmackssache und beruht zum Teil auch darauf, dass jene konforme Übertragung nur eine von unzählig vielen möglichen Behandlungsarten ist und dass ich gerade darum fordere, dass das zu Behandelnde schon in einer gewissen Substantialität auftritt. Schließlich kann noch angeführt werden, dass jene Dreiecksseiten auf dem Sphäroid als kürzeste Entfernungen jedenfalls mit zu den Größen gehören, deren Bestimmung gefordert wird.«
\clearpage\SourceLeaf{315}\HistoricalHead{306}{L}{VARIA.}
\{Ich bekenne Ihnen offen, mein bester Herr Professor, dass ich \textsc{Gauss}' Geschmack teile, glaube aber nicht, dass wir gut tun. die Diskussion weiter fortzuführen, da sie nichts Wesentliches betrifft und es schwerfällt, sich über Geschmackssachen, selbst wenn sie sich nur auf \textls[120]{Formen} beziehen\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Bei \textls[120]{Weinen} ist es noch schwerer.}\endgroup, zu einigen.

\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .

\noindent\hspace*{\parindent}Mit herzlichen Grüßen\hfill Ihr\hspace*{6em}\par
\noindent\hspace*{\parindent}Altona 1850, Jun. 6.\hfill \textsc{Schumacher}.\}\par

\bigskip
\begin{center}BEMERKUNGEN.\end{center}
{\small
Verzeichnis der Stellen, an denen die vorstehend abgedruckten Briefe in dem von C. A. F. \textsc{Peters} herausgegebenen
\begin{center}\textit{Briefwechsel zwischen C. F. Gauss und H. C. Schumacher}\\
Bde. I bis VI, Altona 1860 bis 1865\end{center}
\noindent einzureihen wären.
\begin{center}

\end{center}

Diese Briefe zerfallen in drei verschiedene Sorten. Die Briefe 1. bis 6., 8., 19. bis 21. und 44. bis 47. waren anscheinend zu der Zeit, als der \textit{Briefwechsel} gedruckt wurde, nicht bekannt. Die Briefe bzw. Briefstellen 9. bis 14. beziehen sich auf einen Streit zwischen \textsc{Bessel} und \textsc{Encke}, 15. auf zwei Physiker, die wohl 1838 als Ersatz für \textsc{Wilhelm Weber} infrage kamen, 16. bis 18. auf ein Honorarangebot des Verlegers \textsc{Cotta}, 22. bis 32. auf den Streit zwischen \textsc{Lamont} und \textsc{Wilhelm Weber} und sind mit Rücksicht auf die damals noch lebenden Beteiligten von \textsc{Peters} unterdrückt worden (vgl. das Vorwort des Herausgebers, \textit{Briefwechsel} Bd. I, S. IV). Schließlich sind die Briefe 33. bis 43., die im Wesentlichen Beobachtungsergebnisse enthalten, von \textsc{Schumacher} in den Astronomischen Nachrichten veröffentlicht worden und mit Ausnahme der Briefe 34. und 37. im Band VI der Werke wieder abgedruckt. Im Vorstehenden sind die Briefe 34. und 37. und von den übrigen die von \textsc{Schumacher} weggelassenen Stellen wiedergegeben.

Die Handschriften der Briefe, mit Ausnahme der zu den Nummern 3., 4., 31. und 43. gehörigen, befinden sich im \textsc{Gauss}archiv. Die Handschriften der Briefe 34. und 43. befinden sich im Besitz der Erben von C. F. A. \textsc{Peters}; dem Abdruck liegen von \textsc{Paul Stäckel} angefertigte Abschriften zugrunde. --- Ferner befindet sich eine Reihe von Briefen von \textsc{Gauss} an \textsc{Schumacher} im Archiv der Dänischen Gradmessung zu Kopenhagen\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Vgl. auch das \textit{Vorwort des Herausgebers} C. A. F. \textsc{Peters} in Bd. I des \textit{Briefwechsels}, S. III.}\endgroup. Es sind dies zunächst die Briefe vom 22. 12. 1827 (abgedruckt im \textit{Briefwechsel Gauss-Schumacher}, Band II, S. 141---145), vom 7. 1. 1828 (abgedruckt ebenda, S. 145---150), vom 28. 1. 1828 (abgedruckt ebenda, S. 152---155), vom 17. 5. 1831 (abgedruckt ebenda, S. 258---261) und vom 25. 6. 1831 (abgedruckt ebenda, S. 263---266). Des Weiteren befindet sich in Kopenhagen der Brief vom 28. 11. 1824 (abgedruckt ebenda, S. 1---4) und von dem Brief vom 10. 12. 27 (abgedruckt ebenda, S. 135---139) der erste Teil (im Abdruck S. 135---137,
\clearpage\SourceLeaf{317}\HistoricalHead{308}{L}{VARIA.}
\noindent Zeile 10, endend mit den Worten »subtrahiren«), während sich die Urschrift des zweiten Teils (S. 137---139 des Abdrucks) im \textsc{Gauss}archiv befindet. Schließlich aber besitzt die Dänische Gradmessung noch den Brief vom 23. 6. 1825 und einen undatierten Brief, die beide im Abdruck fehlen und die daher oben unter 3. und 4. wiedergegeben sind. Der Vergleich mit den Briefen Nrn. 371---376 des Abdrucks zeigt, dass der undatierte Brief am 21. oder 22. Januar 1830 in \textsc{Schumachers} Hände gelangt ist. Im Jahre 1920 sind durch die Güte des damaligen Direktors der Dänischen Gradmessung F. A. \textsc{Buchwaldt} dem \textsc{Gauss}archiv fotografische Nachbildungen aller dieser Briefe zum Geschenk gemacht worden.

Die von \textsc{Schumachers} Erben durch Vermittlung von P. \textsc{Stäckel} im Jahre 1898 für das \textsc{Gauss}archiv erworbene Sammlung der Briefe von \textsc{Gauss} an \textsc{Schumacher} wurde später durch die in den Akten der Redaktion der Astronomischen Nachrichten aufgefundenen Briefe 33. bis 42., \SourceUncertain{45}{15}., 46. und 47. ergänzt; die Handschrift des im Brief 47. von \textsc{Schumacher} an \textsc{Peters} auszugsweise wiedergegebenen Briefes von \textsc{Gauss} ist anscheinend verloren.

\begin{flushright}\textsc{Schlesinger}.\end{flushright}
\clearpage\endgroup

%% ---- begin parts/varia_43_V_dirichlet_318_320.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{318}\NoSourceHead
\vspace*{0.3\textheight}
\pdfbookmark[0]{V. Zum Briefwechsel Gauss-Dirichlet.}{de-div-varia_43_V_dirichlet_318_320-0}\hypertarget{de-div-varia_43_V_dirichlet_318_320-0}{}\zlabel{de-div-varia_43_V_dirichlet_318_320-0}\begin{center}\textbf{V.\ \ Zum Briefwechsel Gauss-Dirichlet.}\end{center}
\begin{center}\textsc{Gauss} an P.\ G.\ \textsc{Lejeune Dirichlet}.\quad Göttingen, 2. November 1838.\end{center}
\indent Nr. V\,a.

Ich habe Ihnen, mein hochgeschätzter Freund\SourceUncertain{,}{.} noch meinen verbindlichsten Dank abzustatten, sowohl für die freundliche Mitteilung Ihrer schönen Abhandlungen als auch für die freundlichen Zeilen, mit denen Sie sie begleitet haben. Bedauern muss ich aber, dass die mir gemachte Hoffnung, Sie hier zu sehen, für diesmal zunichtegemacht ist, umso mehr, je mehr ein Zusammensein mit Ihnen in dieser trüben Zeit auch zu meiner eigenen Aufheiterung beigetragen haben würde.

Sie erwähnen dabei die früher Herrn \textsc{Krone} von mir gemachte Mitteilung und die ihm auferlegte Diskretion. Ich wünsche, dass Sie das Letztere nicht auslegen mögen, und erkläre deshalb, dass ich, indem ich ihm von vornherein die Erwartung anzeigte, dass davon nichts \textls[120]{öffentlich} bekannt gemacht werde, weder unmittelbar noch mittelbar infolge weiterer Mitteilung an andere, mir nur die Möglichkeit habe bewahren wollen, meine Untersuchungen selbst zu veröffentlichen, eine Möglichkeit, die wegfällt, sobald die Ausarbeitung für mich allen Reiz verloren hat. Mit Vergnügen würde ich Ihnen dieselben Gegenstände entwickeln, wozu aber jedenfalls \textls[120]{zwei} Umstände zusammenkommen müssten: von Ihrer Seite ein etwas längerer Aufenthalt und von meiner hinreichende Muße (und Heiterkeit), um die Gegenstände in die für die Mitteilung erforderliche Ordnung zu bringen, was umso schwieriger ist, da \textls[120]{weniges} und gar \textls[120]{nichts Geordnetes} von mir darüber niedergeschrieben vorliegt. Ich kann Ihnen indessen versichern, dass ich selbst sehnlich wünsche, dass die Umstände mir die Ausarbeitung bald gestatten mögen.
\clearpage\SourceLeaf{319}\HistoricalHead{310}{L}{VARIA.}
Zu \textls[120]{allererst} werde ich freilich die wenige Zeit, die mir von anderen Geschäften, die ich nichtwissenschaftlich nennen muss, übrig bleibt, für die Vollendung einer \textls[120]{anderen} Untersuchung verwenden müssen, die indessen auch für Sie vielleicht nicht ganz ohne Interesse sein wird.

Indem Sie in Ihrem Brief mehrere Gegenstände der höheren Arithmetik erwähnen, tut mir das Herz weh. Denn je höher ich diesen Teil der Mathematik über alle anderen stelle und von jeher gestellt habe, umso schmerzlicher ist es mir, dass --- unmittelbar oder mittelbar durch die \textls[120]{äußeren} Verhältnisse --- ich so sehr von meiner Lieblingsbeschäftigung entfernt bin. Meine Theorie der Anzahl der Klassen der quadratischen Formen, die ich bereits 1801 besaß und auf deren Ausarbeitung ich mich als auf ein besonders reizvolles Geschäft im Voraus freute, habe ich von einer Zeit zur anderen hinausschieben müssen. Vor etwa 2 oder 3 Jahren glaubte ich aber die rechte Zeit gefunden zu haben und habe damals wirklich schon ein Stück ausgearbeitet, wobei sich mir manches Interessante, ganz Neue darbot (nicht in Bezug auf den Bestand der Theorie selbst, der seit 1801 vollständig ist, sondern in Bezug auf die dazu führenden oder einleitenden Wahrheiten). Allein leider musste ich das Geschäft wieder abbrechen und habe es bisher noch nicht wieder aufnehmen können, so schmerzlich mir dies auch gewesen ist. Gewiss wissen Sie übrigens auch selbst aus vielfacher eigener Erfahrung, was ein solches \textls[120]{Wiederaufnehmen} bedeutet; es ist damit nicht wie mit Tagelöhnerarbeiten, bei denen man jeden Augenblick abbrechen und jeden Augenblick wieder anfangen kann. Es gehört dann immer erst viel Anstrengung u[nd] viel freie Zeit dazu, um alles wieder in die vorige Frische zu bringen.

Was Sie von Streitigkeiten \textsc{Poinsots} oder \textsc{Poissons} über die Anziehung der elliptischen Sphäroide schreiben, ist mir unbekannt geblieben. Ich habe allerdings beim Durchblättern der Com[p]tes Rendus bemerkt, dass von einem solchen Streit die Rede war, diese Blätter aber überschlagen, da mir derartiges Gezänk zuwider ist. In der Tat, so wie mir nichts erfreulicher ist, als wenn ich bemerke, dass jemand die Wissenschaft nur um ihrer selbst willen pflegt, so ist mir nichts widerwärtiger, als wenn Personen, die ich sonst wegen Ihrer Talente hoch schätze, ihre Kleinlichkeit des Charakters zur Schau tragen.
\clearpage\SourceLeaf{320}\HistoricalHead{311}{R}{GAUSS AN DIRICHLET.}
Indem ich Ihnen von unserem geliebten \textsc{Weber} herzliche Grüße bestelle, empfehle ich mich Ihrem freundlichen Andenken

\noindent\hfill Ganz ergebenst\hspace*{3em}

\noindent\hspace*{\parindent}Göttingen, den 2. November 1838.\hfill C. F. \textsc{Gauss}.

\bigskip\bigskip
\begin{center}BEMERKUNGEN.\end{center}
Der vorstehend wiedergegebene Brief befand sich unter anderen zum Nachlass von \textsc{Dirichlet} gehörenden Papieren im Besitz des im Oktober 1927 verstorbenen Göttinger Professors \textsc{Leonard Nelson}, eines Urenkels von \textsc{Dirichlet}, der kurz vor seinem Ableben einem von uns vom Vorhandensein dieses Briefes Mitteilung machte und seinen Abdruck in \textsc{Gauss}' Werken genehmigte. Eine Photographie der Handschrift befindet sich jetzt im \textsc{Gauss}archiv. --- Der Brief gehort als Antwort auf \textsc{Dirichlets} Schreiben an \textsc{Gauss} vom 9. September 1838 in dem Abdruck des \textit{Briefwechsels zwischen Lejeune Dirichlet und Gauss} im II. Band von \textit{G. Lejeune Dirichlets Werken} (Berlin, 1897), S. 371--387, auf S. 383, zwischen die Briefe V. und VI; vgl. ebenda S. 371 die Fußnote des Herausgebers \textsc{L. Fuchs}.

\begin{flushright}\textsc{Brendel}. \textsc{Schlesinger}.\hspace*{2em}\end{flushright}
\clearpage\endgroup

%% ---- begin parts/varia_43_VI_a_humboldt_321_328.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{321}\NoSourceHead
\pdfbookmark[0]{VI. Zum Briefwechsel Gauss-A. v. Humboldt.}{de-div-varia_43_VI_a_humboldt_321_328-0}\hypertarget{de-div-varia_43_VI_a_humboldt_321_328-0}{}\zlabel{de-div-varia_43_VI_a_humboldt_321_328-0}\begin{center}\textbf{VI. Zum Briefwechsel Gauss-A. v. Humboldt.}\end{center}

\bigskip
\begin{center}[1.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Alexander} v. \textsc{Humboldt}.\quad Göttingen, 13. Juni 1833.\end{center}

\indent Nr. 22a.

Schon längst hätte ich Ihnen, mein innigst verehrter Freund, für Ihren so überaus gütigen Brief und die für mich so ehrenvolle Mühe, die Sie sich mit dem Artikel in den hiesigen G[elehrten] A[nzeigen\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Siehe den Brief A. v. \textsc{Humboldts} an \textsc{Gauss} vom 17. Februar 1833, \textit{Briefe zwischen A. v. Humboldt und Gauss}, herausgegeben von K. \textsc{Bruhns}, Leipzig 1877, S. 22---26. Es handelt sich um die Anzeige der Abhandlung \textit{Intensitas vis magneticae terrestris ad mensuram absolutam revocata}, vom 24. Dezember 1832, Werke V, S. 293---304. Die Abhandlung selbst erschien in den Commentationes soc. reg. sc. Gott. recentiores, vol. VIII, Werke V, S. 79---118.]}\endgroup] gemacht haben, meinen wärmsten Dank abstatten sollen. Ich habe damit gezögert, weil ich wünschte, damit eine \textls[120]{sichere} Nachricht von dem hiesigen magnetischen Observatorium verbinden zu können. Dem Bau desselben wurden (obwohl er schon im Januar genehmigt war) seitens der Stadt einige Schwierigkeiten in den Weg gelegt (der gewählte Platz wurde streitig gemacht): Jetzt sind diese beseitigt, der Bau hat begonnen und wird hoffentlich in kurzer Zeit beendet werden. Dass von der Übersetzung, deren Sie den genannten Artikel für würdig erachtet haben, in Paris öffentlich Gebrauch gemacht worden sei, ist mir noch nicht bekannt geworden. Inzwischen ist die Abhandlung selbst, obwohl sie erst in den 8. Band der Commentationes kommt (und der 7. ist noch nicht ausgegeben, obwohl fertig), ausnahmsweise doch bereits gedruckt, und ich bitte Sie, das beigefügte Exemplar mit dem Wohlwollen aufzunehmen, an das Sie mich gewöhnt haben.

Dass die unbedeutenden Versuche, die ich vor 5 Jahren bei Ihnen zu machen das Vergnügen hatte, mich der Beschäftigung mit dem Magnetismus
\clearpage\SourceLeaf{322}\HistoricalHead{313}{R}{GAUSS AN HUMBOLDT.}\HistoricalFoot{XII.}{40}
\noindent zugewandt hätten, kann ich zwar nicht eigentlich sagen, denn in der Tat ist mein \textls[120]{Verlangen} danach so alt wie meine Beschäftigung mit den exakten Wissenschaften überhaupt, also weit über 40 Jahre; aber ich habe den Fehler, dass ich mich erst dann recht eifrig mit einer Sache beschäftigen mag, wenn mir die Mittel zu einem rechten Eindringen zu Gebote stehen, u[nd] daran fehlte es früher. Das freundschaftliche Verhältnis, in dem ich zu unserem trefflichen \textsc{Weber} stehe, seine ungemein große Gefälligkeit, alle Hilfsmittel des Physik[alischen] Kabinetts zu meiner Verfügung zu stellen und mich mit seinem eigenen Reichtum an praktischen Ideen zu unterstützen, machte mir die ersten Schritte überhaupt erst möglich, und den ersten Anstoß dazu haben doch wieder \textls[120]{Sie} gegeben, durch einen Brief an \textsc{Weber}, in dem Sie (Ende 1831) die unter Ihren Auspizien errichteten Anstalten für die Beobachtung der täglichen Variation erwähnten.

Im gegenwärtigen Jahr habe ich meine Apparate hauptsächlich für den Elektromagnetismus gebraucht, ferner für die Induktion, die sich damit auf das Schönste messbar machen lässt. In der allerletzten Zeit sind wir mit galvanomagnetischen Versuchen in großem Maßstab beschäftigt. Eine \textls[120]{Drahtverbindung} zwischen der Sternwarte u[nd] dem Physikalischen Kabinett ist eingerichtet; ganze Drahtlänge circa 5000 Fuß. Unser \textsc{Weber} hat das Verdienst, diese Drähte (über den Johannisturm und das Accouchierhaus) ganz allein gezogen zu haben. Er hat dabei unbeschreibliche Geduld bewiesen. Fast unzählige Male sind die Drähte, wenn sie schon ganz oder zum Teil fertig waren, wieder zerrissen (durch Mutwillen oder Zufall). Endlich ist seit einigen Tagen die Verbindung, wie es scheint, \textls[120]{sicher} hergestellt; statt des früheren feinen Kupferdrahts ist etwas starker Eisendraht (gefirnisst) verwendet worden. Die Wirkung ist \textls[120]{sehr imponierend}, ja sie ist jetzt zu stark für meine eigentlichen Zwecke. Ich wünsche nämlich zu versuchen, sie für \textls[120]{telegrafische} Zeichen zu gebrauchen, wofür ich mir eine Methode ausgedacht habe; es leidet keinen Zweifel, dass es gehen wird, u[nd] zwar wird mit einem Apparat ein Buchstabe weniger als 1 Minute erfordern. Will man mehrere Apparate u[nd] Ketten aufstellen, so wird man durch Teilung des Geschäfts jede beliebige Geschwindigkeit erreichen können. Ein ganz ähnliches Prinzip wandte ich neulich für telegrafische Zeichen mit dem Heliotrop an, wobei Herr Professor \textsc{Weber} beobachtete. Obgleich wir beide noch wenig eingeübt
\clearpage\SourceLeaf{323}\HistoricalHead{314}{L}{VARIA.}
\noindent waren, wurde doch eine Phrase von 21 Buchstaben binnen etwa 7 Minuten übermittelt, u[nd] zwar so, dass durchaus keine Zweideutigkeit stattfand. Das Telegrafieren mit dem Heliotrop ist auf jede noch so große Distanz (wo nur die Erde offene Aussicht bietet) anwendbar, aber freilich vom Sonnenschein abhängig. Doch dasselbe würde bei Nacht mit Lampen geschehen und ohne Weiteres auf Distanzen von 6 oder mehr Meilen angewandt werden können. Dagegen wäre das Telegrafieren mit dem Elektrogalvanismus von Wetter u[nd] Tageszeit gänzlich unabhängig, und ich bin geneigt zu glauben, dass man mit einem Schlag ungeheure Distanzen anwenden könnte. Wäre nur für die Kosten Rat zu schaffen, so würde man, meine ich, \textls[120]{unmittelbar} von Göttingen nach Hannover korrespondieren können. Ich habe selbst den Einfall gehabt, ob man in Zukunft, wenn erst Eisenbahnen allgemeiner sind, nicht die \textls[120]{Gleise} selbst (wobei man sich freilich zwischen den einzelnen Schienen dauernder metallischer Berührung versichern müsste) anstelle der Leitungsdrähte gebrauchen könnte. Freilich ist wohl zu befürchten, dass, wenn diese Gleise lange Strecken feuchter Erde berühren, ein großer Teil, wenn nicht fast alles vom Strom sich unterwegs zerstreut; inzwischen kann doch erst Erfahrung im Großen hierüber entscheiden. Einige Versuche, die eine ähnliche Tendenz haben, werden wir bald anstellen.

Ich schreibe diesen Brief gerade inmitten einer Reihe von Versuchen, bei denen H[err] Professor \textsc{Weber} im Kabinett in vielfachen Kombinationen von Metallen u[nd] Flüssigkeiten) galvanische Ströme durch unsere Drahtkette schickt. um deren Stärke an meinem Apparat zu messen. Ein halbes Dutzend sind angestellt, die alle (eine ausgenommen) das Messvermögen meines Apparats weit übersteigen, d.~i. Ausschläge von wenigstens 1000 Skalenteilen zu geben scheinen, während mein Apparat nur von \(-640\) bis \(+640\) geht. Nun, einem \textls[120]{solchen} Fehler wird schon abzuhelfen sein (mein Multiplikator hat 160 Windungen; ich brauche nur eben einen von 50 oder 30 einzusetzen). Während dieser Versuche bemerke ich indessen eine ungewöhnlich starke Schwankung der Nadel; die Deklination hat in \textonequarter{} Stunde (von 6\textonehalf---6\textthreequarters{} Uhr, \Jupiter{} [Donnerstag] Jun. 13) c[ir]ca 20 Skalenteile (etwa \(7'20''\)) abgenommen; also irgendwo ein magnetisches Gewitter; eine Nachwirkung der galvanischen Ströme ist es nicht (die ich überhaupt für eine Einbildung halten möchte), denn meine \textls[120]{beiden}
\clearpage\SourceLeaf{324}\HistoricalHead{315}{R}{GAUSS AN HUMBOLDT.}\HistoricalFoot{}{40*}
\noindent Apparate zeigen dasselbe. Ich sehe (etwas später \(7^{\mathrm{h}}\ldots 7\SourceUncertain{\tfrac{1}{2}}{\tfrac{1}{4}}^{\mathrm{h}}\)), dass die Nadeln fast ebenso schnell wieder umkehren.

Vielleicht ist es für Sie nicht uninteressant, wenn ich hinzufüge, dass für jene Versuche gar keine starken Säulen nötig sind; ja, heute Mittag wurde ein Versuch mit \textls[120]{einem} Plattenpaar von nur 1 Zoll Durchmesser gemacht, bei dem der Erfolg doch noch immer viel zu stark war. Übrigens ist dieser letzte Umstand nicht so wunderbar, wie er anfangs scheint, denn da hier die große Drahtlänge den bei Weitem größten Teil des Widerstandes ausmacht, so ist dagegen der Widerstand in der Flüssigkeit auch bei sehr kleinen Platten nur ein Bruchteil davon und die Wirkung daher wenig stärker, auch wenn man noch so große Platten nehmen wollte. Anders verhält es sich aber, wenn man \textls[120]{mehrere} Paare (als Säule) verbindet, da ist die Wirkung beinahe der Anzahl der Plattenpaare proportional.

Soeben hat mir \textsc{Weber} mitgeteilt, \textls[120]{welche} Kombinationen er gemacht hat (übrigens jedes Mal kleine Zink- u[nd] Kupferplatten). In \textls[120]{vier} Versuchen war der Erfolg für mich unmessbar groß; dabei waren genommen worden:
\begin{center}\begin{tabular}{@{}r@{\ \ }r@{\quad}c@{\quad}c@{\quad}r@{\ \ }l@{\quad}l@{\quad}c@{}}
1) & 10 & Plattenpaare & mit & 10 & p[ro] & c[ent] & Salzwasser\\[2pt]
2) & 20 & \textemdash & \textemdash & 10 & p. & c. & \textemdash\\[2pt]
3) & 10 & \textemdash & \textemdash & 20 & p. & c. & \textemdash\\[2pt]
4) & 5 & \textemdash & \textemdash & 20 & [p. & c.] & \textemdash
\end{tabular}\end{center}
\noindent Dagegen war in einem fünften Versuch die Wirkung zwar anfangs auch noch zu stark, aber nach einigen Minuten hatte die Kraft so weit abgenommen, dass sie messbar wurde: Sie betrug 602 Skalenteile (\(3^0\,40'\)), hierbei waren genommen worden
\begin{center}\begin{tabular}{@{}r@{\ \ }r@{\quad}c@{\quad}c@{\quad}r@{\ \ }l@{\quad}l@{\quad}c@{}}
5) & 5 & Plattenpaare & mit & 10 & p. & c. & Salzwasser.
\end{tabular}\end{center}
\noindent Am merkwürdigsten war der sechste Versuch, bei dem der Ausschlag nur mäßig war, aber seltsam genug die Intensität beständig \textls[120]{wuchs}, von 80 bis 160 Skalenteilen (\(\tfrac{1}{2}\) Grad\,—\,1 Grad). Bei diesem Versuch waren 10 Plattenpaare gebraucht, aber die ganz neuen Tuchscheiben nur mit \textls[120]{destilliertem} Wasser getränkt worden. Morgen werden wir diese Versuche fortsetzen und auch einen neuen Modus des Telegrafierens, der mir inzwischen eingefallen ist, versuchen. Doch ich darf Sie nicht länger mit meinen zum Teil noch nicht ausgereiften Gedanken
\clearpage\SourceLeaf{325}\HistoricalHead{316}{L}{VARIA.}
\tolerance=9999\emergencystretch=6em
\noindent ermüden und schließe, indem ich mich der Fortdauer Ihres Wohlwollens angelegentlichst und gehorsamst empfehle:

\indent Göttingen, den 13. Juni 1833.\hfill C. F. \textsc{Gauss}.

\bigskip\Needspace{13\baselineskip}
\begin{center}[2.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Alexander} v. \textsc{Humboldt}.\quad Göttingen, 9. Juli 1845.\end{center}
\noindent\hspace*{3\parindent}Nr. 35a.

\noindent\hspace*{8\parindent}Hochverehrtester Freund und Gönner!

Da ich durch das Rundschreiben der Königlich Preußischen Ordenskommission vom 7. Junius d. J. aufgefordert worden bin, bis zum 14. d. M. ein konsultatives Votum in Bezug auf die Wiederverleihung des Ordens pour le mérite an Stelle des verstorbenen Professors A. W. v. \textsc{Schlegel} abzugeben, verfehle ich nicht, dafür
\begin{center}den Herrn Professor \textsc{Dirichlet} in Berlin\end{center}
\noindent vorzuschlagen. Dieser hat zwar meines Wissens noch gar kein großes Werk veröffentlicht, und auch seine einzelnen Abhandlungen füllen noch nicht gerade einen großen Band. Aber sie sind Juwelen, und Juwelen wiegt man nicht mit der Krämerwaage.

Die Aufforderung schrieb zwar vor, die Vorschläge \textls[120]{unabhängig} \penalty0 \textls[120]{von} \penalty0 \textls[120]{jeder} \penalty0 \textls[120]{Rücksicht} abzugeben; allein aus dem Zusammenhang scheint doch zu folgen, dass damit zunächst gemeint ist, der neue Ritter könne sehr wohl einem ganz anderen Fach angehören als der ausgeschiedene. Sollte jene Vorschrift aber ganz buchstäblich genommen werden müssen, nämlich unabhängig von \textls[120]{jeder} Rücksicht, also auch von der, ob einige Aussicht bestehe, dass dem Vorschlag, wie ungewöhnlich er auch sei, Folge gegeben werden könne, so bekenne ich, dass mir die Wahl zwischen H[er]r[n] \textsc{Dirichlet} und H[errn] \textsc{Eisenstein} schwergefallen wäre, da die Arbeiten des Letzteren in vollem Maße dasselbe Prädikat verdienen wie die des Ersteren. Ich habe aber geglaubt, dieses Bekenntnis jedenfalls hier aussprechen zu müssen, um damit diejenige Empfehlung, mit der Sie den hochbegabten jungen Mann vor einem Jahr nach Göttingen begleiteten[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Siehe A. v. \textsc{Humboldts} Brief vom 14. Juni 1844, \textit{Briefe zwischen A. v. Humboldt und Gauss}, herausgegeben von K. \textsc{Bruhns}, Leipzig 1877, S. 51.]}\endgroup], jetzt zu erwidern.
\tolerance=1000\emergencystretch=3em
\clearpage\SourceLeaf{326}\HistoricalHead{317}{R}{GAUSS AN HUMBOLDS.}
Seit jenem Empfehlungsbrief habe ich von Ihnen\SourceUncertain{,}{.} mein verehrter Freund, keine direkten Nachrichten erhalten\SourceUncertain{,}{.} aber öfter in öffentlichen Blättern Ihre größeren Reisen erwähnt gefunden, woraus ich freudig auf Ihr fortwährendes Wohlbefinden geschlossen habe. Von mir kann ich nicht ganz dasselbe rühmen. Gern hätte ich die Reise nach Cambridge gemacht, es hielt mich aber (freilich auch neben anderen Gründen) die Sorge um meine Gesundheit davon ab, und ich freue mich jetzt dieses Verzichts, da der diesjährige Sommer so furchtbar heiß ausfällt, dass er mir auch\SourceUncertain{,}{.} wo ich in meinen vier Pfählen bleiben darf, fast unerträglich wird. Das in der vergangenen Nacht hier aufgetretene Gewitter scheint einige Linderung zur Folge zu haben. \textsc{Weber} hat mich, seitdem er 1843 Göttingen verlassen hat, schon oft, zuletzt vor einem Monat, mit einem Besuch erfreut. Aber für seine verlorene herumirrende Anwesenheit ist das kein Ersatz, und meine Beschäftigungen mit dem mir früher so lieb gewordenen Zweig der Naturwissenschaften sind seit jener Zeit sehr eingeschränkt oder ruhen.

Gegenwärtig bin ich ohnehin mit einer ganz andersartigen Arbeit beschäftigt, die für den Geist wenig Reizvolles hat und einen sehr großen Zeitaufwand erfordert, den ich aber doch gern aufbringe, da er sich auf eine wichtige Einrichtung der Universität[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Es handelt sich um die Professorenwitwenkasse zu Göttingen. Siehe 'das \textit{Votum} von \textsc{Gauss} bei der schriftlichen Abstimmung im Universitätssenat vom 9. Januar 1845, abgedruckt Werke IV, S. 119—125, und die \textit{Untersuchung des gegenwärtigen Zustandes der Professorenwitwenkasse zu Göttingen}, abgedruckt ebenda S. 125—188.]}\endgroup] bezieht, der ich seit 38 Jahren meine äußere Stellung verdanke.

Bewahren Sie weiterhin ein freundliches Andenken
\begin{flushright}Ihrem\hspace*{10em}\\
innigen Verehrer\hspace*{3em}\end{flushright}
\noindent\hspace*{\parindent}Göttingen 9. Julius 1845.\hfill C. F. \textsc{Gauss}.\hspace*{1em}

\bigskip\Needspace{8\baselineskip}
\begin{center}[3.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Alexander v. Humboldt}.\quad Göttingen, 28. Februar 1851.\end{center}
\noindent\hspace*{3\parindent}Nr. 39\,a.\par
Verzeihen Sie, mein hochverehrter Freund, die Verspätung meiner Antwort auf Ihr gütiges Schreiben. Ich habe erst in unserer Bibliothek nach
\clearpage\SourceLeaf{327}\HistoricalHead{318}{L}{VARIA.}
\noindent dem besagten Buch suchen lassen, allerdings, zu meinem großen Bedauern, vergeblich[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Am Rand steht von \textsc{Alexander} v.\ \textsc{Humboldts} Hand:] Ich wollte wegen des albernen Planetengesetzes von \textsc{Titius} und \textsc{Bode} eine Übersetzung von [\textsc{Charles}] \textsc{Bonnet} [\textit{Contemplation de la Nature}, Amsterdam 1764---65] durch \textsc{Titius} von 1772 haben.}\endgroup]. Es ist bei unserer Bibliothek Grundsatz, keine Übersetzungen solcher Werke anzuschaffen, deren Originale sie besitzt, und [es] wird davon nur selten abgewichen. Ebenso erfolglos sind bisher meine Bemühungen gewesen, das Buch in einer Privatsammlung aufzutreiben. Vielleicht würden Versuche in Leipzig oder Wittenberg mehr Hoffnung geben.

Große Freude bereitet mir die Nachricht von Ihrem stets ungestörten Wohlbefinden. Wer könnte eines solchen seltenen Glücks würdiger sein als Sie. Ich selbst kann nicht dasselbe von mir sagen. Zwar habe ich seit vielen Jahren keine eigentliche Krankheit gehabt. Dagegen habe ich ebenso lange allerlei kleine Übel immer mehr wachsen sehen, u.~a. eine fast vollständig gewordene Schlaflosigkeit. Verknüpft damit ist die immer gebieterischer werdende Notwendigkeit äußerster Schonung und der allereinförmigsten Lebensweise sowie die größte Reizbarkeit gegenüber äußeren Einflüssen, vor allem auch psychischen. So bin ich durch die zwei in den letzten zwei Monaten erlittenen Verluste von \textsc{Schumacher} und \textsc{Goldschmidt}[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{H.~C.~\textsc{Schumacher} starb am 28. Dezember 1850 in Altona, C.~W.~B.~\textsc{Goldschmidt}, Observator an der Sternwarte und a.o. Professor an der Universität \SourceUncertain{Göttingen}{Gottingen}, ebenda am 15. Februar 1851.]}\endgroup] sehr gebeugt und weiß nicht\SourceUncertain{,}{.} ob ich für Letzteren einen Ersatz werde finden können.

Bewegt hat mich doch auch das mit dem Letzteren fast gleichzeitige Hinscheiden \textsc{Jacobis}[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{C.~G.~J.~\textsc{Jacobi} starb am 18. Februar 1851 in Berlin.]}\endgroup], obgleich dieser mir viel weniger nahegestanden hat. Ich habe seine Stellung in der Wissenschaft stets für eine sehr hohe gehalten. Für Sie muss es jedenfalls ein angenehmes Gefühl sein, dass Sie es gewesen sind, der sein Talent zuerst hervorgezogen hat und ihm in so manchen Wechselfällen (wobei ich seine Verirrungen in den letzten Jahren gern vorzugsweise seinem krankhaften Zustand zuschreibe) eine wirksame Stütze sein konnte. Einigen Anteil lasse ich mir aber auch selbst nicht nehmen und denke noch mit Vergnügen daran, dass ich den damals 21-jährigen jungen Mann Ihnen \textls[120]{zuerst} empfohlen habe, wie ich denn auch noch (unter sämtlichen übrigen) Ihren
\clearpage\SourceLeaf{328}\HistoricalHead{319}{R}{GAUSS AN HUMBOLDT.}
\noindent Anfang 1827 geschriebenen Brief[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Siehe den Brief A. v. \textsc{Humboldts} an \textsc{Gauss} vom 16. Februar 1827, \textit{Briefe zwischen A. v. Humboldt und Gauss}, herausgegeben von K. \textsc{Bruhns}, Leipzig 1877, S. 19, 20.]}\endgroup] aufbewahre, in dem Sie mir dafür \textls[120]{danken}, dass ich Sie auf dieses aufkeimende Talent aufmerksam gemacht habe.

Nach einem solchen Abtreten kann ich es unmöglich unterlassen, \textls[120]{an ein ganz ähnliches und gewiss nicht geringeres} Talent zu denken. Wahrscheinlich bietet jenes doch die erleichterte Möglichkeit, dem jungen \textsc{Eisenstein} eine bessere Stellung zu geben, und ich würde Sie gewiss auf das Allerdringendste bitten, sich aufs Kräftigste für ihn einzusetzen, wenn ich nicht glauben müsste, dass dies ganz überflüssig wäre. Denn ich weiß ja, dass Sie diesem \textls[120]{hochbegabten jungen Mann} früher Ihr Wohlwollen reichlich zugewandt haben, und ich halte es für unmöglich\SourceUncertain{.}{,} dass dieses in späterer Zeit durch irgendetwas geschwächt worden sein könnte.

Wenn Sie ganz wüssten\SourceUncertain{.}{,} wie sehr der Empfang jeder direkten Mitteilung mich erquickt und beglückt, so würden Sie bald wieder einen solchen Festtag bereiten

\noindent\hfill Ihrem treu anhänglichen\hspace*{4em}\par
\noindent\hspace*{2\parindent}Göttingen 28. Februar 1851.\hfill C. F. \textsc{Gauss}.\hspace*{1em}\par

\bigskip
\begin{center}BEMERKUNGEN.\end{center}
{\small Die Handschriften des ersten und dritten der drei vorstehenden Briefe befinden sich im Besitz der Staatsbibliothek zu Berlin, fotografische Nachbildungen befinden sich im \textsc{Gauss}archiv; dagegen ist von dem zweiten nur eine aus dem Nachlass C. G. J. \textsc{Jacobis} stammende Abschrift bekannt. In den von K. \textsc{Bruhns} zum hundertjährigen Geburtstag von \textsc{Gauss} am 30. April 1877 herausgegebenen \textit{Briefen zwischen A. v. Humboldt und Gauss}, Leipzig 1877, wären die vorstehenden Briefe an den folgenden Stellen einzufügen: 1. auf S. 26 zwischen den Nrn. 22 und 23; 2. auf S. 51 zwischen den Nrn. 35 und 36; 3. auf S. 59 zwischen den Nrn. 39 und 40. --- Während in der genannten Briefsammlung 30 Briefe A. v. \textsc{Humboldts} an \textsc{Gauss} \SourceUncertain{wiedergegeben}{wiedeigegeben} sind, beträgt die Anzahl der Briefe von \textsc{Gauss} an A. v. \textsc{Humboldt} nur 4, sodass mit den hier zum ersten Mal veröffentlichten jetzt insgesamt 7 Briefe von \textsc{Gauss} an A. v. \textsc{Humboldt} bekannt sind. \textsc{Bruhns} sagt darüber in seinem \textit{Vorwort}: »Die geringe Anzahl der Briefe von \textsc{Gauss} an A. v. \textsc{Humboldt} hat ihren Grund darin, dass \textsc{Humboldt} alle an ihn gerichteten Briefe, die er nicht unmittelbar als Manuskript gebrauchte, vernichtete.«\par
\noindent\hfill\textsc{Brendel}.\ \ \textsc{Schlesinger}.\hspace*{1em}\par}

\vspace{2\baselineskip}
\begin{center}\rule{4cm}{0.4pt}\end{center}
\clearpage\endgroup

%% ---- begin parts/varia_43_VII_w_humboldt_329_331.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{329}\NoSourceHead
\pdfbookmark[0]{VII. Zum Briefwechsel Gauss-W. v. Humboldt.}{de-div-varia_43_VII_w_humboldt_329_331-0}\hypertarget{de-div-varia_43_VII_w_humboldt_329_331-0}{}\zlabel{de-div-varia_43_VII_w_humboldt_329_331-0}\begin{center}\textbf{VII. Zum Briefwechsel Gauss-W. v. Humboldt.}\end{center}

\begin{center}\textsc{Gauss} an \textsc{Wilhelm v. Humboldt}.\quad Göttingen, 24. Mai 1810.\end{center}

\noindent\hspace*{4em}Nr. 5a.

\noindent\hspace*{7em}Hochgeborener

\noindent\hspace*{14em}Höchstverehrter Herr Geheimer Staatsrat.

Vor allen Dingen muss ich mich bei Eurer Exzellenz entschuldigen, dass ich Ihr[e] mir in so vielfacher Hinsicht höchst angenehmen Schreiben so spät beantworte. Eine Reise, die ich gegen Ende April antrat, von der ich erst seit wenigen Tagen zurückgekommen bin und während der ich mir keine Briefe nachschicken ließ, weil ich mir ihre Dauer anfangs viel kürzer vorgestellt hatte, wird mich darin bei Ihnen rechtfertigen[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{Gauss} war in der Zeit zwischen etwa dem 20. April und dem 15. Mai in Braunschweig.]}\endgroup].

Ich wünschte Worte zu finden, um Ihnen ganz sagen zu können, wie teuer mir teils die ehrenvolle Meinung, die Sie von mir haben, teils der in Ihrem Schreiben gemachte Antrag sind. So wie von jeher das eigene Arbeiten in meinen Lieblingswissenschaften mein höchster Genuss war, so war es von jeher mein höchster Wunsch, in einer Lage zu sein, in der ich ganz und ungestört von Nebengeschäften, die ich immer als eine Art Opfer betrachtet habe\SourceUncertain{,}{.} mich meiner Neigung hingeben könnte. Die Lage, die Sie mir in Berlin anbieten, würde meine Wünsche ganz erfüllen. Ich sage, ich wünschte Worte zu finden, die ganz ausdrückten, wie tief ich das eben Gesagte empfinde, um von Ihnen nicht falsch beurteilt zu werden, wenn ich hinzufügen muss, dass \textls[120]{für den gegenwärtigen} \textbf{Augenblick} in meinen persönlichen Verhältnissen Umstände liegen, die mir den Wunsch abnötigen, die Entscheidung, ob ich meine liebste Hoffnung erfüllt sehen soll, noch aufzuschieben.
\clearpage\SourceLeaf{330}\HistoricalHead{321}{R}{GAUSS AN W. V. HUMBOLDT.}\HistoricalFoot{XII.}{41}
Unter diesen Verhältnissen dürfte dasjenige, in dem ich zu unserer Regierung stehe, wohl nicht so schwer zu lösen sein. Ich habe über sie nicht zu klagen; erst vor Kurzem hat sie mir anlässlich eines anderen Rufes teils solche Verbesserungen gewährt, teils solche Zusicherungen gemacht, dass ich, wenn Letztere erst umgesetzt worden wären, durch das, was ich unmittelbar von Seiten der Regierung beziehe, noch etwa 100 \Thaler{} besser stehen würde als in Berlin nach den gemachten Angeboten. Nehme ich nun hinzu, dass erstens der Aufenthalt in Berlin gewiss kostspieliger ist als der hiesige, und zweitens, dass mir hier von Anfang an ein sehr bedeutendes Witwengehalt (300 \Thaler{} Kassenmünze) zugesichert ist, das, falls ich sterbe, ohne eine Witwe zu hinterlassen, auf meine noch nicht erwachsenen Kinder übergeht: so würde ich es gegenüber unserer Regierung jetzt nicht gut verantworten können[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Die Handschrift hat \textls[120]{könnte}.]}\endgroup], wenn ich darauf bestünde, G[öttingen] zu verlassen, um mich in gewisser Hinsicht zu verschlechtern. \textls[120]{Diese} Schwierigkeiten würden sich aber nach den Hinweisen, die Sie mir gegeben haben, sowie zweitens bei der Langsamkeit, mit der, wie ich fürchte, die oben angedeuteten Zusicherungen (Bau unserer neuen Sternwarte) in Erfüllung gehen werden, nach einiger Zeit wohl beheben lassen, wobei vielleicht gerade diese Langsamkeit einen Teil meiner Rechtfertigung ausmachen würde. Ich muss hinzufügen, dass die praktisch-astronomischen Beschäftigungen zwar einen ungemein hohen Reiz für mich haben, indes immer nur einen viel geringeren als die theoretischen Arbeiten.

Eine zweite Schwierigkeit liegt in meinen persönlichen Familienverhältnissen[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{\textsc{Gauss} war damals mit \textsc{Minna Waldeck}, seiner späteren zweiten Ehefrau, verlobt. Vgl. \textit{Carl Friedrich Gauss und die Seinen}, hrsg. von \textsc{Heinrich Mack}, Braunschweig 1927, S. 65\,ff.]}\endgroup]. Es ist mir peinlich, da Sie mich hinsichtlich meiner Denkart gar nicht kennen, nicht zu wissen, ob Sie meiner Aufrichtigkeit glauben werden, wenn ich versichere, dass nach aller menschlichen Wahrscheinlichkeit diese Verhältnisse, die ich freilich nicht näher berühren kann, meiner Trennung von Göttingen durchaus nicht absolut im Wege stehen, sondern vielmehr nach einiger Zeit vielleicht sogar dazu beitragen werden. Es \textls[120]{kann} sein, dass dieser Zeitpunkt \textls[120]{sehr bald} eintritt; aber ich würde zu viel aufs Spiel setzen, wenn ich schon jetzt die Entscheidung wagen wollte.

Bei dem hohen Reiz, den die Lage in B[erlin] für mich persönlich haben
\clearpage\SourceLeaf{331}\HistoricalHead{322}{L}{VARIA.}
\noindent würde, werden Sie mir leicht glauben, dass ich, wenn Sie jetzt keine entscheidende Antwort verlangen und mir weiterhin Ihre gütige Gesinnung bewahren, ich alles, was ich kann und darf, tun werde, um mir die Erfüllung meiner Wünsche vorzubereiten.

Sehr schmeichelhaft würde es nicht nur für mich sein, sondern es würde schon zu einer Art Band zwischen mir und der Akademie werden, wenn diese \textls[120]{einstweilen} mich als ihr auswärtiges Mitglied aufzunehmen geneigt wäre.

Empfangen Sie nochmals den Ausdruck meiner höchsten Verehrung und des lebhaftesten Dankes von

\medskip
\noindent\hspace*{.45\linewidth}Eurer Exzellenz\par
\noindent\hspace*{.6\linewidth}untertänigstem Diener\par
\noindent\hspace*{\parindent}Göttingen, den 24. Mai 1810.\hfill C. F. \textsc{Gauss}.\par

\bigskip\bigskip
\begingroup\small
\begin{center}BEMERKUNG.\end{center}
Der vorstehende Brief, dessen Original sich in der Sammlung \textsc{Darmstädter} der Staatsbibliothek zu Berlin befindet (das \textsc{Gauss}archiv besitzt eine fotografische Nachbildung), stellt die Antwort von \textsc{Gauss} auf die beiden Briefe \textsc{Wilhelms} v. \textsc{Humboldt} vom 25. und 27. April 1810 dar, die in der Sammlung \textit{Briefe zwischen A. v. Humboldt und Gauss,} Leipzig 1877, als Nrn. 1 und 5, S. 3 bis 5 abgedruckt sind und deren Originale im \textsc{Gauss}archiv vorhanden sind.

Der Brief Nr. 5 vom 27. April 1810 ist von W. v. \textsc{Humboldt} eigenhändig geschrieben, während der vom 25. April (Nr. 4), die »Inlage« des ersteren, das offizielle Schreiben der »Sektion für den öffentlichen Unterricht im Ministerio des Innern«, von der Hand eines Kanzlisten geschrieben und von \textsc{Humboldt} nur unterzeichnet ist. --- In dem Abdruck des Briefes Nr. 5, a. a. O., S. 4, 5, finden sich mehrere Abweichungen von d\SourceUncertain{e}{\textperiodcentered}r Handschrift, die offenbar auf Lesefehlern beruhen und die, da sie den Sinn entstellen, hier berichtigt werden sollen.

Auf S. 4 müssen die Zeilen 12, 13 des eigentlichen Brieftextes lauten:

\noindent»zu gewinnen, brauche ich nicht zu \textls[120]{rechtfertigen} [statt »entschuldigen«]\SourceUncertain{,}{.} er ist zu gerecht in jeder Rücksicht. \textls[120]{Aber} [statt »Meine«] Pflicht ist es, Ihnen zu sagen, warum«.

Auf S. 5 muss es in den Zeilen 14, 15 heißen:

\noindent an mich zu wenden. Sie können sicher überzeugt\SourceUncertain{'}{} sein, dass \textls[120]{was auch immer} [statt »es nie und nimmer«] geschehen könnte, \textls[120]{von mir} [statt »und nie«] geschehen würde. Doch«

und Zeile 22 derselben Seite:

\noindent»hochschätze, wäre es \textls[120]{mir} [statt »nie«] an sich unmöglich \textls[120]{anders zu reden} [statt »uneins zu werden«], und«\hfill\textsc{Brendel}.\quad\textsc{Schlesinger}.\par
\endgroup

\medskip
\begin{center}\rule{4cm}{0.4pt}\end{center}
\clearpage\endgroup

%% ---- begin parts/varia_43_nachtrag_kellner_332_334.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{332}\NoSourceHead\HistoricalFoot{}{41\textsuperscript{*}}
\vspace*{8\baselineskip}
\pdfbookmark[0]{Nachtrag zu der Nr. 29.}{de-div-varia_43_nachtrag_kellner_332_334-0}\hypertarget{de-div-varia_43_nachtrag_kellner_332_334-0}{}\zlabel{de-div-varia_43_nachtrag_kellner_332_334-0}\begin{center}\textbf{Nachtrag zu der Nr. 29.}\end{center}
\begin{center}\textsc{Gauss} an \textsc{Carl Kellner}.\quad Göttingen, 14. März 1850.\end{center}
\noindent\hspace*{10em}Wohlgeborener\\
\hspace*{10em}Hochzuverehrender Herr.\par
Ich darf wohl nicht länger aufschieben, Ihnen den ordnungsgemäßen Empfang des von Ihnen freundlicherweise hierher geschickten Okulars anzuzeigen, obwohl die Ursachen, die eine Verzögerung einer solchen Anzeige veranlasst haben, auch jetzt noch fortdauern. Ich beruhigte mich selbst über diese unwillkürliche Verzögerung etwas leichter, weil es mir wahrscheinlich ist, dass Sie von der richtigen Ankunft bereits auf indirekte Weise erfahren haben. Ich hatte nämlich H[er]rn Konfer[enz]rat \textsc{Schumacher} in Altona gelegentlich ein paar Worte über die Wirkung, soweit ich sie erprobt habe, geschrieben und schloss aus seiner Antwort, dass er sich vermutlich auch ein Probeexemplar von Ihnen kommen lassen werde.

Die Ursachen meiner verzögerten Antwort sind übrigens folgende. Ich ließ zuerst eine Fassung anfertigen, um Ihr Okular an das 6\,füßige \textsc{Merz}sche Fernrohr anschrauben zu können, und die Fertigstellung dieser Fassung zog sich mehr in die Länge, als ich erwartet hatte. Sodann ist unsere ungünstige Winterwitterung in diesem Jahr fast noch anhaltender gewesen, als ich es von einem früheren Jahr in Erinnerung habe, und sie dauert noch jetzt fort. Dazu gegen Ende des Winterhalbjahrs das Drängen vielerlei Geschäfte, die mir erst in den Ferien erst etwas mehr freie Zeit (obwohl auch diese schon im Voraus durch vielfach Zurückgestelltes belegt ist) gestatten werden.

So ist es gekommen, dass ich außer einer Probe an einem irdischen Gegenstand erst ein einziges Mal eine am Himmel habe vornehmen können, am
\clearpage\SourceLeaf{333}\HistoricalHead{324}{L}{VARIA.}
\noindent Mond, noch dazu unter ungünstigen Umständen, nämlich bei sehr hohem Stand und wallender Luft. Was ich gefunden habe, besteht in Folgendem: Das Okular vergrößert, an dieses Fernrohr angebracht, 96\,mal und steht also in dieser Hinsicht dem einen vorhandenen \textsc{Merz}schen Okular ganz gleich. In der Deutlichkeit und Farblosigkeit des Bildes habe ich keine entschiedene Ungleichheit bemerken können. Aber Ihr Okular hat ein Gesichtsfeld von \(27'\,30''\) Durchmesser, das \textsc{Merz}sche nur \(18'\,25''\). Es ist mithin die Fläche des Gesichtsfeldes bei Ihrem Okular mehr als doppelt so groß wie bei gleicher Vergrößerung bei dem \textsc{Merz}schen. Die Deutlichkeit des Sehens ist in Ihrem Okular bis zum Rand des Gesichtsfeldes, wenn nicht ganz, so doch gewiss fast ganz gleich gut. Dasselbe muss ich allerdings auch von dem \textsc{Merz}schen sagen; allein man darf wohl mit Sicherheit \textls[120]{voraussetzen}, dass, wenn bei letzterem ein Diaphragma von solcher Öffnung angebracht wäre, dass das Feld ebenfalls \(27'\,30''\) Durchmesser hätte, die Deutlichkeit u[nd] Farblosigkeit gegen den Rand hin eine bedeutende Abnahme zeigen würde.

Dies ist alles, was ich bisher über Ihr Okular sagen kann. Ich wünsche es für die \textls[120]{Sternwarte} zu behalten, wozu es übrigens \textls[120]{notwendig} ist, dass Sie mir eine förmliche Quittung schicken:
\begin{list}{}{\setlength{\leftmargin}{3em}\setlength{\topsep}{0pt}}\item[]»dass Sie für ein der Königl. Sternwarte z[u] G[öttingen] geliefertes\\
»orthosk[opisches] Okular den Preis mit .\ .\ .\ von mir ausbezahlt erhalten\\
»hätten.\end{list}
\noindent Falls Sie nicht eine andere Art der Einziehung dieses Preises vorziehen, habe ich dann auch nichts dagegen, dass Sie ihn per Postnachnahme erheben.

Später ließe sich vielleicht auch noch an eine weitere Verwendung Ihrer Einrichtung an anderen Instrumenten denken, namentlich bei solchen, wo ein sehr vergrößertes Gesichtsfeld besondere Wichtigkeit hat (also vor allem bei Kometensuchern).

Dass Sie übrigens die Zusammensetzung der Doppellinse zurzeit noch geheim halten, ist zwar etwas, wozu man Ihnen die Berechtigung nicht absprechen kann; ich bezweifle aber, dass es gerade zu Ihrem Vorteil gereicht. Denn erstens dürfte dadurch mancher eher zu Misstrauen bewogen werden, und zweitens kann es auch gar nicht schwer sein, diese Zusammensetzung herauszufinden, wenn man ein Exemplar besitzt, auch ohne die zusammengesetzte Linse zu trennen. In der Tat hatte ich selbst die Halbmesser
\clearpage\SourceLeaf{334}\HistoricalHead{325}{R}{GAUSS AN KELLNER.}
\noindent der 4 zugänglichen Flächen gleich nach dem Empfang gemessen, u[nd] ebenso die Brennweiten der beiden Linsen einzeln und die des Ganzen; ich wollte Ihnen die Zahlen zu beliebigem Vergleich schicken, kann aber das Blatt in diesem Augenblick nicht finden. Man wird nun leicht durch Rechnung bestimmen können, wie die zusammengesetzte Linse, wenn man jene Größen als gegeben betrachtet, an der Trennfläche gekrümmt sein muss, um die bestmögliche Wirkung zu erzielen. Für jetzt fehlt es mir dazu freilich an Zeit.

\noindent\hspace*{3em}Hochachtungsvoll verbleibe ich Ew. Wohlgeboren\par
\noindent\hfill ergebenster Diener\hspace*{7em}\par
\noindent\hspace*{3em}Göttingen, den 14. März 1850.\hfill C. F. \textsc{Gauss}.\hspace*{1em}\par

\bigskip\bigskip
\begin{center}BEMERKUNG.\end{center}
{\small Unter den im \textsc{Gauss}archiv befindlichen Briefen von \textsc{Gauss} »an unbekannte Empfänger« fand sich, nachdem die Nr. 29 der \textit{Varia} (siehe oben S. 149---151) bereits ausgedruckt war, eine von E. \textsc{Schering} angefertigte Abschrift des vorstehenden Briefes, der, da er die oben S. 150 unter [4.] aus dem Giessener Jahresbericht für 1849 wiedergegebene Stelle (mit einigen kleineren Abweichungen) enthält, aber auch seinem sonstigen Inhalt nach zweifellos an C. \textsc{Kellner} in Wetzlar gerichtet war. Über den Verbleib der Handschrift hat sich nichts feststellen lassen.\par
\noindent\hfill\textsc{Brendel}.\quad\textsc{Schlesinger}.\hspace*{1em}\par}

\vspace{6\baselineskip}
\begin{center}\rule{0.3\textwidth}{0.4pt}\end{center}
\clearpage\endgroup

%% ---- begin parts/varia_register_335_342.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{335}\NoSourceHead
\pdfbookmark[0]{Register zu den Varia.}{de-div-varia_register_335_342-0}\hypertarget{de-div-varia_register_335_342-0}{}\zlabel{de-div-varia_register_335_342-0}\begin{center}{\Large\textbf{Register zu den Varia.}}\end{center}

\noindent\hfill{\footnotesize\textbf{Seite}}

\noindent 1. \textls[200]{Aus dem Briefwechsel zwischen \textsc{Gauss} und \textsc{Hansen}}\dotfill 3

\noindent\hspace*{1.2em}\textsc{Hansen} an \textsc{Gauss}, 27. Nov. 1825\dotfill 3

\begingroup\leftskip=4em\noindent Über Kartenprojektionen.\quad Eine Stelle der \textit{Encyclop. Britannica}.\par\endgroup

\noindent\hspace*{1.2em}\textsc{Gauss} an \textsc{Hansen}, 11. Dez. 1825\dotfill 6

\begingroup\leftskip=4em\noindent Ähnlichkeit der kleinsten Teile bei Abbildung.\quad Höhere Rechenstufen.\quad Allgemeine Theorie der Flächen.\quad Metaphysik der Raumlehre.\par\endgroup

\medskip
\noindent 2. \textls[200]{Aufgabe}\dotfill 10

\begingroup\leftskip=4em\noindent Lösung eines Systems von Gleichungen.\par\endgroup

\medskip
\noindent 3. \textls[200]{Beziehungen zwischen den Summen der Zahlen und ihrer Würfel}\dotfill 11

\noindent\hspace*{1.2em}\textsc{Gauss} an \textsc{Schumacher}, 26. Sept. 1844\dotfill 11

\begingroup\leftskip=4em\noindent Beweis der Gleichung \((\Sigma a)^2=1+8+\cdots+(a-1)^3+a^3\).\par\endgroup

\noindent\hspace*{1.2em}\textsc{Schumacher} an \textsc{Gauss}, 12. April 1847\dotfill 12

\begingroup\leftskip=4em\noindent Über eine Bemerkung \textsc{Jacobis}.\par\endgroup

\medskip
\noindent 4. \textls[200]{\textsc{Euler}sche (magische) Quadrate}\dotfill 13

\noindent\hspace*{1.2em}\textsc{Schumacher} an \textsc{Gauss}, 12. März 1842\dotfill 13

\noindent\hspace*{1.2em}\textsc{Gauss} an \textsc{Schumacher}, 2. April 1842\dotfill 14

\begingroup\leftskip=4em\noindent \textsc{Euler}sche Quadrate aus 16 Elementen.\quad Ihr Verhältnis zu den magischen Quadraten.\par\endgroup

\noindent\hspace*{1.2em}\textsc{Schumacher} an \textsc{Gauss}, 5. April 1842\dotfill 15

\noindent\hspace*{1.2em}\textsc{Schumacher} an \textsc{Gauss}, 10. August 1842\dotfill 16

\begingroup\leftskip=4em\noindent Über Vermutungen \textsc{Clausens}.\par\endgroup

\medskip
\noindent 5. \textls[200]{Achtdamenproblem}\dotfill 19

\noindent\hspace*{1.2em}\textsc{Gauss} an \textsc{Schumacher}, 1. Sept. 1850\dotfill 19

\begingroup\leftskip=4em\noindent Formulierung der Aufgabe.\quad Findet 76 Lösungen.\par\endgroup

\noindent\hspace*{1.2em}\textsc{Schumacher} an \textsc{Gauss}, 4. Sept. 1850\dotfill 20

\noindent\hspace*{1.2em}\textsc{Gauss} an \textsc{Schumacher}, 12. Sept. 1850\dotfill 20

\begingroup\leftskip=4em\noindent Fragen der Symmetrie.\par\endgroup

\noindent\hspace*{1.2em}\textsc{Schumacher} an \textsc{Gauss}, 24. Sept. 1850\dotfill 21

\noindent\hspace*{1.2em}\textsc{Gauss} an \textsc{Schumacher}, 27. Sept. 1850\dotfill 22

\begingroup\leftskip=4em\noindent Arithmetisches Kriterium.\quad Anwendung komplexer Größen.\par\endgroup

\medskip
\noindent 6. \textls[200]{Interpolationsmethode für halbe Intervalle des Arguments}\dotfill 29

\begingroup\leftskip=4em\noindent Aus \textsc{Schumacher-Warnstorff}, \textit{Sammlung von Hülfstafeln}, 1845.\par\endgroup

\medskip
\noindent 7. \textls[200]{Mechanische Quadratur}\dotfill 31

\noindent\hspace*{1.2em}\textsc{Bessel} an \textsc{Gauss}, 10. Jan. 1816\dotfill 31

\noindent\hspace*{1.2em}\textsc{Gauss} an \textsc{Bessel}, 27. Jan. 1816\dotfill 31

\begingroup\leftskip=4em\noindent Anwendung auf die Störungen der Pallas.\par\endgroup
\clearpage\SourceLeaf{336}\HistoricalHead{327}{R}{REGISTER ZU DEN VARIA.}
\noindent\hangindent=2.5em\hangafter=1\makebox[2.5em][l]{8.}\textls[200]{Zu den \textsc{Weidenbach}schen Tafeln für den Unterschied der Logarithmen von Summe und Differenz zweier Zahlen}\dotfill\ 33\par
\noindent\hspace*{2.5em}\textsc{Gauss} an \textsc{Schumacher}, 4. März 1829\dotfill\ 33\par
\noindent\hspace*{2.5em}Vorwort zur \textsc{Weidenbach}schen Tafel\dotfill\ 35\par
\smallskip
\noindent\makebox[2.5em][l]{9.}\textls[200]{Praxis des numerischen Rechnens}\dotfill\ 37\par
\noindent\hspace*{2.5em}\textsc{Schumacher} an \textsc{Gauss}, 13. Nov. 1841\dotfill\ 37\par
\noindent\hspace*{2.5em}\textsc{Gauss} an \textsc{Schumacher}, 6. Jan. 1842\dotfill\ 37\par
\noindent\hspace*{6em}Nutzen der höheren Arithmetik beim Rechnen.\par
\smallskip
\noindent\hspace*{2.5em}\textsc{Gauss} an \textsc{Schumacher}, 3. Okt. 1844\dotfill\ 38\par
\noindent\hspace*{6em}Addieren und Subtrahieren von links nach rechts.\par
\smallskip
\noindent\hspace*{2.5em}\textsc{Schumacher} an \textsc{Gauss}, 30. Juni 1840\dotfill\ 39\par
\noindent\hspace*{6em}Über \textsc{Dase}.\par
\smallskip
\noindent\hspace*{2.5em}\textsc{Gauss} an \textsc{Schumacher}, 6. Juli 1840\dotfill\ 40\par
\noindent\hspace*{6em}Beweis, dass die \((4n+1)\)te Potenz einer Zahl dieselbe Einerziffer hat wie die Zahl selbst.\par
\smallskip
\noindent\hspace*{2.5em}\textsc{Gauss} an \textsc{Schumacher}, 10. April 1847\dotfill\ 41\par
\noindent\hspace*{6em}Über \textsc{Dase}.\quad Über taktmäßiges Zählen.\par
\smallskip
\noindent\hspace*{2.5em}\textsc{Gauss} an \textsc{Schumacher}, 16. April 1847\dotfill\ 42\par
\noindent\hspace*{6em}Über \textsc{Dase}.\quad Faktorentafeln.\par
\smallskip
\noindent\hspace*{2.5em}\textsc{Gauss} an \textsc{Zacharias Dase}, 7. Dez. 1850\dotfill\ 44\par
\noindent\hspace*{6em}Aus dem Vorwort zu \textsc{Dases} \textit{Faktorentafeln,} 1862.\par
\smallskip
\noindent\makebox[2.5em][l]{10.}\textls[200]{Drei Notizen zur Variationsrechnung}\dotfill\ 49\par
\noindent\hspace*{2.5em}Der homogene Korper der größten Anziehung\dotfill\ 49\par
\noindent\hspace*{6em}Behandlung von vier hierauf bezüglichen Aufgaben.\par
\noindent\hspace*{2.5em}Zur Variationsrechnung\dotfill\ 50\par
\noindent\hspace*{6em}Ableitung der Differentialgleichung für das Problem, \(\int nds\) zu einem Minimum zu machen.\par
\noindent\hspace*{2.5em}Aufgabe\dotfill\ 51\par
\noindent\hspace*{6em}Bestimmung der elastischen Kurve.\par
\smallskip
\noindent\makebox[2.5em][l]{11.}\textls[200]{Inhalt eines Vielecks von \(n\) Seiten}\dotfill\ 53\par
\noindent\hspace*{6em}Allgemeine Inhaltsformel, auch für sich durchsetzende Vielecke.\par
\smallskip
\noindent\makebox[2.5em][l]{12.}\textls[200]{Geometrische Aufgabe}\dotfill\ 54\par
\noindent\hspace*{2.5em}\textsc{Schumacher} an \textsc{Gauss}, 17. Okt. 1847\dotfill\ 54\par
\noindent\hspace*{6em}Problem der drei Schützen aus \textsc{Kastners} \textit{Geschichte der Mathematik.}\par
\noindent\hspace*{2.5em}\textsc{Gauss} an \textsc{Schumacher}, 21. Okt. 1847\dotfill\ 55\par
\noindent\hspace*{6em}Arithmetische Lösung der Aufgabe.\par
\smallskip
\noindent\makebox[2.5em][l]{13.}\textls[200]{Zur Metaphysik der Mathematik}\dotfill\ 57\par
\noindent\hspace*{6em}Größe, Zahl, Einheit.\quad Arithmetik, Geometrie.\quad Ganzes und Teil.\quad Die vier Spezies.\par
\smallskip
\noindent\makebox[2.5em][l]{14.}\textls[200]{Über Philosophen.}\quad\textls[200]{Schwerpunkt eines Körpers}\dotfill\ 62\par
\noindent\hspace*{2.5em}\textsc{Schumacher} an \textsc{Gauss}, 29. Okt. 1844\dotfill\ 62\par
\noindent\hspace*{6em}Über eine Stelle in \textsc{Wolfs} \textit{Anfangsgründen der Mathematik.}\par
\noindent\hspace*{2.5em}\textsc{Gauss} an \textsc{Schumacher}, 1. Nov. 1844\dotfill\ 62\par
\noindent\hspace*{6em}Verworrenheit in Begriffen und Definitionen bei manchen Philosophen.\par
\smallskip
\noindent\makebox[2.5em][l]{15.}\textls[200]{Mittelpunktsgleichung nach \textsc{Ulughbe} in Zeittertien}\dotfill\ 64\par
\noindent\hspace*{6em}Anwendung der Methode der kleinsten Quadrate im Jahre 1799.
\clearpage\SourceLeaf{337}\HistoricalHead{328}{L}{VARIA.}
\tolerance=9999\emergencystretch=6em
{\leftskip=1.8em\noindent\llap{\makebox[1.8em][l]{16.}}\textls[200]{Ein} \penalty0 \textls[200]{Brief} \penalty0 \textls[200]{an} \penalty0 \textls[200]{\textsc{Encke}.}\dotfill\ 69\par}
{\leftskip=1.8em\noindent\textsc{Gauss} an \textsc{Encke}, 9. Juli 1826\dotfill\ 69\par}
{\leftskip=4.5em\noindent Über das \textit{Supplementum theoriae combinationis observationum.} Schwierigkeit der Wahl der Bezeichnungen.\ \ Über \textsc{Dirichlet}.\par}
\smallskip
{\leftskip=1.8em\noindent\llap{\makebox[1.8em][l]{17.}}\textls[200]{Kindersterblichkeit}\dotfill\ 71\par}
{\leftskip=1.8em\noindent\textsc{Gauss} an \textsc{Schumacher}, 12. Juli 1847\dotfill\ 71\par}
{\leftskip=4.5em\noindent Formel für die Kindersterblichkeit.\par}
\smallskip
{\leftskip=1.8em\noindent\llap{\makebox[1.8em][l]{18.}}\textls[200]{Schriftstücke} \penalty0 \textls[200]{zu} \penalty0 \textls[200]{den} \penalty0 \textls[200]{trigonometrischen} \penalty0 \textls[200]{Messungen} \penalty0 \textls[200]{im} \penalty0 \textls[200]{Bremischen}\dotfill\ 73\par}
{\leftskip=1.8em\noindent Schreiben von W. \textsc{Olbers} an den Senat der Stadt Bremen\dotfill\ 73\par}
{\leftskip=1.8em\noindent\textsc{Gauss} an \textsc{Hoppenstedt}, 5. Febr. 1823\dotfill\ 78\par}
{\leftskip=4.5em\noindent Plan einer Verbindung der dänisch-hannoverschen Gradmessung mit der englisch-französischen.\par}
{\leftskip=1.8em\noindent An den Hohen Senat der freien Stadt Bremen\dotfill\ 80\par}
{\leftskip=4.5em\noindent Bericht über die im Jahre 1824 und früher zur Verbindung der verschiedenen Dreiecksmessungen ausgeführten Arbeiten.\par}
\smallskip
{\leftskip=1.8em\noindent\llap{\makebox[1.8em][l]{19.}}\textls[200]{Zwei} \penalty0 \textls[200]{Briefe} \penalty0 \textls[200]{von} \penalty0 \textls[200]{\textsc{Gauss}} \penalty0 \textls[200]{an} \penalty0 \textls[200]{\textsc{Joh. Georg Soldner}}\dotfill\ 88\par}
{\leftskip=4.5em\noindent Über die Verbindung mit den bayerischen Dreiecksmessungen.\par}
{\leftskip=1.8em\noindent\textsc{Gauss} an \textsc{Soldner}, 12. Nov. 1823\dotfill\ 88\par}
{\leftskip=1.8em\noindent\textsc{Gauss} an \textsc{Soldner}, 21. Jan. 1824\dotfill\ 92\par}
\smallskip
{\leftskip=1.8em\noindent\llap{\makebox[1.8em][l]{20.}}\textls[200]{Sechs} \penalty0 \textls[200]{Briefe} \penalty0 \textls[200]{an} \penalty0 \textls[200]{\textsc{Friedrich Wilhelm Spehr}} \penalty0 \textls[200]{über} \penalty0 \textls[200]{die} \penalty0 \textls[200]{Braunschweigische} \penalty0 \textls[200]{Landesvermessung} \penalty0 \textls[200]{1828—1832}\dotfill\ 96\par}
{\leftskip=4.5em\noindent Vermessungen Braunschweigischer Punkte und Anschluss an die benachbarten Dreiecke.\par}
{\leftskip=1.8em\noindent\textsc{Gauss} an \textsc{Spehr}, 18. Nov. 1828\dotfill\ 96\par}
{\leftskip=1.8em\noindent\textsc{Gauss} an \textsc{Spehr}, 4. April 1829\dotfill\ 99\par}
{\leftskip=1.8em\noindent\textsc{Gauss} an \textsc{Spehr}, 18. Juni 1829\dotfill\ 99\par}
{\leftskip=1.8em\noindent\textsc{Gauss} an \textsc{Spehr}, 9. Juni 1830\dotfill\ 101\par}
{\leftskip=1.8em\noindent\textsc{Gauss} an \textsc{Spehr}, 6. Dez. 1830\dotfill\ 104\par}
{\leftskip=1.8em\noindent\textsc{Gauss} an \textsc{Spehr}, 17. Febr. 1832\dotfill\ 107\par}
\smallskip
{\leftskip=1.8em\noindent\llap{\makebox[1.8em][l]{21.}}\textls[200]{Flächeninhalt} \penalty0 \textls[200]{des} \penalty0 \textls[200]{großen} \penalty0 \textls[200]{Ozeans} \penalty0 \textls[200]{und} \penalty0 \textls[200]{einiger} \penalty0 \textls[200]{Länder}\dotfill\ 108\par}
{\leftskip=4.5em\noindent Beiträge zu dem Werk von E. A. W. \textsc{von Zimmermann}, \textit{Australien und der Grosse Ocean.}\par}
\smallskip
{\leftskip=1.8em\noindent\llap{\makebox[1.8em][l]{22.}}\textls[200]{Über} \penalty0 \textls[200]{ein} \penalty0 \textls[200]{neues} \penalty0 \textls[200]{Hilfsmittel} \penalty0 \textls[200]{für} \penalty0 \textls[200]{die} \penalty0 \textls[200]{magnetischen} \penalty0 \textls[200]{Beobachtungen}\dotfill\ 109\par}
{\leftskip=4.5em\noindent Einleitung zu dem Festvortrag bei der Hundertjahrfeier der Göttinger Universität.\par}
\smallskip
{\leftskip=1.8em\noindent\llap{\makebox[1.8em][l]{23.}}\textls[200]{Auszug} \penalty0 \textls[200]{aus einer} \penalty0 \textls[200]{Abhandlung,} \penalty0 \textls[200]{mit} \penalty0 \textls[200]{einer} \penalty0 \textls[200]{neuen} \penalty0 \textls[200]{Theorie} \penalty0 \textls[200]{der} \penalty0 \textls[200]{Anziehungen} \penalty0 \textls[200]{eines} \penalty0 \textls[200]{homogenen} \penalty0 \textls[200]{Körpers} \penalty0 \textls[200]{von der} \penalty0 \textls[200]{Gestalt} \penalty0 \textls[200]{eines elliptischen} \penalty0 \textls[200]{Sphäroids:} \penalty0 \textls[200]{sie} \penalty0 \textls[200]{wird} \penalty0 \textls[200]{im} \penalty0 \textls[200]{2.} \penalty0 \textls[200]{Band} \penalty0 \textls[200]{der} \penalty0 \textls[200]{Nouveaux} \penalty0 \textls[200]{Memoires} \penalty0 \textls[200]{de} \penalty0 \textls[200]{la} \penalty0 \textls[200]{Societé} \penalty0 \textls[200]{royale} \penalty0 \textls[200]{de} \penalty0 \textls[200]{Göttingen} \penalty0 \textls[200]{erscheinen}\dotfill\ 110\par}
{\leftskip=4.5em\noindent Auszug für \textsc{Laplace} aus der Abhandlung über die Attraktion eines Sphäroids.\par}
\smallskip
{\leftskip=1.8em\noindent\llap{\makebox[1.8em][l]{24.}}\textls[200]{Zwei} \penalty0 \textls[200]{Briefe} \penalty0 \textls[200]{von} \penalty0 \textls[200]{\textsc{Gauss}} \penalty0 \textls[200]{an} \penalty0 \textls[200]{\textsc{Joh. Friedr. Benzenberg}}\dotfill\ 114\par}
{\leftskip=1.8em\noindent\textsc{Gauss} an \textsc{Benzenberg}, 25. Aug. 1830\dotfill\ 114\par}
{\leftskip=4.5em\noindent Über die \textsc{Dalton}sche Hypothese.\par}
{\leftskip=1.8em\noindent\textsc{Gauss} an \textsc{Benzenberg}, 27. Okt. 1830\dotfill\ 116\par}
{\leftskip=4.5em\noindent Kritik einer Schrift von \textsc{Benzenberg}.\par}
\smallskip
{\leftskip=1.8em\noindent\llap{\makebox[1.8em][l]{25.}}\textls[200]{Briefwechsel} \penalty0 \textls[200]{zwischen} \penalty0 \textls[200]{\textsc{Gauss}} \penalty0 \textls[200]{und} \penalty0 \textls[200]{\textsc{Karl August v. Steinheil}}\dotfill\ 117\par}
{\leftskip=1.8em\noindent\textsc{Steinheil} an \textsc{Gauss}, 3. Dez. 1835\dotfill\ 117\par}
{\leftskip=4.5em\noindent Magnetische Terminbeobachtungen in München.\par}
{\leftskip=1.8em\noindent\textsc{Gauss} an \textsc{Steinheil}, 20. Dez. 1835\dotfill\ 120\par}
{\leftskip=4.5em\noindent Induktionsbeobachtungen.\par}
\tolerance=1000\emergencystretch=3em
\clearpage\SourceLeaf{338}\HistoricalHead{329}{R}{REGISTER ZU DEN VARIA.}\HistoricalFoot{XII.}{42}
\tolerance=9999\emergencystretch=6em
\begingroup\setlength{\parindent}{0pt}\setlength{\parskip}{2pt plus 1pt}
{\leftskip=1.5em \textsc{Steinheil} an \textsc{Gauss}, 10. Febr. 1836\dotfill\makebox[2em][r]{124}\par}
{\leftskip=4em \rightskip=2em Galvanischer Telegraf. Neuer Induktor. Fernrohr mit veränderlichen Abständen der Objektivlinsen.\par}
{\leftskip=1.5em \textsc{Gauss} an \textsc{Steinheil}, 16. März 1836\dotfill\makebox[2em][r]{127}\par}
{\leftskip=4em \rightskip=2em Über \textsc{Steinheil}s Versuch, einen neuen Induktor herzustellen.\par}
{\leftskip=1.5em \textsc{Steinheil} an \textsc{Gauss}, 5. April 1836\dotfill\makebox[2em][r]{128}\par}
{\leftskip=1.5em \textsc{Steinheil} an \textsc{Gauss}, 18. Juni 1836\dotfill\makebox[2em][r]{130}\par}
{\leftskip=4em \rightskip=2em Galvanischer Telegraf nach Bogenhausen. Atmosphärische Elektrizität.\par}
{\leftskip=1.5em \textsc{Gauss} an \textsc{Steinheil}, 1. August 1836\dotfill\makebox[2em][r]{132}\par}
{\leftskip=4em \rightskip=2em Luftelektrizität. Magnetische Haupttermine.\par}
{\leftskip=1.5em \textsc{Gauss} an \textsc{Steinheil}, 28. August 1838\dotfill\makebox[2em][r]{135}\par}
{\leftskip=4em \rightskip=2em Galvanisches Leitvermögen der Erde.\par}
{\leftskip=1em \makebox[4.5em][l]{Anhang:}\textsc{Gauss} an \textsc{Schumacher}, 24. Juni 1836\dotfill\makebox[2em][r]{136}\par}
{\leftskip=5.5em \textsc{Gauss} an \textsc{Schumacher}, 31. Juli 1836\dotfill\makebox[2em][r]{136}\par}
{\leftskip=5.5em Berichtigung für die magnetischen Termine\dotfill\makebox[2em][r]{137}\par}
{\leftskip=5.5em \textsc{Schumacher} an \textsc{Gauss}, 5. Aug. 1836\dotfill\makebox[2em][r]{137}\par}
{\leftskip=5.5em \textsc{Gauss} an \textsc{Schumacher}, 17. Aug. 1836\dotfill\makebox[2em][r]{138}\par}
{\hangindent=1.5em\hangafter=1 26.\ \textls[120]{Ein} \penalty0 \textls[120]{Brief} \penalty0 \textls[120]{von} \penalty0 \textls[120]{\textsc{Gauss}} \penalty0 \textls[120]{an} \penalty0 \textls[120]{\textsc{Christopher Hansteen}}\dotfill\makebox[2em][r]{138}\par}
{\leftskip=1.5em \textsc{Gauss} an \textsc{Hansteen}, 29. Mai 1832\dotfill\makebox[2em][r]{138}\par}
{\leftskip=4em \rightskip=2em Verteilung des Erdmagnetismus auf der Erde. Einrichtung zu Intensitätsmessungen.\par}
{\hangindent=1.5em\hangafter=1 27.\ \textls[120]{\textsc{Gauss}} \penalty0 \textls[120]{an} \penalty0 \textls[120]{\textsc{Carl Ludwig Harding},} \penalty0 \textls[120]{28.} \penalty0 \textls[120]{Nov.} \penalty0 \textls[120]{1806}\dotfill\makebox[2em][r]{145}\par}
{\leftskip=4em \rightskip=2em Erster Ausblick auf die Theorie des Erdmagnetismus.\par}
{\hangindent=1.5em\hangafter=1 28.\ \textls[120]{Zwei} \penalty0 \textls[120]{Briefe} \penalty0 \textls[120]{von} \penalty0 \textls[120]{\textsc{Gauss}} \penalty0 \textls[120]{an} \penalty0 \textls[120]{\textsc{Johann Georg Repsold}} \penalty0 \textls[120]{in} \penalty0 \textls[120]{Hamburg}\dotfill\makebox[2em][r]{145}\par}
{\leftskip=4em \rightskip=2em Herstellung eines Doppelobjektivs (vgl. Werke XI 1, S. 135).\par}
{\leftskip=1.5em \textsc{Gauss} an \textsc{Repsold}, 30. Sept. 1807\dotfill\makebox[2em][r]{145}\par}
{\leftskip=1.5em \textsc{Gauss} an \textsc{Repsold}, 2. Sept. 1809\dotfill\makebox[2em][r]{147}\par}
{\hangindent=1.5em\hangafter=1 29.\ \textls[120]{Urteil} \penalty0 \textls[120]{über} \penalty0 \textls[120]{\textsc{Kellner}s} \penalty0 \textls[120]{orthoskopisches} \penalty0 \textls[120]{Okular}\dotfill\makebox[2em][r]{149}\par}
{\leftskip=1.5em \textsc{Gauss} an \textsc{Schumacher}, 22. Febr. 1850\dotfill\makebox[2em][r]{149}\par}
{\leftskip=1.5em \textsc{Carl Kellner} an \textsc{Gauss}, 12. März 1850\dotfill\makebox[2em][r]{149}\par}
{\leftskip=1.5em \textsc{Gauss} an \textsc{Kellner}, 14.—17. März 1850\dotfill\makebox[2em][r]{150}\par}
{\leftskip=4em \rightskip=2em Siehe den \textit{Nachtrag} weiter unten S. 320.\par}
{\leftskip=1.5em \textsc{Carl Kellner} an \textsc{Gauss}, 19. März 1850\dotfill\makebox[2em][r]{150}\par}
{\leftskip=1.5em \textsc{Carl Kellner} an \textsc{Gauss}, 13. Mai 1850\dotfill\makebox[2em][r]{150}\par}
{\hangindent=1.5em\hangafter=1 30.\ \textls[120]{Schreiben} \penalty0 \textls[120]{des} \penalty0 \textls[120]{Herrn} \penalty0 \textls[120]{Ministerialrats} \penalty0 \textls[120]{v.} \penalty0 \textls[120]{\textsc{Steinheil}} \penalty0 \textls[120]{an} \penalty0 \textls[120]{den} \penalty0 \textls[120]{Herausgeber} \penalty0 \textls[120]{der} \penalty0 \textls[120]{Astronomischen} \penalty0 \textls[120]{Nachrichten}\dotfill\makebox[2em][r]{151}\par}
{\leftskip=4em \rightskip=2em Über ein \textsc{Gauss}sches achromatisches Objektiv (vgl. Werke XI 1, S. 135).\par}
{\hangindent=1.5em\hangafter=1 31.\ \textls[120]{Ein} \penalty0 \textls[120]{Brief} \penalty0 \textls[120]{von} \penalty0 \textls[120]{\textsc{Gauss}} \penalty0 \textls[120]{an} \penalty0 \textls[120]{\textsc{Adolf}} \penalty0 \textls[120]{und} \penalty0 \textls[120]{\textsc{Georg Repsold}} \penalty0 \textls[120]{in} \penalty0 \textls[120]{Hamburg}, 23. Sept. 1836\dotfill\makebox[2em][r]{153}\par}
{\leftskip=4em \rightskip=2em Normalpfunde. \textsc{Repsold}sche Waage (vgl. Werke XI 1, S. 3 f.).\par}
{\hangindent=1.5em\hangafter=1 32.\ \textls[120]{Deutscher} \penalty0 \textls[120]{Entwurf} \penalty0 \textls[120]{der} \penalty0 \textls[120]{Einleitung} \penalty0 \textls[120]{zur} \penalty0 \textls[120]{Theoria} \penalty0 \textls[120]{motus} \penalty0 \textls[120]{corporum} \penalty0 \textls[120]{coelestium}\dotfill\makebox[2em][r]{156}\par}
{\hangindent=1.5em\hangafter=1 33.\ \textls[120]{Zusatz} \penalty0 \textls[120]{zu} \penalty0 \textls[120]{der} \penalty0 \textls[120]{Abhandlung} \penalty0 \textls[120]{»Summarische} \penalty0 \textls[120]{Übersicht} \penalty0 \textls[120]{der} \penalty0 \textls[120]{zur} \penalty0 \textls[120]{Bestimmung} \penalty0 \textls[120]{der} \penalty0 \textls[120]{Bahnen} \penalty0 \textls[120]{der} \penalty0 \textls[120]{beiden} \penalty0 \textls[120]{neuen} \penalty0 \textls[120]{Hauptplaneten} \penalty0 \textls[120]{angewandten} \penalty0 \textls[120]{Methoden«}\dotfill\makebox[2em][r]{163}\par}
{\leftskip=4em \rightskip=2em Einige in dieser Abhandlung (Werke VI, S. 148) nicht abgedruckte Formeln zur theoretischen Astronomie.\par}
{\hangindent=1.5em\hangafter=1 34.\ \textls[120]{Über} \penalty0 \textls[120]{einen} \penalty0 \textls[120]{Brief} \penalty0 \textls[120]{von} \penalty0 \textls[120]{\textsc{Gauss}} \penalty0 \textls[120]{an} \penalty0 \textls[120]{J.} \penalty0 \textls[120]{\textsc{Bertrand},} \penalty0 \textls[120]{betreffend} \penalty0 \textls[120]{eine} \penalty0 \textls[120]{Stelle} \penalty0 \textls[120]{in} \penalty0 \textls[120]{der} \penalty0 \textls[120]{Theoria} \penalty0 \textls[120]{motus}\dotfill\makebox[2em][r]{165}\par}
{\leftskip=4em \rightskip=2em \textsc{Gauss} verwahrt sich gegen eine angebliche Unrichtigkeit in der \textit{Theoria motus}, art. 160.\par}
\endgroup
\tolerance=1000\emergencystretch=3em
\clearpage\SourceLeaf{339}\HistoricalHead{330}{L}{VARIA.}
\noindent\hangindent=2em\hangafter=1\makebox[2em][l]{\SourceUncertain{35}{85}.}\textls[200]{Ein Brief von \textsc{Gauss} an W. v. \textsc{Struve},} 2. März 1820\nobreak\dotfill\nobreak\,167

\noindent\hangindent=5em\hangafter=1\hspace*{5em}Über die gemeinsame Beobachtung von Mondkulminationen zur Bestimmung des Längenunterschiedes verschiedener Sternwarten (vgl. Werke VI, S. 441, 443).

\smallskip
\noindent\hangindent=2em\hangafter=1\makebox[2em][l]{36.}\textls[200]{Prüfung eines von dem Herrn Uhrmacher I. C. \textsc{Hanneke} zu Bremerlehe angefertigten Chronometers}\nobreak\dotfill\nobreak\,170

\smallskip
\noindent\hangindent=2em\hangafter=1\makebox[2em][l]{37.}\textls[200]{Über den d'\textsc{Angos}schen Kometen}\nobreak\dotfill\nobreak\,172

\noindent\hangindent=5em\hangafter=1\hspace*{5em}\SourceUncertain{Uber}{Über} den Nachweis der Erdichtung von d'\textsc{Angos} Kometenbeobachtungen.

\noindent\hangindent=2em\hangafter=1\hspace*{2em}\textsc{Gauss} an \textsc{Schumacher}, 30. Mai 1846\nobreak\dotfill\nobreak\,172

\noindent\hangindent=2em\hangafter=1\hspace*{2em}Schreiben des Herrn C. \textsc{Behrmann} an den Herausgeber der Astron. Nachrichten\nobreak\dotfill\nobreak\,173

\smallskip
\noindent\hangindent=2em\hangafter=1\makebox[2em][l]{38.}\textls[200]{Astronomische Antrittsvorlesung}\nobreak\dotfill\nobreak\,177

\smallskip
\noindent\hangindent=2em\hangafter=1\makebox[2em][l]{39.}\textls[200]{\textsc{Gauss} an \textsc{Encke},} 25. Febr. 1819\nobreak\dotfill\nobreak\,200

\noindent\hangindent=5em\hangafter=1\hspace*{5em}Über den wahrscheinlichen Beobachtungsfehler.

\smallskip
\noindent\hangindent=2em\hangafter=1\makebox[2em][l]{40.}\textls[200]{Zwei Briefe an \textsc{Jakob Friedrich Fries}}\nobreak\dotfill\nobreak\,201

\noindent\hangindent=2em\hangafter=1\hspace*{2em}\textsc{Wilhelm Weber} an \textsc{Fries}, 12. Febr. 1841\nobreak\dotfill\nobreak\,201

\noindent\hangindent=5em\hangafter=1\hspace*{5em}\textsc{Gauss}' Ansichten über fehlerhafte und richtige Anwendung der Wahrscheinlichkeitsrechnung.

\noindent\hangindent=2em\hangafter=1\hspace*{2em}\textsc{Gauss} an \textsc{Fries}, 11. Mai 1841\nobreak\dotfill\nobreak\,204

\noindent\hangindent=5em\hangafter=1\hspace*{5em}Über Philosophen.\quad Vermeintlicher Mondvulkan (vgl. Werke VI, S. 436).

\smallskip
\noindent\hangindent=2em\hangafter=1\makebox[2em][l]{41.}\textls[200]{Ein Brief von \textsc{Gauss} an \textsc{Joh. Chr. Ludwig Hellwig}}\nobreak\dotfill\nobreak\,206

\noindent\hangindent=2em\hangafter=1\hspace*{2em}\textsc{Gauss} an \textsc{Hellwig}, 28. Juli 1800\nobreak\dotfill\nobreak\,207

\noindent\hangindent=5em\hangafter=1\hspace*{5em}Vollständige Lösung einer arithmetischen Aufgabe aus \textsc{Uflakker}s \textit{Exempelbuch}.

\smallskip
\noindent\hangindent=2em\hangafter=1\makebox[2em][l]{42.}\textls[200]{Preisaufgaben}\nobreak\dotfill\nobreak\,218

\noindent\hangindent=2em\hangafter=1\hspace*{2em}\textls[200]{Für die Philosophische Fakultät}\nobreak\dotfill\nobreak\,218

\noindent\hangindent=2em\hangafter=1\hspace*{2em}\textsc{Gauss} an \textsc{Schumacher}, 25. Jan. 1842\nobreak\dotfill\nobreak\,218

\noindent\hangindent=2em\hangafter=1\hspace*{2em}\textsc{Gauss} an \textsc{Schumacher}, 8. April 1842\nobreak\dotfill\nobreak\,219

\noindent\hangindent=2em\hangafter=1\hspace*{2em}\textsc{Gauss} an \textsc{Schumacher}, 17. April 1849\nobreak\dotfill\nobreak\,219

\noindent\hangindent=2em\hangafter=1\hspace*{2em}Von \textsc{Gauss} vorgeschlagene Preisaufgaben\nobreak\dotfill\nobreak\,220

\noindent\hangindent=5em\hangafter=1\hspace*{5em}Aus den Jahren 1830, 1834, 1842, 1849.

\smallskip
\noindent\hangindent=2em\hangafter=1\hspace*{2em}\textls[200]{Für die Gesellschaft der Wissenschaften}\nobreak\dotfill\nobreak\,222

\noindent\hangindent=2em\hangafter=1\hspace*{2em}Vorschläge von 1819 Okt. 7\nobreak\dotfill\nobreak\,222

\noindent\hangindent=2em\hangafter=1\hspace*{2em}\textsc{Gauss} an \textsc{Olbers}, 31. Jan. 1829\nobreak\dotfill\nobreak\,223

\noindent\hangindent=2em\hangafter=1\hspace*{2em}\textsc{Gauss} an W. v. \textsc{Struve}, 14. Aug. 1843\nobreak\dotfill\nobreak\,224

\noindent\hangindent=2em\hangafter=1\hspace*{2em}Für November 1843\nobreak\dotfill\nobreak\,225

\noindent\hangindent=2em\hangafter=1\hspace*{2em}Für November 1855\nobreak\dotfill\nobreak\,226

\smallskip
\noindent\hangindent=2em\hangafter=1\makebox[2em][l]{43.}\textls[200]{Nachträge zu den gedruckten Briefwechseln}\nobreak\dotfill\nobreak\,228

\noindent\hangindent=4em\hangafter=1\hspace*{2em}\makebox[1.5em][r]{I.}\ \textls[200]{Zum Briefwechsel \textsc{Gauss-Bessel}}\nobreak\dotfill\nobreak\,228

\noindent\hangindent=4em\hangafter=1\hspace*{4em}\textsc{Gauss} an \textsc{Bessel}, 28. Okt. 1843\nobreak\dotfill\nobreak\,228

\noindent\hangindent=7em\hangafter=1\hspace*{7em}Über Uranusbeobachtungen \textsc{Goldschmidt}s.

\smallskip
\noindent\hangindent=4em\hangafter=1\hspace*{2em}\makebox[1.5em][r]{II.}\ \textls[200]{Zum Briefwechsel \textsc{Gauss-Wolfgang Bolyai}}\nobreak\dotfill\nobreak\,229

\noindent\hangindent=4em\hangafter=1\hspace*{4em}\textsc{Gauss} an \textsc{Bolyai}, 18. Juli 1798\nobreak\dotfill\nobreak\,229

\noindent\hangindent=7em\hangafter=1\hspace*{7em}Über die Physikalische Gesellschaft.

\noindent\hangindent=4em\hangafter=1\hspace*{4em}\textsc{Gauss} an \textsc{Bolyai}, o. D.\nobreak\dotfill\nobreak\,230

\noindent\hangindent=4em\hangafter=1\hspace*{4em}\textsc{Gauss} an \textsc{Bolyai}, 11. März 1799\nobreak\dotfill\nobreak\,230

\noindent\hangindent=4em\hangafter=1\hspace*{4em}\textsc{Gauss} an \textsc{Bolyai}, 5. April 1799\nobreak\dotfill\nobreak\,231

\noindent\hangindent=7em\hangafter=1\hspace*{7em}Eine Kommission für Hofrat \textsc{Zimmermann}.
\clearpage\SourceLeaf{340}\HistoricalHead{331}{R}{REGISTER ZU DEN VARIA.}\HistoricalFoot{}{42*}
\noindent III. \textls[120]{Zum Briefwechsel \textsc{Gauss-Olbers}}\dotfill 234

\noindent\hspace*{1.5em}\textsc{Gauss} an \textsc{Olbers}, 12. März 1811\dotfill 234

\noindent\hangindent=4em\hangafter=0 Störungen der Pallas.\quad Sternbedeckung und andere Beobachtungen.

\noindent\hspace*{1.5em}\textsc{Gauss} an \textsc{Olbers}, 20. März 1812\dotfill 236

\noindent\hangindent=4em\hangafter=0 Die Tafeln für \(\log\Pi z\) und \(\Psi z\).\quad Störungen des Pallas.\quad Kuppel der Sternwarte.

\noindent\hspace*{1.5em}\textsc{Gauss} an \textsc{Olbers}, 31. März 1812\dotfill 241

\noindent\hangindent=4em\hangafter=0 Elemente der Pallas.\quad Über 61 Cygni.

\noindent\hspace*{1.5em}\textsc{Gauss} an \textsc{Olbers}, 20. April 1812\dotfill 245

\noindent\hangindent=4em\hangafter=0 Pallas und Juno.\quad Methode der kleinsten Quadrate.

\noindent\hspace*{1.5em}\textsc{Gauss} an \textsc{Olbers}, 25. Mai 1812\dotfill 249

\noindent\hangindent=4em\hangafter=0 Ephemeride von Pallas und Juno.\quad Pallasstörungen.\quad Tafel für \(\log\Pi z\) und \(\Psi z\).

\noindent\hspace*{1.5em}\textsc{Gauss} an \textsc{Olbers}, 6.—11. Sept. 1812\dotfill 251

\noindent\hangindent=4em\hangafter=0 Pallas und Juno.\quad Erdmagnetismus.\quad Kometenbeobachtung.

\noindent IV. \textls[120]{Zum Briefwechsel \textsc{Gauss-Schumacher}}\dotfill 256

\noindent\hspace*{1.5em}\textsc{Gauss} an \textsc{Schumacher}, 3. Nov. 1823\dotfill 256

\noindent\hangindent=4em\hangafter=0 Geldsendung.

\noindent\hspace*{1.5em}\textsc{Gauss} an \textsc{Schumacher}, 23. Dez. 1824\dotfill 256

\noindent\hangindent=4em\hangafter=0 Über den jungen \textsc{Clausen}.

\noindent\hspace*{1.5em}\textsc{Gauss} an \textsc{Schumacher}, 23. Juni 1825\dotfill 259

\noindent\hangindent=4em\hangafter=0 Landesvermessung.

\noindent\hspace*{1.5em}\textsc{Gauss} an \textsc{Schumacher}, 20. Jan. 1830\dotfill 260

\noindent\hangindent=4em\hangafter=0 Armbandinschrift.\quad \textsc{Brown}sche Bewegungen.\quad Darstellung der Resultate geodätischer Messungen.

\noindent\hspace*{1.5em}\textsc{Gauss} an \textsc{Schumacher}, 3. Sept. 1830\dotfill 263

\noindent\hangindent=4em\hangafter=0 Uber \textsc{Eugen Gauss}.

\noindent\hspace*{1.5em}\textsc{Gauss} an \textsc{Schumacher}, 6. Mai 1836\dotfill 264

\noindent\hangindent=4em\hangafter=0 Über \textsc{Peters}' magnetische Probebeobachtungen.

\noindent\hspace*{1.5em}\textsc{Schumacher} an \textsc{Gauss}, 22. Sept. 1836\dotfill 267

\noindent\hangindent=4em\hangafter=0 Eine geometrische Konstruktion von \textsc{Rümcker}.

\noindent\hspace*{1.5em}\textsc{Gauss} an \textsc{Schumacher}, 28. Sept. 1836\dotfill 268

\noindent\hangindent=4em\hangafter=0 Über den Satz von \textsc{Rümcker}.

\noindent\hspace*{1.5em}\textsc{Schumacher} an \textsc{Gauss}, 5. Jan. 1838\dotfill 269

\noindent\hangindent=4em\hangafter=0 Streit zwischen \textsc{Bessel} und \textsc{Encke}.

\noindent\hspace*{1.5em}\textsc{Schumacher} an \textsc{Gauss}, 8. Jan. 1838\dotfill 270

\noindent\hangindent=4em\hangafter=0 Desgl.

\noindent\hspace*{1.5em}\textsc{Gauss} an \textsc{Schumacher}, 15. Jan. 1838\dotfill 271

\noindent\hangindent=4em\hangafter=0 Desgl.

\noindent\hspace*{1.5em}\textsc{Schumacher} an \textsc{Gauss}, 28. März 1838\dotfill 271

\noindent\hangindent=4em\hangafter=0 Desgl.

\noindent\hspace*{1.5em}\textsc{Gauss} an \textsc{Schumacher}, 30. März 1838\dotfill 273

\noindent\hangindent=4em\hangafter=0 Desgl.\quad \textsc{Argelanders} Arbeit über Bewegung der Sterne.\quad \textsc{Ewald} und \textsc{Weber}.

\noindent\hspace*{1.5em}\textsc{Schumacher} an \textsc{Gauss}, 5. April 1838\dotfill 275

\noindent\hangindent=4em\hangafter=0 Streit \textsc{Bessel-Encke}.

\noindent\hspace*{1.5em}\textsc{Gauss} an \textsc{Schumacher}, 18. April 1838\dotfill 278

\noindent\hangindent=4em\hangafter=0 Erkundigung über \textsc{Dove} und \textsc{Kämtz}.

\noindent\hspace*{1.5em}\textsc{Schumacher} an \textsc{Gauss}, 25. Aug. 1838\dotfill 278

\noindent\hangindent=4em\hangafter=0 Honorarangebot \textsc{Cottas}.
\clearpage\SourceLeaf{341}\HistoricalHead{332}{L}{VARIA.}
\noindent\textsc{Gauss} an \textsc{Schumacher}, 28. Aug. 1838\dotfill\SourceUncertain{279}{278}\par
{\leftskip=3em\noindent Desgl.\par}
\noindent\textsc{Schumacher} an \textsc{Gauss}, 2. Sept. 1838\dotfill 280\par
{\leftskip=3em\noindent Desgl.\par}
\noindent\textsc{Gauss} an \textsc{Schumacher}, 7. März 1839\dotfill 280\par
{\leftskip=3em\noindent Über \textsc{Peters} und \textsc{Sartorius}.\par}
\noindent\textsc{Gauss} an \textsc{Schumacher}, 13. April 1840\dotfill 281\par
{\leftskip=3em\noindent \textsc{Repsolds} Inklinatorium.\quad Vertikalkraft-Magnetometer.\quad Porträt für \textsc{Struve}.\par}
\noindent\textsc{Gauss} an \textsc{Schumacher}, 20. Juni 1840\dotfill 283\par
{\leftskip=3em\noindent \textsc{Clausens} Beweis des Fundamentalsatzes der Algebra.\quad Inklinationsbeobachtungen.\quad Kometensucher.\par}
\noindent\textsc{Schumacher} an \textsc{Gauss}, 26. Sept. 1842\dotfill 285\par
{\leftskip=3em\noindent Streit \textsc{Lamont-Weber}.\par}
\noindent\textsc{Gauss} an \textsc{Schumacher}, 12. Okt. 1842\dotfill 286\par
{\leftskip=3em\noindent Desgl. Über \textsc{Littrow} und \textsc{Kreil}.\par}
\noindent\textsc{Schumacher} an \textsc{Gauss}, 4. Dez. 1842\dotfill 287\par
{\leftskip=3em\noindent Streit \textsc{Lamont-Weber}.\par}
\noindent\textsc{Gauss} an \textsc{Schumacher}, 11. Dez. 1842\dotfill 287\par
{\leftskip=3em\noindent Desgl.\par}
\noindent\textsc{Schumacher} an \textsc{Gauss}, 14. Dez. 1842\dotfill 288\par
{\leftskip=3em\noindent Desgl.\par}
\noindent\textsc{Schumacher} an \textsc{Gauss}, 28. Dez. 1842\dotfill 288\par
{\leftskip=3em\noindent Desgl.\par}
\noindent\textsc{Schumacher} an \textsc{Gauss}, 29. Dez. 1842\dotfill 289\par
{\leftskip=3em\noindent Desgl.\par}
\noindent\textsc{Gauss} an \textsc{Schumacher}, 23. Jan. 1843\dotfill\SourceUncertain{289}{290}\par
{\leftskip=3em\noindent Desgl.\par}
\noindent\textsc{Schumacher} an \textsc{Gauss}, 8. Febr. 1843\dotfill 290\par
{\leftskip=3em\noindent Desgl.\par}
\noindent\textsc{Gauss} an \textsc{Schumacher}, \SourceUncertain{13}{18}. Febr. 1843\dotfill 290\par
{\leftskip=3em\noindent Desgl.\par}
\noindent\textsc{Schumacher} an \textsc{Gauss}, 15. Mai 1843\dotfill 291\par
{\leftskip=3em\noindent Desgl.\par}
\noindent\textsc{Gauss} an \textsc{Schumacher}, 1. April 1843\dotfill 292\par
{\leftskip=3em\noindent Abschätzung der Genauigkeit von Elementen.\par}
\noindent\textsc{Gauss} an \textsc{Schumacher}, 2. Jan. 1844\dotfill 294\par
{\leftskip=3em\noindent Berechnung einer Kometenbahn durch \textsc{Goldschmidt}.\par}
\noindent\textsc{Gauss} an \textsc{Schumacher}, 1. Juni 1844\dotfill 295\par
\noindent\textsc{Gauss} an \textsc{Schumacher}, 28. Juli 1844\dotfill 296\par
{\leftskip=3em\noindent Kometenbahn.\par}
\noindent\textsc{Gauss} an \textsc{Schumacher}, 8. Aug. 1844\dotfill 297\par
\noindent\textsc{Gauss} an \textsc{Schumacher}, 10. Aug. 1844\dotfill 297\par
\noindent\textsc{Gauss} an \textsc{Schumacher}, 18. Aug. 1844\dotfill 298\par
\noindent\textsc{Gauss} an \textsc{Schumacher}, 1. Sept. 1844\dotfill 298\par
\noindent\textsc{Gauss} an \textsc{Schumacher}, 3. Sept. 1844\dotfill 298\par
\noindent\textsc{Gauss} an \textsc{Schumacher}, 6. Sept. 1844\dotfill 298\par
\noindent\textsc{Gauss} an \textsc{Schumacher}, 15. Aug. 1847\dotfill 299
\clearpage\SourceLeaf{342}\HistoricalHead{333}{R}{REGISTER ZU DEN VARIA.}
\noindent\hspace*{2em}\textsc{Gauss} an \textsc{Schumacher}, 20. Jan. 1848\dotfill 300\par
\begingroup\leftskip=4.5em\noindent Beobachtung der Flora.\quad Persönliches.\par\endgroup
\noindent\hspace*{2em}\textsc{Gauss} an \textsc{Schumacher}, 31. Okt. 1848\dotfill 301\par
\begingroup\leftskip=4.5em\noindent Für die Erhaltung der Altonaer Sternwarte.\par\endgroup
\noindent\hspace*{2em}\textsc{Gauss} an \textsc{Schumacher}\SourceUncertain{.}{,} 8. Mai 1850\dotfill 302\par
\begingroup\leftskip=4.5em\noindent Über die Reduktion von Dreiecksmessungen.\par\endgroup
\noindent\hspace*{2em}\textsc{Schumacher} an C. A. F. \textsc{Peters}, 6. Juni 1850\dotfill 304\par
\begingroup\leftskip=4.5em\noindent Desgl.\par\endgroup
\medskip
\noindent\makebox[2em][r]{V.\ }\textls[120]{Zum Briefwechsel \textsc{Gauss}-\textsc{Dirichlet}}\dotfill 309\par
\noindent\hspace*{2em}\textsc{Gauss} an \textsc{Dirichlet}, 2. Nov. 1838\dotfill 309\par
\begingroup\leftskip=4.5em\noindent Über die Theorie der Anziehung.\quad Klassenanzahl quadratischer Formen.\quad Attraktion der Sphäroide.\par\endgroup
\medskip
\noindent\makebox[2em][r]{VI.\ }\textls[120]{Zum Briefwechsel \textsc{Gauss}-A. v. \textsc{Humboldt}}\dotfill 312\par
\noindent\hspace*{2em}\textsc{Gauss} an \textsc{Humboldt}, 13. Juni 1833\dotfill 312\par
\begingroup\leftskip=4.5em\noindent Über die Anfänge der Beschäftigung mit dem Erdmagnetismus.\quad Elektrische Telegraphie.\par\endgroup
\noindent\hspace*{2em}\textsc{Gauss} an \textsc{Humboldt}, 9. Juli 1845\dotfill 316\par
\begingroup\leftskip=4.5em\noindent Vorschlag für den Orden pour le mérite.\par\endgroup
\noindent\hspace*{2em}\textsc{Gauss} an \textsc{Humboldt}, 28. Febr. 1851\dotfill 317\par
\begingroup\leftskip=4.5em\noindent Ableben \textsc{Schumachers}, \textsc{Goldschmidts}, \textsc{Jacobis}.\quad Empfehlung \textsc{Eisensteins}.\par\endgroup
\medskip
\noindent\makebox[2em][r]{VII.\ }\textls[120]{Zum Briefwechsel \textsc{Gauss}-W. v. \textsc{Humboldt}}\dotfill 320\par
\noindent\hspace*{2em}\textsc{Gauss} an W. v. \textsc{Humboldt}, 24. Mai 1810\dotfill 320\par
\begingroup\leftskip=4.5em\noindent Über \textsc{Gauss}' erste Berufung nach Berlin.\par\endgroup
\medskip
\noindent\hspace*{0.3em}\textls[120]{Nachtrag zu der Nr.} 20\dotfill 323\par
\noindent\hspace*{2em}\textsc{Gauss} an \textsc{Kellner}, 14. März 1850\dotfill 323\par
\begingroup\leftskip=4.5em\noindent Über das orthoskopische Okular; Probe an irdischen Gegenständen und am Himmel. Zusammensetzung der Doppellinse.\par\endgroup
\clearpage\endgroup

%% ---- begin parts/atlas_title_344.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{344}\NoSourceHead
\pdfbookmark[0]{ATLAS DES ERDMAGNETISMUS NACH DEN ELEMENTEN DER THEORIE ENTWORFEN.}{de-div-atlas_title_344-0}\hypertarget{de-div-atlas_title_344-0}{}\zlabel{de-div-atlas_title_344-0}\begin{center}
{\fontsize{40}{46}\selectfont\textls[400]{ATLAS}}\par
\vspace{1.2\baselineskip}
{\large\textls[300]{DES}}\par
\vspace{1.2\baselineskip}
{\fontsize{34}{40}\selectfont ERDMAGNETISMUS}\par
\vspace{1\baselineskip}
{\large NACH DEN ELEMENTEN DER THEORIE ENTWORFEN.}\par
\vspace{1.5\baselineskip}
\rule[.5ex]{3em}{.3pt}\par
\vspace{2.5\baselineskip}
{\Large\textls[200]{SUPPLEMENT}}\par
\vspace{.6\baselineskip}
{\small ZU DEN}\par
\vspace{.4\baselineskip}
RESULTATEN AUS DEN BEOBACHTUNGEN DES MAGNETISCHEN VEREINS\par
UNTER MITWIRKUNG VON C. W. B. GOLDSCHMIDT\par
\vspace{.8\baselineskip}
{\small\textbf{HERAUSGEGEBEN}}\par
\vspace{.6\baselineskip}
{\small\textbf{VON}}\par
\vspace{.6\baselineskip}
{\LARGE CARL FRIEDRICH GAUSS}\par
\vspace{.6\baselineskip}
{\small\textbf{UND}}\par
\vspace{.6\baselineskip}
{\LARGE WILHELM WEBER.}\par
\vspace{5\baselineskip}
\rule{14em}{.8pt}\\[-.9\baselineskip]
\rule{14em}{.3pt}\par
\vspace{1\baselineskip}
{\Large\textls[250]{LEIPZIG,}}\par
\textls[150]{WEIDMANN'SCHE BUCHHANDLUNG.}\par
\vspace{.3\baselineskip}
{\footnotesize\textbf{LONDON: BLACK AND ARMSTRONG. --- PARIS: BROCKHAUS ET AVENARIUS. --- STOCKHOLM: FRITZE UND BAGGE. --- MAILAND: TENDLER UND SCHAEFER. --- ST. PETERSBURG: W. GRAEFF.}}\par
\vspace{.3\baselineskip}
\textls[250]{1840.}
\end{center}
\clearpage\endgroup

%% ---- begin parts/atlas_vorrede_346_347.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{346}\NoSourceHead\HistoricalFoot{XII.}{43}
\pdfbookmark[0]{Vorrede.}{de-div-atlas_vorrede_346_347-0}\hypertarget{de-div-atlas_vorrede_346_347-0}{}\zlabel{de-div-atlas_vorrede_346_347-0}\begin{center}\textbf{\textls[120]{Vorrede.}}\end{center}

Von welchem Gesichtspunkt aus ich den \textls[120]{numerischen} \textls[120]{Teil} meiner im dritten Jahrgang der Resultate des magnetischen Vereins bekanntgemachten \textit{Allgemeinen Theorie des Erdmagnetismus}[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Werke V, S. 119---193.]}\endgroup] von Anfang an selbst betrachtet habe, ist an verschiedenen Stellen jener Abhandlung ausgesprochen. Mein nächster Zweck war, die von allen früher eingeschlagenen Wegen ganz abweichende Methode zu erläutern: Von den numerischen Resultaten selbst erwartete ich nicht mehr als eine entfernte Annäherung, da der erste Versuch auf großenteils höchst dürftige und unzuverlässige Daten gegründet werden musste. Indessen hat der Erfolg meine Erwartungen weit übertroffen. Die in jener Schrift mitgeteilte[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Werke V, S. 158---161.]}\endgroup] und gegenwärtig mit neuen Erweiterungen wieder abgedruckte Tafel der Vergleiche zwischen den an mehr als hundert Orten aus allen Teilen der Erde gemachten Beobachtungen und der nach der Theorie geführten Rechnung bietet einen so hohen und allen berechtigten Erwartungen genügenden Grad von Übereinstimmung, dass man die Theorie als der Wahrheit sehr nahekommend betrachten darf und lebhaft wünschen muss, diese Theorie nicht bloß in den zwar inhaltsschweren, aber nicht unmittelbar zu den Sinnen sprechenden Zahlenelementen, sondern auch nach allen ihren Beziehungen für die ganze Erdoberfläche in einer \textls[120]{anschaulichen} Übersicht dargestellt zu sehen.

Mein verehrter Freund, Herr Professor \textsc{Weber}, der keine Aufopferung scheut, wo es gilt, der Wissenschaft einen Dienst zu leisten, unternahm es, eine solche Veranschaulichung durch eine Anzahl von Karten herzustellen, die in größter Vollständigkeit alle magnetischen Verhältnisse für die ganze Erd-
\clearpage\SourceLeaf{347}\HistoricalHead{338}{L}{ATLAS DES ERDMAGNETISMUS.}
\noindent oberfläche, so wie jene Theorie sie ergibt, graphisch darstellen. Er verband sich zu diesem Zweck mit Hrn. Doktor \textsc{Goldschmidt}, der mit nicht minder rühmlichem Eifer Rechnung und Zeichnung für die Karten I---IV\SourceUncertain{.}{,} IX, X, XV---XVIII ausgeführt hat. Auch muss die freundliche Mithilfe der Herren \textsc{Draschussof} und \textsc{Heine} dankbar erwähnt werden, die einen Teil der für die Karten VII und VIII nötigen Rechnungen übernommen haben, so wie Letzterer auch die Zeichnung der Karten V und VI besorgt hat. Die übrige, für die Blätter V---VIII nötige Arbeit, desgleichen die gesamte für die Blätter XI---XIV hatte Hr. Prof. \textsc{Weber} selbst auf sich genommen, ebenso wie die Anordnung und Überwachung des Drucks der Zahlentafeln; auch ist von ihm die ganze folgende Erklärung der Karten verfasst, mit Ausnahme der Paragraphen 21---25, die von Hrn. Doktor \textsc{Goldschmidt} stammen. Diese Erklärung erschöpft alles, was zum Verständnis der Karten und zur Beurteilung des Nutzens, den sie leisten können, nötig ist, so vollständig, dass mir nichts hinzuzufügen bleibt als der Wunsch, dass diese mühsame und verdienstvolle Arbeit bei den Freunden der Naturwissenschaften gerechte Anerkennung finden möge.

\medskip
\hspace*{2\parindent}\textls[120]{Göttingen im Mai 1840.}

\medskip
\begin{flushright}\textsc{Gauss}.\hspace*{4em}\end{flushright}
\clearpage\endgroup

%% ---- begin parts/atlas_erklaerung_348_414.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{348}\NoSourceHead\HistoricalFoot{}{43*}
\tolerance=9999\emergencystretch=6em
\pdfbookmark[0]{Erklärung der Karten und Zahlentafeln.}{de-div-atlas_erklaerung_348_414-0}\hypertarget{de-div-atlas_erklaerung_348_414-0}{}\zlabel{de-div-atlas_erklaerung_348_414-0}\begin{center}\textbf{Erklärung der Karten und Zahlentafeln.}\end{center}

\begin{center}§ 1.\quad \textls[120]{Einrichtung} \penalty0 \textls[120]{der} \penalty0 \textls[120]{Karten.}\end{center}

In den vorliegenden Karten ist die Oberfläche der Erde immer in \textls[120]{drei} \textls[120]{Abteilungen} zerlegt worden, deren \textls[120]{erste}, nach \textsc{Mercators} Projektion, den ganzen Erdgürtel zwischen \(70^0\) nördlicher und \(70^0\) südlicher Breite (den Meridian von Greenwich, von dem aus die Länge gerechnet wird, in der Mitte), die \textls[120]{zweite} und \textls[120]{dritte}, nach stereographischer Projektion, die nördliche und südliche Polargegend bis zum 65. Breitengrad darstellt. Die \textls[120]{erste} \penalty0 \textls[120]{Abteilung} ist für sich auf einer Tafel, die \textls[120]{zweite} \penalty0 \textls[120]{und} \penalty0 \textls[120]{dritte} \penalty0 \textls[120]{Abteilung} sind zusammen auf einer anderen; die \textls[120]{ganze} \penalty0 \textls[120]{Erdoberfläche} ist also auf zwei Tafeln gezeichnet. Auf diese Weise ist die Oberfläche der Erde \textls[120]{neunmal} dargestellt worden, um eine Übersicht zu geben:

{\leftskip=2.5em\noindent\llap{1)\ }von den \textls[120]{magnetischen} \penalty0 \textls[120]{Potenialen}[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Nach der von \textsc{Gauss} gegebenen Definition ist nicht \(\frac{V}{R}\), sondern \(-V\) das magnetische Potential; man liest in Bezug auf dieses Versehen \textsc{Weber}s auf S. 36 der Originalausgabe die folgende Bemerkung:]\par {\normalsize Im Text ist \(\frac{V}{R}\) immer mit dem Namen des in § 25 erklärten \textls[120]{magnetischen} \textls[120]{Potentials} bezeichnet worden; man verstehe darunter aber \(-V\), d.\,i. das Produkt von \(\frac{V}{R}\) mit dem Erdradius mit entgegengesetztem Vorzeichen. Siehe darüber \textls[120]{Resultate} 1839, S. 4, Art. 3 [Werke V, S. 199, 200] und vergleiche \textls[120]{Resultate} 1838, S. 8, Art. 4 [Werke V, S. 127, 128].}}\endgroup] \(\frac{V}{R}\), deren Bedeutung später erklärt werden wird (\textls[120]{Erste} \penalty0 \textls[120]{Karte} für die Werte von \(\frac{V}{R}\), Taf. I. II.);\par}

{\leftskip=2.5em\noindent\llap{2)\ }von der idealen Verteilung der \textls[120]{magnetischen} \penalty0 \textls[120]{Fluida} (\textls[120]{Zweite} \penalty0 \textls[120]{Karte}: Ideale Verteilung des Magnetismus auf der Erdoberfläche, Taf. III. IV.);\par}

{\leftskip=2.5em\noindent\llap{3)\ }4) und 5) von den \textls[120]{drei} \penalty0 \textls[120]{rechtwinkligen} Komponenten der magnetischen Kräfte (\textls[120]{Dritte} \penalty0 \textls[120]{Karte} für die berechneten Werte der nörd-\par}
\tolerance=1000\emergencystretch=3em
\clearpage\SourceLeaf{349}\HistoricalHead{340}{L}{ATLAS DES ERDMAGNETISMUS.}
\noindent\hangindent=2.2em\hangafter=0 lichen Intensität \(X\), Taf. V. VI. --- \textls[120]{Vierte Karte} für die berechneten Werte der westlichen Intensität \(Y\), Taf. VII. VIII. --- \textls[120]{Fünfte Karte} für die berechneten Werte der vertikalen Intensität \(Z\), Taf. IX. X.);

\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{6)}von der \textls[120]{horizontalen Intensität} (\textls[120]{Sechste Karte} für die berechneten Werte der horizontalen Intensität, Taf. XI. XII.);

\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{7)}von der \textls[120]{Deklination} durch die isogonischen Linien (\textls[120]{Siebente Karte} für die berechneten Werte der Deklination, Taf. XIII. XIV.);

\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{8)}von der \textls[120]{Inklination} durch die isoklinischen Linien (\textls[120]{Achte Karte} für die berechneten Werte der Inklination, Taf. XV. XVI.);

\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{9)}von der (ganzen) \textls[120]{Intensität} durch die isodynamischen Linien (\textls[120]{Neunte Karte} für die berechneten Werte der ganzen Intensität, Taf. XVII. XVIII.).

\bigskip\bigskip
\begin{center}§ 2.\quad\textls[120]{Magnetische Pole der Erde.}\end{center}
Bezeichnet man mit dem Namen der \textls[120]{magnetischen Pole der Erde} diejenigen Punkte der Erdoberfläche, an denen die horizontale magnetische Kraft verschwindet und an denen also die ganze magnetische Kraft nur vertikal sein kann, so gibt es nur \textls[120]{zwei} Pole, nämlich einen nördlichen und einen südlichen, jenen im Norden von Amerika

\noindent\hspace*{9.5em}\begin{tabular}{@{}r@{\,}l@{}}
\(73^0\) & \(35'\) N. Breite\\
\(264^0\) & \(21'\) Länge (östlich von Greenwich),
\end{tabular}

\noindent diesen im Süden von Van-Diemensland

\noindent\hspace*{9.5em}\begin{tabular}{@{}r@{\,}l@{}}
\(72^0\) & \(35'\) S. Breite,\\
\(152^0\) & \(30'\) Länge.
\end{tabular}

Ein durch beide Pole gehender größter Kreis schneidet den Äquator unter einem Winkel von \(75^0\,53'\) in \(25^0\,46'\) und \(205^0\,46'\) Länge; die sie verbindende Sehne überspannt \(161^0\,13'\); ein zu dieser Sehne paralleler Durchmesser schneidet die Erdoberfläche im Norden in \(75^0\,52'\) N. Breite, \(299^0\,32'\) Länge, im Süden in \(75^0\,52'\) S. Breite, \(119^0\,32'\) Länge. Man findet diese Pole sehr leicht in folgenden Karten: Taf. II. XII. XIV. XVI., wo sie durch die Gestalt der magnetischen Kurven sehr gut erkennbar sind; denn teils schneiden sich diese Kurven in ihnen, wie auf Taf. XIV., teils werden sie von den Kurven ringsum
\clearpage\SourceLeaf{350}\HistoricalHead{341}{R}{MAGNETISCHE POLE DER ERDE.}
\noindent eingeschlossen, wie auf Taf. II. XII. XVI. --- Nebenbei sei daran erinnert, dass diese Pole weder mit den Punkten der größten Anhäufung des Magnetismus, die auf Taf. IV., noch mit den Punkten der größten Intensität der magnetischen Kraft, die auf Taf. XVIII. besonders hervortreten, verwechselt werden dürfen. ---

Nach Kap[itän \textsc{James Clark}] Ross' Beobachtung[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{J. C. Ross, \textit{On the position of the north magnetic pole,} Philosophical Transactions of the Roy. Soc. 1834, Part. I, S. 47.]}\endgroup] liegt der nördliche magnetische Pol in
\[
70^0\,5'\ \text{N. Breite}\ \ 263^0\,14'\ \text{Länge,}
\]
\noindent also etwa \(3^0\,30'\) südlicher als auf unserer Karte, an einer Stelle, an der nach Taf. XVI. die Inklination \(1^0\,12'\) kleiner ist als am Pol. --- In der Nähe des südlichen magnetischen Pols fehlt es an Beobachtungen; jedoch wird durch eine Beobachtung in Hobarttown, dem am nächsten gelegenen Beobachtungsort, die Vermutung begründet, dass der südliche magnetische Pol etwa in der Gegend von
\[
66^0\ \text{S. Breite}\ \ 146^0\ \text{Länge}
\]
\noindent zu suchen ist, an einer Stelle, an der nach Taf. XVI. die Inklination \(4^0\,56'\) kleiner als am Pol ist.

»Von einigen Physikern\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{Resultate 1838, S. 14, 15 [Werke V, S. 134, 135].}\endgroup{} ist die Meinung aufgestellt worden, dass die Erde zwei magnetische Nordpole und zwei Südpole habe; es scheint aber nicht, dass zuvor der wesentlichsten Bedingung genügt und eine \textls[120]{präzise} Begriffsbestimmung gegeben worden sei, was man unter einem magnetischen Pol verstehen wolle. Wir werden mit dieser Benennung jeden Punkt der Erdoberfläche bezeichnen, an dem die horizontale Intensität \(=0\) ist: allgemein gesprochen ist dort die Inklination \(=90^0\); es ist aber auch der singuläre Fall (wenn er vorkäme) mit eingeschlossen, in dem die ganze Intensität \(=0\) ist. Wollte man diejenigen Stellen magnetische Pole nennen, an denen die ganze Intensität einen Maximalwert hat (d. i. einen größeren als ringsum in der nächsten Umgebung), so darf man nicht vergessen, dass dies etwas von jener Begriffsbestimmung ganz Verschiedenes ist, dass die letzteren Punkte mit jenen weder dem Ort noch der Anzahl nach in einem notwendigen Zusammenhang stehen und dass es zu Verwirrung führt, wenn ungleichartige Dinge mit demselben Namen benannt werden.«
\clearpage\SourceLeaf{351}\HistoricalHead{342}{L}{ATLAS DES ERDMAGNETISMUS.}
»Sehen wir von der wirklichen Beschaffenheit der Erde ab und fassen die Frage allgemein auf, so können allerdings mehr als zwei magnetische Pole existieren; es scheint aber noch nicht bemerkt worden zu sein, dass es, sobald z. B. zwei Nordpole vorhanden sind, zwischen ihnen notwendig noch einen dritten Punkt geben muss, der ebenfalls ein magnetischer Pol\SourceUncertain{,}{.} aber eigentlich weder ein Nordpol noch ein Südpol oder, wenn man lieber will, beides zugleich ist.«

Von den verschiedenen hiernach möglichen Fällen\ \ über die man die \textit{Allmeine Theorie des Erdmagnetismus} in den Resultaten 1838, S. 15 bis 18 [Werke V, S. 135---137] nachlesen möge) ist derjenige, in dem es nur einen nördlichen und einen südlichen magnetischen Pol gibt, der \textls[120]{einfachste}.

»Wir können behaupten\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Resultate 1838, S. 18 [Werke V, S. 137].}\endgroup, dass einigermaßen ins Große gehende Abweichungen vom Typus des einfachsten Falls auf der Erde nicht stattfinden. Lokale Abweichungen sind aber sehr wohl denkbar, wo sich dicht unter der Erdoberfläche magnetische Massen befinden, die zwar in einigermaßen beträchtlicher Entfernung keine merkliche Wirkung mehr ausüben, in der unmittelbaren Umgebung aber doch eine so starke, dass die in regelmäßiger Fortschreitung wirkende erdmagnetische Kraft davon ganz übertroffen und unkenntlich gemacht wird.«

\bigskip\bigskip
\begin{center}§ 3.\quad\textls[120]{Magnetische Achse der Erde}.\end{center}

»Wenngleich man\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{Resultate 1838, S. 44\SourceUncertain{.}{,} 45 [Werke V, S. 163, 164].}\endgroup\ den beiden Punkten auf der Erdoberfläche\SourceUncertain{,}{.} wo die horizontale Kraft verschwindet und die man die magnetischen Pole nennt, wegen ihrer Beziehung zur Gestaltung der Erscheinungen der horizontalen Kraft auf der ganzen Erdoberfläche wohl eine gewisse Bedeutsamkeit beimessen mag, so muss man sich doch hüten, dieser Bedeutsamkeit eine weitere Ausdehnung zu geben; namentlich ist die Sehne, welche jene beiden Punkte verbindet, ohne jede Bedeutung, und es wäre ein unpassender Missgriff, wenn man \textls[120]{diese} gerade Linie durch die Benennung \textls[120]{magnetische Achse} der Erde auszeichnen wollte. Die einzige Art, wie man dem Begriff der magnetischen Achse eines Körpers eine allgemeingültige Fassung geben kann, ist die im 5. Artikel der \textit{Intensitas vis magneticae} [Werke V, S. 89, 90] festgelegte, wonach
\clearpage\SourceLeaf{352}\HistoricalHead{343}{R}{MAGNETISCHE ACHSE. MAGNETISCHES MOMENT.}
\noindent darunter eine gerade Linie verstanden wird, in Bezug auf welche das Moment des in dem Körper enthaltenen freien Magnetismus ein Maximum ist.« Zur Bestimmung der magnetischen Achse in diesem Sinn dient, dass ihr magnetischer Nordpol nach Süden gekehrt ist und dass ihre Richtung dem Erddurchmesser von \(77^0\,50'\) N. Breite \(296^0\,29'\) Länge nach \(77^0\,50'\) S. Breite \(116^0\,29'\) Länge parallel ist. Sie bildet demnach mit der beide Pole verbindenden Sehne oder mit einem dazu parallelen Erddurchmesser (welcher von \(75^0\,52'\) N. Breite \(299^0\,32'\) Länge nach \(75^0\,52'\) S. Breite \(119^0\,32'\) Länge geht) einen Winkel von \(2^0\,5'\).

\bigskip
\begin{center}\S\ 4.\quad\textls[120]{Magnetisches Moment der Erde.}\end{center}
»Nach der\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Resultate 1838, S. 46 [Werke V, S. 164, 165].}\endgroup{} in der \textit{Intensitas vis magneticae} festgelegten absoluten Einheit des magnetischen Moments wird das magnetische Moment der Erde durch eine Zahl ausgedrückt. deren Logarithmus \(=29{,}93136\) ist, oder durch 853800 Quadrillionen. Nach derselben absoluten Einheit wurde das magnetische Moment eines einpfündigen Magnetstabes nach den im Jahre 1832 angestellten Versuchen \(=100877000\) gefunden (\textit{Intensitas}, Art. 21 [Werke V, S. 109, 110]); das magnetische Moment der Erde ist also 8464 Trillionen Mal größer. Es wären daher 8464 Trillionen solcher Magnetstäbe mit parallelen magnetischen Achsen erforderlich, um die magnetische Wirkung der Erde im äußeren Raum zu ersetzen, was bei einer gleichförmigen Verteilung über den ganzen körperlichen Raum der Erde beinahe acht Stäbe (genauer 7,831) auf jeden Kubikmeter ausmacht. So ausgesprochen, behält dieses Resultat seine Bedeutung auch dann, wenn man die Erde nicht als einen wirklichen Magneten betrachten, sondern den Erdmagnetismus bloßen beständigen galvanischen Strömen in der Erde zuschreiben wollte. Betrachten wir aber die Erde als einen wirklichen Magneten, so sind wir genötigt, \textls[120]{durchschnittlich} mindestens\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{›Insofern wir nämlich nicht berechtigt sind, bei allen magnetisierten Teilen der Erde durchweg parallele magnetische Achsen vorauszusetzen. Je mehr an solchem Parallelismus fehlt, desto stärker muss die durchschnittliche Magnetisierung der Teile sein, um dasselbe magnetische Gesamtmoment hervorzubringen.‹}\endgroup{} jedem Teil derselben, der ein Achtel Kubikmeter groß ist, eine ebenso starke Magneti-
\clearpage\SourceLeaf{353}\HistoricalHead{344}{L}{ATLAS DES ERDMAGNETISMUS.}
\noindent sierung zuzuschreiben, wie jener Magnetstab sie enthält, ein Resultat, das für die Physiker wohl unerwartet sein wird.«

\bigskip\Needspace{6\baselineskip}
\begin{center}§ 5.\quad \textls[120]{Maximum- und Minimum-Werte}\\ \textls[120]{der magnetischen Intensität auf der Erdoberfläche.}\end{center}

In § 2 wurde unterschieden zwischen den magnetischen Polen der Erde, d. h. denjenigen Punkten der Erdoberfläche, wo die horizontale Intensität verschwindet, und den Maximum-Werten der ganzen magnetischen Intensität, d. h. denjenigen Punkten der Erdoberfläche, wo die Wirkung des Erdmagnetismus am größten ist. Es wurde erwähnt, dass diese Punkte mit jenen Polen weder dem Ort noch der Anzahl nach in einem notwendigen Zusammenhang stehen. Tatsächlich gibt es, wie in § 2 angeführt wurde, nur \textls[120]{zwei} magnetische Pole der Erde, einen Nordpol und einen Südpol; dagegen \textls[120]{drei} Maximum-Werte der magnetischen Intensität, von denen zwei auf der nördlichen und einer auf der südlichen Hemisphäre liegen, nämlich jene

\noindent\begin{tabular}{@{}p{0.36\textwidth}@{}r@{\ }r@{\ }l@{\ }r@{\ }r@{\ }l@{}}
 & \(54^0\) & \(32'\) & N. Breite & \(261^0\) & \(27'\) & Länge,\\
 & \(71^0\) & \(20'\) & N. Breite & \(119^0\) & \(57'\) & Länge,\\
dieser & \(70^0\) & \(9'\) & S. Breite & \(160^0\) & \(26'\) & Länge.
\end{tabular}

\noindent Demnach fällt der \textls[120]{erste} \(19^0\,3'\) südlich vom nördlichen magnetischen Pol nach Nordamerika, der \textls[120]{zweite} in die Gegend von Sibirien, wo \textsc{Hansteen} einen zweiten Pol vermutete, der \textls[120]{dritte} \(2^0\,26'\) nördlich und \(7^0\,56'\) östlich vom südlichen magnetischen Pol, südlich von Van-Diemensland, wie Taf. XVII. und XVIII. zeigen.

Die Intensität in diesen drei Punkten beträgt nach der in der \textit{Intensitas vis magneticae} festgelegten absoluten Einheit
\begin{center}\begin{tabular}{@{}l@{\ }l@{\ }r@{}}
im & \textls[120]{ersten} & 6,1614,\\
im & \textls[120]{zweiten} & 5,9113,\\
im & \textls[120]{dritten} & 7,8982.
\end{tabular}\end{center}
\noindent Hierbei muss bemerkt werden, dass allen Karten und Zahlentafeln nicht die in der \textit{Intensitas vis magneticae} festgelegte absolute Einheit zugrunde liegt, sondern die bisher gewöhnlich gebrauchte willkürliche Einheit, nach der in London die ganze Intensität durch die Zahl 1,372 ausgedrückt wird, die zur Vermeidung von Brüchen noch mit der Zahl 1000 multipliziert worden
\clearpage\SourceLeaf{354}\HistoricalHead{345}{R}{EXTREMWERTE MAGNETISCHER INTENSITÄT.}\HistoricalFoot{XII.}{44}
\noindent ist. Die danach ausgedrückten Werte der Intensität können aber leicht durch den Reduktionsfaktor 0,0034941 auf jene absolute Einheit gebracht werden. Dieser Reduktionsfaktor wurde durch Vergleichung der Intensität in Göttingen nach jener willkürlichen und nach dieser absoluten Einheit erhalten, die sich wie 1,357 : 4,7414 verhielten\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Nach einer in Göttingen 1834 am 19. Julius ausgeführten absoluten Intensitätsmessung war die horizontale Intensität 1,7748, woraus mit der Inklination \(68^0\,1'\) die ganze Intensität nach der absoluten Einheit \(=\) 4,7414 folgt.}\endgroup. Daher kommt es, dass man anstelle der obigen Werte nach absoluter Einheit in den Karten und Zahlentafeln nach jener willkürlichen Einheit die Werte
\begin{center}
1763,4\\
1691,8\\
2260\SourceUncertain{,}{.}5
\end{center}
\noindent als Intensität in den obigen drei Punkten angegeben findet. Die Intensität in den magnetischen Polen beträgt dagegen
\begin{center}
\begin{tabular}{lcc}
 & nach absoluter Einheit & nach der Karte\\
im nördlichen Pol & 5,9433, & 1701,\\
im südlichen Pol & 7,8720, & 2253.
\end{tabular}
\end{center}
\noindent Die Minimum-Werte der magnetischen Intensität auf der Erdoberfläche liegen in der Nähe des Äquators. Es gibt deren zwei:
\begin{center}
\(5^0\,7'\) N. Breite \(178^0\,28'\) Länge,\\
\(18^0\,9'\) S. Breite \(350^0\,12'\) Länge.
\end{center}
\noindent Die Intensität beträgt dort
\begin{center}
\begin{tabular}{cc}
nach absoluter Einheit & nach der Karte\\
3,2481, & 929,6,\\
2,8281, & 809,4,
\end{tabular}
\end{center}
\noindent Siehe Taf. XVII.

\bigskip\bigskip
\noindent §\,6.\quad\textls[120]{Ideale Anhäufungen von Magnetismus auf der Erdoberfläche.}

Es gibt keinen Punkt auf der Erde oder in ihr, und kann keinen geben, wo man sich allen Magnetismus konzentriert denken dürfte, in der Art, wie man sich die gesamte Masse der Erde in ihrem Mittelpunkt konzentriert vorstellen kann. Es kann aber Punkte geben, wo man sich besonders viel Magnetismus kon-
\clearpage\SourceLeaf{355}\HistoricalHead{346}{L}{ATLAS DES ERDMAGNETISMUS.}
\noindent zentriert vorstellen kann. Diese Punkte darf man aber nicht mit den magnetischen Polen (§ 2) verwechseln, mit denen sie weder der Zahl noch der Lage nach in einem notwendigen Zusammenhang stehen. Tatsächlich ergibt sich, dass, während nur \textls[120]{zwei} magnetische Pole existieren, der Magnetismus an \textls[120]{drei} Orten der Erdoberfläche am stärksten angehäuft gedacht werden kann, der Südmagnetismus an zweien, der Nordmagnetismus an einem, nämlich in
\begin{center}
\(55^0\,26'\) N. Breite \(262^0\,54'\) Länge,\\
\(70^0\,51'\) N. Breite \(115^0\,38'\) Länge,\\
\(70^0\,28'\) S. Breite \(159^0\,13'\) Länge.
\end{center}
Diese drei Orte liegen sehr nahe an den Stellen, wo die (ganze) Intensität ihre Maximum-Werte hat. Man findet sie in Taf. III. und IV. angegeben.

Wo man sich den meisten Magnetismus angehäuft vorstellen darf, braucht aber nicht wirklich der meiste Magnetismus zu sein, sondern es ist möglich, dass sich an jenen Orten nur wenig oder gar kein Magnetismus befindet, gerade so, wie sich im Mittelpunkt der Erde wirklich wenig oder gar keine Masse zu befinden braucht, obwohl die Anziehungskraft der Erde nach außen so beschaffen ist, dass man sich die gesamte Masse der Erde darin konzentriert denken kann. Wirkliche große Anhäufungen magnetischer Massen nahe an der Erdoberfläche werden selbst in geringer Entfernung im Vergleich zum Magnetismus der ganzen Erde sehr wenig wirken, folglich nur in engem Kreis einen \textls[120]{Lokaleinfluss} ausüben. Die Elemente der Theorie sind aber nicht und werden noch lange nicht mit solcher Vollständigkeit und Schärfe bestimmt sein, wie es nötig wäre, wenn solche \textls[120]{Lokaleinflüsse} mit erfasst werden sollten. Fände man eine solche Gegend, so könnten magnetische \textls[120]{Spezialkarten} von ihr entworfen werden, und deren Vergleichung mit den vorliegenden allgemeinen Karten würde zu wahrscheinlichen Mutmaßungen über Ort und Größe der wirklich vorhandenen magnetischen Massen führen.

\bigskip\Needspace{4\baselineskip}
\begin{center}§ 7.\quad \textls[120]{Linien ohne Abweichung.}\end{center}
Es hat nie eine Zeit gegeben, in der die Magnetnadel überall auf der Erdoberfläche genau nach Norden gezeigt hätte; es hat aber immer einzelne Gegenden gegeben, wo dies der Fall war. Diese Gegenden sind mit der Zeit
\clearpage\SourceLeaf{356}\HistoricalHead{347}{R}{HÄUFUNGSPUNKTE. LINIEN OHNE ABWEICHUNG.}\HistoricalFoot{}{44*}
\noindent verschoben worden. Die Deklinationskarte Taf. XIII. und XIV. gibt Aufschluss darüber\SourceUncertain{,}{.} wie diese Gegenden gegenwärtig liegen. Man überblickt ihre Lage sehr leicht in obiger Karte, wo die Linien, die alle Punkte verbinden, in denen die Deklination Null oder \(\SourceUncertain{\pm}{+}\,180^0\) ist, etwas stärker gezeichnet sind. Man findet \textls[120]{zwei} solche Linien, eine größere und eine kleinere. Die \textls[120]{erstere} sieht man im Norden von Amerika vom magnetischen Südpol der Erde kommen und über Taf. XIII. bis \(70^0\) S. Breite weitergehen. Ihren weiteren Verlauf sieht man Taf. XIV. (3. Abteilung). Sie geht nämlich durch den Südpol der Erde und darauf durch den magnetischen Nordpol hindurch (Taf. XIII.) nach Neuholland, durch Arabien, Persien und Russland (Taf. XIV. 2. Abteilung) zum Nordpol der Erde, von wo sie zum magnetischen Südpol und zugleich in sich selbst zurückkehrt. Die \textls[120]{andere} Linie läuft auch in sich selbst zurück, ist aber auf einen viel engeren Raum beschränkt, in Ostsibirien, China und dem angrenzenden Meer. --- Die \textls[120]{erstere} Linie zerfällt in 4 Abteilungen\SourceUncertain{,}{.} in zwei, wo die Bussole nach Norden zeigt, und zwei, wo sie nach Süden zeigt, d.\,h. wo der Nordpol der Nadel nach Süden gerichtet ist. Vom magnetischen Südpol (\(73^0\,35'\) N. Breite \(264^0\,21'\) Länge) zum Südpol der Erde reicht die erste Abteilung, wo der Nordpol der Nadel überall nach Norden zeigt; zwischen den Südpol der Erde und den magnetischen Nordpol (\(72^0\,35'\) S. Breite \(152^0\,30'\) Länge) fällt der zweite Teil, wo der Nordpol der Nadel nach Süden zeigt; vom magnetischen Südpol bis zum Nordpol der Erde erstreckt sich der dritte Teil, wo die Nadel wiederum mit ihrem Nordpol nach Norden zeigt; endlich läuft vom Nordpol der Erde zum magnetischen Südpol der vierte Teil unserer Linie, wo die Nadel wiederum mit ihrem Südpol nach Süden zeigt. Taf. XIII. und XIV. ist die Deklination in der ersten und dritten Abteilung mit \(0^0\) bezeichnet, in der zweiten und vierten Abteilung dagegen Taf. XIV. mit \(\pm\,180^0\). --- In der anderen Linie zeigt die Nadel überall mit ihrem Nordpol nach Norden, was Taf. XIII. dadurch angedeutet ist, dass die Deklination mit \(0^0\) bezeichnet wird.

Dieselben zwei Linien findet man auch auf Taf. VII. und VIII., welche die Linien gleicher westlicher Intensität darstellen; denn es leuchtet von selbst ein, dass dort, wo die Bussole genau nach Norden oder Süden zeigt (d.\,h. wo die Deklination Null ist), auch die westliche (oder östliche) Intensität Null sein muss. Sucht man daher in diesen Karten die Linien, wo die westliche
\clearpage\SourceLeaf{357}\HistoricalHead{348}{L}{ATLAS DES ERDMAGNETISMUS.}
\noindent (oder östliche) Intensität mit 0 angegeben ist, so erkennt man, dass sie genau dieselbe Lage und Gestalt haben wie die Linien verschwindender Deklination in Taf. XIII. und XIV. Diese Linien sind die einzigen\SourceUncertain{,}{.} die diese Karten miteinander gemeinsam haben, und keine andere Karte enthält diese Linien. Wenn man jedoch auf Taf. I. und II. bei allen dort dargestellten Kurven alle die Punkte betrachtet, wo diese Kurven genau von Osten nach Westen laufen, so erkennt man leicht, dass man durch Verbindung aller dieser Punkte dieselben Linien erhalten würde.

\bigskip\Needspace{6\baselineskip}
\begin{center}\S~8.\quad\textls[200]{Stetigkeit der magnetischen Kurven.}\end{center}
Alle in diesen Karten dargestellten Linien, die wir kurz magnetische Kurven nennen wollen, haben, so verschieden sie sind, das gemeinsam, dass sie stetig und ununterbrochen fortlaufen, nirgends plötzlich abbrechen oder enden, dass sich nie zwei Linien zu einer vereinigen oder eine Linie sich in zwei Äste spaltet, sondern dass, wo zwei Linien in einem Punkt zusammenstoßen, sie sich durchkreuzen. Hierin zeigt sich die Gesetzmäßigkeit in der Wirksamkeit der magnetischen Kräfte, die nirgends einen Sprung gestattet und bei der selbst die Änderungen nur allmählich, nirgends plötzlich eintreten. Unter allen 18 Tafeln sind 8, auf denen auch keine Kreuzung der Linien vorkommt, nämlich Taf. I. II. III. IX. X. XII. XV. XVI.

\bigskip\Needspace{6\baselineskip}
\begin{center}\S~9.\quad\textls[200]{Tafel XIII.}\\
\textls[200]{Karte für die isogonischen Linien nach \textsc{Mercators} Projektion.}\end{center}
Mit der Betrachtung der Deklinationskarte wollen wir die Betrachtung der Tafeln im Einzelnen beginnen. Wir unterscheiden bei der Deklinationskarte Taf. XIII., die nach \textsc{Mercators} Projektion den ganzen Erdgürtel von \(70^0\) nördlicher bis \(70^0\) südlicher Breite umfasst, und Taf. XIV., die nach stereographischer Projektion die nördliche und südliche Polargegend bis zum 65. Breitengrad darstellt (\S~1). Wir betrachten Taf. XIII. zuerst. Man findet auf dieser Tafel einige isogonische Linien, soweit sie auf die Karte fallen, vollständig, andere unvollständig abgebildet, soweit sie nötig waren, um den Übergang einer Linie zur anderen deutlich zu machen. Jene
\clearpage\SourceLeaf{358}\HistoricalHead{349}{R}{XIII. MERCATOR-KARTE ISOGONISCHER LINIEN.}
\noindent entsprechen folgenden Deklinationen
\begin{center}
\(0^0\)\SourceUncertain{,}{.}\ \(10^0\), \(20^0\), \(22^0\,13'\), \(25^0\), \(30^0\), \(40^0\)\SourceUncertain{,}{.}\ \(50^0\), \(60^0\) westlich,\\
\(0^0\)\SourceUncertain{,}{.}\ \ \ \(5^0\), \(10^0\), \(10^0\,15'\), \(12^0\), \(15^0\), \(20^0\), \(30^0\), \(40^0\)\SourceUncertain{,}{.}\ \(50^0\) östlich.
\end{center}
\noindent Diese entsprechen folgenden Deklinationen
\begin{center}
\(2^0\) westlich,\\
\(1^0\,14'\), \(2^0\,30'\), \(6^0\), \(7^0\,30'\), \(8^0\,46'{,}5\) östlich.
\end{center}
\noindent Endlich sieht man zwei einzelne Punkte auf der Tafel mit folgenden Deklinationen angegeben
\begin{center}
\(2^0\,30'\) westlich,\\
\(5^0\,15'\) östlich.
\end{center}

\bigskip
\begin{center}\textbf{Gegenden, wo die Deklination westlich ist.}\end{center}
Die Gegenden, wo die Deklination \textls[120]{westlich} ist, erkennt man in dieser Tafel daran, dass die Deklination dort als \textls[120]{positiv} bezeichnet ist. Man findet zwei voneinander getrennte Flächen, wo die Deklination westlich ist, eine \textls[120]{größere} und eine \textls[120]{kleinere}. Die \textls[120]{größere} liegt zwischen \(264^0\) und \(152^0\) Länge und erstreckt sich der Breite nach über die ganze Tafel von \(70^0\) nördlicher bis \(70^0\) südlicher Breite. Sie umfasst die östlichen Teile von Nord- und Südamerika, Grönland, den Atlantischen Ozean, das westliche Europa, ganz Afrika, Arabien und den westlichen Teil von Australien. Im Westen wird sie von der Linie verschwindender Deklination begrenzt, die vom magnetischen Südpol zum Südpol der Erde geht, im Osten von der Linie verschwindender Deklination, die vom Nordpol der Erde kommt und zum magnetischen Nordpol geht. Die \textls[120]{kleinere} Fläche liegt im östlichen Asien und umfasst einen Teil Sibiriens und des angrenzenden Meeres. Sie wird umgrenzt von der in sich selbst zurücklaufenden Linie verschwindender Deklination, die nicht durch die Erdpole geht. Diese Grenze überblickt man leicht, weil die Linien verschwindender Deklination stärker gezeichnet sind. In jeder Fläche gibt es eine Gegend, wo sich die Deklination wenig ändert. In der ersteren Fläche liegt diese Gegend in Afrika (etwa \(13^0\) nördlicher Breite \(4^0\) Länge), in der zweiten in China (etwa \(45^0\) nördlicher Breite \(130^0\) Länge). Diese beiden Gegenden unterscheiden sich dadurch wesentlich voneinander, dass in der ersteren ein Kreuzungspunkt zweier Linien gleicher westlicher Deklination liegt, nämlich zweier Linien, wo die Deklination \(+22^0\,13'\) beträgt, in der letzteren dagegen ein Maximum
\clearpage\SourceLeaf{359}\HistoricalHead{350}{L}{ATLAS DES ERDMAGNETISMUS.}
\noindent westlicher Deklination von \(2^0\,30'\). Die Gegend um den Kreuzungspunkt zerfällt in 4 Abschnitte. Nach NNW und SSO liegen zwei Abschnitte, wo die Deklination etwas größer als \(22^0\,13'\) ist, nach WWS und NNO zwei Abschnitte, wo sie etwas kleiner ist. In China ist rings um den Punkt, wo \(2^0\,30'\) westliche Deklination stattfindet, die Deklination etwas kleiner.

\begin{center}\textbf{Gegenden, in denen die Deklination östlich ist.}\end{center}
Die Gegenden, in denen die Deklination \textls[120]{östlich} ist, erkennt man in unserer Tafel daran, dass die Deklination dort als \textls[120]{negativ} bezeichnet ist. Man findet, dass diese Gegend eine einzige zusammenhängende Fläche bildet, die nur auf unserer Karte scheinbar in zwei Teile zerfällt, weil die in der Tat aneinandergrenzenden Länder diesseits und jenseits des 180sten Längengrades voneinander getrennt sind, indem diese auf der linken, jene auf der rechten Seite der Karte liegen. Um jedoch den Zusammenhang der Linien gleicher Deklination, d.\,h. der isogonischen Linien, in diesen Grenzgegenden besser zu überblicken, sind die ersten 20 Längengrade am Ende der Tafel wiederholt. Diese Fläche umfasst die ganze Tafel mit Ausnahme der beiden oben betrachteten Flächen, in denen die Deklination westlich war; von diesen umschließt sie die kleinere und wird durch die in sich selbst zurücklaufende Linie verschwindender Deklination, die nicht durch die Erdpole geht, von ihr geschieden. Diese Fläche enthält \textls[120]{vier} Gegenden, in denen sich die Deklination wenig ändert, nämlich bei
\begin{center}
\begin{tabular}{r@{\ }l@{\quad}r@{\ }l@{\quad}c@{\quad}r@{\ }l@{\quad}l}
\(0^0\) & Breite & \(116^0\) & Länge & \(-\) & \(1^0\) & \(14'\) & Deklination,\\
\(0^0\) & Breite & \(177^0\) & Länge & \(-\) & \(10^0\) & \(15'\) & Deklination,\\
\(15^0\) & S. Breite & \(220^0\) & Länge & \(-\) & \(5^0\) & \(15'\) & Deklination,\\
\(6^0\) & N.\,Breite & \(260^0\) & Länge & \(-\) & \(8^0\) & \(46'{,}5\) & Deklination.
\end{tabular}
\end{center}
In der ersten, zweiten und vierten liegen Kreuzungspunkte von zwei Linien gleicher Deklination, durch die jede dieser Gegenden in vier Abschnitte geteilt wird, wobei in zweien die Deklination etwas größer, in den beiden anderen etwas kleiner als im Kreuzungspunkt ist. In der dritten Gegend liegt ein Punkt, in dem die östliche Deklination ein Minimum ist, nämlich \(-\ 5^0\,15'\), und ringsum größer wird.
\clearpage\SourceLeaf{360}\HistoricalHead{351}{R}{XIV. STEREOGRAPHISCHE KARTE ISOGONISCHER LINIEN.}
\begin{center}\textls[120]{§ 10.}\quad\textls[120]{Tafel XIV.}\quad\textls[120]{Karte für die isogonischen Linien}\\ \textls[120]{nach stereographischer Projektion.}\end{center}
Die nach stereographischer Projektion entworfene Karte der Linien gleicher Deklination oder der isogonischen Linien stellt die beiden Polargegenden bis zum 65\,sten Breitengrad dar. Man findet die isogonischen Linien hier vollständig von \(10^0\) zu \(10^0\) dargestellt; unvollständig, zur Erläuterung des Übergangs von einer Linie zur anderen, die den \(5^0\), \(12^0\) und \(15^0\) östlicher Deklination entsprechenden Linien. Da diese Polargegenden großenteils unzugänglich sind\SourceUncertain{,}{.} so hat diese Karte zwar ein geringeres praktisches Interesse als die vorige, doch ist diese Karte wegen der eigentümlichen Gestalt ihrer Linien beachtenswert. \textls[120]{Zuerst} fällt ins Auge, dass alle diese Linien, sowohl in der nördlichen als auch in der südlichen Polargegend, sich in zwei Punkten schneiden, alle in denselben zwei Punkten. Diese Punkte sind in der nördlichen Polargegend der Nordpol der Erde und der magnetische Südpol, in der südlichen Polargegend der Südpol der Erde und der magnetische Nordpol. Die Deklination ist der Winkel, den zwei Ebenen miteinander bilden, die Ebene des \textls[120]{astronomischen} Meridians mit der Ebene des \textls[120]{magnetischen} Meridians. Zieht man um den magnetischen Pol einen sehr kleinen Kreis, so steht der magnetische Meridian in allen Punkten senkrecht auf ihm, oder der magnetische Meridian hat in den verschiedenen Punkten dieses Kreises alle möglichen Lagen. Für den magnetischen Pol ergibt sich hieraus die Lage des magnetischen Meridians als unbestimmt, oder \textls[120]{jede} durch den Pol gelegte Vertikalebene kann hier als \textls[120]{magnetischer} Meridian betrachtet werden. Mit allen diesen Vertikalebenen bildet nun die Ebene des \textls[120]{astronomischen} Meridians alle möglichen Deklinationen, und die Linien der verschiedensten Deklinationen müssen sich also in den magnetischen Polen schneiden. --- Im astronomischen Pol dagegen kann \textls[120]{jede} durch den Pol gelegte Vertikalebene als \textls[120]{astronomischer} Meridian gelten, und die Ebene des magnetischen Meridians bildet hier mit allen diesen Vertikalebenen alle möglichen Deklinationen; daher müssen sich auch hier die Linien aller verschiedenen Deklinationen schneiden.

Jede der beiden Polargegenden zerfällt in zwei Flächen; in der einen ist die Deklination überall \textls[120]{westlich}, in der anderen \textls[120]{östlich}. Man erkennt sie in unserer Tafel daran, dass die Deklinationen dort als \textls[120]{positiv}, hier als \textls[120]{negativ}
\clearpage\SourceLeaf{361}\HistoricalHead{352}{L}{ATLAS DES ERDMAGNETISMUS.}
\noindent bezeichnet sind. Diese Flächen werden durch die \textls[120]{einzige} Linie verschwindender Deklination geschieden\SourceUncertain{.}{,} die sich in jeder Polargegend findet und die auf der Karte zwischen dem magnetischen und dem wahren Pol mit \(\pm\,180^0\), außerhalb mit \(0^0\) bezeichnet sind. Diese Grenzlinie ist auch daran zu erkennen, dass sie stärker ist als die anderen und als einzige durch den wahren Pol hindurchgezogen ist, was bei den anderen unterblieben ist, um Raum für die Bezeichnung des Pols zu gewinnen.

Bemerkenswert ist der Unterschied, der sich in der Gestalt dieses Systems von Linien gleicher Deklination in der nördlichen und der südlichen Polargegend zeigt. In der letzteren ist diese Gestalt offenbar weit einfacher und nähert sich einem System von Kreisen, die zwei Punkte gemeinsam haben. In der nördlichen Polargegend weichen diese Linien weit stärker von der Kreisform ab und bilden besonders im nördlichen Sibirien unregelmäßige Figuren, was der Vermutung einige Wahrscheinlichkeit verleiht, dass der Sitz der magnetischen Kräfte in der nördlichen Polargegend der Oberfläche näher liegen mag als in der südlichen.

Die Betrachtung der isogonischen Linien in den Polargegenden führt recht deutlich vor Augen, dass durch die \textls[120]{willkürliche} Einmischung des \textls[120]{astronomischen} Meridians in die bildliche Darstellung der Richtung der magnetischen Kräfte die der Natur entsprechende Einfachheit der bildlichen Darstellung verloren geht; denn in diesen Karten erscheint der astronomische Pol als ein besonders merkwürdiger Punkt, obwohl in den rein magnetischen Verhältnissen dort gar nichts liegt, was dem entspräche\SourceUncertain{.}{·} Denn die Nadel hat am Nordpol die Richtung desjenigen Meridians, der durch \(247^0\,51'\) Länge, am Südpol die Richtung desjenigen Meridians, der durch \(337^0\,49'\) Länge bestimmt wird. Weit einfacher und der Natur entsprechender wäre die bildliche Darstellung der Richtung der magnetischen Kräfte, wenn man statt eines Systems von Linien gleicher Deklination die \textls[120]{Richtungslinien der Magnetnadel} selbst verfolgte, die von einem magnetischen Pol zum anderen durch ein System von Punkten des Äquators gingen, oder Linien, die überall die Richtung der Nadel senkrecht schnitten und, gleich Parallelkreisen um die Erde laufend, durch ein System von Punkten irgendeines Meridiankreises gingen. Davon wird später bei der Betrachtung der beiden ersten Tafeln ausführlicher die Rede sein.
\clearpage\SourceLeaf{362}\HistoricalHead{353}{R}{XV. MERCATOR-KARTE ISOKLINISCHER LINIEN.}\HistoricalFoot{XII.}{45}
\begin{center}\S\ 11.\quad\textls[120]{Tafel XV}.\end{center}
\begin{center}\textls[120]{Karte für die isoklinischen Linien nach \textsc{Mercators} Projektion}.\end{center}
Diese Tafel stellt die isoklinischen Linien, die den von \(10^0\) zu \(10^0\) fortschreitenden Inklinationen entsprechen, soweit sie auf die Karte fallen, vollständig dar, ebenso die der Inklination \(85^0\) entsprechende Linie. Auch wenn die Karte der isoklinischen Linien, d.~h. der Linien gleicher Inklination, seltener praktischen Zwecken dienen kann als die Karte der isogonischen Linien, d.~h. der Linien gleicher Deklination, so bietet ihre Betrachtung an sich doch dadurch größeres Interesse, dass sie von der Richtung der magnetischen Kräfte ein reineres, einfacheres und naturgetreueres Bild gibt. Befände sich in der Erde ein einziger kleiner, sehr kräftiger Magnet im Mittelpunkt, so würden die isoklinischen Linien auf der Oberfläche lauter Parallelkreise um die Achse jenes Magneten bilden. Es ist interessant zu sehen, wie sich die isoklinischen Linien in der Wirklichkeit jenem Parallelismus nähern oder sich davon entfernen. Man bemerkt auf unserer Tafel, dass die isoklinischen Linien sich tatsächlich nirgends schneiden, ebenso wenig wie jene Parallelkreise. In jenem besonderen Fall würde die Erdoberfläche in zwei Teile zerfallen, wobei sich in dem einen die Magnetnadel überall mit ihrem Nordpol, in dem anderen mit ihrem Südpol abwärts neigte, und beide Teile wären durch einen größten Kreis geschieden, der auf der magnetischen Achse des kleinen Zentralmagneten senkrecht stünde. --- Auf dieser Grenzlinie würde sich die Nadel gar nicht neigen. Tatsächlich sehen wir auf unserer Karte die Erdoberfläche in zwei solche Teile zerfallen, die durch eine Linie verschwindender Inklination geschieden sind; auch kommt diese Grenzlinie einem größten Kreis darin sehr nahe, dass sie den Äquator in zwei fast diametral gegenüberliegenden Punkten schneidet (nahe bei \(8^0\) und \(188^0\) Länge); sie weicht aber darin stark von einem größten Kreis ab, dass die beiden Punkte, in denen sie sich am weitesten vom Äquator entfernt, einander nicht diametral gegenüberliegen, sondern ungefähr in
\begin{center}\begin{tabular}{r@{\,}r@{\ }l@{\quad}r@{\ }l}
\(14^0\) & \(43'\) & N. Breite & \(52^0\) & Länge,\\
\(15^0\) & \(4'\) & S. Breite & \(320^0\) & Länge.
\end{tabular}\end{center}
\noindent Nördlich dieser Grenzlinie sieht man die Inklination auf der Karte überall als \textls[120]{positiv}, südlich davon als \textls[120]{negativ} bezeichnet. Ersteres bedeutet, dass sich der Nordpol der Nadel, Letzteres, dass sich der Südpol der Nadel abwärts neigt.
\clearpage\SourceLeaf{363}\HistoricalHead{354}{L}{ATLAS DES ERDMAGNETISMUS.}
\begin{center}§ 12.\quad\textbf{\textls[200]{Tafel XVI.}}\quad\textls[200]{Karte für die isoklinischen Linien}\\ \textls[200]{nach stereographischer Projektion.}\end{center}
Diese Tafel stellt die isoklinischen Linien dar, die den von \(5^0\) zu \(5^0\) fortschreitenden Inklinationen entsprechen, und außerdem die Linie für \(88^0\) in der nördlichen Polargegend. Es gibt nur \textls[120]{einen} Punkt auf der ganzen Erde, an dem die Neigungsnadel senkrecht steht und ihren Nordpol nach unten kehrt, sowie auch \textls[120]{einen} Punkt, an dem sie ihren Südpol nach unten kehrt und senkrecht steht. Jenen Punkt findet man in unserer Tafel in der nördlichen Polargegend mit \(+90^0\), diesen in der südlichen Polargegend mit \(-90^0\) bezeichnet. Diese Punkte sind die beiden magnetischen Pole der Erde, jener, der nördliche, ein magnetischer Südpol, dieser, der südliche, ein magnetischer Nordpol. Beide Punkte sind dieselben, die wir in § 2. und Taf. XIV. kennengelernt haben, wie auch der Vergleich der beiden Tafeln XIV. und XVI. zeigt.

Nach der Annahme eines einzigen Zentralmagneten würden diese Punkte einander diametral gegenüberliegen und die Linien gleicher Neigung Kreise um sie bilden. In Wirklichkeit dagegen wird ein durch jene Punkte gelegter größter Kreis durch sie in einen größeren Bogen von \(198^0\,47'\) und einen kleineren von \(161^0\,13'\) geteilt, und die Linien gleicher Neigung entfernen sich besonders in der nördlichen Polargegend von der Kreisform. Wollte man den Bogen, den sie im nördlichen Sibirien bilden, für einen Kreisbogen halten, so würde man den Mittelpunkt dieses Kreises etwas nördlich von Sibirien suchen und dort vielleicht einen zweiten magnetischen Pol vermuten. Wie irrig eine solche Annahme oder Vermutung wäre, zeigt unsere Karte durch die \textls[120]{elliptische} Gestalt der isoklinischen Linien in der nördlichen Polargegend.

\bigskip
\begin{center}§ 13.\quad\textbf{\textls[200]{Tafel XVII.}}\\ \textls[200]{Karte für die isodynamischen Linien nach \textsc{Mercators} Projektion.}\end{center}
In dieser Tafel der isodynamischen Linien, d.\,i. der Linien gleicher Intensität, ist die Größe der magnetischen Kraft durch eine Zahl nach der bisher üblichen willkürlichen Einheit angegeben, nach der die Intensität in London \(=1{,}372\) sein soll. Nur sind alle Zahlen zur Vermeidung von Brüchen mit 1000 multipliziert worden. In § 5 ist der Reduktionsfaktor zur Umwandlung aller
\clearpage\SourceLeaf{364}\HistoricalHead{355}{R}{XVI. ISOKLINISCHE LINIEN.\quad XVII. ISODYNAMISCHE LINIEN.}\HistoricalFoot{}{45*}
\noindent dieser Angaben in Angaben nach der absoluten, in der \textit{Intensitas vis magneticae} festgesetzten Einheit angegeben worden, nämlich 0,0034941.

Diese Karte stellt die ganze Intensität, d. i. die Intensität in der Richtung der Neigungsnadel, dar und muss von der später zu betrachtenden Tafel XI. genau unterschieden werden\SourceUncertain{.}{,} die ein System von Linien gleicher horizontaler Intensität gibt. Man findet die isodynamischen Linien für alle von 100 zu 100 (nach obiger Einheit) fortschreitenden Intensitäten, außerdem für die Intensitäten 825, 850, 950, 1044,4, 1650, unvollständig auch die für die Intensitäten 1055 und 1675; schließlich drei einzelne Punkte mit folgenden Intensitäten: 809,4; 929,6; 1763,1.

Im Allgemeinen findet man in dieser Karte immer zwei völlig getrennte Linien für denselben Wert der Intensität, von denen jede in sich selbst zurückläuft und von denen die eine ganz oder großenteils nördlich vom Äquator liegt, die andere ganz oder großenteils südlich davon. Z. B. sieht man eine Linie, für die die Intensität mit 1500 angegeben ist, ganz nördlich vom Äquator liegen, dem sie sich bei \(280^0\) Länge bis auf etwa \(24^0\) nähert, während sie sich bei \(12^0\) Länge fast \(66^0\) von ihm entfernt. Die andere Linie, für die die Intensität ebenfalls mit 1500 angegeben ist, sehen wir ganz südlich vom Äquator verlaufen, dem sie sich bei \(135^0\) Länge bis auf etwa \(26^0\) nähert, wobei sie sich bei \(350^0\) Länge aber etwa \(68^0\) von ihm entfernt. Dasselbe finden wir bei den Linien bestätigt, für die die Intensität mit 1400, 1300, 1200 und 1100 angegeben ist. Die beiden Linien für 1100 sieht man an zwei Stellen einander sehr nahe kommen, nämlich bei \(110^0\) und \(250^0\) Länge, und die beiden Linien für 1055 stoßen etwa bei \(7^0\) S. Breite und \(252^0\) Länge in einem Punkt zusammen und bilden so die Figur einer 8. Von dieser Kurve ist nur ein kleiner Teil (die Kreuzungsstelle) in der Karte dargestellt; doch kann man die fehlenden Teile leicht ergänzen, weil sie zwischen den Linien für 1100 und 1044,4 eingeschlossen sind und der letzteren sehr nahe liegen. Die obere Schleife der 8 wird von den beiden nördlichen, die untere von den beiden südlichen Ästen gebildet. Das Ganze gleicht einem Faden, der zweimal um einen Zylinder gewunden und an den Enden zusammengebunden ist. Bisher wurde die Erdoberfläche durch zwei Linien, die gleicher Intensität entsprechen, in drei Teile zerlegt, in einen nördlichen und einen südlichen, wo die Intensität größer war, und in eine mittlere Zone, wo sie kleiner war. Von nun an vereinigen sich jene
\clearpage\SourceLeaf{365}\HistoricalHead{356}{L}{ATLAS DES ERDMAGNETISMUS.}
\noindent beiden Teile, indem der dritte aufhört, eine volle Zone rings um die Erde zu bilden. Jede isodynamische Linie für eine Intensität, die kleiner als 1055 und größer als 1044,4 ist, bildet eine einzige geschlossene Linie. Der umschlossene Raum wird aber bei \(110^0\) immer schmaler, bis schließlich auch hier (in \(6^0\) N. Breite \(111^0\) Länge) die beiden Grenzen zusammenstoßen und die ganze Linie die Form einer liegenden \(\infty\) annimmt. Von nun an bleiben von der mittleren Zone kleinerer Intensitäten nur zwei Inseln übrig, von denen aber bald die eine für die Intensität 929,6 verschwindet (in \(5^0\,9'\) N. Breite \(178^0\,27'\) Länge). Die andere verschwindet in \(18^0\,27'\) S. Breite \(350^0\,12'\) Länge, wenn man zur Intensität 809,4 hinabgeht. Dies ist die \textls[120]{kleinste Intensität}, die auf der ganzen Erde vorkommt. Dieser Punkt liegt nahe bei St. Helena. --- Wir haben bisher die isodynamischen Linien für 1500 und kleinere Intensitäten betrachtet. Für größere Intensitäten fallen diese Linien nicht mehr ganz auf unsere Karte, mit Ausnahme einer Linie für 1750 nördlich vom Äquator, die in engem Umkreis in sich selbst zurückläuft. In der umschlossenen Fläche liegt ein Punkt, an dem die Intensität 1763,1 beträgt, d. i. mehr als in allen Punkten ringsherum. Dies ist also ein Maximalwert der Intensität, der in \(54^0\,32'\) N. Breite \(261^0\,27'\) Länge liegt.

\bigskip\Needspace{6\baselineskip}
\begin{center}§ 14.\quad \textls[120]{Tafel XVIII.}\quad \textls[120]{Karte für die isodynamischen Linien}\\ \textls[120]{nach stereographischer Projektion.}\end{center}
Man sieht in dieser Karte in der nördlichen Polargegend die isodynamischen Linien für die von 50 zu 50 (nach der hier gebrauchten Einheit) fortschreitenden Intensitäten und außerdem die Linien für folgende Intensitäten:
\begin{center}1675, 1688,3, 1690, 1720;\end{center}
\noindent in der südlichen Polargegend die isodynamischen Linien für die von 100 zu 100 fortschreitenden Intensitäten und außerdem die Linie für 2250.

Die letzte dieser Linien, die für die Intensität 2250, liegt ganz auf unserer Karte, in der südlichen Polargegend, und umschließt einen Punkt, an dem die Intensität 2260,5 beträgt, d. i. größer als in allen Punkten ringsherum und überhaupt auf der ganzen Erde. Dieser Maximalwert der Intensität ist auf der Karte bei
\begin{center}\(70^0\,9'\) S. Breite \(160^0\,26'\) Länge\end{center}
\clearpage\SourceLeaf{366}\HistoricalHead{357}{R}{XVIII. ISODYNAMISCHE LINIEN.\quad V. LINIEN GLEICHER N. INTENSITÄT.}
\noindent angegeben. In der nördlichen Polargegend ist die Gestalt der isodynamischen Linien weniger einfach. Die Linien für \SourceUncertain{1500,}{1500.} 1550, 1600, 1650 und 1675 Intensität bilden hier in sich selbst zurücklaufende Linien\SourceUncertain{,}{.} die großenteils außerhalb unserer Tafel fallen. Der von ihnen umschlossene Raum, in dem die Intensität größer als auf der Grenzlinie ist, verengt sich für den letzten Wert in \(160^0\) Länge; für den Wert 1688,3 stoßen die Grenzlinien von beiden Seiten in einem Punkt zusammen, und es bleiben dann von dem früher umschlossenen Raum größerer Intensitäten zwei getrennte Inseln übrig, von denen die eine ganz auf unserer Tafel liegt, die andere aber, großenteils außerhalb gelegen, bei der vorigen Tafel betrachtet worden ist. Für den Wert 1691,8 verschwindet die erstere in \(71^0\,21'\) N. Breite \(119^0\,57'\) Länge.

\bigskip
\begin{center}\textls[120]{\S\ 15.\quad Tafel V.\quad Karte für die Linien}\\
\textls[120]{gleicher nördlicher Intensität} \(X\) \textls[120]{nach \textsc{Mercators} Projektion.}\end{center}

Die bisher betrachteten Karten der isogonischen, isoklinischen und isodynamischen Linien sind nach der von Herrn Hofrat \textsc{Gauss} gegebenen Theorie des Erdmagnetismus (in den Resultaten aus den Beobachtungen des magnetischen Vereins im Jahre 1838[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Werke V, S. 119 ff.]}\endgroup]) entworfen worden. Diese Karten sind die einzigen, die man auch früher, ehe man den Leitfaden den Theorie besaß, unmittelbar nach der Erfahrung zu entwerfen versucht hat, wobei freilich wegen Unvollkommenheit und Mangelhaftigkeit der Beobachtungen mannigfaltige Willkürlichkeiten nicht vermieden werden konnten. Siehe den Vergleich dieser Karten mit den unseren unten \S~42. Hier sei nur darauf aufmerksam gemacht, dass man ohne den Leitfaden der Theorie keine andere Karte als die genannten zu entwerfen versucht hat und dass alle übrigen Karten, die hier nach dem Leitfaden der Theorie entworfen sind, hier zum ersten Mal erscheinen. Der Grund dafür liegt nicht darin, dass jene Karten für praktisch wichtiger gehalten wurden, weil dieser Grund bloß für die Deklinationskarte gelten würde, sondern darin, dass man nur bei jenen Karten die unmittelbaren Beobachtungen benutzen konnte; denn alle Beobachtungen bestanden in Deklinations-, Inklinations- und Intensitätsbeobachtungen. Wenn nun dennoch bei der Ausführung jener Karten große Willkür nicht zu ver-
\clearpage\SourceLeaf{367}\HistoricalHead{358}{L}{ATLAS DES ERDMAGNETISMUS.}
\noindent meiden war, so leuchtete ein, dass bei anderen Karten fast gar kein sicherer Anhalt vorhanden wäre (wodurch sie Vertrauen und Wert verloren); denn es hätten bei allen anderen Karten nur solche Orte, an denen alle \textls[120]{drei} Elemente beobachtet sind und von denen es verhältnismäßig noch wenige gibt, benutzt werden können. Anders verhält es sich aber, wenn man der Leitung der \textls[120]{Theorie} folgt. Die Resultate, die durch Vermittlung der Theorie aus der Erfahrung gewonnen werden, sind so allgemein, dass sie in alle Formen gegossen werden können und in allen Formen gleichen Wert besitzen und gleiches Vertrauen verdienen. Die Theorie befreit daher von jenen engen Schranken und gestattet, diejenigen Formen der Darstellung aufzusuchen und auszuführen, die der Sache und unseren Zwecken am gemäßesten sind. Dies ist in den folgenden Karten geschehen. Schon nach der Analogie, wie andere Naturkräfte betrachtet und behandelt zu werden pflegen, ließe sich erwarten, dass sich die erdmagnetischen Kräfte an der Erdoberfläche am einfachsten betrachten lassen, wenn man sie in jedem Punkt nach den drei Dimensionen des Raums zerlegt, nämlich \textls[120]{zuerst} die ganze Kraft in eine vertikale und eine horizontale, \textls[120]{sodann} die horizontale Kraft in eine nördliche (oder südliche) und in eine westliche (oder östliche). Dies wird durch die Theorie vollkommen gerechtfertigt, die beweist, dass der gewöhnliche Ausdruck der magnetischen Kraft durch die drei Elemente: ganze Intensität, Inklination und Deklination, für tiefere Forschungen nicht unmittelbar geeignet ist, sondern dazu in die andere Form übersetzt werden muss. Für die durch jene Zerlegung erhaltenen Kräfte aber weist die Theorie einen so einfachen Zusammenhang untereinander und eine so einfache Art der Abhängigkeit von einer einzigen Funktion (des \textls[120]{Potentials}) nach, dass sie deshalb weit besser geeignet sind, als Grundlage der Theorie zu dienen. Von diesen Kräften geben nun die folgenden Karten eine bildliche Darstellung.

Zunächst betrachten wir Tafel V. für die Linien gleicher nördlicher (oder südlicher) Intensität, die kurz mit \(X\) bezeichnet wird. Sie stellt den Erdgürtel von \(70^0\) nördlicher bis \(70^0\) südlicher Breite in \textsc{Mercators} Projektion dar. In den beiden Tafeln für die ganze Intensität wurde bloß die Größe der Kräfte verglichen, ihre Richtung gar nicht berücksichtigt. In den nun zu betrachtenden Karten der drei rechtwinkligen Komponenten der magnetischen Kräfte müssen außer der Intensität die beiden entgegengesetzten
\clearpage\SourceLeaf{368}\HistoricalHead{359}{R}{V. MERCATOR-KARTE DER LINIEN GLEICHER N. INTENSITÄT.}
\noindent Richtungen, die bei jeder Komponente vorkommen können, z. B. bei der ersten \(X\) die nördliche und die südliche Richtung, unterschieden werden. Für die nördliche Richtung wenn \(X\) den Nordpol der Nadel nach Norden zieht) wird \(X\) als \textls[120]{positiv}, für die südliche Richtung als \textls[120]{negativ} bezeichnet. Hiernach ergibt sich, dass auf unserer Taf. V, d. h. zwischen \(70^0\) nördlicher und \(70^0\) südlicher Breite, \(X\) überall positiv ist, wie das folgende Verzeichnis der Linien gleicher Werte von \(X\) beweist, die auf der Tafel dargestellt sind. Vollständig gezeichnet sind die Linien für alle um 100 differierenden Werte, von \(X=+100\) bis \(X=+1000\), und für \(X=+963\)\quad Außerdem sind zur Verdeutlichung der Übergänge unvollständig gezeichnet die Linien für \(X=+495\), \(X=+725\), \(X=+816,9\), \(X=+980\) und \(X=+1030\).

Die größten Werte von \(X\) sieht man in der Nähe des Äquators, und sie nehmen nach beiden Polen hin ab (bei der ganzen Intensität war es umgekehrt). Man findet daher auch hier meist doppelte Linien für denselben Wert von \(X\), die eine nördlich, die andere südlich vom Äquator. Z. B. findet man für \(X=+700\) eine Linie nördlich vom Äquator, dem sie sich bei \(330^0\) Länge auf \(22^0\,30'\) nähert, während sie sich bei \(60^0\) Länge über \(49^0\) davon entfernt; eine zweite südlich vom Äquator, dem sie sich bei \(33^0\) Länge auf \(8^0\) nähert, während sie zwischen \(330^0\) und \(340^0\) Länge über den 70. Breitengrad hinausgeht. Dasselbe findet man auch für \(X=+800\), nur dass die beiden Linien, die diesem Wert von \(X\) entsprechen, bei \(357^0\) Länge einander sehr nahe kommen. Für \(X=+816,9\) stoßen beide Linien bei \(6^0\) N. Breite \(357^0\) Länge in einem Punkt zusammen und bilden die Figur einer 8 (von der in der Karte die Kreuzungsstelle dargestellt ist). Bisher hatten die beiden Linien gleicher Werte von \(X\) die Karte in drei Teile geteilt, in einen nördlichen und einen südlichen Teil geringerer nördlicher Intensität und in eine mittlere Zone größerer nördlicher Intensität. Von nun an vereinigen sich die beiden ersten Teile an der oben bezeichneten Kreuzungsstelle. Betrachtet man z. B. die Linie für \(X=+900\) (die nur einfach vorhanden ist), so sieht man, dass sie einen Raum größerer Intensitäten nahe am Äquator umschließt, der nicht mehr die ganze Erde umschließt, sondern von \(321^0\) über \(0^0\) bis \(27^0\) Länge eine Lücke lässt. Für wachsende \(X\) verengt sich dieser Raum bei \(160^0\) Länge, und für \(X=+963\) stoßen entgegengesetzte Teile der Begrenzungslinie bei \(15^0\) S. Breite \(160^0\) Länge in einem
\clearpage\SourceLeaf{369}\HistoricalHead{360}{L}{ATLAS DES ERDMAGNETISMUS.}
\noindent Punkt zusammen, sodass die Figur einer liegenden \(\infty\) gebildet wird, die in der Karte vollständig gezeichnet ist. Von nun an bleiben von der mittleren Zone größerer Intensitäten bloß zwei Inseln übrig, von denen die eine für \(X=+1050{,}6\) bei \(12^0\) N. Breite \(104^0\) Länge, die andere für \(X=+1056{,}2\) bei \(1^0\) N. Breite \(255^0\) Länge verschwindet. In diesem letzten Punkt findet sich also die größte nördliche Intensität auf der ganzen Erde.

In der bisherigen Beschreibung der vorliegenden Tafel V. fällt eine große Ähnlichkeit mit der in § 13 gegebenen Beschreibung der Tafel XVII. der isodynamischen Linien auf, nur mit dem Unterschied, dass in den Gegenden, in denen dort Kreuzungspunkte, hier Minimumwerte, in denen aber hier Kreuzungspunkte, dort Maximumwerte gefunden werden; doch steht die Lage jener Punkte mit diesen in keinem notwendigen Zusammenhang und stimmt keineswegs genau überein.

Merkwürdig ist die Gestalt der Linien gleicher Werte von \(X\) unterhalb der Südspitze von Afrika, wo \(X\) schon \(33^0\) vom Äquator so abgenommen hat, dass sie bloß \(+500\) beträgt, während \(X\) denselben Wert bei derselben Länge (etwa \(40^0\)) auch noch \(70^0\) vom Äquator besitzt. In der von der Linie für \(X=+500\) dort gebildeten Bucht ändert sich der Wert von \(X\) nur sehr wenig.

\bigskip\Needspace{6\baselineskip}
\begin{center}§ 16.\quad \textls[120]{Tafel VI.}\quad \textls[120]{Karte für die Linien gleicher nördlicher}\\ \textls[120]{Intensität} \(X\) \textls[120]{in stereographischer Projektion.}\end{center}

In den beiden Polargegenden, die diese Karte in stereographischer Projektion bis zum 65\,sten Breitengrad darstellt, wollen wir unsere Aufmerksamkeit zuerst auf die beiden astronomischen und magnetischen Pole richten. Da in den magnetischen Polen die horizontale Intensität verschwindet (§ 2), verschwindet auch die nördliche Intensität \(X\), d.~h. die Linie für \(X=0\) geht durch die magnetischen Pole. Unsere Karte bestätigt dies, wenn man diese Pole ansetzt in
\begin{center}\(73^0\,35'\) N. Breite \(264^0\,21'\) Länge,\\ \(72^0\,35'\) S. Breite \(152^0\,30'\) Länge.\end{center}
\noindent Dieselbe Linie muss aber auch durch den astronomischen Pol gehen, weil dieser Punkt als zu demjenigen Meridian gehörig betrachtet werden kann, auf dem die Magnetnadel dort senkrecht steht, wobei dann die Intensität \(X\) in
\clearpage\SourceLeaf{370}\HistoricalHead{361}{R}{VI. STEREOGRAPHISCHE KARTE DER LINIEN GLEICHER N. INTENSITÄT.}\HistoricalFoot{XII.}{46}
\noindent der Richtung dieses Meridians null ist. Tatsächlich sieht man auf der Karte die Linien für \(X=0\) sowohl in der nördlichen als auch in der südlichen Polargegend durch den astronomischen Pol gehen. Dieser Punkt kann aber auch als zu demjenigen Meridian gehörig betrachtet werden, der mit der Richtung der Magnetnadel zusammenfällt, wobei dann die Intensität \(X\) in der Richtung dieses Meridians der gesamten horizontalen Intensität in diesem Punkt gleichkommt, d. h. im Nordpol \(=118{,}7\), im Südpol \(=453{,}0\). Man erkennt hiernach leicht, dass durch jenen Punkt alle Linien für \(X<+118{,}7\) und \(X>-118{,}7\), durch diesen Punkt alle Linien für \(X<+453\) und \(X>-453\) gehen müssen, wenn man beachtet, dass nördlich und südlich auf entgegengesetzten Seiten des Pols ihre Bedeutung wechseln und daher die Intensität \(X\) in einer durch den Pol gehenden Linie, die diesseits nördlich oder positiv hieß, jenseits als südlich oder negativ bezeichnet wird, und umgekehrt. Hieraus ergibt sich von selbst, dass in beiden Polargegenden Flächen vorkommen, in denen die Intensität \(X\) südlich oder negativ ist, was in der vorigen Tafel zwischen \(70^0\) nördlicher und südlicher Breite nicht der Fall war, wo die Intensität überall nördlich oder positiv gefunden wurde. Demnach sind nun auf unserer Tafel die Linien für positive und negative Werte von \(X\) in der nördlichen Polargegend für die von 50 zu 50 fortschreitenden Werte mit Ausnahme der Werte \(+250\) und \(+350\), in der südlichen Polargegend für die von 100 zu 100 fortschreitenden Werte und außerdem für den Wert \(+650\) gezeichnet worden. Die Linie für \(X=0\) läuft in sich selbst zurück und umschließt die Fläche der südlichen oder negativen Werte von \(X\). In dieser Fläche gibt es einen Punkt, in dem der Wert von \(X\) ein Minimum oder die südliche Intensität ein Maximum ist. Man bemerkt, dass dieser Punkt nicht in der Mitte der Fläche, sondern am Rand, nämlich im Pol selbst liegt.

\bigskip\bigskip
\begin{center}\textls[120]{§ 17.\quad Tafel VII.\quad Karte für die Linien gleicher westlicher}\\
\textls[120]{Intensität \(Y\) nach \textsc{Mercators} Projektion.}\end{center}

Auf dieser Tafel sind die Linien zwischen \(70^0\) nördlicher und südlicher Breite für positive und negative Werte von \(Y\), und zwar für die von 50 zu 50 fortschreitenden Werte und außerdem teilweise, zur besseren Übersicht der Übergänge, für folgende Werte von \(Y\):
\clearpage\SourceLeaf{371}\HistoricalHead{362}{L}{ATLAS DES ERDMAGNETISMUS.}
\[
+287{,}9;\quad-19{,}0;\quad-75{,}0;\quad-160{,}9;\quad-166{,}4
\]
\noindent dargestellt worden.

Gleich auf den ersten Blick fällt in vielen Beziehungen eine große Ähnlichkeit zwischen dieser Tafel und Taf. XIII. für die isogonischen Linien ins Auge, wenn sich auch bei aufmerksamerer Betrachtung sehr wesentliche Unterschiede ergeben. Beide Karten haben \textls[120]{erstens} drei Linien ganz gemeinsam, weil die Linien verschwindender Deklination auch Linien verschwindender westlicher Intensität sind (§ 7), wodurch die vorliegende Tafel in dieselben Unterabteilungen wie jene zerfällt (§ 9), nämlich in zwei Unterabteilungen, in denen die Intensität \(Y\) westlich oder positiv ist, und in eine, in der sie östlich oder negativ ist. \textls[120]{Ferner} weichen überall, wo die Deklination gering ist, die Linien für gleiche Werte von \(Y\) von den isogonischen Linien sehr wenig ab. Im Allgemeinen gilt dies für die Gegenden nahe am Äquator, wo nur in Afrika die Deklination auf \(22^0\) steigt und darum dort auch die Gestalt beider Liniensysteme beträchtlich abweicht. Weiter vom Äquator entfernt ist fast in ganz Asien die Deklination gering, und man bemerkt daher dort eine sehr große Ähnlichkeit zwischen beiden Tafeln, besonders in der Nähe der in sich selbst zurücklaufenden Linie verschwindender Deklination im östlichen Asien. Mit Ausnahme dieser Gegend nimmt die Ähnlichkeit beider Tafeln mit der Entfernung vom Äquator ab, und man kann im Voraus erwarten, dass in den Polargegenden gar nichts von einer solchen Ähnlichkeit wahrgenommen wird. ---

Wir bemerken noch ein Haupt-Maximum und Haupt-Minimum und ein Neben-Maximum und zwei Neben-Minima sowie vier Kreuzungspunkte auf dieser Karte, nämlich
\begin{center}
\begin{tabular}{@{}l@{\quad}c@{\,}r@{\quad}c@{\quad}r@{\ }l@{\quad}r@{\ }l@{}}
Haupt-Maximum & \(+\) & 339,7 & in & \(5^0\) & N.\,Breite & \(10^0\) & Länge \\
Haupt-Minimum & \(-\) & 224,5 & » & \(41^0\) & N.\,Breite & \(215^0\) & Länge \\
Neben-Maximum & \(+\) & 33,7 & » & \(41^0\) & N.\,Breite & \(131^0\) & Länge \\
Neben-Minimum 1. & \(-\) & 90,8 & » & \(15^0\) & S.\,Breite & \(220^0\) & Länge \\
Neben-Minimum 2. & \(-\) & 87,5 & » & \(30^0\) & N.\,Breite & \(81^0\) & Länge \\[1.5ex]
Kreuzungspunkt 1. & \(+\) & 287,9 & in & \(34^0\) & S.\,Breite & \(26^0\) & Länge \\
Kreuzungspunkt 2. & \(-\) & 19,0 & » & \(1^0\) & N.\,Breite & \(118^0\) & Länge \\
Kreuzungspunkt 3. & \(-\) & 160,9 & » & \(9^0\) & N.\,Breite & \(256^0\) & Länge \\
Kreuzungspunkt 4. & \(-\) & 166,4 & » & \(4^0\) & N.\,Breite & \(182^0\) & Länge.
\end{tabular}
\end{center}
\clearpage\SourceLeaf{372}\HistoricalHead{363}{R}{VII. VIII. LINIEN GLEICHER WESTLICHER INTENSITÄT.}\HistoricalFoot{}{46*}
\begin{center}\textls[120]{\S~18.\quad Tafel VIII.\quad \SourceUncertain{[}{.}Karte] für die Linien gleicher westlicher}\\ \textls[120]{Intensität \(Y\) nach stereographischer Projektion.}\end{center}

Auf dieser Tafel sind in beiden Polargegenden die Linien für positive und negative Werte von \(Y\) für die von 50 zu 50 fortschreitenden Werte und außerdem in der nördlichen zur Verdeutlichung der Übergänge die Linien für folgende Werte von \(Y\) dargestellt worden:
\[
+175;\quad\pm110;\quad\pm106{,}5;\quad\pm60;\quad\pm53{,}3.
\]

Diese Tafel stimmt mit Tafel XIV. für die isogonischen Linien bloß darin überein, dass durch jede Polargegend eine Linie verschwindender Deklination und verschwindender westlicher Intensität geht, die gleich sind. Diese Linie begrenzt hier, ähnlich wie dort, die Gegenden westlicher (positiver und östlicher (negativer) Intensitäten. Auch schneiden sich in dieser Tafel im wahren Pol mehrere Linien, aber nicht alle wie Taf. XIV., sondern nur diejenigen, für die die Werte von \(X\) den Werten von \(Y\) in den auf Taf. VI. sich schneidenden Linien gleich sind. Sehr verschieden sind die nördliche und die südliche Polargegend auf dieser Karte: diese wird von einem sehr regelmäßigen, jene von einem sehr unregelmäßigen Liniensystem bedeckt. Auffallend ist besonders der Unterschied, dass sich in der südlichen Polargegend die größeren östlichen und westlichen Intensitäten vom wahren Pol unter rechtem Winkel gegen die 0-Linie ausbreiten, beide Maxima aber im Pol zusammenfallen; in der nördlichen Polargegend fallen diese Maxima nicht im Pol zusammen, sondern in großer Entfernung vom Pol außerhalb unserer Tafel, und wir haben ihre Lage bei der Betrachtung der vorigen Taf. VII. kennengelernt. --- In der nördlichen Polargegend sind noch zwei Kreuzungspunkte zu erwähnen, nämlich
\begin{align*}
Y&=-\phantom{1}\phantom{0}53{,}3\ \text{ in }\ 77^0\ \text{N. Breite}\ \ \phantom{1}94^0\ \text{Länge,}\\
Y&=-106{,}5\ \text{ in }\ 84^0\ \text{N. Breite}\ \ 181^0\ \text{Länge.}
\end{align*}

\bigskip
\begin{center}\textls[120]{\S~19.\quad Tafel XI.\quad Karte für die Linien gleicher horizontaler}\\ \textls[120]{Intensität nach \textsc{Mercators} Projektion.}\end{center}

Ehe zur Karte der letzten der drei rechtwinkligen Komponenten übergegangen wird, nämlich zur Karte für die Linien gleicher vertikaler Inten-
\clearpage\SourceLeaf{373}\HistoricalHead{364}{L}{ATLAS DES ERDMAGNETISMUS.}
\noindent sität, mögen hier zunächst einige Betrachtungen über die Karte für die Linien gleicher horizontaler Intensität eingeschoben werden, wegen ihrer näheren Beziehungen zu den vorhergehenden Karten, die auch Linien gleicher horizontaler Intensität, aber getrennt nach nördlicher und westlicher Richtung, darstellten.

Tafel XI. für die Linien gleicher horizontaler Intensität von \(70^0\) nördlicher bis \(70^0\) südlicher Breite nach \textsc{Mercators} Projektion ist der entsprechenden Taf. V. für die Linien gleicher nördlicher Intensität in vielen Beziehungen so ähnlich, dass die Beschreibung dieser (\S~15) großenteils auch auf jene passt. Daher bedarf es hier nur weniger ergänzender Bemerkungen. \textls[120]{Erstens}, so ähnlich beide Karten sind, so haben sie doch weder eine Linie noch einen Punkt miteinander gemeinsam; insbesondere liegen zwar die Maxima und Kreuzungspunkte auf beiden Karten sehr nahe, fallen aber doch nicht zusammen. \textls[120]{Zweitens}, wie in Taf. V. die Lage der Maxima und Kreuzungspunkte der Lage der Kreuzungspunkte und Minima in Taf. XVIII. für die isodynamischen Linien entsprach, so lässt sich nun etwas Ähnliches erwarten, wenn man Taf. XI. und XVIII. vergleicht, was durch folgende Zusammenstellung der Lage dieser Punkte in allen drei Karten bestätigt wird.

\begin{center}

\end{center}

Schließlich ist \textls[120]{drittens} noch hervorzuheben, dass sich in Taf. XI. bei der horizontalen
\clearpage\SourceLeaf{374}\HistoricalHead{365}{R}{XI. XII. LINIEN GLEICHER HORIZONTALER INTENSITÄT.}
\noindent Intensität noch ein Maximum, ein Minimum und zwei Kreuzungspunkte finden, die in den beiden anderen Tafeln fehlen, nämlich ein
\begin{center}%
\end{center}

\bigskip
\begin{center}\S~20.\quad\textls[120]{Tafel XII.}\quad\textls[120]{Karte für die Linien gleicher horizontaler Intensität nach stereographischer Projektion.}\end{center}

Ganz anders als mit dem in der vorigen Karte dargestellten Erdgürtel von \(70^0\) nördlicher bis \(70^0\) südlicher Breite verhält es sich mit den auf der vorliegenden Karte bis zum 65. Breitengrad dargestellten Polargegenden. Hier zeigen die Linien gleicher horizontaler Intensität mit den Linien gleicher nördlicher Intensität gar keine Ähnlichkeit. In der letzteren Karte schnitten sich fast alle Linien im astronomischen Pol, in der vorliegenden Karte findet nicht nur im Pol kein Schnitt statt, sondern überhaupt nirgends. Dort gab es eine in sich selbst zurücklaufende Linie, auf der die nördliche Intensität null war und die die Fläche der südlichen Intensitäten umschloss; hier gibt es in jeder Polargegend nur einen Punkt, in dem die horizontale Intensität null ist, und dieser Punkt ist in der nördlichen Polargegend der magnetische Südpol, in der südlichen Polargegend der magnetische Nordpol. Negative Intensitäten kommen hier gar nicht vor, weil hier bloß die Größe und nicht die Richtung der Kraft in Betracht kommt. --- Man findet auf der Karte alle Linien, auf denen der Wert der horizontalen Intensität von 100 zu 100 fortschreitet.

\bigskip
\begin{center}\S~21.\quad\textls[120]{Tafel IX.}\quad\textls[120]{Karte für die Linien gleicher vertikaler Intensität} \(Z\) \textls[120]{nach} \textsc{Mercators} \textls[120]{Projektion.}\end{center}

Diese Tafel enthält die Linien gleicher vertikaler Intensität \(Z\) von \(70^0\) nördlicher bis \(70^0\) südlicher Breite nach \textsc{Mercators} Projektion. Die Werte von \(Z\), für die auf unserer Karte die Linien gezogen sind, schreiten von \(-2200\) bis \(+1600\) von 200 zu 200 Einheiten fort. Außerdem sind noch die Linien für \(+1700\) und \(+1730\) angegeben, sowie der Punkt, in dem
\clearpage\SourceLeaf{375}\HistoricalHead{366}{L}{ATLAS DES ERDMAGNETISMUS.}
\noindent die positiven Werte von \(Z\) ihr Maximum erreichen. Das positive Vorzeichen deutet an, dass der vertikale Teil des Erdmagnetismus den Nordpol der Magnetnadel nach unten zieht, das negative, dass er ihren Südpol nach unten zieht. Auf der Linie, für die \(Z=0\) ist, ist die Richtung der magnetischen Kraft horizontal. Diese Linie fällt mit derjenigen, auf der die Inklination null ist (auf Taf. XV.), ganz zusammen, und man wird überhaupt eine große Ähnlichkeit zwischen dem mittleren Teil unserer Karte, dem ohne Rücksicht auf das Vorzeichen kleine Werte von \(Z\) entsprechen, und dem korrespondierenden Teil der Inklinationskarte (Taf. XV.) finden. Mit der Entfernung von der Linie, für die \(Z=0\) ist, wird diese Ähnlichkeit nach und nach geringer und verliert sich zuletzt ganz; dafür tritt eine Ähnlichkeit mit den Linien für gleiche Werte der ganzen Intensität hervor, die sich sowohl in der Lage des Punktes, an dem ein Maximumwert stattfindet, als auch in der Gestalt der Linien, die diesen Punkt unmittelbar umgeben, erkennen lässt. Auf unserer Karte fällt der Punkt, an dem die vertikale Intensität positiv und ein Maximum ist, auf \(58^0\,41'\) nördl. Breite und \(262^0\,4'\) Länge; der größte Wert selbst ergibt sich zu \(+1747{,}92\). Die diesen Punkt unmittelbar umgebenden Kurven haben eine elliptische Form, deren große Achse von Nordwest nach Südost verläuft. In Taf. XVII. finden wir den korrespondierenden Punkt, an dem die ganze Intensität ein Maximum ist, bei \(54^0\,26'\) nördl. Breite und \(261^0\,27'\) Länge, und die ihn unmittelbar umgebenden Kurven haben eine ähnliche Lage und Gestalt wie die für \(Z\).

\bigskip
\begin{center}§ 22.\quad \textls[120]{Tafel X.}\quad [\textls[120]{Karte}] \textls[120]{für die Linien gleicher vertikaler Intensität} \(Z\) \textls[120]{nach stereographischer Projektion.}\end{center}
Tafel X. gibt die Polargegenden in derselben Ausdehnung und Form wie zuvor. Die zweite Abteilung enthält die Linien, zu denen folgende Werte von \(Z\) gehören: \(+1500\), \(+1600\), \(+1650\), \(+1675\), \(+1700\), \(+1725\), soweit diese Linien zwischen dem Pol und \(65^0\) nördlicher Breite liegen. Die für die nördlichen Teile der ersten Abteilung angedeutete Ähnlichkeit mit Taf. XVII. tritt auch hier mit Taf. XVIII., zweite Abt., hervor, wenn auch weniger ins Auge fallend. In Taf. XVIII. zeigten sich ein Maximum bei \(71^0\,21'\) nördl. Breite und \(119^0\,57'\) Länge und ein Kreuzungspunkt. Beide
\clearpage\SourceLeaf{376}\HistoricalHead{367}{R}{IX. X. LINIEN GLEICHER VERTIKALER INTENSITÄT.}
\noindent fehlen auf Taf. X., doch ist eine Tendenz zum Maximum und zu einem Schnittpunkt nicht zu verkennen.

Die dritte Abteilung enthält, von 200 zu 200 Einheiten fortschreitend, die den vertikalen Intensitäten von \(-1400\) bis \(-2200\) entsprechenden Linien und außerdem die Linie für \(-2250\). Der Punkt, in dem die vertikale Intensität den größten negativen Wert erreicht, fällt in diese Abteilung, und zwar auf \(70^0\,50'\) südlicher Breite und \(158^0\,22'\) Länge. Der Wert dieses Maximums selbst ist \(-2258{,}76\). Die ganze Intensität zeigte in der entsprechenden Abteilung ein Maximum bei \(70^0\,9'\) Breite und \(160^0\,26'\) Länge. Die Gestalt der Linien, die beide Maximumpunkte umgeben, zeigt wieder einen hohen Grad von Ähnlichkeit.

\bigskip\bigskip
\noindent\hangindent=2em\hangafter=1 § 23[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Von diesem Paragraphen an sind in der Originalausgabe die Nummern um 1 zu groß; auf dieses Versehen wird in einer »Verbesserung« auf S. 36 der Originalausgabe hingewiesen.]}\endgroup]. \textls[120]{Tafel III. Karte für die ideale Verteilung der magnetischen Fluida auf der Erdoberfläche nach \textsc{Mercators} Projektion.}

In den \textls[120]{bisher} betrachteten Karten ist die Gesamtheit der \textls[120]{Wirkungen} des Erdmagnetismus auf der Erdoberfläche vollständig dargestellt worden, und zwar auf \textls[120]{dreifache} Weise:
\begin{center}
\textls[120]{erstens} durch Deklination, Inklination und Intensität,\\
Tafel XIII. bis XVIII.;\\[.3\baselineskip]
\textls[120]{zweitens} durch nördliche, westliche und vertikale Intensität,\\
Tafel V. bis X.;\\[.3\baselineskip]
\textls[120]{drittens} durch horizontale und vertikale Intensität und Deklination,\\
Tafel IX. bis XIV.
\end{center}

Es wäre sehr interessant, wenn auch die \textls[120]{Ursachen} durch eine bildliche Darstellung auf einfache und verständliche Weise vor Augen geführt werden könnten. Eine solche Darstellung ist nach Anleitung der Theorie tatsächlich möglich und wird hier in der Karte Taf. III. und IV. gegeben, die mit den Worten überschrieben sind:
\begin{center}»Ideale Verteilung des Erdmagnetismus auf der Erdoberfläche«.\end{center}
\clearpage\SourceLeaf{377}\HistoricalHead{368}{L}{ATLAS DES ERDMAGNETISMUS.}
\noindent Der \textls[120]{Erdmagnetismus} ist die Ursache der auf der Erdoberfläche beobachteten magnetischen Erscheinungen, und eine Darstellung dieser Ursachen besteht in der Angabe der \textls[120]{Verteilung} jenes Magnetismus.

Man erinnere sich hierbei\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Siehe \textsc{Schumachers} Jahrbuch für 1836 [Werke V, S. 315---344, besonders S. 320.]}\endgroup, dass man sich unter \textls[120]{Magnetismus} überhaupt zwei feine Stoffe vorzustellen hat, die magnetische \textls[120]{Fluida} heißen (um ihre leichte Beweglichkeit im weichen Eisen zu bezeichnen) und die man durch die Zusätze \textls[120]{nördliches} und \textls[120]{südliches} Fluidum unterscheidet. Von diesen magnetischen Fluida, die man sich in der Erde wie in allen Magneten verbreitet denkt, nimmt man an, dass sie aufeinander wirken, die gleichnamigen abstoßend, die ungleichnamigen anziehend, und zwar wissen wir jetzt aus genauen Versuchen, dass die Stärke dieser Abstoßung oder Anziehung zwischen zwei Teilchen solcher Flüssigkeiten im umgekehrten Verhältnis zum Quadrat der Entfernung steht. Unter \textls[120]{Erdmagnetismus} versteht man die in der Erde verbreiteten magnetischen Fluida, und die Kenntnis der \textls[120]{Menge}, die von jedem dieser beiden Fluida in der Erde enthalten ist, und die Kenntnis ihrer \textls[120]{Verteilung} bilden zusammen die vollständige Kenntnis der \textls[120]{Ursachen aller erdmagnetischen Erscheinungen}.

Nun ist es aber unmöglich, eine solche vollständige Kenntnis dieser Ursachen zu erlangen, auch wenn man alle Wirkungen im ganzen äußeren Weltraum erforscht hätte; denn man kann z.\ B. von dem im Inneren der Erde wirklich befindlichen Magnetismus nach Belieben \textls[120]{mehr oder weniger oder allen} so auf der Oberfläche verteilen, dass die Wirkungen im ganzen Weltraum dadurch gar keine Änderungen erleiden. Für eine \textls[120]{bildliche} Darstellung der Ursachen ist es daher am zweckmäßigsten, allen \textls[120]{Magnetismus hiernach auf der Erdoberfläche} zu verteilen, weil die Verteilung auf einer \textls[120]{Fläche} bildlich darstellbar ist, was von der Verteilung in einem körperlichen Raum nicht gilt. Weil man aber von dieser Verteilung nicht behaupten kann, dass sie die \textls[120]{wirkliche} sei, sondern nur, dass sie im ganzen Weltraum dieselben Wirkungen hervorbringe, wird sie als eine \textls[120]{ideale} bezeichnet. Da es unmöglich ist, jene \textls[120]{wirkliche} Verteilung anzugeben, kann man, wenn man nach den Ursachen der erdmagnetischen Erscheinungen fragt, nicht mehr verlangen als diese \textls[120]{ideale}.
\clearpage\SourceLeaf{378}\HistoricalHead{369}{R}{III. MERCATOR-KARTE DER IDEALEN VERTEILUNG.}\HistoricalFoot{XII.}{47}
Diese \textls[120]{ideale} Verteilung ist auf Taf. III. und IV. bildlich dargestellt, indem durch Linien alle Punkte der Erdoberfläche verbunden sind, in denen der Theorie nach die \textls[120]{Dichtigkeit} des magnetischen Fluidums \textls[120]{gleich} groß angenommen werden muss. Zur Bestimmung der \textls[120]{Größe} der Dichtigkeit ist jeder Linie eine Zahl beigeschrieben worden, die sie zwar in einem willkürlichen Maß ausdrückt (dem das übliche willkürliche Maß der magnetischen Intensität zugrunde liegt), die aber durch den in § 5 angegebenen Reduktionsfaktor 0,0034941 leicht auf ein absolutes Maß gebracht werden kann.

Betrachten wir zunächst den Erdgürtel zwischen \(70^0\) nördlicher und \(70^0\) südlicher Breite, wie er auf Tafel III. nach \textsc{Mercators} Projektion dargestellt ist. Hier sind die Linien, die den Dichtigkeiten \(-175\) bis \(+250\) entsprechen, in Schritten von 25 zu 25 Einheiten angegeben, außerdem noch die Linien für \(-198{,}2\), \(-203\), \(-207\) und für \(+270\). Die Linie, durch die die Punkte verbunden sind, in denen die Dichtigkeit des magnetischen Fluidums null ist, schneidet den Äquator bei \(6^0\) und \(185^0\) Länge; nach Norden entfernt sie sich bis auf \(16^0\), nach Süden bis auf \(15\tfrac{1}{2}{}^0\) von ihm. Außerdem ist noch ein zweites Maximum der Breite von \(7^0\,48'\) bei \(140^0\) Länge und ein Minimum von \(7^0\) bei \(115^0\) Länge vorhanden. Nördlich von dieser Linie ist die Dichtigkeit negativ angegeben, südlich davon ist sie überall positiv, wodurch angezeigt werden soll, dass man sich den nördlichen Teil der Erdoberfläche mit südlichem magnetischem Fluidum, den südlichen Teil mit Nordmagnetismus bedeckt denken muss. An der Gestalt der nördlicheren Linien sehen wir, dass die größten nördlichen Entfernungen vom Äquator rasch zunehmen, während der kleinste Abstand viel langsamer wächst. Bei \(55^0\,26'\) nördlicher Breite und \(262^0\,54'\) Länge liegt ein Punkt, an dem die Anhäufung des südlichen magnetischen Fluidums ein Maximum ist. Die Dichtigkeit beträgt hier 209,1 der von uns gewählten Einheiten. Dieser Punkt fällt mit demjenigen, an dem die Intensität ein Maximum war (\(54^0\,32'\) Breite[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{In § 21, oben S. 366, ist die nördliche Breite des Punktes, an dem die ganze Intensität ein Maximum ist, mit \(54^0\,26'\) angegeben.]}\endgroup] und \(261^0\,27'\) Länge), nicht zusammen, liegt aber in seiner Nähe.

Die Linien, auf denen man sich das nördliche magnetische Fluidum gleich verteilt denken kann, liegen südlich von der Linie, auf der die Dichtigkeit null
\clearpage\SourceLeaf{379}\HistoricalHead{370}{L}{ATLAS DES ERDMAGNETISMUS.}
\noindent ist; ihre Gestalt wird nach Süden hin regelmäßiger, indem die Wellenform, die bei den nördlichen Kurven immer stärker hervortrat, sich nach und nach ganz verliert. --- Schließlich sei noch auf die große Ähnlichkeit aufmerksam gemacht, die zwischen dem Liniensystem dieser Karte und dem der gleichen Werte der vertikalen Intensität auf Taf. IX. besteht und die hier bloß angedeutet werde, weil wir im folgenden §, nach der Betrachtung der auf Taf. IV. dargestellten Polargegenden, darauf zurückkommen werden.

\bigskip\bigskip
\begin{center}§ 24. \textls[120]{Tafel IV.}\quad \textls[120]{Karte für die ideale Verteilung der magnetischen Fluida auf der Erdoberfläche in stereographischer Projektion.}\end{center}
Die zweite Abteilung von Taf. IV. enthält die Linien, denen die Dichtigkeiten \(-175\), \(-180\), \(-185\), \(-190\), \(-194\), \(-196\), \(-198{,}19\), \(-200\) und \(-203\) entsprechen und die sämtlich nur \textls[120]{einmal} vorhanden sind. Die beiden Zweige der Linien für geringere Dichtigkeiten als \(-198{,}19\) kommen sich bei \(180^0\) Länge immer näher, und für \(-198{,}19\) treffen sich die beiden Zweige und bilden einen Kreuzungspunkt bei \(78^0\,31'\) nördl. Breite und \(177^0\,9'\) Länge, wodurch zwei isolierte Räume entstehen, in denen die Dichtigkeit größer als 198,19 ist. In jedem dieser beiden Räume liegt ein Maximum der Dichtigkeit des Südmagnetismus. Das eine davon haben wir bei der Betrachtung der ersten Abteilung schon kennengelernt; das zweite fällt in diese Abteilung, und zwar auf \(70^0\,51'\) N.\,Breite und \(115^0\,38'\) Länge. In diesem Punkt beträgt die Dichtigkeit 199,95. Auch dieser Punkt fällt mit demjenigen, an dem die ganze Intensität in derselben Gegend einen Maximalwert erreicht, nicht zusammen, sondern liegt \(31'\) südlicher und \(4^0\,19'\) östlicher als dieser. Alle Linien, denen eine Dichtigkeit zwischen \(-198{,}19\) und 199,95 entspricht, müssten sich doppelt in jedem der beiden inselförmigen Räume finden; wir haben sie jedoch nur einfach angegeben, nämlich für die Werte \(-\;199{,}0\) und \(-\;199{,}5\) auf der kleineren Insel, und haben sie auf der größeren Insel deshalb weggelassen, weil sie dort den Linien für die Werte \(-198{,}19\) und \(-200\) zu nahe gekommen wären. ---

\bigskip
Die dritte Abteilung von Taf. IV. gibt für die südliche Polargegend unserer Karte die Linien für die Dichtigkeitswerte von \(+140\) bis \(+260\) in Schritten von 20 zu
\clearpage\SourceLeaf{380}\HistoricalHead{371}{R}{IV. STEREOGRAPHISCHE KARTE DER IDEALEN VERTEILUNG.}\HistoricalFoot{}{47*}
\noindent 20 Einheiten\SourceUncertain{,}{.} außerdem noch die Linien\SourceUncertain{,}{.} die den Werten \(+272\) und \(+275\) entsprechen. Der Punkt\SourceUncertain{,}{.} an dem man sich die größte Anhäufung von nordmagnetischem Fluidum auf der Erdoberfläche denken kann, liegt bei \(70^0\,28'\) S. Breite und \(159^0\,13'\) Länge. Die Dichtigkeit beträgt dort \(+277{,}66\). Dieser Punkt liegt nicht weit von demjenigen, an dem die ganze Intensität ein Maximum ist, nämlich \(70^0\,9'\) S. Breite und \(160^0\,26'\) Länge.

Wir haben in den vorhergehenden \S\S\ häufig auf die Ähnlichkeiten aufmerksam gemacht\SourceUncertain{,}{.} die zwischen den nacheinander betrachteten Karten in manchen Gegenden bestanden. Diese Ähnlichkeiten zwischen jenen Karten konnten keine Verwunderung erregen\SourceUncertain{,}{.} weil sie nicht zufällig sind, sondern ihren Grund in einfachen und bekannten Relationen haben. In jenen Karten waren nämlich alle dargestellten Gegenstände \textls[120]{Elemente} der magnetischen Kräfte, von denen aber \textls[120]{viel mehr}, als zur vollständigen Bestimmung der letzteren nötig sind\SourceUncertain{,}{.} graphisch dargestellt wurden. Zur vollständigen Bestimmung der magnetischen Kräfte sind bekanntlich nur 3 Elemente nötig; es sind aber 7 Elemente auf den Tafeln V.—XVIII. graphisch dargestellt worden. Zwischen diesen 7 Elementen bestehen daher sehr viele und bekannte Relationen, und es ließ sich vermuten, dass manche der vielen Verwandtschaften jener 7 Elemente untereinander sich durch Ähnlichkeiten in ihren graphischen Darstellungen zu erkennen geben würden, was die nähere Prüfung auch bestätigt hat. Die Ähnlichkeiten, auf die bei jenen Karten aufmerksam gemacht worden ist, konnten daher keine Verwunderung erregen\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Die oben erwähnten Ähnlichkeiten und Verwandtschaften in den Karten jener 7 Elemente, die sich alle auf die Größe und Richtung der magnetischen Kräfte beziehen, wollen wir zur Übersicht hier noch einmal kurz zusammenstellen und dabei jedes Mal andeuten, wie sich ihr Grund in bekannten Relationen einfach und leicht nachweisen lässt.\par Bezeichnen wir der Kürze halber die Deklination, Inklination, horizontale und ganze Intensität mit \(\delta\), \(i\), \(\omega\) und \(\psi\), so ist
\[
\begin{alignedat}{2}
\mathrm{tang}\,\delta&=\frac{Y}{X},&\qquad \omega&=\surd(XX+YY),\\
\mathrm{tang}\,i&=\frac{Z}{\omega},&\qquad \psi&=\surd(ZZ+\omega\omega).
\end{alignedat}
\]
\par Ist \(Y=0\), so ist auch \(\delta=0\); \textls[120]{die Linien ohne Abweichung auf der Deklinationskarte werden also mit den Linien, für die die west-}}\endgroup.
\clearpage\SourceLeaf{381}\HistoricalHead{372}{L}{ATLAS DES ERDMAGNETISMUS.}
\tolerance=9999\emergencystretch=6em
Anders verhält es sich aber mit unserer gegenwärtigen Karte im Vergleich zu allen früheren. Hier haben wir es nicht mit verwandten Elementen derselben
% [witness: below this printed line the scan shows only broken dash-like remnants of a line, then a gap; the text resumes with the end of a divided word, »liche«]
\textls[120]{liche} \penalty0 \textls[120]{Intensität} \penalty0 \textls[120]{null} \penalty0 \textls[120]{ist,} \penalty0 \textls[120]{zusammenfallen}. Kleine Änderungen von \(\delta\) hängen mit den korrespondierenden Änderungen \(\triangle X\) und \(\triangle Y\) von \(X\) und \(Y\) so zusammen, dass der Zuwachs von \(\delta\) der Größe \(X\triangle Y-Y\triangle X\) proportional ist. Die Änderungen von \(Y\) sind in der Nähe der Punkte, an denen \(Y=0\) ist, sehr groß, und wenn \(X\) bedeutend ist und die Änderungen von \(X\) nicht sehr groß sind, so wird die Änderung von \(\delta\) derjenigen von \(Y\) nahezu proportional sein, und gleichen Werten von \(\triangle Y\) werden nahezu gleiche Werte von \(\delta\) entsprechen.

\textls[120]{Es} \penalty0 \textls[120]{sind} \penalty0 \textls[120]{daher} \penalty0 \textls[120]{die} \penalty0 \textls[120]{Linien,} \penalty0 \textls[120]{die} \penalty0 \textls[120]{gleichen,} \penalty0 \textls[120]{nicht} \penalty0 \textls[120]{zu} \penalty0 \textls[120]{bedeutenden} \penalty0 \textls[120]{Werten} \penalty0 \textls[120]{der} \penalty0 \textls[120]{westlichen} \penalty0 \textls[120]{Intensität} \penalty0 \textls[120]{entsprechen,} \penalty0 \textls[120]{im} \penalty0 \textls[120]{Allgemeinen} \penalty0 \textls[120]{den} \penalty0 \textls[120]{Linien} \penalty0 \textls[120]{gleicher} \penalty0 \textls[120]{Deklination} \penalty0 \textls[120]{in} \penalty0 \textls[120]{derselben} \penalty0 \textls[120]{Gegend} \penalty0 \textls[120]{sehr} \penalty0 \textls[120]{ähnlich}. In der Nähe der magnetischen Pole zeigt sich diese Ähnlichkeit jedoch nur in geringem Maße, weil hier auch \(X\) sehr kleine Werte hat. --

Ist \(X=0\), so ist \(\delta=90^0\), \textls[120]{die} \penalty0 \textls[120]{Linien,} \penalty0 \textls[120]{für} \penalty0 \textls[120]{welche} \penalty0 \textls[120]{die} \penalty0 \textls[120]{nördliche} \penalty0 \textls[120]{Intensität} \penalty0 \textls[120]{null} \penalty0 \textls[120]{ist,} \penalty0 \textls[120]{fallen} \penalty0 \textls[120]{daher} \penalty0 \textls[120]{mit} \penalty0 \textls[120]{denjenigen,} \penalty0 \textls[120]{wo} \penalty0 \textls[120]{die} \penalty0 \textls[120]{Deklination} \penalty0 \textls[120]{\(90^0\)} \penalty0 \textls[120]{beträgt,} \penalty0 \textls[120]{zusammen}.

Da \(X\) nur in der Gegend der magnetischen Pole, wo auch \(Y\) sehr klein ist, den Wert null erhält, wird hier die Ähnlichkeit zwischen den Linien für \(X\) und für \(\delta\) nur in sehr geringer Ausdehnung stattfinden.

Die Änderungen der horizontalen Intensität sind der Größe \(X\triangle X+Y\triangle Y\) nahezu proportional. Ist \(Y=0\), so ist \(\omega=X\), \(\triangle\omega=\triangle X\). \textls[120]{In} \penalty0 \textls[120]{den} \penalty0 \textls[120]{Gegenden,} \penalty0 \textls[120]{wo} \penalty0 \textls[120]{die} \penalty0 \textls[120]{westliche} \penalty0 \textls[120]{Intensität} \penalty0 \textls[120]{gering,} \penalty0 \textls[120]{die} \penalty0 \textls[120]{nördliche} \penalty0 \textls[120]{dagegen} \penalty0 \textls[120]{bedeutend} \penalty0 \textls[120]{ist,} \penalty0 \textls[120]{werden} \penalty0 \textls[120]{die} \penalty0 \textls[120]{Linien} \penalty0 \textls[120]{gleicher} \penalty0 \textls[120]{Werte} \penalty0 \textls[120]{der} \penalty0 \textls[120]{horizontalen} \penalty0 \textls[120]{Intensität} \penalty0 \textls[120]{viel} \penalty0 \textls[120]{Ähnlichkeit} \penalty0 \textls[120]{mit} \penalty0 \textls[120]{den} \penalty0 \textls[120]{Linien} \penalty0 \textls[120]{gleicher} \penalty0 \textls[120]{nördlicher} \penalty0 \textls[120]{Intensität} \penalty0 \textls[120]{haben}. Diese Ähnlichkeit findet sich in Taf.~V. und Taf.~XI. in den dem Äquator nahe liegenden Gegenden. In der Lage der Punkte jedoch, wo ein Maximum von \(X\) oder ein Kreuzungspunkt auftritt, darf man keine große Übereinstimmung zwischen beiden Karten erwarten, weil hier die Änderungen von \(X\) sehr gering sind, während sie für \(Y\) sehr bedeutend sein können.

Da die Werte von \(Y\) nur in den Polargegenden, in geringer Ausdehnung, größer sind als die Werte von \(X\), und hier im Allgemeinen die Änderungen von \(X\) bedeutender sind als diejenigen von \(Y\), \textls[120]{findet} \penalty0 \textls[120]{zwischen} \penalty0 \textls[120]{den} \penalty0 \textls[120]{Karten} \penalty0 \textls[120]{für} \penalty0 \textls[120]{die} \penalty0 \textls[120]{westliche} \penalty0 \textls[120]{Intensität} \penalty0 \textls[120]{und} \penalty0 \textls[120]{für} \penalty0 \textls[120]{die} \penalty0 \textls[120]{horizontale} \penalty0 \textls[120]{Intensität} \penalty0 \textls[120]{nirgends} \penalty0 \textls[120]{Ähnlichkeit} \penalty0 \textls[120]{statt}.

Ist zugleich \(X=0\) und \(Y=0\), so ist \(\mathrm{tang}\,\delta=\frac{0}{0}\) und \(\omega=0\); die Punkte, wo dies der Fall ist, sind die magnetischen Pole der Erde. In ihnen ist also die Deklination unbestimmt, indem die Deklinationsnadel in jeder horizontalen
\tolerance=1000\emergencystretch=3em
\clearpage\SourceLeaf{382}\HistoricalHead{373}{R}{IV. STEREOGRAPHISCHE KARTE DER IDEALEN VERTEILUNG.}
\noindent Kräfte, sondern mit Gegenständen zu tun, die gar keine Ähnlichkeit oder Verwandtschaft miteinander haben. In allen früheren Karten wurden \textls[120]{Kräfte}

\vspace{1ex}\noindent\rule{.25\textwidth}{.4pt}\par
{\small\noindent Richtung im Gleichgewicht ist, die horizontale Intensität ist aber null. \textls[120]{Die magnetischen Pole zeichnen sich also sowohl auf der Deklinationskarte als auch auf der Karte für die horizontale Intensität als bemerkenswerte Punkte aus.} Gemeinsame Linien haben beide Karten nicht.

Gehen wir jetzt zu den Beziehungen zwischen vertikaler und horizontaler Intensität einerseits und Inklination und ganzer Intensität andererseits über. Wo \(Z=0\) ist, muss auch \(i=0\) sein; \textls[120]{die Linien verschwindender vertikaler Intensität und die Linien ohne Neigung sind daher dieselben.} In der Nähe dieser Linien ist \(\omega\) groß und ändert sich langsam, während sich \(Z\) sehr stark ändert. \textls[120]{Daher besteht in der Nähe der Linie verschwindender vertikaler Intensität und der Linie ohne Neigung eine große Ähnlichkeit zwischen dem Verlauf der Linien gleicher Werte von \(Z\) und gleicher Neigungen.}

Zu den magnetischen Polen hin wächst \(Z\), während \(\omega\) abnimmt. In den Polen selbst ist \(\omega=0\), also die Neigung \(=90^0\), \textls[120]{also zeigen sich die magnetischen Pole auch auf der Neigungskarte als ausgezeichnete Punkte.} In der Nähe dieser Punkte ist \(\omega\) sehr klein im Verhältnis zu \(Z\), und die Änderungen von \(\omega\) werden ebenfalls bald bedeutender als die Änderungen von \(Z\). \textls[120]{Hieraus folgt eine große Übereinstimmung zwischen der Gestalt der Linien gleicher horizontaler Intensität und gleicher Neigung in der Nähe der magnetischen Pole.}

Die Karte für die ganze Intensität hat mit derjenigen für die horizontale Intensität keine Ähnlichkeit, weil von den zwei Bedingungen, die für diese Ähnlichkeit erforderlich sind, nur eine erfüllt ist. Die horizontale Intensität hat in dem Teil von Taf. XI., dem geringe Breiten entsprechen, ihre größten Werte, während \(Z\) wenig von null verschieden ist; dagegen ändert sich \(\omega\) hier sehr wenig, während die Änderungen von \(Z\) sehr bedeutend sind.

In den vom Äquator weiter entfernten Gegenden ist \(Z\) sehr groß im Vergleich zu \(\omega\), und das Verhältnis zwischen den gleichzeitigen Änderungen von \(Z\) und \(\omega\) ist im Allgemeinen viel größer als das von \(\omega\) zu \(Z\). \textls[120]{Daher findet sich eine große Ähnlichkeit zwischen dem Verlauf der Linien für gleiche Werte von \(Z\) und gleiche Werte der ganzen Intensität in den den Polen näheren Gegenden, die sich jedoch nicht auf die Räume erstreckt, wo die ganze Intensität einen Maximalwert hat oder wo sich zwei Linien gleicher Intensität schneiden}, weil hier die Änderungen von \(Z\) im Vergleich zu den Änderungen von \(\omega\) zu gering sind.\par}
\clearpage\SourceLeaf{383}\HistoricalHead{374}{L}{ATLAS DES ERDMAGNETISMUS.}
\noindent nach ihrer Richtung und Größe dargestellt, in der vorliegenden Karte dagegen \textls[120]{magnetische Fluida} (nach einer idealen Verteilungsweise) nach ihrer Dichte. Je verschiedenartiger diese Dinge erscheinen, desto überraschender ist es, eine wirklich sehr große Ähnlichkeit zwischen der letzteren Karte und \textls[120]{einer} der 7 früheren zu finden, nämlich mit der Karte der vertikalen Intensitäten, umso mehr, als man unmittelbar gar keinen Grund erkennt, warum die vertikale Intensität einen Vorzug vor den übrigen 6 Elementen haben sollte, deren graphische Darstellungen eine solche Ähnlichkeit mit unserer Karte durchaus nicht zeigen. Diese Ähnlichkeit bezieht sich nicht bloß auf eine oder wenige Gegenden, sondern erstreckt sich über die ganze Erdoberfläche. Beim mittleren Erdgürtel haben wir am Schluss des vorigen \S{} bereits darauf aufmerksam gemacht. Der Augenschein bestätigt es auch in Bezug auf die Polargegenden beim Vergleich von Tafel IV. und X., denn selbst in der nördlichen Polargegend (d.~i. in der zweiten Abteilung dieser Karte) zeigt sich diese Ähnlichkeit offenbar, wenn man von der Stelle absieht\SourceUncertain{,}{.} wo sich in der nördlichen Polargegend das zweite Maximum der Dichte befindet, dem kein Maximum der vertikalen Intensität entspricht. Doch auch diese Unähnlichkeit erscheint bei näherer Prüfung von geringer Bedeutung, weil überhaupt in der Nähe von Maxima und Minima sehr kleine reale Unterschiede sehr große Verschiebungen der graphisch dargestellten Linien hervorbringen können.

Hieraus ergibt sich im Voraus die Vermutung, dass, wenn kein \textls[120]{unmittelbarer}, so doch ein \textls[120]{mittelbarer} Zusammenhang zwischen den auf beiden Karten dargestellten, ihrer Bedeutung nach so verschiedenartigen Gegenständen bestehen müsse, und dieser mittelbare Zusammenhang wird tatsächlich in dem Gegenstand gefunden, der auf der letzten noch zu erklärenden Karte dargestellt ist und dem die folgenden \S\S{} gewidmet sind.

\bigskip\Needspace{6\baselineskip}
\begin{center}\S~25.\quad \textls[120]{Tafel I.}\end{center}
\begin{center}\textls[120]{Karte für die Werte von}[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{In der Originalausgabe heißt es, abweichend von der Überschrift der Tafel I., »Karte der magnetischen Potentiale \(\dfrac{V}{R}\cdots\).« Man vgl. auch für das Folgende die Fußnote auf S. 339 oben.]}\endgroup] \(\frac{V}{R}\) \textls[120]{nach \textsc{Mercators} Projektion.}\end{center}
Nach diesen mannigfaltigen Darstellungen des Erdmagnetismus und seiner Wirkungen bleibt zu betrachten, ob noch eine von den bis-
\clearpage\SourceLeaf{384}\HistoricalHead{375}{R}{I. MERCATOR-KARTE DER WERTE \(V/R\).}
\noindent herigen wesentlich verschiedene möglich oder nützlich sei. Es lässt sich die Frage aufwerfen, ob nicht, statt die Verteilung der magnetischen Fluida selbst oder statt deren Wirkungen (d. h. die magnetischen Kräfte) \textls[120]{unmittelbar} darzustellen, etwas \textls[120]{Drittes}, von beiden ganz Verschiedenes, aber innig damit Verbundenes dargestellt werden könne, wodurch beide \textls[120]{mittelbar} ausgedrückt und zugleich ihr \textls[120]{gesetzmäßiger Zusammenhang} veranschaulicht würde.

Ein solches darstellbares \textls[120]{Drittes} gibt es wirklich, wie die Theorie beweist; es führt den Namen des
\begin{center}\textls[120]{magnetischen Potentials}\end{center}
\noindent und wird (wenigstens für die Erdoberfläche, für die es hier allein vorkommen wird) bezeichnet mit
\[
\frac{V}{R},
\]
\noindent wie man es in den Überschriften Taf. I. und II. angegeben findet.

Hätte dieses \textls[120]{magnetische Potential} auch weiter keine \textls[120]{physikalische Bedeutung} und wäre nur etwas \textls[120]{Ideelles}, auf das die Theorie führte, das man sich bloß zur Erleichterung der Übersicht über das physisch Existierende vorstellte, so würde man sich dieses von der Theorie dargebotenen Hilfsmittels bedienen, weil kein Grund vorhanden ist, irgendein Mittel zu verschmähen, durch das man sich die Übersicht über die Erscheinungen erleichtern kann. Umso mehr Grund hat man aber, jenes magnetische Potential zu beachten und zu benutzen, wenn es nicht bloß etwas Ideelles ist, sondern wirklich eine \textls[120]{physikalische Bedeutung} hat, und zwar eine sehr wichtige. --- Im \textls[120]{ersteren} Fall wäre jenes Potential als eine \textls[120]{Hilfsgröße} zu betrachten, die für jeden Punkt der Erdoberfläche (im Allgemeinen für jeden Punkt des Weltraums) einen bestimmten Wert besäße, der vom Abstand dieses Punktes von allen Teilchen der in der Erde enthaltenen magnetischen Fluida abhängt, wobei die Art der Abhängigkeit in der Theorie genau bezeichnet ist, und es würde sich bloß darum handeln, \textls[120]{wie} es den Zweck erfüllt, die magnetischen \textls[120]{Ursachen} und \textls[120]{Wirkungen} und deren \textls[120]{Verkettung} am besten und leichtesten zu überblicken. --- Im \textls[120]{anderen} Fall aber, in dem das magnetische Potential eine physikalische Bedeutung hat, würde außer der Erfüllung jenes \textls[120]{Zwecks} auch diese physikalische Bedeutung an und für sich selbst in Betracht kommen
\clearpage\SourceLeaf{385}\HistoricalHead{376}{L}{ATLAS DES ERDMAGNETISMUS.}
\noindent und eine genaue Erklärung desto mehr verdienen, je mehr daraus hervorgeht, dass man durch die Betrachtung der Potentiale den \textls[120]{Zusammenhang der Erscheinungen an ihrer Wurzel} fasst, wodurch die Dienste, die sie zur Erreichung des obigen Zweckes leisten, erklärlich werden. Es soll daher \textls[120]{zuerst} eine solche Erklärung der
\begin{center}\textls[120]{physikalischen Bedeutung der Potentiale}\end{center}
\noindent vorausgeschickt und \textls[120]{sodann} der Nutzen gezeigt werden, den ihre Betrachtung für die Übersicht über die magnetischen Erscheinungen und ihre Verkettung gewährt.

Auch \textls[120]{unwahrnehmbaren} Dingen kann \textls[120]{physikalische Bedeutung}, d. h. physische Existenz und Wirksamkeit, zugeschrieben werden; so wird z. B. nach der Theorie des Lichts dem Lichtäther eine sehr wichtige physikalische Bedeutung beigelegt. Wendet man dies auf unseren Fall an, so müssen wir den \textls[120]{magnetischen Fluida} und den darin \textls[120]{wirksamen Kräften} auch eine \textls[120]{physikalische Bedeutung} zuschreiben. Dies vorausgesetzt, denke man sich \raisebox{-1.2em}{\begin{tikzpicture}[x=1cm,y=1cm]\draw (0,0.45)--(1.6,0.45)--(1.6,0)--(0,0);\fill (1.95,-0.12) circle (0.035);\node[font=\scriptsize\itshape] at (1.5,-0.32) {A};\node[font=\scriptsize\itshape] at (1.95,-0.32) {C};\end{tikzpicture}}\quad in \(C\) den Mittelpunkt der Erde, und \(A\) sei ein Punkt der Erdoberfläche, in dem wir das Potential \(\frac{V}{R}\) betrachten; man denke sich in \(A\) das verschlossene Ende einer Röhre, deren Querschnitt der Flächeneinheit (Quadratmillimeter) gleich ist, und denke, dass sich diese Röhre von \(A\) bis in sehr entfernte Räume erstreckt, wo die Wirkung des Erdmagnetismus verschwindet oder ganz unmerklich wird. Diese Röhre denke man sich mit \textls[120]{nördlichem} magnetischem Fluidum so gefüllt, dass jede Volumeneinheit \textls[120]{ein} Maß dieser Flüssigkeit (nach dem in der \textit{Intensitas vis magneticae} festgesetzten absoluten Maß) enthält:
{\leftskip=2.5em\noindent\textls[120]{das erdmagnetische Potential} \(\frac{V}{R}\) \textls[120]{im Punkt} \(A\) \textls[120]{bedeutet dann den Druck jener von der Erde angezogenen Flüssigkeit auf den Boden der Röhre.}\par}
\noindent Sollte dieser Druck negativ sein (d. h. die Flüssigkeit in der Röhre von der Erde abgestoßen werden), so kann man sich die Röhre mit \textls[120]{südlichem} Fluidum gefüllt denken, wobei dann das Potential \(\frac{V}{R}\) im Punkt \(A\) den Druck bedeutet, der dem Druck der Flüssigkeit am Boden das Gleichgewicht hält. Nach Festsetzung eines absoluten Druckmaßes (nämlich des absoluten Kraftmaßes, gleichmäßig auf die Flächeneinheit verteilt) kann jener Druck durch eine \textls[120]{Zahl} bestimmt werden, und diese Zahl ist der Wert von \(\frac{V}{R}\) im Punkt
\clearpage\SourceLeaf{386}\HistoricalHead{377}{R}{MERCATOR-KARTE DER WERTE \(V/R\).}\HistoricalFoot{XII.}{48}
\noindent\(A\) \textls[120]{nach absolutem Maß}. Über die Reduktion solcher Werte auf das unseren Karten und Zahlen zugrunde gelegte \textls[120]{willkürliche Maß} braucht nichts hinzugefügt zu werden, als dass derselbe Reduktionsfaktor, der schon mehrmals angeführt worden ist, dazu dient. --- Die obige Bedeutung des Potentials kann schließlich, wie man leicht sieht, auf alle Punkte auch außerhalb der Erdoberfläche erweitert werden, wobei wir uns aber hier nicht länger aufhalten wollen. --- Diese Erklärung der \textls[120]{physikalischen Bedeutung} des magnetischen Potentials möge hier genügen. Es soll nun über die Potentiale auf der Erdoberfläche mithilfe der Tafeln I. und II. eine Übersicht gegeben und diese sodann für eine tiefere und gründlichere Einsicht in die Gesamtheit der erdmagnetischen Erscheinungen und ihre Verkettung benutzt werden.

In dieser Absicht sollen \textls[120]{zuerst} die Karten Taf. I. und II. betrachtet werden, die von den Werten des magnetischen Potentials auf der Erdoberfläche eine bildliche Darstellung geben; \textls[120]{sodann} sollen die hauptsächlichsten Beziehungen entwickelt werden, die zwischen den Karten dieses Potentials und allen bisher betrachteten Karten bestehen.

Betrachtet man zuerst Taf. I. für die magnetischen Potentiale, die nach \textsc{Mercators} Projektion den Erdgürtel zwischen \(70^0\) nördlicher und \(70^0\) südlicher Breite darstellt, so bemerkt man \textls[120]{zuerst}, dass alle in dieser Tafel gezeichneten Linien Linien gleicher Werte von \(\frac{V}{R}\) sind, die kurz \textls[120]{Gleichgewichtslinien} heißen, ein Name, der sich aus der physikalischen Bedeutung des Potentials selbst rechtfertigt; \textls[120]{zweitens}, dass sich diese Linien nirgends schneiden; \textls[120]{drittens}, dass jede in sich selbst zurückläuft; \textls[120]{viertens}, dass die Werte von \(\frac{V}{R}\) von Süden nach Norden arithmetisch wachsen (diese Werte sind für jede achte Linie am Rand vermerkt worden); \textls[120]{fünftens}, dass durch alle diese Linien, je nachdem sie sich nähern oder entfernen, eine Verteilung von Schatten und Licht entsteht, die mit der Verteilung von Schatten und Licht vergleichbar ist, durch die die Unebenheiten der Erdoberfläche dargestellt werden (würden noch Linien für weitere Werte von \(\frac{V}{R}\) nach arithmetischer Progression interpoliert, so würde jene Verteilung von Schatten und Licht noch deutlicher hervortreten); \textls[120]{sechstens}, dass die Richtung der Linien in der Nähe des Äquators fast von Osten nach Westen geht und nur in Afrika beträchtlich abweicht; dass die Gestalt der Linien in Russland und Sibirien ein wenig wellenförmig ist; dass schließlich die größten Krümmungen dieser
\clearpage\SourceLeaf{387}\HistoricalHead{378}{L}{ATLAS DES ERDMAGNETISMUS.}
\noindent Linien im Norden um \(264^0\) Länge, im Süden um \(152^0\) Länge gefunden werden; \textls[120]{siebtens}, dass die schattenreichsten Partien (die größte Annäherung der Linien) nahe am Äquator, die hellsten (die größten Entfernungen der Linien an den schon bezeichneten Stellen (nördlich in \(264^0\) Länge, südlich in \(152^{\SourceUncertain{0}{\prime\prime}}\) Länge) gefunden werden.

Diese Bemerkungen reichen aus, die Aufmerksamkeit auf das Eigentümliche dieses Liniensystems in Gestalt und gegenseitiger Lage der Linien zu lenken. Eigentlich sollte dieses Liniensystem auf eine Kugelfläche übertragen werden und alle Linien sollten dort gleiche Stärke erhalten. Um so weit wie möglich dieselbe Verteilung von Licht und Schatten, die man dort erhalten würde, hier auf ebener Fläche wiederzugeben, sind die Linien nach Norden und Süden zu allmählich verstärkt worden, wie der Maßstab der \textsc{Mercator}schen Projektion wächst, nach der die Karte entworfen ist.

\bigskip\Needspace{6\baselineskip}
\begin{center}\S~26.\quad Tafel II.\quad \textls[120]{Karte für die Werte von}[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Auch hier heißt es in der Originalausgabe abweichend von der Überschrift der Tafel II. »Karte der magnetischen Potentiale \(\frac{V}{R}\)«.]}\endgroup] \(\frac{V}{R}\),\\
\textls[120]{nach stereographischer Projektion.}\end{center}
In Bezug auf Taf. II., die die Linien für gleiche Werte von \(\frac{V}{R}\), d.\,h. die \textls[120]{Gleichgewichtslinien} in den Polargegenden nach stereographischer Projektion bis zum 65. Breitengrad darstellt, können meist dieselben Bemerkungen wie im vorigen \S\ zu Taf. I. gemacht werden, dass sich nämlich auch hier diese Linien nirgends schneiden, dass die Werte von \(\frac{V}{R}\) von Linie zu Linie arithmetisch wachsen und dass durch diese Linien (wenn nach arithmetisch wachsenden Werten von \(\frac{V}{R}\) noch weitere interpoliert würden) eine Verteilung von Licht und Schatten hervorgebracht wird, an der man die wechselseitige Annäherung und Entfernung der Linien erkennt. Im Vergleich zur vorigen Karte hätten zwischen je zwei Linien noch drei andere interpoliert werden müssen, was aber unterblieben ist, weil auch dadurch die beabsichtigte Verteilung von Licht und Schatten noch nicht erreicht worden wäre. Daher wurde es vorgezogen, diese Verteilung von Licht und Schatten, wie man sie durch weiter fortgesetzte Interpolation von Linien erreichen könnte,
\clearpage\SourceLeaf{388}\HistoricalHead{379}{R}{II. STEREOGRAPHISCHE KARTE DER WERTE \(V/R\). BEZIEHUNGEN ZU XIII., XIV.}\HistoricalFoot{}{48*}
\noindent lieber durch eine leichter auszuführende Schraffur zu ersetzen. --- In dieser Schraffur haben nicht die allmählichen Übergänge, sondern nur eine Reihe von Abstufungen gemacht werden können; doch sind diese Abstufungen so gemacht, dass sie \textls[120]{im Mittel} der Schattierung entsprechen\SourceUncertain{,}{.} die man durch fortgesetzte Interpolation von Linien nach arithmetisch wachsenden Werten von \(\frac{V}{R}\) erhalten würde.

Was die Gestalt der Linien in diesen Polargegenden betrifft, so fällt ins Auge, dass sie ellipsenförmig in sich selbst zurücklaufen und einen Punkt umschließen, den man durch Vergleichung mit den früheren Karten leicht als \textls[120]{magnetischen Pol} erkennt. Dabei bemerkt man, dass die Ellipsenform der Linien in der nördlichen Gegend länglicher ist als in der südlichen.

Was schließlich die Verteilung von Licht und Schatten betrifft, so fällt ins Auge\SourceUncertain{,}{.} dass am magnetischen Pol gar kein Schatten ist und dass der Schatten mit der Entfernung davon zunimmt. Vergleicht man beide Polargegenden miteinander, so findet man in der südlichen viel mehr Schatten als in der nördlichen. Übrigens muss auch hier bemerkt werden, dass man sich das Liniensystem eigentlich auf eine Kugel übertragen vorstellen muss.

\bigskip\begin{center}\S~27.\ \textls[120]{Beziehungen zwischen der Potential- und Deklinationskarte.}\end{center}

Die Tafeln I. und II. für die \textls[120]{Gleichgewichtslinien} sind deshalb entworfen worden, weil sie viele einfache und übersichtliche Beziehungen zur Verteilung des Magnetismus und zu allen Elementen seiner Kraftäußerungen haben.

Wir betrachten zunächst ihre Beziehungen zur Deklinationskarte, weil diese praktisch die wichtigsten sind. In Bezug auf die Deklination können die Taf. I. und II. dargestellten Gleichgewichtslinien sehr einfach als \textls[120]{Linien} definiert werden, welche die \textls[120]{Richtung der Bussole überall senkrecht schneiden}. Weil nun alle jene Linien in sich selbst zurücklaufen, so folgt daraus der merkwürdige Satz, dass ein Schiff, wenn es die Welt so umsegeln könnte, dass es immer senkrecht zur Richtung der Bussole fahren würde, wieder an dieselbe Stelle gelangen müsste, von der es ausgegangen ist, vorausgesetzt, dass der Erdmagnetismus in der Zwischenzeit ganz unverändert geblieben wäre.
\clearpage\SourceLeaf{389}\HistoricalHead{380}{L}{ATLAS DES ERDMAGNETISMUS.}
Ein Erdglobus, auf dem diese Linien aufgetragen wären, würde ferner dazu dienen, die \textls[120]{Richtung} der Bussole überall auf der Erdoberfläche zu finden; denn man braucht in irgendeinem Punkt bloß das Lot auf die durch diesen Punkt gehende Linie zu fällen, so hat man die Richtung der Bussole in jenem Punkt. Im Wesentlichen hat die Deklinationskarte denselben Zweck; nun vergleiche man aber ihr verwickeltes Liniensystem in Taf. XIII. und XIV. mit dem so einfachen in Taf. I. und II., um den Vorzug des letzteren vor dem ersteren zu erkennen.

Betrachten wir Taf. I. und II. im Einzelnen, so kommen wir in Bezug auf die Richtung der Bussole überall zu denselben Resultaten, welche die Deklinationskarte ergab. Suchen wir z. B. die Orte auf der Erdoberfläche auf, wo die Bussole genau nach Norden zeigt (d. h. wo die Deklination \(=0\) ist), so brauchen wir nur die Punkte zu suchen, wo die Richtung der Gleichgewichtslinien genau von Osten nach Westen geht. Eine \textls[120]{erste} Reihe solcher Punkte findet man, wenn man in Karte I. von \(70^0\) nördlicher Breite \(265^0\) Länge hinab zu \(70^0\) südlicher Breite \(336^0\) Länge geht; eine \textls[120]{zweite} Reihe, wenn man von \(70^0\) nördlicher Breite \(40^0\) Länge zu \(70^0\) südlicher Breite \(150^0\) Länge hinabgeht; schließlich eine \textls[120]{dritte} Reihe in Sibirien und China, wenn man die wellenförmige Gestalt der Linien in jener Gegend genau beachtet. Werden diese Punkte durch Linien verbunden, so überzeugt man sich leicht, dass diese Linien ganz dieselben sind wie Taf. XIII. und XIV. die Linie verschwindender Deklination.

Zwischen den beiden ersten Reihen von Punkten sieht man ferner, dass alle Linien von Südwest nach Nordost gehen, folglich ihre Lote vom Meridian westlich abweichen\SourceUncertain{,}{.} dass folglich auf der ganzen dazwischenliegenden Fläche die Deklination westlich sei, wie es die Deklinationskarte durch das positive Vorzeichen der Deklinationswerte bestätigt. Ebenso erkennt man, dass außerhalb dieses Raumes überall, mit Ausnahme der kleinen von der dritten Punktreihe umschlossenen Fläche, unsere Linien von Nordwest nach Südost geneigt sind, ihre Lote folglich vom Meridian östlich abweichen, zum Beweis, dass die Deklination hier überall östlich sei, was die Deklinationskarte durch negative Vorzeichen der Deklinationswerte bestätigt.

Wollte man schließlich alle Punkte aufsuchen, wo die Tangenten unserer Linien (auf die Kugel übertragen) mit den Parallelkreisen irgendeinen be-
\clearpage\SourceLeaf{390}\HistoricalHead{381}{R}{BEZIEHUNGEN ZWISCHEN I., II. UND XI., XII.}
\noindent liebigen Winkel, z. B. von \(10^0\) oder \(20^0\) oder \(30^0\) usw. bilden, so würde man alle Linien der Deklinationskarte wiederfinden\SourceUncertain{,}{.} kurz, man könnte die Tafeln XIII. und XIV. aus den Tafeln I. und II. vollständig herleiten.

Der Nordpol der Bussole ist immer in diejenige Richtung des Lotes auf unsere Linien gekehrt, in der die Werte von \(\frac{V}{R}\) wachsen.

Wie viel einfacher und übersichtlicher die Richtung der Bussole aus den Karten für die Linien gleicher Werte von \(\frac{V}{R}\) als aus den Karten für die Linien gleicher Deklinationswerte erkannt wird, zeigt sich besonders augenfällig bei der Betrachtung der Polargegenden oder beim Vergleich der Tafeln II. und XIV. Unsere Linien in den Polargegenden Taf. II. haben eine ellipsenförmige Gestalt, und es ist leicht, in beliebigen Punkten dieser Linien Lote zu ziehen oder sich vorzustellen, welche die Richtung der Bussole angeben. Man sieht, dass in der nördlichen Polargeg\SourceUncertain{e}{é}nd der Nordpol der Bussole überall ins Innere der Ellipse zeigt, weil in dieser Richtung die Werte von \(\frac{V}{R}\) wachsen, während in der südlichen Polargegend der Südpol der Bussole ins Innere der Ellipse zeigt, weil in dieser Richtung die Werte von \(\frac{V}{R}\) abnehmen. Man erhält auf diese Weise eine allgemeine Übersicht und Anschauung von der Richtung der Bussole in beiden Polargegenden, die aus der Deklinationstafel XIV. zu entnehmen gewiss viel Mühe machen würde.

\bigskip\Needspace{6\baselineskip}
\begin{center}§ 28.\quad \textls[120]{Beziehungen zwischen der Potential- und der Horizontalintensitätskarte.}\end{center}

Bei der Beschreibung der Tafeln I. und II. für die Linien gleicher Werte von \(\frac{V}{R}\), § 25. 26., ist die Aufmerksamkeit besonders auf die Verteilung von Licht und Schatten gerichtet worden, die dadurch hervorgebracht wurde, dass sich die Linien in manchen Gegenden einander sehr nähern, in anderen Gegenden voneinander entfernen. Dies ist geschehen, weil diese Verteilung von Licht und Schatten in Bezug auf die horizontale Intensität sehr bedeutsam ist, was man leicht bemerken wird, wenn man jene Tafeln mit den Tafeln XI. und XII. für die horizontale Intensität vergleicht. Dem meisten Schatten entspricht die stärkste horizontale Intensität, dem meisten Licht die geringste horizontale Intensität. Auf Tafel I., die den mitt-
\clearpage\SourceLeaf{391}\HistoricalHead{382}{L}{ATLAS DES ERDMAGNETISMUS.}
\noindent leren Erdgürtel von \(70^0\) nördlicher bis \(70^0\) südlicher Breite darstellt, lassen sich am Äquator durchaus Stellen erkennen, an denen der Schatten am stärksten ist, so klein der Unterschied auch ist und trotz der Unvollkommenheit der aus freier Hand gezogenen Linien. Die eine Stelle liegt westlich von Amerika, die andere in Ostindien, d.~i. in den Gegenden, die Taf. XI. von den in sich selbst zurücklaufenden Linien für die horizontale Intensität \(=1000\) umschlossen sind. Auch fällt ins Auge, wie langsam das Licht zunimmt, wenn man von Amerika südöstlich bis \(70^0\) südlicher Breite \(340^0\) Länge hinabgeht, d.~i. in der Gegend, wo die Linie der horizontalen Intensität 700 eine große Ausbiegung nach Süden macht. Dagegen nimmt das Licht im südlichen Afrika weit schneller zu, und die Gegend südöstlich von Afrika ist in großer Ausdehnung fast gleich hell erleuchtet. Dies ist aber die Gegend, wo die Linie für die horizontale Intensität 600 eine Bucht nach Norden bildet. Schließlich nimmt das Licht zu den beiden magnetischen Polen hin sehr schnell zu, weil der Abstand der Linien sehr schnell wächst. Es wäre in diesen beiden Gegenden leicht, die Stellen herauszufinden, an denen der Abstand der Linien gleich ist. Verbände man sie durch eine Linie, so erhielte man die auf der Karte XI. dargestellten Linien gleicher horizontaler Intensität. Überhaupt könnte man sich durch einige solche Abmessungen bald davon überzeugen (wenigstens wenn man das Liniensystem auf eine Kugel überträgt), dass die horizontale Intensität überall dem Abstand unserer Linien für gleiche Werte von \(\frac{V}{R}\) umgekehrt proportional ist, was umso richtiger ist, je dichter diese Linien interpoliert werden.

In den beiden Polargegenden Taf. II., wo die Verteilung von Licht und Schatten, die durch die Potentiallinien hervorgebracht werden kann, nur stufenweise angedeutet ist, ist der Vergleich mit der Karte der Linien für gleiche horizontale Intensität noch leichter; denn die Grenzen der stufenweisen Abstufungen von Licht und Schatten sind selbst Linien gleicher horizontaler Intensität.

\bigskip\Needspace{4\baselineskip}
\begin{center}\S\ 29.\quad\textls[120]{Beziehungen zwischen der Potentialkarte und den Karten der Linien für gleiche nördliche und westliche Intensität.}\end{center}

Die Beziehungen, die wir zwischen der Karte der Gleichgewichtslinien Taf. I. und II. und der Karte Taf. XIII. und XIV. der isogonischen Linien
\clearpage\SourceLeaf{392}\HistoricalHead{383}{R}{BEZIEHUNGEN ZWISCHEN I., II. UND V. BIS VII.}
\noindent sowie zwischen jener Karte und der Karte Taf. XI. und XII. der Linien gleicher horizontaler Intensität kennengelernt haben, führen von selbst noch auf andere Beziehungen, die zwischen jener Karte und der Karte Taf. V. bis VIII. der Linien gleicher nördlicher und westlicher Intensität stattfinden müssen und durch genaueren Vergleich der Karten leicht bestätigt werden können.

Nach §~27 ist die Richtung der Bussole überall senkrecht zur Richtung der Linien für gleiche Werte von \(\frac{V}{R}\); nach §~28 ist die horizontale Intensität in Richtung der Bussole dem Abstand jener Linien umgekehrt proportional.\enspace Aus beiden Sätzen zusammen ergibt sich von selbst:

\noindent\hangindent=4em\hangafter=1\hspace*{2.5em}1) dass die nördliche Intensität dem Abstand der Gleichgewichtslinien in Richtung des Meridians umgekehrt proportional sei;

\noindent\hangindent=4em\hangafter=1\hspace*{2.5em}2) dass die westliche Intensität dem Abstand der Gleichgewichtslinien in der zum Meridian senkrechten Richtung umgekehrt proportional sei\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{\(n\) bezeichne die nördliche Intensität, \(\frac{h}{a}\) bezeichne die horizontale Intensität, die dem Abstand \(a\) der Potentiallinien umgekehrt proportional ist, \(\delta\) bezeichne die Deklination, \(N\) den Abstand der Potentiallinien in Richtung des Meridians, so ist
\[
n=\frac{h}{a}\cos\delta,\quad N=\frac{a}{\cos\delta},
\]
\noindent folglich \(n=\frac{h}{N}\), d.\,i. die nördliche Intensität dem Abstand der Potentiallinien in Richtung des Meridians umgekehrt proportional.\par
Was für die nördliche Kraft und den nördlichen Abstand gilt, gilt auch für die westliche Kraft und den westlichen Abstand, wenn \(\sin\delta\) statt \(\cos\delta\) gesetzt wird.}\endgroup.

Auch diese Regeln sind umso richtiger und genauer, je mehr Linien nach dem Gesetz arithmetisch fortschreitender Werte von \(\frac{V}{R}\) interpoliert werden. Wir wollen daher jene Regeln durch die Betrachtung der Tafeln erläutern, die den mittleren Erdgürtel darstellen, weil jene Bedingung hier (in Taf. I.) besser erfüllt ist als in Taf. II. von den Polargegenden.

Was die Taf. V. der Linien gleicher nördlicher Intensität betrifft, so haben wir ihre Ähnlichkeit im mittleren Erdgürtel mit der Karte Taf. XI. der Linien gleicher horizontaler Intensität §~19 kennengelernt, was sich nun aus der Betrachtung der Karte Taf. I. der Gleichgewichtslinien erklärt, weil
\clearpage\SourceLeaf{393}\HistoricalHead{384}{L}{ATLAS DES ERDMAGNETISMUS.}
\noindent wir sehen, dass die Linien dieser Karte in der Nähe des Äquators im Allgemeinen wenig von der Richtung von Osten nach Westen abweichen. Die Abstände dieser Linien in Richtung des Meridians sind daher den direkten Abständen (in Richtung der Bussole) nahezu gleich\SourceUncertain{,}{.} woraus sich erklärt, dass sich die diesen Abständen umgekehrt proportionale nördliche und horizontale Intensität hier wenig unterscheiden. Näher bei den magnetischen Polen finden sich aber Gegenden, wo die Linien in Taf. I. größere Winkel mit der Richtung von Osten nach Westen bilden, und daher bemerkt man dort auch einen größeren Unterschied zwischen den Linien gleicher nördlicher und horizontaler Intensität, nämlich dass diese sich stärker krümmen als jene.

Was die Karte Taf. VII. für die Linien gleicher westlicher Intensität betrifft, so wurde §~17 zwischen ihr und der Karte Taf. XIII. für die Linien gleicher Deklination eine große Ähnlichkeit bemerkt, deren Grund man nun in Karte Taf. I. leicht findet. Überall nämlich, wo die Linien der letzteren Karte genau von Osten nach Westen verlaufen, ist ihr Abstand in dieser Richtung im Vergleich zum direkten Abstand sehr groß (und würde verhältnismäßig noch größer werden, wenn mehr Linien auf Taf. I. interpoliert würden), woraus nach dem Gesetz der umgekehrten Proportionalität dieser Abstände und der westlichen Intensität (das umso richtiger ist, je dichter jene Linien in Taf. I. liegen) folgt, dass die westliche Intensität in allen diesen Punkten verschwindet. Nun verschwindet aber in allen diesen Punkten auch die Deklination, weil die Bussole genau nach Norden zeigt. Folglich müssen die Linien, die alle jene Punkte verbinden, sowohl Linien verschwindender westlicher Intensität als auch verschwindender Deklination sein, wie schon §~7 und 17 gezeigt worden ist.

Wir wollen nur noch eine Gegend betrachten, in der die Karte Taf. VII. für die Linien gleicher westlicher Intensität von den Linien gleicher Deklination Taf. XIII. beträchtlich abweicht, um ihren Unterschied aus Karte Taf. I. zu erklären; in Afrika nämlich sehen wir in der einen Karte einen Kreuzungspunkt zweier Linien gleicher Deklination fast genau an derselben Stelle, wo in der anderen Karte ein Maximum der westlichen Intensität liegt.

Betrachtet man \textls[120]{zuerst} den Raum zwischen \(0^0\) und \(10^0\) Länge von \(70^0\)
\clearpage\SourceLeaf{394}\HistoricalHead{385}{R}{BEZIEHUNGEN ZWISCHEN I., II. UND III., IV.; IX., X.}\HistoricalFoot{XII.}{49}
\noindent nördlicher bis \(70^0\) südlicher Breite, so bemerkt man leicht, dass die Linien in Karte Taf. I. in diesem ganzen Raum fast die gleiche Neigung haben und mit den Breitenkreisen Winkel von nahezu \(22^0\) bilden, was damit übereinstimmt, dass in der Deklinationskarte die Linie von \(22^0\,13'\) Deklination durch diesen Raum hindurchgeht. Nahezu dieselbe Neigung der Linien in Taf. I. findet man auch in dem Raum, der zwischen zwei Linien liegt, die von \(70^0\) nördlicher Breite \(250^0\) und \(260^0\) Länge nach \(70^0\) südlicher Breite \(140^0\) und \(150^0\) Länge gezogen werden, was damit übereinstimmt, dass in der Deklinationskarte auch durch diesen Raum eine andere Linie von \(22^0\,13'\) Deklination geht, welche die erstere in \(13^0\) nördlicher Breite \(4^0\) Länge schneidet. Gehen wir von dieser Gegend aus in die vier Richtungen, in denen die Linien in Taf. I. fast die gleiche Neigung behielten, so bemerken wir leicht, dass der \textls[120]{Abstand} der Linien in Taf. I. umso mehr wächst, je weiter wir uns von jener Gegend entfernen; folglich nimmt die horizontale Intensität und (wegen gleichbleibender Deklination) auch die westliche Intensität (die der horizontalen Intensität und dem Sinus der Deklination proportional ist) ab, und es erklärt sich hieraus, dass in jener Gegend ein Maximum der westlichen Intensität lag, ebenso wie, dass dort ein Kreuzungspunkt zweier Linien gleicher Deklination lag, beides bloß aus der Betrachtung der Linien in Taf. I.

\vspace{3\baselineskip}\Needspace{6\baselineskip}
\noindent\S\,30.\quad\textls[120]{Beziehungen zwischen der Potentialkarte und den Karten für die Linien gleicher Dichtigkeit und gleicher vertikaler Intensität.}

Angesichts der mannigfaltigen, sehr einfachen und sehr bemerkenswerten Beziehungen, die wir soeben zwischen der Karte der Potentiale und den meisten anderen Karten kennengelernt haben, könnte man nun auch noch ähnliche Beziehungen zwischen jener Karte und den beiden letzten, damit noch nicht verglichenen erwarten, nämlich der Karte der vertikalen Intensität und der idealen Verteilung, und vielleicht hoffen, dadurch einen Aufschluss über die am Ende \S~24 erwähnte sehr unerwartete Ähnlichkeit dieser beiden letzteren Karten untereinander zu gewinnen. Wenngleich aber dort schon angekündigt ist, dass die Betrachtung der Potentiale tatsächlich über jenes bemerkenswerte Verhältnis Aufschluss gebe, so scheint doch hier dafür noch nicht der rechte Ort zu sein,
\clearpage\SourceLeaf{395}\HistoricalHead{386}{L}{ATLAS DES ERDMAGNETISMUS.}
\noindent weil wir uns hier bloß auf die Betrachtung der \textls[120]{graphischen Darstellung} der Potentiale beschränken und jenes bemerkenswerte Verhältnis daraus allein nicht anschaulich erläutert werden kann. Man sehe darüber vielmehr weiter unten §~41, wo über das Zeichnen der Karte der idealen Verteilung Rechenschaft gegeben wird, woraus der verlangte Aufschluss leicht gewonnen werden kann.

\begin{center}\rule{6em}{.4pt}\end{center}

\bigskip\Needspace{6\baselineskip}
\begin{center}§~31.\quad\textls[120]{Einrichtung der Zahlentafeln.}\end{center}
Es sind auf der Oberfläche der Erde 1262 Punkte gewählt und für jeden nach der \textit{Theorie des Erdmagnetismus} von \textsc{Gauss} in den »Resultaten aus den Beobachtungen des magnetischen Vereins im Jahre 1838«[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Werke V, S. 119 ff.]}\endgroup] folgende \textls[120]{acht} Größen berechnet worden:

\noindent\hspace*{.22\textwidth}1) der Wert des Potentials \(\frac{V}{R}\),\par
\noindent\hspace*{.22\textwidth}2) der Wert der nördlichen Intensität \(X\),\par
\noindent\hspace*{.22\textwidth}3) der Wert der westlichen Intensität \(Y\),\par
\noindent\hspace*{.22\textwidth}4) der Wert der vertikalen Intensität \(Z\),\par
\noindent\hspace*{.22\textwidth}5) der Wert der Deklination,\par
\noindent\hspace*{.22\textwidth}6) der Wert der Inklination,\par
\noindent\hspace*{.22\textwidth}7) der Wert der ganzen Intensität,\par
\noindent\hspace*{.22\textwidth}8) der Wert der horizontalen Intensität.\par

Diese 10096 nach der Theorie berechneten Werte sind daraufhin in \textls[120]{Tafeln} zusammengestellt worden, und \textls[120]{unmittelbar} nach diesen Tafeln sind durch Interpolation 8 der obigen 9 Karten entworfen worden. Die Karte Taf. III. und IV. aber, die nicht unmittelbar nach den obigen Tafeln konstruiert werden konnte, ist mithilfe einer weiter unten §~41 anzugebenden Regel \textls[120]{mittelbar} entworfen worden.

Die Lage der obigen 1262 Orte auf der Erdoberfläche wird dadurch bestimmt, dass sie 5 Breitengrade und 10 Längengrade voneinander abstehen und dass die Länge von Greenwich aus gerechnet wird.

Um die Übersicht und den Gebrauch der Tafeln zu erleichtern, ist folgende Ordnung und Einrichtung getroffen worden. Es sind diejenigen Ele-
\clearpage\SourceLeaf{396}\HistoricalHead{387}{R}{EINRICHTUNG DER ZAHLENTAFELN.}\HistoricalFoot{}{49*}
\noindent mente, die für einen Punkt oft zusammen gebraucht werden, für jeden Punkt zusammengestellt worden. Dies gilt \textls[120]{erstens} von den Werten der drei rechtwinkligen Komponenten \(X\SourceUncertain{,}{.}\) \(Y\) und \(Z\) der magnetischen Kraft und den Werten des Potentials \(\frac{V}{R}\), von dem sie abhängen. \textls[120]{Zweitens} gilt es von allen Elementen in derjenigen Form, in der sie unmittelbar mit der Erfahrung verglichen werden können, nämlich Deklination, Inklination, horizontale und ganze Intensität. Die Werte jener vier für \textls[120]{theoretische} Betrachtungen besonders geeigneten Elemente findet man in der \textls[120]{ersten Tafel} für jeden Punkt zusammengestellt; die Werte dieser vier für \textls[120]{empirische} Betrachtungen besonders geeigneten Elemente findet man ebenso in der \textls[120]{zweiten Tafel} beisammen, wonach die Tafeln benannt sind:

\par\hangindent=3.2em\hangafter=1\hspace*{2em}1) Tafel für die berechneten Werte von \(\frac{V}{R}\), \(X\), \(Y\) und \(Z\),

\par\hangindent=3.2em\hangafter=1\hspace*{2em}2) Tafel für die berechneten Werte der Deklination, Inklination, der ganzen und der horizontalen Intensität.

Jede Tafel zerfällt in zwei \textls[120]{Abteilungen} für die nördliche und südliche Hemisphäre: die \textls[120]{erste} von \(90^0\) bis \(0^0\) nördlicher Breite, die \textls[120]{zweite} von \(0^0\) bis \(90^0\) südl. Breite.

Übrigens ist die Einrichtung so, dass, wie in den nach \textsc{Mercators} Projektion entworfenen Karten, der Eingang in die Tafel für die geographische Länge von oben, für die geographische Breite von der Seite ist. In jedem einer bestimmten Länge und Breite entsprechenden Feld der Tafel stehen vier Zahlen, nämlich die Werte der in der Überschrift der Tafel genannten vier Elemente, in derselben Reihenfolge, wie sie in der Überschrift genannt und am seitlichen Eingang der Tafel angedeutet sind.

Für die Pole, d. h. für \(+90^0\) und \(-90^0\) Breite, war es nicht nötig, alle Werte für alle Längen anzugeben, weil die Werte von
\[
\frac{V}{R}\ \text{und}\ Z
\]
\noindent und für die
\begin{center}Inklination, ganze und horizontale Intensität\end{center}
\noindent in den Polen für alle Längen dieselben sind; die übrigen Werte aber, von
\[
X\ \text{und}\ Y
\]
\begin{center}und von der Deklination\end{center}
\clearpage\SourceLeaf{397}\HistoricalHead{388}{L}{ATLAS DES ERDMAGNETISMUS.}
\noindent in den Polen von der Länge \(\lambda\) so einfach abhängen, dass es in den Polen übersichtlicher schien, diese Abhängigkeit anzugeben, als die Werte für alle einzelnen Längen selbst aufzuführen.

\bigskip\Needspace{6\baselineskip}
\begin{center}§ 32.\quad\textls[120]{Tafel für die berechneten Werte von} \(\frac{V}{R}\), \(X\), \(Y\) \textls[120]{und} \(Z\).\end{center}
Diese Tafel nimmt den ersten Platz ein, weil die andere aus ihr abgeleitet ist. --- Die Längengrade sind über und unter den Spalten vermerkt, sie laufen von \(10^0\) zu \(10^0\) fort von \(0^0\) bis \(360^0\). \(0^0\) am Anfang oder \(360^0\) am Ende der Tafel bezeichnet die Länge von Greenwich. Von \(90^0\) zu \(90^0\) sind Hauptabteilungen gemacht zur leichteren Orientierung in der langen Reihe von Spalten. --- Die Breitengrade sind am Rand links und rechts vermerkt, und zwar (in der ersten Abteilung) die nördliche Breite als positiv, die südliche Breite (in der zweiten Abteilung) als negativ. --- Neben der Breitenbestimmung ist die Reihenfolge angegeben, nach der die Elemente in der Tafel aufgeführt sind, zuoberst steht nämlich der Wert von \(\frac{V}{R}\), worauf der Reihe nach die nördliche Komponente \(X\), die westliche \(Y\) und zuunterst die vertikale \(Z\) folgt. --- Alle diese Werte sind so ausgedrückt, dass 1000 der üblichen Einheit entspricht, nach der die ganze Intensität in London \(=1{,}372\) sein soll; alle sind mit dem Faktor 0,0034941 zu multiplizieren, wenn man Werte nach dem in der \textit{Intensitas vis magneticae} festgesetzten absoluten Maß erhalten will[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vgl. oben § 5, S. 344, 345.]}\endgroup]. --- Das positive Vorzeichen bedeutet vor \(X\) die nördliche, vor \(Y\) die westliche und vor \(Z\) die abwärts gerichtete Kraft, die auf den Nordpol der Nadel wirkt, das negative Vorzeichen auf ähnliche Weise, dass diese Kraft südlich oder östlich oder aufwärts gerichtet ist.

\bigskip\Needspace{6\baselineskip}
\begin{center}§ 33.\quad\textls[120]{Tafel für die berechneten Werte der Deklination, Inklination,}\\ \textls[120]{der ganzen und der horizontalen Intensität.}\end{center}
In dieser zweiten Tafel sind die Längengrade darüber und darunter, die Breitengrade am Rand links und rechts ebenso wie in der ersten Tafel angegeben. Auch hier ist neben der Breitenbestimmung jedes Mal die Reihenfolge vermerkt, nach der die Elemente in der Tafel aufgeführt werden, zuoberst
\clearpage\SourceLeaf{398}\HistoricalHead{389}{R}{ZEICHNUNG DER KARTEN MIT HILFE DER TAFELN.}
\noindent steht nämlich die Deklination, darauf folgt die Inklination, beide in Grad und Minuten. Unter der Inklination steht die ganze Intensität und zuletzt die horizontale Intensität, die beiden letzten Werte nach der üblichen Einheit, nach der die ganze Intensität in London \(=1{,}372\) gesetzt wird, jedoch beide zur Vermeidung zu vieler Brüche mit 1000 multipliziert. Auch sie sind mit dem Faktor 0,0034941 zu multiplizieren, wenn man Werte nach dem in der \textit{Intensitas vis magneticae} festgesetzten absoluten Maß erhalten will. --- Deklination und Inklination sind \textls[120]{positiv} oder \textls[120]{negativ} gesetzt, dort zur Unterscheidung \textls[120]{westlicher} und \textls[120]{östlicher} Deklination\SourceUncertain{.}{,} hier zur Unterscheidung der Neigung des Nordpols der Nadel \textls[120]{abwärts} und \textls[120]{aufwärts}.

\bigskip
\begin{center}\S\ 34.\quad \textls[120]{Zeichnung der Karten mit Hilfe der Tafeln.}\end{center}

Es ist leicht, mit Hilfe dieser Tafeln folgende Karten zu zeichnen, nämlich die Karten für die Linien
\begin{center}
\begin{tabular}{@{}c@{\hspace{4em}}c@{\quad}l@{\quad}l@{}}
\multicolumn{3}{@{}l@{\quad}}{gleicher Werte von \(\frac{V}{R}\)\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .} & I. II.\\
--- & --- & der nördlichen Intensität \(X\) & V. VI.\\
--- & --- & der westlichen Intensität \(Y\) & VII. VIII.\\
--- & --- & der vertikalen Intensität \(Z\) & IX. X.\\
--- & --- & der Deklination\quad .\ \ .\ \ .\ \ . & XIII. XIV.\\
--- & --- & der Inklination .\ \ .\ \ .\ \ .\ \ .\ \ . & XV. XVI.\\
--- & --- & der ganzen Intensität\quad .\ \ . & XVII. XVIII.\\
--- & --- & der horizontalen Intensität . & XI. XII.\\
\end{tabular}
\end{center}

Bloß die Karte der idealen Verteilung des Magnetismus auf der Erdoberfläche [III., IV.] lässt sich nicht \textls[120]{unmittelbar} danach zeichnen; jedoch wird in \S\ 41 eine Regel mitgeteilt werden, wie sie \textls[120]{mittelbar} danach gezeichnet werden kann.

Zur Zeichnung der \textls[120]{nördlichen} Polargegenden braucht man für die Linien gleicher Werte von \(\frac{V}{R}\) und gleicher nördlicher, westlicher und vertikaler Intensität bloß die \textls[120]{erste Abteilung} der ersten Tafel und zwar nur den oberen Teil von \(+90^0\) bis \(+60^0\) Breite. Zur Zeichnung der \textls[120]{südlichen} Polargegenden braucht man für dieselben Linien bloß die \textls[120]{zweite Abteilung} der ersten Tafel und zwar nur den unteren Teil von \(-60^0\) bis \(-90^0\) Breite. Zur Zeichnung des \textls[120]{mittleren Erdgürtels} braucht man für jene Linien zwar
\clearpage\SourceLeaf{399}\HistoricalHead{390}{L}{ATLAS DES ERDMAGNETISMUS.}
\noindent\textls[120]{beide Abteilungen} der ersten Tafel, jedoch von der ersten nur den unteren Teil von \(+75^0\) bis \(0^0\) Breite, von der zweiten nur den oberen von \(0^0\) bis \(-75^0\) Breite. --- Dasselbe gilt für die Zeichnung der Linien gleicher Deklination, Inklination, ganzer und horizontaler Intensität in Bezug auf die beiden Abteilungen der zweiten Tafel.

Zur Zeichnung einer Linie sucht man zuerst die nächstgrößeren und nächstkleineren Werte in benachbarten Feldern der Tafel auf, zwischen denen der Wert für die Linien enthalten ist. Z. B. wenn in der nördlichen Polargegend die Linie gezeichnet werden soll, in der \(+800\) der Wert von \(\frac{V}{R}\) ist, so findet man in der Tafel den Wert von \(\frac{V}{R}\)

\begin{center}
\begin{tabular}{c|r@{\ }l|r@{\ }l|r@{\ }l}
{\footnotesize Nr.} & \multicolumn{2}{c|}{\footnotesize für} & \multicolumn{2}{c|}{\footnotesize größer} & \multicolumn{2}{c}{\footnotesize kleiner}\\
\hline
1. & \(0^0\) & Länge & \(+70^0\) & Br. & \(+65^0\) & Br.\\
2. & \(10^0\) & --- & \(+70^0\) & --- & \(+65^0\) & ---\\
3. & \(20^0\) & --- & \(+70^0\) & --- & \(+65^0\) & ---\\
4. & \(30^0\) & --- & \(+70^0\) & --- & \(+65^0\) & ---\\
5. & \(+70^0\) & Breite & \(30^0\) & L. & \(40^0\) & L.\\
6. & \(40^0\) & Länge & \(+75^0\) & Br. & \(+70^0\) & Br.\\
7. & \(50^0\) & --- & \(+75^0\) & --- & \(+70^0\) & ---\\
8. & \(+70^0\) & Breite & \(60^0\) & L. & \(50^0\) & L.\\
9. & \(60^0\) & Länge & \(+70^0\) & Br. & \(+65^0\) & Br.\\
 & \multicolumn{2}{c|}{u. s. w.} & \multicolumn{2}{c|}{u. s. w.} & \multicolumn{2}{c}{u. s. w.}\\
\end{tabular}
\end{center}

Darauf \textls[120]{interpoliert} man zwischen diesen größeren und kleineren Werten und findet zwischen je zweien einen Punkt, für den der Wert von \(\frac{V}{R}\) \(=+800\) ist und der folglich ein Punkt der Linie ist. Diese Punkte kommen nahe genug zu liegen, dass eine durch alle Punkte frei hindurchgezogene Linie von der gesuchten Linie nicht merklich abweichen kann. Bei der Interpolation ist bald die Länge bekannt und bloß die Breite wird gesucht (im obigen Beispiel z. B. für den 1. 2. 3. 4. 6. 7. 9. Punkt), bald ist die Breite bekannt und die Länge wird gesucht (im obigen Beispiel für den 5. und 8. Punkt).
\clearpage\SourceLeaf{400}\HistoricalHead{391}{R}{INTERPOLATION ZWISCHEN DEN WERTEN DER TAFELN.}
\begin{center}§ 35.\quad\textls[120]{Interpolation zwischen den Werten der Tafeln.}\end{center}
In der Regel kann man nach dem Gesetz der Proportionalität interpolieren, z. B. wenn man aus den Tafeln hat:
\[
\begin{array}{r@{\;}l@{\quad}c@{\quad}l@{\quad}c@{\quad}l}
\frac{V}{R} & =+794{,}1 & \text{in} & 0^0 & \text{Länge} & +65^0\ \ \text{Breite}\\[1ex]
\frac{V}{R} & =+820{,}2 & \text{—} & 0^0 & \text{—} & +70^0\qquad\text{—}
\end{array}
\]
\noindent und man sucht in \(0^0\) Länge die Breite, für die
\[
\frac{V}{R}=800
\]
\noindent ist, so findet man diese Breite durch Interpolation nach dem Gesetz der Proportionalität
\[
+65^0+\frac{5{,}9}{26{,}1}\cdot5^0=66^0\,8'.
\]
In einzelnen Fällen genügt diese Regel aber nicht, insbesondere nahe bei Maxima, Minima und Kreuzungspunkten. Dann ist es meist am bequemsten, nach einer sehr einfachen, von Herrn Hofrat \textsc{Gauss} gegebenen Regel, nach der auch noch die zweiten und dritten Differenzen berücksichtigt werden, in der Tafel \textls[120]{zuerst} für die Mitte der gegebenen Längen oder Breiten ein Glied zu interpolieren, \textls[120]{sodann} zwischen diesem neuen und einem der in der Tafel gegebenen Werte bloß nach dem Gesetz der Proportionalität zu interpolieren. Jene Regel möge im folgenden Beispiel dargestellt werden.

Es wird für Karte V. in \(0^0\) Breite die Länge gesucht, für die der Wert von \(\mathbf{X}=+800\) ist. Die Tafel gibt für
\[
\begin{array}{l@{\quad}c@{\quad}r|l}
20^0 & \text{Länge} & \mathbf{X}=+789{,}9 & \raisebox{-1.6ex}{$+\phantom{1}5{,}1$}\\
30^0 & \text{—} & \mathbf{X}=+795{,}0 & \raisebox{-1.6ex}{$+14{,}5$}\\
40^0 & \text{—} & \mathbf{X}=+809{,}5 & \raisebox{-1.6ex}{$+23{,}9$}\\
50^0 & \text{—} & \mathbf{X}=+833{,}4 &
\end{array}
\]
\noindent wobei die Ungleichheit der hinter dem Strich vermerkten Unterschiede beweist, dass die Interpolation nach dem Gesetz der Proportionalität nicht genügt.

\noindent\hspace*{2\parindent}\textls[120]{Zuerst} wird nun ein Glied für \(35^0\) Länge nach folgender Regel interpoliert:
{\leftskip=4\parindent\noindent das Mittel aus den beiden mittleren Werten, vom Mittel aus den beiden äußeren Werten um den 8. Teil ihrer Differenz entfernt, ergibt den gesuchten Interpolationswert.\par}
\clearpage\SourceLeaf{401}\HistoricalHead{392}{L}{ATLAS DES ERDMAGNETISMUS.}
Im vorliegenden Beispiel ist nun
\begin{quote}
\(+802{,}25\) das Mittel aus den beiden mittleren Werten,\\
\(+811{,}65\) das Mittel aus den beiden äußeren Werten.
\end{quote}
Der 8. Teil ihrer Differenz \(\left(\frac{9{,}4}{8}=1{,}175\right)\) muss vom ersteren Mittel \textls[120]{abgezogen} werden, um es vom anderen zu entfernen; folglich ist
\[
+802{,}25-1{,}175=+801{,}075
\]
\noindent der gesuchte Interpolationswert für \(35^0\) Länge.

\textls[120]{Sodann} wird nun zwischen diesem neuen und einem der beiden nächsten in der Tafel gegebenen Werte nach dem Gesetz der Proportionalität interpoliert, also zwischen
\[
\begin{aligned}
X&=+795{,}0\ \text{ für }30^0\text{ Länge und}\\
X&=+801{,}075\ \text{ für }35^0\text{ Länge,}
\end{aligned}
\]
\noindent und es ergibt sich, dass in \(0^0\) Breite \textls[120]{die gesuchte Länge}, für die \(X=+800\) gilt,
\[
35^0-\frac{1{,}075}{6{,}075}\cdot5^0=34^0\,7'
\]
\noindent ist. Hin und wieder wurde eine nochmalige Halbierung des Intervalls nach obiger Regel vorgenommen. ---

Schließlich mögen noch einige Bemerkungen darüber Platz finden, wie die Lage einzelner bemerkenswerter Punkte (Maxima, Minima und Kreuzungspunkte) aus den Tafeln gefunden worden ist.

Die Gegend, in der ein Element einen größten Wert erreicht, zeichnet sich in der Tafel seiner berechneten Werte dadurch aus, dass hier eine Zahl größer ist als die sie unmittelbar umgebenden. Heben wir z. B. aus der Tafel der berechneten Werte von \(Z\) folgende Stelle heraus:
\begin{center}
\begin{tabular}{r|c|c|c}
 & {\small\(250^0\)} & {\small\(260^0\)} & {\small\(270^0\)}\\
\hline
\(+70^0\) & \(1722{,}64\) & \(1719{,}87\) & \(1710{,}08\)\\
\(+65^0\) & \(1736{,}29\) & \(1737{,}84\) & \(1729{,}39\)\\
\(+60^0\) & \(1739{,}64\) & \(1747{,}45\) & \(1742{,}18\)\\
\(+55^0\) & \(1727{,}72\) & \(1742{,}99\) & \(1742{,}72\)\\
\(+50^0\) & \(1695{,}60\) & \(1719{,}42\) & \(1725{,}75\)
\end{tabular}
\end{center}
\clearpage\SourceLeaf{402}\HistoricalHead{393}{R}{INTERPOLATION ZWISCHEN DEN WERTEN DER TAFELN.}\HistoricalFoot{XII.}{50}
\noindent so finden wir, dass in der Nähe von \(60^0\) nördlicher Breite und \(260^0\) Länge ein Maximum stattfinden muss. Um dieses Maximum und seinen Ort zu finden, suchen wir die größten Werte von \(Z\) in den drei diesem Maximum am nächsten liegenden Meridianen von \(250^0\), \(260^0\), \(270^0\) auf. Wir stellen nämlich auf jedem von ihnen die Beziehung zwischen den Änderungen von \(Z\) in der Nähe seines größten Wertes und den entsprechenden Differenzen der Breite gegenüber derjenigen, bei der sich in unserer Tafel der größte Wert von \(Z\) findet, durch eine Interpolationsformel dar. Bezeichnen wir die Änderungen von \(Z\) mit \(\triangle Z\), die Änderungen der Breite \(\varphi\) mit \(\triangle\varphi\), wobei wir \(5^0\) als Einheit betrachten, so erhalten wir für
\[
\begin{aligned}
&250^0\ \text{Länge}\quad\triangle Z=+4{,}3\,\triangle\varphi-7{,}6\,\triangle\varphi^2,\\
&260^0\ \text{Länge}\quad\triangle Z=-2{,}6\,\triangle\varphi-7{,}0\,\triangle\varphi^2,\\
&270^0\ \text{Länge}\quad\triangle Z=+8{,}2\,\triangle\varphi-8{,}8\,\triangle\varphi^2.
\end{aligned}
\]
\noindent In den beiden ersten Meridianen liegt der größte Wert am nächsten bei \(60^0\) Breite, im dritten bei \(55^0\). Nun sucht man das Maximum von \(\triangle Z\) für jede dieser drei Formeln und findet für
\[
\begin{aligned}
&250^0\ \text{Länge}\quad\triangle Z=+1{,}54\,\triangle\varphi=+0{,}280=+1^0,\,40,\\
&260^0\ \text{Länge}\quad\triangle Z=+0{,}26\,\triangle\varphi=-0{,}186=-0^0,\,93,\\
&270^0\ \text{Länge}\quad\triangle Z=+1{,}91\,\triangle\varphi=+0{,}466=+2^0,\,33.
\end{aligned}
\]
\noindent Indem wir diese Werte von \(\triangle Z\) zu den größten in unseren 3 Meridianen addieren, erhalten wir die Maxima auf ihnen für
\[
\begin{aligned}
&250^0\ \text{Länge}\quad Z=1740{,}98\quad\text{in}\quad61^0{,}40\quad\text{Breite,}\\
&260^0\ \text{Länge}\quad Z=1747{,}71\quad\text{in}\quad59{,}07\quad\ \text{Breite,}\\
&270^0\ \text{Länge}\quad Z=1744{,}63\quad\text{in}\quad57{,}33\quad\ \text{Breite.}
\end{aligned}
\]
\noindent Stellt man nun eine Formel für diese drei Werte von \(Z\) und die zugehörigen Unterschiede der Längen gegenüber \(260^0\) auf, indem man diese mit \(\triangle\lambda\) bezeichnet und \(10^0\) als Einheit annimmt, so erhält man
\[
Z=1747{,}71+2{,}18\,\triangle\lambda-5{,}35\,\triangle\lambda^2,
\]
\noindent und der sich hieraus ergebende größte Wert von \(Z\) ist das gesuchte Maximum. Man findet so \(Z=1747{,}93\) und \(\triangle\lambda=+0{,}204=+2^0{,}04\), die Länge selbst also \(262^0{,}04\). Um schließlich die entsprechende Breite zu erhalten, sucht
\clearpage\SourceLeaf{403}\HistoricalHead{394}{L}{ATLAS DES ERDMAGNETISMUS.}
\noindent man die Beziehung zwischen den Breiten, denen in unseren drei Meridianen die Maxima von \(Z\) entsprechen, und den Unterschieden der Längen gegenüber \(260^0\), wobei man wieder \(10^0\) als Einheit betrachtet, also in unserem Fall
\[
\varphi=59^0{,}07-2{,}03\,\triangle\lambda+0{,}3\,\triangle\lambda^2.
\]
\noindent Setzt man hier \(\triangle\lambda=+\,0{,}204\), welchem Wert das absolute Maximum von \(Z\) entspricht, so erhält man \(\varphi=58^0{,}78\) als entsprechende Breite.

Ganz auf dieselbe Art verfährt man bei der Bestimmung eines Minimums.

Ein Kreuzungspunkt zeichnet sich dadurch aus, dass, wenn man durch ihn zwei aufeinander senkrecht stehende Linien zieht und diese nicht etwa mit den sich kreuzenden Linien selbst zusammenfallen, dieser Punkt auf der einen Linie einem größten, auf der anderen einem kleinsten Wert der Funktion entspricht. Als zwei Linien dieser Art nehmen wir den Meridian und den Parallelkreis des Punktes an. Die Betrachtung der Werte der Funktion in dieser Gegend zeigt nun, ob dem Meridian das Maximum und dem Parallelkreis das Minimum entspricht oder ob das Umgekehrte stattfindet. Im ersten Fall sucht man, wie bei der Bestimmung eines Maximums, auf den drei nächsten Meridianen die Maxima und die ihnen zugehörigen Breiten, stellt dann eine Interpolationsformel zwischen diesen Maxima und den zugehörigen Längen auf und bestimmt aus dieser die Länge, der ein Minimum der Funktion entspricht, und dieses Minimum selbst. Das Minimum gibt dann den Wert der Funktion, für den ein Kreuzungspunkt stattfindet; die gefundene Länge ist die ihm entsprechende. Seine Breite wird auf dieselbe Art gefunden wie die Breite eines absoluten Maximums.

Auf ähnliche Art verfährt man, wenn der Punkt im Meridian ein Minimum, im Parallelkreis ein Maximum ist.

Auf diese Art werden die bemerkenswerten Punkte aus den Werten, die die Funktion in neun ihnen nahe liegenden Punkten hat, bestimmt; in mehreren Fällen wurden sie aus 25 Werten berechnet, indem man die Interpolationsformeln aus fünf Gliedern bestehen ließ.
\clearpage\SourceLeaf{404}\HistoricalHead{395}{R}{BEZIEHUNGEN ZWISCHEN DEN WERTEN IN DEN ZAHLENTAFELN.}\HistoricalFoot{}{50*}
\begin{center}\S~36.\ \textls[120]{Beziehungen der Werte der Deklination, Inklination und der ganzen und horizontalen Intensität in der zweiten Tafel zu den in der ersten Tafel enthaltenen Werten von} \(X\), \(Y\) \textls[120]{und} \(Z\).\end{center}

Bezeichnet man die Deklination mit \(\delta\), die horizontale Intensität mit \(\omega\), so hat man bekanntlich folgende Beziehungen:
\[
X=\omega\cos\delta,\quad Y=\omega\sin\delta,
\]
\noindent wonach die in der zweiten Tafel enthaltenen Werte der Deklination \(\delta\) und der horizontalen Intensität \(\omega\) aus den in der ersten Tafel enthaltenen Werten von \(X\) und \(Y\) berechnet werden können und tatsächlich berechnet worden sind.

Bezeichnet man ferner die Inklination mit \(i\), die ganze Intensität mit \(\psi\), so hat man bekanntlich folgende Beziehungen:
\[
\omega=\psi\cos i,\quad Z=\psi\sin i,
\]
\noindent wonach die in der zweiten Tafel enthaltenen Werte der Inklination \(i\) und der ganzen Intensität \(\psi\) aus den in der ersten Tafel enthaltenen Werten von \(Z\) und aus den bereits gefundenen Werten der horizontalen Intensität \(\omega\) berechnet werden können und tatsächlich berechnet worden sind.

Man sieht hiernach, wie alle in der zweiten Tafel enthaltenen Werte, nämlich die der Deklination, Inklination und der ganzen und horizontalen Intensität, aus den in der ersten Tafel enthaltenen Werten von \(X\), \(Y\) und \(Z\) abgeleitet worden sind.

\bigskip
\begin{center}\S~37.\ \textls[120]{Beziehungen der Werte von} \(X\) \textls[120]{und} \(Y\)\\ \textls[120]{zu den Werten von} \(\frac{V}{R}\) \textls[120]{in der ersten Tafel.}\end{center}

Es bestehen bemerkenswerte Beziehungen zwischen den Werten von \(X\) und \(Y\) und den Werten von \(\frac{V}{R}\) in der ersten Tafel, die Aufmerksamkeit verdienen, wenn man die Gesetzmäßigkeit, die in diesen Tafeln herrscht, überblicken will. Diese bemerkenswerten Beziehungen entdeckt man leicht, wenn man die Differenzen der Werte von \(\frac{V}{R}\) für gleiche Länge und verschiedene Breiten oder für gleiche Breite und verschiedene Längen, jene mit den Werten von \(X\), diese mit den Werten von \(Y\) vergleicht. Z. B. vergleiche man folgende einem Breitenunterschied von \(10^0\) entsprechende \textls[120]{Differenzen} der Werte von \(\frac{V}{R}\) mit den beigefügten Werten von \(X\):
\clearpage\SourceLeaf{405}\HistoricalHead{396}{L}{ATLAS DES ERDMAGNETISMUS.}
\begin{center}
\begin{tabular}{c|c|c|cc}
\textbf{Länge} & \textbf{Breite} & \textbf{Differenzen} & \(\boldsymbol{X}\) & \textbf{Verhältnis}\\
\hline
\(0^0\) & \(+65^0\) & \(+56{,}4\) & \(323{,}4\) & \(1:5{,}73\)\\
\(0^0\) & \(+60^0\) & \(+65{,}0\) & \(371{,}8\) & \(1:5{,}72\)\\
\(0^0\) & \(+55^0\) & \(+73{,}8\) & \(422{,}2\) & \(1:5{,}72\)\\
\(0^0\) & \(+50^0\) & \(+82{,}9\)\,[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup] & \(474{,}9\) & \(1:5{,}73\)
\end{tabular}
\end{center}
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Die Originalausgabe hat in der »Differenzen« überschriebenen Spalte die offenbar unrichtigen Zahlen\par{\centering 32,40; 371,8; 422,3; 474,9.\par}\noindent Die im Text von uns dafür eingetragenen Zahlen sind in der Weise berechnet, dass bei jeder der vier in Betracht kommenden Breiten \(\varphi=65^0,\ 60^0,\ 55^0,\ 50^0\) der Unterschied zwischen den in der ersten Tafel angegebenen Werten von \(\frac{V}{R}\) für \(\varphi+5^0\) und \(\varphi-5^0\) genommen wurde. Dividiert man diese Zahlen jeweils durch den entsprechenden Wert von \(X\), so erhält man in der Tat die in der letzten Spalte angegebenen Verhältniswerte. --- In der Spalte der \(X\) hat die Originalausgabe an erster Stelle (für die Breite \(\varphi=65^0\)) statt des in der ersten Tafel verzeichneten Wertes 323,4 den Wert 322,4.]}\endgroup
\noindent Man sieht, dass das zuletzt angegebene Verhältnis nahezu konstant ist; es ist das Verhältnis des Breitenunterschieds (\(=10^0\)), für den die angegebenen Differenzen gelten, zum Halbmesser (\(=57^0{,}295\ \ldots\)). Hiernach kann man also die Werte von \(X\) aus den Differenzen der Werte von \(\frac{V}{R}\) \textls[120]{näherungsweise} berechnen, wenn man letztere durch die in Teilen des Erdhalbmessers angegebenen Breitendifferenzen dividiert; \textls[120]{genau} berechnet man die Werte von \(X\), wenn man Differentiale statt Differenzen nimmt.

Dieselben Beziehungen wie zwischen den Werten von \(X\) und den Differenzen oder Differentialen von \(\frac{V}{R}\) bei veränderlicher Breite gelten auch zwischen den Werten von \(Y\) und den Differenzen oder Differentialen von \(\frac{V}{R}\) bei veränderlicher Länge, was man sich durch eine ähnliche Betrachtung der Tafeln veranschaulichen kann.

\bigskip\bigskip
\begin{center}§ 38.\quad\textls[120]{Ausdruck der Abhängigkeit des Potentials} \(\frac{V}{R}\)\\
\textls[120]{von Länge und Breite.}\end{center}

Die in der Tafel enthaltenen Werte von \(X\) und \(Y\) sind nicht aus den in der Tafel enthaltenen Werten von \(\frac{V}{R}\) und deren Differenzen nach Breite und Länge abgeleitet worden, weil sie daraus \textls[120]{nicht genau} berechnet werden konnten, sondern sind auf ähnliche Weise berechnet worden wie \(\frac{V}{R}\) selbst. Die
\clearpage\SourceLeaf{406}\HistoricalHead{397}{R}{AUSDRUCK VON \(V/R\) DURCH LÄNGE UND BREITE.}
\noindent Theorie bot dazu den \textls[120]{Ausdruck der Abhängigkeit von Länge und Breite} für \(\frac{V}{R}\) dar, der außer Länge und Breite bloß konstante Zahlenkoeffizienten enthält.

Hat man einen solchen \textls[120]{Ausdruck}, so kann man \textls[120]{erstens} für jede gegebene Länge und Breite den Wert von \(\frac{V}{R}\) selbst berechnen; \textls[120]{zweitens} kann man jenen Ausdruck nach der \textls[120]{Breite differenzieren} und erhält dadurch einen genauen Ausdruck der Abhängigkeit von Länge und Breite für \(X\), der dazu dient, für jede gegebene Länge und Breite den Wert von \(X\) zu berechnen; \textls[120]{drittens} kann man jenen Ausdruck nach der \textls[120]{Länge differenzieren} und leitet daraus einen genauen Ausdruck der Abhängigkeit von Länge und Breite für \(Y\) ab, der dazu dient, für jede gegebene Länge und Breite den Wert von \(Y\) zu berechnen; \textls[120]{viertens} kann jener Ausdruck nach einer von der Theorie gegebenen Regel schließlich auch benutzt werden, um außer den horizontalen Komponenten \(X\) und \(Y\) auch die vertikale Komponente \(Z\) der erdmagnetischen Kraft in ihrer Abhängigkeit von Länge und Breite auszudrücken, und dieser Ausdruck von \(Z\) dient dazu, für jede gegebene Länge und Breite den Wert von \(Z\) zu berechnen. Siehe den folgenden §.

Hiernach können also alle magnetischen Kräfte auf der ganzen Erdoberfläche vollständig aus dem einzigen Ausdruck der Abhängigkeit von Länge und Breite, den die Theorie für das Potential \(\frac{V}{R}\) liefert, abgeleitet werden. Es ist aber bemerkt worden, dass dieser Ausdruck außer der darin als variable Größen vorkommenden Länge und Breite nur \textls[120]{konstante Zahlenkoeffizienten} enthält, wonach man also sagen kann, dass, wenn diese \textls[120]{Zahlen} bekannt sind, \textls[120]{zuerst alle Werte} von \(\frac{V}{R}\) für die ganze Erdoberfläche, \textls[120]{ferner} alle Werte von \(X\), \(Y\) und \(Z\) und \textls[120]{schließlich} hieraus alle Werte der Deklination, Inklination und der ganzen und horizontalen Intensität für jede beliebige Stelle der Erdoberfläche berechnet werden können, --- kurz, dass man die vollständige Kenntnis aller magnetischen Kräfte auf der Erde durch die Kenntnis jener \textls[120]{Zahlen} erhält. Diese \textls[120]{Zahlen} --- aus denen ursprünglich auch alle in den vorliegenden Tafeln enthaltenen Werte abgeleitet sind --- werden deshalb
\begin{center}\textls[120]{die Elemente der Theorie des Erdmagnetismus}\end{center}
\noindent genannt.
\clearpage\SourceLeaf{407}\HistoricalHead{398}{L}{ATLAS DES ERDMAGNETISMUS.}
\begin{center}\S~39.\quad\textls[120]{Elemente der Theorie des Erdmagnetismus.}\end{center}

Herr Hofrat \textsc{Gauss} hat nun in seiner \textit{Theorie des Erdmagnetismus} diese \textls[120]{Elemente} der Theorie des Erdmagnetismus aus der Erfahrung abgeleitet und nach der Wahrscheinlichkeitsrechnung folgende Werte für sie gefunden[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Werke V, S. 150.]}\endgroup]:

\begin{center}
\begin{tabular}{r@{\quad}l@{\,}r@{\hspace{6em}}r@{\quad}l@{\,}r}
1. & $+$ & $925{,}782$ & 13. & $+$ & $0{,}493$\\
2. & $-$ & $22{,}059$ & 14. & $-$ & $73{,}193$\\
3. & $-$ & $18{,}868$ & 15. & $-$ & $45{,}791$\\
4. & $-$ & $108{,}855$ & 16. & $-$ & $39{,}010$\\
5. & $+$ & $89{,}024$\rlap{[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\endgroup]} & 17. & $-$ & $22{,}766$\\
6. & $-$ & $144{,}913$ & 18. & $+$ & $42{,}573$\\
7. & $+$ & $122{,}936$ & 19. & $+$ & \SourceUncertain{$1{,}396$}{$1.396$}\\
8. & $+$ & $152{,}589$ & 20. & $+$ & $19{,}774$\\
9. & $-$ & $178{,}744$ & 21. & $-$ & $18{,}750$\\
10. & $-$ & $6{,}030$ & 22. & $-$ & $0{,}178$\\
11. & $+$ & $47{,}794$ & 23. & $+$ & $4{,}127$\\
12. & $+$ & $64{,}112$ & 24. & $+$ & $3{,}175$
\end{tabular}
\end{center}
\begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Die Originalausgabe hat hier irrtümlich 98,024.]}\endgroup

Dabei hat er zugleich angegeben, wie diese Zahlen mit der als variable Größen betrachteten Länge und Breite zu verbinden sind, um den gesuchten allgemeinen Ausdruck von \(\frac{V}{R}\) zu erhalten. Man bezeichne die Länge mit \(\lambda\), die Breite mit \(u\) und bilde daraus mit obigen Zahlen folgende Ausdrücke:

\noindent\hspace*{3em}\textls[120]{erstens}:
\[
\begin{aligned}
&+925{,}782\sin u\\
&+(89{,}024\cos\lambda-178{,}744\sin\lambda)\cos u,
\end{aligned}
\]
\noindent\hspace*{3em}\textls[120]{zweitens}:
\[
\begin{aligned}
&-22{,}059\,(\sin u^2-{}^1\!/\!{}_3)\\
&-(144{,}913\cos\lambda+6{,}030\sin\lambda)\sin u\cos u\\
&+(0{,}493\cos 2\lambda-39{,}010\sin 2\lambda)\cos u^2,
\end{aligned}
\]
\clearpage\SourceLeaf{408}\HistoricalHead{399}{R}{ELEMENTE DER THEORIE DES ERDMAGNETISMUS.}
\indent\textls[120]{drittens:}
\begin{align*}
&-18{,}868\,(\sin u^3-{}^{3}\!/\!{}_{5}\sin u)\\
&+(122{,}936\cos\lambda+47{,}794\sin\lambda)\,(\sin u^2-{}^{1}\!/\!{}_{5})\cos u\\
&-(73{,}193\cos2\lambda+22{,}766\sin2\lambda)\sin u\cos u^2\\
&+(1{,}396\cos3\lambda-18{,}750\sin3\lambda)\cos u^3,
\end{align*}
\indent\textls[120]{viertens:}
\begin{align*}
&-108{,}855\,(\sin u^4-{}^{6}\!/\!{}_{7}\sin u^2+{}^{3}\!/\!{}_{35})\\
&-(152{,}589\cos\lambda-64{,}112\sin\lambda)\,(\sin u^3-{}^{3}\!/\!{}_{7}\sin u)\cos u\\
&-(45{,}791\cos2\lambda-42{,}573\sin2\lambda)\,(\sin u^2-{}^{1}\!/\!{}_{7})\cos u^2\\
&+(19{,}774\cos3\lambda-0{,}178\sin3\lambda)\sin u\cos u^3\\
&+(4{,}127\cos4\lambda+3{,}175\sin4\lambda)\cos u^4.
\end{align*}
\noindent Bezeichnet man diese 4 Ausdrücke der Reihe nach mit
\[
P^{\mathrm{I}},\ P^{\mathrm{II}},\ P^{\mathrm{III}},\ P^{\mathrm{IV}};
\]
\noindent so gibt ihre \textls[120]{Summe} den gesuchten Ausdruck der Abhängigkeit von Länge und Breite für \(\frac{V}{R}\)\,[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vgl. Werke V, S. 151.]}\endgroup]:
\[
\frac{V}{R}=P^{\mathrm{I}}+P^{\mathrm{II}}+P^{\mathrm{III}}+P^{\mathrm{IV}}.
\]
\noindent Außer den Ausdrücken der Abhängigkeit von Länge und Breite, die man hieraus für die \textls[120]{horizontalen} Komponenten \(X\) und \(Y\) ableitet, findet man auch nach Vorschrift der Theorie den Ausdruck der Abhängigkeit von Länge und Breite für die \textls[120]{vertikale} Komponente \(Z\) auf folgende einfache Weise[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Vgl. Werke V, S. 152.]}\endgroup]:
\[
Z=2P^{\mathrm{I}}+3P^{\mathrm{II}}+4P^{\mathrm{III}}+5P^{\mathrm{IV}}.
\]

\bigskip\Needspace{6\baselineskip}
\begin{center}§ 40.\quad\textls[120]{Berechnung der in der ersten Tafel enthaltenen Werte}\\ \textls[120]{von} \(\frac{V}{R}\), \(X\), \(Y\) \textls[120]{und} \(Z\).\end{center}

Die tatsächliche Ausführung der Rechnung nach den gegebenen Ausdrücken von \(\frac{V}{R}\), \(X\), \(Y\) und \(Z\), indem man darin für Länge und Breite bestimmte Werte einsetzt (z. B. für die Länge die Werte \(0^0\), \(10^0\), \(20^0\), \(30^0\), \(\ldots\ 350^0\), für die Breite \(+90^0\), \(+85^0\), \(+80^0\), \(+75^0\), \(+\cdots-90^0\)), bereitet zwar an sich keine
\clearpage\SourceLeaf{409}\HistoricalHead{400}{L}{ATLAS DES ERDMAGNETISMUS.}
\noindent Schwierigkeit, würde aber viel Mühe machen. Daher sei hier nur bemerkt, dass Herr Hofrat \textsc{Gauss} diese Rechnung durch \textls[120]{Hilfstafeln} sehr erleichtert hat, die er seiner \textit{Theorie des Erdmagnetismus} (Resultate etc. 1838) beigefügt[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Werke V, S. 181---193.]}\endgroup] und zu deren Gebrauch er dort eine Anleitung gegeben hat, worauf hier zu verweisen genügt.

\bigskip\Needspace{6\baselineskip}
\begin{center}§ 41.\quad \textls[120]{Benutzung der in der ersten Tafel enthaltenen Werte von} \(\frac{V}{R}\) \textls[120]{und} \(Z\) \textls[120]{für die ideale Verteilung des Magnetismus auf der Erdoberfläche.}\end{center}
Oben in § 23, 24 ist die Karte Taf. III. und IV. beschrieben worden, welche die ideale Verteilung des Magnetismus auf der Erdoberfläche darstellt. Auch sind dort der Zweck und die Bedeutung dieser Karte erläutert worden. Es ist aber noch nicht erklärt worden, wie diese Karte entstanden ist. Von allen übrigen Karten wissen wir nach § 31\,ff., dass sie \textls[120]{unmittelbar} nach den für sie berechneten Zahlentafeln entworfen worden sind; für die Karte Taf. III. und IV. wurde aber auf diesen § verwiesen, wo eine Regel gegeben werden sollte, mit deren Hilfe auch diese Karte \textls[120]{mittelbar} nach jenen Tafeln konstruiert werden könnte. Herr Hofrat \textsc{Gauss} hat diese Regel in der \textit{Allgemeinen Theorie des Erdmagnetismus} § 32[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Die Originalausgabe hat hier irrtümlich § 12; siehe Werke V, S. 165, 166.]}\endgroup] (Resultate etc. 1838. S. 46, 47) angegeben, wo es heißt:

{\leftskip=4em\noindent »Die Art der wirklichen Verteilung der magnetischen Flüssigkeiten in der Erde bleibt notwendigerweise unbestimmt. In der Tat kann nach einem allgemeinen Theorem, das bereits in der \textit{Intensitas} Art. 2[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{Werke V, S. 87.]}\endgroup] erwähnt ist und bei einer anderen Gelegenheit ausführlich behandelt werden soll, anstelle jeder beliebigen Verteilung der magnetischen Flüssigkeiten innerhalb eines körperlichen Raumes stets eine Verteilung auf der Oberfläche dieses Raumes substituiert werden, sodass die Wirkung in jedem Punkt des äußeren Raumes genau dieselbe bleibt, woraus man leicht schließt, dass \textls[120]{ein und dieselbe} Wirkung im ganzen äußeren Raum aus unendlich vielen \textls[120]{verschiedenen} Verteilungen der magnetischen Flüssigkeiten im Innern abzuleiten ist.«\par}
\clearpage\SourceLeaf{410}\HistoricalHead{401}{R}{BENUTZUNG DER ERSTEN TAFEL.}\HistoricalFoot{XII.}{51}
\begin{quote}
\hspace*{\parindent}»Dagegen können wir diejenige fingierte Verteilung auf der Oberfläche der Erde, die der wirklichen im Innern hinsichtlich der daraus nach außen entstehenden Kräfte vollkommen äquivalent ist, angeben, und zwar wegen der Kugelgestalt der Erde sogar auf eine höchst einfache Art. Es wird nämlich die Dichte des magnetischen Fluidums in jedem Punkt der Erdoberfläche, d. h. die Menge des Fluidums. die der Flächeneinheit entspricht, durch die Formel
\[
\frac{1}{4\pi}\left(\frac{V}{R}-2Z\right)
\]
\noindent ausgedrückt.«
\end{quote}
\noindent Hieraus sieht man nun, dass es leicht ist, für die Dichte des magnetischen Fluidums die Werte für ebenso viele Punkte der Erdoberfläche zu erhalten, wie die Tafeln enthalten. In jedem Feld der ersten Tafel zieht man das Doppelte der letzten Zahl von der ersten Zahl ab und dividiert den Rest durch die bekannte Zahl \(4\pi\); so hat man für die Länge und Breite, denen dieses Feld entspricht, den Wert der Dichte des magnetischen Fluidums. Mit Hilfe aller dieser Werte der Dichte des magnetischen Fluidums kann aber die Karte Taf. III. und IV. der idealen Verteilung des Magnetismus auf der Erdoberfläche auf dieselbe Weise gezeichnet werden wie nach § 34 alle anderen Karten mit Hilfe der in den Tafeln unmittelbar enthaltenen Werte. Beachtet man hierbei in den Tafeln, dass die Werte von \(Z\) fast durchgehend, ohne Rücksicht auf die Vorzeichen, weit größer als die Werte von \(\frac{V}{R}\) sind, so findet man darin den Grund, warum die Karte der idealen Verteilung (Taf. III. IV.) der Karte der vertikalen Intensität (Taf. IX. X.) sehr ähnlich ist, worauf in § 24[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{S. 374, vgl. auch § 23, S. 370.]}\endgroup] aufmerksam gemacht wurde. Die \textls[120]{obige Art der Abhängigkeit beider} (der vertikalen Intensität und der idealen Dichte) von den \textls[120]{Potentialen} gibt also den in § 24 und 30 verlangten Aufschluss über das merkwürdig ähnliche Verhalten jener beiden Karten zueinander.
\clearpage\SourceLeaf{411}\HistoricalHead{402}{L}{ATLAS DES ERDMAGNETISMUS.}
\noindent\textbf{\S\ 42.}\quad\textbf{\textls[120]{Vergleich der Resultate der Theorie und der Erfahrung.}}

Der Vergleich der Resultate der Theorie und der Erfahrung kann auf dreifache Weise durchgeführt werden: \textls[120]{erstens} können die Karten verglichen werden, die mit Hilfe und ohne Hilfe der Theorie gezeichnet worden sind; \textls[120]{zweitens} können einzelne Beobachtungen in die mit Hilfe der Theorie gezeichneten Karten eingetragen und die Unterschiede \textls[120]{graphisch dargestellt} werden; \textls[120]{drittens} können in einer Tafel die \textls[120]{berechneten} und \textls[120]{beobachteten} Werte der Deklination, Inklination und Intensität für dieselben Punkte der Erdoberfläche zusammengestellt und ihre Unterschiede \textls[120]{beigeschrieben} werden.

Was \textls[120]{erstens} den Vergleich von Theorie und Erfahrung durch die Karten betrifft, die mit Hilfe beider entworfen worden sind, so lässt er sich leicht durchführen, und es bedarf dazu bloß einer näheren Bezeichnung der dafür geeigneten Karten der letzteren Art. Nicht jede der vorhandenen magnetischen Karten darf mit den vorliegenden Karten verglichen werden, sondern nur diejenigen, die sich, wie diese\SourceUncertain{.}{,} auf den magnetischen Zustand der Erde um das Jahr 1830 beziehen. Als solche können aber die folgenden drei Karten gelten:

\noindent\hspace*{1.5em}1.\enspace\textsc{Barlows} Karte für die Deklination, Philosophical Transactions 1833[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Philosophical Transactions of the Royal Society 1833, Part. I, S. 667 ff. enthält die Abhandlung \textit{On the present Situation of the Magnetic Lines of equal variation etc.} von \textsc{Peter Barlow} und in dieser zwischen S. 668 und 669 \textit{A Chart of Magnetic Curves of equal variation} Plate XVII, XVIII.]}\endgroup].

\noindent\hspace*{1.5em}2.\enspace\textsc{Horners} Karte für die Inklination, \textit{Physikalisches Wörterbuch}, Bd. 6 [\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Die \textsc{Horner}sche Karte findet sich in J. S. T. \textsc{Gehlers} \textit{Physikalischem Wörterbuch}, Bd. 6, 2. Abteilung, Leipzig 1836, Karte II und IV; vgl. dort S. 1117.]}\endgroup].

\noindent\hangindent=5.5em\hangafter=1\hspace*{1.5em}3.\enspace\textsc{Sabines} Karte für die ganze Intensität, Report of the British association for the advancement of science[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{Report of the seventh meeting of the British association for the advancement of science, Vol. VI, 1837, S. 1 ff. enthält die Abhandlung \textit{Report on the Variations of the Magnetic Intensity observed at different Points of the Earth's Surface} von \textsc{Edward Sabine}; zwischen S. 42 und 43 befindet sich Plate 3: \textit{Chart exhibiting the Observations of the Magnetic Intensity between the Latitudes of \(60^0\) N. \& \(60^0\) S.} und am Schluss des Bandes \textit{North Polar Chart exhibiting the Observations of Magnetic Intensity.}]}\endgroup].

Der Vergleich dieser Karten mit den vorliegenden Tafeln XIII. bis XVIII. kann bloß dazu dienen, die Vorteile anschaulich vor Augen zu führen, die durch die Theorie gewonnen worden sind, nicht aber dazu\SourceUncertain{.}{,} die Theorie
\clearpage\SourceLeaf{412}\HistoricalHead{403}{R}{VERGLEICH VON THEORIE UND ERFAHRUNG.}\HistoricalFoot{}{51*}
\noindent selbst einer Prüfung durch die Erfahrung zu unterwerfen; denn die genannten Karten sind wegen mangelhafter Beobachtungen teilweise sehr \textls[120]{willkürlich} gezeichnet worden. Auch können die hier vorliegenden Karten als eine auf Naturgesetze gegründete verbesserte Ausgabe jener Karten betrachtet werden, in der unzählige Widersprüche und Unmöglichkeiten beseitigt, eine der Natur entsprechende Harmonie und Stetigkeit in allen Teilen hergestellt und alle dort leer gelassenen Räume nicht willkürlich, sondern nach den Prinzipien der Wahrscheinlichkeit ausgefüllt worden sind. Jene Karten taugen also nicht zur Prüfung der vorliegenden, sondern werden vielmehr von nun an in jeder Hinsicht mit großem Gewinn durch diese ersetzt. Ein Blick auf diese und jene Karten lehrt übrigens, dass die neuen Karten im Wesentlichen alles wiedergeben, was die alten enthielten, und weit vollständiger sind.

\textls[120]{Zweitens}. was die Vergleichung von Theorie und Erfahrung durch Eintragung einzelner Beobachtungen in unsere Karten und graphische Darstellung der Differenzen betrifft, so wäre diese zwar nicht ohne Interesse, würde aber doch nur dann Nutzen bringen, wenn die Beobachtungen zahlreich genug, zuverlässig und nahezu gleichzeitig wären; dann könnte diese Vergleichung die Grundlage einer Verbesserungsrechnung werden. Dazu ist nicht erforderlich, dass diese Beobachtungen aus der Zeit (1830) stammen, für die der magnetische Zustand der Erde in den vorliegenden Karten bestimmt wird und aus der keine solchen Beobachtungen existieren; vielmehr können diese Beobachtungen auch erst künftig gemacht werden, und dennoch wird ihre Vergleichung mit der Theorie durch Eintragung in unsere Karten und graphische Darstellung der Differenzen zur. Grundlage einer Verbesserungsrechnung dienen können, durch die zwar der magnetische Zustand der Erde nicht mehr für die vergangene Epoche besser, wohl aber für die neue Epoche mit einer Genauigkeit bestimmt werden kann, welche die jetzt erreichbare weit übertrifft. --- Es besteht Hoffnung, dass ein solches vollständigeres und zuverlässigeres System gleichzeitiger Beobachtungen wirklich bald ausgeführt und von ihm der hier angedeutete Gebrauch wirklich bald gemacht werden wird.

\textls[120]{Drittens} aber, um zu prüfen, inwieweit es gelungen ist, mit den vorhandenen unvollständigen und unzuverlässigen Daten der Erfahrung \textls[120]{die Elemente der Theorie des Erdmagnetismus} schon jetzt näherungsweise zu bestimmen; dazu dient am besten eine \textls[120]{Vergleichungstafel} der berechneten und beob-
\clearpage\SourceLeaf{413}\HistoricalHead{404}{L}{ATLAS DES ERDMAGNETISMUS.}
\tolerance=9999\emergencystretch=6em
\noindent achteten Werte der Deklination, Inklination und Intensität für dieselben Punkte der Erdoberfläche mit Angabe der Unterschiede. Die \textls[120]{folgende} \textls[120]{Tafel}[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{In der Originalausgabe befinden sich die beiden Tafeln »Vergleichung der Rechnung und Beobachtung« unmittelbar hinter dem Text, vor dem »Inhalt«. Hier wurden sie aus drucktechnischen Gründen hinter den »Inhalt«, vor die »Karten« gestellt.]}\endgroup] gibt eine solche Vergleichung für 103 Punkte aus allen Teilen der Erde. Nur Beobachtungen aus der neuesten Zeit (aus den letzten 20 Jahren) sind in die Vergleichung aufgenommen, und vorzugsweise von solchen Orten, an denen alle drei Elemente des Magnetismus beobachtet worden sind. Die Forderung einer genauen Gleichzeitigkeit konnte jetzt noch nicht gestellt werden, ohne die erfahrungsmäßigen Daten auf eine äußerst kleine Anzahl zu verringern. Wenn man bedenkt, dass \textls[120]{einerseits} der erste Versuch, die Elemente der Theorie des Erdmagnetismus zu bestimmen, mit höchst prekären Mitteln, wie man sie jetzt besitzt, gewagt werden musste\SourceUncertain{,}{.} wonach man wenig mehr als eine grobe Annäherung erwarten durfte (siehe darüber Resultate etc. 1838, S. 29[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Werke V, S. 148.]}\endgroup]), und dass \textls[120]{andererseits} die Beobachtungen nicht nur aus etwa 20 Jahren gesammelt worden sind, sondern auch großenteils so unzuverlässig sind, dass selbst in kurzen Zwischenzeiten die Resultate verschiedener Beobachter an demselben Ort oft um 10 bis 15 Prozent voneinander abweichen (siehe darüber Resultate etc. 1838, S. 42. 43, Note[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{Werke V, S. 162.]}\endgroup]), so überzeugt man sich, dass die Übereinstimmung in der folgenden Vergleichungstafel gewiss nicht größer, als sie ist, erwartet werden konnte. Das aus dieser Vergleichung zu ziehende Resultat ist also: \textls[120]{die} \penalty0 \textls[120]{oben} \penalty0 \textls[120]{gegebenen} \penalty0 \textls[120]{Elemente} \penalty0 \textls[120]{der} \penalty0 \textls[120]{Theorie} \penalty0 \textls[120]{des} \penalty0 \textls[120]{Erdmagnetismus} \penalty0 \textls[120]{sind} \penalty0 \textls[120]{näherungsweise} \penalty0 \textls[120]{richtig} \penalty0 \textls[120]{befunden} \penalty0 \textls[120]{worden.} Also ist jetzt der Erdmagnetismus zum ersten Mal (wie Planeten- und Kometenbahnen durch ihre Elemente) \textls[120]{durch} \penalty0 \textls[120]{seine} \penalty0 \textls[120]{Elemente} vollständig bestimmt worden, nämlich durch die in § 40 angegebenen \textls[120]{24} \penalty0 \textls[120]{Zahlen}.

Ähnliche Bestimmungen werden in der Folge wiederholt werden, wodurch die \textls[120]{Veränderungen}, die mit der Erde in Bezug auf ihren magnetischen Zustand \textls[120]{im} \penalty0 \textls[120]{Ganzen} ebenso wie im Einzelnen vor sich gehen, erforscht und die erfahrungsmäßigen Daten zu einer \textls[120]{Geschichte} des \textls[120]{Erdmagnetismus} gewonnen werden, ein Ziel, das ohne Theorie durch bloße
\tolerance=1000\emergencystretch=3em
\clearpage\SourceLeaf{414}\HistoricalHead{405}{R}{VERGLEICHUNG VON THEORIE UND ERFAHRUNG.}
\noindent Erfahrung zu erreichen unmöglich war, weil bloße Erfahrungen zwar die Veränderungen vieler \textls[120]{einzelner} Wirkungen, nie aber die Veränderungen, die \textls[120]{das Ganze} erleidet, kennen lehren. Der gegenwärtige \textls[120]{Atlas des Erdmagnetismus} eröffnet also die Reihe von Atlanten, die in angemessenen Zwischenzeiten erscheinen sollen, um von nun an die Grunddaten der Geschichte des Erdmagnetismus vollständig und übersichtlich vor Augen zu legen. Auf die Geschichte der vergangenen Zeit kann nicht zurückgegangen werden.
\clearpage\endgroup

%% ---- begin parts/atlas_inhalt_415_417.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{415}\NoSourceHead
\pdfbookmark[0]{Inhalt.}{de-div-atlas_inhalt_415_417-0}\hypertarget{de-div-atlas_inhalt_415_417-0}{}\zlabel{de-div-atlas_inhalt_415_417-0}\begin{center}{\Large\bfseries\textls[120]{Inhalt.}}\end{center}
\bigskip
\noindent Vorrede\dotfill 337\par
\noindent Erklärung der Karten und Zahlentafeln\dotfill 339\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§\ \ 1.}\textls[120]{Einrichtung der Karten}\dotfill 339\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§\ \ 2.}Magnetische Pole der Erde\dotfill \SourceUncertain{340}{310}\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§\ \ 3.}Magnetische Achse der Erde\dotfill 342\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§\ \ 4.}Magnetisches Moment der Erde\dotfill 343\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§\ \ 5.}Maximum- und Minimum-Werte der magnetischen Intensität auf der Erdoberfläche\dotfill 344\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§\ \ 6.}Ideale Anhäufungen von Magnetismus auf der Erdoberfläche\dotfill 345\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§\ \ 7.}Linien ohne Abweichung\dotfill 346\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§\ \ 8.}Stetigkeit der magnetischen Kurven\dotfill 348\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§\ \ 9.}Taf.\ XIII.\quad Karte für die isogonischen Linien nach \textsc{Mercator}s Projektion\dotfill 348\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§ 10.}Taf.\ XIV.\quad Karte für die isogonischen Linien nach stereographischer Projektion\dotfill 351\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§ 11.}Taf.\ XV.\quad Karte für die isoklinischen Linien nach \textsc{Mercator}s Projektion\dotfill 353\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§ 12.}Taf.\ XVI.\quad Karte für die isoklinischen Linien nach stereographischer Projektion\dotfill 354\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§ 13.}Taf.\ XVII.\quad Karte für die isodynamischen Linien nach \textsc{Mercator}s Projektion\dotfill \SourceUncertain{354}{351}\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§ 14.}Taf.\ XVIII.\quad Karte für die isodynamischen Linien nach stereographischer Projektion\dotfill 356\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§ 15.}Taf.\ V.\quad Karte für die Linien gleicher nördlicher Intensität \(X\) nach \textsc{Mercator}s Projektion\hfill 357\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§ 16.}Taf.\ VI.\quad Karte für die Linien gleicher nördlicher Intensität \(X\) nach stereographischer Projektion\hfill 360\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§ 17.}Taf.\ VII.\quad Karte für die Linien gleicher westlicher Intensität \(Y\) nach \textsc{Mercator}s Projektion\hfill 361\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§ 18.}Taf.\ VIII.\quad Karte für die Linien gleicher westlicher Intensität \(Y\) nach stereographischer Projektion\dotfill 363\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§ 19.}Taf.\ XI.\quad Karte für die Linien gleicher horizontaler Intensität nach \textsc{Mercator}s Projektion\hfill 363\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§ 20.}Taf.\ XII.\quad Karte für die Linien gleicher horizontaler Intensität nach stereographischer Projektion\dotfill 365\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§ 21.}Taf.\ IX.\quad Karte für die Linien gleicher vertikaler Intensität \(Z\) nach \textsc{Mercator}s Projektion\hfill 365\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§ 22.}Taf.\ X.\quad Karte für die Linien gleicher vertikaler Intensität \(Z\) nach stereographischer Projektion\hfill 366\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§ 23.}Taf.\ III.\quad Karte für die ideale Verteilung der magnetischen Fluida auf der Erdoberfläche nach \textsc{Mercator}s Projektion\dotfill 367\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§ 24.}Taf.\ IV.\quad Karte für die ideale Verteilung der magnetischen Fluida auf der Erdoberfläche nach stereographischer Projektion\dotfill 370\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§ 25.}Taf.\ I.\quad Karte für die Werte von \(\dfrac{V}{R}\) nach \textsc{Mercator}s Projektion\dotfill 374\par
\noindent\hangindent=5em\hspace*{1.5em}\makebox[3.5em][l]{§ 26.}Taf.\ II.\quad Karte für die Werte von \(\dfrac{V}{R}\) nach stereographischer Projektion\dotfill 378
\clearpage\SourceLeaf{416}\HistoricalHead{407}{R}{INHALT.}
\noindent\hangindent=3em\hangafter=1\makebox[3em][l]{\S\ 27.}Beziehungen zwischen der Potential- und Deklinationskarte\dotfill\ 379\par
\noindent\hangindent=3em\hangafter=1\makebox[3em][l]{\S\ 28.}Beziehungen zwischen der Potential- und horizontalen Intensitätskarte\dotfill\ 381\par
\noindent\hangindent=3em\hangafter=1\makebox[3em][l]{\S\ 29.}Beziehungen zwischen der Potentialkarte und den Karten der Linien für gleiche nördliche und westliche Intensität\dotfill\ 382\par
\noindent\hangindent=3em\hangafter=1\makebox[3em][l]{\S\ 30.}Beziehungen zwischen der Potentialkarte und den Karten für die Linien gleicher Dichte und gleicher vertikaler Intensität\dotfill\ 385\par
\medskip
\noindent\hangindent=3em\hangafter=1\makebox[3em][l]{\S\ 31.}\textls[120]{Einrichtung der Zahlentafeln}\dotfill\ 386\par
\noindent\hangindent=3em\hangafter=1\makebox[3em][l]{\S\ 32.}Tafel für die berechneten Werte von \(\dfrac{V}{R}\), \(X\), \(Y\) und \(Z\)\dotfill\ \SourceUncertain{386}{388}\par
\noindent\hangindent=3em\hangafter=1\makebox[3em][l]{\S\ 33.}Tafel für die berechneten Werte der Deklination, Inklination, der ganzen und der horizontalen Intensität\dotfill\ 388\par
\noindent\hangindent=3em\hangafter=1\makebox[3em][l]{\S\ 34.}Zeichnung der Karten mit Hilfe der Tafeln\dotfill\ 389\par
\noindent\hangindent=3em\hangafter=1\makebox[3em][l]{\S\ 35.}Interpolation zwischen den Werten der Tafeln\dotfill\ 391\par
\noindent\hangindent=3em\hangafter=1\makebox[3em][l]{\S\ 36.}Beziehungen der Werte der Deklination, Inklination und der ganzen und horizontalen Intensität in der zweiten Tafel auf die in der ersten Tafel enthaltenen Werte von \(X\), \(Y\) und \(Z\)\hfill\ 395\par
\noindent\hangindent=3em\hangafter=1\makebox[3em][l]{\S\ 37.}Beziehungen der Werte von \(X\) und \(Y\) zu den Werten von \(\dfrac{V}{R}\) in der ersten Tafel\dotfill\ \SourceUncertain{395}{3?5}\par
\noindent\hangindent=3em\hangafter=1\makebox[3em][l]{\S\ 38.}Ausdruck der Abhängigkeit für \(\dfrac{V}{R}\) von Länge und Breite\dotfill\ 396\par
\noindent\hangindent=3em\hangafter=1\makebox[3em][l]{\S\ 39.}Elemente der Theorie des Erdmagnetismus\dotfill\ 398\par
\noindent\hangindent=3em\hangafter=1\makebox[3em][l]{\S\ 40.}Berechnung der in der ersten Tafel enthaltenen Werte von \(\dfrac{V}{R}\), \(X\), \(Y\) und \(Z\)\dotfill\ 399\par
\noindent\hangindent=3em\hangafter=1\makebox[3em][l]{\S\ 41.}Benutzung der in der ersten Tafel enthaltenen Werte von \(\dfrac{V}{R}\) und \(Z\) für die ideale Verteilung des Magnetismus auf der Erdoberfläche\dotfill\ 400\par
\noindent\hangindent=3em\hangafter=1\makebox[3em][l]{\S\ 42.}Vergleich der Resultate der Theorie und der Erfahrung\dotfill\ 402\par

\bigskip
\begin{center}\textbf{[Tafeln.}\end{center}
\noindent\hspace*{3em}Vergleich der Rechnung und Beobachtung.]\par

\bigskip
\begin{center}\textbf{Karten.}\end{center}
\noindent\makebox[5.5em][l]{Taf. I.}Karte für die Werte von \(\dfrac{V}{R}\). 1. Abteilung\dotfill\ \S\ 25\par
\noindent\makebox[5.5em][l]{Taf. II.}Karte für die Werte von \(\dfrac{V}{R}\). 2. und 3. Abteilung\dotfill\ \S\ 26\par
\noindent\makebox[5.5em][l]{Taf. III.}Ideale Verteilung des Magnetismus auf der Erdoberfläche. 1. Abteilung\dotfill\ \S\ 23\par
\noindent\makebox[5.5em][l]{Taf. IV.}Ideale Verteilung des Magnetismus auf der Erdoberfläche. 2. und 3. Abteilung\hfill\ \S\ 24\par
\noindent\makebox[5.5em][l]{Taf. V.}Karte für die berechneten Werte der nördlichen Intensität \(X\). 1. Abteilung\dotfill\ \S\ 15\par
\noindent\makebox[5.5em][l]{Taf. VI.}Karte für die berechneten Werte der nördlichen Intensität \(X\). 2. u. 3. Abteilung\hfill\ \S\ 16\par
\noindent\makebox[5.5em][l]{Taf. VII.}Karte für die berechneten Werte der westlichen Intensität \(Y\). 1. Abteilung\dotfill\ \S\ 17\par
\noindent\makebox[5.5em][l]{Taf. VIII.}Karte für die berechneten Werte der westlichen Intensität \(Y\). 2. u. 3. Abteilung\hfill\ \S\ 18\par
\noindent\makebox[5.5em][l]{Taf. IX.}Karte für die berechneten Werte der vertikalen Intensität \(Z\). 1. Abteilung\dotfill\ \S\ 21\par
\noindent\makebox[5.5em][l]{Taf. X.}Karte für die berechneten Werte der vertikalen Intensität \(Z\). 2. u. 3. Abteilung\hfill\ \S\ 22\par
\noindent\makebox[5.5em][l]{Taf. XI.}Karte für die berechneten Werte der horizontalen Intensität. 1. Abteilung\dotfill\ \S\ 19\par
\noindent\makebox[5.5em][l]{Taf. XII.}Karte für die berechneten Werte der horizontalen Intensität. 2. u. 3. Abteilung\hfill\ \S\ 20\par
\noindent\makebox[5.5em][l]{Taf. XIII.}Karte für die berechneten Werte der Deklination. 1. Abteilung\dotfill\ \S\ \phantom{1}9\par
\noindent\makebox[5.5em][l]{Taf. XIV.}Karte für die berechneten Werte der Deklination. 2. und 3. Abteilung\dotfill\ \S\ 10\par
\noindent\makebox[5.5em][l]{Taf. XV.}Karte für die berechneten Werte der Inklination. 1. Abteilung\dotfill\ \S\ 11\par
\noindent\makebox[5.5em][l]{Taf. XVI.}Karte für die berechneten Werte der Inklination. 2. und 3. Abteilung\dotfill\ \S\ 12
\clearpage\SourceLeaf{417}\HistoricalHead{408}{L}{ATLAS DES ERDMAGNETISMUS.}
\noindent Taf. XVII.\quad Karte für die berechneten Werte der ganzen Intensität.\quad 1. Abteilung\ .\ .\ .\ .\ .\hfill § 13

\noindent Taf. XVIII.\quad Karte für die berechneten Werte der ganzen Intensität.\quad 2. und 3. Abteilung\quad .\hfill § 14

\begin{center}\textbf{Zahlentafeln.}\end{center}
\noindent Tafel für die berechneten Werte von \(\dfrac{V}{R}\), \(X\), \(Y\) und \(Z\).\quad Erste Abteilung.

\noindent Tafel für die berechneten Werte von \(\dfrac{V}{R}\), \(X\), \(Y\) und \(Z\).\quad Zweite Abteilung.

\noindent\hangindent=6em\hangafter=1 Tafel für die berechneten Werte der Deklination, \SourceUncertain{Inklination}{Inclinatiom}, der ganzen und der horizontalen Intensität. Erste Abteilung.

\noindent\hangindent=6em\hangafter=1 Tafel für die berechneten Werte der Deklination, Inklination, der ganzen und der horizontalen Intensität. Zweite Abteilung.

\vspace{6\baselineskip}
\begin{center}BEMERKUNG.\end{center}
Der Wiederabdruck des \textit{Atlas des Erdmagnetismus} von \textsc{Gauss} und \textsc{Weber} in den Werken ist bei der Herstellung des Bandes V der Werke, der die Arbeiten zur Physik enthält, unterblieben, »da«, wie der Herausgeber jenes Bandes, E. \textsc{Schering}, auf S. 177 bemerkt, »von diesem \textit{Atlas} zurzeit noch Exemplare in genügender Anzahl vorhanden« waren. Da gegenwärtig beim Verleger der Originalausgabe kein Exemplar mehr zu haben ist, wurde der Wiederabdruck des \textit{Atlas} im vorliegenden Band beschlossen. Der Text der Erklärungen der Karten und Zahlentafeln wurde nach sorgfältiger Revision neu gedruckt; dagegen sind die Tafeln zur Vergleichung von Rechnung und Beobachtung sowie die Tafeln für die berechneten Werte von \(\dfrac{V}{R}\), \(X\), \(Y\), \(Z\) sowie der Deklination, der Inklination, der ganzen und der horizontalen Intensität nach einem photomechanischen Verfahren unmittelbar aus der Originalausgabe wiedergegeben. Die Karten wurden nach den Tafeln der Originalausgabe neu gezeichnet und vom Stein gedruckt. Dabei ließen sich geringe Abweichungen gegenüber dem Original auch in den Punkten, in denen die Kurven das Gradnetz schneiden, nicht vermeiden, weil die Koordinatenkurven in den Originaltafeln, wohl infolge des Schrumpfens des feucht bedruckten Papiers, etwas deformiert erscheinen. Die Bedeutung der Karten als Mittel der Veranschaulichung wird dadurch nicht beeinträchtigt; für quantitative Bestimmungen wird man ohnehin immer auf die Zahlentafeln selbst zurückgreifen.

Alle im neu gedruckten Text als erforderlich befundenen, irgendwie erheblichen Änderungen gegenüber der Originalausgabe sind als solche in Fußnoten kenntlich gemacht. Auch wurden alle auf S. 36 der Originalausgabe angegebenen »Verbesserungen« angebracht\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Auch die auf die letzte (vierte) Zahlentafel bezügliche. In der Überschrift dieser Tafel heißt es in der Originalausgabe außerdem irrtümlich »\(90^0\) bis \(0^0\) nördl. Breite« statt »\(0^0\) bis \(90^0\) südl. Breite«.}\endgroup. Dabei ist zu bemerken, dass entsprechend der Verminderung der Paragraphennummern um eins ab § 24 der Originalausgabe, also ab § 23 des vorstehenden Abdrucks (vgl. oben S. 367), wohl auch die in der »Vorrede« (oben S. 338) als von C. W. B. \textsc{Goldschmidt} herrührend bezeichneten Paragraphen nicht 21 bis 25, sondern 21 bis 24 sein dürften.

\begin{flushright}\textsc{Schlesinger}.\end{flushright}
\vfill
\begin{center}\rule{4cm}{0.4pt}\end{center}
\clearpage\endgroup

%% ---- begin parts/atlas_vergleichung_418_419.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{418}\NoSourceHead
\pdfbookmark[0]{Vergleich von Rechnung und Beobachtung.}{de-div-atlas_vergleichung_418_419-0}\hypertarget{de-div-atlas_vergleichung_418_419-0}{}\zlabel{de-div-atlas_vergleichung_418_419-0}\begin{center}{\Large\bfseries Vergleich von Rechnung und Beobachtung.}\end{center}
\bigskip
\noindent\resizebox{\textwidth}{!}{{\bfseries\boldmath
}}
\clearpage\SourceLeaf{419}\NoSourceHead
\begin{center}{\Large\bfseries Vergleich von Rechnung und Beobachtung.}\end{center}

\bigskip
\begingroup\bfseries\boldmath
\noindent\resizebox{\textwidth}{!}{%
%
}
\endgroup
\clearpage\endgroup

%% ---- begin parts/atlas_tafeln_I_XVIII_421_438.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{421}\NoSourceHead\HistoricalFoot{\textit{Gauss' Werke XII}}{}
% Tafel I of the Atlas des Erdmagnetismus: the left half of the folding plate (the scans hold no right half).
% The lettering of the leaf is set as text: the title in script (it ends with the last word of the left leaf; it runs on across the fold),
% and the imprint at the foot. The point before the script capitals is the hairline start
% of the letter and is not transcribed. The map is the scan's own pixels at full resolution, with the lettering set here
% blanked out of it; its graduation and the values on its curves are part of the picture.
\pdfbookmark[0]{Karten. Tafeln I bis XVIII.}{de-div-atlas_tafeln_I_XVIII_421_438-0}\hypertarget{de-div-atlas_tafeln_I_XVIII_421_438-0}{}\zlabel{de-div-atlas_tafeln_I_XVIII_421_438-0}\begin{flushright}\itshape\large Karte für die\end{flushright}
\begin{center}
\includegraphics[width=\linewidth,height=.76\textheight,keepaspectratio]{orig_XII_s0421_tafel_I.png}
\end{center}
\clearpage\SourceLeaf{422}\NoSourceHead\HistoricalFoot{\textit{Gauss' Werke XII}}{}
% Tafel II of the Atlas des Erdmagnetismus: the left half of the folding plate (the scans hold no right half).
% The lettering of the leaf is set as text: the title in script (it ends with the last word of the left leaf; it runs on across the fold),
% the subtitle and the imprint at the foot. The point before the script capitals is the hairline start
% of the letter and is not transcribed. The map is the scan's own pixels at full resolution, with the lettering set here
% blanked out of it; its graduation and the values on its curves are part of the picture.
\begin{flushright}\itshape\large Karte für die\end{flushright}
\begin{flushright}\itshape 2\textsuperscript{\underline{te}}. Abteilung\hspace*{6em}\end{flushright}
\begin{center}
\includegraphics[width=\linewidth,height=.76\textheight,keepaspectratio]{orig_XII_s0422_tafel_II.png}
\end{center}
\clearpage\SourceLeaf{423}\NoSourceHead\HistoricalFoot{\textit{Gauss' Werke XII.}}{}
% Tafel III of the Atlas des Erdmagnetismus: the left half of the folding plate (the scans hold no right half).
% The lettering of the leaf is set as text: the title in script (it is cut by the edge of the leaf after the letters given; it runs on across the fold),
% and the imprint at the foot. The point before the script capitals is the hairline start
% of the letter and is not transcribed. The map is the scan's own pixels at full resolution, with the lettering set here
% blanked out of it; its graduation and the values on its curves are part of the picture.
\begin{flushright}\itshape\large Ideale Verteilung des Mag\end{flushright}
\begin{center}
\includegraphics[width=\linewidth,height=.76\textheight,keepaspectratio]{orig_XII_s0423_tafel_III.png}
\end{center}
\clearpage\SourceLeaf{424}\NoSourceHead\HistoricalFoot{\textit{Gauss' Werke XII}}{}
% Tafel IV of the Atlas des Erdmagnetismus: the left half of the folding plate (the scans hold no right half).
% The lettering of the leaf is set as text: the title in script (it is cut by the edge of the leaf after the letters given; it runs on across the fold),
% the subtitle and the imprint at the foot. The point before the script capitals is the hairline start
% of the letter and is not transcribed. The map is the scan's own pixels at full resolution, with the lettering set here
% blanked out of it; its graduation and the values on its curves are part of the picture.
\begin{flushright}\itshape\large Ideale Verteilung des Magn\end{flushright}
\begin{flushright}\itshape 2\textsuperscript{\underline{te}}. Abteilung\hspace*{6em}\end{flushright}
\begin{center}
\includegraphics[width=\linewidth,height=.76\textheight,keepaspectratio]{orig_XII_s0424_tafel_IV.png}
\end{center}
\clearpage\SourceLeaf{425}\NoSourceHead\HistoricalFoot{\textit{Gauss' Werke XII}}{}
% Tafel V of the Atlas des Erdmagnetismus: the left half of the folding plate (the scans hold no right half).
% The lettering of the leaf is set as text: the title in script (it is cut by the edge of the leaf after the letters given; it runs on across the fold),
% and the imprint at the foot. The point before the script capitals is the hairline start
% of the letter and is not transcribed. The map is the scan's own pixels at full resolution, with the lettering set here
% blanked out of it; its graduation and the values on its curves are part of the picture.
\begin{flushright}\itshape\large Karte für die berechneten Wert\end{flushright}
\begin{center}
\includegraphics[width=\linewidth,height=.76\textheight,keepaspectratio]{orig_XII_s0425_tafel_V.png}
\end{center}
\clearpage\SourceLeaf{426}\NoSourceHead\HistoricalFoot{\textit{Gauss' Werke XII.}}{}
% Tafel VI of the Atlas des Erdmagnetismus: the left half of the folding plate (the scans hold no right half).
% The lettering of the leaf is set as text: the title in script (it is cut by the edge of the leaf after the letters given; it runs on across the fold),
% the subtitle and the imprint at the foot. The point before the script capitals is the hairline start
% of the letter and is not transcribed. The map is the scan's own pixels at full resolution, with the lettering set here
% blanked out of it; its graduation and the values on its curves are part of the picture.
\begin{flushright}\itshape\large Karte für die berechneten Wert\end{flushright}
\begin{flushright}\itshape 2\textsuperscript{\underline{te}}. Abteilung\hspace*{6em}\end{flushright}
\begin{center}
\includegraphics[width=\linewidth,height=.76\textheight,keepaspectratio]{orig_XII_s0426_tafel_VI.png}
\end{center}
\clearpage\SourceLeaf{427}\NoSourceHead\HistoricalFoot{\textit{Gauss' Werke XII.}}{}
% Tafel VII of the Atlas des Erdmagnetismus: the left half of the folding plate (the scans hold no right half).
% The lettering of the leaf is set as text: the title in script (it is cut by the edge of the leaf after the letters given; it runs on across the fold),
% and the imprint at the foot. The point before the script capitals is the hairline start
% of the letter and is not transcribed. The map is the scan's own pixels at full resolution, with the lettering set here
% blanked out of it; its graduation and the values on its curves are part of the picture.
\begin{flushright}\itshape\large Karte für die berechneten Wert\end{flushright}
\begin{center}
\includegraphics[width=\linewidth,height=.76\textheight,keepaspectratio]{orig_XII_s0427_tafel_VII.png}
\end{center}
\clearpage\SourceLeaf{428}\NoSourceHead\HistoricalFoot{\textit{Gauss' Werke XII}}{}
% Tafel VIII of the Atlas des Erdmagnetismus: the left half of the folding plate (the scans hold no right half).
% The lettering of the leaf is set as text: the title in script (it is cut by the edge of the leaf after the letters given; it runs on across the fold),
% the subtitle and the imprint at the foot. The point before the script capitals is the hairline start
% of the letter and is not transcribed. The map is the scan's own pixels at full resolution, with the lettering set here
% blanked out of it; its graduation and the values on its curves are part of the picture.
\begin{flushright}\itshape\large Karte für die berechneten We\end{flushright}
\begin{flushright}\itshape 2\textsuperscript{\underline{te}}. Abteilung\hspace*{6em}\end{flushright}
\begin{center}
\includegraphics[width=\linewidth,height=.76\textheight,keepaspectratio]{orig_XII_s0428_tafel_VIII.png}
\end{center}
\clearpage\SourceLeaf{429}\NoSourceHead\HistoricalFoot{\textit{Gauss' Werke XII.}}{}
% Tafel IX of the Atlas des Erdmagnetismus: the left half of the folding plate (the scans hold no right half).
% The lettering of the leaf is set as text: the title in script (it is cut by the edge of the leaf after the letters given; it runs on across the fold),
% and the imprint at the foot. The point before the script capitals is the hairline start
% of the letter and is not transcribed. The map is the scan's own pixels at full resolution, with the lettering set here
% blanked out of it; its graduation and the values on its curves are part of the picture.
\begin{flushright}\itshape\large Karte für die berechneten Wert\end{flushright}
\begin{center}
\includegraphics[width=\linewidth,height=.76\textheight,keepaspectratio]{orig_XII_s0429_tafel_IX.png}
\end{center}
\clearpage\SourceLeaf{430}\NoSourceHead\HistoricalFoot{\textit{Gauss' Werke XII}}{}
% Tafel X of the Atlas des Erdmagnetismus: the left half of the folding plate (the scans hold no right half).
% The lettering of the leaf is set as text: the title in script (it is cut by the edge of the leaf after the letters given; it runs on across the fold),
% the subtitle and the imprint at the foot. The point before the script capitals is the hairline start
% of the letter and is not transcribed. The map is the scan's own pixels at full resolution, with the lettering set here
% blanked out of it; its graduation and the values on its curves are part of the picture.
\begin{flushright}\itshape\large Karte für die berechneten We\end{flushright}
\begin{flushright}\itshape 2\textsuperscript{te}. Abteilung\hspace*{6em}\end{flushright}
\begin{center}
\includegraphics[width=\linewidth,height=.76\textheight,keepaspectratio]{orig_XII_s0430_tafel_X.png}
\end{center}
\clearpage\SourceLeaf{431}\NoSourceHead\HistoricalFoot{\textit{Gauss' Werke XII}}{}
% Tafel XI of the Atlas des Erdmagnetismus: the left half of the folding plate (the scans hold no right half).
% The lettering of the leaf is set as text: the title in script (it is cut by the edge of the leaf after the letters given; it runs on across the fold),
% and the imprint at the foot. The point before the script capitals is the hairline start
% of the letter and is not transcribed. The map is the scan's own pixels at full resolution, with the lettering set here
% blanked out of it; its graduation and the values on its curves are part of the picture.
\begin{flushright}\itshape\large Karte für die berechneten Werte\end{flushright}
\begin{center}
\includegraphics[width=\linewidth,height=.76\textheight,keepaspectratio]{orig_XII_s0431_tafel_XI.png}
\end{center}
\clearpage\SourceLeaf{432}\NoSourceHead\HistoricalFoot{\textit{Gauss' Werke XII.}}{}
% Tafel XII of the Atlas des Erdmagnetismus: the left half of the folding plate (the scans hold no right half).
% The lettering of the leaf is set as text: the title in script (it is cut by the edge of the leaf after the letters given; it runs on across the fold),
% the subtitle and the imprint at the foot. The point before the script capitals is the hairline start
% of the letter and is not transcribed. The map is the scan's own pixels at full resolution, with the lettering set here
% blanked out of it; its graduation and the values on its curves are part of the picture.
\begin{flushright}\itshape\large Karte für die berechneten We\end{flushright}
\begin{flushright}\itshape 2\textsuperscript{\underline{te}}. Abteilung\hspace*{6em}\end{flushright}
\begin{center}
\includegraphics[width=\linewidth,height=.76\textheight,keepaspectratio]{orig_XII_s0432_tafel_XII.png}
\end{center}
\clearpage\SourceLeaf{433}\NoSourceHead\HistoricalFoot{\textit{Gauss' Werke XII.}}{}
% Tafel XIII of the Atlas des Erdmagnetismus: the left half of the folding plate (the scans hold no right half).
% The lettering of the leaf is set as text: the title in script (it ends with the last word of the left leaf; it runs on across the fold),
% and the imprint at the foot. The point before the script capitals is the hairline start
% of the letter and is not transcribed. The map is the scan's own pixels at full resolution, with the lettering set here
% blanked out of it; its graduation and the values on its curves are part of the picture.
\begin{flushright}\itshape\large Karte für die berechneten\end{flushright}
\begin{center}
\includegraphics[width=\linewidth,height=.76\textheight,keepaspectratio]{orig_XII_s0433_tafel_XIII.png}
\end{center}
\clearpage\SourceLeaf{434}\NoSourceHead\HistoricalFoot{\textit{Gauss' Werke XII}}{}
% Tafel XIV of the Atlas des Erdmagnetismus: the left half of the folding plate (the scans hold no right half).
% The lettering of the leaf is set as text: the title in script (it ends with the last word of the left leaf; it runs on across the fold),
% the subtitle and the imprint at the foot. The point before the script capitals is the hairline start
% of the letter and is not transcribed. The map is the scan's own pixels at full resolution, with the lettering set here
% blanked out of it; its graduation and the values on its curves are part of the picture.
\begin{flushright}\itshape\large Karte für die berechneten\end{flushright}
\begin{flushright}\itshape 2\textsuperscript{te}. Abteilung\hspace*{6em}\end{flushright}
\begin{center}
\includegraphics[width=\linewidth,height=.76\textheight,keepaspectratio]{orig_XII_s0434_tafel_XIV.png}
\end{center}
\clearpage\SourceLeaf{435}\NoSourceHead\HistoricalFoot{\textit{Gauss' Werke XII.}}{}
% Tafel XV of the Atlas des Erdmagnetismus: the left half of the folding plate (the scans hold no right half).
% The lettering of the leaf is set as text: the title in script (it ends with the last word of the left leaf; it runs on across the fold),
% and the imprint at the foot. The point before the script capitals is the hairline start
% of the letter and is not transcribed. The map is the scan's own pixels at full resolution, with the lettering set here
% blanked out of it; its graduation and the values on its curves are part of the picture.
\begin{flushright}\itshape\large Karte für die berechneten\end{flushright}
\begin{center}
\includegraphics[width=\linewidth,height=.76\textheight,keepaspectratio]{orig_XII_s0435_tafel_XV.png}
\end{center}
\clearpage\SourceLeaf{436}\NoSourceHead\HistoricalFoot{\textit{Gauss' Werke XII.}}{}
% Tafel XVI of the Atlas des Erdmagnetismus: the left half of the folding plate (the scans hold no right half).
% The lettering of the leaf is set as text: the title in script (it ends with the last word of the left leaf; it runs on across the fold),
% the subtitle and the imprint at the foot. The point before the script capitals is the hairline start
% of the letter and is not transcribed. The map is the scan's own pixels at full resolution, with the lettering set here
% blanked out of it; its graduation and the values on its curves are part of the picture.
\begin{flushright}\itshape\large Karte für die berechneten\end{flushright}
\begin{flushright}\itshape 2\textsuperscript{\underline{te}}. Abteilung\hspace*{6em}\end{flushright}
\begin{center}
\includegraphics[width=\linewidth,height=.76\textheight,keepaspectratio]{orig_XII_s0436_tafel_XVI.png}
\end{center}
\clearpage\SourceLeaf{437}\NoSourceHead\HistoricalFoot{\textit{Gauss' Werke XII.}}{}
% Tafel XVII of the Atlas des Erdmagnetismus: the left half of the folding plate (the scans hold no right half).
% The lettering of the leaf is set as text: the title in script (it ends with the last word of the left leaf; it runs on across the fold),
% and the imprint at the foot. The point before the script capitals is the hairline start
% of the letter and is not transcribed. The map is the scan's own pixels at full resolution, with the lettering set here
% blanked out of it; its graduation and the values on its curves are part of the picture.
\begin{flushright}\itshape\large Karte für die berechneten\end{flushright}
\begin{center}
\includegraphics[width=\linewidth,height=.76\textheight,keepaspectratio]{orig_XII_s0437_tafel_XVII.png}
\end{center}
\clearpage\SourceLeaf{438}\NoSourceHead\HistoricalFoot{\textit{Gauss' Werke XII.}}{}
% Tafel XVIII of the Atlas des Erdmagnetismus: the left half of the folding plate (the scans hold no right half).
% The lettering of the leaf is set as text: the title in script (it ends with the last word of the left leaf; it runs on across the fold),
% the subtitle and the imprint at the foot. The point before the script capitals is the hairline start
% of the letter and is not transcribed. The map is the scan's own pixels at full resolution, with the lettering set here
% blanked out of it; its graduation and the values on its curves are part of the picture.
\begin{flushright}\itshape\large Karte für die berechneten\end{flushright}
\begin{flushright}\itshape 2\textsuperscript{te}. Abteilung\hspace*{6em}\end{flushright}
\begin{center}
\includegraphics[width=\linewidth,height=.76\textheight,keepaspectratio]{orig_XII_s0438_tafel_XVIII.png}
\end{center}
\clearpage\endgroup

%% ---- begin parts/atlas_zahlentafeln_439_442.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{439}\NoSourceHead
\pdfbookmark[0]{Tafel für die berechneten Werte von V/R, X, Y und Z.}{de-div-atlas_zahlentafeln_439_442-0}\hypertarget{de-div-atlas_zahlentafeln_439_442-0}{}\zlabel{de-div-atlas_zahlentafeln_439_442-0}\noindent\hfill{\large\bfseries\textls[200]{Tafel} für die berechneten Werte von V/R, X, Y und Z.}\hfill{\large\bfseries Erste}\par
\bigskip
{\tiny\setlength{\arraycolsep}{1.5pt}\noindent\resizebox{\textwidth}{!}{$
$}}
\clearpage\SourceLeaf{440}\NoSourceHead
\noindent\hfill\textbf{\textls[120]{Tafel} für die berechneten Werte von V/R, X, Y und Z.\qquad Zweit}

\bigskip
\noindent{\fontsize{4.5}{5.6}\selectfont\setlength{\tabcolsep}{1.2pt}%
\adjustbox{max width=\linewidth}{%
}}
\clearpage\SourceLeaf{441}\NoSourceHead
\begin{center}\large\textbf{\textls[120]{Tafel} für die berechneten Werte der Deklination, Inklination, der ganzen und der}\end{center}

\bigskip
\noindent{\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.05}%
\resizebox{\textwidth}{!}{%
%
}}
\clearpage\SourceLeaf{442}\NoSourceHead
\begingroup
\GaussNewcommand*{\Fs}{\phantom{0}}%
\GaussNewcommand*{\U}[2]{\text{\SourceUncertain{$#1$}{$#2$}}}%
\begin{center}\Large\bfseries\textls[200]{Tafel} für die berechneten Werte der Deklination, Inklination, der ganzen und der h\end{center}
\bigskip
\noindent{\boldmath\bfseries\scriptsize\resizebox{\textwidth}{!}{$
\GaussNewcommand{\arraystretch}{1.05}
%
$}}
\clearpage\endgroup
\clearpage\endgroup

%% ---- begin parts/druckfehler_ergaenzungen_444.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{444}\NoSourceHead\HistoricalFoot{XII.}{52}
\pdfbookmark[0]{DRUCKFEHLER UND ERGÄNZUNGEN ZU BAND XII.}{de-div-druckfehler_ergaenzungen_444-0}\hypertarget{de-div-druckfehler_ergaenzungen_444-0}{}\zlabel{de-div-druckfehler_ergaenzungen_444-0}\begin{center}\textbf{\large DRUCKFEHLER UND ERGÄNZUNGEN ZU BAND XII.}\end{center}

{\small
\indent Auf Seite 289 muss das Datum des Briefes [28] lauten: 29. Dezember 1842.

\indent Auf Seite 294 soll die Nr. des Briefes [34] lauten: 865\,a statt 265\,a.
}

\begin{center}\rule{.25\textwidth}{.4pt}\end{center}

\begin{center}\textbf{\large ERGÄNZUNGEN ZU DEN VARIA.}\end{center}

{\small
\noindent\textbf{Zur Nr. 9.}

Eine weitere Äußerung von \textsc{Gauss} über \textsc{Dase} findet sich in einem am 11. März 1851 an \textsc{Encke} gerichteten Brief. — Die betreffende Briefstelle soll in der Abhandlung 6 des Bandes X,\,2 (\textit{Gauss als Zahlenrechner} von \textsc{Ph. Maennchen}) wiedergegeben werden.

\noindent\textbf{Zur Nr. 20.}

Ein Brief von \textsc{Gauss} an \textsc{Spehr} vom 7. November 1832 befindet sich im Besitz des Oberdirektors Dr.-Ing. \textsc{Armin Weiner} in Brünn, der dem \textsc{Gauss}archiv eine fotografische Nachbildung davon überlassen hat. — In diesem Brief heißt es unter anderem:
}

»Die endgültige Bestimmung des von mir ebendort [auf dem Hilsstandpunkt] im Jahre 1821 zwischen Brocken und Hohehagen gemessenen Winkels ist \(84^0\,40'\,26\overset{\prime\prime}{,}275\). Danach ergibt sich der Winkel zwischen Hohehagen und Köterberg zu \(76^0\,58'\,59\overset{\prime\prime}{,}425\) und die Summe aller drei Winkel zu \(180^0\,0'\,6\overset{\prime\prime}{,}035\). Ich habe noch nicht Zeit gehabt, den sphäroidischen Exzess für dieses Dreieck zu berechnen; jedenfalls aber geht schon hervor, dass das Dreieck auf eine befriedigende Art gemessen ist.«

{\small
\noindent\textbf{Zur Nr. 28.}

Unter dem Titel \textit{Briefwechsel zwischen Gauss und J. G. Repsold} sind mehrere Briefe aus den im \textsc{Gauss}archiv befindlichen Handschriften dieses Briefwechsels in den Mitteilungen der Mathematischen Gesellschaft in Hamburg, Bd. VI, Heft 8, 1928, S. 398—431 veröffentlicht worden.

\noindent\textbf{Zur Nr. 41.}

Im Besitz des Dr.-Ing. \textsc{Armin Weiner}\SourceUncertain{.}{} in Brünn befindet sich noch ein Brief ohne Datum von \textsc{Gauss} an \textsc{Hellwig}, der sich ebenfalls auf die Aufgabe 250 aus \textsc{Uflakkers} \textit{Exempelbuch} bezieht und offenbar dem oben S. 207—216 abgedruckten vorausgegangen war, da er das Problem in viel unvollständigerer Weise behandelt. Auch von diesem Brief hat das \textsc{Gauss}archiv eine fotografische Reproduktion erhalten.
}

\begin{center}\rule{.25\textwidth}{.4pt}\end{center}
\clearpage\endgroup

%% ---- begin parts/berichtigungen_XI1_445.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{445}\begingroup\HistoricalHead{410}{L}{BERICHTIGUNGEN ZU BAND XI, 1.}
\vspace*{5\baselineskip}
\pdfbookmark[0]{BERICHTIGUNGEN ZU BAND XI, 1.}{de-div-berichtigungen_XI1_445-0}\hypertarget{de-div-berichtigungen_XI1_445-0}{}\zlabel{de-div-berichtigungen_XI1_445-0}\begin{center}{\Large\textbf{BERICHTIGUNGEN ZU BAND XI, 1.}}\end{center}
\medskip
\noindent\makebox[3.2em][l]{Seite}\makebox[2.6em][l]{\SourceUncertain{488}{483},}\makebox[2.8em][l]{Zeile}\makebox[4em][l]{12 v. o.}statt »im nächsten Jahre« lies »in den beiden nächsten Jahren«.\par
\noindent\hangindent=12.6em\hangafter=1\makebox[3.2em]{}\makebox[2.6em][l]{494}\makebox[2.8em]{}\makebox[4em][l]{\hspace*{.2em}20\quad »}statt »S. 438 abgedruckt und bewiesen« lies »S. 438 abgedruckt und S. 503—505 bewiesen«.\par
\noindent\makebox[3.2em]{}\makebox[2.6em][l]{499}\makebox[2.8em]{}\makebox[4em][l]{\hspace*{.2em}12 v. u.}statt »darüber aus, dass er« lies »darüber aus.\ \ Dass er«.\par
\noindent\makebox[3.2em]{}\makebox[2.6em][l]{499}\makebox[2.8em]{}\makebox[4em][l]{\hspace*{.2em}10\quad »}statt »Endresultats gibt«; dies« lies »Endresultats gibt« — das«.\par
\noindent\hangindent=12.6em\hangafter=1\makebox[3.2em]{}503, erste Zeile unter der Formel (45) ist hinter »des Sterns sei« zu ergänzen: »gleich Eins gesetzt und«.\par
\clearpage\endgroup
\clearpage\endgroup

%% ---- begin parts/bemerkungen_band_446.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{446}\NoSourceHead\HistoricalFoot{}{52*}
\pdfbookmark[0]{BEMERKUNGEN ZUM ZWÖLFTEN BAND.}{de-div-bemerkungen_band_446-0}\hypertarget{de-div-bemerkungen_band_446-0}{}\zlabel{de-div-bemerkungen_band_446-0}\begin{center}\textbf{BEMERKUNGEN ZUM ZWÖLFTEN BAND.}\end{center}

Der vorliegende Band enthält unter dem Gesamttitel \textit{Varia} eine Anzahl kleinerer Notizen und Aufsätze teils aus dem Nachlass, teils aus dem Briefwechsel, die als Ergänzungen zu dem in den vorhergehenden Bänden veröffentlichten Material zu gelten haben, ferner die von \textsc{Gauss} herrührenden Preisaufgaben der Philosophischen Fakultät und der Gesellschaft der Wissenschaften zu Göttingen sowie Nachträge zu den gedruckten Briefwechseln von \textsc{Gauss} mit \textsc{Bolyai}, \textsc{Bessel}, \textsc{Olbers}, \textsc{Schumacher}, \textsc{Dirichlet}, \textsc{Alexander} und \textsc{Wilhelm von Humboldt}. — Die Bearbeitung dieser Stücke haben die beiden Unterzeichneten teils einzeln, teils gemeinsam besorgt, jedoch stammen die Bemerkungen zur Nr. 2 von \textsc{Ph. Maennchen}, die zu den Nrn. 4 und 5 von \textsc{W. Ahrens} (\textdagger) und die zu den auf den Streit \textsc{Lamont-Wilhelm Weber} bezüglichen Briefstellen des Briefwechsels \textsc{Gauss-Schumacher} von \textsc{Cl. Schaefer}. — Es folgt eine Wiedergabe des \textit{Atlas des Erdmagnetismus}, die \textsc{Schlesinger} bearbeitet hat und über die das Nötige in der Bemerkung auf S. 408 gesagt ist.

Die Gesamtredaktion lag in den Händen der Unterzeichneten. Bei der Bearbeitung einzelner Teile der \textit{Varia} sowie bei der Beschaffung des oft schwer zugänglichen Materials an Briefen und Sonstigem hatten wir uns der Hilfe und des Rats von \textsc{Eduard Berend}, \textsc{Friedrich Engel}, \textsc{Robert Fritzsche}, \textsc{Andreas Galle}, \textsc{Harald Geppert}, \textsc{Leonard Nelson} (\textdagger), \textsc{N. E. Nörlund}, \textsc{Oskar Perron}, \textsc{Rudolf Steinheil}, \textsc{Armin Weiner} sowie der Auskunftsstelle der Preußischen Staatsbibliothek und der Firma \textsc{Karl Ernst Henrici} in Berlin zu erfreuen. Besonders hervorzuheben ist noch die überaus wertvolle Vorarbeit, die \textsc{Paul Staeckel} (\textdagger) namentlich für die Ergänzungen zum Briefwechsel \textsc{Gauss-Schumacher} geleistet hatte. Bei einzelnen Fragen in Bezug auf den \textit{Atlas des Erdmagnetismus} ist \textsc{Adolf Schmidts} Rat von Bedeutung gewesen.

Mit diesem Band erscheint die Herausgabe von \textsc{Gauss}' gesammelten Werken im engeren Sinne abgeschlossen. Was noch aussteht, stammt nicht mehr von \textsc{Gauss} selbst, sondern handelt von ihm und seinem Werk. Dazu gehören vor allem die Aufsätze über \textsc{Gauss}' wissenschaftliche Tätigkeit auf den verschiedenen Gebieten, die, soweit sie die reine Mathematik betreffen, in der zweiten Abteilung des Bandes X (vgl. Werke X, 1, S. 577), und, soweit sie sich auf Geodäsie, Physik und Astronomie beziehen, in der zweiten Abteilung des Bandes XI (vgl. Werke XI, 1, S. 509) erscheinen, sowie der geplante \textls[120]{Supplementband} (vgl. \textit{Über den Stand der Herausgabe von Gauss' Werken}, Nachrichten der K. Gesellschaft der Wissenschaften zu Göttingen, Geschäftliche Mitteilungen 1898, Heft I, Öffentliche Sitzung vom 30. April 1898; Mathematische Annalen, Band 51, S. 129—133, insbesondere S. 132), der ausführliche Register, eine Beschreibung des Nachlasses und, wenn möglich, noch biografisches Material enthalten soll.

\begin{flushright}\textsc{M. Brendel}.\quad \textsc{L. Schlesinger}.\end{flushright}
\clearpage\endgroup

%% ---- begin parts/inhalt_448_450.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{448}\NoSourceHead
\vspace*{6\baselineskip}
\pdfbookmark[0]{Inhalt.}{de-div-inhalt_448_450-0}\hypertarget{de-div-inhalt_448_450-0}{}\zlabel{de-div-inhalt_448_450-0}\begin{center}{\Large\bfseries\textls[200]{Inhalt.}}\end{center}
\medskip
\begin{center}{\large GAUSS WERKE BAND XII.}\\[2pt]{\large VARIA.\quad ATLAS DES ERDMAGNETISMUS.}\end{center}
\begin{center}\rule{6em}{.4pt}\end{center}
\begin{center}VARIA.\end{center}
{\bfseries
\noindent\hangindent=2.5em\hangafter=1\makebox[2.5em][l]{1.}Aus dem Briefwechsel zwischen \textsc{Gauss} und \textsc{Hansen}\dotfill\makebox[3.5em][c]{Seite}\makebox[2em][r]{3}\par
\noindent\hspace*{2.5em}Bemerkungen\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{9}\par
\noindent\hangindent=2.5em\hangafter=1\makebox[2.5em][l]{2.}Aufgabe\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{10}\par
\noindent\hspace*{2.5em}Bemerkung\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{11}\par
\noindent\hangindent=2.5em\hangafter=1\makebox[2.5em][l]{3.}Beziehungen zwischen den Summen der Zahlen und ihrer Würfel\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{11}\par
\noindent\hangindent=2.5em\hangafter=1\makebox[2.5em][l]{4.}\textsc{Euler}sche (magische) Quadrate\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{13}\par
\noindent\hspace*{2.5em}Bemerkungen\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{16}\par
\noindent\hangindent=2.5em\hangafter=1\makebox[2.5em][l]{5.}Achtköniginnenproblem\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{19}\par
\noindent\hspace*{2.5em}Bemerkungen\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{27}\par
\noindent\hangindent=2.5em\hangafter=1\makebox[2.5em][l]{6.}Interpolationsmethode für halbe Intervalle des Arguments\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{29}\par
\noindent\hangindent=2.5em\hangafter=1\makebox[2.5em][l]{7.}Mechanische Quadratur\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{31}\par
\noindent\hangindent=2.5em\hangafter=1\makebox[2.5em][l]{8.}Zu den \textsc{Weidenbach}schen Tafeln für den Unterschied der Logarithmen von Summe und\newline Differenz zweier Zahlen\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{33}\par
\noindent\hangindent=2.5em\hangafter=1\makebox[2.5em][l]{9.}Praxis des numerischen Rechnens\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{37}\par
\noindent\hspace*{2.5em}Bemerkung\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{48}\par
\noindent\hangindent=2.5em\hangafter=1\makebox[2.5em][l]{10.}Drei Notizen zur Variationsrechnung\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{49}\par
\noindent\hspace*{2.5em}Bemerkung\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{52}\par
\noindent\hangindent=2.5em\hangafter=1\makebox[2.5em][l]{11.}Inhalt eines Vielecks von \(n\) Seiten\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{53}\par
\noindent\hspace*{2.5em}Bemerkungen\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{53}\par
\noindent\hangindent=2.5em\hangafter=1\makebox[2.5em][l]{12.}Geometrische Aufgabe\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{54}\par
\noindent\hspace*{2.5em}Bemerkung\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{56}\par
\noindent\hangindent=2.5em\hangafter=1\makebox[2.5em][l]{13.}Zur Metaphysik der Mathematik\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{57}\par
\noindent\hspace*{2.5em}Bemerkung\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{61}\par
\noindent\hangindent=2.5em\hangafter=1\makebox[2.5em][l]{14.}Über Philosophen.\quad Schwerpunkt eines Körpers\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{62}\par
\noindent\hspace*{2.5em}Bemerkung\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{63}\par
\noindent\hangindent=2.5em\hangafter=1\makebox[2.5em][l]{15.}Mittelpunktsgleichung nach \textsc{Ulughbe} in Zeittertien\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{64}\par
\noindent\hspace*{2.5em}Bemerkungen\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{65}\par
\noindent\hangindent=2.5em\hangafter=1\makebox[2.5em][l]{16.}Ein Brief an \textsc{Encke}\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{69}\par
\noindent\hspace*{2.5em}Bemerkungen\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{70}\par
\noindent\hangindent=2.5em\hangafter=1\makebox[2.5em][l]{17.}Kindersterblichkeit\dotfill\makebox[3.5em][c]{---}\makebox[2em][r]{71}\par
}
\clearpage\SourceLeaf{449}\HistoricalHead{414}{L}{INHALT.}
\tolerance=9999\emergencystretch=6em
\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{18.}Schriftstücke zu den trigonometrischen Messungen im Bremischen\dotfill\makebox[3.2em][r]{Seite}\makebox[2.6em][r]{73}\par
\noindent\hangindent=2.2em\hangafter=0 Übersicht der trigonometrischen Messungen von 1824 nebst einem Teil der früheren hannoverschen, der holländischen und der dänischen Dreiecke. Karte zwischen Seite 86 und 87.\par
\noindent\hangindent=2.2em\hangafter=0 Bemerkungen\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{87}\par
\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{19.}Zwei Briefe von \textsc{Gauss} an \textsc{Johann Georg Soldner}\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{88}\par
\noindent\hangindent=2.2em\hangafter=0 Bemerkung\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{95}\par
\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{20.}Sechs Briefe an \textsc{Friedrich Wilhelm Spehr} über die Braunschweigische Landesvermessung 1828 bis 1832\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{96}\par
\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{21.}Flächeninhalt des Großen Ozeans und einiger Länder\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{108}\par
\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{22.}Über ein neues Hilfsmittel für die magnetischen Beobachtungen\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{109}\par
\noindent\hangindent=2.2em\hangafter=0 Bemerkung\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{110}\par
\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{23.}Auszug aus einer Abhandlung, die eine neue Theorie der Anziehungen eines homogenen Körpers von elliptisch-sphäroidischer Gestalt enthält: welche im 2. Band der Nouveaux Memoires de la Societé royale de Göttingen erscheinen wird\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{110}\par
\noindent\hangindent=2.2em\hangafter=0 Bemerkung\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{114}\par
\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{24.}Zwei Briefe von \textsc{Gauss} an \textsc{Johann Friedrich Benzenberg}\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{114}\par
\noindent\hangindent=2.2em\hangafter=0 Bemerkung\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{117}\par
\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{25.}Briefwechsel zwischen \textsc{Gauss} und \textsc{Karl August v. Steinheil}\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{117}\par
\noindent\hangindent=2.2em\hangafter=0 Bemerkungen\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{138}\par
\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{26.}Ein Brief von \textsc{Gauss} an \textsc{Christopher Hansteen}\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{138}\par
\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{27.}\textsc{Gauss} an \textsc{Karl Ludwig Harding}, 28. November 1806\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{145}\par
\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{28.}Zwei Briefe von \textsc{Gauss} an \textsc{Johann Georg Repsold} in Hamburg\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{145}\par
\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{29.}Urteil über \textsc{Kellners} orthoskopisches Okular\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{149}\par
\noindent\hangindent=2.2em\hangafter=0 Bemerkung\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{151}\par
\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{30.}Schreiben des Herrn Ministerialrats \textsc{v. Steinheil} an den Herausgeber [der Astronomischen Nachrichten]\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{151}\par
\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{31.}Ein Brief von \textsc{Gauss} an \textsc{Adolf} und \textsc{Georg Repsold} in Hamburg\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{153}\par
\noindent\hangindent=2.2em\hangafter=0 Bemerkung\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{155}\par
\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{32.}Deutscher Entwurf der Einleitung zur Theoria motus corporum coelestium\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{156}\par
\noindent\hangindent=2.2em\hangafter=0 Bemerkungen\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{162}\par
\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{33.}Zusatz zu der Abhandlung »Summarische Übersicht der zur Bestimmung der Bahnen der beiden neuen Hauptplaneten angewandten Methoden«\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{163}\par
\noindent\hangindent=2.2em\hangafter=0 Bemerkungen\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{164}\par
\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{34.}Über einen Brief von \textsc{Gauss} an \textsc{J. Bertrand}, betreffend eine Stelle in der Theoria motus\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{165}\par
\noindent\hangindent=2.2em\hangafter=0 Bemerkung\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{167}\par
\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{35.}Ein Brief von \textsc{Gauss} an \textsc{W. v. Struve}\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{167}\par
\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{36.}Prüfung eines von dem Uhrmacher Herrn I. C. \textsc{Hanneke} in Bremerlehe angefertigten Chronometers\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{170}\par
\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{37.}Über den \textsc{d'Angos}schen Kometen\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{172}\par
\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{38.}Astronomische Antrittsvorlesung\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{177}\par
\noindent\hangindent=2.2em\hangafter=0 Bemerkungen\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{198}\par
\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{39.}\textsc{Gauss} an \textsc{Encke}, 25. Februar 1819\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{200}\par
\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{40.}Zwei Briefe an \textsc{Jakob Friedrich Fries}\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{201}\par
\noindent\hangindent=2.2em\hangafter=0 Bemerkungen\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{206}\par
\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{41.}Ein Brief von \textsc{Gauss} an \textsc{Joh. Chr. Ludwig Hellwig}\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{206}\par
\noindent\hangindent=2.2em\hangafter=0 Bemerkung\dotfill\makebox[3.2em][r]{—}\makebox[2.6em][r]{216}
\tolerance=1000\emergencystretch=3em
\clearpage\SourceLeaf{450}\HistoricalHead{415}{R}{INHALT.}
\noindent 42. Preisaufgaben\dotfill\makebox[3.2em][r]{Seite}\makebox[2.4em][r]{218}\par
\noindent\hspace*{3em}A. Für die Philosophische Fakultät\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{218}\par
\noindent\hspace*{3em}B. Für die Gesellschaft der Wissenschaften\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{222}\par
\noindent\hspace*{1.6em}Bemerkungen\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{226}\par
\noindent 43. Nachträge zu den gedruckten Briefwechseln\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{228}\par
\noindent\hspace*{2.8em}\makebox[2.2em][r]{I.} Zum Briefwechsel \textsc{Gauss}-\textsc{Bessel}\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{228}\par
\noindent\hspace*{5.4em}Bemerkung\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{228}\par
\noindent\hspace*{2.8em}\makebox[2.2em][r]{II.} Zum Briefwechsel \textsc{Gauss}-\textsc{Wolfgang Bolyai}\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{229}\par
\noindent\hspace*{5.4em}Bemerkungen\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{232}\par
\noindent\hspace*{2.8em}\makebox[2.2em][r]{III.} Zum Briefwechsel \textsc{Gauss}-\textsc{Olbers}\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{234}\par
\noindent\hspace*{5.4em}Bemerkung\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{255}\par
\noindent\hspace*{2.8em}\makebox[2.2em][r]{IV.} Zum Briefwechsel \textsc{Gauss}-\textsc{Schumacher}\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{256}\par
\noindent\hspace*{5.4em}Bemerkung zu den Nrn. [22] bis [32]\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{291}\par
\noindent\hspace*{5.4em}Bemerkungen\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{306}\par
\noindent\hspace*{2.8em}\makebox[2.2em][r]{V.} Zum Briefwechsel \textsc{Gauss}-\textsc{Dirichlet}\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{309}\par
\noindent\hspace*{5.4em}Bemerkungen\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{311}\par
\noindent\hspace*{2.8em}\makebox[2.2em][r]{VI.} Zum Briefwechsel \textsc{Gauss}-A. \textsc{v. Humboldt}\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{312}\par
\noindent\hspace*{5.4em}Bemerkungen\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{319}\par
\noindent\hspace*{2.8em}\makebox[2.2em][r]{VII.} Zum Briefwechsel \textsc{Gauss}-W. v. \textsc{Humboldt}\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{320}\par
\noindent\hspace*{5.4em}Bemerkung\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{322}\par
\noindent Nachtrag zu der Nr. 29\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{323}\par
\noindent\hspace*{1.6em}Bemerkung\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{325}\par
\noindent Register zu den Varia\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{326}\par
\begin{center}\rule{2.5em}{.4pt}\end{center}
\begin{center}ATLAS.\end{center}
\noindent\hangindent=5.6em\hangafter=1 Atlas des Erdmagnetismus nach den Elementen der Theorie entworfen. Supplement zu den Resultaten aus den Beobachtungen des Magnetischen Vereins. Unter Mitwirkung von C. W. B. \textsc{Goldschmidt} herausgegeben von C. F. \textsc{Gauss} und W. \textsc{Weber}\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{335}\par
\noindent\hspace*{2em}Vorrede\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{337}\par
\noindent\hspace*{2em}Erklärung der Karten und Zahlentafeln\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{339}\par
\noindent\hspace*{2em}Inhalt\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{406}\par
\noindent\hspace*{2em}Bemerkung\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{408}\par
\noindent\hspace*{2em}Tafeln.\quad Vergleich von Rechnung und Beobachtung.\par
\noindent\hspace*{2em}Karten.\quad Tafeln I bis XVIII.\par
\noindent\hspace*{2em}Zahlentafeln.\par
\begin{center}\rule{5em}{.4pt}\end{center}
\noindent Druckfehler und Ergänzungen zu Band XII\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{409}\par
\noindent Berichtigungen zu Band XI, 1\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{410}\par
\noindent Bemerkungen zu Band XII\dotfill\makebox[3.2em][r]{---}\makebox[2.4em][r]{411}\par
\vspace{3\baselineskip}
\begin{center}\rule{8em}{.4pt}\end{center}
\vspace{5\baselineskip}
\begin{center}Göttingen, Druck der Dieterichschen Universitäts-Buchdruckerei (W. Fr. \textls[120]{Kaestner}).\end{center}
\clearpage\endgroup

%% ---- begin edition_notice.tex (inlined; the line after its last line continues the line that input it)
\clearpage\NoSourceHead\begingroup\sloppy
\pdfbookmark[0]{Zu dieser Übersetzung}{de-translation-notice}\hypertarget{de-translation-notice}{}\zlabel{de-translation-notice}
\begin{center}\large Zu dieser Übersetzung\end{center}
\noindent Dies ist eine Übersetzung von Carl Friedrich Gauss, \textit{Werke}, Band XII (Göttingen, 1929), in heutiges Deutsch. Sie übersetzt unsere originalsprachliche Ausgabe vom 9. Dezember 2026 (\nolinkurl{original-language/volume-XII/edition-20261209} im Repository gauss-collected-works) Zeile für Zeile: Jede Zeile jeder Teildatei jener Ausgabe hat hier ihre Zeile, und jede Formel, Tabelle, Figur und Seitenmarke der Vorlage steht wie dort. Der Hinweis jener Ausgabe, der in seiner eigenen Sprache auf diesen folgt, nennt die Digitalisate und die menschlichen Bearbeiter des historischen Bandes und sagt, wie die Transkription entstand.
\par\medskip\noindent \textbf{Von KI übersetzt; Übersetzungsentwurf.} Kein Mensch hat diesen Text übersetzt: Er wurde von KI übersetzt, und sein Satz ist der von KI erstellte Satz der originalsprachlichen Ausgabe. Er ist ein Übersetzungsentwurf, weil die Transkription, der er folgt, noch nicht ein zweites Mal an den Digitalisaten gelesen worden ist. Die Übersetzung wurde maschinell geprüft: Jede übersetzte Zeile hat die LaTeX-Befehle, Dollarzeichen, Klammern, Fußnotenzeichen und Zahlen ihrer Vorlagenzeile (ein Wort, eine Zahl oder eine Formel darf in die Nachbarzeile desselben Satzes wandern), keine Zeile ist leer, die in der Vorlage Wörter hat, und kein Text ist durch eine Anmerkung in Klammern ersetzt.
\par\medskip\noindent \textbf{Übersetzung.} Anthropic Claude Opus 5.5 übersetzte alle 63 Teildateien über die Anthropic Message Batches API am 15. Dezember 2026 (63 mit der Einstellung effort high). \nolinkurl{TRANSLATED_BY.tsv} neben dieser Datei nennt für jede Teildatei das Modell und seine Einstellung.
\par\medskip\noindent \textbf{Rechte.} Die Texte von Gauss und die der historischen Bearbeiter und Verfasser, die 1955 oder früher gestorben sind und deren Texte 1930 oder früher zuerst erschienen, sind in der Europäischen Union und in den Vereinigten Staaten gemeinfrei. Unsere Übersetzung und unser Satz wurden von KI erstellt; soweit daran ein Recht von uns besteht, ist es unter CC0 1.0 der Gemeinfreiheit gewidmet.
\par\medskip\noindent \textbf{Texte, deren Rechte nicht bei uns liegen.} Dieser Hinweis betrifft die Bemerkung von Clemens Schaefer zu den Nrn.~[22] bis [32] der Varia Nr.~43 (Nachträge zum Briefwechsel zwischen Gauss und Schumacher, Druckseiten 291 und 292; Teildatei \nolinkurl{varia_43_IV_schumacher_265_317}). Die Rechte am Originalwerk liegen bei seinem Verfasser oder dessen Vertretern oder Erben. Unsere Transkription, Übersetzung, Korrekturen und unser Satz wurden von KI erstellt. Sie haben keinen menschlichen Urheber und sind nach unserem Verständnis nicht urheberrechtlich geschützt; soweit dennoch ein Recht von uns besteht, ist es unter CC0 1.0 der Gemeinfreiheit gewidmet. Diese gesamte Arbeit gibt das Originalwerk wieder oder übersetzt es; nichts hier lizenziert oder gestattet daher eine Vervielfältigung, Übersetzung oder sonstige Nutzung dieses Werkes. Diese Ausgabe wird zu Bildungszwecken und ohne Gewinnabsicht veröffentlicht, und wir beanspruchen keine Rechte, die wir nicht haben. Wenn Sie Rechte an diesem Werk haben und seiner Veröffentlichung hier widersprechen, eröffnen Sie bitte ein Issue auf GitHub; wir nehmen es dann herunter. Ein Satz, der vor \texttt{\textbackslash begin\{document\}} \texttt{\textbackslash OmitOtherRightstrue} setzt, lässt diese Texte aus.
\par\endgroup

%% ---- begin edition_notice_original.tex (inlined; the line after its last line continues the line that input it)
\clearpage\NoSourceHead
\begin{center}\large Zur digitalen Ausgabe\end{center}
Diese Ausgabe enthält den zwölften Band von Gauss' Werken (Göttingen 1929) vollständig: die Titelblätter mit dem Bildnis; die Varia, Nr.~1 bis 43, mit dem Register; den Atlas des Erdmagnetismus mit seinem Titel, der Vorrede, der Erklärung der Karten und Zahlentafeln, dem Inhalt, der Vergleichung der Rechnung und Beobachtung, den achtzehn Tafeln und den Zahlentafeln; die Druckfehler und Ergänzungen, die Berichtigungen zur ersten Abteilung des elften Bandes, die Bemerkungen zum Bande und das Inhaltsverzeichnis. Wiedergegeben sind die Digitalisatblätter \SourceScope; die übrigen Blätter sind leer.

Text, Formeln, Tabellen und Figuren wurden von einer KI in bearbeitbares LaTeX transkribiert und gesetzt: von Claude Opus 5.5 (Anthropic) mit der Einstellung effort high, über die Message Batches API, mit einer Anfrage je Digitalisatblatt, am 8. Dezember 2026. Grundlage ist das \href{https://gdz.sub.uni-goettingen.de/id/PPN236060120}{Göttinger Digitalisat PPN236060120}. 325 Blätter wurden zweimal gelesen; wo die beiden Lesungen im Inhalt voneinander abweichen, wurde am Digitalisat entschieden, und wo keine der beiden dem Druck entsprach, wurde nach dem Druck berichtigt (READINGS.tsv). Zusammensetzung, Satz und die Prüfung einzelner Blätter am Digitalisat (CHECKED\_PAGES.tsv) besorgte Claude Opus 5.5 mit der Einstellung effort max am 9. Dezember 2026. Die historische Autorschaft von Gauss, seinen Briefpartnern und W.~Weber sowie die Bemerkungen der Bearbeiter L.~Schlesinger, M.~Brendel, Ph.~Maennchen, W.~Ahrens und Cl.~Schaefer bleiben erhalten. Die moderne Schrift und der neue Seitenumbruch bilden keine historische Typenidentität ab. Die Druckseitenzahlen stehen im Kopf, die fortlaufende Seitenzählung dieser Ausgabe unten in der Mitte.

Historische Schreibweise, Zahlen und Angaben sind beibehalten, auch offensichtliche Druckfehler der Vorlage. Eine mathematische oder sachliche Berichtigung des historischen Textes ist nicht Gegenstand dieser Ausgabe.

Unsichere Lesungen sind im Quelltext mit dem Befehl \texttt{\textbackslash SourceUncertain} ausgezeichnet. Der Satz zeigt die wahrscheinlichere Lesung; jede solche Stelle steht mit den anderen Lesungen, die das Digitalisat zulässt, in DOUBTS.tsv neben dieser Datei. So ist in der Vergleichung der Rechnung und Beobachtung (Digitalisatblatt 419, Nr.~97, Hobarttown) die dritte Ziffer der berechneten Intensität im Digitalisat beschädigt; gesetzt ist 1894, das mit dem gedruckten Unterschied $+77$ gegen den beobachteten Wert 1817 übereinstimmt.

Die achtzehn Tafeln des Atlas liegen im Digitalisat nur mit der linken Hälfte jedes gefalteten Blattes vor; ihr Titel läuft über den Falz und ist hier so weit wiedergegeben, wie ihn die linke Hälfte trägt. Jede Karte ist als Bild aus dem Digitalisat in voller Auflösung wiedergegeben (ILLUSTRATIONS.tsv); ihre Gradzahlen und die Werte an den Kurven sind Teil des Bildes. Titel, Untertitel und Unterschrift (\textit{Gauss' Werke XII}) jeder Tafel sind als Text gesetzt und im Bild ausgespart. Das Bildnis auf dem Titelblatt ist ebenfalls ein Bild aus dem Digitalisat. Die Übersicht der trigonometrischen Messungen von 1824 und die übrigen Figuren sind als bearbeitbare Zeichnungen gesetzt, ihre Beschriftung als Text.

Hinweis zu den Rechten an der Bemerkung von Clemens Schaefer zu den Nrn.~[22] bis [32] der Varia Nr.~43 (Nachträge zum Briefwechsel zwischen Gauss und Schumacher, Druckseiten 291 und 292): Die Rechte am Originalwerk liegen bei seinem Verfasser oder dessen Vertretern oder Erben. Unsere Transkription, Übersetzung, Korrekturen und unser Satz wurden von KI erstellt. Sie haben keinen menschlichen Urheber und sind nach unserem Verständnis nicht urheberrechtlich geschützt; soweit dennoch ein Recht von uns besteht, ist es unter CC0 1.0 der Gemeinfreiheit gewidmet. Diese gesamte Arbeit gibt das Originalwerk wieder oder übersetzt es; nichts hier lizenziert oder gestattet daher eine Vervielfältigung, Übersetzung oder sonstige Nutzung dieses Werkes. Diese Ausgabe wird zu Bildungszwecken und ohne Gewinnabsicht veröffentlicht, und wir beanspruchen keine Rechte, die wir nicht haben. Wenn Sie Rechte an diesem Werk haben und seiner Veröffentlichung hier widersprechen, eröffnen Sie bitte ein Issue auf GitHub; wir nehmen es dann herunter.

\clearpage
\endgroup
\end{document}